\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage{iftex}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{pdflscape}
\usepackage{adjustbox}
\usepackage{diagbox}
\usepackage{mathrsfs}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{tikz}\usetikzlibrary{decorations.pathreplacing}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\newunicodechar{—}{---}
\newunicodechar{“}{``}
\newunicodechar{”}{''}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Adolf Kneser, Lehrbuch der Variationsrechnung, 1900. Original text with an AI translation into English},
pdfsubject={Textbook of the calculus of variations in German with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Adolf Kneser},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\PanelTarget}[1]{\pdfdest name {Kneser-1900-#1} fit\relax\zref@labelbyprops{#1}{abspage}}
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\makeatletter
\newcounter{PrintedNote}
\newcommand{\RecordNote}{\stepcounter{PrintedNote}\begingroup
 \edef\NoteKey{\Here-note-\number\inputlineno-\arabic{PrintedNote}}%
 \zref@labelbyprops{\NoteKey}{abspage}\endgroup}
\newcounter{PrintedMark}
\newcommand{\RecordCall}{\stepcounter{PrintedMark}\begingroup
 \edef\CallKey{\Here-call-\number\inputlineno-\arabic{PrintedMark}}%
 \zref@labelbyprops{\CallKey}{abspage}\endgroup}
\AtBeginDocument{%
 \pretocmd{\@makefntext}{\noindent\RecordNote}{}{}%
 \apptocmd{\@footnotemark}{\RecordCall}{}{}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Kneser-1900-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}

\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\HereName}{German}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{de,en}
\newcommand{\Language}[6]{\csdef{L@#1@name}{#2}\csdef{L@#1@code}{#3}\csdef{L@#1@pattern}{#4}\csdef{L@#1@setup}{#5}\csdef{L@#1@words}{#6}}
\newcommand{\Words}[5]{\def\WContents{#1}\def\WGlossary{#2}\def\WNotation{#3}\def\WPaper{#4}\def\WOriginal{#5}}
\newcommand{\WContents}{Contents}\newcommand{\WGlossary}{Glossary}\newcommand{\WNotation}{Notation}\newcommand{\WPaper}{PAPER}\newcommand{\WOriginal}{German}
\newcommand{\ListKey}{list-1}\newcommand{\GlossaryKey}{glossary}\newcommand{\SymbolsKey}{symbols}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\EnterLanguage}[1]{\renewcommand{\Here}{#1}\renewcommand{\Other}{de}%
 \edef\HereName{\noexpand\csname L@#1@name\noexpand\endcsname}\expandafter\let\expandafter\HereCode\csname L@#1@code\endcsname
 \renewcommand{\ListKey}{#1-list}\renewcommand{\GlossaryKey}{#1-glossary}\renewcommand{\SymbolsKey}{#1-symbols}%
 \csname L@#1@setup\endcsname\csname L@#1@words\endcsname\renewcommand{\OtherName}{\WOriginal}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Adolf Kneser}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\Current%
 \hfil\Go{\ListKey}{\WContents}\quad\Go{\GlossaryKey}{\WGlossary}\quad\Go{\SymbolsKey}{\WNotation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Adolf Kneser}\quad
 Editorial appendix\hfil
 \Go{\ListKey}{\WContents}\quad\Go{\GlossaryKey}{\WGlossary}\quad\Go{\SymbolsKey}{\WNotation}%
 \quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-17mm\relax}\@for\LC:=\Languages\do{\addtolength{\TitleCol}{-\PageCol}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\csname L@\LC @code\endcsname}}}\par\vskip 6pt\Rule}
\newcommand{\TRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=14mm\raggedright\sffamily\color{Ochre}\bfseries #1\par\vskip 1pt{\normalfont\sffamily\footnotesize\color{Ink}#2\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{de-#1}{\strut#3}\par\vskip 1pt\Go{en-#1}{\itshape\strut#4}}%
\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\sffamily\small\Go{\LC-#1}{\PageFor{\LC-#1}}}}}\par\vfil\Rule}
\makeatother
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}

\newcommand{\LRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=.099\linewidth\raggedright\sffamily\color{Ochre}\bfseries #1\par\vskip 1pt{\normalfont\sffamily\footnotesize\color{Ink}#2\par}}%
\parbox[t]{.678\linewidth}{\raggedright\Go{\Here-#1}{\strut#3}\par\vskip 1pt\Go{de-#1}{\itshape\strut#4}}%
\hfill\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{\Here-#1}{\PageFor{\Here-#1}}}\makebox[.109\linewidth][r]{\sffamily\Go{de-#1}{\PageFor{de-#1}}}}\par\vfil\Rule}

\newcommand{\ZhSymbol}[4]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\small\raggedright
 {\normalsize\color{Ink}#3}\hfill{\sffamily\footnotesize \WPaper\ #1\quad\Go{de-f-#1-#2}{DE\ #2}\quad\Go{\Here-f-#1-#2}{\csname L@\Here @code\endcsname\ #2}}\par\vskip 2pt #4\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\PaperStart}[3]{%
 \par\addvspace{21pt plus 2pt minus 3pt}\Needspace{13\baselineskip}%
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#1. #3}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries
 \WPaper\enspace #1\quad\textcolor{Hairline}{/}\quad #2\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\makeatletter
\newcommand{\PlacePrint}[5]{\csgappto{StzSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname StzSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother

\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\usepackage{titlesec}
\titleformat{\section}{\normalfont\large\bfseries\color{Ink}\filcenter}{}{0pt}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 2pt}{8pt plus 1pt}
\titleformat{\subsection}{\normalfont\bfseries\color{Ink}\filcenter}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{Ink}}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{10pt plus 2pt}{.7em}

\usepackage{mathrsfs}
\usetikzlibrary{arrows.meta}
\newcommand{\Cof}{\mathop{\mathfrak{Cos}}\nolimits}\newcommand{\Sin}{\mathop{\mathfrak{Sin}}\nolimits}
\newcommand{\Tg}{\mathop{\mathfrak{Tg}}\nolimits}\newcommand{\Ctg}{\mathop{\mathfrak{Ctg}}\nolimits}
\newcommand{\tg}{\operatorname{tg}}\providecommand{\lg}{}\renewcommand{\lg}{\operatorname{lg}}
\let\rho\varrho
\let\leq\leqq\let\geq\geqq
\allowdisplaybreaks
\tikzset{knf/.style={line width=.45pt,line cap=round,line join=round,every node/.style={inner sep=0pt,font=\small},>={Stealth[length=5pt,width=4pt]}},
 strong/.style={line width=1.15pt},broken/.style={dash pattern=on 3pt off 2.2pt,line cap=butt},hatch/.style={line width=.22pt}}

\makeatletter
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UnitSep}{. }
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\renewcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{21pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{\ifnum#1=1 \else\ifnum#1=10 \else\UName{#1}\UnitSep\fi\fi #2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\renewcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Adolf Kneser}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{\ListKey}{\WContents}\quad\Go{\GlossaryKey}{\WGlossary}\quad\Go{\SymbolsKey}{\WNotation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\SectName}[3]{\@namedef{S@#1@#2}{#3}}
\newif\ifAfterTitle
\newcommand{\Sect}[1]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 13pt\nobreak\else\addvspace{15pt plus 3pt minus 2pt}\needspace{4\baselineskip}\fi\noindent\hbox to\linewidth{\hfil\AtKey{\Here-s-#1}\bookmark[dest=Kneser-1900-\Here-s-#1,level=2]{\S\ #1. \@nameuse{S@\Here @#1}}\normalfont\large\bfseries\color{Ink}\S~#1.\hfil}\par\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocH}[2]{\par\addvspace{13pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par\nobreak\vskip 2pt #2\par}\nobreak\vskip 5pt\nobreak}
\newcommand{\TocE}[3]{\par{\noindent\hangindent=3.4em\hangafter=1\rightskip=3em plus 1fil\parfillskip=-\rightskip\relax\makebox[3.4em][l]{\Go{\Here-s-#1}{\S~#1.}}#2\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[2.4em][r]{\Go{\Here-f-K-#3}{#3}}\par}}
\newcommand{\TaskEntry}[2]{\par\noindent\hangindent=3.4em\hangafter=1\makebox[3.4em][l]{#1}#2\par}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=17mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}#3\par}}%
\parbox[t]{\dimexpr\TitleCol-3mm\relax}{\raggedright\Go{de-#1}{\strut#4}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5}}%
\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\sffamily\small\Go{\LC-#1}{\PageFor{\LC-#1}}}}}\par\vfil\Rule}
\newcommand{\Lit}[1]{\par\noindent\hangindent=1.6em\hangafter=1 #1\ \ignorespaces}
\newcommand{\DefFig}[2]{\@namedef{Fig@#1}{#2}}
\newcommand{\Fig}[1]{\begin{tabular}[b]{@{}c@{}}\AtKey{\Here-fig-#1}\@nameuse{Fig@#1}\\[5pt]{\small\FigWord\,#1.}\end{tabular}}
\newcommand{\FigLine}[1]{\par\addvspace{7pt}\noindent\hbox to\linewidth{\hfil#1\hfil}\par\addvspace{7pt}\@afterindentfalse\@afterheading}
\newcommand{\FigWord}{Fig.}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\makeatother
\makeatletter
\newcommand{\TitleOfPrint}[7]{\par\vskip 22pt{\centering\color{Ink}{\LARGE #1\par}\vskip 14pt{\large #2\par}\vskip 3pt{\small #3\par}\vskip 14pt{\small #4\par}\vskip 14pt{\small #5\par{\small #6\par}#7\par}}\vskip 20pt}
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\ZRow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=.115\linewidth\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{.662\linewidth}{\raggedright\Go{\Here-#1}{\strut#4}\par\vskip 1pt\Go{de-#1}{\itshape\strut#5}}%
\hfill\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{\Here-#1}{\PageFor{\Here-#1}}}\makebox[.109\linewidth][r]{\sffamily\Go{de-#1}{\PageFor{de-#1}}}}\par\vfil\Rule}
\newcommand{\KSym}[3]{\par\addvspace{9pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{de-f-K-#1}{German}\quad\Go{en-f-K-#1}{English}}\par\smallskip #3\par\vskip 7pt\Rule\end{minipage}\par}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.075\linewidth}{\sffamily\Go{de-f-K-#2}{p.~#2}}\parbox[t]{.23\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.28\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.39\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\makeatother
\UnitName{de}{1}{Vorwort}
\UnitName{de}{2}{Abschnitt I}
\UnitName{de}{3}{Abschnitt II}
\UnitName{de}{4}{Abschnitt III}
\UnitName{de}{5}{Abschnitt IV}
\UnitName{de}{6}{Abschnitt V}
\UnitName{de}{7}{Abschnitt VI}
\UnitName{de}{8}{Abschnitt VII}
\UnitName{de}{9}{Abschnitt VIII}
\UnitName{de}{10}{Literatur}
\UnitName{en}{1}{Preface}
\UnitName{en}{2}{Section I}
\UnitName{en}{3}{Section II}
\UnitName{en}{4}{Section III}
\UnitName{en}{5}{Section IV}
\UnitName{en}{6}{Section V}
\UnitName{en}{7}{Section VI}
\UnitName{en}{8}{Section VII}
\UnitName{en}{9}{Section VIII}
\UnitName{en}{10}{Literature}
\SectName{de}{1}{Unterschied von Differential und Variation; Festsetzungen über die Bezeichnung}
\SectName{de}{2}{Darstellung ebener Curven mittelst eines Parameters. Besondere Art von Variation; Variation der einfachsten, mit Differentialen und Integralen gebilde}
\SectName{de}{3}{Integrale, die von der Wahl des Parameters unabhängig sind. Vectorielle Auffassung des Bogenelements. Verschiedene Arten der Homogeneität. Verschieden}
\SectName{de}{4}{Die Variation des Integrals J=∫ F(x,y,x',y')dt durch partielle Integration umgestaltet. Beispiele: Das Längen- und Flächenintegral}
\SectName{de}{5}{Das Integral J in der Form ∫ f(x,y,dy/dx)dx; Eigenschaften der Function f aus denen der Function F abgeleitet. Neue Form von δ J. Abgestumpfte Variati}
\SectName{de}{6}{Integrale, welche mehrere unbekannte Functionen enthalten. Beispiele: Der Integrand abhängig von einem Parameter; Bogenlänge der Raumcurve}
\SectName{de}{7}{Zusammenhang zwischen dem Extremum und der Variation. Functionentheoretisches Lemma über die Gestalt einer Potenzreihe von festem Vorzeichen}
\SectName{de}{8}{Die Gleichung δ J=0 als nothwendige Bedingung für das Extremum des Integrals J bei einer besonderen Variation. Begriff und Differentialgleichungen der}
\SectName{de}{9}{Beispiele. Aufgaben I bis V}
\SectName{de}{10}{Das Extremum bei veränderlichen, durch Bedingungsgleichungen beschränkten Endpunkten. Begriff der transversalen Lage}
\SectName{de}{11}{Beispiele. Aufgaben I, II, VI, VII}
\SectName{de}{12}{Der Integrand abhängig von den Integrationsgrenzen. Aufgabe VIII}
\SectName{de}{13}{Ausdehnung der vorhergehenden Untersuchungen auf den Fall, dass mehrere, endlichen Bedingungsgleichungen unterworfene Unbekannte im Integranden vorkom}
\SectName{de}{14}{Einfach unendliche Schar von Extremalenbögen, welche ein Stück der Ebene einfach bedecken. Begriff des Feldes. Differential des längs eines Bogens der}
\SectName{de}{15}{Verallgemeinerung des Theorems von Gauss über die orthogonalen Trajectorien einer einfach unendlichen Schar geodätischer Linien}
\SectName{de}{16}{Einführung neuer Coordinaten, welche auf den Extremalen des Feldes und den von ihnen transversal geschnittenen Curven constant sind. Definition und Tr}
\SectName{de}{17}{Starkes und schwaches Extremum. Singularitäten, welche für die verglichenen Curven zugelassen werden. Hinreichende Bedingungen des Extremums, wenn bei}
\SectName{de}{18}{Beispiele. Aufgabe I, bei festen und veränderlichen Grenzen; Aufgaben III, VI, VII}
\SectName{de}{19}{Verallgemeinerte Jacobi-Hamilton'sche Methode. Jedes Integral einer gewissen partiellen Differentialgleichung definirt eine einfach unendliche Schar v}
\SectName{de}{20}{Methode von Weierstrass. Das Eintreten des Extremums bei festen und einer variablen Grenze, abhängig vom Verhalten des Ausdrucks ℰ}
\SectName{de}{21}{Untersuchung und geometrische Deutung des Ausdrucks ℰ; Zusammenhang seines Vorzeichens mit dem der Grösse F1. Ordentliches und ausserordentliches Vers}
\SectName{de}{22}{Ordentliches Verschwinden der Grösse ℰ längs einer Curve. Ersatz der Legendre'schen durch die Weierstrass'sche Bedingung des Extremums}
\SectName{de}{23}{Aufgaben I, II, IV}
\SectName{de}{24}{Conjugirte Punkte, extremale Brennpunkte. Normalvariation. Der Normalabstand benachbarter Extremalen des Feldes als Lösung einer linearen Differential}
\SectName{de}{25}{Enveloppe der Extremalen des Feldes in der Nähe der conjugirten und Brennpunkte. Aufhören des Extremums in diesen Punkten. Ausnahmefall}
\SectName{de}{26}{Beispiele. Aufgabe VI. Infinitesimale Transformation im Felde}
\SectName{de}{27}{Ein System regulärer Lösungen eines simultanen Systems gewöhnlicher Differentialgleichungen kann mit ähnlichen Lösungssystemen umgeben werden}
\SectName{de}{28}{Zweiter Beweis für das Aufhören des Extremums. Transformation der zweiten Variation bei einer Normalvariation}
\SectName{de}{29}{Anwendung des § 27 auf die Gleichungen der Extremalen. Ein reguläres Extremalenstück von anderen, ähnlichen umgeben}
\SectName{de}{30}{Herstellung eines Feldes, dessen Extremalen eine gegebene Curve transversal schneiden}
\SectName{de}{31}{Die Jacobi'sche Bedingung in den Formen von Weierstrass und Hesse}
\SectName{de}{32}{Isoperimetrische Aufgaben. Nothwendige Bedingungen für das Extremum des Integrals J bei festen Endpunkten und gegebenem Werth des Integrals K. Begriff}
\SectName{de}{33}{Nothwendige Bedingungen des Extremums bei variablen Grenzen. Begriff der transversalen Lage}
\SectName{de}{34}{Aufgaben IX, X}
\SectName{de}{35}{Zweifach unendliche Schar von Extremalenbögen; Differentialformeln für die längs derselben gebildeten Integrale J, K}
\SectName{de}{36}{Begriff des Feldes. Weierstrass'sche Construction. Das Eintreten des Extremums erkennbar an dem Ausdruck ℰ. Verschwinden desselben längs einer Curve. }
\SectName{de}{37}{Aufgabe IX bei festen Endpunkten; Nachweis des Extremums}
\SectName{de}{38}{Bedingung für die Möglichkeit der Weierstrass'schen Construction. Aufgabe XI}
\SectName{de}{39}{Hinreichende Bedingungen des Extremums, wenn ein Endpunkt auf einer Curve beweglich ist. Aufgaben IX, XI}
\SectName{de}{40}{Conjugirte Punkte, extremale Brennpunkte. In der Nähe derselben haben die Extremalen des Feldes eine Enveloppe von besonderer Beschaffenheit. Aufhören}
\SectName{de}{41}{Existenz eines Feldes, dessen Extremalen eine gegebene Curve transversal schneiden}
\SectName{de}{42}{Die Jacobi'sche Bedingung des relativen Extremums in den Formen von Mayer und Weierstrass}
\SectName{de}{43}{Nothwendige Bedingung dafür, dass eine mit einer Ecke behaftete Curve ein absolutes Extremum von J liefere. Beispiele. Aufgabe VII}
\SectName{de}{44}{Die gesuchte Curve ist auf ein begrenztes Gebiet beschränkt, und enthält Theile der Schranke. Bedingungen bezüglich der Endpunkte dieser Theile und be}
\SectName{de}{45}{Das relative Extremum bei einer in verschiedenartige Theile zerfallenden Curve. Satz von der Erhaltung der isoperimetrischen Constante. Aufgabe IX}
\SectName{de}{46}{Ausdehnung der Resultate des § 43 auf das relative Extremum. Aufgabe IX}
\SectName{de}{47}{Ausdehnung der Sätze des § 44 auf das relative Extremum. Aufgaben IX, X. Steiner'sche Sätze}
\SectName{de}{48}{Bedingungen dafür, dass das längs irgend einer Curve genommene Integral J=∫ F(x,x',x'',…,y,y',y'',…)dt bei Einführung eines neuen Parameters für t sei}
\SectName{de}{49}{Bildung von δ J. Nothwendige Bedingungen für das Extremum des Integrals J. Extremalen. Variable Grenzen}
\SectName{de}{50}{Fälle, in denen die Gleichungen der Extremalen unmittelbare Integrationen zulassen. Beispiel aus der Dynamik. Aufgabe XII}
\SectName{de}{51}{Fälle, in denen sich die Ordnung der Differentialgleichungen der Extremalen erniedrigt. Hinreichende und nothwendige Bedingungen der Integrabilität}
\SectName{de}{52}{Die Bogenlänge s als unabhängige Variable. Bogenelemente charakterisirt durch die Ableitungen der Krümmung nach s, Osculationsinvarianten. Besondere F}
\SectName{de}{53}{Differentialformeln für das längs eines Bogens der definirten Schar gebildete Integral J. Feld. Das Eintreten des Extremums abhängig vom Verhalten des}
\SectName{de}{54}{ℰ verschwindet längs einer Curve überall nur, wenn dieselbe Ertremale des Feldes ist. Hinreichende Bedingungen des Extremums. Existenz des Feldes. Auf}
\SectName{de}{55}{Relatives Extremum. Nothwendige Bedingungen; Methode des Multiplicators. Der Ausdruck ℰ; Verschwinden desselben längs einer Curve. Begriff des Feldes.}
\SectName{de}{56}{Formulirung der Aufgabe. Ein durch Differentialgleichungen charakterisirtes Grössensystem kann immer so variirt werden, dass die Incremente sämmtliche}
\SectName{de}{57}{Nothwendige Bedingungen des Extremums einer durch Differentialgleichungen definirten Grösse. Methode der Multiplicatoren}
\SectName{de}{58}{Beispiele. Allgemeinste isoperimetrische Aufgaben. Das Princip der kleinsten Action nach Lagrange und Helmholtz. Die rollende Kugel. Brachistochrone m}
\SectName{de}{59}{Begriff und Eigenschaften des Feldes in der Aufgabe des § 56}
\SectName{de}{60}{Hinreichende Bedingungen des Extremums; die Grösse ℰ; Legendre'sche und Weierstrass'sche Bedingung}
\SectName{de}{61}{Abhängigkeit der allgemeinsten, den Bedingungen des Extremums genügenden Grössensysteme von den Integrationsconstanten; Existenz des Feldes. Beispiel}
\SectName{de}{62}{Darstellung einer Fläche durch Parameter. Bedingungen dafür, dass ein über die Fläche hin gebildetes Doppelintegral von der Wahl der Parameter unabhän}
\SectName{de}{63}{Variation eines Doppelintegrals; Umformung derselben mittelst partieller Integration}
\SectName{de}{64}{Nothwendige Bedingungen des absoluten und relativen Extremums, wenn die Randlinie gegeben ist. Aufgaben XIV, XV}
\SectName{de}{65}{Die Randlinie ist nicht gegeben, sondern nur Bedingungen unterworfen. Multiplicatorenmethode. Beispiel aus Fourier's Wärmetheorie. Aufgaben XIV, XV}
\SectName{de}{66}{Definition und Eigenschaften dreier Grössen Φ11, Φ12, Φ22, durch welche gewisse zweite Ableitungen des Integranden darzustellen sind. Die Form ψ=Φ11h²}
\SectName{de}{67}{Zweite Variation. Umformung derselben für den Fall einer Normalvariation. Das Aufhören des Extremums im Zusammenhang mit einer partiellen Differential}
\SectName{de}{68}{Umformung der zweiten Variation, durch welche das Vorzeichen evident wird. Hinreichende Bedingungen eines besonderen Extremums. Zusammenhang zwischen }
\SectName{de}{69}{Die Grösse ℰ; ihr Vorzeichen stimmt mit dem der Form ψ überein}
\SectName{en}{1}{Difference between differential and variation; stipulations concerning the notation}
\SectName{en}{2}{Representation of plane curves by means of a parameter. Special kind of variation; variation of the simplest expressions formed with differentials and}
\SectName{en}{3}{Integrals that are independent of the choice of the parameter. Vectorial conception of the element of arc. Various kinds of homogeneity. Different beh}
\SectName{en}{4}{The variation of the integral J=∫ F(x,y,x',y')dt transformed by integration by parts. Examples: the length and area integrals}
\SectName{en}{5}{The integral J in the form ∫ f(x,y,dy/dx)dx; properties of the function f derived from those of the function F. New form of δ J. Truncated variations.}
\SectName{en}{6}{Integrals containing several unknown functions. Examples: the integrand dependent on a parameter; arc length of a space curve}
\SectName{en}{7}{Connection between the extremum and the variation. Function-theoretic lemma on the form of a power series of fixed sign}
\SectName{en}{8}{The equation δ J=0 as a necessary condition for the extremum of the integral J under a special variation. Concept and differential equations of the ex}
\SectName{en}{9}{Examples. Problems I to V}
\SectName{en}{10}{The extremum with variable end points constrained by equations of condition. Concept of the transversal position}
\SectName{en}{11}{Examples. Problems I, II, VI, VII}
\SectName{en}{12}{The integrand dependent on the limits of integration. Problem VIII}
\SectName{en}{13}{Extension of the preceding investigations to the case in which several unknowns, subject to finite equations of condition, occur in the integrand. Met}
\SectName{en}{14}{Simply infinite family of arcs of extremals that simply covers a piece of the plane. Concept of the field. Differential of the integral J formed along}
\SectName{en}{15}{Generalization of Gauss's theorem on the orthogonal trajectories of a simply infinite family of geodesics}
\SectName{en}{16}{Introduction of new coordinates that are constant on the extremals of the field and on the curves cut transversally by them. Definition and transforma}
\SectName{en}{17}{Strong and weak extremum. Singularities admitted for the compared curves. Sufficient conditions for the extremum when both end points are fixed or one}
\SectName{en}{18}{Examples. Problem I, with fixed and variable limits; Problems III, VI, VII}
\SectName{en}{19}{Generalized Jacobi-Hamilton method. Each integral of a certain partial differential equation defines a simply infinite family of extremals and convers}
\SectName{en}{20}{Method of Weierstrass. Whether the extremum occurs, with fixed end points and with one variable end point, depends on the behavior of the expression ℰ}
\SectName{en}{21}{Investigation and geometric interpretation of the expression ℰ; connection of its sign with that of the quantity F1. Ordinary and extraordinary vanish}
\SectName{en}{22}{Ordinary vanishing of the quantity ℰ along a curve. Replacement of Legendre's condition of the extremum by Weierstrass's condition}
\SectName{en}{23}{Problems I, II, IV}
\SectName{en}{24}{Conjugate points, extremal focal points. Normal variation. The normal distance of neighboring extremals of the field as a solution of a linear differe}
\SectName{en}{25}{Envelope of the extremals of the field near the conjugate and focal points. Cessation of the extremum at these points. Exceptional case}
\SectName{en}{26}{Examples. Problem VI. Infinitesimal transformation in the field}
\SectName{en}{27}{A system of regular solutions of a simultaneous system of ordinary differential equations can be surrounded by similar systems of solutions}
\SectName{en}{28}{Second proof of the cessation of the extremum. Transformation of the second variation under a normal variation}
\SectName{en}{29}{Application of § 27 to the equations of the extremals. A regular piece of an extremal surrounded by other, similar pieces}
\SectName{en}{30}{Construction of a field whose extremals cut a given curve transversally}
\SectName{en}{31}{Jacobi's condition in the forms of Weierstrass and Hesse}
\SectName{en}{32}{Isoperimetric problems. Necessary conditions for the extremum of the integral J with fixed end points and given value of the integral K. Concept of th}
\SectName{en}{33}{Necessary conditions for the extremum with variable limits. Concept of the transversal position}
\SectName{en}{34}{Problems IX, X}
\SectName{en}{35}{Doubly infinite family of arcs of extremals; differential formulas for the integrals J, K formed along them}
\SectName{en}{36}{Concept of the field. Weierstrass construction. How the expression ℰ shows that the extremum occurs. Vanishing of ℰ along a curve. Sufficient conditio}
\SectName{en}{37}{Problem IX with fixed end points; proof of the extremum}
\SectName{en}{38}{Condition for the possibility of the Weierstrass construction. Problem XI}
\SectName{en}{39}{Sufficient conditions for the extremum when one end point is movable on a curve. Problems IX, XI}
\SectName{en}{40}{Conjugate points, extremal focal points. Near these the extremals of the field have an envelope of a special character. Cessation of the relative extr}
\SectName{en}{41}{Existence of a field whose extremals cut a given curve transversally}
\SectName{en}{42}{Jacobi's condition for the relative extremum in the forms of Mayer and Weierstrass}
\SectName{en}{43}{Necessary condition for a curve with a corner to furnish an absolute extremum of J. Examples. Problem VII}
\SectName{en}{44}{The required curve is confined to a bounded region and contains parts of the barrier. Conditions concerning the end points of these parts and concerni}
\SectName{en}{45}{The relative extremum for a curve made up of parts of different kinds. Theorem on the conservation of the isoperimetric constant. Problem IX}
\SectName{en}{46}{Extension of the results of § 43 to the relative extremum. Problem IX}
\SectName{en}{47}{Extension of the theorems of § 44 to the relative extremum. Problems IX, X. Steiner's theorems}
\SectName{en}{48}{Conditions under which the integral J=∫ F(x,x',x'',…,y,y',y'',…)dt, taken along any curve, retains its value when a new parameter is introduced for t}
\SectName{en}{49}{Formation of δ J. Necessary conditions for the extremum of the integral J. Extremals. Variable limits}
\SectName{en}{50}{Cases in which the equations of the extremals admit immediate integration. Example from dynamics. Problem XII}
\SectName{en}{51}{Cases in which the order of the differential equations of the extremals is reduced. Sufficient and necessary conditions of integrability}
\SectName{en}{52}{The arc length s as independent variable. Elements of arc characterized by the derivatives of curvature with respect to s, osculating invariants. Spec}
\SectName{en}{53}{Differential formulas for the integral J formed along an arc of the defined family. Field. Whether the extremum occurs depends on the behavior of the }
\SectName{en}{54}{ℰ vanishes everywhere along a curve only when that curve is an extremal of the field. Sufficient conditions for the extremum. Existence of the field. }
\SectName{en}{55}{Relative extremum. Necessary conditions; method of the multiplier. The expression ℰ; its vanishing along a curve. Concept of the field. Sufficient con}
\SectName{en}{56}{Formulation of the problem. A system of quantities characterized by differential equations can always be varied so that the increments of all quantiti}
\SectName{en}{57}{Necessary conditions for the extremum of a quantity defined by differential equations. Method of multipliers}
\SectName{en}{58}{Examples. Most general isoperimetric problems. The principle of least action according to Lagrange and Helmholtz. The rolling ball. Brachistochrone wi}
\SectName{en}{59}{Concept and properties of the field in the problem of § 56}
\SectName{en}{60}{Sufficient conditions for the extremum; the quantity ℰ; Legendre's and Weierstrass's conditions}
\SectName{en}{61}{Dependence of the most general systems of quantities satisfying the conditions of the extremum on the constants of integration; existence of the field}
\SectName{en}{62}{Representation of a surface by parameters. Conditions for a double integral formed over the surface to be independent of the choice of the parameters}
\SectName{en}{63}{Variation of a double integral; its transformation by integration by parts}
\SectName{en}{64}{Necessary conditions for the absolute and relative extremum when the boundary line is given. Problems XIV, XV}
\SectName{en}{65}{The boundary line is not given, but is only subject to conditions. Multiplier method. Example from Fourier's theory of heat. Problems XIV, XV}
\SectName{en}{66}{Definition and properties of three quantities Φ11, Φ12, Φ22, by which certain second derivatives of the integrand can be expressed. The form ψ=Φ11h²+2}
\SectName{en}{67}{Second variation. Its transformation for a normal variation. Cessation of the extremum in connection with a partial differential equation Ω=0. Problem}
\SectName{en}{68}{Transformation of the second variation that makes its sign evident. Sufficient conditions for a special extremum. Connection between the solutions of }
\SectName{en}{69}{The quantity ℰ; its sign agrees with that of the form ψ}

\input{figures}

\Language{de}{German}{DE}{ngerman}{}{\Words{Contents}{Glossary}{Notation}{}{English}}
\Language{en}{English}{EN}{english}{}{\Words{Contents}{Glossary}{Notation}{}{German}}
\renewcommand{\Languages}{de,en}

\usepackage{onepass}
\begin{document}
\Drop{cover}{0}{Adolf Kneser}
\noindent\Series{READING EDITION IN GERMAN AND ENGLISH}\hfill{\sffamily\small\color{Sea}1900}\par
\vspace*{9mm}
\noindent{\LARGE\color{Ink}Adolf Kneser}\par
\vskip 6mm
\noindent{\fontsize{29}{34}\selectfont\color{Ink}Lehrbuch der Variationsrechnung\par}
\vskip 5mm
\noindent{\Large\color{Ink}Textbook of the Calculus of Variations}\par
\vskip 7mm\Rule\vskip 6mm
\noindent{\large On extremals and fields, sufficient conditions for an extremum, relative extrema, discontinuous solutions, integrals with higher derivatives or several unknown functions, and double integrals. With 24 figures.\par}
\vskip 8mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 8pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{Original text, AI-transcribed}{German, Braunschweig 1900}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 8mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The book in German and English}\par\smallskip
\Go{en-toc}{The author's table of contents}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German–English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same part of the book in the other language. The numbers in the margin are the page numbers of the print.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\vskip 3pt\noindent{\sffamily\small\color{Ink}Floris Alderliefste, who deposited this edition, takes responsibility for it and for its checks.}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in German and English}
\THead
\URow{1}{}{III–XV}{Vorwort und Inhalt}{Preface and contents}
\URow{2}{I}{§§ 1–6}{Begriff und Grundregeln der Variationsrechnung}{Concept and basic rules of the calculus of variations}
\URow{3}{II}{§§ 7–13}{Die einfachste der Variationsrechnung zugängliche Extremumsaufgabe}{The simplest extremum problem accessible to the calculus of variations}
\URow{4}{III}{§§ 14–31}{Hinreichende Bedingungen des Extremums bei der einfachsten Aufgabe}{Sufficient conditions for the extremum in the simplest problem}
\URow{5}{IV}{§§ 32–42}{Das einfachste relative Extremum}{The simplest relative extremum}
\URow{6}{V}{§§ 43–47}{Discontinuirliche Lösungen}{Discontinuous solutions}
\URow{7}{VI}{§§ 48–55}{Das Extremum der Integrale, welche höhere Ableitungen der Unbekannten enthalten}{The extremum of integrals that contain higher derivatives of the unknowns}
\URow{8}{VII}{§§ 56–61}{Die allgemeinsten Probleme der Variationsrechnung bei einer einzigen unabhängigen Variablen}{The most general problems of the calculus of variations with a single independent variable}
\URow{9}{VIII}{§§ 62–69}{Das Extremum von Doppelintegralen}{The extremum of double integrals}
\URow{10}{}{307–313}{Literatur, Berichtigungen}{Literature, corrections}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\renewcommand{\Here}{de}\renewcommand{\Other}{en}\csname L@de@words\endcsname\renewcommand{\HereName}{German}\renewcommand{\OtherName}{English}
\bookmark[dest=Kneser-1900-de-1,level=0]{AI-transcribed original text}
\setcounter{footnote}{0}\selectlanguage{ngerman}
\setcounter{footnote}{0}\PaperStart{1}{Vorwort und Inhalt}

\NFolio{K}{III}\TitleOfPrint{Lehrbuch der Variationsrechnung}{von Adolf Kneser}{Professor der angewandten Mathematik an der Universität in Dorpat}{Mit 24 eingedruckten Abbildungen}{Braunschweig}{Druck und Verlag von Friedrich Vieweg und Sohn}{1900}

\NFolio{K}{IV}{\centering\small Alle Rechte, namentlich dasjenige der Uebersetzung in fremde Sprachen, vorbehalten.\par}

\NFolio{K}{V}\HEAD{V O R W O R T.}

Seit mehr als 30 Jahren ist in Deutschland und Frankreich kein Buch über Variationsrechnung erschienen; von den in anderen Theilen der wissenschaftlichen Welt veröffentlichten Darstellungen dürfte keine geeignet sein, das verdienstvolle und noch heute lehrreiche Werk von Moigno und Lindelöf zu ersetzen oder zu übertreffen. Es dürfte daher zeitgemäss sein, eine Darstellung der Variationsrechnung zu versuchen, bei welcher die in den letzten 30 Jahren gewonnenen neuen Einsichten benutzt, und die Beweise mit derjenigen Strenge geführt werden, welche hauptsächlich unter dem Einfluss von Weierstrass in immer weiteren Kreisen der Mathematiker als nothwendig angesehen wird.

Veranlasst wurde ich zu eingehender Beschäftigung mit der Variationsrechnung hauptsächlich dadurch, dass ich durch die an der Universität Dorpat hergebrachte Vertheilung der Vorlesungen ziemlich oft in die Lage kam, über Variationsrechnung zu lesen und die für den Studenten sehr anregenden Aufgaben, welche dieser Disciplin zugänglich sind, in praktischen Uebungen zu verwerthen. Nachdem ich auf diese Weise mit den pädagogischen und sachlichen Schwierigkeiten des Gegenstandes vertraut geworden war, übernahm ich gern die Aufgabe, für die Encyklopädie der Mathematischen Wissenschaften ein Referat über die Entwickelung der Variationsrechnung auszuarbeiten, wodurch ich zu eingehendem Studium ihrer interessanten Geschichte und Literatur veranlasst wurde. Endlich erwuchs aus einem \NFolio{K}{VI}zunächst nach anderer Richtung gehenden Vorschlage der Firma Friedr. Vieweg u. Sohn der Plan des Werkes, welches ich hiermit der mathematischen Welt vorlege.

Eine besondere Bemerkung erfordert die Stellung meiner Arbeit zu den Untersuchungen von Weierstrass, der, wie in anderen Gebieten, so auch in der Variationsrechnung nicht bloss als Kritiker gewirkt, sondern in positiver, schöpferischer Thätigkeit neue Bahnen gebrochen hat. Bekanntlich liegen seine Forschungen nicht in einer systematischen Darstellung vor; als ergiebigste Quellen dienten mir die Dissertation von Zermelo (Berlin 1894) und eine Abhandlung von Kobb (Acta mathematica, Bd. 16 und 17). Diese Arbeiten sind zwar in erster Linie den eigenen Untersuchungen der Verfasser gewidmet, enthalten aber auch in modificirter und verallgemeinerter Form alle wesentlichen, auf unseren Gegenstand bezüglichen Ideen von Weierstrass. Den weit verbreiteten, im mathematischen Verein der Universität Berlin hergestellten Ausarbeitungen von Vorlesungen habe ich grundsätzlich nichts entnommen, was nicht schon durch den Druck allgemein zugänglich gemacht wäre. Diese Beschränkung brachte indessen keine wesentlichen Nachtheile mit sich; bei der reichen Ausbeute, welche die genannten Abhandlungen sowie einige weitere Dissertationen gewähren, konnten die Ideen von Weierstrass in ausgiebigster Weise benutzt werden. Dabei konnte ich allerdings in keiner Weise anstreben, die ursprüngliche Darstellungsweise des grossen Forschers festzuhalten, da dies wegen des Zusammenhanges mit den von ihm nicht behandelten Theilen der Variationsrechnung nicht angebracht erschien.

Bei der Auswahl des Stoffes glaubte ich auf den Beifall der Leser rechnen zu dürfen, wenn ich leere Allgemeinheiten vermied und in jedem Abschnitt eine Anzahl specieller Aufgaben genau durchrechnete, welche, vielleicht mit Ausnahme des durch seine Geschichte ehrwürdigen Problems der Brachistochrone, eine selbständige geometrische oder mechanische Bedeutung haben, und nicht bloss erfunden sind, um die Fruchtbarkeit der Methode zu zeigen. Auf eingehende historische Angaben und die Erörterung von Prioritätsfragen glaubte ich verzichten zu dürfen, da \NFolio{K}{VII}die referirenden Werke von Todhunter (History of the calculus of variations, 1861) und Pascal (Variationsrechnung, 1899), sowie der erwähnte Abschnitt der Encyklopädie, welcher demnächst erscheinen wird, es leicht machen, sich über die Herkunft der wichtigsten Sätze zu unterrichten. In das Literaturverzeichniss habe ich daher nur diejenigen Arbeiten aufgenommen, die mir am besten geeignet schienen, den Leser über den Rahmen meiner Darstellung hinaus sachlich zu informiren.

Gern erwähne ich, dass ich mich bei der Vollendung dieses Werkes der Mitarbeit zweier ehemaligen Zuhörer zu erfreuen hatte. Herr Heinrich Karstens hat mich in aufopfernder und verständnissvoller Weise bei der Correctur sämmtlicher Druckbogen unterstützt; mit Herrn Erhard Schmidt habe ich einen Theil des Manuscripts bei der letzten Redaction durchgearbeitet. Beide Herren haben mir durch formale und sachliche Abänderungsvorschläge werthvolle Dienste geleistet, und ich spreche ihnen dafür meinen herzlichen Dank aus.

December 1899.

\NFolio{K}{IX}\AtKey{de-toc}\TocH{Erster Abschnitt.}{Begriff und Grundregeln der Variationsrechnung.}

\hfill Seite\par
\TocE{1}{Unterschied von Differential und Variation; Festsetzungen über die Bezeichnung}{1}
\TocE{2}{Darstellung ebener Curven mittelst eines Parameters. Besondere Art von Variation; Variation der einfachsten, mit Differentialen und Integralen gebildeten Ausdrücke. Beispiel}{3}
\TocE{3}{Integrale, die von der Wahl des Parameters unabhängig sind. Vectorielle Auffassung des Bogenelements. Verschiedene Arten der Homogeneität. Verschiedenes Verhalten der Integrale bei Umkehrung der Integrationsrichtung. Bezeichnungen}{6}
\TocE{4}{Die Variation des Integrals \(J=\int F(x,y,x',y')dt\) durch partielle Integration umgestaltet. Beispiele: Das Längen- und Flächenintegral}{10}
\TocE{5}{Das Integral \(J\) in der Form \(\int f\left(x,y,{\dfrac{dy}{dx}}\right)dx\); Eigenschaften der Function \(f\) aus denen der Function \(F\) abgeleitet. Neue Form von \(\delta J\). Abgestumpfte Variationen. Anwendung auf die Beispiele des § 4}{12}
\TocE{6}{Integrale, welche mehrere unbekannte Functionen enthalten. Beispiele: Der Integrand abhängig von einem Parameter; Bogenlänge der Raumcurve}{17}

\TocH{Zweiter Abschnitt.}{Die einfachste der Variationsrechnung zugängliche Extremumsaufgabe.}

\TocE{7}{Zusammenhang zwischen dem Extremum und der Variation. Functionentheoretisches Lemma über die Gestalt einer Potenzreihe von festem Vorzeichen}{20}
\TocE{8}{Die Gleichung \(\delta J=0\) als nothwendige Bedingung für das Extremum des Integrals \(J\) bei einer besonderen Variation. Begriff \NFolio{K}{X}und Differentialgleichungen der Extremale. Erste Integrale und Reduction auf Quadraturen in besonderen Fällen}{22}
\TocE{9}{Beispiele. Aufgaben I bis V}{25}
\TocE{10}{Das Extremum bei veränderlichen, durch Bedingungsgleichungen beschränkten Endpunkten. Begriff der transversalen Lage}{30}
\TocE{11}{Beispiele. Aufgaben I, II, VI, VII}{33}
\TocE{12}{Der Integrand abhängig von den Integrationsgrenzen. Aufgabe VIII}{35}
\TocE{13}{Ausdehnung der vorhergehenden Untersuchungen auf den Fall, dass mehrere, endlichen Bedingungsgleichungen unterworfene Unbekannte im Integranden vorkommen. Methode der Multiplicatoren. Aufgabe VII}{39}

\TocH{Dritter Abschnitt.}{Hinreichende Bedingungen des Extremums bei der einfachsten Aufgabe.}

\TocE{14}{Einfach unendliche Schar von Extremalenbögen, welche ein Stück der Ebene einfach bedecken. Begriff des Feldes. Differential des längs eines Bogens der Schar gebildeten Integrals \(J\)}{43}
\TocE{15}{Verallgemeinerung des Theorems von Gauss über die orthogonalen Trajectorien einer einfach unendlichen Schar geodätischer Linien}{46}
\TocE{16}{Einführung neuer Coordinaten, welche auf den Extremalen des Feldes und den von ihnen transversal geschnittenen Curven constant sind. Definition und Transformation des Ausdrucks \(F_1\). Form des Integranden, welche die Extremumseigenschaft in Evidenz setzt}{49}
\TocE{17}{Starkes und schwaches Extremum. Singularitäten, welche für die verglichenen Curven zugelassen werden. Hinreichende Bedingungen des Extremums, wenn beide Endpunkte fest oder einer von ihnen auf einer gegebenen Curve liegt. Jacobi'sche und Legendre'sche Bedingung}{54}
\TocE{18}{Beispiele. Aufgabe I, bei festen und veränderlichen Grenzen; Aufgaben III, VI, VII}{60}
\TocE{19}{Verallgemeinerte Jacobi-Hamilton'sche Methode. Jedes Integral einer gewissen partiellen Differentialgleichung definirt eine einfach unendliche Schar von Extremalen und umgekehrt; eine vollständige Lösung definirt alle Extremalen. Beispiel}{69}
\TocE{20}{Methode von Weierstrass. Das Eintreten des Extremums bei festen und einer variablen Grenze, abhängig vom Verhalten des Ausdrucks \(\mathscr{E}\)}{74}
\TocE{21}{Untersuchung und geometrische Deutung des Ausdrucks \(\mathscr{E}\); Zusammenhang seines Vorzeichens mit dem der Grösse \(F_1\). Ordentliches und ausserordentliches Verschwinden}{77}

\NFolio{K}{XI}\TocE{22}{Ordentliches Verschwinden der Grösse \(\mathscr{E}\) längs einer Curve. Ersatz der Legendre'schen durch die Weierstrass'sche Bedingung des Extremums}{80}
\TocE{23}{Aufgaben I, II, IV}{82}
\TocE{24}{Conjugirte Punkte, extremale Brennpunkte. Normalvariation. Der Normalabstand benachbarter Extremalen des Feldes als Lösung einer linearen Differentialgleichung}{89}
\TocE{25}{Enveloppe der Extremalen des Feldes in der Nähe der conjugirten und Brennpunkte. Aufhören des Extremums in diesen Punkten. Ausnahmefall}{93}
\TocE{26}{Beispiele. Aufgabe VI. Infinitesimale Transformation im Felde}{97}
\TocE{27}{Ein System regulärer Lösungen eines simultanen Systems gewöhnlicher Differentialgleichungen kann mit ähnlichen Lösungssystemen umgeben werden}{100}
\TocE{28}{Zweiter Beweis für das Aufhören des Extremums. Transformation der zweiten Variation bei einer Normalvariation}{103}
\TocE{29}{Anwendung des § 27 auf die Gleichungen der Extremalen. Ein reguläres Extremalenstück von anderen, ähnlichen umgeben}{107}
\TocE{30}{Herstellung eines Feldes, dessen Extremalen eine gegebene Curve transversal schneiden}{109}
\TocE{31}{Die Jacobi'sche Bedingung in den Formen von Weierstrass und Hesse}{112}

\TocH{Vierter Abschnitt.}{Das einfachste relative Extremum.}

\TocE{32}{Isoperimetrische Aufgaben. Nothwendige Bedingungen für das Extremum des Integrals \(J\) bei festen Endpunkten und gegebenem Werth des Integrals \(K\). Begriff der Extremalen}{117}
\TocE{33}{Nothwendige Bedingungen des Extremums bei variablen Grenzen. Begriff der transversalen Lage}{121}
\TocE{34}{Aufgaben IX, X}{123}
\TocE{35}{Zweifach unendliche Schar von Extremalenbögen; Differentialformeln für die längs derselben gebildeten Integrale \(J\), \(K\)}{127}
\TocE{36}{Begriff des Feldes. Weierstrass'sche Construction. Das Eintreten des Extremums erkennbar an dem Ausdruck \(\mathscr{E}\). Verschwinden desselben längs einer Curve. Hinreichende Bedingungen des Extremums. Das Mayer'sche Reciprocitätsgesetz}{130}
\TocE{37}{Aufgabe IX bei festen Endpunkten; Nachweis des Extremums}{136}
\TocE{38}{Bedingung für die Möglichkeit der Weierstrass'schen Construction. Aufgabe XI}{140}
\TocE{39}{Hinreichende Bedingungen des Extremums, wenn ein Endpunkt auf einer Curve beweglich ist. Aufgaben IX, XI}{144}

\NFolio{K}{XII}\TocE{40}{Conjugirte Punkte, extremale Brennpunkte. In der Nähe derselben haben die Extremalen des Feldes eine Enveloppe von besonderer Beschaffenheit. Aufhören des relativen Extremums. Aufgabe IX}{155}
\TocE{41}{Existenz eines Feldes, dessen Extremalen eine gegebene Curve transversal schneiden}{161}
\TocE{42}{Die Jacobi'sche Bedingung des relativen Extremums in den Formen von Mayer und Weierstrass}{166}

\TocH{Fünfter Abschnitt.}{Discontinuirliche Lösungen.}

\TocE{43}{Nothwendige Bedingung dafür, dass eine mit einer Ecke behaftete Curve ein absolutes Extremum von \(J\) liefere. Beispiele. Aufgabe VII}{171}
\TocE{44}{Die gesuchte Curve ist auf ein begrenztes Gebiet beschränkt, und enthält Theile der Schranke. Bedingungen bezüglich der Endpunkte dieser Theile und bezüglich ihres Inneren. Aufgaben I, II}{175}
\TocE{45}{Das relative Extremum bei einer in verschiedenartige Theile zerfallenden Curve. Satz von der Erhaltung der isoperimetrischen Constante. Aufgabe IX}{180}
\TocE{46}{Ausdehnung der Resultate des § 43 auf das relative Extremum. Aufgabe IX}{184}
\TocE{47}{Ausdehnung der Sätze des § 44 auf das relative Extremum. Aufgaben IX, X. Steiner'sche Sätze}{188}

\TocH{Sechster Abschnitt.}{Das Extremum der Integrale, welche höhere Ableitungen der Unbekannten enthalten.}

\TocE{48}{Bedingungen dafür, dass das längs irgend einer Curve genommene Integral \(J=\int F(x,x',x'',\ldots,y,y',y'',\ldots)\,dt\) bei Einführung eines neuen Parameters für \(t\) seinen Werth behält}{193}
\TocE{49}{Bildung von \(\delta J\). Nothwendige Bedingungen für das Extremum des Integrals \(J\). Extremalen. Variable Grenzen}{197}
\TocE{50}{Fälle, in denen die Gleichungen der Extremalen unmittelbare Integrationen zulassen. Beispiel aus der Dynamik. Aufgabe XII}{201}
\TocE{51}{Fälle, in denen sich die Ordnung der Differentialgleichungen der Extremalen erniedrigt. Hinreichende und nothwendige Bedingungen der Integrabilität}{205}
\TocE{52}{Die Bogenlänge \(s\) als unabhängige Variable. Bogenelemente charakterisirt durch die Ableitungen der Krümmung nach \(s\), Osculationsinvarianten. Besondere Form der Differentialgleichungen der Extremalen. \NFolio{K}{XIII}\(n\)-fach unendliche Schar von Extremalen, die an einer festen Stelle eine Berührung \((n-1)^{\mathrm{ter}}\) Ordnung haben}{208}
\TocE{53}{Differentialformeln für das längs eines Bogens der definirten Schar gebildete Integral \(J\). Feld. Das Eintreten des Extremums abhängig vom Verhalten des verallgemeinerten Ausdrucks \(\mathscr{E}\)}{212}
\TocE{54}{\(\mathscr{E}\) verschwindet längs einer Curve überall nur, wenn dieselbe Ertremale\Sic{K-1} des Feldes ist. Hinreichende Bedingungen des Extremums. Existenz des Feldes. Aufgabe XII}{216}
\TocE{55}{Relatives Extremum. Nothwendige Bedingungen; Methode des Multiplicators. Der Ausdruck \(\mathscr{E}\); Verschwinden desselben längs einer Curve. Begriff des Feldes. Hinreichende Bedingungen des Extremums. Aufgabe XIII}{220}

\TocH{Siebenter Abschnitt.}{Die allgemeinsten Probleme der Variationsrechnung bei einer einzigen unabhängigen Variablen.}

\TocE{56}{Formulirung der Aufgabe. Ein durch Differentialgleichungen charakterisirtes Grössensystem kann immer so variirt werden, dass die Incremente sämmtlicher Grössen Potenzreihen willkürlicher Constanten sind. Definition des Zeichens \(\delta\); seine Operationsregeln}{227}
\TocE{57}{Nothwendige Bedingungen des Extremums einer durch Differentialgleichungen definirten Grösse. Methode der Multiplicatoren}{235}
\TocE{58}{Beispiele. Allgemeinste isoperimetrische Aufgaben. Das Princip der kleinsten Action nach Lagrange und Helmholtz. Die rollende Kugel. Brachistochrone mit Widerstand. Function mehrerer Integrale}{243}
\TocE{59}{Begriff und Eigenschaften des Feldes in der Aufgabe des § 56}{250}
\TocE{60}{Hinreichende Bedingungen des Extremums; die Grösse \(\mathscr{E}\); Legendre'sche und Weierstrass'sche Bedingung}{254}
\TocE{61}{Abhängigkeit der allgemeinsten, den Bedingungen des Extremums genügenden Grössensysteme von den Integrationsconstanten; Existenz des Feldes. Beispiel}{259}

\TocH{Achter Abschnitt.}{Das Extremum von Doppelintegralen.}

\TocE{62}{Darstellung einer Fläche durch Parameter. Bedingungen dafür, dass ein über die Fläche hin gebildetes Doppelintegral von der Wahl der Parameter unabhängig sei}{263}
\TocE{63}{Variation eines Doppelintegrals; Umformung derselben mittelst partieller Integration}{266}

\NFolio{K}{XIV}\TocE{64}{Nothwendige Bedingungen des absoluten und relativen Extremums, wenn die Randlinie gegeben ist. Aufgaben XIV, XV}{270}
\TocE{65}{Die Randlinie ist nicht gegeben, sondern nur Bedingungen unterworfen. Multiplicatorenmethode. Beispiel aus Fourier's Wärmetheorie. Aufgaben XIV, XV}{276}
\TocE{66}{Definition und Eigenschaften dreier Grössen \(\Phi_{11}\), \(\Phi_{12}\), \(\Phi_{22}\), durch welche gewisse zweite Ableitungen des Integranden darzustellen sind. Die Form \(\psi=\Phi_{11}h^2+2\Phi_{12}hk+\Phi_{22}k^2\) bei Einführung neuer Parameter}{281}
\TocE{67}{Zweite Variation. Umformung derselben für den Fall einer Normalvariation. Das Aufhören des Extremums im Zusammenhang mit einer partiellen Differentialgleichung \(\Omega=0\). Aufgabe XIV}{284}
\TocE{68}{Umformung der zweiten Variation, durch welche das Vorzeichen evident wird. Hinreichende Bedingungen eines besonderen Extremums. Zusammenhang zwischen den Lösungen der Gleichung \(\Omega=0\) und der Existenz eines Feldes}{292}
\TocE{69}{Die Grösse \(\mathscr{E}\); ihr Vorzeichen stimmt mit dem der Form \(\psi\) überein}{300}

\NFolio{K}{XV}\HEAD{Verzeichniss der ausführlich behandelten Aufgaben.}

\TaskEntry{I.}{Kürzeste Linie in der Ebene §§ 9, 11, 18, 23, 44.}
\TaskEntry{II.}{Kleinste Rotationsfläche §§ 9, 11, 23, 44.}
\TaskEntry{III.}{Isoperimetrische Aufgabe; nur der eine Endpunkt der gesuchten Linie gegeben §§ 9, 18.}
\TaskEntry{IV.}{Grösster Rotationskörper von gegebener Oberfläche §§ 9, 23.}
\TaskEntry{V.}{Rotationskörper von grösster Anziehungskraft bei gegebener Masse § 9.}
\TaskEntry{VI.}{Fläche kleinsten Widerstandes §§ 11, 18, 26.}
\TaskEntry{VII.}{Geodätische Linie auf beliebiger Fläche §§ 11, 13, 18, 43.}
\TaskEntry{VIII.}{Brachistochrone ohne und mit Widerstand §§ 12, 58.}
\TaskEntry{IX.}{Isoperimetrische Aufgabe; beide Endpunkte der gesuchten Curve gegeben §§ 34, 37, 39, 40, 45, 46, 47.}
\TaskEntry{X.}{Curve kürzesten Umrings bei gegebenem Inhalt auf einer beliebigen Fläche §§ 34, 47.}
\TaskEntry{XI.}{Gleichgewichtsfigur eines schweren Fadens §§ 38, 39.}
\TaskEntry{XII.}{Die Curve, welche mit den Normalen ihrer Endpunkte und der Evolute eine möglichst kleine Fläche umschliesst §§ 50, 54.}
\TaskEntry{XIII.}{Gleichgewichtsfigur der elastischen Feder § 55.}
\TaskEntry{XIV.}{Fläche kleinsten Inhalts bei gegebener Begrenzung §§ 64, 65, 66, 67, 69.}
\TaskEntry{XV.}{Gestalt des Tropfens §§ 64, 65.}

\TaskEntry{}{Die allgemeinen Principien der Mechanik nebst speciellen Anwendungen §§ 19, 26, 43, 50, 58.}

\setcounter{footnote}{0}\PaperStart{2}{Begriff und Grundregeln der Variationsrechnung}
\NFolio{K}{1}\PartTitle{Erster Abschnitt.}{Begriff und Grundregeln der Variationsrechnung.}

\Sect{1}

In der Differentialrechnung sieht man die abhängigen Variablen als bestimmt an, sobald die Werthe gewisser Argumente gegeben sind; Differential ist der Zuwachs, den die Function bei kleinen Abänderungen der Argumente erfährt. Die Variationsrechnung dagegen behandelt Grössen, welche von veränderlichen functionalen Verhältnissen abhängen; der Zuwachs, den eine kleine Abänderung dieser Verhältnisse hervorruft, heisst \Example{67}Variation, und wird durch \(\delta u\) bezeichnet, wenn \(u\) die betrachtete Grösse selbst ist.

Ist z. B. \(y=\varphi(x)\) die Gleichung einer gegebenen Curve, so ist die Grösse
\[dy=\varphi(x+dx)-\varphi(x),\]
wenn \(dx\) klein ist, das Differential von \(y\). Sieht man dagegen die Curve als veränderlich an und ersetzt sie durch die von ihr nur wenig verschiedene
\[\eta=\varphi(x)+\psi(x),\]
so ist die bei festgehaltenem \(x\) gebildete Differenz
\[\eta-y=\delta y=\psi(x)\]
die Variation von \(y\), welche durch die eingetretene Abänderung des Abhängigkeitsverhältnisses der beiden Variablen verursacht wird. Bildet man ferner
\[J=\int_a^b \varphi(x)\,dx,\]
\NFolio{K}{2}so ist diese Grösse bei der ersten Auffassung von \(\varphi(x)\) allein von \(a\) und \(b\) abhängig und ihr Differential ist
\[dJ=f(b)\,db-f(a)\,da\text{\Sic{K-2}}.\]
Sieht man dagegen das durch \(\varphi\) bezeichnete functionale Verhältniss als veränderlich an, so hängt \(J\) von der Gestaltung desselben in dem ganzen Intervall von \(a\) bis \(b\) ab; erhält die Function \(\varphi(x)\) den kleinen Zuwachs \(\psi(x)\), so vermehrt sich \(J\) um die Variation
\[\delta J=\int_a^b \psi(x)\,dx=\int_a^b \delta y\,dx.\]

Für die Bezeichnung werde Folgendes festgesetzt. Punkte und Werthsysteme von verfügbaren Variablen mögen durch die Ziffern 0, 1, \ldots{} bezeichnet werden; sind \(x,t,\ldots\) irgend welche abhängige oder unabhängige Variable, so seien ihre Werthe in Punkten 0, 1, \ldots{} immer \(x_0,x_1,\ldots t_0,t_1,\ldots\) Wir benutzen sodann ein Substitutionszeichen, indem wir setzen
\[x_0=\left.x\right|^{0},\quad x_1-x_0=\left.x\right|_{0}^{1},\]
und wenn \(\Phi\) eine Function von \(x\) ist,
\[\Phi(x_1)-\Phi(x_0)=\left.\Phi(x)\right|_{x_0}^{x_1}=\left.\Phi(x)\right|_{0}^{1};\]
dabei beziehe sich das Substitutionszeichen auf alle vorhergehenden Glieder bis zum nächst vorhergehenden Substitutions- oder Gleichheitszeichen, oder, wenn kein solches Zeichen vorhergeht, auf den ganzen Ausdruck, an dessen Ende es steht, so dass z. B.
\[\begin{aligned} \left.\Phi(t)+\Psi(t)\right|^0&=\Phi(t_0)+\Psi(t_0),\\ \left.\Theta(t)\right|^1+\left.\Phi(t)+\Psi(t)\right|^0&=\Theta(t_1)+\Phi(t_0)+\Psi(t_0) \end{aligned}\]
zu setzen ist.

Wir bezeichnen ferner, wenn \(k\) eine nicht negative ganze Zahl ist, durch
\[[u,v,\ldots]_k\]
eine \Example{52}Potenzreihe der eingeklammerten Argumente, welche nur Glieder von mindestens \(k^{\mathrm{ter}}\) Dimension enthält und für alle Argumentwerthe convergirt, deren absoluter Betrag eine gewisse positive Grösse nicht übersteigt. Ist eine Function der Grössen \(u,v,\ldots\) in der Form
\[f(u,v,\ldots)=[u-a,v-b\ldots]_k\]
darstellbar, d. h. in die Taylor'sche Reihe entwickelbar, so nennen wir sie, wie üblich, \Example{55}regulär an der Stelle \((a,b,\ldots)\); eine \NFolio{K}{3}Curve nennen wir regulär in der Umgebung einer Stelle, wenn sie eine der Coordinaten als reguläre Function der anderen definirt.

Für die partiellen Differentialquotienten werden wir häufig die abgekürzte Bezeichnung
\[\frac{\partial f(u,v,\ldots)}{\partial u}=f_u\]
gebrauchen, bei welcher hinter dem Zeichen \(f_u\) die speciellen Argumentwerthe angegeben werden können, z. B.
\[\left(\frac{\partial f(u,v,\ldots)}{\partial u}\right)_{u=a,v=b,\ldots}=f_u(a,b,\ldots).\]

\Sect{2}

Es seien \(x,y\) die rechtwinkligen Coordinaten eines Punktes der Ebene, \(\mathfrak{B}\) ein Bogen, dessen Endpunkte 0 und 1 sind; längs desselben seien \(x\) und \(y\) stetige, mit stetigen ersten Ableitungen versehene Functionen einer Variablen \(t\). Die Ableitungen nach dieser mögen stets durch Accente bezeichnet werden; die Grössen \(x'\) und \(y'\) mögen auf dem Bogen \(\mathfrak{B}\) niemals zugleich verschwinden. Den Endpunkten entsprechen bei der festgesetzten Bezeichnungsweise die Argumente \(t_0,t_1\); man kann, indem man nöthigenfalls \(t\) durch \(-t\) ersetzt, annehmen, es sei
\[t_1>t_0,\]
so dass die Variable \(t\) längs des Bogens \(\mathfrak{B}\) in der Richtung von 0 nach 1 hin beständig wächst.

In dem Intervall von \(t_0\) bis \(t_1\) seien ferner \(\delta x,\delta y\) stetige, mit stetigen ersten Ableitungen versehene Functionen von \(t\); durchläuft letztere Grösse jenes Intervall, so beschreibt der Punkt \((x+\delta x,y+\delta y)\) einen Bogen \(\mathfrak{B}^0\), der die von dem Bogen \(\mathfrak{B}\) verlangten Stetigkeitseigenschaften ebenfalls besitzt und als Variation des letzteren angesehen werde. Die Punkte beider Bögen sind durch die Werthe von \(t\) einander eindeutig zugeordnet. Ist \(u\) irgend eine für einen Punkt des Bogens \(\mathfrak{B}\) gebildete Grösse, so sei \(u+\Delta u\) die für den entsprechenden, d. h. zu demselben Werthe von \(t\) gehörigen Punkt des Bogens \(\mathfrak{B}^0\) analog gebildete Grösse. Dieselbe Bezeichnung gelte, wenn \(u\) nicht von einem Punkte, sondern von dem ganzen Bogen \(\mathfrak{B}\) abhängt, z. B. die Länge desselben ist; auch dann erhalte \(u\) den Zuwachs \(\Delta u\), wenn man \(\mathfrak{B}\) durch \(\mathfrak{B}^0\) ersetzt. Sieht man \(\delta x,\delta y\) und ihre ersten \NFolio{K}{4}Ableitungen als kleine Grössen an und macht die entsprechenden Vernachlässigungen, so gehe \(\Delta u\) in \(\delta u\) über, welch letztere Grösse die Variation von \(u\) heissen möge; dass sie einen bestimmten Werth hat, muss natürlich in jedem Falle nachgewiesen werden.

Offenbar ist, da entsprechende Punkte dieselben Werthe von \(t\) ergeben,
\[\Delta t=\delta t=0.\]
Die Grössen \(x',y'\) gehen beim Uebergang von \(\mathfrak{B}\) zu \(\mathfrak{B}^0\) in
\[\frac{d(x+\delta x)}{dt},\quad \frac{d(y+\delta y)}{dt}\]
über; daraus folgt
\[\Delta x'=\delta x'=\frac{d\delta x}{dt},\quad \Delta y'=\delta y'=\frac{d\delta y}{dt}.\]
Setzen wir ferner
\[p=\frac{y'}{x'},\quad q=\frac{x'}{y'},\]
wobei jeder dieser Ausdrücke nur da betrachtet werde, wo sein Nenner nicht verschwindet, so ist
\[\Delta p=\frac{y'+\delta y'}{x'+\delta x'}-\frac{y'}{x'} =\frac{x'\delta y'-y'\delta x'}{x'^2}\,\frac{1}{1+\dfrac{\delta x'}{x'}},\]
oder, wenn man den letzten Bruch nach Potenzen von \(\delta x'\) entwickelt,
\[\Delta p=\frac{x'\delta y'-y'\delta x'}{x'^2}\{1+[\delta x']_1\}.\]
Vernachlässigt man hier die Glieder, welche \(\delta x',\ \delta y'\) in mindestens zweiter Dimension enthalten, so geht \(\Delta p\) in \(\delta p\) über und man erhält
\[\delta p=\frac{x'\delta y'-y'\delta x'}{x'^2}=\frac{1}{x'}\frac{d\delta y}{dt}-\frac{p}{x'}\frac{d\delta x}{dt}.\]
An einer Stelle, für welche \(x'\) nicht verschwindet, kann \(t\) als eindeutige Function von \(x\) angesehen und letztere Grösse als unabhängige Variable eingeführt werden; man hat also
\[\delta p=\frac{d\delta y}{dx}-p\frac{d\delta x}{dx} =\frac{dx\,d\delta y-dy\,d\delta x}{dx^2},\]
und analog, wo \(y'\) nicht verschwindet,
\[\delta q=\frac{d\delta x}{dy}-q\frac{d\delta y}{dy}.\]

\NFolio{K}{5}Allgemeiner sei \(F(x,y,x',y')\) eine Function, die in der Umgebung jedes durch ein Element des Bogens \(\mathfrak{B}\) definirten Werthsystems \((x,y,x',y')\) regulär ist. Dadurch ist nicht ausgeschlossen, dass für \(x'=y'=0\) eine Singularität auftritt, da dieses Werthsystem auf dem Bogen \(\mathfrak{B}\) nicht vorkommt. Man hat dann nach der Definition des Zeichens \(\Delta\)
\[\begin{aligned} \Delta F(x,y,x',y') &=F(x+\delta x,y+\delta y,x'+\delta x',y'+\delta y')\\ &\quad{}-F(x,y,x',y'), \end{aligned}\]
oder, da \(F\) regulär ist, in den Bezeichnungen des § 2\Sic{K-3}
\[\Delta F(x,y,x',y') =F_x\delta x+F_y\delta y+F_{x'}\delta x'+F_{y'}\delta y' +[\delta x,\delta y,\delta x',\delta y']_2.\]
Dieser Ausdruck geht in die Variation \(\delta F\) über, wenn man das letzte Glied rechts vernachlässigt, so dass man erhält
\[\delta F=F_x\delta x+F_{x'}\delta x'+F_y\delta y+F_{y'}\delta y'.\]

Endlich setze man
\[J=\int_{t_0}^{t} F(x,y,x',y')\,dt,\]
wobei man sich nach dem oben Bemerkten auf solche Integrale beschränken kann, für welche \(t-t_0\) positiv ist; dann ergiebt sich sofort:
\[\Delta J=\int_{t_0}^{t}\Delta F\,dt,\]
und da \(\Delta F\) bei den mehrfach bezeichneten Vernachlässigungen in \(\delta F\) übergeht,
\[\delta J=\int_{t_0}^{t}\delta F\,dt,\quad \Delta J=\delta J+\int_{t_0}^{t}[\delta x,\delta y,\delta x',\delta y']_2\,dt.\]

Bei der Berechnung der Ausdrücke für \(\delta p,\delta F,\delta J\) gilt daher die Operationsregel, dass man mit dem Zeichen \(\delta\) operiren kann, wie mit dem Zeichen der Differentiation nach einem von \(t\) unabhängigen Parameter; im Besonderen ist das Zeichen \(\delta\) mit dem der Differentiation und Integration nach \(t\) vertauschbar.

Das wichtigste Beispiel einer Variation der betrachteten Art liefert der Fall, dass durch die Gleichungen
\[\bar{x}=\xi(\tau,a,b,\ldots),\quad \bar{y}=\eta(\tau,a,b,\ldots) \tag{1}\]
eine Curvenschar definirt wird, welcher die Curve \(\mathfrak{B}\) angehört; letztere werde durch die speciellen Gleichungen \NFolio{K}{6}\[x=\xi(t,a_0,b_0,\ldots),\quad y=\eta(t,a_0,b_0,\ldots)\]
dargestellt, und die Functionen \(\xi(t,a,b,\ldots),\eta(t,a,b,\ldots)\) seien regulär an der Stelle \((t,a_0,b_0,\ldots)\), wenn \(t\) in dem Intervall von \(t_0\) bis \(t_1\) liegt. Als Variation des Bogens \(\mathfrak{B}\) in dem definirten Sinne kann dann die durch die Gleichungen (1) dargestellte Curve gelten, wenn \(\tau\) ein Intervall von \(\tau_2\) bis \(\tau_3\) durchläuft und die Grössen
\[\tau_2-t_0=\delta t_0,\quad \tau_3-t_1=\delta t_1,\quad a-a_0=\delta a,\ldots\]
dem absoluten Betrage nach hinreichend klein sind. Definirt man nämlich \(\tau\) als Function von \(t\) durch die Gleichung:
\[\left|\begin{array}{ccc} \tau-t & t & 1\\ \delta t_0 & t_0 & 1\\ \delta t_1 & t_1 & 1 \end{array}\right|=0,\]
so durchläuft \(\tau\) das Intervall von \(\tau_2\) bis \(\tau_3\), wenn \(t\) alle Werthe zwischen \(t_0\) und \(t_1\) annimmt; der Bogen \(\mathfrak{B}\) ist damit in umkehrbar eindeutiger Weise auf den variirten Bogen (1) oder
\[\bar{x}=x+\delta x=\xi(\tau,a_0+\delta a,\ldots),\quad \bar{y}=y+\delta y=\eta(\tau,a_0+\delta a,\ldots)\]
bezogen. Da nun \(\tau-t\) ein in Bezug auf \(\delta t_0\) und \(\delta t_1\) linearer Ausdruck ist, dessen Coëfficienten sehr einfache reguläre Functionen von \(t\) sind, so hat man
\[\delta x=\xi(\tau-t+t,a_0+\delta a,\ldots)-\xi(t,a_0,\ldots)=[\delta t_0,\delta t_1,\delta a,\ldots]_1,\]
ebenso
\[\delta y=[\delta t_0,\delta t_1,\delta a,\ldots]_1,\]
und die Coëfficienten dieser Potenzreihen sind ebenfalls zwischen \(t_0\) und \(t_1\) reguläre Functionen von \(t\). Die Grössen \(\delta x,\delta y\) haben daher die verlangten Eigenschaften, sobald \(|\delta t_0|,|\delta t_1|,|\delta a|,\ldots\) hinreichend kleine Grössen sind.

\Sect{3}

Bei weitem die wichtigsten sind diejenigen Integrale \(J\), welche allein durch die Curve \(\mathfrak{B}\) und die Integrationsrichtung längs derselben bestimmt sind, nicht aber von der speciellen Wahl des Parameters \(t\) abhängen, d. h. welche, wenn \(x\) und \(y\) längs der Curve \(\mathfrak{B}\) auch als Functionen des neuen Parameters \(s\) dargestellt werden können und die Richtungen wachsender \(s\) und \(t\) übereinstimmen, die Gleichung \NFolio{K}{7}\[\int_{t_0}^{t}F(x,y,x'\,y')\text{\Sic{K-4}}\,dt =\int_{s_0}^{s}F\left(x,y,\frac{dx}{ds},\frac{dy}{ds}\right)\,ds\]
ergeben, sobald die oberen Grenzen demselben Punkte des Bogens \(\mathfrak{B}\) zugehören. Diese Gleichung liefert differenzirt das Resultat
\[F(x,y,x',y')\,dt =F\left(x,y,\frac{dx}{ds},\frac{dy}{ds}\right)\,ds =F\left(x,y,\frac{x'}{s'},\frac{y'}{s'}\right)s'\,dt,\]
wobei \(s'\) an jeder einzelnen Stelle der Curve \(\mathfrak{B}\) einen willkürlichen positiven Werth annehmen kann. Ist also \(\alpha\) eine beliebige positive Constante, so hat man die Identität
\[F(x,y,\alpha x',\alpha y')=\alpha F(x,y,x',y') \tag{2}\]
und wenn man dieselbe nach \(x'\) und \(y'\) differenzirt,
\[\begin{aligned} F_{x'}(x,y,\alpha x',\alpha y')&=F_{x'}(x,y,x',y'),\\ F_{y'}(x,y,\alpha x',\alpha y')&=F_{y'}(x,y,x',y'). \end{aligned} \tag{3}\]
Die Gleichung (2) ist charakteristisch für die Functionen, welche in Bezug auf \(x',y'\) \Example{31}homogen von der ersten Dimension sind; ist \(x'\) von Null verschieden, so kann man
\[\alpha=\pm\frac{1}{x'}=\left|\frac{1}{x'}\right|\]
setzen und erhält dann
\[F(x,y,x',y')=x'F\left(x,y,\pm1,\pm\frac{y'}{x'}\right)\text{\Sic{K-79}}=x'f(x,y,p).\]

Das Element des Integrals \(J\) kann, da \(dt\) positiv ist, geschrieben werden
\[F(x,y,x',y')\,dt=F(x,y,dx,dy)=dx\,f(x,y,p)\]
und ist im Allgemeinen nicht durch die Grössen \(x,y,p\), sondern erst durch eins der Systeme
\[x,y,dx,dy;\quad x,y,p,dx\]
bestimmt, da \(dx=x'dt\) sowohl positiv, wie negativ sein kann; denn im Allgemeinen müssen zwei zusammenliegende, aber entgegengesetzt gerichtete \Example{43}Linienelemente unterschieden werden; die Elemente der Curve werden gewissermaassen als unendlich kleine Vectoren aufgefasst. Der Werth \(F(x,y,x',y')\) ist, wie die Gleichung (2) zeigt, durch das Linienelement selbst noch nicht bestimmt, wird es aber z. B., wenn wir die Relation
\[x'^2+y'^2=1\]
ansetzen, die durch passende Wahl des Parameters \(t\) an jeder einzelnen Stelle zu erzielen ist. Man kann dann setzen \NFolio{K}{8}\[x'=\cos\varphi,\quad y'=\sin\varphi;\]
dreht sich eine Halbgerade aus der \(+x\)-Axe heraus in solchem Sinne, dass sie nach einer Drehung um 90\(^\circ\) in die \(+y\)-Axe übergeht, so hat sie den Winkel \(\varphi\) beschrieben, wenn sie dem betrachteten Element gleichgerichtet worden ist. Die Grösse \(F(x,y,\cos\varphi,\sin\varphi)\) ist daher eine stetige Function der Lage und Richtung des betrachteten Elementes und offenbar in Bezug auf \(x,y,\varphi\) regulär, wenn \(F\) in dem das betrachtete Element darstellenden Werthsystem \((x,y,x',y')\) regulär ist.

Bei den homogenen Functionen sind nun zwei Fälle zu unterscheiden: die Gleichungen (2), (3) bleiben entweder auch für negative Werthe von \(\alpha\) gültig oder nicht. Der erste Fall tritt z. B. ein, wenn \(F\) eine rationale Function der Argumente \(x',y'\) ist; dann gilt dasselbe von \(f\) bezüglich des Arguments \(p\). Den zweiten Fall liefert z. B. die Annahme:
\[F=\sqrt{x'^2+y'^2},\]
wobei die Quadratwurzel positiv sei. Dann ist \(F\) eine im Reellen überall eindeutige Function, da die Zweideutigkeit der Wurzel erst bei analytischer Fortsetzung durch das complexe Werthgebiet zur Erscheinung kommt; \(F\) ist ferner überall regulär mit Ausnahme der Stelle
\[x'=y'=0.\]
Dagegen ist
\[f(x,y,p)=\frac{F(x,y,x',y')}{x'}=\sqrt{1+p^2}\]
keine eindeutige Function von \(p\), sondern die Quadratwurzel hat das Zeichen der Grösse \(x'\), und man hat für negative \(\alpha\) nicht die Gleichungen (2), (3), sondern
\[\begin{aligned} F(x,y,\alpha x',\alpha y')&=-\alpha F(x,y,x',y'),\\ F_{x'}(x,y,\alpha x',\alpha y')&=-F_{x'}(x,y,x',y'). \end{aligned}\]
In anderen Fällen besteht nicht diese, sondern eine complicirtere Gleichung zwischen \(F(x,y,\alpha x',\alpha y')\) und \(F(x,y,x',y')\), z. B. wenn
\[F=yx'+\sqrt{x'^2+y'^2},\]
hat man für \(\alpha<0\)
\[F(x,y,\alpha x',\alpha y')+\alpha F(x,y,x',y')=2\alpha yx'.\]

In den beiden unterschiedenen Fällen zeigt das Integral \NFolio{K}{9}\[J_{01}=\int_{t_0}^{t_1}F(x,y,x',y')\,dt\]
verschiedenes Verhalten bei Umkehrung der Integrationsrichtung. Im ersten Falle hat man
\[-F(x,y,-x',-y')=F(x,y,x',y');\]
das Differential \(dJ=Fdt\) hat also für zwei Bogenelemente, welche der Lage nach zusammenfallen, aber entgegengesetzt gerichtet sind, entgegengesetzte Werthe. Setzt man also
\[-t=s,\quad s_0=-t_0,\quad s_1=-t_1,\]
so dass \(s_0>s_1\), so hat man
\[\begin{aligned} J_{10} &=\int_{s_1}^{s_0}ds\,F\left(x,y,\frac{dx}{ds},\frac{dy}{ds}\right) =-\int_{t_1}^{t_0}dt\,F\left(x,y,\frac{dx}{ds},\frac{dy}{ds}\right)\\ &=\int_{t_0}^{t_1}dt\,F\left(x,y,\frac{dx}{ds},\frac{dy}{ds}\right)=-J_{01}. \end{aligned}\]
Im zweiten Falle braucht diese Beziehung nicht stattzufinden. Z. B. hat man für das Längenintegral
\[J_{01}=+J_{10};\quad F(x,y,x',y')\,dt=F(x,y,-x',-y')\,dt.\]
Bei anderen zu diesem Falle gehörigen Integralen \(J\) kann der Zusammenhang zwischen \(J_{01}\) und \(J_{10}\) complicirter sein. Die Unterscheidung dieser beiden Fälle ist bei den der Variationsrechnung zugänglichen \Example{21}Extremumsaufgaben sehr wichtig.

Die definirte Bedeutung des mit zwei Suffixen behafteten Zeichens \(J\) wollen wir festhalten, auch wenn zwischen anderen Punkten als 0 und 1 integrirt wird, z. B.
\[J_{23}=\int_{t_2}^{t_3}F(x,y,x',y')\,dt;\]
auch werden wir die Integrationsgrenzen oft nur durch die Zeichen der Punkte, zwischen denen integrirt wird, bezeichnen, z. B.
\[J_{23}=\int_2^3 F\,dt,\]
da numerische Werthe der Integrationsgrenzen nur in Beispielen vorkommen.

\NFolio{K}{10}\Sect{4}

Nach § 2 gilt die Formel
\[\delta J_{01}=\int_0^1 dt\left(F_x\delta x+F_y\delta y+F_{x'}\frac{d\delta x}{dt}+F_{y'}\frac{d\delta y}{dt}\right);\]
integrirt man die letzten Glieder theilweise, so ergiebt sich
\[\delta J_{01}=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+\int_0^1dt\,(P\delta x+Q\delta y), \tag{4}\]
wobei gesetzt ist
\[P=F_x-F_{x'}',\quad Q=F_y-F_{y'}'.\]
Diese Grössen enthalten \(x'',y''\); damit unter dem Integralzeichen der Formel (4) keine die Integration gefährdenden Singularitäten auftreten, setzen wir von jetzt an voraus, dass auch \(x'',y''\) längs des Bogens \(\mathfrak B\) stetige Functionen von \(t\) seien.

Differenzirt man ferner die Gleichung (2) nach \(\alpha\) und berücksichtigt die Beziehungen (3), so folgt
\[F=x'F_{x'}+y'F_{y'},\]
also, wenn man nach \(t\) differenzirt,
\[F'=x''F_{x'}+y''F_{y'}+x'F_{x'}'+y'F_{y'}'.\]
Andererseits ist offenbar
\[F'=F_xx'+F_yy'+F_{x'}x''+F_{y'}y'';\]
subtrahirt man diese Gleichung von der vorigen, so ergiebt sich die Identität
\[Px'+Qy'=0 \tag{5}\]
und man kann den obigen Ausdruck \(\delta J_{01}\) in folgende Formen setzen:
\[\begin{aligned} \delta J_{01} &=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+\int_0^1dt\,.\,Q(\delta y-p\delta x)\\ &=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+\int_0^1dt\,.\,P(\delta x-q\delta y). \end{aligned} \tag{6}\]

\textbf{Erstes Beispiel.} Die Variation der Bogenlänge zu bestimmen.

Die Länge des Bogens \(\mathfrak B\) wird durch die mit positiver Quadratwurzel gebildete Formel \NFolio{K}{11}\[J_{01}=\int_0^1dt\,\sqrt{x'^2+y'^2}.\]
gegeben; man hat daher
\[\begin{aligned} \delta J_{01} &=\int_0^1dt\,\delta\sqrt{x'^2+y'^2} =\int_0^1dt\,\frac{x'\delta x'+y'\delta y'}{\sqrt{x'^2+y'^2}}\\ &=\frac{x'\delta x+y'\delta y}{\sqrt{x'^2+y'^2}}\bigg|_0^1 -\int_0^1dt\left[\delta x\frac{d}{dt}\left(\frac{x'}{\sqrt{x'^2+y'^2}}\right)+\delta y\frac{d}{dt}\left(\frac{y'}{\sqrt{x'^2+y'^2}}\right)\right], \end{aligned}\]
\[P=\frac{d}{dt}\left(\frac{-x'}{\sqrt{x'^2+y'^2}}\right),\quad Q=\frac{d}{dt}\left(\frac{-y'}{\sqrt{x'^2+y'^2}}\right).\]

Ist nun der positive Drehungssinn derjenige, in welchem eine Halbgerade bei einer Drehung um 90\(^{\circ}\) aus der \(+x\)-Axe in die \(+y\)-Axe übergeht, und \(\theta\) der Winkel, um welchen eine Halbgerade im positiven Sinne gedreht werden muss, um aus der \(+x\)-Axe in die Bewegungsrichtung eines die Curve 01 von 0 nach 1 hin durchlaufenden Punktes zu gelangen, so hat man
\[\cos\theta=\frac{x'}{\sqrt{x'^2+y'^2}},\quad \sin\theta=\frac{y'}{\sqrt{x'^2+y'^2}};\]
mit dieser Bezeichnung kann die obige Formel geschrieben werden
\[\delta J_{01}=\delta x\cos\theta+\delta y\sin\theta\bigg|_0^1 -\int_0^1d\theta\left[\delta x\cos\left(\theta+\frac{\pi}{2}\right)+\delta y\sin\left(\theta+\frac{\pi}{2}\right)\right].\]
Der Factor von \(d\theta\), welcher \(\delta n\) heisse, ist die Componente des vom Punkte \((x,y)\) zum Punkte \((x+\delta x,y+\delta y)\) weisenden Vectors nach derjenigen Normale der Curve, welche gegen die im Sinne wachsender \(t\) gerichtete Tangente um 90\(^{\circ}\) im positiven Sinne gedreht ist; unter dem Substitutionszeichen steht die Componente jenes Vectors nach der bezeichneten Richtung der Tangente. Hat \(d\theta\) ein festes Vorzeichen, z. B. das positive, so liegt die concave Seite der Curve nach der definirten Richtung der Normale hin; hat man daher
\[\delta x\big|^0=\delta x\big|^1=\delta y\big|^0=\delta y\big|^1=0\]
und ist \(\delta n\) von festem Vorzeichen, so hat \(\delta J_{01}\) das diesem entgegengesetzte Zeichen. Letzteres ist also positiv oder negativ, \NFolio{K}{12}je nachdem \(\mathfrak B^0\) ganz auf der convexen oder auf der concaven Seite von \(\mathfrak B\) verläuft. Nur wenn \(d\theta=0\), die Curve \(\mathfrak B\) also eine Gerade ist, verschwindet \(\delta J\) stets.

\textbf{Zweites Beispiel.} Das Integral
\[J=\int y\,dx=\int_0^1yx'\,dt\]
stellt die Fläche dar, welche von der Ordinate eines den Bogen 01 durchlaufenden Punktes überstrichen wird, wenn jedes Element dieser Fläche mit dem Vorzeichen von \(y\,dx\) in Anrechnung gebracht wird. Hat man eine geschlossene Linie, längs deren die Richtung wachsender \(t\) zur inneren Normale so liegt, wie die \(+y\)-Axe zur \(+x\)-Axe, so stellt das Integral den positiv genommenen Inhalt der umschlossenen Fläche dar. Dabei ist
\[\begin{aligned} \delta J &=\int_0^1\left(x'\delta y+y\frac{d\delta x}{dt}\right)dt,\\ &=y\delta x\bigg|_0^1+\int_0^1(x'\delta y-y'\delta x)\,dt\\ &=y\delta x\bigg|_0^1+\int_0^1(dx\delta y-dy\delta x) \end{aligned}\]
oder, wenn \(ds\) das Bogenelement ist,
\[\delta J=y\delta x\bigg|_0^1+\int_0^1ds\,\delta n,\]
woran eine ähnliche Discussion wie im vorigen Beispiel geknüpft werden kann. Von den Fällen des § 3 liegt hier offenbar der erste vor.

\Sect{5}

Will man die Integrale \(J\) ohne Benutzung des Parameters \(t\) allein durch die Grössen \(x,y\) und ihre Differentiale ausdrücken, so hat man von der Gleichung
\[F(x,y,x',y')=x'f\left(x,y,\frac{y'}{x'}\right)=x'f(x,y,p)\]
als Definition der Function \(f\) auszugehen. Diese ist, wie wir \NFolio{K}{13}zeigen wollen, an irgend einer Stelle \((x,y,p_0)\) regulär, wenn dasselbe von \(F\) für die Stelle \((x,y,x'_0,y'_0)\) gilt, \(x'_0\) von Null verschieden ist und
\[p_0=\frac{y'_0}{x'_0}\]
gesetzt wird. Definirt man dann neue Variable durch die Gleichungen
\[x'=r\cos\varphi,\quad y'=r\sin\varphi,\quad x'_0=r_0\cos\varphi_0,\quad y'_0=r_0\sin\varphi_0,\]
so kann man entwickeln
\[\begin{aligned} x'-x'_0&=(r-r_0+r_0)\cos(\varphi-\varphi_0+\varphi_0)-r_0\cos\varphi_0\\ &=[r-r_0,\varphi-\varphi_0]_1, \end{aligned}\]
und erhält eben solchen Ausdruck für \(y'-y'_0\); da nun nach Voraussetzung, wenn \(x,y\) als constant angesehen werden, eine Gleichung
\[F(x,y,x',y')=[x'-x'_0,y-y'_0]_0\text{\Sic{K-5}}\]
besteht, so hat man auch
\[f(x,y,p)=\frac{F(x,y,x',y')}{x'-x'_0+x'_0}=[x'-x'_0,y'-y'_0]_0=[r-r_0,\varphi-\varphi_0]_0.\]
Diese Grösse hängt ebenso wie \(p\) von \(r\) nicht ab, es folgt also
\[f(x,y,p)=[\varphi-\varphi_0]_0.\]
Andererseits kann man, da \(p_0\) eine endliche Grösse ist, die Gleichung
\[p-p_0=\operatorname{tg}(\varphi-\varphi_0+\varphi_0)-\operatorname{tg}\varphi_0 =\frac{\varphi-\varphi_0}{\cos^2\varphi_0}+[\varphi-\varphi_0]_2\]
nach \(\varphi-\varphi_0\) auflösen, und erhält
\[\varphi-\varphi_0=[p-p_0]_1;\]
somit ergiebt sich
\[f(x,y,p)=[p-p_0]_0.\]
Da nun \(f\) von \(x,y\) ebenso wie \(F\) abhängt, so ist hiermit die Behauptung bewiesen.

Hieraus folgt, dass man an jeder Stelle des Bogens \(\mathfrak B\), in welcher \(x'\) nicht verschwindet, entwickeln kann
\[\begin{aligned}\Delta f(x,y,p)&=f_x\delta x+f_y\delta y+f_p\delta p+[\delta x,\delta y,\delta p]_2\text{\Sic{K-6}}\\ &=f_x\delta x+f_y\delta y+f_p\delta p+[\delta x,\delta y,\delta x',\delta y']_2,\end{aligned}\]
und dass
\[\delta f=f_x\delta x+f_y\delta y+f_p\delta p\]
eine bestimmte Grösse ist; wenn daher \(x'\) längs des Bogens 23 nicht verschwindet, kann man das Integral \(J\) in die Form \NFolio{K}{14}\[J_{23}=\int_2^3(fx')\,dt\]
setzen und erhält
\[\delta J_{23}=\int_2^3\delta(fx')\,dt=\int_2^3(x'\delta f+f\delta x')\,dt. \tag{7}\]
Die Operationen mit dieser und ähnlichen Formeln werden durch folgende allgemeine Bezeichnungsweise erleichtert. Sind \(u,v\) irgend welche zwischen \(t_0\) und \(t_1\) stetige und differenzirbare Functionen von \(t\), so sei die Gleichung
\[\int_0^1u\,dv=\int_{t_0}^{t_1}uv'\,dt, \tag{8}\]
die Definition ihrer linken Seite auch dann, wenn \(v\) nicht für die ganze Strecke 01 als unabhängige Variable eingeführt werden kann; die Gleichung für die \Example{51}partielle Integration wird dann
\[\int_0^1u\,dv=uv\bigg|_0^1-\int_0^1v\,du.\]
In dieser Bezeichnung gelten die Formeln
\[J=\int f\,dx,\quad \delta J=\int(dx\delta f+f\,d\delta x),\]
welch letztere die Formel (7) umfasst, auch für einen Bogen, auf welchem \(x'\) und damit \(dx\) das Vorzeichen wechselt, und versagen nur an den Stellen, für welche \(x'\) verschwindet. In diesen Ausnahmestellen ist \(f\) nicht definirt und muss die analog gebildete Function
\[\frac{F(x,y,x',y')}{y'}=\bar f\left(x,y,\frac{x'}{y'}\right)=\bar f(x,y,q)\]
herangezogen werden; für sie bestehen die Gleichungen:
\[J=\int \bar f\,dy,\quad \delta J=\int(dy\delta\bar f+\bar f\,d\delta y),\]
deren letztere nach der Definition (8) die genaue Bedeutung
\[\delta J=\int\left(y'\delta\bar f+\bar f\frac{d\delta y}{dt}\right)dt\]
hat. Die erhaltenen Ausdrücke für \(\delta J\) zeigen, dass das Zeichen \(\delta\) mit \(d\) und dem Zeichen der Integration, wenn man von der Definition (8) ausgeht, vertauschbar ist, z. B. \NFolio{K}{15}\[d\delta x=\frac{d\delta x}{dt}\cdot dt=\delta x'.\,dt=\delta(x'dt)=\delta dx.\]
Dagegen ist \(\delta\) mit dem Zeichen der Differentiation nach \(x\) im Allgemeinen nicht vertauschbar, da offenbar
\[\delta\left(\frac{dy}{dx}\right)=\delta p=\frac{d\delta y}{dx}-p\frac{d\delta x}{dx};\]
nur wenn \(\delta x\) identisch verschwindet, hat man
\[\delta\frac{dy}{dx}=\frac{d}{dx}\delta y.\]

Um nun \(f\) und \(\bar f\) in die Formeln des § 4 einzuführen, differenzire man die Identität
\[F=x'f\left(x,y,\frac{y'}{x'}\right)=y'\bar f\left(x,y,\frac{x'}{y'}\right);\]
dann ergiebt sich
\[F_x=y'\bar f_x,\quad F_y=x'f_y,\quad F_{x'}=\bar f_q=f-pf_p,\quad F_{y'}=f_p=\bar f-q\bar f_q,\]
und hieraus folgt
\[F_{x'}'=y'\frac{dF_{x'}}{dy}=y'\frac{d\bar f_q}{dy},\quad F_{y'}'=x'\frac{dF_{y'}}{dx}=x'\frac{df_p}{dx},\]
\[P=y'\left(\bar f_x-\frac{d\bar f_q}{dy}\right),\quad Q=x'\left(f_y-\frac{df_p}{dx}\right),\quad f_y-\frac{df_p}{dx}=-\left(\bar f_x-\frac{d\bar f_q}{dy}\right),\]
also nach (4), (6)
\[\begin{aligned} \delta J_{01}&=(f-pf_p)\delta x+f_p\delta y\bigg|_0^1+\int_0^1dx\left(f_y-\frac{df_p}{dx}\right)(\delta y-p\delta x)\\ &=\bar f_q\delta x+(\bar f-q\bar f_q)\delta y\bigg|_0^1+\int_0^1dy\left(\bar f_x-\frac{d\bar f_q}{dy}\right)(\delta x-q\delta y). \end{aligned}\]

Die hier auftretende Grösse
\[\delta_0y=\delta y-p\delta x\]
hat eine leicht angebbare Bedeutung. Ist nämlich \(x'\) von Null verschieden und sind die Variationen hinreichend klein, so definiren in der Umgebung der betrachteten Stelle beide Curven \(\mathfrak B\) und \(\mathfrak B^0\) die Grösse \(y\) als eindeutige Function von \(x\), welche eine stetige Ableitung besitzt, so dass man setzen kann
\[y=\varphi(x),\quad y+\delta y=\Phi(x+\delta x).\]
Vernachlässigt man alle Grössen, die gegen \(\delta x\) verschwinden, so hat man \NFolio{K}{16}\[\varphi(x+\delta x)=y+p\delta x=\Phi(x+\delta x)-\delta y+p\delta x,\]
\[\delta_0y=\delta y-p\delta x=\Phi(x+\delta x)-\varphi(x+\delta x).\]
Die Grösse \(\delta_0y\) misst also in der Richtung der \(y\)-Axe den Abstand der Curven \(\mathfrak B\) und \(\mathfrak B^0\); man nennt sie bisweilen die abgestumpfte (tronquée) Variation von \(y\). Setzt man allgemein
\[\delta_0u=\delta u-\frac{du}{dx}\delta x,\]
so findet man
\[\frac{d\delta_0u}{dx}=\frac{d\delta u}{dx}-\frac{du}{dx}\frac{d\delta x}{dx}-\frac{d^2u}{dx^2}\delta x =\delta\left(\frac{du}{dx}\right)-\frac{d^2u}{dx^2}\delta x,\]
oder
\[\delta_0\left(\frac{du}{dx}\right)=\frac{d\delta_0u}{dx}.\]
Das Zeichen \(\delta_0\) ist also mit dem der Differentiation nach \(x\) vertauschbar. Ist längs des Bogens \(\mathfrak B\) überall \(x'\) von Null verschieden, so kann man \(x=t\) setzen und die Operation \(\delta_0\) ist mit \(\delta\) identisch, da \(\delta x=\delta t=0\).

\textbf{Erstes Beispiel des § 4.} Man hat offenbar
\[J_{01}=\int_0^1dx\sqrt{1+p^2}=\int_0^1dy\sqrt{1+q^2},\quad f=\sqrt{1+p^2},\quad \bar f=\sqrt{1+q^2},\]
wobei die Quadratwurzeln das Zeichen des neben ihnen stehenden Differentials haben. Operiren wir an der ersten Formel mit dem Zeichen \(\delta\) nach der obigen Regel, so erhalten wir
\[\delta J_{01}=\int_0^1\left(d\delta x\,.\sqrt{1+p^2}+dx\delta\sqrt{1+p^2}\right)\]
\[=\int_0^1\left(d\delta x\sqrt{1+p^2}+\frac{p\delta p\,dx}{\sqrt{1+p^2}}\right).\]
Nun ist nach § 2
\[\delta p=\frac{d\delta y}{dx}-p\frac{d\delta x}{dx},\]
also
\[\delta J_{01}=\int_0^1\left(\frac{d\delta x}{\sqrt{1+p^2}}+\frac{p\,d\delta y}{\sqrt{1+p^2}}\right)\]
\NFolio{K}{17}und wenn man partiell integrirt:
\[\begin{aligned} \delta J_{01} &=\frac{\delta x}{\sqrt{1+p^2}}+\frac{\delta y\cdot p}{\sqrt{1+p^2}}\bigg|_0^1 -\int_0^1\left[\delta x\,d\left(\frac{1}{\sqrt{1+p^2}}\right)+\delta y\,d\left(\frac{p}{\sqrt{1+p^2}}\right)\right]\\ &=\frac{\delta x}{\sqrt{1+p^2}}+\frac{p\delta y}{\sqrt{1+p^2}}\bigg|_0^1 -\int_0^1(\delta y-p\delta x)\,d\left(\frac{p}{\sqrt{1+p^2}}\right), \end{aligned}\]
was natürlich mit dem in § 4 erhaltenen Resultat übereinstimmt.

\Sect{6}

Die durchgeführten allgemeinen Entwickelungen können ohne Schwierigkeit auf den Fall ausgedehnt werden, dass anstatt einer ebenen Curve eine \Example{13}einfache Mannigfaltigkeit im Gebiete beliebig vieler Variablen \(x,y,z,\ldots,w\) betrachtet wird; eine solche sei dadurch definirt, dass alle diese Grössen stetigen Functionen eines Parameters \(t\) gleichgesetzt werden, deren erste und zweite Ableitungen ebenfalls stetig sind. Der Begriff der Variation überträgt sich unmittelbar, indem man den Grössen \(x+\delta x,y+\delta y,z+\delta z,\ldots\) als Functionen von \(t\) dieselben Stetigkeitseigenschaften beilegt, wie den Grössen \(x,y,z,\ldots\) selbst, und man hat
\[\begin{aligned} &\delta F(x,y,z,\ldots,w,x',y',\ldots,w')\\ &\quad=F_x\delta x+F_{x'}\delta x'+F_y\delta y+F_{y'}\delta y'+\cdots+F_{w'}\delta w'. \end{aligned}\]
Setzt man ferner
\[P=F_x-F_{x'}',\quad Q=F_y-F_{y'}',\quad R=F_z-F_{z'}',\ldots,\]
so erhält die Formel (4) des § 4 die erweiterte Form
\[\delta J=\delta\int_0^1F\,dt\]
\[=F_{x'}\delta x+F_{y'}\delta y+\cdots+F_{w'}\delta w\bigg|_0^1+\int_0^1dt(P\delta x+Q\delta y+R\delta z+\cdots)\]
und es gilt die genaue Gleichung
\[\Delta J=\delta J+\int_0^1dt\,[\delta x,\delta x',\delta y,\delta y',\ldots,\delta w']_2,\]
wenn \(\Delta\) den Zuwachs beim Uebergange von der einfachen Mannigfaltigkeit \((x,y,z,\ldots)\) zu der variirten \((x+\delta x,y+\delta y,\ldots,w+\delta w)\) bedeutet.

\NFolio{K}{18}Der wichtigste Fall ist auch hier der, dass man setzen kann
\[F(x,y,\ldots,w,x',y',\ldots,w')\,dt=f(x,y,\ldots,w,\eta,\zeta,\ldots,\omega)\,dx,\]
wobei \(x'\) von Null verschieden und
\[\eta=\frac{dy}{dx}=\frac{y'}{x'},\quad \zeta=\frac{dz}{dx}=\frac{z'}{x'},\ldots,\quad \omega=\frac{dw}{dx}=\frac{w'}{x'}\]
gesetzt sei. Man erhält dann genau wie in § 5
\[Px'+Qy'+\cdots=0,\]
\[F_{x'}=f-\eta f_\eta-\zeta f_\zeta-\cdots-\omega f_\omega, \quad F_{y'}=f_\eta,\quad F_{z'}=f_\zeta,\ldots\]
\[\delta J=F_{x'}\delta x+F_{y'}\delta y+\cdots\bigg|_0^1+\int_0^1dx\text{\Sic{K-7}}\{Q(\delta y-\eta\delta x)+R(\delta z-\zeta\delta x)+\cdots\};\]
führt man noch die Bezeichnungen
\[\delta_0y=\delta y-\eta\delta x,\quad \delta_0z=\delta z-\zeta\delta x,\ldots,\quad \delta_0w=\delta w-\omega\delta x\]
ein, so kann die letzte Gleichung geschrieben werden
\[\delta J=f\delta x+f_\eta\delta_0y+f_\zeta\delta_0z+\cdots\bigg|_0^1 +\int_0^1(Q\delta_0y+R\delta_0z+\cdots)\,dx\text{\Sic{K-8}}.\]

\textbf{Drittes Beispiel.} Es sei die Variation des einen Parameter \(c\) enthaltenden Integrals
\[J=\int_0^1F(x,y,x',y',c)\,dt\]
zu bilden, indem man \(c\) durch \(c+\delta c\) ersetzt. Man kann \(c\) als Function von \(t\) ansehen, für welche
\[F_{c'}=0,\quad c'=\frac{d\delta c}{dt}=0;\]
wendet man die obige Formel an, indem man \(z=c\) setzt, so erhält man
\[\delta J=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+\int_0^1dt\,(P\delta x+Q\delta y)+\delta c\int_0^1F_c\,dt.\]

\textbf{Viertes Beispiel.} Die Bogenlänge einer Raumcurve 01 hat den Ausdruck
\[J=\int_0^1dt\sqrt{x'^2+y'^2+z'^2}=\int_0^1\sqrt{dx^2+dy^2+dz^2},\]
\NFolio{K}{19}in welchem die Quadratwurzel positiv zu nehmen ist. Operirt man mit dem Zeichen \(\delta\) wie mit einem Differentialzeichen und setzt
\[\sqrt{dx^2+dy^2+dz^2}=ds,\]
so ergiebt sich
\[\delta J=\int_0^1\left(\frac{dx}{ds}d\delta x+\frac{dy}{ds}d\delta y+\frac{dz}{ds}d\delta z\right)\]
\[=\frac{dx}{ds}\delta x+\frac{dy}{ds}\delta y+\frac{dz}{ds}\delta z\bigg|_0^1 -\int_0^1\left[\delta x\,d\left(\frac{dx}{ds}\right)+\delta y\,d\left(\frac{dy}{ds}\right)+\delta z\,d\left(\frac{dz}{ds}\right)\right].\]
Nun ist die positive Grösse
\[d\theta=\sqrt{\left(d\frac{dx}{ds}\right)^2+\left(d\frac{dy}{ds}\right)^2+\left(d\frac{dz}{ds}\right)^2}\]
der Contingenzwinkel und
\[\frac{1}{d\theta}d\left(\frac{dx}{ds}\right),\quad \frac{1}{d\theta}d\left(\frac{dy}{ds}\right),\quad \frac{1}{d\theta}d\left(\frac{dz}{ds}\right)\]
sind die Richtungscosinus der Hauptnormale in der Richtung nach dem Krümmungscentrum hin; ist also \(\delta n\) die nach dieser Richtung genommene Componente des vom Punkte \((x,y,z)\) zum Punkte \((x+\delta x,y+\delta y,z+\delta z)\) weisenden Vectors, so folgt
\[\delta J=\frac{dx}{ds}\delta x+\cdots\bigg|_0^1-\int_0^1d\theta\,\delta n.\]
Haben daher die ursprüngliche und die variirte Curve dieselben Endpunkte, und \(\delta n\) ein festes Vorzeichen, so hat \(\delta J\) das diesem entgegengesetzte Vorzeichen. Nur wenn überall \(d\theta=0\), d. h. die Curve gerade ist, kann \(\delta J\) nicht auf diese Weise verschiedene Vorzeichen erhalten.

\setcounter{footnote}{0}\PaperStart{3}{Die einfachste der Variationsrechnung zugängliche Extremumsaufgabe}
\NFolio{K}{20}\PartTitle{Zweiter Abschnitt.}{Die einfachste der Variationsrechnung zugängliche Extremumsaufgabe.}

\Sect{7}

Wie die Aufgabe, den grössten oder kleinsten Werth einer gegebenen Function zu finden, einen starken Antrieb zur Ausbildung der Differentialrechnung gegeben hat, so verdankt die Variationsrechnung einer analogen Aufgabe des Maximums oder Minimums, des Extremums, wie wir sagen wollen, ihre Entstehung. Eine Grösse, deren Werth durch einen verfügbaren functionalen Zusammenhang (§ 1) bestimmt wird, z. B. ein Integral \(J\) von der betrachteten Form, sei durch passende Wahl jenes Zusammenhanges, also der Curve \(\mathfrak{B}\) oder ihrer Verallgemeinerung in einer höheren Mannigfaltigkeit, zu einem Extremum zu machen, in dem Sinne, dass sie, mit der Curve \(\mathfrak{B}\) gebildet, stets einen grösseren oder stets einen kleineren Werth erhält, als wenn man die Curve \(\mathfrak{B}\) durch eine benachbarte \(\mathfrak{B}^0\) ersetzt. Dabei können der gesuchten Curve Beschränkungen verschiedener Art auferlegt sein. Im Falle des Maximums muss bei der eingeführten Bezeichnung stets die Ungleichung
\[J>J+\Delta J,\quad \Delta J<0\]
bestehen, während das Minimum erfordert, dass \(\Delta J\) stets positiv sei. Der Dienst, den die Variationsrechnung leistet, beruht zunächst darauf, dass man aus dem Vorzeichen der Grösse \(\delta J\) auf das der Grösse \(\Delta J\) schliessen kann, sobald die Curven \(\mathfrak{B}\) und \(\mathfrak{B}^0\) hinreichend wenig von einander abweichen; ist \(\delta J\) von Null verschieden, so wird sich zeigen, dass im Allgemeinen \(\Delta J\) sowohl positiv wie negativ werden kann, ein Extremum also ausgeschlossen ist; man erhält so die Gleichung
\[\delta J=0\]
\NFolio{K}{21}als nothwendige Bedingung des Extremums, ganz ähnlich, wie bei den Extremumsaufgaben der Differentialrechnung das Differential der untersuchten Function gleich Null gesetzt wird.

Auf den Zusammenhang zwischen den Vorzeichen von \(\delta J\) und \(\Delta J\) führt folgende allgemeine Bemerkung. Eine reelle Potenzreihe irgend welcher Argumente \(\varepsilon_1,\varepsilon_2,\ldots\), welche diese auch in linearen Gliedern enthält und zugleich mit allen Argumenten verschwindet, kann positiv und negativ werden, wenn die absoluten Beträge der Grössen \(\varepsilon\) unterhalb einer beliebig kleinen positiven Constante verbleiben. Lässt man nämlich alle Argumente bis auf eins, welches linear vorkommt, verschwinden, und ist z. B. \(\varepsilon_1\) das nicht verschwindende Argument, so reducirt sich die Potenzreihe auf die Form
\[a\varepsilon_1+[\varepsilon_1]_2=\varepsilon_1(a+[\varepsilon_1]_1),\]
wobei \(a\) von Null verschieden ist. Die Klammer auf der rechten Seite hat, da \([\varepsilon_1]_1\) mit \(\varepsilon_1\) zugleich unendlich abnimmt, das Vorzeichen der Grösse \(a\), sobald \(|\varepsilon_1|\) hinreichend klein geworden ist; alsdann hat die ganze rechte Seite das Vorzeichen von \(a\varepsilon_1\), kann also sowohl positiv wie negativ werden.

Sind ferner die Grössen \(\varepsilon\), deren Anzahl \(m\) sei, den \(n\) Gleichungen
\[\begin{gathered} 0=a_{\mathfrak{a} 1}\varepsilon_1+a_{\mathfrak{a} 2}\varepsilon_2+\cdots+a_{\mathfrak{a} m}\varepsilon_m+[\varepsilon_1,\varepsilon_2,\ldots]_2\\ (\mathfrak{a}=1,2,\ldots,n) \end{gathered} \tag{9}\]
unterworfen, wobei \(m>n\) und eine aus dem Schema der \(mn\) Grössen \(a\) gebildete Determinante, z. B.
\[\sum \pm a_{11}a_{22}\cdots a_{nn}\]
von Null verschieden sei, so kann eine Potenzreihe
\[\mathfrak{P}=b_1\varepsilon_1+b_2\varepsilon_2+\cdots+b_m\varepsilon_m+[\varepsilon_1,\varepsilon_2,\ldots]_2,\]
durch die Grössen \(\varepsilon_{n+1},\varepsilon_{n+2},\ldots,\varepsilon_m\) allein ausgedrückt werden, und die linearen Glieder sind dieselben, wie wenn die Glieder zweiter und höherer Dimension nicht vorhanden wären. Die linearen Glieder der umgeformten Reihe \(\mathfrak{P}\) verschwinden also dann und nur dann, wenn aus den Gleichungen
\[a_{\mathfrak{a}1}u_1+a_{\mathfrak{a}2}u_2+\cdots+a_{\mathfrak{a} m}u_m=0\]
immer die Gleichung
\[b_1u_1+b_2u_2+\cdots+b_mu_m=0\]
\NFolio{K}{22}folgt, d. h. wenn alle Determinanten \((n+1)^{\rm ter}\) Ordnung der Matrix
\[\begin{matrix} a_{\mathfrak{a}1} & a_{\mathfrak{a}2},\ldots, a_{\mathfrak{a} m}\\ b_1 & b_2,\ldots, b_m \end{matrix}\]
verschwinden. Nur in diesem Falle kann \(\mathfrak{P}\), nach dem soeben erhaltenen Resultate, ein festes Vorzeichen haben für alle Grössen \(\varepsilon\), die den Bedingungen (9) unterworfen sind und dem absoluten Betrage nach unter einer gewissen positiven Constante liegen. Im Falle \(m=2\), \(n=1\) z. B. kann \(\mathfrak{P}\) immer dann für beliebig kleine Werthe von \(|\varepsilon_1|\) und \(|\varepsilon_2|\) sowohl positiv wie negativ werden, wenn nicht die Gleichung
\[\begin{vmatrix} a_{11} & a_{12}\\ b_1 & b_2 \end{vmatrix}=0\]
besteht.

\Sect{8}

Es sei zunächst die Aufgabe gestellt, eine ebene Curve 01 zwischen den gegebenen Punkten 0 und 1 so zu ziehen, dass das längs derselben gebildete Integral
\[J=\int_0^1 f(x,y,p)\,dx=\int_0^1 F(x,y,x',y')\,dt,\]
in welchem \(f\) eine gegebene Function ist, ein Extremum werde. Wir nähern uns der Lösung dieser Aufgabe schrittweise, indem wir zunächst fragen: welche Eigenschaften muss eine Curve 01 von den für den Bogen \(\mathfrak{B}\) in §§ 2 und 4 vorausgesetzten Stetigkeitseigenschaften haben, damit das bezeichnete Extremum möglich sei? Wir vergleichen die Curve 01 mit einer zwischen denselben Endpunkten verlaufenden Curve \(\mathfrak{B}^0\) von denselben Stetigkeitseigenschaften, welche von dem Punkte \((x+\delta x,y+\delta y)\) durchlaufen wird und dem Integral \(\int f(x,y,p)\,dx\) den Werth \(J+\Delta J\) giebt; dann ist nach § 2
\[\Delta J=\delta J+\int_0^1 dt\,[\delta x,\delta y,\delta x',\delta y']_2. \tag{10}\]
Betrachten wir nun noch, wenn \(\varepsilon\) eine beliebig kleine Constante bedeutet, die Curve, welche vom Punkte \((x+\varepsilon\delta x,y+\varepsilon\delta y)\) durchlaufen wird, und dem betrachteten Integral den Werth \(J+\Delta_\varepsilon J\) gebe, so kann auch diese Curve für \(\mathfrak{B}^0\) genommen \NFolio{K}{23}werden, und man hat
\[\Delta_\varepsilon J=\varepsilon\delta J+[\varepsilon]_2.\]
Ist also \(\delta J\) von Null verschieden, so kann diese Grösse für beliebig kleine Werthe von \(|\varepsilon|\) nach § 7 sowohl positiv wie negativ werden, es giebt dann der Curve 01 beliebig nahe liegende Curven mit denselben Stetigkeitseigenschaften und Endpunkten, welche das Integral \(J\) sowohl grösser wie auch kleiner machen, als die ursprüngliche Curve 01. Als nothwendige Bedingung des Extremums ergiebt sich also
\[\delta J=0, \tag{11}\]
wobei \(\delta x,\delta y,\delta x',\delta y'\) nur innerhalb solcher Grenzen zu liegen brauchen, dass die Potenzreihe in der Formel (10) convergirt. Angewandt auf das erste Beispiel des § 4, lehrt dieses Resultat, dass die kürzeste Linie zwischen zwei Punkten, wenn sie die Eigenschaften des Bogens \(\mathfrak{B}\) haben soll, keine andere als die Gerade sein kann.

Allgemein sei nun 23 eine Strecke des Bogens \(\mathfrak{B}\) und es sei längs dieser Strecke
\[\delta x=0,\quad \delta y=\varepsilon(t-t_2)^3(t_3-t)^3,\]
ausserhalb derselben aber überall
\[\delta x=\delta y=0.\]
Dann sind \(\delta x\) und \(\delta y\) längs des ganzen Intervalls von \(t_0\) bis \(t_1\) nebst ihren Ableitungen bis zur zweiten Ordnung stetig; der variirte Bogen \(\mathfrak{B}^0\) hat also die Stetigkeitseigenschaften von \(\mathfrak{B}\). Ist ferner \(\varepsilon\) eine hinreichend kleine Constante, so ist die Formel (10) anwendbar; da nach § 4
\[\delta J_{23}=F_{x'}\delta x+F_{y'}\delta y\bigg|_2^3+\int_2^3 dt\,Q\delta y,\]
also, da \(\delta x\) und \(\delta y\) an den Stellen 2, 3 verschwinden,
\[\delta J_{23}=\int_2^3 dt\,Q\delta y=\varepsilon\int_2^3 dt\cdot Q(t-t_2)^3(t_3-t)^3\]
gesetzt werden kann, und offenbar die Gleichung
\[\delta J=\delta J_{01}=\delta J_{23}\]
besteht, so ergiebt die Gleichung (11)
\[\int_2^3 dt\cdot Q(t-t_2)^3(t_3-t)^3=0. \tag{12}\]
\NFolio{K}{24}Nun ist \(Q=F_y-F_{y'}'\) bei den eingeführten Voraussetzungen eine stetige Function von \(t\) längs des Bogens 01; wenn also \(Q\) nicht überall verschwindet, so kann das Intervall 23 so gewählt werden, dass in seinem Inneren die Grösse \(Q\) stets ein festes Vorzeichen besitzt und nicht verschwindet. Dann ist aber die linke Seite der Gleichung (12) sicher von Null verschieden, da \(t-t_2\) und \(t_3-t\) im Inneren des bezeichneten Intervalls positiv sind. Die Gleichung (12) ergiebt also, dass
\[Q=0;\]
ebenso folgt aus einer analogen Entwickelung die Gleichung
\[P=0,\]
welche sich aus der vorigen vermöge der Identität (5) des § 4 ergiebt, wenn \(x'\) von Null verschieden ist. Gilt dies auch von \(y'\), so kann man nach § 5 beide Gleichungen durch die von \(t\) freien, mit einander gleichwerthigen Differentialgleichungen
\[f_y-\frac{df_p}{dx}=0,\quad \bar f_x-\frac{d\bar f_q}{dy}=0\]
ersetzen, welche im Allgemeinen von der zweiten Ordnung sind.

Eine den Gleichungen \(P=Q=0\) genügende ebene Curve nennen wir eine \emph{\Example{19}Extremale} des Integrals \(J\); es ist dann bewiesen, dass ein Bogen 01 mit den Eigenschaften der Curve \(\mathfrak{B}\) das Integral \(J\) nur dann zu einem Extremum machen kann im Vergleich zu allen hinreichend nahe liegenden Curven von denselben Endpunkten und Stetigkeitseigenschaften, wenn 01 ein Stück einer Extremale ist. Die Eigenschaft einer Curve, Extremale zu sein, ist, wie die in § 5 für \(P\) und \(Q\) gegebenen Ausdrücke lehren, von der Wahl des Parameters \(t\) unabhängig.

Ein \Example{16}erstes Integral der erhaltenen Differentialgleichung kann in zwei Fällen sofort angegeben werden. Ist \(f\) von \(y\) frei, so hat man
\[\frac{df_p}{dx}=0,\quad f_p=\mathrm{const.};\]
ist \(f\), mithin auch \(F\) von \(x\) frei, so hat man
\[F_{x'}'=0,\quad F_{x'}=f-pf_p=\mathrm{const.}\]

Diese Integrale werden in den meisten der bis jetzt untersuchten Beispiele benutzt; sie führen, da sie ausser dem Differentialquotienten nur eine der Grössen \(x,y\) enthalten, vermittelst einer Quadratur zur allgemeinen endlichen Gleichung der Extremalen.

\NFolio{K}{25}Die \Example{34}Integrationsconstanten sollen fortan immer durch \(a,b,c,\ldots\) bezeichnet werden.

\Sect{9}

\textbf{Aufgabe I.} In der Ebene die kürzeste Linie zwischen zwei gegebenen Punkten zu finden.

Man hat
\[J=\int \sqrt{x'^2+y'^2}\,dt;\]
da \(F\) von \(x\) und \(y\) frei ist, hat man die ersten Integrale
\[F_{x'}=\frac{x'}{\sqrt{x'^2+y'^2}}=\mathrm{const.},\quad F_{y'}=\mathrm{const.},\]
also \(p=\mathrm{const.}\); die Extremalen sind Gerade.

\textbf{Aufgabe II.} Zwischen zwei gegebenen Punkten in der Ebene eine Curve zu ziehen, welche, um eine gegebene Axe gedreht, die kleinste \Example{57}Rotationsfläche erzeugt.

Die Rotationsaxe sei die \(x\)-Axe; ist \(ds\) ein \Example{6}Bogenelement der gesuchten Linie, so erzeugt dasselbe ein von zwei Kreisen begrenztes Element der Rotationsfläche, dessen Oberfläche \(2\pi y\,ds\) ist. Man hat also das Integral
\[J=\int y\,ds=\int y\sqrt{1+p^2}\,dx=\int y\sqrt{x'^2+y'^2}\,dt\]
zu einem Minimum zu machen. Der \Example{33}Integrand ist von \(x\) frei; für die Extremalen gilt somit die erste Integralgleichung
\[f-pf_p=\mathrm{const.},\quad y\sqrt{1+p^2}-\frac{yp^2}{\sqrt{1+p^2}}=a,\]
oder
\[\frac{dy}{dx}=p=\sqrt{\left(\frac{y}{a}\right)^2-1},\]
\[\frac{dx}{a}=\frac{d\left(\frac{y}{a}\right)}{\sqrt{\left(\frac{y}{a}\right)^2-1}}=d\lg\left\{\frac{y}{a}+\sqrt{\left(\frac{y}{a}\right)^2-1}\right\},\]
wobei die Quadratwurzel das Vorzeichen von \(p\) hat; hieraus folgt:
\[e^{\frac{x-b}{a}}=\frac{y}{a}+\sqrt{\left(\frac{y}{a}\right)^2-1}.\]
\NFolio{K}{26}Geht man zum reciproken Werth beider Seiten dieser Gleichung über, so erhält man
\[e^{-\frac{x-b}{a}}=\frac{y}{a}-\sqrt{\left(\frac{y}{a}\right)^2-1},\quad y=\frac{a}{2}\left(e^{\frac{x-b}{a}}+e^{-\frac{x-b}{a}}\right).\]
Die Extremalen sind also \Example{39}Kettenlinien mit der \(x\)-Axe als Basis.

\textbf{Aufgabe III.} Eine Curve von gegebener Länge zu ziehen, welche von einem gegebenen Punkte 0 ausgeht, auf einer festen, durch diesen gehenden Geraden endigt, ohne dass die Lage des Endpunktes vorgeschrieben wäre, und welche mit der Geraden einen möglichst grossen Flächenraum einschliesst.

Es seien für den Augenblick \(u,y\) rechtwinkelige Coordinaten, \(x\) sei die von 0 aus gemessene Länge der gesuchten Curve, \(y=0\) die feste Gerade, \(l\) die vorgeschriebene Bogenlänge. Sind \(x,y\) rechtwinkelige Coordinaten in einer zweiten Ebene, so entspricht einem Bogen \(\mathfrak{B}\) in der ersten Ebene ein ebensolcher \(\mathfrak{B}'\) in der zweiten Ebene. Letzterer ist so zu wählen, dass das Integral
\[J=\int y\,du\]
ein Extremum wird. Nun ist offenbar
\[\left(\frac{du}{dx}\right)^2=1-\left(\frac{dy}{dx}\right)^2=1-p^2, \tag{13}\]
man kann also setzen
\[J=\int y\sqrt{1-p^2}\,dx.\]
Von \(\mathfrak{B}'\) sind in der zweiten Ebene die Endpunkte gegeben; denn dem Punkte 0 entspricht das Werthsystem \(x=0,y=0\); dem Endpunkte des Bogens \(\mathfrak{B}\) das System \(x=l,y=0\); in der zweiten Ebene hat man also eine Extremumsaufgabe der bisher betrachteten Art zu lösen.

Der Integrand von \(J\) in der neuen Form ist nun von \(x\) frei; man hat also das erste Integral
\[F_{x'}=f-pf_p=\mathrm{const.},\]
und, da
\[f=y\sqrt{1-p^2},\quad F=y\sqrt{x'^2-y'^2},\]
ergiebt sich
\[\frac{yx'}{\sqrt{x'^2-y'^2}}=\frac{y}{\sqrt{1-p^2}}=a.\]
Hieraus schliesst man leicht \NFolio{K}{27}\[dx=\frac{a\,dy}{\sqrt{a^2-y^2}},\quad y=a\sin\frac{x+b}{a};\]
d. h. in der zweiten Ebene sind die Extremalen Sinuslinien. Weiter ergiebt die Gleichung (13)
\[\left(\frac{du}{dx}\right)^2=\sin^2\frac{x+b}{a},\quad u-c=\pm a\cos\frac{x+b}{a},\]
\[y^2+(u-c)^2=a^2.\]
In der ersten Ebene erhält man somit als Curven \(\mathfrak{B}\), welche möglicherweise das gesuchte Extremum liefern, die Halbkreise, deren Mittelpunkte auf der festen Geraden \(y=0\) liegen.

\textbf{Aufgabe IV.} Einen Rotationskörper von gegebener Oberfläche und grösstmöglichem Volumen zu construiren, dessen Oberfläche der Rotationsaxe genau zweimal begegnet.

Sind \(u,y\) rechtwinkelige Coordinaten in der Meridianebene, \(y=0\) die Rotationsaxe, so hat man auf dieser die Punkte 0, 1 so zu bestimmen, dass das Integral
\[\int_0^1 y\sqrt{dy^2+du^2}\]
einen vorgeschriebenen Werth \(\omega\) hat, und
\[J=\int_0^1 y^2\,du\]
ein Extremum wird. Wir setzen
\[x=\int_0 y\sqrt{1+\left(\frac{dy}{du}\right)^2}\,du,\]
indem bis zu einem veränderlichen Punkte des Bogens 01 integrirt wird; dann hat man
\[\begin{gathered} dx^2=y^2(du^2+dy^2),\quad du=\sqrt{-dy^2+\left(\frac{dx}{y}\right)^2},\\ J=\int y^2\sqrt{\frac{1}{y^2}-p^2}\,dx, \quad p=\frac{dy}{dx}. \end{gathered} \tag{14}\]
Deutet man wieder \(x\) und \(y\) als rechtwinkelige Coordinaten in einer zweiten Ebene, so entsprechen den Punkten 0 und 1 der ersten die Punkte \NFolio{K}{28}\[x=y=0,\quad x=\omega,\ y=0,\]
welche gegeben sind. In der zweiten Ebene ist also zwischen gegebenen Punkten die Curve zu finden, welche das transformirte Integral \(J\) zu einem Extremum macht. Da der Integrand von \(x\) frei ist, findet man sofort die Integralgleichung
\[y\sqrt{1-p^2y^2}+\frac{y^3p^2}{\sqrt{1-p^2y^2}}=a=\frac{y}{\sqrt{1-y^2p^2}},\]
\[-\frac{dx}{a^2}=\frac{-\dfrac{y}{a}\,d\left(\dfrac{y}{a}\right)}{\sqrt{1-\left(\dfrac{y}{a}\right)^2}},\quad b-\frac{x}{a^2}=\sqrt{1-\left(\frac{y}{a}\right)^2}.\]
Die Extremalen in der zweiten Ebene sind also gewisse, leicht zu charakterisirende Ellipsen. Für diejenigen, welche durch den Punkt \(x=y=0\) gehen, erhält man \(b^2=1\). Da nun offenbar
\[-2\left(b-\frac{x}{a^2}\right)\frac{dx}{a^2}=-\frac{2y\,dy}{a^2}\]
und \(y\) im Punkte \(x=y=0\) mit \(x\) wächst, so folgt \(b=+1\). Nach (14) hat man ferner
\[\frac{y^2dy^2}{1-\left(\frac{y}{a}\right)^2}=y^2(du^2+dy^2),\quad \frac{y\,dy}{\sqrt{1-\left(\frac{y}{a}\right)^2}}=a\,du,\]
\[\sqrt{1-\left(\frac{y}{a}\right)^2}=\frac{u}{a}+b\text{\Sic{K-80}}.\]
Diese Gleichung stellt einen Kreis dar, dessen Centrum auf der Rotationsaxe liegt. Der gesuchte Körper kann daher, wenn er überhaupt existirt, und sein Meridian die Eigenschaften des Bogens \(\mathfrak{B}\) hat, nur die Kugel sein.

\textbf{Aufgabe V.} Aus einem gegebenen Quantum homogener, nach dem Newton'schen Gesetze anziehender Materie einen Rotationskörper zu bilden, der auf einen Punkt, in welchem seine Oberfläche und Axe sich schneiden, eine möglichst grosse \Example{3}Anziehung ausübt.

Sind \(\theta,\varphi\) auf der Erdkugel der angulare Abstand vom Nordpol und die geographische Länge, so ist das Oberflächenelement einer mit der Erde concentrischen Kugel vom Radius \(r\) bekanntlich
\[r^2\sin\theta\,d\theta\,d\varphi,\]
\NFolio{K}{29}das Volumenelement
\[r^2dr\sin\theta\,d\theta\,d\varphi;\]
das Volumen eines unendlich dünnen Kegels mit der Spitze \(r=0\) ist also \(\frac13 r^3\sin\theta\,d\theta\,d\varphi\). Lässt man daher \(\theta\) constant und integrirt nach \(\varphi\) von 0 bis \(2\pi\), so erhält man \(\frac23\pi r^3\sin\theta\,d\theta\) als Volumen des von zwei coaxialen benachbarten Kegeln \(\theta=\mathrm{const.}\) begrenzten Raumes \(v\). Die Newton'sche Anziehung des Volumenelementes auf den Punkt \(r=0\) ist, wenn die Dichtigkeit Eins ist, \(dr\sin\theta\,d\theta\,d\varphi\), ihre Componente nach der Axe \(\theta=0\) also \(dr\sin\theta\cos\theta\,d\theta\,d\varphi\). Die nach eben dieser Richtung genommene Componente der Anziehung des Raumes \(v\) ist daher
\[\int_{\varphi=0}^{2\pi}\int_{r=0}^{r}dr\sin\theta\cos\theta\,d\theta\,d\varphi=2\pi r\sin\theta\cos\theta\,d\theta.\]

Nun gehe der Meridian der gesuchten Rotationsfläche im Punkte \(r=0\) von der Axe \(\theta=0\) aus, und \(r=0\) sei auch der Punkt, in welchem wir die Anziehung möglichst gross zu machen suchen. Durchläuft ein Punkt den Meridian von seinem zweiten Schnittpunkte mit der Axe bis zum Punkte \(r=0\) hin, so gehe \(\theta\) von 0 bis \(\theta_0\). Dann ist das längs des Meridians gebildete Integral
\[J=\int_0^{\theta_0} r\sin\theta\cos\theta\,d\theta\]
zu einem Extremum zu machen, während der Werth
\[\int_0^{\theta_0} r^3\sin\theta\,d\theta=\omega\]
gegeben ist. Um diese Aufgabe auf den unseren Methoden zugänglichen Typus zu bringen, setzen wir
\[\int_0^\theta r^3\sin\theta\,d\theta=y, \quad \cos\theta=x, \quad \cos\theta_0=x_0,\]
dann hat man
\[J=-\int_1^{x_0}\sqrt[3]{-\frac{dy}{dx}}\cdot x\,dx,\]
und in der \(xy\)-Ebene wird eine Curve gesucht, deren Endpunkte, den Werthen \(\theta=0\) und \(\theta=\theta_0\) entsprechend, die Coordinaten
\[x=0,\ y=0\text{\Sic{K-9}},\quad x=x_0,\ y=\omega\]
\NFolio{K}{30}haben, also gegeben sind, wenn über \(\theta_0\) eine bestimmte Verfügung getroffen wird.

Als Extremalen dieser Aufgabe
\[\delta\int \sqrt[3]{p}\,x\,dx=0\]
erhält man ohne Weiteres die Curven
\[y=ax^{\frac52}+b,\quad \frac{dy}{dx}=\frac52 ax^{\frac32};\]
aus der letzten Gleichung ergiebt sich
\[r=-\sqrt[3]{\frac{dy}{dx}}=-\sqrt[3]{\frac52 a}\,x^{\frac12}=-\sqrt[3]{\frac52a}\sqrt{\cos\theta},\]
womit der Meridian der gesuchten Rotationsfläche, welcher den Extremalen der \(xy\)-Ebene entspricht, in Polarcoordinaten ausgedrückt ist.

\Sect{10}

Allgemeiner als die bisher behandelte ist die Aufgabe, unter allen ebenen Curven 01, deren Endpunktscoordinaten den Gleichungen
\[g_{\mathfrak{a}}(x_0,y_0,x_1,y_1)=0 \tag{15}\]
unterworfen sind, diejenige zu finden, welche das Integral \(J\) zu einem Extremum macht. Die Zahl dieser Gleichungen wird, wenn wir nicht auf die frühere Aufgabe zurückkommen wollen, nicht grösser als drei sein dürfen; der wichtigste Specialfall ist der, dass \(x_0\) und \(y_0\) gegeben sind, zwischen \(x_1\) und \(y_1\) aber eine gegebene Gleichung besteht. Geometrisch gesprochen, liegt dann die Aufgabe vor, von einem gegebenen Punkte nach einer gegebenen Curve hin die Curve zu ziehen, welche einen extremen Werth von \(J\) ergiebt.

Zunächst muss man \(J\) auch im Falle der allgemeinsten Gleichungen (15) durch die Curve 01 zu einem Extremum machen im Vergleich zu den benachbarten Curven, welche dieselben Endpunkte haben; denn hält man diese, deren Coordinaten den Gleichungen (15) genügen, fest, so bleiben letztere erfüllt. Die gesuchte Curve muss also nothwendig, wenn sie die Eigenschaften des Bogens \(\mathfrak{B}\) hat, ein Stück einer Extremale des Integrals \(J\) sein.

Aber die Bedingungsgleichungen ergeben noch nähere Bestimmungen für den Bogen 01. Es seien die Functionen \(g_{\mathfrak{a}}\) in der \Example{66}Umgebung des betrachteten Werthsystems \(x_0,y_0,x_1,y_1\) regulär, die Grössen \(\delta x_0,\delta x_1,\delta y_0,\delta y_1\) den Gleichungen: \NFolio{K}{31}\[g_{\mathfrak{a}}(x_0+\delta x_0,y_0+\delta y_0,x_1+\delta x_1,y_1+\delta y_1)=0 \tag{16}\]
unterworfen. Man variire am Anfang des Bogens 01 ein Stück 02 und am Ende ein Stück 31 in folgender Weise. Für ersteres sei
\[\delta x=\delta x_0\left(\frac{t-t_2}{t_0-t_2}\right)^3, \quad \delta y=\delta y_0\left(\frac{t-t_2}{t_0-t_2}\right)^3,\]
für letzteres
\[\delta x=\delta x_1\left(\frac{t-t_3}{t_1-t_3}\right)^3, \quad \delta y=\delta y_1\left(\frac{t-t_3}{t_1-t_3}\right)^3,\]
für den mittleren Theil 23 sei
\[\delta x=\delta y=0.\]
Die so für den ganzen Bogen 01 definirten Grössen \(\delta x,\delta y\) sind nebst ihren Ableitungen erster und zweiter Ordnung stetige Functionen von \(t\), so dass die vom Punkte \((x+\delta x,y+\delta y)\) beschriebene Curve \(\mathfrak{B}^0\) ebenfalls die Stetigkeitseigenschaften des Bogens \(\mathfrak{B}\) besitzt. Da nun ferner
\[\delta x|^0=\delta x_0,\quad \delta y|^0=\delta y_0,\quad \delta x|^1=\delta x_1,\quad \delta y|^1=\delta y_1,\]
der variirte Bogen \(\mathfrak{B}^0\) also nach (16) ebenfalls den \Example{28}Grenzbedingungen genügt, so gehört derselbe zu den Curven, denen gegenüber die Curve 01 das Integral \(J\) zum Extremum machen soll. Die mit den bezeichneten Variationen \(\delta x,\delta y\) gebildete Grösse \(\Delta J\) muss also ein festes Vorzeichen haben, wie immer die Grössen \(\delta x_0,\delta y_0,\delta x_1,\delta y_1\) den Voraussetzungen (16) gemäss angenommen werden.

Nun hat man nach § 4
\[\delta J=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+\int_0^1(P\delta x+Q\delta y)\,dt,\]
also, da für die Extremale 01 die Gleichungen:
\[P=Q=0\]
bestehen,
\[\delta J=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1\]
und weiter
\[\Delta J=\delta J+\int_0^1[\delta x,\delta y,\delta x',\delta y']_2\,dt,\]
also bei den eingeführten Werthen von \(\delta x,\delta y\)
\[\Delta J=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+[\delta x_0,\delta y_0,\delta x_1,\delta y_1]_2.\]
Dieser Ausdruck kann aber bei beliebigen, den Gleichungen (16) \NFolio{K}{32}unterworfenen Grössen \(\delta x_0,\delta y_0,\delta x_1,\delta y_1\) nach § 7 nur dann ein festes Vorzeichen besitzen, wenn stets aus den Gleichungen:
\[\frac{\partial g_{\mathfrak{a}}}{\partial x_0}u_0+\frac{\partial g_{\mathfrak{a}}}{\partial y_0}v_0+\frac{\partial g_{\mathfrak{a}}}{\partial x_1}u_1+\frac{\partial g_{\mathfrak{a}}}{\partial y_1}v_1=0\]
die weitere
\[-F_{x'}|^0u_0-F_{y'}|^0v_0+F_{x'}|^1u_1+F_{y'}|^1v_1=0\]
folgt; oder, wie man gewöhnlich sagt, wenn für alle den Gleichungen:
\[\delta g_{\mathfrak{a}}=0\]
genügenden unendlich kleinen Variationen die Gleichung
\[F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1=0\]
besteht. Hierin besteht eine neue \Example{49}nothwendige Bedingung des Extremums bei der vorliegenden Aufgabe.

Ist speciell der Anfangspunkt 0 vorgeschrieben, so dass \(\delta x_0=\delta y_0=0\), und der Endpunkt an eine gegebene Curve
\[g(x_1,y_1)=0\]
gebunden, so lehrt das erhaltene Resultat, dass die Gleichungen
\[F_{x'}\delta x+F_{y'}\delta y\bigg|^1=f-pf_p\big|^1\delta x_1+f_p\big|^1\delta y_1=0,\]
\[\frac{\partial g}{\partial x_1}\delta x_1+\frac{\partial g}{\partial y_1}\delta y_1=0\]
zusammen bestehen. Für die hierdurch definirte besondere Lage der Extremale zu der Curve \(g=0\) wollen wir die Bezeichnung \textbf{transversal} einführen. Haben überhaupt zwei von einem Punkte ausgehende Bogenelemente \(\lambda,\mu\) nach den Coordinatenaxen die Componenten \(\delta x,\delta y\) und \(dx,pdx\), und gilt die Gleichung:
\[F_{x'}\delta x+F_{y'}\delta y=(f-pf_p)\delta x+f_p\delta y=0,\]
so sagen wir, \(\mu\) liege \emph{\Example{65}transversal} zum Element \(\lambda\), und jede letzteres enthaltende Curve werde von jeder \(\mu\) enthaltenden transversal geschnitten. In dieser Bezeichnung können wir folgendes Resultat der durchgeführten Entwickelung aussprechen. Eine Extremale 01 kann das Integral \(J\) nur dann unter allen den Punkt 0 mit der gegebenen, den Punkt 1 enthaltenden Curve \(g=0\) verbindenden Curven zu einem Extremum machen, wenn die gegebene Curve im Punkte 1 von der Extremale transversal geschnitten wird. Dies gilt auch dann, wenn man die Extremale nur mit Curven vergleicht, welche die Eigenschaften des Bogens \(\mathfrak{B}\) besitzen.

\NFolio{K}{33}\Sect{11}

Bei der Aufgabe I (§ 9) hat man
\[F_{x'}=\frac{x'}{\sqrt{x'^2+y'^2}},\quad F_{y'}=\frac{y'}{\sqrt{x'^2+y'^2}};\]
die transversale Lage erfordert die Gleichung:
\[x'\delta x+y'\delta y=0,\quad 1+p\frac{\delta y}{\delta x}=0,\]
und fällt mit der senkrechten zusammen. Die kürzeste von einem Punkte nach einer Curve gezogene Linie kann also, wenn sie die Stetigkeitseigenschaften des Bogens \(\mathfrak{B}\) hat, nichts Anderes sein, als eine Normale der Curve.

Aehnliches ergiebt sich bei der Aufgabe II (§ 9); man hat hier
\[f=y\sqrt{1+p^2},\quad f-pf_p=\frac{y}{\sqrt{1+p^2}},\quad f_p=\frac{yp}{\sqrt{1+p^2}},\]
also als Bedingung für transversale Lage
\[\delta x+p\delta y=0,\]
ebenso wie in der Aufgabe I.

\textbf{Aufgabe VI.} Die Rotationsfläche zu finden, welche mit fest liegender Figuraxe in einer Flüssigkeit fortschreitend in der Richtung der Axe den kleinsten \Example{71}Widerstand erleidet, wenn jedes \Example{23}Flächenelement einen Normalwiderstand erfährt, welcher der Grösse des Elementes und dem Quadrat der normalen Geschwindigkeitscomponente proportional ist.

Ist die \(x\)-Axe die Rotationsaxe, \(ds\) ein Element des Meridians der gesuchten Fläche, so ist \(2\pi yds\) der Inhalt einer von zwei Breitenkreisen begrenzten Zone derselben. Ist ferner \(\theta\) die Neigung einer Normale der Fläche gegen die \(x\)-Axe, so hat man
\[\frac{dy}{ds}=\cos\theta;\]
\(v\cos\theta\) ist die nach dieser Normale genommene Componente der Geschwindigkeit, und der normale Widerstand, den die definirte Zone erleidet, ist der Grösse
\[v^2y\,ds\left(\frac{dy}{ds}\right)^2=yds(v\cos\theta)^2,\]
seine Componente nach der \(x\)-Axe der Grösse \NFolio{K}{34}\[v^2y\,ds\left(\frac{dy}{ds}\right)^3\]
proportional. Bei gegebenem Werth von \(v\) handelt es sich also darum, das Integral
\[J=\int y\,ds\left(\frac{dy}{ds}\right)^3=\int \frac{yp^3dx}{1+p^2}\]
zum Extremum zu machen. Da der Integrand von \(x\) frei ist, hat man die Integralgleichung:
\[f-pf_p=-a,\quad y=\frac{a(1+p^2)^2}{2p^3}. \tag{17}\]
Hieraus folgt
\[x=\int \frac{dy}{p}=b+\frac{a}{2}\left(\frac{3}{4p^4}+\frac{1}{p^2}+\operatorname{lg}p\right),\text{\Sic{K-10}} \tag{17}\]
und man kann die für \(x\) und \(y\) erhaltenen Gleichungen als Parameterdarstellung der gesuchten Curve ansehen. Der Ausdruck für \(x\) zeigt, dass \(p\) im Endlichen weder verschwinden, noch unendlich werden kann. Lässt man \(p\) alle positiven Werthe durchlaufen, so erhält man eine Curve, die, wie die Gleichungen
\[\frac{dx}{dp}=\frac{a(1+p^2)(p^2-3)}{2p^5},\quad \frac{dy}{dp}=\frac{a(1+p^2)(p^2-3)}{2p^4} \tag{18}\]
zeigen, für \(p=\sqrt{3}\) einen \Example{58}Rückkehrpunkt besitzt, sonst aber überall \(y\) als reguläre Function von \(x\) definirt. Da ferner aus der letzten Gleichung leicht gefunden wird
\[\frac{d^2y}{dx^2}=\frac{2p^5}{a(1+p^2)(p^2-3)},\]
so kehrt die Curve, wenn \(a\) und damit \(y\) positiv ist, der \(x\)-Axe die concave oder convexe Seite zu, je nachdem \(p<\sqrt{3}\) oder \(p>\sqrt{3}\) ist.

Als Bedingung für die transversale Lage findet man, da
\[f-pf_p=\frac{\partial}{\partial p}\left(\frac{yp^3}{1+p^2}\right)\text{\Sic{K-11}}=\frac{-2p^3y}{(1+p^2)^2},\quad f_p=\frac{yp^2(p^2+3)}{(1+p^2)^2},\]
die Gleichung
\[-2p\delta x+(p^2+3)\delta y=0.\]
Setzt man daher
\[p=\operatorname{tg}\varphi,\quad \frac{\delta y}{\delta x}=\operatorname{tg}\psi,\]
so dass \(\psi\) die Neigung der gegebenen Curve, \(\varphi\) die Neigung der sie transversal schneidenden Extremale in irgend einem Punkte gegen die \(x\)-Axe bedeutet, so hat man
\[\operatorname{tg}\psi=\frac{2\operatorname{tg}\varphi}{3+\operatorname{tg}^2\varphi}=\frac{\sin 2\varphi}{2+\cos 2\varphi}.\]
\NFolio{K}{35}Die transversale Lage hat also hier einen geometrisch weniger einfachen Charakter als in den Aufgaben I und II. Liegt eine Richtung transversal zu einer zweiten, so liegt diese im Allgemeinen nicht transversal zur ersten, was bei den erwähnten Aufgaben der Fall war.

Da \(\varphi\) nur von \(\psi\) allein abhängt, so ist klar, dass eine Gerade von allen zu ihr transversal liegenden Extremalen unter demselben Winkel geschnitten wird.

\textbf{Aufgabe VII.} Die kürzeste Linie auf einer gegebenen Oberfläche in krummlinigen Coordinaten darzustellen.

Längs der Fläche seien \(x\), \(y\), \(z\) reguläre Functionen der Gauss'schen Coordinaten \(\varphi\), \(\psi\); man setze
\[E=x_\varphi^2+y_\varphi^2+z_\varphi^2,\]
\[F=x_\varphi x_\psi+y_\varphi y_\psi+z_\varphi z_\psi,\quad G=x_\psi^2+y_\psi^2+z_\psi^2,\]
dann stehen zwei Linienelemente der Fläche, deren Componenten die Werthe
\[\begin{gathered} dx=x_\varphi d\varphi+x_\psi d\psi,\quad dy=y_\varphi d\varphi+y_\psi d\psi,\quad dz=z_\varphi d\varphi+z_\psi d\psi,\\ \delta x=x_\varphi \delta\varphi+x_\psi \delta\psi,\quad \delta y=y_\varphi \delta\varphi+y_\psi \delta\psi,\quad \delta z=z_\varphi \delta\varphi+z_\psi \delta\psi \end{gathered}\]
haben, auf einander senkrecht, wenn
\[dx\delta x+dy\delta y+dz\delta z=0\]
oder
\[Ed\varphi\delta\varphi+F(d\varphi\delta\psi+d\psi\delta\varphi)+Gd\psi\delta\psi=0.\]
Setzt man ferner mit positiver Quadratwurzel
\[\Phi(\varphi,\psi,d\varphi,d\psi)=\sqrt{Ed\varphi^2+2Fd\varphi d\psi+Gd\psi^2},\]
so ist das Längenintegral
\[J=\int \Phi(\varphi,\psi,\varphi',\psi')dt\]
zum Minimum zu machen. Die Bedingung der transversalen Lage ist
\[\Phi_{\varphi'}\delta\varphi+\Phi_{\psi'}\delta\psi=0,\quad (E\varphi'+F\psi')\delta\varphi+(F\varphi'+G\psi')\delta\psi=0,\]
fällt also, wenn man mit \(dt\) multiplicirt, mit der Bedingung des senkrechten Schnittes zusammen. Die Gleichungen der Extremalen, d. h. der \Example{26}geodätischen Linien, sind leicht zu bilden.

\Sect{12}

Die Argumentation des § 10 liefert auch nothwendige Bedingungen des Extremums in dem Falle, dass der Integrand von den Integrationsgrenzen abhängt, dass also das Integral \NFolio{K}{36}\[J=\int_0^1 F(x,y,x',y',x_0,y_0,x_1,y_1)dt\]
zu einem Extremum gemacht werden soll bei den \Example{4}Bedingungsgleichungen
\[g_{\mathfrak{a}}(x_0,y_0,x_1,y_1)=0; \tag{19}\]
dabei nehmen wir an, dass \(F\) auch in Bezug auf die letzten vier Argumente an den betrachteten Stellen ebenso wie \(g_{\mathfrak{a}}\) regulär sei. Dann ist offenbar
\[\begin{split} J+\Delta J ={}&\int_0^1 F(x+\delta x,y+\delta y,x'+\delta x',y'+\delta y',x_0+\delta x_0,\ldots,y_1+\delta y_1)dt; \end{split}\]
variirt man zunächst so, dass die Endpunkte festbleiben, so erhält man wie in § 10 das Resultat, dass die gesuchte Curve eine Extremale des Integrals \(J\) sein muss, wenn in diesem \(x_0\) und \(y_0\), \(x_1\) und \(y_1\) als Constante betrachtet werden. Dann folgt aus den Gleichungen der Extremalen
\[\int_0^1 dt(F_x\delta x+F_y\delta y+F_{x'}\delta x'+F_{y'}\delta y')=\bigl. F_{x'}\delta x+F_{y'}\delta y\bigr|_0^1,\]
und der obige Ausdruck für \(\Delta J\) wird
\[\Delta J=\bigl. F_{x'}\delta x+F_{y'}\delta y\bigr|_0^1+\delta x_0\int_0^1 F_{x_0}dt+\cdots+\delta y_1\int_0^1 F_{y_1}dt\]
\[{}+\int_0^1dt[\delta x,\ldots \delta y',\delta x_0,\ldots \delta y_1]_2.\]
Bestimmt man also speciell \(\delta x\), \(\delta y\) so wie in § 10, so ergiebt sich
\[\Delta J=\bigl. F_{x'}\delta x+F_{y'}\delta y\bigr|_0^1+\delta x_0\int_0^1 F_{x_0}dt+\cdots+\delta y_1\int_0^1 F_{y_1}dt\]
\[{}+[\delta x_0,\ldots,\delta y_1]_2.\]
Soll diese Grösse bei allen mit den Gleichungen (19) verträglichen Werthsystemen \(\delta x_0\), \(\ldots\), \(\delta y_1\) ein festes Vorzeichen haben, so lehrt der allgemeine Satz des § 7, dass bei den Voraussetzungen
\[\frac{\partial g_{\mathfrak{a}}}{\partial x_0}\delta x_0+\frac{\partial g_{\mathfrak{a}}}{\partial y_0}\delta y_0+\frac{\partial g_{\mathfrak{a}}}{\partial x_1}\delta x_1+\frac{\partial g_{\mathfrak{a}}}{\partial y_1}\delta y_1=0\]
die Gleichung \NFolio{K}{37}\[\bigl. F_{x'}\delta x+F_{y'}\delta y\bigr|_0^1+\delta x_0\int_0^1 \frac{\partial F}{\partial x_0}dt+\cdots+\delta y_1\int_0^1 \frac{\partial F}{\partial y_1}dt=0\]
bestehen muss.

\textbf{Aufgabe VIII.} In einer verticalen Ebene die \Example{7}Brachistochrone zu finden, d. h. die Curve, welche ein schwerer Punkt, wenn er auf ihr zu bleiben gezwungen ist, in der kürzesten Zeit durchläuft. Die Endpunkte der Curve seien gegeben oder auf gegebenen Curven beweglich.

Bei der Bewegung eines schweren Punktes von der Masse Eins auf einer vorgeschriebenen Curve, welche als glatt vorausgesetzt wird, gilt die Gleichung der \Example{41}lebendigen Kraft in der Form
\[\frac{v^2}{2}=gx+\mathrm{const.},\]
wenn \(v\) die Geschwindigkeit, \(g\) die Constante der Schwerkraft und die \(+x\)-Axe vertical abwärts gerichtet ist. Hat man also im Anfangspunkte 0 die Geschwindigkeit \(v_0\), so ist
\[\frac{v_0^2}{2}=gx_0+\mathrm{const.},\quad \frac{v^2}{2}=g(x-x_0)+\frac{v_0^2}{2},\]
oder
\[v=\sqrt{2g(x-\alpha)},\quad \alpha=x_0-\frac{v_0^2}{2g},\]
und die Fallzeit hat, wenn \(ds\) das Bogenelement der gesuchten Curve ist, den Ausdruck
\[J=\int\frac{ds}{v}=\int\frac{\sqrt{dx^2+dy^2}}{\sqrt{2g(x-\alpha)}}=\int\frac{dt\sqrt{x'^2+y'^2}}{\sqrt{2g(x-\alpha)}}=\int Fdt.\]
Für die Extremalen dieses Integrals ist, da \(F\) von \(y\) frei ist,
\[\sqrt{2g}F_{y'}=\frac{dy}{ds}\frac{1}{\sqrt{x-\alpha}}=c,\quad p=\frac{dy}{dx}=\sqrt{\frac{x-\alpha}{c^{-2}-(x-\alpha)}}, \tag{20}\]
und die erste Gleichung zeigt, dass die Grösse \(c^2(x-\alpha)\) zwischen 0 und 1 liegt. Man kann daher setzen
\[c^2(x-\alpha)=\sin^2\frac{u}{2},\quad x-\alpha=a(1-\cos u),\quad 2ac^2=1;\]
dann werden die Gleichungen (20) durch die Annahme
\[dy=a\sin u\sqrt{\frac{1-\cos u}{1+\cos u}}du=a(1-\cos u)du,\]
\[y=b+a(u-\sin u)\]
erfüllt. \NFolio{K}{38}Die Extremalen sind also \Example{9}Cykloiden, welche durch das Rollen eines Kreises von beliebigem Radius auf der festen Horizontalen \(x=\alpha\) erzeugt werden.

Jetzt sei die Aufgabe genauer dahin präcisirt, dass die Gleichungen
\[g(x_0,y_0)=0,\quad h(x_1,y_1)=0\]
festgesetzt werden, d. h. der Punkt soll von einer gegebenen Curve nach einer anderen fallen, ohne dass die Endpunkte vorgeschrieben sind. Die Anfangsgeschwindigkeit \(v_0\) und damit \(\alpha\) sei irgend wie als Function von \(x_0\), \(y_0\) gegeben; der natürliche Specialfall wird offenbar sein
\[v_0=0,\quad \alpha=x_0. \tag{21}\]
Die allgemeine Theorie lehrt dann, dass bei den Voraussetzungen
\[\frac{\partial g}{\partial x_0}\delta x_0+\frac{\partial g}{\partial y_0}\delta y_0=0, \quad \frac{\partial h}{\partial x_1}\delta x_1+\frac{\partial h}{\partial y_1}\delta y_1=0 \tag{22}\]
die Gleichung
\[\begin{split} 0={}&\left.\frac{x'}{\sqrt{x'^2+y'^2}}\frac{\delta x}{\sqrt{x-\alpha}}+\frac{y'}{\sqrt{x'^2+y'^2}}\frac{\delta y}{\sqrt{x-\alpha}}\right|_0^1\\ &+\delta x_0\int_0^1\frac{\partial}{\partial x_0}\left(\frac{\sqrt{x'^2+y'^2}}{\sqrt{x-\alpha}}\right)\cdot dt +\delta y_0\int_0^1\frac{\partial}{\partial y_0}\left(\frac{\sqrt{x'^2+y'^2}}{\sqrt{x-\alpha}}\right)\cdot dt \end{split} \tag{23}\]
besteht, da \(F\) von \(x_1\) und \(y_1\) frei ist. Setzt man zunächst \(\delta x_0=\delta y_0=0\), was mit den Gleichungen (22) vereinbar ist, so ergiebt sich
\[\bigl. x'\delta x+y'\delta y\bigr|^1=0,\]
d. h. die Curve \(h=0\), auf welcher der Endpunkt 1 liegen soll, muss von der Extremale senkrecht geschnitten werden.

Weiter ist
\[\begin{split} \int_0^1\frac{\partial}{\partial x_0}\left(\frac{\sqrt{x'^2+y'^2}}{\sqrt{x-\alpha}}\right)\cdot dt ={}&\frac{\partial\alpha}{\partial x_0}\int_0^1\frac{1}{2}\frac{\sqrt{x'^2+y'^2}dt}{(\sqrt{x-\alpha})^3}\\ ={}&-\frac{\partial\alpha}{\partial x_0}\int_0^1\frac{\partial}{\partial x}\left(\frac{\sqrt{x'^2+y'^2}}{\sqrt{x-\alpha}}\right)\cdot dt. \end{split}\]
Da nun für die Extremalen die Gleichung
\[P=F_x-F_{x'}'=0,\quad \frac{\partial F}{\partial x}dt=d\left(\frac{\partial F}{\partial x'}\right),\]
\NFolio{K}{39}besteht, so kann der erhaltene Ausdruck geschrieben werden
\[-\frac{\partial\alpha}{\partial x_0}\left.\frac{x'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1 =\left.\frac{-x'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1\frac{\partial\alpha}{\partial x_0}\]
und die Gleichung (23) nimmt mit Rücksicht auf die entsprechende für den Factor von \(\delta y_0\) durchzuführende Rechnung folgende Form an:
\[\left.\frac{x'\delta x+y'\delta y}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1 -\left.\frac{x'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1\left(\frac{\partial\alpha}{\partial x_0}\delta x_0+\frac{\partial\alpha}{\partial y_0}\delta y_0\right)=0.\]
Bei der speciellen Annahme (21) erhält man hieraus:
\[\left.\frac{x'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|^1(\delta x_1-\delta x_0) +\left.\frac{y'\delta y}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1=0.\]
Nun giebt die erste Gleichung (20)
\[\left.\frac{y'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1=0;\]
also folgt
\[\left.\frac{x'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|^1(\delta x_1-\delta x_0) +\left.\frac{y'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|^1(\delta y_1-\delta y_0)=0.\]
Setzt man daher, was den Gleichungen (22) nicht widerspricht, \(\delta x_1=\delta y_1=0\), so ergiebt sich
\[\left.\frac{x'}{\sqrt{x'^2+y'^2}}\right|^1\delta x_0+ \left.\frac{y'}{\sqrt{x'^2+y'^2}}\right|^1\delta y_0=0,\]
d. h. die Tangente der Extremale im Punkte 1 und die im Punkte 0 berührende Tangente der Curve \(g=0\), d. h. des Ortes der Anfangspunkte, schneiden sich unter rechtem Winkel.

Die Annahme
\[\alpha=0,\quad v_0=\sqrt{2gx_0}\]
würde dagegen ergeben, dass die Extremale auf beiden Curven \(g=0\), \(h=0\) senkrecht steht.

\Sect{13}

Die Entwickelung des § 8 ist ohne Weiteres auf den Fall zu übertragen, dass das Integral
\[J=\int f\left(x,y,z\ldots \frac{dy}{dx},\frac{dz}{dx},\ldots\right)dx=\int F(x,y,z,\ldots,x',y',z',\ldots)dt,\]
dessen Integrand beliebig viele, etwa \(m-1\) unbekannte Functionen von \(x\) enthält, durch passende Bestimmung derselben zu einem Extremum gemacht werden soll. Analog den früheren Voraussetzungen \NFolio{K}{40}über die Natur der gesuchten Curve nehmen wir hier an, dass längs der gesuchten einfachen Mannigfaltigkeit im Gebiet der Grössen \(x\), \(y\), \(z\), \(\ldots\), \(w\) diese sämmtlich als stetige, mit stetigen ersten und zweiten Ableitungen versehene Functionen von \(t\) darstellbar seien. Dann braucht die in § 8 gebrauchte, specielle Variation nur in der Form
\[\delta x=\delta z=\cdots=\delta w=0,\quad \delta y=\varepsilon(t_3-t)^3(t-t_2)^3\]
geschrieben zu werden, und in der Bezeichnung des § 6 erhält man, wenn man nach einander \(x\), \(z\), \(\ldots\), \(w\) an Stelle von \(y\) treten lässt, die Gleichungen
\[P=Q=R=\cdots=W=0.\]

Eine Modification dieser Betrachtung wird nöthig, wenn zwischen \(x\), \(y\), \(z\), \(\ldots\), \(w\) eine Anzahl von endlichen Bedingungsgleichungen bestehen, etwa
\[g_{\mathfrak{a}}(x,y,z,\ldots,w)=0,\quad \mathfrak{a}=1,2,\ldots,n, \tag{24}\]
deren linke Seiten in der Umgebung aller in Betracht gezogenen Werthsysteme regulär sind. Dann hat man für die \(m\) Variationen die \(n\) Relationen
\[g_{\mathfrak{a}}(x+\delta x,\ldots,w+\delta w)=0,\]
\[\frac{\partial g_{\mathfrak{a}}}{\partial x}\delta x+\cdots+\frac{\partial g_{\mathfrak{a}}}{\partial w}\delta w+[\delta x,\ldots,\delta w]_2=0, \tag{25}\]
aus denen man, wie wir annehmen wollen, \(n\) Variationen als Potenzreihen der übrigen \(m-n\) ausdrücken kann; erstere nennen wir die abhängigen, letztere die unabhängigen Variationen. Sind letztere mit ihren ersten beiden Ableitungen stetige Functionen von \(t\), und enthalten sie einen constanten Factor \(\varepsilon\), so haben auch die abhängigen Variationen die Form \([\varepsilon]_1\). Nun kann man, indem man unter \(l_{\mathfrak{a}}\) beliebige Grössen versteht, aus den Gleichungen (25) schliessen
\[\int_0^1 dt\left[l_{\mathfrak{a}}\left(\frac{\partial g_{\mathfrak{a}}}{\partial x}\delta x+\cdots+\frac{\partial g_{\mathfrak{a}}}{\partial w}\delta w\right)+[\delta x,\ldots,\delta w]_2\right]=0,\]
also nach § 6
\[\Delta J=\left. F_{x'}\delta x+\cdots+F_{w'}\delta w\right|_0^1+\int_0^1dt\left\{\delta x\left(P+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial x}\right)+\cdots \right.\]
\[\left.{}+\delta w\left(W+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial w}\right)\right\}+\int_0^1dt[\delta x,\delta x',\ldots,\delta w,\delta w']_2;\]
\NFolio{K}{41}bestimmen wir die Grössen \(l_{\mathfrak{a}}\) so, dass unter dem ersten Integralzeichen rechts alle abhängigen Variationen verschwinden, so erhalten wir für die \(n\) Unbekannten \(l_{\mathfrak{a}}\) ebenso viele lineare Gleichungen, deren Determinante zufolge den über die Gleichungen (24) gemachten Voraussetzungen nicht verschwindet. Gehören \(\delta x\), \(\delta y\) zu den unabhängigen Variationen, so variire man \(y\) nach § 8, indem man die übrigen unabhängigen Variationen verschwinden lässt; dann erhält man bei der angegebenen Wahl der Grössen \(l_{\mathfrak{a}}\)
\[\Delta J=\varepsilon\int_2^3 dt\left(Q+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial y}\right)(t-t_2)^3(t_3-t)^3+[\varepsilon]_2,\]
und, wenn diese Grösse ein festes Vorzeichen haben soll,
\[Q+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial y}=0.\]
Die analogen Gleichungen erhält man für alle diejenigen der Grössen \(x\), \(y\), \(\ldots\), \(w\), deren Variationen unabhängig sind; für die übrigen hat man diese Gleichungen schon zur Bestimmung der Grössen \(l_{\mathfrak{a}}\) angesetzt.

Eine nothwendige Bedingung dafür, dass der betrachtete Zusammenhang der Grössen \(x\), \(y\), \(\ldots\), \(w\) bei den Bedingungen (24) das Integral \(J\) zu einem Extremum mache, besteht also darin, dass Grössen \(l_{\mathfrak{a}}\) existiren, für welche die Gleichungen
\[P+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial x}=0,\quad Q+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial y}=0,\ \ldots,\ W+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial w}=0\]
gelten.

\textbf{Aufgabe VII (§ 11).} Die Gleichung der gegebenen Fläche sei
\[g(x,y,z)=0; \tag{26}\]
dann ist das Bogenintegral
\[J=\int_0^1\sqrt{dx^2+dy^2+dz^2}=\int_0^1ds,\]
und nach § 4 hat man
\[\Delta J=\delta J+\int_0^1[\delta x,\delta y,\delta z,\delta x',\delta y',\delta z']_2dt\]
\[{}=\left.\frac{dx}{ds}\delta x+\frac{dy}{ds}\delta y+\frac{dz}{ds}\delta z\right|_0^1\]
\NFolio{K}{42}\[{}+\int_0^1\left\{\delta x\left(\frac{dx}{ds}\right)'+\delta y\left(\frac{dy}{ds}\right)'+\delta z\left(\frac{dz}{ds}\right)'+[\delta x,\ldots,\delta z']_2\right\}dt\text{\Sic{K-81}}.\]
Andererseits giebt die Gleichung (26)
\[0=\int_0^1\left\{\frac{\partial g}{\partial x}\delta x+\frac{\partial g}{\partial y}\delta y+\frac{\partial g}{\partial z}\delta z+[\delta x,\delta y,\delta z]_2\right\}l\,dt,\]
also allgemein
\[\begin{split} \Delta J={}&\left.\frac{dx}{ds}\delta x+\cdots\right|_0^1+\int_0^1dt\left\{\delta x\left[\left(\frac{dx}{ds}\right)'+l\frac{\partial g}{\partial x}\right] \right.\\ &+\delta y\left[\left(\frac{dy}{ds}\right)'+l\frac{\partial g}{\partial y}\right] +\delta z\left[\left(\frac{dz}{ds}\right)'+l\frac{\partial g}{\partial z}\right] +[\delta x,\ldots,\delta z']_2\Bigg\}. \end{split}\]
Nimmt man daher \(\delta z\) als abhängige Variation, und bestimmt \(l\) durch die Gleichung
\[\left(\frac{dz}{ds}\right)'+l\frac{\partial g}{\partial z}=0,\]
so ergeben sich die weiteren Gleichungen
\[\left(\frac{dy}{ds}\right)'+l\frac{\partial g}{\partial y}=0,\quad \left(\frac{dx}{ds}\right)'+l\frac{\partial g}{\partial x}=0.\]
Ist \(\nu\) die Hauptnormale der gesuchten Curve, \(n\) die Normale der Fläche (26), so sind die ersten Glieder auf der linken Seite dieser drei Gleichungen den Grössen \(\cos(\nu x)\), \(\cos(\nu y)\), \(\cos(\nu z)\), die zweiten Glieder den Grössen \(\cos(nx)\), \(\cos(ny)\), \(\cos(nz)\) proportional; die Geraden \(n\) und \(\nu\) fallen also zusammen.

\setcounter{footnote}{0}\PaperStart{4}{Hinreichende Bedingungen des Extremums bei der einfachsten Aufgabe}
\NFolio{K}{43}\PartTitle{Dritter Abschnitt.}{Hinreichende Bedingungen des Extremums bei der einfachsten Aufgabe.}

\Sect{14}

Durch die Gleichungen
\[x=\xi(t,a),\quad y=\eta(t,a) \tag{27}\]
werde eine \Example{59}Schar von Extremalen des Integrals
\[J=\int F(x,y,x',y')dt=\int f(x,y,p)dx\]
dargestellt; gehört das Argumentsystem \((t,a)\) einem Gebiete \((\mathfrak{A})\) an, welches durch die Ungleichungen
\[\tau\leqq t\leqq T,\quad |a-a_0|\leqq \gamma\]
definirt sei, so seien die Functionen \(\xi,\eta\) regulär, die Grösse
\[x'^2+y'^2=\xi_t^2+\eta_t^2\]
von Null verschieden, und die Function \(F\) in den durch die sämmtlichen Elemente der Curven (27) definirten Stellen \((x,y,x'\,y')\)\Sic{K-12} regulär. Speciell werde durch die Gleichungen
\[x=\xi(t,a_0),\quad y=\eta(t,a_0),\]
wenn man \(t\) von \(\tau\) bis \(T\) laufen lässt, ein sich selbst nicht schneidendes reguläres Stück einer bestimmten Extremale \(\mathfrak{C}\) definirt, welches durch \(\mathfrak{B}\) bezeichnet werden soll; längs desselben gehören dann zu verschiedenen Werthen von \(t\) verschiedene Punkte, zu jedem Punkte also ein eindeutig bestimmtes System \((t,a_0)\).

Führen wir die weitere Voraussetzung ein, dass die Grösse
\[\Delta=\frac{\partial(\xi,\eta)}{\partial(t,a)}=\xi_t\eta_a\text{\Sic{K-13}}-\xi_a\eta_t\]
im Gebiete \((\mathfrak{A})\) von Null verschieden sei, so bilden, wie wir sagen wollen, die Gesammtheit der diesem Gebiete entsprechenden Stücke \NFolio{K}{44}der Curven (27) ein \emph{\Example{22}Feld} des Bogens \(\mathfrak{B}\), und heissen die Extremalen des Feldes. Ist dann \((t_1,a_1)\) irgend eine Stelle im Inneren von \((\mathfrak{A})\), und setzt man
\[x_1=\xi(t_1,a_1),\quad y_1=\eta(t_1,a_1),\]
so können die Gleichungen (27) in die Form
\[x-x_1=[t-t_1,a-a_1]_1, \quad y-y_1=[t-t_1,a-a_1]_1, \tag{28}\]
gebracht und, da \(\Delta(t_1,a_1)\) die Determinante der rechts auftretenden linearen Glieder ist, nach \(t-t_1\) und \(a-a_1\) aufgelöst werden; man erhält dabei Ausdrücke
\[t-t_1=[x-x_1,y-y_1]_1, \quad a-a_1=[x-x_1,y-y_1]_1. \tag{29}\]
Setzt man speciell \(a_1=a_0\), so ist \(t_1\), wie bemerkt, durch den Punkt \((x_1,y_1)\) eindeutig bestimmt; dasselbe gilt daher von den Entwickelungen (28) und ihren Auflösungen (29). Letztere definiren in der Umgebung des Punktes \((x_1,y_1)\) die Grössen \(t,a\) als reguläre Functionen der Coordinaten; dieselben sind daher auch regulär und eindeutig bestimmt innerhalb eines gewissen, den Bogen \(\mathfrak{B}\) umfassenden Gebietes, z. B. der Fläche \(\mathfrak{G}\), welche ein Kreis von hinreichend kleinem, constantem Radius \(\rho\) überstreicht, wenn sein Mittelpunkt den Bogen \(\mathfrak{B}\) durchläuft. Ist in diesem Gebiet \(\varepsilon\) die obere Grenze der durch die Gleichungen (29) definirten Grössen \(|t-t_1|\) und \(|a-a_0|\), so wird \(\varepsilon\) mit \(\rho\) zugleich unendlich klein, kann also jedenfalls kleiner als \(\gamma\) angenommen werden. Macht man sodann, die Ausdehnung des Feldes beschränkend, \(\gamma=\varepsilon\), und ersetzt das Intervall von \(\tau\) bis \(T\) durch das von \(\tau-\varepsilon\) bis \(T+\varepsilon\), wodurch, wenn \(\varepsilon\) hinreichend klein ist, die Eigenschaften des Gebietes \((\mathfrak{A})\) nicht beeinträchtigt werden, so wird das Gebiet \(\mathfrak{G}\) von den durch die Gleichungen (29) dargestellten Extremalen des Feldes genau einfach bedeckt. Wir werden bisweilen die Fläche \(\mathfrak{G}\) als Feld des Bogens \(\mathfrak{B}\) bezeichnen, obwohl sie streng genommen von verschiedenen durch Gleichungen (27) definirten Feldern bedeckt sein kann.

Jetzt sei \(\mathfrak{C}_0\) eine im Inneren des Feldes reguläre, vom Punkte 0 durchlaufene Curve und ihre Gleichung sei
\[g(x_0,y_0)=0.\]
Dann liegt der Punkt 0 in jeder seiner Lagen innerhalb des Feldes auf einer bestimmten Extremale desselben, und bestimmt daher in eindeutiger Weise ein Werthepaar \(t_0,a\), für welches die Gleichungen
\[x_0=\xi(t_0,a),\quad y_0=\eta(t_0,a),\]
\NFolio{K}{45}mithin auch
\[g[\xi(t_0,a),\eta(t_0,a)]=0\]
bestehen. Dem Schnittpunkte der Curven \(\mathfrak{C}\) und \(\mathfrak{C}_0\) entspreche das Werthsystem \(t_{00},a_0\), so dass
\[g[\xi(t_{00},a_0),\eta(t_{00},a_0)]=0;\]
dann kann die vorige Gleichung, da \(g,\xi,\eta\) reguläre Functionen ihrer Argumente sind, geschrieben werden
\[[t_0-t_{00},a-a_0]_1=0\]
und es ergiebt sich aus ihr für die Umgebung des Werthepaars \(t_{00},a_0\):
\[t_0-t_{00}=[a-a_0]_1,\]
sobald die Ableitung der linken Seite nach \(t_0\) für \(t_0=t_{00}\), \(a=a_0\) nicht verschwindet. Diese Ableitung ist aber
\[\left.\frac{\partial}{\partial t}g[\xi(t,a),\eta(t,a)]\right|^0 =\left.g_x\xi_t+g_y\eta_t\right|^0,\]
kann also nur verschwinden, wenn eine der Gleichungen
\[p=\frac{\eta_t}{\xi_t}=-\frac{g_x}{g_y}, \quad q=\frac{\xi_t}{\eta_t}=-\frac{g_y}{g_x}\]
besteht, d. h. wenn die Curve \(\mathfrak{C}_0\) im Punkte 0 von der durch diesen gehenden Extremale des Feldes berührt wird. Schliessen wir dies aus, so ist die Grösse \(t_0\) eine reguläre Function von \(a\); daher ist das Integral
\[u=\int_{t_0}^{t}F(\xi,\eta,\xi_t,\eta_t)dt\]
eine auf dem Felde überall reguläre Function von \(t\) und \(a\). Bezeichnen wir den Punkt \((t,a)\) durch 1, so ist nach unserer Bezeichnungsweise
\[u=\int_0^1 Fdt=\overline{J}_{01};\]
durch den Strich über \(J\) werde fortan angedeutet, dass längs einer Extremale des Feldes integrirt ist.

Differenzirt man \(u\), so ergiebt sich, da die untere Grenze \(t_0\) von \(a\) abhängt,
\[\frac{\partial u}{\partial t}=F(\xi,\eta,\xi_t,\eta_t)=\xi_tF_{x'}+\eta_tF_{y'},\]
\[\frac{\partial u}{\partial a} =-\left.F\right|^0\frac{dt_0}{da} +\int_{t_0}^{t}\frac{\partial F(\xi,\eta,\xi_t,\eta_t)}{\partial a}\,dt \tag{30}\]
\NFolio{K}{46}\[=-\left.F\right|^0\frac{dt_0}{da} +\int_{t_0}^{t}\left(F_x\xi_a+F_y\eta_a+F_{x'}\xi_{at}+F_{y'}\eta_{at}\right)dt\]
\[=-\left.F\right|^0\frac{dt_0}{da} +\left.F_{x'}\xi_a+F_{y'}\eta_a\right|_0^1 +\int_{t_0}^{t}\left[(F_x-F_{x'}')\xi_a+(F_y-F_{y'}')\eta_a\right]dt\text{\Sic{K-82}}. \tag{30}\]
Hier verschwindet das Integral, da man, wenn \(x=\xi\), \(y=\eta\) gesetzt wird, eine Extremale erhält; es ergiebt sich also schliesslich
\[\frac{\partial u}{\partial a} =-\left.F\right|^0\frac{dt_0}{da} +\left.F_{x'}\xi_a+F_{y'}\eta_a\right|_0^1, \tag{31}\]
oder, da \(F=x'F_{x'}+y'F_{y'}\),
\[\frac{\partial u}{\partial a} =\left.F_{x'}\xi_a+F_{y'}\eta_a\right|^1 -\left.F_{x'}\left(\xi_a+\xi_t\frac{dt_0}{da}\right) -F_{y'}\left(\eta_a+\eta_t\frac{dt_0}{da}\right)\right|^0.\]
Setzt man:
\[Dx=\left.\xi_a+\xi_t\frac{dt_0}{da}\right|^0da, \quad Dy=\left.\eta_a+\eta_t\frac{dt_0}{da}\right|^0da,\]
so sind diese Grössen die dem Fortgange auf der Curve \(\mathfrak{C}_0\) entsprechenden Differentiale, und man erhält
\[\frac{\partial u}{\partial a}da= \left.F_{x'}\xi_a+F_{y'}\eta_a\right|^1da -\left.F_{x'}Dx-F_{y'}Dy\right|^0. \tag{32}\]
In allen diesen Formeln sind natürlich \(\xi,\eta,\xi_t,\eta_t\) die Argumente der Functionen \(F,F_{x'},F_{y'}\).

\Sect{15}

Da jede im Felde reguläre Function von \(t\) und \(a\) auch als reguläre Function von \(x\) und \(y\) dargestellt werden kann, so gilt dies auch von den Grössen
\[F_{x'}(\xi,\eta,\xi_t,\eta_t),\quad F_{y'}(\xi,\eta,\xi_t,\eta_t);\]
verschwinden dieselben nicht beide, so definirt die Gleichung
\[F_{x'}(\xi,\eta,\xi_t,\eta_t)Dx+F_{y'}(\xi,\eta,\xi_t,\eta_t)Dy=0 \tag{33}\]
entweder \(Dy:Dx\) oder den reciproken Werth als reguläre Function von \(x\) und \(y\); man erhält daher in dem betrachteten Punkte ein reguläres Curvenstück \(\mathfrak{C}_0\), welches von den Extremalen des Feldes transversal geschnitten wird. Die Grössen \(F_{x'}\) und \(F_{y'}\) verschwinden aber, der Identität
\[x'F_{x'}+y'F_{y'}=F\]
\NFolio{K}{47}zufolge, nur da gleichzeitig, wo auch die Grösse \(F\) verschwindet; ist dieselbe längs der Curve \(\mathfrak{C}\) überall, was wir voraussetzen wollen, von Null verschieden, so kann die Curve \(\mathfrak{C}_0\) von einem beliebigen Punkte des Bogens \(\mathfrak{B}\) aus gezogen werden. Beschränkt man die Curve \(\mathfrak{C}_0\) und das Feld nöthigenfalls, so kann man, da \(a\) und \(t\) reguläre Functionen der Coordinaten sind, erreichen, dass jede Extremale des Feldes der Curve \(\mathfrak{C}_0\) ein einziges Mal begegnet. Offenbar findet dann auch keine Berührung zwischen den Extremalen und \(\mathfrak{C}_0\) statt, da bei einer solchen die Gleichung
\[\xi_tDy-\eta_tDx=0\]
bestehen, also der Gleichung (33) zufolge wiederum die Grösse \(F(\xi,\eta,\xi_t,\eta_t)\) verschwinden müsste, was bei hinreichender Beschränkung des Feldes auf keiner Extremale desselben eintritt.

Die Formel (32) wird jetzt einfach
\[\frac{\partial u}{\partial a}=\left.F_{x'}\xi_a+F_{y'}\eta_a\right|^1\]
und hieraus folgt nach (30):
\[\begin{split} du&=F_{x'}(\xi_tdt+\xi_a da)+F_{y'}(\eta_tdt+\eta_a da)\\ &=F_{x'}dx+F_{y'}dy, \end{split} \tag{34}\]
wobei unter den Functionszeichen \(F_{x'}\), \(F_{y'}\), wie oben, die Argumente \(\xi,\eta,\xi_t,\eta_t\) eingesetzt zu denken sind.

Diese Gleichung gilt auch unter gewissen Voraussetzungen noch, wenn die Curve \(\mathfrak{C}_0\) sich in einen Punkt 0 zusammenzieht, durch welchen alle Extremalen des Feldes hindurchgehen. Dann hat man die Gleichungen
\[x_0=\xi(t_0,a),\quad y_0=\eta(t_0,a),\]
wobei der Werth von \(t_0\) für die verschiedenen Extremalen des Feldes verschieden sein kann. Ist er z. B. \(t_{00}\) für die Curve \(\mathfrak{C}\) und sind die Functionen \(\xi,\eta\) an der Stelle \((t_{00},a_0)\) regulär, die Grösse \(\xi_t^2+\eta_t^2\) aber auch hier von Null verschieden, so kann aus einer der letzten beiden Gleichungen \(t_0\) als reguläre Function von \(a\) berechnet werden, für welche die Gleichungen
\[\xi_t(t_0,a)\frac{dt_0}{da}+\xi_a(t_0,a)=0, \quad \eta_t(t_0,a)\frac{dt_0}{da}+\eta_a(t_0,a)=0 \tag{35}\]
bestehen. Aus diesen folgt offenbar
\[\Delta(t_0,a)=0,\]
so dass der Punkt 0 selbst dem Felde nicht mehr angehört, und der Bogen \(\mathfrak{B}\) nur beliebig nahe an denselben heranreichen kann, \NFolio{K}{48}ohne dass die durch ihn gehenden Extremalen aufhören, das Feld des Bogens \(\mathfrak{B}\) im Sinne der obigen Definition zu bilden. Setzt man nun
\[u=\int_{t_0}^{t}F(\xi,\eta,\xi_t,\eta_t)dt\]
und nimmt an, dass \(F\) auch in den vom Punkte 0 ausgehenden Elementen der Extremalen regulär sei, so erhält man genau wie oben die Formel (31), und die Formeln (35) ergeben wiederum den Ausdruck (34) für \(du\). Dieser bleibt in manchen Problemen, wie specielle Betrachtungen zeigen, richtig, auch wenn die soeben für den Punkt 0 eingeführten Voraussetzungen ungültig werden, z. B. \(F\) und die Extremalen in diesem Punkte singulär sind; nur muss natürlich das Integral \(u\) seinen Sinn und endlichen Werth behalten. Die Gültigkeit der Formel (34) werde im Folgenden immer als nachweisbar vorausgesetzt, wenn wir \(\mathfrak{C}_0\) in einen Punkt zusammenziehen.

Da die Curve \(\mathfrak{C}_0\) von jedem Punkte des Bogens \(\mathfrak{B}\) ausgehen kann, so definirt die Gleichung
\[du=F_{x'}dx+F_{y'}dy=0, \quad u=\text{const.},\]
an jeder Stelle des Feldes eine Curve \(\mathfrak{C}_1\) von derselben Beschaffenheit wie \(\mathfrak{C}_0\), welche im veränderlichen Punkte 1 von den Extremalen des Feldes transversal geschnitten wird; dabei ist die Grösse \(\overline{J}_{01}\), wenn 0 und 1 derselben Extremale des Feldes angehören, und ersterer Punkt die Curve \(\mathfrak{C}_0\) durchläuft, constant.
\FigLine{\Fig{1}}
Grenzt man also auf den die Curve \(\mathfrak{C}_0\) transversal schneidenden Extremalen des Feldes solche Bögen 01 ab, dass die Integrale \(\overline{J}_{01}\) denselben Werth haben, so ist der Ort der Punkte 1 wiederum eine reguläre Curve, welche von den Extremalen des Feldes transversal geschnitten wird. (Vergl. Fig. 1, in welcher, wie auch bei den meisten späteren Figuren, die Extremalen als Gerade erscheinen, die transversale Lage durch rechtwinkeligen Schnitt angedeutet ist.)

Man erkennt in dem erhaltenen Resultat die Verallgemeinerung des bekannten Satzes von Gauss, dass eine Schar gleich langer geodätischer Bögen, welche auf der ihre Anfangspunkte \NFolio{K}{49}enthaltenden Linie senkrecht stehen, auch den Ort ihrer Endpunkte unter rechtem Winkel schneiden; denn (§ 11) bei den geodätischen Linien fällt die transversale mit der senkrechten Lage zusammen.

\Sect{16}

Der Integrand \(F(x,y,x',y')\) sei regulär und von Null verschieden, etwa positiv, entweder a) in allen der Richtung wachsender \(t\) entsprechenden Elementen des Bogens \(\mathfrak{B}\), oder b) in allen von Punkten desselben nach beliebigen Richtungen ausgehenden Linienelementen. Diese Eigenschaften behält die Function \(F\) im Falle a) für alle Elemente, welche von Punkten des Feldes ausgehen und gegen die bezeichneten Elemente des Bogens \(\mathfrak{B}\) hinreichend wenig geneigt sind, im Falle b) für alle von Punkten des Feldes ausgehenden Elemente, vorausgesetzt, dass das Feld hinreichend beschränkt wird. Denn nach § 3 kann man für jedes einzelne Linienelement annehmen
\[x'^2+y'^2=1, \quad x'=\cos\varphi, \quad y'=\sin\varphi;\]
dann ist \(\varphi\) die im positiven Drehungssinne (§ 4) gemessene Neigung des Elements gegen die \(+x\)-Axe, und \(F\) eine reguläre Function von \(x,y,\varphi\), wenn \(F(x,y,x',y')\) in dem durch \(x,y,\varphi\) charakterisirten Linienelement regulär ist. Hieraus folgt die ausgesprochene Behauptung, da eine an einer Stelle reguläre Function diese Eigenschaft für eine gewisse Umgebung der Stelle behält.

Bei der engeren, wie der weiteren Voraussetzung ist nun
\[\frac{\partial u}{\partial t}=F(\xi,\eta,\xi_t,\eta_t)\]
innerhalb des Feldes von Null verschieden; für jedes diesem angehörige Werthsystem \((t,a)\) kann man daher, wenn die Curve \(\mathfrak{C}_0\) wie bisher von den Extremalen des Feldes transversal geschnitten wird, aus der Gleichung
\[u=\int_{t_0}^{t}F(\xi,\eta,\xi_t,\eta_t)dt\]
die Grösse \(t\) und damit auch \(x\) und \(y\) als reguläre Functionen von \(u\) und \(a\) berechnen; da die \Example{24}Functionaldeterminante
\[\frac{\partial(t,a)}{\partial(u,a)}=1:\frac{\partial u}{\partial t}\]
von Null verschieden ist, so gilt dasselbe von \NFolio{K}{50}\[\frac{\partial(x,y)}{\partial(u,a)} =\frac{\partial(\xi,\eta)}{\partial(t,a)}\frac{\partial(t,a)}{\partial(u,a)} =\Delta:\frac{\partial u}{\partial t} =\frac{\Delta}{F(\xi,\eta,\xi_t,\eta_t)}. \tag{36}\]
Denkt man sich die Ausdrücke von \(x\) und \(y\) durch \(u\) und \(a\) in die Function \(F(x,y,dx,dy)\) eingeführt, und setzt
\[v=a, \quad \frac{dv}{du}=s,\]
so ergebe sich
\[F(x,y,dx,dy)=G(u,v,du,dv)=g(u,v,s)du,\]
\[J=\int G(u,v,u',v')dt;\]
dann ist \(G\) und nach § 5 auch, so lange \(du\) nicht verschwindet, \(g(u,v,s)\) in denselben Linienelementen wie \(F\) regulär.

Längs der Extremalen des Feldes ist nun
\[v=a=\text{const.},\quad s=0,\]
und da \(F\) positiv ist, so wächst \(u\) in der Richtung wachsender \(t\); man hat also
\[u=\int_0^1G(u,v,du,0)=\int_0^1g(u,v,0)du,\]
wobei die Function \(g\) einem positiven Werth von \(du\) entsprechend zu bilden ist. Differenzirt man nach \(u\) und bedenkt, dass 0 als Schnitt der Curve \(\mathfrak{C}_0\) und einer Linie \(v=\text{const.}\) von \(u\) unabhängig ist, so folgt die Identität
\[1=g(u,v,0),\]
oder für \(du>0\)
\[G(u,v,du,0)=du.\]

Eine weitere Bestimmung der Function \(g\) ergiebt sich, wenn die Thatsache, dass nach § 15 alle Linien \(u=\text{const.}\) von den Extremalen \(v=\text{const.}\) transversal geschnitten werden, in den Variablen \(u,v\) ausgedrückt wird. Stellen nämlich die Werthsysteme
\[x,y,x',y';\quad u,v,u',v',\]
in welchen die Ableitungen nach einem beliebigen Parameter genommen sind, dasselbe Linienelement dar, so gelten die Identitäten
\[F(x,y,x',y')=G(u,v,u',v'),\]
\[x'=x_u u'+x_v v',\quad y'=y_u u'+y_v v',\]
\[u'=u_xx'+u_yy',\quad v'=v_xx'+v_yy',\]
und man kann die erste derselben nach \(x'\), \(y'\) differenziren; es ergiebt sich dann \NFolio{K}{51}\[F_{x'}=G_{u'}\frac{\partial u'}{\partial x'}+G_{v'}\frac{\partial v'}{\partial x'} =u_xG_{u'}+v_xG_{v'}, \quad F_{y'}=u_yG_{u'}+v_yG_{v'}.\]
Andererseits hat man für den Fortgang in beliebiger Richtung
\[Dx=x_uDu+x_vDv, \quad Dy=y_uDu+y_vDv,\]
also folgt die Identität
\[F_{x'}Dx+F_{y'}Dy =\{G_{u'}(u_xx_u+u_yy_u)+G_{v'}(v_xx_u+v_yy_u)\}Du+\cdots,\]
oder, da offenbar
\[\frac{\partial u}{\partial u}=u_xx_u+u_yy_u=1, \quad \frac{\partial v}{\partial u}=v_xx_u+v_yy_u=0,\]
und noch zwei ähnliche Gleichungen bestehen, die Identität
\[F_{x'}Dx+F_{y'}Dy=G_{u'}Du+G_{v'}Dv.\]
Diese Grösse verschwindet nach § 15, wenn \(D\) den Fortgang längs der Curve \(u=\text{const.}\) bedeutet, die Ableitungen aber sich auf die Extremalen des Feldes beziehen; es muss also die Gleichung
\[G_{u'}Du+G_{v'}Dv=(g-sg_s)Du+g_sDv=0\]
durch die Annahme \(s=0\), \(Du=0\) erfüllt werden, und es ergiebt sich
\[g_s(u,v,0)=0.\]
Die Taylor'sche Entwickelung der Function \(g\) erhält also, dem gefundenen Werth \(g(u,v,0)\) zufolge, wenn \(\theta\) der Strecke von 0 bis \(+1\) angehört, die Form
\[g(u,v,s)=1+\frac{s^2}{2}g_{ss}(u,v,\theta s). \tag{37}\]
Diese Gleichung gilt bei der Voraussetzung a), so lange \(|s|\) eine gewisse positive Grösse nicht übersteigt, bei der Voraussetzung b) aber für jeden endlichen Werth von \(s\). Offenbar bleibt die bisherige Entwickelung gültig, wenn \(\mathfrak{C}_0\) in einen Punkt degenerirt.

\FigLine{\Fig{2}}

Es sei nun (Fig. 2) 12 irgend ein dem Felde angehöriger Bogen \(\mathfrak{B}\), 0 wie bisher der Schnittpunkt der ihn enthaltenden Extremale \(\mathfrak{C}\) mit \(\mathfrak{C}_0\), 3 ein fester Punkt der letzteren Curve, welcher mit 2 durch eine Curve \(\mathfrak{L}\) verbunden sei. Diese verlasse das Feld nicht; längs ihrer seien \(x,y\) solche Functionen eines in der Integrationsrichtung wachsenden Parameters \(\tau\), dass das Integral \NFolio{K}{52}\[J_{32}=\int_{\tau_3}^{\tau_2}F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)d\tau =\int_{\tau_3}^{\tau_2}G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right)d\tau\]
einen bestimmten endlichen Werth hat, und die Gleichung
\[\int_{\tau_3}^{\tau_2}\frac{du}{d\tau}d\tau =\left.u\right|_3^2 =\left.u\right|_0^2 \tag{38}\]
besteht. Alsdann ist offenbar
\[J_{32}-\overline{J}_{02} =\int_3^2\left[G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right)-\frac{du}{d\tau}\right]d\tau; \tag{39}\]
sobald \(\frac{du}{d\tau}\) positiv ist, kann der Integrand nach (37) geschrieben werden
\[\frac{s^2}{2}g_{ss}(u,v,\theta s)\frac{du}{d\tau}; \tag{40}\]
ist \(\frac{du}{d\tau}\) negativ oder Null, so ist der Integrand, ebenso wie \(G\), positiv.

Um über das Vorzeichen dieses Integrals zu entscheiden, braucht man die Function \(g\) nicht zu bilden, was oft schwierig wäre, sondern kann von den obigen linearen Beziehungen zwischen \(x',y',u',v'\) ausgehen; die zweimalige Anwendung derselben ergiebt
\[\frac{\partial^2G}{\partial v'^2}=G_{v'v'}=F_{x'x'}x_v^2+2F_{x'y'}x_vy_v+F_{y'y'}y_v^2.\]
Nun folgt aus der Identität
\[F=x'F_{x'}+y'F_{y'},\]
indem man nach \(x'\) und \(y'\) differenzirt,
\[x'F_{x'x'}+y'F_{x'y'}=x'F_{y'x'}+y'F_{y'y'}=0;\]
bedenkt man, dass \(x'\) und \(y'\) nicht beide verschwinden, so folgt, dass eine der Grössen
\[F_{x'x'}:y'^2, \quad F_{y'y'}:x'^2\]
einen endlichen Werth \(F_1(x,y,x',y')\) hat, für welchen die Gleichungen
\[F_{x'x'}=F_1y'^2, \quad F_{x'y'}=-x'y'F_1, \quad F_{y'y'}=x'^2F_1, \quad F_1dt=\frac{f_{pp}dx}{x'^4}\]
bestehen. Substituirt man diese Werthe in den Ausdruck \(G_{v'v'}\), so ergiebt sich \NFolio{K}{53}\[G_{v'v'}=F_1(x_vy'-y_vx')^2,\]
und da
\[G=u'g\left(u,v,\frac{v'}{u'}\right),\]
so folgt für nicht verschwindende \(u'\)
\[\frac{g_{ss}(u,v,s)}{u'}=F_1(x_vy'-y_vx')^2,\]
oder nach den zwischen \(x',y'\) und \(u',v'\) bestehenden linearen Gleichungen
\[\frac{g_{ss}(u,v,s)}{u'}=F_1\cdot(x_vy_u-x_uy_v)^2u'^2,\]
und die rechts erscheinende Klammer ist nach (36) von Null verschieden.

Es werde nun für jeden der Fälle a) und b) vorausgesetzt, dass \(F_1\) ein constantes Vorzeichen habe und nicht verschwinde in eben den Linienelementen, für welche in jedem dieser Fälle \(F\) regulär ist. Eine Betrachtung, wie die am Anfang dieses Paragraphen durchgeführte, zeigt, dass die angegebene Eigenschaft von \(F_1\) im Falle a) nur für die Elemente des Bogens \(\mathfrak{B}\), im Fall b) nur für die von seinen Punkten ausgehenden Elemente vorausgesetzt zu werden braucht. Längs dieses Bogens ist \(s=0\); übersteigt also \(|s|\) längs der Curve \(\mathfrak{L}\) eine gewisse Constante nicht, so haben bei der Voraussetzung a) die Grössen
\[g_{ss}(u,v,\theta s), \quad \int\frac{s^2}{2}g_{ss}(u,v,\theta s)du\]
dasselbe Vorzeichen wie \(F_1\), und \(u'\) bleibt stets positiv; die Grösse
\[G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right)-\frac{du}{d\tau} \tag{41}\]
ist stets in der Form (40) darstellbar und hat ebenfalls das Vorzeichen mit \(F_1\) gemein. Sobald dagegen \(\frac{du}{d\tau}\) stellenweise aufhört, positiv zu sein, werde die Voraussetzung b) eingeführt; dann gilt für \(u'>0\) die Gleichung
\[G(u,v,u',v')-u'=\frac{s^2}{2}g_{ss}(u,v,\theta s)u' =\frac{v'^2}{2u'}g_{ss}(u,v,\theta s).\]
Dreht sich daher das Linienelement \((u,v,u',v')\) um einen festen Punkt und convergirt \(u'\) von der positiven Seite her gegen Null, so nähert sich die linke Seite der Grenze \(G(u,v,0,v')\) an, während die rechte das Vorzeichen von \(F_1\) hat; letzteres muss \NFolio{K}{54}also mit dem des Integranden \(G\) oder \(F\), welchen wir als positiv voraussetzen, übereinstimmen, d. h. auch \(F_1\) ist positiv. Die Grösse (41) ist also bei positiven Werthen \(\frac{du}{d\tau}\) positiv und verschwindet nur für \(s=0\); bei negativen oder verschwindenden Werthen \(\frac{du}{d\tau}\) ist sie offenbar positiv. Dasselbe gilt daher von der Differenz \(J_{32}-\overline{J}_{02}\), sobald die Gleichung (38) richtig ist und die Integraldarstellung (39) einen Sinn hat.

\Sect{17}

Der Begriff des Extremums muss genauer bestimmt werden durch Angaben über die Gesammtheit aller derjenigen Curven, welche man zum Vergleich heranziehen will. Die allgemeine Vorstellung eines Extremums bringt es mit sich, dass man zunächst benachbarte Curven vergleicht; für die Nachbarschaft führen wir folgende Definitionen ein. Ist 12 irgend ein ebener Bogen, und liegt der Bogen \(\mathfrak{L}\) ganz im Inneren derjenigen Fläche, welche von einem Kreise mit constantem Radius \(\rho\) bedeckt wird, dessen Mittelpunkt den Bogen 12 durchläuft, so sagen wir, alle Curven \(\mathfrak{L}\), für welche die zugehörigen Grössen \(\rho\) eine gewisse Constante nicht übersteigen, gehören einer weiteren Nachbarschaft des Bogens 12 an. Giebt es noch eine positive Constante \(\rho_1\) von der Beschaffenheit, dass jede Tangente des Bogens \(\mathfrak{L}\) mit mindestens einer des Bogens 12, deren Berührungspunkt von dem der ersteren um weniger als \(\rho\) entfernt ist, einen Winkel bildet, der kleiner als \(\rho_1\) ist, so sagen wir, der Bogen \(\mathfrak{L}\) liege in engerer Nachbarschaft des Bogens 12, sobald \(\rho\) und \(\rho_1\) unterhalb gewisser Constanten verbleiben. Diese Definitionen können offenbar auf Raumcurven sofort übertragen werden. Ist ferner die Differenz der längs beider Bögen gebildeten Integrale \(J\) von constantem Vorzeichen, sobald \(\mathfrak{L}\) in einer weiteren Nachbarschaft des Bogens 12 liegt, so sagen wir, der Bogen 12 ergebe ein \emph{\Example{63}starkes Extremum} des Integrals \(J\). Hat dagegen jene Differenz ein festes Vorzeichen nur dann, wenn \(\mathfrak{L}\) in einer engeren Nachbarschaft von 12 liegt, so sagen wir, es finde ein \emph{\Example{61}schwaches Extremum} statt. Im letzteren Falle ist zum Vergleich mit dem Bogen 12 offenbar ein engeres Gebiet von Curven \(\mathfrak{L}\) herangezogen worden, als im ersten.

Um aber ein Extremum nachweisen zu können, müssen wir für die Curven \(\mathfrak{L}\) gewisse Stetigkeitseigenschaften voraussetzen, \NFolio{K}{55}die im Wesentlichen darauf hinauslaufen, dass längs dieser Curven Integrale von der Form \(J\) gebildet und nach den gewöhnlichen Operationsregeln der Infinitesimalrechnung behandelt werden können. Um solche Eigenschaften genau formuliren zu können, betrachten wir im Allgemeinen eine Function \(\varphi(\tau)\), welche in einem beliebig begrenzten Intervall \(\mathfrak{J}\) folgende Eigenschaften hat. Sie sei stetig und der Quotient
\[\frac{\varphi(\tau+\varepsilon)-\varphi(\tau)}{\varepsilon}\]
nähere sich, wenn \(\varepsilon\) positiv ist und unendlich abnimmt, für jeden Werth von \(\tau\) einer bestimmten endlichen Grenze \(\varphi'(\tau)\). Dabei braucht nicht ausgeschlossen zu werden, dass der Quotient
\[\frac{\varphi(\tau-\varepsilon)-\varphi(\tau)}{-\varepsilon}\]
sich einer anderen oder gar keiner Grenze annähert. Die Grösse \(\varphi'(\tau)\) nennen wir, wie es bisweilen geschehen ist, die vordere Ableitung. Es gilt auch für sie, ebenso wie für den gewöhnlichen Begriff der Ableitung der Satz, dass die stetige Function \(\varphi(\tau)\) in dem Intervall von \(\tau_0\) bis \(\tau_1\) constant sein muss, wenn die vordere Ableitung in dieser Strecke überall den bestimmten Werth Null hat; denn setzt man
\[\psi(\tau)=\varphi(\tau)+\alpha(\tau-\tau_0), \quad \theta(\tau)=\varphi(\tau)-\alpha(\tau-\tau_0)\]
und versteht unter \(\alpha\) eine positive Constante, so hat \(\psi(\tau)\) die vordere Ableitung \(\alpha\), \(\theta(\tau)\) die vordere Ableitung \(-\alpha\), erstere Function wächst daher, letztere nimmt ab zwischen \(\tau_0\) und \(\tau_1\), so dass, wenn \(\tau_1>\tau_0\) ist, die Ungleichungen
\[\psi(\tau_1)>\psi(\tau_0), \quad \theta(\tau_1)<\theta(\tau_0),\]
\[\varphi(\tau_1)+\alpha(\tau_1-\tau_0)>\varphi(\tau_0), \quad \varphi(\tau_1)-\alpha(\tau_1-\tau_0)<\varphi(\tau_0),\]
\[\alpha(\tau_1-\tau_0)>\varphi(\tau_0)-\varphi(\tau_1)>-\alpha(\tau_1-\tau_0)\]
bestehen. Die letzte von ihnen ergiebt, da \(\alpha\) beliebig klein sein kann, \(\varphi(\tau_1)=\varphi(\tau_0)\), womit die Behauptung bewiesen ist.

Von diesem Specialfalle abgesehen, habe nun die Function \(\varphi'(\tau)\) folgende Eigenschaft. Ihre Schwankung in irgend einem Intervall sei die obere Grenze der absolut genommenen Differenzen irgend zweier in diesem Intervall erreichter Werthe der Function; die Gesammtlänge aller Theile des Intervalls \(\mathfrak{J}\), innerhalb deren die Schwankung von \(\varphi'(\tau)\) eine positive Constante übersteigt, \NFolio{K}{56}könne stets unendlich klein gemacht werden. Alsdann ist nach Riemann die Function \(\varphi'(\tau)\) integrabel, und das Integral
\[\Phi(\tau)=\int_{\tau_0}^{\tau}\varphi'(\tau)d\tau,\]
dessen Integrationsintervall einen Theil von \(\mathfrak{J}\) bilde, ist eine endliche, stetige Function von \(\tau\). Weiter setzen wir voraus, es sei, wenn \(\varepsilon\) positiv ist
\[\lim_{\varepsilon=0}\varphi'(\tau+\varepsilon)=\varphi'(\tau);\]
dadurch werden die Unstetigkeiten der Function \(\varphi'(\tau)\) in gewisser Weise beschränkt, es ist aber z. B. immer noch möglich, dass in beliebiger Nähe einer Unstetigkeitsstelle unendlich viele andere liegen. Bei dieser Voraussetzung ist die Grösse \(\varphi'(\tau)\) längs einer endlichen Strecke positiv, wenn dies für eine einzige Stelle gilt. Man erhält ferner für \(\varepsilon>0\)
\[\Phi(\tau+\varepsilon)-\Phi(\tau) =\int_{\tau}^{\tau+\varepsilon}\varphi'(\tau)d\tau=M\varepsilon,\]
wobei \(M\) zwischen der oberen und unteren Grenze der Werthe liegt, welche \(\varphi'(\tau)\) zwischen \(\tau\) und \(\tau+\varepsilon\) annimmt; nach der vorigen Gleichung convergirt \(M\) gegen \(\varphi'(\tau)\), wenn \(\varepsilon\) verschwindet. Die Grösse \(\Phi(\tau)\) hat also die vordere Ableitung
\[\Phi'(\tau)=\varphi'(\tau),\]
die Differenz \(\Phi(\tau)-\varphi(\tau)\) ist constant, und da \(\Phi(\tau_0)\) verschwindet, ergiebt sich
\[\Phi(\tau)=\varphi(\tau)-\varphi(\tau_0)=\int_{\tau_0}^{\tau}\varphi'(\tau)d\tau.\]
Es gilt somit die gewöhnliche Fundamentalbeziehung zwischen Differentiation und Integration, wenn man erstere Operation auf die vorderen Ableitungen bezieht.

Jetzt seien \(x\) und \(y\) längs der Curve \(\mathfrak{L}\) Functionen des Parameters \(\tau\), welche die Eigenschaften der Function \(\varphi(\tau)\) haben, also integrirbare, vordere Ableitungen besitzen, die wir durch die gewöhnlichen Differentialsymbole bezeichnen; dabei liege die Summe
\[\left(\frac{dx}{d\tau}\right)^2+ \left(\frac{dy}{d\tau}\right)^2\]
stets oberhalb einer positiven Constante. Hiermit ist, da \(\varphi'(\tau)\) nicht stetig zu sein braucht, keineswegs ausgeschlossen, dass die \NFolio{K}{57}Curve \(\mathfrak{L}\) \Example{12}Ecken in endlicher oder unendlicher Menge besitzt; sie hat aber in jedem Punkte eine bestimmte, den wachsenden Werthen von \(\tau\) entsprechende Richtung. Liegt \(\mathfrak{L}\) in einer hinreichend begrenzten, engeren oder weiteren Nachbarschaft des Bogens \(\mathfrak{B}\), je nachdem die Voraussetzung a) oder b) des vorigen Paragraphen gilt, so weicht im ersten Falle jedes Werthsystem

\[\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
beliebig wenig von einem solchen ab, welches ein Element der Curve \(\mathfrak{C}\) darstellt; im zweiten Falle ist \(F\) für beliebig gerichtete, von Punkten des Feldes ausgehende Linienelemente regulär; in beiden Fällen gilt dies daher für jedes durch die Curve \(\mathfrak{L}\) definirte Werthsystem

\[\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\]
und die einem veränderlichen Intervall des Arguments \(\tau\) entsprechende Schwankung der Grösse

\[F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
wird mit der in demselben Intervall vorhandenen Schwankung der Grössen

\[\frac{dx}{d\tau},\quad \frac{dy}{d\tau}\]
unendlich klein. Setzen wir ferner
\[F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)=\Theta(\tau),\]
so ist offenbar, wenn \(\varepsilon>0\),
\[\Theta(\tau)=\lim_{\varepsilon=0}\Theta(\tau+\varepsilon),\]
da eine solche Gleichung für \(\frac{dx}{d\tau}\) und \(\frac{dy}{d\tau}\) gilt; \(\Theta(\tau)\) hat also alle oben vorausgesetzten Eigenschaften von \(\varphi'(\tau)\), ist integrirbar und ergiebt die Gleichung
\[\frac{d}{d\tau}\int_{\tau_0}^{\tau}\Theta(\tau)d\tau =\frac{d}{d\tau}\int_{\tau_0}^{\tau}F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\text{\Sic{K-14}} =F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\]
welche den gewöhnlichen Regeln der Integralrechnung entspricht. Dieselben Eigenschaften wie \(F\) hat, wenn \(\Phi(x,y)\) eine längs der Curve \(\mathfrak{L}\) reguläre Function der Coordinaten ist, die Grösse
\[\frac{d\Phi}{d\tau}=\Phi_x\frac{dx}{d\tau}+\Phi_y\frac{dy}{d\tau};\]
wendet man diese Bemerkungen auf die Grössen \(u,v\) an, welche reguläre Functionen der Coordinaten sind, so folgt, dass auch die Grössen \NFolio{K}{58}\[G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right), \quad \frac{du}{d\tau},\quad \frac{dv}{d\tau}\]
die Eigenschaften von \(\varphi'(\tau)\) haben und speciell die Differenz der ersten beiden Grössen längs einer endlichen Strecke positiv ist, wenn dies für eine einzige Stelle eintritt. Ferner folgt, dass die Gleichungen (38), (39) bei den eingeführten Voraussetzungen richtig sind, wenn wir das Zeichen der Differentiation nach \(\tau\) stets auf die vorderen Ableitungen beziehen. Das ist bei der Bildung von \(J_{32}\) ganz naturgemäss, da in der Richtung wachsender \(\tau\) integrirt wird.

Auf Grund dieser Entwickelungen ist jetzt streng zu erweisen, dass die Grösse
\[J_{32}-\overline{J}_{02} =\int_3^2\left[G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right)-\frac{du}{d\tau}\right]d\tau\]
das Vorzeichen mit \(F_1\) gemein hat und nur dann verschwindet, wenn die Curven \(\mathfrak{L}\) und \(\mathfrak{B}\) völlig zusammenfallen. Dies ist im Falle a) ohne Weiteres klar, da der Integrand längs des ganzen Integrationsintervalls durch
\[\frac{s^2}{2}g_{ss}(u,v,\theta s)\frac{du}{d\tau} \tag{42}\]
ersetzt werden kann, die Grösse \(g_{ss}du\) aber nach Voraussetzung nicht verschwindet. Im Falle b) ist der Integrand ebenfalls nie negativ, und kann, wenn \(J_{32}-\overline{J}_{02}\) verschwinden soll, die Grösse \(\frac{dv}{d\tau}\) jedenfalls da nicht von Null verschieden sein, wo \(\frac{du}{d\tau}\) positiv ist; denn in diesem Falle ist der Intergrand\Sic{K-15} wiederum in der Form (42) darstellbar, also positiv. Wird aber \(\frac{du}{d\tau}\) an einer Stelle negativ, so ist der Integrand des obigen Integrals wiederum positiv; da derselbe nun, wie oben bemerkt, längs einer endlichen Strecke positiv bleibt, wenn dies an einer einzigen Stelle eintritt, so kann das Integral \(J_{32}-\overline{J}_{02}\) sicher nur verschwinden, wenn \(v\) längs der Curve \(\mathfrak{L}\) constant ist, letztere also mit \(\mathfrak{B}\) zusammenfällt.

Damit ist der Nachweis des Extremums vollendet, gleichviel, ob man den Bogen 02 mit allen Bögen, welche dieselben Endpunkte haben, oder mit allen von der Curve \(\mathfrak{C}_0\) nach dem Punkte 2 gehenden, vergleicht. Zieht sich jedoch die Curve \(\mathfrak{C}_0\) in \NFolio{K}{59}den Punkt 0 zusammen, so dass durch ihn alle Extremalen des Feldes gehen, so muss für die Curve \(\mathfrak{L}\) noch besonders vorausgesetzt werden, dass sie innerhalb des von den Extremalen des Feldes einfach bedeckten Gebietes verbleibe (Fig. 3). Dies erreicht man z. B. dadurch, dass man alle Curven \(\mathfrak{L}\) ein beliebig kleines, constantes Stück 01 mit der Curve \(\mathfrak{C}\) gemein haben lässt (Fig. 4); dann ist
\FigLine{\Fig{3}\hfil \Fig{4}}
\[J_{32}-\overline{J}_{02}=J_{02}-\overline{J}_{02}=\overline{J}_{01}+J_{12}-\overline{J}_{02}=J_{12}-\overline{J}_{12},\]
und für den Bogen 12 ist das Extremum gegenüber allen Bögen mit denselben Endpunkten im unbeschränkten Sinne der obigen Definitionen gesichert. Dies gilt auch, wenn die Extremalen im Punkte 0 singulär werden, dabei aber die in § 15 für diesen Fall ausgesprochenen Voraussetzungen gelten. Endlich übersieht man leicht, dass die Argumentation nicht geändert wird, wenn der Punkt 2 als Endpunkt des Bogens \(\mathfrak{L}\) auf einer Curve \(\mathfrak{C}_2\), welche die Extremalen des Feldes transversal schneiden, veränderlich gelassen wird, während 0 festgehalten wird, so dass die Integrationsrichtung, entgegen der bisherigen Annahme, vom festen Punkte zur festen Curve hinführt.

Die Ausdehnung des Feldes, innerhalb dessen die Curven \(\mathfrak{L}\) verlaufen müssen, haben wir in § 16 so beschränkt, dass die Voraussetzungen a), b) von Punkten oder Elementen des Bogens \(\mathfrak{C}\) auf alle Extremalen des Feldes übertragen werden können, ebenso in § 15, um zu erreichen, dass die Curven \(u=\text{const.}\) regulär bleiben und jede der Extremalen des Feldes nur einmal schneiden. Wenn diese durch Beschränkung des Feldes stets zu erreichenden Eigenschaften in einer speciellen Aufgabe für ein bestimmtes Feld von endlicher Ausdehnung nachweisbar sind, so gilt unsere Argumentation für jede in diesem Felde verlaufende Curve \(\mathfrak{L}\), und liefert dann mehr als den Nachweis des Extremums; denn letzteres ist schon gesichert, wenn nur ein Feld von beliebig kleiner Ausdehnung construirt ist.

\NFolio{K}{60}Die wichtigsten der erhaltenen Resultate fassen wir in folgender Weise zusammen. 1. Jacobi'sche Bedingung. Ein nirgends singuläres Stück einer Extremale mit den Endpunkten 0, 2 sei mit einem Felde umgeben. 2. \Example{42}Legendre'sche Bedingung. Entweder a) in allen Elementen des Bogens 02, der in der Richtung von 0 nach 2 hin durchlaufen werde, oder b) in allen von Punkten desselben ausgehenden Linienelementen habe die Grösse \(F_1\) oder \(f_{pp}dx\) ein festes Vorzeichen, ohne zu verschwinden, und sei \(F\) regulär und von Null verschieden. Dann liefert der Bogen 02 ein Extremum des Integrals \(J\), sowohl im Vergleich zu allen Curven \(\mathfrak{L}\) mit denselben Endpunkten, als auch zu allen, welche die vom Punkte 0 ausgehende, von den Extremalen des Feldes transversal durchschnittene Curve \(\mathfrak{C}_0\) mit dem Punkte 2 verbinden. Das starke oder schwache Extremum ist gesichert, je nachdem die Voraussetzung b) oder a) gemacht wird; ein Maximum oder Minimum tritt ein, je nachdem \(F_1\) negativ oder positiv ist.

\Sect{18}

\textbf{Beispiele. Aufgabe I (§ 9).} Man hat hier
\[Fdt=\sqrt{x'^2+y'^2}\,dt,\]
die Quadratwurzel ist positiv, also
\[y'^2F_1=F_{x'x'}=\frac{\partial}{\partial x'} \left(\frac{x'}{\sqrt{x'^2+y'^2}}\right) =\frac{y'^2}{\left(\sqrt{x'^2+y'^2}\right)^3},\]
\[F_1=\left(\frac{1}{\sqrt{x'^2+y'^2}}\right)^3\]
mit ebenfalls positiver Quadratwurzel. Ferner ist
\[Fdt=f\,dx,\quad f=\sqrt{1+p^2},\quad f_{pp}=\left(\frac{1}{\sqrt{1+p^2}}\right)^3,\]
wobei die Quadratwurzel das Vorzeichen von \(dx\) hat, so dass für jedes Bogenelement \(f_{pp}dx\) ebenso wie \(F_1\) positiv ist. Die Legendre'sche Vorzeichenbedingung des starken Minimums ist also erfüllt.

Um zu untersuchen, ob eine gerade Strecke 12 die kürzeste Linie zwischen 1 und 2 liefert, nehmen wir an (Fig. 5), \(\mathfrak{L}\) sei irgend eine Linie 12 von den in § 17 angegebenen Stetigkeitseigenschaften, welche das Bogenintegral \(J_{12}\) ergiebt; die Länge \NFolio{K}{61}der Strecke 12 ist \(\overline{J}_{12}\). Es sei ferner 0 ein Punkt der Geraden 12, der nicht der Linie \(\mathfrak{L}\) angehört und ausserhalb der Strecke 12 liegt; man nehme ihn zum Anfangspunkt der rechtwinkeligen und der Polarcoordinaten, indem man setzt
\[x=t\cos v,\quad y=t\sin v\]
und wähle die Constanten \(\alpha,\beta\) so, dass
\[0<\alpha<\beta\]
und die Curve \(\mathfrak{L}\) ganz im Inneren der Ringfläche zwischen den Kreisen \(t=\alpha\), \(t=\beta\) verläuft. Diese Fläche, welche von den Extremalen \(v=\text{const.}\) genau einfach bedeckt wird, kann als Feld der geraden Strecke 12 betrachtet werden, da in ihr die Grösse
\[\frac{\partial(x,y)}{\partial(t,v)} = \begin{vmatrix} \cos v & \sin v\\ -t\sin v & t\cos v \end{vmatrix} =t\]
von Null verschieden ist.
\FigLine{\Fig{5}}
Den Curven \(\mathfrak{C}_0\) der allgemeinen Theorie entsprechen die Kreise \(t=\text{const.}\), deren jeder die Extremalen des Feldes in je einem Punkte schneidet; \(u\) ist die Länge einer Geraden \(v=\text{const.}\) vom Kreise \(t=\alpha\) an gemessen, somit folgt
\[u+\alpha=t,\quad Fdt=\sqrt{dt^2+t^2dv^2}=\sqrt{du^2+(u+\alpha)^2dv^2} =G(u,v,du,dv),\]
\[g(u,v,s)=\sqrt{1+(u+\alpha)^2s^2},\]
wobei auch die letzte Quadratwurzel positiv ist, da der Ausdruck \(g\) nur für den Fall \(du>0\) gebildet wird. In der Differenz
\[J_{12}-\overline{J}_{12} = \int_{\tau_1}^{\tau_2} \left[ G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right) -\frac{du}{d\tau} \right]d\tau\]
ist der Integrand von selbst positiv, sobald \(\frac{du}{d\tau}\) negativ ist oder verschwindet, was die Theile der Curve \(\mathfrak{L}\) charakterisirt, in welchen der Radius \(t\) abnimmt. Ist \(\frac{du}{d\tau}\) positiv, so kann der Integrand geschrieben werden \NFolio{K}{62}\[\sqrt{1+(u+\alpha)^2s^2}-1\text{\Sic{K-83}},\]
ist also ebenfalls nicht negativ und verschwindet nur für \(s=0\). Wäre an irgend einer Stelle \(s\) von Null verschieden oder der Integrand positiv, so würde nach § 17 dasselbe für eine endliche Strecke der Curve \(\mathfrak{L}\) gelten, die Differenz \(\overline{J}_{12}-J_{12}\) könnte also nur verschwinden, wenn überall \(du\) positiv und \(s=0\) wäre. Von diesem Falle abgesehen, hat man offenbar
\[J_{12}>\overline{J}_{12},\]
womit das starke Minimum nachgewiesen ist, und noch mehr.

Weiter sei \(\mathfrak{C}_1\) irgend eine vom Punkte 1 durchlaufene Curve, so dass \(x_1,y_1\) reguläre Functionen eines Parameters \(v\) sind, \(n\) die Richtung der Normale, welche zur Richtung wachsender \(v\) so liegt, wie die \(+y\)-Axe zur \(+x\)-Axe; setzen wir dann
\[x=\xi(t,v)=x_1+t\cos(nx),\quad y=\eta(t,v)=y_1+t\cos(ny),\]
so ist \(v=\text{const.}\) eine Normale der Curve \(\mathfrak{C}_1\), und man hat
\[\Delta=\frac{\partial(\xi,\eta)}{\partial(t,v)} = \begin{vmatrix} \cos(nx) & \dfrac{dx_1}{dv}+t\,\dfrac{d\cos(nx)}{dv}\\[6pt] \cos(ny) & \dfrac{dy_1}{dv}+t\,\dfrac{d\cos(ny)}{dv} \end{vmatrix}.\]
Ist speciell \(v\) die Bogenlänge auf der Curve \(\mathfrak{C}_1\), so hat man
\[\cos(nx)=-\frac{dy_1}{dv},\quad \cos(ny)=\frac{dx_1}{dv},\]
\[\Delta=-1+t\left( \frac{dx_1}{dv}\frac{d^2y_1}{dv^2} -\frac{dy_1}{dv}\frac{d^2x_1}{dv^2} \right) =-1+\frac{t}{r},\]
wobei \(r\) den \Example{40}Krümmungsradius im Punkte 1 bedeutet, positiv oder negativ genommen, je nachdem der Krümmungsmittelpunkt nach der Richtung \(n\) oder der entgegengesetzten hin liegt.

Nun stimme auf irgend einer Normalen \(v=\text{const.}\) die Richtung von 1 nach dem Punkte 2 hin mit \(n\) überein, so dass \(t_2\) positiv ist; dann lässt sich die gerade Strecke 12, deren Länge \(t_2\) ist, mit einem Felde umgeben, in welchem \(\Delta\) nicht verschwindet, wenn entweder \(r\) negativ ist oder die Ungleichung
\[0<t_2<r\]
besteht, d. h. immer, wenn die Strecke 12 den Krümmungsmittelpunkt des Punktes 1 nicht enthält (Fig. 6). Die Extremalen \NFolio{K}{63}des Feldes sind die Normalen \(v=\text{const.}\), welche die Curve \(\mathfrak{C}_1\) transversal schneiden. Die allgemeine Theorie ergiebt also, dass die gerade Strecke 12 ein starkes Minimum der Entfernung zwischen \(\mathfrak{C}_1\) und dem Punkte 2 liefert, und kürzer ist als jede im Felde verlaufende Linie \(\mathfrak{L}\) von den oben angegebenen Stetigkeitseigenschaften, welche von der Curve \(\mathfrak{C}_1\) zum Punkte 2 führt. Die Grösse \(u\) ist der normale Abstand von der Curve \(\mathfrak{C}_1\); und man erhält leicht die Formel
\FigLine{\Fig{6}}
\[\sqrt{dx^2+dy^2} = \sqrt{du^2+(u-r)^2dv^2} =G(u,v,du,dv)\text{\Sic{K-84}},\]
an welche sich dieselben Schlüsse knüpfen lassen wie an die frühere Transformation des Bogenelementes.

\textbf{Aufgabe III (§ 9).} Ist in der \(wy\)-Ebene \(\mathfrak{L}\) irgend eine vom Punkte 0 in der Halbebene \(y>0\) zur \(w\)-Axe gezogene Linie von der Länge \(l\), längs deren \(w,y\) als Functionen eines Parameters \(\tau\) die Eigenschaften von \(\varphi(\tau)\) (§ 17) haben, so ist nachzuweisen, dass das Flächenintegral kleiner ist als die Fläche des Halbkreises von der Länge \(l\). Wenn \(\frac{dw}{d\tau}\) streckenweise negativ ist, so betrachten wir die Curve \(\mathfrak{L}^0\), welche durch die Gleichungen
\[y=\int_{\tau_0}^{\tau}\frac{dy}{d\tau}\,d\tau,\quad w=\int_{\tau_0}^{\tau}\left|\frac{dw}{d\tau}\right|\,d\tau\]
definirt ist; diese hat, wenn \(\tau\) dasselbe Intervall wie auf der Curve \(\mathfrak{L}\) durchläuft, ebenfalls die Länge \(l\) und dieselben Stetigkeitseigenschaften, da, wie man leicht sieht, \(|\varphi(\tau)|\) die in § 17 für \(\varphi(\tau)\) geforderten Eigenschaften ebenfalls besitzt. Das Flächenintegral der Curve \(\mathfrak{L}^0\) ist endlich und besteht nur aus positiven Elementen; man hat offenbar \NFolio{K}{64}\[\int_{\tau_0}^{\tau}y\left|\frac{dw}{d\tau}\right|\,d\tau \geqq \int_{\tau_0}^{\tau}y\frac{dw}{d\tau}\,d\tau,\]
d. h. die von der Curve \(\mathfrak{L}^0\) mit der \(w\)-Axe begrenzte Fläche ist nicht kleiner als die von der Curve \(\mathfrak{L}\) begrenzte. Es braucht also nur gezeigt zu werden, dass erstere kleiner ist als die Fläche des oben bezeichneten Halbkreises; dabei haben wir jetzt den Vortheil, dass in dem Integral
\[J=\int y\sqrt{1-p^2}\,dx=\int y\,dw\]
die Quadratwurzel stets positiv zu nehmen ist. Der Curve \(\mathfrak{L}^0\) entspricht in der \(xy\)-Ebene eine Curve \(\mathfrak{L}_0\), längs deren, da \(x\) der Bogen der Curve \(\mathfrak{L}^0\) ist, überall
\[\frac{dx}{d\tau}>0,\quad -1\leqq\frac{dy}{dx}\leqq +1;\quad x>0,\quad 0\leqq y\leqq x; \tag{43}\]
es ist also gar nicht nöthig, in der \(xy\)-Ebene ein starkes Extremum nachzuweisen, sondern nur die durch diese Ungleichungen charakterisirten Curven sind zum Vergleich heranzuziehen. Die Legendre'sche Bedingung des Maximums ist für alle in Betracht kommenden Curven \(\mathfrak{L}_0\) insofern erfüllt, als für diese die Grösse
\FigLine{\Fig{7}}
\[f_{pp}\,dx=\frac{-y\,dx}{\left(\sqrt{1-p^2}\right)^3}\]
negativ ist.

Derjenige Octant der \(xy\)-Ebene (Fig. 7), in welchem nach den letzten Ungleichungen (43) die Curve \(\mathfrak{L}_0\) liegt, wird nun von den Extremalen
\[y=a\sin\frac{x}{a},\quad a>0,\quad p=\cos\frac{x}{a},\]
auf deren jeder man
\[0\leqq\frac{x}{a}\leqq\pi \tag{44}\]
annimmt, genau einfach bedeckt; denn hält man \(x\) fest, so ist
\[\frac{\partial y}{\partial a} =\sin\frac{x}{a}-\frac{x}{a}\cos\frac{x}{a}\]
\NFolio{K}{65}wegen der für \(x\) geltenden Ungleichung (44) stets positiv. Für \(a=0\)\Sic{K-16} hat man \(y=0\), für \(a=\infty\) dagegen \(y=x\); der Punkt \((x,y)\) durchläuft also alle jenem Octanten angehörigen Punkte der Geraden \(x=\text{const.}\) und jeden einmal, wenn \(a\) alle positiven Werthe\Sic{K-17} durchläuft. Man kann ferner \(x=t\) setzen und hat dann
\[\Delta=\frac{\partial(x,y)}{\partial(t,a)} =\frac{\partial y}{\partial a},\]
welche Grösse, wie bemerkt, positiv ist, so lange \(y\) nicht verschwindet oder \(=x\) wird. Entsprechen den Werthen \(x=0\) und \(x=a\pi\) die Punkte 0, 3, so ist jeder Theil des Extremalenbogens 03, der keinen der Endpunkte enthält, mit einem Felde umgeben; die Endpunkte selbst erfordern insofern besondere Betrachtung, als in ihnen \(p=\pm1\), die Function \(F\) also singulär wird.

Setzen wir gemäss der allgemeinen Theorie im Falle, dass sich die Curve \(\mathfrak{C}_0\) in den Punkt 0 zusammenzieht,
\[u=\int_0^x y\sqrt{1-p^2}\,dx =a\int_0^x\sin^2\frac{x}{a}\,dx =\frac{ax}{2}-\frac{a^2}{2}\sin\frac{x}{a}\cos\frac{x}{a},\]
wobei das positive Vorzeichen der Quadratwurzel benutzt ist, so verificirt man leicht mittelst der Ausdrücke
\[F=y\sqrt{x'^2-y'^2},\quad F_{x'}=\frac{yx'}{\sqrt{x'^2-y'^2}},\quad F_{y'}=\frac{-yy'}{\sqrt{x'^2-y'^2}}\]
die Gleichungen
\[\frac{\partial u}{\partial a} = F_{x'}\frac{\partial x}{\partial a} + F_{y'}\frac{\partial y}{\partial a}, \quad du=F_{x'}\,dx+F_{y'}\,dy.\]
Dieses Differential \(du\) kann nun auf keiner Curve \(\mathfrak{L}_0\) zwischen 0 und 3 verschwinden oder negativ werden; denn bezieht sich \(d\) auf den Fortgang längs der Curve \(\mathfrak{L}_0\), dagegen \(x',y',p\) auf die Extremale des Feldes, so würde sich, da \(dx\) positiv ist, und für die Extremale \(x=t\) gesetzt, also \(F_{x'}\) als positiv angesehen werden kann, ergeben
\[F_{x'}+F_{y'}\frac{dy}{dx}\leqq0,\quad 1+\frac{F_{y'}}{F_{x'}}\frac{dy}{dx}\leqq0,\quad p\frac{dy}{dx}\geqq1,\]
was nach der zweiten Ungleichung (43) und dem oben angegebenen Werthe von \(p\) nur für \(p=\pm1\), also in den Punkten der \(x\)-Axe eintreten kann. Die Grösse \(du:d\tau\) ist daher zwischen \NFolio{K}{66}den Punkten 0 und 3 stets positiv, so dass man überall setzen kann
\[dJ_{02}=du\left[1+\frac{s^2}{2}\,g_{ss}(u,v,\theta s)\right],\]
woraus bei der oben erkannten Beschaffenheit des Ausdrucks \(f_{pp}dx\) folgt
\[\frac{d(J_{02}-u)}{d\tau}<0.\]

Die Transformation des Differentials \(dJ_{02}\) in die Variablen \(u,v\) wird unmöglich, wenn
\[dw=0,\quad dx=\pm dy,\]
da dann der Integrand \(F\) singulär ist. Trotzdem bleibt an solchen Stellen, wie die ursprüngliche Definition
\[J=\int y\,\frac{dw}{d\tau}\,d\tau\]
lehrt, \(J_{02}\) eine Function \(\varphi(\tau)\) im Sinne des § 17. Dabei verschwindet offenbar \(dJ_{02}:d\tau\), und für \(du\) findet man
\[du=dx(F_{x'}\pm F_{y'})=a\,dx\left(1\pm\cos\frac{x}{a}\right)\text{\Sic{K-85}},\]
so dass \(d(u-J_{02})\) auch jetzt positiv bleibt. Die Grösse \(u-J_{02}\) wächst also, wenn der Punkt 2 längs der Curve \(\mathfrak{L}_0\) von 0 nach 3 hin läuft.

Nähere Untersuchung erfordert wegen der Singularität des Punktes 0 der Anfangswerth von \(u\). Derselbe ist zunächst offenbar Null, wenn die Ungleichung
\[\left.\left(\frac{dy}{d\tau}:\frac{dx}{d\tau}\right)\right|^0<1\]
besteht; dann bleibt nämlich die Grösse \(a\), da sie nur für \(x=y\) unendlich wird, bei der Annäherung an den Punkt 0 längs der Curve \(\mathfrak{L}_0\) unter einer endlichen Grenze; der Ausdruck für \(u\) zeigt daher unmittelbar, dass \(u\) mit \(x\) gegen die Grenze Null convergirt. Hat man dagegen die Gleichungen
\[\left.\left(\frac{dy}{d\tau}:\frac{dx}{d\tau}\right)\right|^0=1,\quad \lim_{\tau=\tau_0}\frac{y}{x}=1,\]
so lehrt die zur Definition von \(a\) dienende Gleichung, d. h. wenn man setzt
\[\varphi(z)=\frac{\sin z-z}{z},\]
\NFolio{K}{67}die Gleichung
\[\frac{y}{x}=1+\varphi\left(\frac{x}{a}\right),\]
dass man haben muss
\[\left.\varphi\left(\frac{x}{a}\right)\right|^0=0.\]
Nun ist die Grösse \(\varphi(z)\) negativ, so lange \(z\) zwischen 0 und \(\pi\) liegt; hieraus folgt, da die Ungleichung (44) besteht, dass

\[\varphi\left(\frac{x}{a}\right)\]
nur dann verschwindet, wenn die Gleichung
\[\frac{x}{a}=0\]
besteht, welche somit für den Punkt 0 bewiesen ist. Dies gilt offenbar auch dann, wenn die Curve \(\mathfrak{L}_0\) ein endliches Stück mit der Geraden \(y=x\) gemein hat und 0 den Punkt bedeutet, in welchem sich die Gerade und die Curve trennen. Substituirt man den erhaltenen Werth \(\frac{x}{a}\) in die Gleichung
\[u=\frac{a^2}{4}\left\{\frac{2x}{a}-\sin\frac{2x}{a}\right\} = \frac{1}{4}\left\{ \frac{(2x)^2}{3!}\cdot\frac{2x}{a} - \frac{(2x)^2}{5!}\left(\frac{2x}{a}\right)^3 +\cdots \right\},\]
so sieht man, dass auch in diesem Falle die Grösse \(u\) als Function von \(\tau\) mit dem Werthe 0 an der Stelle 0 beginnt. Da nun dasselbe von \(J_{02}\) offenbar gilt, so hat man auch
\[\left.u-J_{02}\right|^{\tau_0}=0,\]
die Differenz \(u-J_{02}\) ist also, da sie wächst, positiv, sobald der Punkt 2 den Bogen \(\mathfrak{L}_0\) entlang laufend die Gerade \(y=x\) verlassen hat; ebenso ist auch der Grenzwerth
\[\left.u\right|^3-J_{03}=\overline{J}_{03}-J_{03}\]
positiv. Die Linien \(\mathfrak{L}\) und \(\mathfrak{L}^0\) umschliessen also mit der \(w\)-Axe eine kleinere Fläche als der Halbkreis von derselben Länge.

Der Satz, dass eine geschlossene Curve stets eine kleinere Fläche umschliesst, als ein Kreis von derselben Länge, folgt aus dem erhaltenen Resultate unmittelbar, wenn die Curve durch zwei ihrer Punkte 1 und 2 so in zwei gleich lange Stücke zerlegt werden kann, dass die gerade Strecke 12 ganz im Inneren verläuft; dieselbe kann dann mit der \(w\)-Axe identificirt werden.

\textbf{Aufgabe VI (§ 11).} Jedes Stück einer Extremale, welches den Rückkehrpunkt nicht enthält, kann man mit einem Felde \NFolio{K}{68}umgeben, indem man z. B. in den Gleichungen (17) die Grösse \(a\) constant setzt und \(b\) allein variiren lässt. Die Extremalen des Feldes sind dann Curven, die eine aus der anderen durch Verschiebung parallel der \(x\)-Axe hervorgehen; man hat daher, indem man \(t=p\) setzt, die Gleichungen
\[\frac{\partial x}{\partial b}=1,\quad \frac{\partial y}{\partial b}=0,\quad \Delta=-\frac{dy}{dp},\]
und \(\Delta\) kann nach (18) nur im Rückkehrpunkte verschwinden. Man findet ferner
\[f_{pp}\,dx=-\frac{2yp(p^2-3)}{(1+p^2)^3}\,dx.\]
Diese Grösse nimmt in Bogenelementen entgegengesetzter Richtung auch entgegengesetzte Werthe an, da der erste Fall des § 3 vorliegt. Die Legendre'sche Vorzeichenbedingung für das starke Extremum ist also nicht erfüllt, wohl aber die für das schwache Extremum, da \(p^2-3\) nur im Rückkehrpunkte das Zeichen wechselt. Ein Stück der Extremale, welches diesen nicht enthält, liefert daher ein schwaches Maximum oder Minimum, je nachdem es der einen oder anderen der Hälften angehört, in welche die Curve durch den Rückkehrpunkt zerlegt wird. Hat man \(p^2<3\), so ist das gesuchte Minimum vorhanden.

\textbf{Aufgabe VII (§ 11).} Bei Einführung neuer Variablen \(u,v\) hat man eine Transformation von der Form
\[\sqrt{E\,d\varphi^2+2F\,d\varphi\,d\psi+G\,d\psi^2} = \sqrt{E^0\,du^2+2F^0\,du\,dv+G^0\,dv^2} = du\sqrt{E^0+2F^0s+G^0s^2};\]
die Gleichungen
\[g(u,v,0)=1,\quad g_s(u,v,0)=0\]
ergeben daher
\[E^0=1,\quad F^0=0.\]
Dabei folgt aus dem Zusammenhange zwischen \(E,E^0,F,\ldots\) und den Ableitungen der rechtwinkeligen Coordinaten nach \(\varphi,\psi,u,v\) die Gleichung
\[E^0G^0-F^0F^0=(EG-F^2)\left(\frac{\partial(\varphi,\psi)}{\partial(u,v)}\right)^2\]
oder, wenn
\[G^0=m^2\]
gesetzt wird,
\[\Delta=\frac{\partial(\varphi,\psi)}{\partial(u,v)} =\frac{m}{\sqrt{EG-F^2}}.\]
\NFolio{K}{69}Die in § 17\Sic{K-18} betrachtete besondere Form des Integranden ist also die Gauss'sche Form des Linienelementes
\[\sqrt{du^2+m^2dv^2},\]
und die zu einer gegebenen Linie senkrechten geodätischen Linien bilden in der Umgebung einer von ihnen ein Feld, so lange \(m\) endlich und von Null verschieden ist.

Die Legendre'sche Bedingung des starken Minimums ist erfüllt, da in der Bezeichnung des § 11
\[\frac{\partial^2\Phi}{\partial\varphi'^2} = \frac{E}{\Phi} - \frac{(E\varphi'+F\psi')^2}{\Phi^3} = \frac{EG-F^2}{\Phi^3}\,\psi'^2,\]
und diese Grösse stets positiv ist.

\Sect{19}

Die rechten Seiten der für \(u\) geltenden Gleichungen
\[\frac{\partial u}{\partial x}=F_{x'},\quad \frac{\partial u}{\partial y}=F_{y'}\]
hängen nur von dem Verhältniss \(y':x'\) ab; eliminirt man dasselbe, so ergiebt sich eine partielle Differentialgleichung erster Ordnung für \(u\), die wir als die Jacobi-Hamilton'sche bezeichnen wollen. Ist \(U\) irgend eine Lösung derselben, so kann man von den Gleichungen
\[\frac{\partial U}{\partial x}=F_{x'},\quad \frac{\partial U}{\partial y}=F_{y'}, \tag{45}\]
die erste ansetzen und zur Bestimmung des Werthes \(y':x'\) benutzen; die zweite ist dann von selbst erfüllt. Die erste Gleichung kann, indem man \(U\) als gegeben ansieht, als gewöhnliche Differentialgleichung zwischen \(x\) und \(y\) aufgefasst werden, deren Integral
\[\varphi(x,y,a)=0 \tag{46}\]
sei und durch eine einfach unendliche Schar von Curven \(\mathfrak{K}\) dargestellt wird. Bezeichnet \(D\) den Fortgang längs einer Curve \(U=\text{const.}\), so hat man
\[\frac{\partial U}{\partial x}Dx+\frac{\partial U}{\partial y}Dy=0,\quad F_{x'}Dx+F_{y'}Dy=0;\]
die Curven \(\mathfrak{K}\) liegen also transversal zu den Curven \(U=\text{const.}\) Führt man ferner die Werthe einer beliebigen Function
\[t=\psi(x,y) \tag{47}\]
\NFolio{K}{70}längs einer bestimmten Curve \(\mathfrak{K}\) als Parameter ein, durch dessen Werthe \(x\) und \(y\) bestimmt sind, so ist
\[x'=\frac{\partial x}{\partial t},\quad y'=\frac{\partial y}{\partial t},\]
wobei man sich \(x\) und \(y\) aus den Gleichungen (46) und (47) als Functionen von \(a\) und \(t\) berechnet zu denken hat. Offenbar kann man auf Grund eben dieser Gleichungen auch \(t\) und \(a\) und damit \(x'\) und \(y'\) als Functionen von \(x\) und \(y\) betrachten; bezieht man das Zeichen \(\partial\) auf diese Auffassung, während die Bezeichnung der Ableitungen durch Suffixe ihren bisherigen Sinn behält, so bestehen die Gleichungen
\[\frac{\partial F_{x'}}{\partial y}=\frac{\partial F_{y'}}{\partial x}, \tag{48}\]
\[\begin{aligned} \frac{\partial F_{x'}}{\partial x} &= F_{x'x}+F_{x'x'}\frac{\partial x'}{\partial x} +F_{x'y'}\frac{\partial y'}{\partial x},\\ \frac{\partial F_{y'}}{\partial x} &= F_{y'x}+F_{y'x'}\frac{\partial x'}{\partial x} +F_{y'y'}\frac{\partial y'}{\partial x}. \end{aligned} \tag{49}\]
Weiter folgt, wie in § 16 bemerkt ist, aus der Homogeneität der Functionen \(F_{x'}\), \(F_{y'}\)
\[F_{x'x'}x'+F_{x'y'}y'=0,\quad F_{y'x'}x'+F_{y'y'}y'=0, \tag{50}\]
und hieraus auf Grund der Gleichungen (49), sowie der analogen, in denen nach \(y\) differenzirt ist
\[x'\frac{\partial F_{x'}}{\partial x} +y'\frac{\partial F_{y'}}{\partial x} = x'F_{x'x}+y'F_{y'x}=F_x,\]
\[x'\frac{\partial F_{x'}}{\partial y} +y'\frac{\partial F_{y'}}{\partial y}=F_y.\]
Der Gleichung (48) zu Folge kann man aber den letzten Gleichungen auch folgende Form geben:
\[F_x= \frac{\partial F_{x'}}{\partial x}x' +\frac{\partial F_{x'}}{\partial y}y' =\frac{dF_{x'}}{dt},\]
\[F_y= \frac{\partial F_{y'}}{\partial x}x' +\frac{\partial F_{y'}}{\partial y}y' =\frac{dF_{y'}}{dt},\]
womit erhellt, dass die Curven \(\mathfrak{K}\) Extremalen des Integrals \(J\) sind. Ist also \(V\) irgend eine Lösung der durch Elimination von \(x':y'\) aus den Gleichungen (45) entstehenden partiellen Differentialgleichung, so werden die Curven \(V=\text{const.}\) von einer Schar von Extremalen des Integrals \(J\) transversal geschnitten. Dabei ist offenbar, wenn man längs einer Curve \(\mathfrak{K}\) fortgeht, \NFolio{K}{71}\[dV=(F_{x'}x'+F_{y'}y')\,dt=Fdt,\]
man kann also setzen
\[V=\int Fdt,\]
wobei längs einer Extremale der Schar integrirt ist.

Enthält die Function \(V\) eine Constante \(c\), so besagt die Jacobi-Hamilton'sche Gleichung, dass \(p\) als Function von \(x\) und \(c\)\Sic{K-19} so bestimmt werden kann, dass die Identitäten (45) bestehen. Differenzirt man dieselben nach \(c\), so erhält man
\[\frac{\partial^2 V}{\partial x\,\partial c} = \frac{\partial F_{x'}}{\partial p}\frac{\partial p}{\partial c},\quad \frac{\partial^2 V}{\partial y\,\partial c} = \frac{\partial F_{y'}}{\partial p}\frac{\partial p}{\partial c}.\]
Nun kann man setzen
\[F_{x'}=\psi\left(\frac{y'}{x'}\right)=\psi(p),\]
also folgt
\[F_{x'y'}=\frac{1}{x'}\psi'(p)=\frac{1}{x'}\frac{\partial F_{x'}}{\partial p}\]
und Aehnliches gilt für \(F_{y'}\); man erhält also
\[\frac{\partial^2 V}{\partial x\,\partial c} = x'F_{x'y'}\frac{\partial p}{\partial c},\quad \frac{\partial^2 V}{\partial y\,\partial c} = x'F_{y'y'}\frac{\partial p}{\partial c},\]
und da die Gleichungen (50) gelten
\[x'\frac{\partial^2V}{\partial x\,\partial c} + y'\frac{\partial^2V}{\partial y\,\partial c}=0.\]
Längs jeder einzelnen Curve \(\mathfrak{K}\) besteht also eine Gleichung
\[\frac{\partial V}{\partial c}=b;\]
ist ihre linke Seite nicht constant, so stellt sie die Gesammtheit der Extremalen dar, so dass diese bekannt sind, wenn eine Function \(V\) von den angegebenen Eigenschaften gefunden ist.

Die Verallgemeinerung dieser Theorie liegt nahe und möge für den Fall dreier Variablen angedeutet werden. Die Function \(F(x,y,z,x',y',z')\) sei bezüglich der letzten drei Argumente homogen und von erster Dimension, so dass die Ableitungen \(F_{x'}\), \(F_{y'}\), \(F_{z'}\) nur von \(x,y,z\) und den Verhältnissen
\[p=\frac{y'}{x'},\quad q=\frac{z'}{x'}\]
abhängen. Gelten dann für eine Function \(V\) die Gleichungen
\[\frac{\partial V}{\partial x}=F_{x'},\quad \frac{\partial V}{\partial y}=F_{y'},\quad \frac{\partial V}{\partial z}=F_{z'}, \tag{51}\]
\NFolio{K}{72}sowie die hieraus durch Elimination von \(p\) und \(q\) folgende Jacobi-Hamilton'sche Differentialgleichung, so hat man, indem man die Differentiation \(\partial\) ähnlich wie oben versteht,
\[\frac{\partial F_{x'}}{\partial y}=\frac{\partial F_{y'}}{\partial x},\quad \frac{\partial F_{y'}}{\partial z}=\frac{\partial F_{z'}}{\partial y},\quad \frac{\partial F_{z'}}{\partial x}=\frac{\partial F_{x'}}{\partial z};\]
hieraus folgt
\[\frac{\partial F_{x'}}{\partial x}x' +\frac{\partial F_{y'}}{\partial x}y' +\frac{\partial F_{z'}}{\partial x}z' = \frac{\partial F_{x'}}{\partial x}x' +\frac{\partial F_{x'}}{\partial y}y' +\frac{\partial F_{x'}}{\partial z}z'\]
nebst zwei analogen Gleichungen; dieselben ergeben, verbunden mit den Gleichungen, welche den unter (49) und (50) angeführten entsprechen,
\[F_x-\frac{dF_{x'}}{dt}=0,\quad F_y-\frac{dF_{y'}}{dt}=0,\quad F_z-\frac{dF_{z'}}{dt}=0.\]
Fasst man daher zwei der Gleichungen (51) als gewöhnliche Differentialgleichungen zwischen \(x,y,z\) auf, so sind die ihre Integrale darstellenden Curven Extremalen des Integrals \(\int Fdt\). Enthält ferner \(V\) zwei Constante \(c_1,c_2\), so ergeben die Gleichungen (51)
\[\frac{\partial^2V}{\partial x\,\partial c_1} = \frac{\partial F_{x'}}{\partial p}\frac{\partial p}{\partial c_1} + \frac{\partial F_{x'}}{\partial q}\frac{\partial q}{\partial c_1} = x'\left( F_{y'x'}\frac{\partial p}{\partial c_1} + F_{z'x'}\frac{\partial q}{\partial c_1} \right)\]
nebst zwei ähnlichen Gleichungen, aus welchen sich nach den analogen der Gleichungen (50) ergiebt
\[x'\frac{\partial^2V}{\partial x\,\partial c_{\mathfrak{a}}} + y'\frac{\partial^2V}{\partial y\,\partial c_{\mathfrak{a}}} + z'\frac{\partial^2V}{\partial z\,\partial c_{\mathfrak{a}}} =0,\quad \mathfrak{a}=1,2.\]
Die Gleichungen
\[\frac{\partial V}{\partial c_1}=b_1,\quad \frac{\partial V}{\partial c_2}=b_2\]
stellen also die Extremalen des Integrals \(\int Fdt\) dar. Enthält dasselbe \(n+1\) Grössen \(x,y,z,\ldots\), so muss \(V\) mit \(n\) willkürlichen Constanten behaftet sein, damit es zur Darstellung aller Extremalen dienen könne.

\textbf{Beispiel.} Ist \(x\) die Zeit, \(y,z,\ldots\) die unabhängigen Parameter eines Massensystems, und setzt man
\[p=\frac{dy}{dx},\quad q=\frac{dz}{dx},\ldots,\]
so ist das \Example{29}Hamilton'sche Princip meistens eine Gleichung von der Form \NFolio{K}{73}\[\delta\int H(x,y,z,\ldots,p,q,\ldots)\,dx=0,\]
wobei zwischen zwei gegebenen Werthsystemen \((x,y,z,\ldots)\) zu integriren ist; \(H\) heisst nach Helmholtz das kinetische Potential. Will man das Integral auf die Form
\[\int Fdt\]
bringen, so hat man zu setzen
\[p=\frac{y'}{x'},\quad q=\frac{z'}{x'},\ldots,\quad F=x'H(x,\ldots,p,q\ldots),\]
so dass
\[F_{x'}=H-p\frac{\partial H}{\partial p}-q\frac{\partial H}{\partial q}-\cdots,\quad F_{y'}=\frac{\partial H}{\partial p},\quad F_{z'}=\frac{\partial H}{\partial q},\ldots\]

Die Jacobi-Hamilton'sche Gleichung entsteht daher durch Elimination von \(p,q,\ldots,\) aus den Gleichungen
\[\frac{\partial V}{\partial x} = H-p\frac{\partial H}{\partial p} -q\frac{\partial H}{\partial q}-\cdots,\quad \frac{\partial V}{\partial y} = \frac{\partial H}{\partial p},\ldots \tag{52}\]
Kommt die Zeit \(x\) in \(H\) nicht explicit vor, so besteht für die Extremalen die Gleichung
\[F_{x'}=\text{const.},\quad p\frac{\partial H}{\partial p} + q\frac{\partial H}{\partial q} +\cdots-H=-h, \tag{53}\]
und \(h\) ist die verallgemeinerte Constante der lebendigen Kraft. Da sich nun auch in den Gleichungen (52) die Grössen \(p,q,\ldots,\) auf die Extremalen beziehen, so hat man
\[\frac{\partial V}{\partial x}=h,\quad V=hx+W,\]
wobei \(W\) die Zeit nicht explicit enthält, und den Gleichungen
\[\frac{\partial W}{\partial y} = \frac{\partial H}{\partial p},\quad \frac{\partial W}{\partial z} = \frac{\partial H}{\partial q},\ldots\]
genügt. Ist \(n+1\) die Anzahl der Grössen \(x,y,\ldots\), so dass das System \(n\) Grade der Bewegungsfreiheit hat, und sind \(n-1\) Constante \(c_1,c_2,\ldots,c_{n-1}\) in \(W\) enthalten, so werden die Bewegungen des Systemes durch die folgenden Gleichungen dargestellt:
\[\frac{\partial V}{\partial c_1}=\frac{\partial W}{\partial c_1}=b_1,\quad \frac{\partial V}{\partial c_2}=\frac{\partial W}{\partial c_2}=b_2,\ldots,\quad \frac{\partial V}{\partial h}=x+\frac{\partial W}{\partial h}=x_0,\]
in welchen rechts willkürliche Constante stehen.

Diese Betrachtung ist von der Form der Function \(H\) unabhängig. Hat man speciell \NFolio{K}{74}\[-H=T+U\]
und ist \(T\) eine quadratische Form der Grössen \(p,q,\ldots\), \(U\) aber von diesen frei, so geht die Gleichung (53), da jetzt
\[2T=p\frac{\partial T}{\partial p}+q\frac{\partial T}{\partial q}+\cdots,\]
in die gewöhnliche Gleichung der lebendigen Kraft über:
\[T=U+h.\]

\Sect{20}

Wie in § 14, dessen Voraussetzungen jetzt allein festgehalten werden sollen, sei \(\mathfrak{C}_0\) eine beliebige reguläre Curve (Fig. 8), welche, von \(\mathfrak{C}\) ausgehend, den Extremalen des Feldes unter einem nicht verschwindenden Winkel begegnet und vom Punkte 0 durchlaufen wird; 12 sei irgend ein den Punkt 0 nicht enthaltendes Stück der Curve \(\mathfrak{C}\).
\FigLine{\Fig{8}}
Die Punkte 1 und 2 seien durch eine weitere dem Felde angehörige Curve \(\mathfrak{L}\) verbunden, längs deren der Punkt 3 von 1 nach 2 laufe. Diese Curve habe die Eigenschaften der in § 17 ebenso bezeichneten, so dass \(x_3,y_3\) Functionen eines Parameters \(\tau\) sind, welche zu den dort untersuchten \(\varphi(\tau)\) gehören; der Parameter \(\tau\) wachse in der Richtung von 1 nach 2 hin. Durch jede Lage des Punktes 3 geht dann eine bestimmte Extremale des Feldes, deren Parameter \(a\) ebenso wie das auf ihr dem Punkte 3 entsprechende Argument \(t\) nach § 14 reguläre Functionen von \(x_3,y_3\) sind. Diese Extremale schneidet auf der Curve \(\mathfrak{C}_0\) einen Punkt 0 aus, dessen Coordinaten ebenso wie das ihr zugehörige Argument \(t_0\) nach § 14 reguläre Functionen von \(a\) und bei hinreichender Beschränkung des Feldes, sowie des Curvenstückes \(\mathfrak{C}_0\) eindeutig bestimmt sind. Setzt man daher
\[\omega(a)= F(\xi,\eta,\xi_t,\eta_t)\frac{dt_0}{da} +F_{x'}(\xi,\ldots,\eta_t)\xi_a +F_{y'}(\xi,\ldots,\eta_t)\eta_a\bigg|^0,\]
so ist dieser Ausdruck eine reguläre Function von \(a\); wenn wiederum
\[u=\overline{J}_{03}\]
\NFolio{K}{75}gesetzt wird, lehrt die Formel (31)
\[\frac{\partial u}{\partial a} = \frac{\partial\overline{J}_{03}}{\partial a} = -\omega(a)+F_{x'}(\xi,\ldots,\eta_t)\xi_a +F_{y'}(\xi,\ldots,\eta_t)\eta_a\bigg|^3,\]
und wenn der Punkt 3 auf einer bestimmten Extremale 03 beweglich gedacht wird, ergiebt sich unmittelbar
\[\frac{\partial u}{\partial t}=F(\xi,\eta,\xi_t,\eta_t)\bigg|^3.\]

Nun sind \(a,t\) ebenso wie \(x_3,y_3\) Functionen von \(\tau\), welche zu den in § 17 durch \(\varphi(\tau)\) bezeichneten gehören; bezieht sich daher jede Differentiation nach \(\tau\) stets auf vordere Ableitungen, so ergeben die letzten beiden Gleichungen
\[\frac{d\overline{J}_{03}}{d\tau} = -\omega(a)\frac{da}{d\tau} +F_{x'}(\xi,\ldots,\eta_t)\frac{dx}{d\tau} +F_{y'}(\xi,\ldots,\eta_t)\frac{dy}{d\tau}\bigg|^3.\]
Ferner genügt das längs der Curve \(\mathfrak{L}\) gebildete Integral \(J_{32}\), welches als Function von \(\tau\) ebenfalls den Charakter von \(\varphi(\tau)\) hat, der Gleichung
\[\frac{dJ_{32}}{d\tau} = -F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\bigg|^3,\]
man erhält daher, indem man \(\xi_t,\eta_t\) durch \(x',y'\) ersetzt,
\[\frac{d(\overline{J}_{03}+J_{32})}{d\tau} = -\omega(a)\frac{da}{d\tau} +F_{x'}(x,y,x',y')\frac{dx}{d\tau}\]
\[\qquad +F_{y'}(x,y,x',y')\frac{dy}{d\tau} -F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right).\]
Die Summe der letzten drei Glieder heisse \(\mathscr{E}\) oder genauer
\[\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right).\]

Liegt nun der Punkt 3 speciell in seiner Anfangslage 1 und seiner Endlage 2, so sind die entsprechenden Werthe der Summe \(\overline{J}_{03}+J_{32}\)
\[\overline{J}_{01}+J_{12},\quad \overline{J}_{02}=\overline{J}_{01}+\overline{J}_{12},\]
somit folgt für die Differenz beider
\[\overline{J}_{12}-J_{12} = \int_{\tau_1}^{\tau_2} \frac{d(\overline{J}_{03}+J_{32})}{d\tau}\,d\tau = -\int_{\tau_1}^{\tau_2}\omega(a)\frac{da}{d\tau}\,d\tau +\int_{\tau_1}^{\tau_2}\mathscr{E}\,d\tau.\]
Der erste Summand rechts verschwindet aber; denn setzt man
\[\int \omega(a)\,da=\zeta(a),\]
\NFolio{K}{76}so ist \(\zeta\) ebenfalls eine für \(a=a_0\) reguläre Function, und man hat
\[\int_{\tau_1}^{\tau_2}\omega(a)\frac{da}{d\tau}\,d\tau = \int_{\tau_1}^{\tau_2}\frac{d\zeta(a)}{d\tau}\,d\tau = \zeta(a)\bigg|_1^2;\]
diese Grösse hat aber den Werth 0, da \(a\) in den Punkten 1 und 2 denselben Werth \(a_0\) hat. Somit folgt
\[J_{12}-\overline{J}_{12} = -\int_{\tau_1}^{\tau_2} \mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right)d\tau, \tag{54}\]
und die linke Seite hat ein festes Vorzeichen, wenn dasselbe von \(\mathscr{E}\) gilt.

Will man in dem Falle, dass alle Extremalen des Feldes im Punkte 0 zusammenlaufen, gerade den Extremalenbogen 02 prüfen, so ersetzt man nur die Curve \(\mathfrak{C}_0\) durch den festen Punkt 0; die Formel
\[d\overline{J}_{03}=du=F_{x'}\,dx+F_{y'}\,dy, \tag{55}\]
die wir nöthigenfalls durch specielle Betrachtungen bewiesen haben müssen, ergiebt sofort
\[\frac{d(\overline{J}_{03}+J_{32})}{d\tau}=\mathscr{E},\quad J_{02}-\overline{J}_{02} = -\int_{\tau_0}^{\tau_2}\mathscr{E}\,d\tau, \tag{56}\]
so lange nur die zum Vergleich herangezogene Curve \(\mathfrak{L}\) innerhalb der Fläche bleibt, welche die vom Punkte 0 ausgehenden Extremalen einfach bedecken.

Die einfache Formel (55) für \(du\) bleibt nach § 15 auch dann gültig, wenn die Curve \(\mathfrak{C}_0\) von den Extremalen des Feldes transversal geschnitten wird (Fig. 9); dann verschwindet \(\omega(a)\) identisch.
\FigLine{\Fig{9}}
Hiervon machen wir Gebrauch, um mittelst des Ausdruckes \(\mathscr{E}\) auch für das Extremum mit einer variablen Grenze ein Kriterium herzuleiten. Der Punkt 4 liege auf der Curve \(\mathfrak{C}_0\), 2 wie bisher auf der Curve \(\mathfrak{C}\); beide seien durch eine im Felde verbleibende Curve \(\mathfrak{L}\) verbunden, welche vom Punkte 3 in der Richtung von 4 nach 2 hin durchlaufen wird. Dann sind Anfangs- und Endwerth der Summe \(\overline{J}_{03}+J_{32}\) die Grössen
\[J_{42},\quad \overline{J}_{02},\]
\NFolio{K}{77}und man hat wie bisher
\[\frac{d\overline{J}_{03}}{d\tau} = F_{x'}\frac{dx}{d\tau} +F_{y'}\frac{dy}{d\tau}, \quad \frac{dJ_{32}}{d\tau} = -F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\]
also
\[J_{42}-\overline{J}_{02} = -\int_{\tau_4}^{\tau_2}\mathscr{E}\,d\tau. \tag{57}\]

\Sect{21}

Die Grösse \(\mathscr{E}\), durch deren Untersuchung hiernach die Frage nach dem Eintreten des Extremums entschieden werden kann, hängt offenbar von dem Punkte 2\Sic{K-20} \((x,y)\) und den beiden von ihm ausgehenden Linienelementen ab, welche auf der Extremale des Feldes und der Curve \(\mathfrak{L}\) durch den Sinn wachsender Parameter \(t\) und \(\tau\) bestimmt werden. Sind beide Grössen \(x'\) und \(\dfrac{dx}{d\tau}\) von Null verschieden, so dass man setzen kann
\[D x=\frac{dx}{d\tau}\,d\tau,\quad D y=\frac{dy}{d\tau}\,d\tau=\bar{p}\,D x,\quad dy=p\,dx,\]
\[F(x,y,x',y')dt=f(x,y,p)dx,\]
\[F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)d\tau = f(x,y,\bar{p})D x,\]
so ergiebt sich
\[\mathscr{E}\,d\tau = \{f(x,y,p)+(\bar{p}-p)f_p(x,y,p)-f(x,y,\bar{p})\}D x. \tag{58}\]
Zwar kommen die das erstere Linienelement charakterisirenden Grössen \(x'\) und \(y'\) nur in \(F_{x'}\) und \(F_{y'}\) vor, welche Ausdrücke nur von \(x':y'\) abhängen. Daraus kann aber nicht geschlossen werden, dass \(\mathscr{E}\) denselben Werth behält, wenn man das Element der Extremale durch sein entgegengesetztes ersetzt; denn wenn auch \(F\) eine eindeutige Function von \(x'\) und \(y'\) ist, so brauchen (§ 3) doch \(F_{x'}\) und \(F_{y'}\) nicht eindeutige Functionen von \(x':y'\) zu sein. Die Grössen
\[\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\quad \mathscr{E}\left(x,y,-x',-y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
brauchen also nicht gleich, ebenso wenig die Grössen
\[\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\quad \mathscr{E}\left(x,y,x',y',-\frac{dx}{d\tau},-\frac{dy}{d\tau}\right)\]
entgegengesetzt zu sein (Beispiele unten).

\NFolio{K}{78}Die beiden Linienelemente, von denen \(\mathscr{E}\) abhängt, fallen dann und nur dann zusammen, wenn eine positive Grösse \(\alpha\) existirt, welche den Gleichungen
\[x'=\alpha\frac{dx}{d\tau},\quad y'=\alpha\frac{dy}{d\tau} \tag{59}\]
genügt. In diesem Falle hat man
\[F_{x'}(x,y,x',y') = F_{x'}\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\]
\[F_{y'}(x,y,x',y') = F_{y'}\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right);\]
da nun immer
\[\frac{dx}{d\tau}F_{x'}\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
\[+ \frac{dy}{d\tau}F_{y'}\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right) - F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)=0,\]
so folgt
\[\mathscr{E}=0.\]
Wir sagen dann, \(\mathscr{E}\) verschwinde in \emph{ordentlicher} Weise. Nimmt \(\mathscr{E}\) den Werth Null an, ohne dass die Gleichungen (59) mit einem positiven Werthe \(\alpha\) bestehen, so nennen wir das Verschwinden \emph{\Example{68}ausserordentlich}.

Geometrisch kann die Bedeutung der Grösse \(\mathscr{E}\) gekennzeichnet werden, wenn wir vorausnehmen, was wir später (§ 30) beweisen, sonst aber jetzt nicht gebrauchen, dass jedes hinreichend kleine Stück einer Extremale im Allgemeinen mit einem Felde umgeben werden kann. Es seien 78 und 79 die Linienelemente (Fig. 10), welche zu den Werthsystemen \((x,y,dx,dy)\), \((x,y,Dx,Dy)\) gehören;
\FigLine{\Fig{10}}
dann ziehe man in der Richtung 78 eine Extremale, und umgebe sie in der Nähe des Punktes 7 mit einem Felde, dessen Extremalen die durch den Punkt 7 gehende Curve \(\mathfrak{C}^0\), sowie eine Curve 89 transversal schneiden mögen. Erstere werde im Punkte 0 von der durch 9 gehenden Extremale des Feldes geschnitten; dann kann \(\overline{J}_{09}\) oder \(\overline{J}_{78}\) als Differential der von der Curve \(\mathfrak{C}^0\) ab gerechneten Grösse \(u\) im Sinne des \NFolio{K}{79}§ 15 angesehen werden und man hat nach der Formel (34)
\[\overline{J}_{09}=\overline{J}_{78} = F_{x'}(x,y,dx,dy)D x+F_{y'}(x,y,dx,dy)D y.\]
Schneiden sich die Extremalen 78 und 09 in einem Punkte 1, der von 7 aus nach der entgegengesetzten Seite wie 8 liegt, so ist nach § 15
\[\overline{J}_{17}=\overline{J}_{10},\quad \mathscr{E}\,d\tau = \overline{J}_{78}-J_{79} = \overline{J}_{19}-\overline{J}_{17}-J_{79}.\]
Man sieht hieraus, dass die Grösse \(\mathscr{E}d\tau\) vom Coordinatensystem unabhängig ist, was auch durch die in § 16 entwickelte Identität
\[F_{x'}(x,y,dx,dy)D x+F_{y'}(x,y,dx,dy)D y\]
\[= G_{u'}(u,v,du,dv)D u+G_{v'}(u,v,du,dv)D v\]
ersichtlich wird.

Speciell kann man daher das Coordinatensystem so gedreht denken, dass für die zwei Elemente 78 und 79 das Differential \(dx\) dasselbe Vorzeichen hat, d. h. dass beide Elemente nach derselben Seite einer Parallele zur \(y\)-Axe hinweisen. Dann sind
\[p=\frac{dy}{dx},\quad \bar{p}=\frac{dy}{d\tau}:\frac{dx}{d\tau}=D y:D x\]
endliche Grössen, und die Elemente definirt durch die Werthsysteme \((x,y,p,dx)\), \((x,y,\bar{p},dx)\). Ist nun \(F\) für alle vom Punkte \((x,y)\) ausgehenden Bogenelemente regulär, so gilt nach § 5 dasselbe von
\[f(x,y,p)=\frac{F}{x'}\]
für alle Elemente, welche in den von den Richtungen 78 und 79 gebildeten concaven Winkel fallen, da für sie \(x'\) von Null verschieden ist; \(f\) ist also für das Intervall von \(p\) bis \(\bar{p}\) regulär, und man kann, wenn \(\theta\) ein echter Bruch ist, nach (58) setzen
\[f(x,y,\bar{p})=f(x,y,p)+(\bar{p}-p)f_p(x,y,p) +\frac{1}{2}(\bar{p}-p)^2 f_{pp}[x,y,p+\theta(\bar{p}-p)],\]
\[\mathscr{E}d\tau = -\frac{1}{2}(\bar{p}-p)^2 f_{pp}[x,y,p+\theta(\bar{p}-p)]\,dx. \tag{60}\]
Die Grösse \(\mathscr{E}\) hat das feste Vorzeichen von \(-F_1\) und verschwindet nur in \Example{69}ordentlicher Weise, wenn die Legendre'sche Bedingung des starken Extremums erfüllt ist; denn das Product
\[f_{pp}[x,y,p+\theta(\bar{p}-p)]\,dx\]
ist identisch mit der Grösse \(F_1(x,y,dx,dy)dx^4\), welche zu dem durch den Punkt \((x,y)\) gehenden Bogenelemente gehört, dessen Componenten
\[dx,\ [p+\theta(\bar{p}-p)]dx=dy\]
\NFolio{K}{80}sind, womit die ausgesprochene Behauptung bewiesen ist. Wenn jedoch nur die Legendre'sche Bedingung des schwachen Extremums als erfüllt vorausgesetzt wird, hat \(\mathscr{E}\) die bezeichneten beiden Eigenschaften nur, so lange die beiden bestimmenden Elemente 78, 79 von einem in der Integrationsrichtung genommenen Element der Curve \(\mathfrak{C}\) nach Lage und Richtung hinreichend wenig abweichen. Umgekehrt wird man nicht in gleicher Weise vom Zeichen der Grösse \(\mathscr{E}\) auf das der Grösse \(F_1\) schliessen können.

\Sect{22}

Allgemein hat man, wenn \(t\) und \(a\) sich auf den Punkt 3 beziehen, der die Curve \(\mathfrak{L}\) durchläuft,
\[x=\xi(t,a),\quad y=\eta(t,a),\]
\[\frac{dx}{d\tau}=\xi_t\frac{dt}{d\tau}+\xi_a\frac{da}{d\tau},\quad \frac{dy}{d\tau}=\eta_t\frac{dt}{d\tau}+\eta_a\frac{da}{d\tau},\]
\[x'=\xi_t,\quad y'=\eta_t.\]
Wenn nun längs der ganzen Curve \(\mathfrak{L}\) die Grösse \(\mathscr{E}\) in allen Punkten ordentlich verschwände, so würden sich die Gleichungen (59) ergeben, und damit
\[\begin{vmatrix} x' & \dfrac{dx}{d\tau}\\[6pt] y' & \dfrac{dy}{d\tau} \end{vmatrix} = \begin{vmatrix} \xi_t & \xi_a\dfrac{da}{d\tau}\\[6pt] \eta_t & \eta_a\dfrac{da}{d\tau} \end{vmatrix} = \Delta\frac{da}{d\tau}=0.\]
Da nun \(\Delta\) von Null verschieden ist, so folgt für ein endliches Intervall des Arguments \(\tau\):
\[\frac{da}{d\tau}=0.\]
Hieraus folgt, da \(a\) als Function von \(\tau\) die Eigenschaften der in § 17 definirten Function \(\varphi(\tau)\) hat, dass \(a\) längs der ganzen Curve \(\mathfrak{L}\) constant und seinem Anfangswerth \(a_0\) gleich sein muss.

Fällt also die Curve \(\mathfrak{L}\) mit \(\mathfrak{C}\) nicht vollkommen zusammen, ist ferner ein ausserordentliches Verschwinden der Grösse \(\mathscr{E}\) entweder überhaupt oder durch Beschränkungen der Curven \(\mathfrak{L}\) ausgeschlossen, und findet beim ordentlichen Verschwinden längs der Curve \(\mathfrak{L}\) kein Zeichenwechsel statt, so sind die rechten Seiten der Gleichungen (54), (56), (57) in § 20 von Null verschieden und \NFolio{K}{81}festen Vorzeichens. Die Extremalen 12, 02 ergeben also gegenüber den in der angegebenen Weise beschränkten Curven \(\mathfrak{L}\) in der That ein Extremum des Integrals \(J\), und zwar ein Maximum oder Minimum, je nachdem \(\mathscr{E}\) positiv oder negativ ist.

Liegt speciell die Curve \(\mathfrak{L}\) in einer engeren, durch \(\rho\) und \(\rho_1\) nach § 17 definirten Nachbarschaft des Bogens 12 der Curve \(\mathfrak{C}\), so liegt der Winkel einer im Sinne wachsender \(t\) gezogenen Tangente des letzteren mit einer ebensolchen Tangente einer Extremale des Feldes, deren Berührungspunkt von dem der ersteren um weniger als \(\rho\) entfernt ist, unter einer Grenze \(\rho_2\), welche mit \(\rho\) unbeschränkt abnimmt. Nun giebt es zu jeder Tangente der Curve \(\mathfrak{L}\) eine entsprechende des Bogens 12, deren Berührungspunkt von dem ihren auch um weniger als \(\rho\) absteht und mit ihr einen Winkel bildet, der \(\rho_1\) nicht übersteigt; der Winkel der Tangente der Curve \(\mathfrak{L}\) mit der durch ihren Berührungspunkt gehenden Extremale ist also kleiner als \(\rho_1+\rho_2\) und wird bei hinreichender Begrenzung der Nachbarschaft beliebig klein. Um das schwache Extremum zu sichern, braucht also \(\mathscr{E}\) nur für den Fall, dass die beiden seinen Werth bestimmenden Linienelemente gegen einander und gegen ein in der Integrationsrichtung genommenes Element der Curve \(\mathfrak{C}\) beliebig wenig geneigt sind, ein festes Vorzeichen zu haben, und nur in ordentlicher Weise zu verschwinden. Diese Festsetzung kann im Falle a) des § 17 an Stelle der auf \(F_1\) bezüglichen treten, aus welcher sie nach § 21 folgt.

Um ferner aus den Gleichungen (54), (56), (57) des § 20 auf das starke Extremum schliessen zu können, muss erstens der Integrand für beliebig gerichtete Linienelemente des Feldes regulär sein, sodann aber die Grösse \(\mathscr{E}(x,y,x',y',D x,D y)\) die oben bezeichneten Eigenschaften haben, wenn \((D x,D y)\) ein beliebiges, vom Punkte \((x,y)\) ausgehendes Linienelement ist, \(x',y'\) sich aber auf die durch diesen Punkt gehende Extremale des Feldes beziehen. In den früher (§ 17) aufgestellten Kriterien des starken Extremums kann daher die Legendre'sche Bedingung im Falle b) durch die weniger fordernde Weierstrass'sche ersetzt werden, dass die Grösse \(\mathscr{E}(x,y,x',y',D x,D y)\) in allen Punkten eines gewissen, den Bogen 02 umfassenden Gebietes ein festes Vorzeichen besitze und nur verschwinde, wenn die Linienelemente \((x',y')\) und \((D x,D y)\) zusammenfallen.

In beiden Fällen a) und b) kann ferner die in § 16 und 17 \NFolio{K}{82}wesentlich benutzte Forderung, dass der Integrand \(F\) nicht verschwinde, fallen gelassen werden, da die gegenwärtige Entwickelung offenbar von dieser Voraussetzung unabhängig ist.

\Sect{23}

\textbf{Beispiele. Aufgabe I (§ 9).} Man setzt hier mit positiver Quadratwurzel
\[F=\sqrt{x'^2+y'^2},\]
\[\mathscr{E} = \frac{x'}{\sqrt{x'^2+y'^2}}\frac{dx}{d\tau} + \frac{y'}{\sqrt{x'^2+y'^2}}\frac{dy}{d\tau} - \sqrt{\left(\frac{dx}{d\tau}\right)^2+\left(\frac{dy}{d\tau}\right)^2}\]
\[= \sqrt{\left(\frac{dx}{d\tau}\right)^2+\left(\frac{dy}{d\tau}\right)^2} \{\cos(ds,Ds)-1\},\]
wobei \(ds,Ds\) die den positiven Differentialen \(dt,d\tau\) entsprechenden Bogenelemente sind. Die Grösse \(\mathscr{E}\) ist also niemals positiv, und verschwindet nur, wenn \(ds\) und \(Ds\) zusammenfallen. Dasselbe ergiebt die Formel (58) des § 21, wenn man setzt
\[Fdt=\sqrt{1+p^2}\,dx,\quad F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)d\tau = \sqrt{1+\bar{p}^2}\,D x,\]
wobei die Quadratwurzeln das Zeichen des neben ihnen stehenden Differentials haben müssen; man erhält
\[\mathscr{E}d\tau = \left\{\sqrt{1+p^2}+\frac{(\bar{p}-p)p}{\sqrt{1+p^2}}-\sqrt{1+\bar{p}^2}\right\}D x\]
\[= \sqrt{1+\bar{p}^2}\,D x \left\{\frac{\bar{p}p+1}{\sqrt{1+p^2}\sqrt{1+\bar{p}^2}}-1\right\},\]
und auch dieser Ausdruck ist nie positiv, da
\[\sqrt{1+\bar{p}^2}\,D x\]
positiv, die danebenstehende Klammer aber negativ oder Null ist infolge der Ungleichung
\[(1+p\bar{p})^2\leq (1+p^2)(1+\bar{p}^2).\]
Geometrisch bedeutet dieses Resultat nach § 21, dass in einem Dreieck 179, in welchem die Seite 79 im Verhältniss zu den anderen klein ist, die Ungleichung
\[\overline{J}_{19}-\overline{J}_{17}-J_{79}<0 \tag{61}\]
gilt, d. h. die Summe der Seiten 17, 79 ist grösser als 19. Der mittelst des Ausdruckes \(\mathscr{E}\) geführte Beweis für das Eintreten des \NFolio{K}{83}Extremums lässt sich in dieser Aufgabe völlig elementar geometrisch deuten. Sind 145 drei Punkte (Fig. 11) einer Geraden, 7, 9 zwei Lagen des Punktes 2, der eine beliebige Curve 45 von 4 nach 5 hin durchläuft,
\FigLine{\Fig{11}}
so hat man nach (61), indem man Längen gerader Strecken durch \(\overline{J}\) bezeichnet
\[\overline{J}_{17}+J_{75}>\overline{J}_{19}+J_{95},\]
die Grösse \(\overline{J}_{12}+J_{25}\) nimmt also ab, und hat zu Anfang einen grösseren Werth als zu Ende der Bewegung des Punktes 2.

\textbf{Aufgabe II (§ 9).} Die Grösse \(\mathscr{E}\) unterscheidet sich von der für die Aufgabe I erhaltenen nur um den positiven Factor \(y\), die Weierstrass'sche Bedingung des starken Minimums ist also erfüllt.

Führen wir die hyperbolischen Functionen ein und setzen
\[\Cof z=\frac{e^z+e^{-z}}{2},\quad \Sin z=\frac{e^z-e^{-z}}{2},\quad \Tg z=\frac{1}{\Ctg z}=\frac{\Sin z}{\Cof z},\]
wobei die Gleichungen
\[\Cof^2z-\Sin^2z=1,\quad d\Cof z=\Sin z\,dz,\quad d\Sin z=\Cof z\,dz,\]
\[d\Tg z=\frac{dz}{\Cof^2z},\quad d\Ctg z=\frac{-dz}{\Sin^2z}\]
bestehen, so gelten für die Extremalen die Gleichungen
\[y=a\Cof\frac{x-b}{a},\quad p=\Sin\frac{x-b}{a}. \tag{62}\]
Wir fassen speciell diejenigen Extremalen ins Auge, welche die gegebene Curve \(\mathfrak{C}_0\) transversal, d. h. rechtwinkelig (§ 11) schneiden. Die Gleichung dieser Curve sei
\[y_0=f(x_0);\]
dann sind die Constanten der senkrecht schneidenden Extremalen den Gleichungen
\[y_0=a\Cof\frac{x_0-b}{a},\quad 1+p_0f'(x_0)=0\]
unterworfen, oder, wenn
\[u=\frac{x-b}{a},\quad u_0=\frac{x_0-b}{a}\]
gesetzt wird, \NFolio{K}{84}\[f(x_0)=a\Cof u_0,\quad 1+f'(x_0)\Sin u_0=0. \tag{63}\]
Differenzirt man hier und in der ersten Gleichung (62) nach \(x,x_0,a,b\), so ergiebt sich
\[dy=\Sin u\,dx+0\cdot dx_0+(\Cof u-u\Sin u)\,da-\Sin u\,db,\]
\[0=[\Sin u_0-f'(x_0)]\,dx_0+(\Cof u_0-u_0\Sin u_0)\,da-\Sin u_0\,db,\]
\[0= \left[\frac{f'(x_0)}{a}\Cof u_0+f''(x_0)\Sin u_0\right]dx_0 -\frac{f'(x_0)}{a}u_0\Cof u_0\,da -\frac{f'(x_0)}{a}\Cof u_0\,db. \tag{64}\]
Die Determinante der mit \(da,db\) behafteten Glieder in den letzten beiden Gleichungen ist
\[M= \frac{f'(x_0)\Cof u_0}{a} \begin{vmatrix} \Cof u_0-u_0\Sin u_0 & -\Sin u_0\\ -u_0 & -1 \end{vmatrix} = \frac{f'(x_0)\Cof^2u_0}{-a},\]
also von Null verschieden, wenn, was wir voraussetzen wollen, die Curve \(\mathfrak{C}_0\) an der betrachteten Stelle nicht der \(x\)-Axe parallel läuft. Man kann daher \(a\) und \(b\) als reguläre Functionen von \(x_0\) aus den Gleichungen (63) bestimmt denken, und erhält \(y\) durch \(x\) und \(x_0\) ausgedrückt. Da ferner \(y\) längs jeder Kettenlinie eine eindeutige Function von \(x\) ist, kann man \(t=x\) setzen; für die Extremalenschar, welche \(\mathfrak{C}_0\) senkrecht schneidet, erhält man daher
\[\Delta=\frac{\partial(x,y)}{\partial(x,x_0)}=\frac{\partial y}{\partial x_0},\quad dy=p\,dx+\Delta\,dx_0.\]
Aus den Gleichungen (64) ergiebt sich aber, indem man \(da\) und \(db\) durch eine elementare Rechnung eliminirt,
\[M\,dy=M\Sin u\,dx+dx_0(\ldots),\]
wobei der Factor von \(dx_0\) die Determinante der Coëfficienten von \(dx_0,da,db\) in den citirten Gleichungen ist; man hat daher
\[M\Delta= \begin{vmatrix} 0 & \Cof u-u\Sin u & -\Sin u\\[6pt] \Sin u_0-f'(x_0) & \Cof u_0-u_0\Sin u_0 & -\Sin u_0\\[6pt] \dfrac{f'(x_0)}{a}\Cof u_0+f''(x_0)\Sin u_0 & -\dfrac{f'(x_0)}{a}u_0\Cof u_0 & -\dfrac{f'(x_0)}{a}\Cof u_0 \end{vmatrix}.\]
So lange dieser Ausdruck nicht verschwindet, liefert der im Punkte 0 die Linie \(\mathfrak{C}_0\) senkrecht schneidende Extremalenbogen 02 ein starkes Minimum der Rotationsfläche, verglichen mit allen Curven, die \(\mathfrak{C}_0\) mit dem Punkte 2 verbinden.

Berücksichtigt man ferner die zweite Gleichung (63) und setzt \NFolio{K}{85}\[\frac{f''(x_0)}{\left(\sqrt{1+[f'(x_0)]^2}\right)^3} = \frac{f''(x_0)}{(1+\Sin^{-2}u_0)^{3/2}} = f''(x_0)\Tg^3u_0 = \frac{1}{r},\]
so ist \(|r|\) der Krümmungsradius der Curve \(\mathfrak{C}_0\) und man kann schreiben
\[M\Delta = -\frac{\Cof^3u_0}{r\Sin^2u_0} \begin{vmatrix} \Cof u-u\Sin u & \Sin u\\ \Cof u_0-u_0\Sin u_0 & \Sin u_0 \end{vmatrix}\]
\[\qquad +\frac{\Cof^2u_0}{y_0\Sin u_0} \begin{vmatrix} 0 & \Cof u-u\Sin u & -\Sin u\\ \Cof u_0\Ctg u_0 & \Cof u_0-u_0\Sin u_0 & -\Sin u_0\\ -1 & u_0 & 1 \end{vmatrix}.\]
Geht \(\mathfrak{C}_0\) in einen unendlich kleinen Kreis über, so wird \(r=0\), und die Gleichung \(\Delta=0\) erfordert
\[\begin{vmatrix} \Cof u-u\Sin u & \Sin u\\ \Cof u_0-u_0\Sin u_0 & \Sin u_0 \end{vmatrix} =0,\quad \Ctg u-u=\Ctg u_0-u_0\]
oder
\[\frac{y}{p}-x=\frac{y_0}{p_0}-x_0;\]
diese Gleichung drückt aus, dass die Tangenten der Extremale in den Punkten 0 und \((x,y)\) sich auf der \(x\)-Axe schneiden. So lange dies also für keine zwei Tangenten des Bogens 02 eintritt, bilden die durch den Punkt 0 gehenden Extremalen ein Feld jedes Bogens 12, der ein Theil von 02 ist. Da nun die Punkte 0 und 1 einander beliebig nahe rücken können, so folgt, dass jeder Bogen der Extremale, von dessen Tangenten keine zwei sich auf der \(x\)-Axe schneiden, ein Extremum bei festen Endpunkten liefert.

Im allgemeinen Falle einer endlichen Krümmung der Curve \(\mathfrak{C}_0\) hat die Gleichung \(\Delta=0\) die Form
\[A(\Cof u-u\Sin u)+B\Sin u=0,\]
wobei \(A\) und \(B\) allein von \(u_0,y_0\) und \(1:r\) abhängen, und in Bezug auf die letzte Grösse linear sind. Ist \(A\) von Null verschieden, so kann man die Gleichung schreiben
\[\Ctg u-u+\frac{B}{A}=0; \tag{65}\]
die linke Seite hat dann die Ableitung
\[-\frac{1}{\Sin^2u}-1,\]
nimmt also bei wachsenden Werthen von \(u\) beständig ab. Nun findet man leicht \NFolio{K}{86}\[\Ctg(\mp\infty)=\mp1,\quad \Ctg(\pm0)=\pm\infty,\]
die Gleichung (65) hat also eine einzige endliche Wurzel, wenn
\[|B|>|A|,\]
anderenfalls hat sie keine Wurzel\Sic{K-86}. Fixirt man ferner \(u_0\) und \(y_0\), d. h. hält man den Punkt 0 und die Richtung der Curve \(\mathfrak{C}_0\) fest, so kann über die Krümmung dieser Curve so verfügt werden, dass \(B:A\) einen gegebenen Werth erhält; man kann also durch passende Wahl von \(r\) immer erreichen, dass die zur Curve \(\mathfrak{C}_0\) senkrechte Extremale in einem gegebenen Punkte 2 aufhört, mit Sicherheit ein Minimum im Vergleich zu den die Curve \(\mathfrak{C}_0\) mit dem Punkte 2 verbindenden Curven zu liefern.

\textbf{Aufgabe IV (§ 9).} Ist \(\mathfrak{L}\) eine beliebige, in der \(wy\)-Ebene vom Punkte \(w=y=0\) aus durch die Halbebene \(y>0\) zur Linie \(y\)\Sic{K-21} wieder herabsteigende Linie mit den Stetigkeitseigenschaften der ebenso bezeichneten in § 17, und hat der Parameter \(\tau\) im Coordinatenanfangspunkte den Werth \(\tau_0\), so ist, indem \(w\) für das Zeichen \(u\) des § 9 gesetzt wird,
\[x=\int_{\tau_0}^{\tau} y\sqrt{\left(\frac{dw}{d\tau}\right)^2+\left(\frac{dy}{d\tau}\right)^2}\,d\tau \tag{66}\]
mit positiver Quadratwurzel, also sicher
\[x\geq \int_{\tau_0}^{\tau}y\frac{dy}{d\tau}\,d\tau,\quad x\geq \frac{y^2}{2}. \tag{67}\]
Das Gleichheitszeichen gilt nur dann, wenn zwischen \(\tau_0\) und \(\tau\) immer
\[\frac{dw}{d\tau}=0\]
ist. Die entsprechende Curve \(\mathfrak{L}_1\) in der \(xy\)-Ebene liegt also im ersten Quadranten \((x>0,y>0)\) und im Inneren, d. h. auf der concaven Seite der Parabel
\[y^2=2x. \tag{68}\]
Das Innere dieser Parabel wird durch die vom Punkte \(0(x=y=0)\) ausgehenden Extremalen
\[1-\frac{x}{a^2} = \sqrt{1-\left(\frac{y}{a}\right)^2},\quad \frac{x^2}{a^2}=2x-y^2 \tag{69}\]
genau einfach bedeckt, da sich aus diesen Gleichungen ein einziger positiver Werth von \(a^2\) ergiebt, wenn \(x,y\) gegeben sind und \NFolio{K}{87}\(2x-y^2\) positiv ist. Geht die Curve \(\mathfrak{L}\) zuerst ein Stück weit parallel der \(y\)-Axe, so hat die Curve \(\mathfrak{L}_1\) ein entsprechendes Stück 01 mit der Parabel (68) gemein, welches für \(J\) den Beitrag Null ergiebt; ist daher 3 der Endpunkt der Curve \(\mathfrak{L}_1\), also \(y_3=0\), so hat man längs derselben
\[J_{03}=J_{13}. \tag{70}\]
Hat die Curve \(\mathfrak{L}_1\) die Parabel einmal verlassen, so kann sie dieselbe nicht wieder erreichen, da dann \(dw:d\tau\) wenigstens streckenweise von Null verschieden ist, in der Relation (67) also das Gleichheitszeichen nicht mehr gelten kann.

Die Ellipsen (69) bilden ein Feld innerhalb derjenigen Hälfte der Parabel (68), für welche \(y>0\); denn hier ist
\[x=\xi=t,\quad y=\eta=\sqrt{2t-\left(\frac{t}{a}\right)^2},\]
woraus sich ergiebt
\[\Delta=\frac{\partial(\xi,\eta)}{\partial(t,a)} =\frac{\partial y}{\partial a} = \frac{t^2}{a^3}\left(2t-\frac{t^2}{a^2}\right)^{-1/2},\]
ein Werth, der offenbar von Null verschieden ist. Man findet ferner, wenn \(a\) und die Quadratwurzel positiv, und 2 irgend ein Punkt des betrachteten Gebietes ist:
\[u=\overline{J}_{02} = \int_0^x y\sqrt{1-y^2p^2}\,dx = \int_0^x\frac{y^2}{a}\,dx = \frac{x^2}{a}-\frac{x^3}{3a^3} \tag{71}\]
und verificirt leicht, indem man \(dy\) mittelst der Gleichung (69) durch \(dx\) und \(da\) ausdrückt, und \(x',y',p\) auf die Extremalen des Feldes bezieht, die Gleichungen
\[F_{x'}=a,\quad F_{y'}=-ay^2p,\quad du=F_{x'}dx+F_{y'}dy;\]
daraus folgt, wenn der Punkt 2 längs der Curve \(\mathfrak{L}_1\) von 1 bis 3 läuft:
\[d(\overline{J}_{02}+J_{23})=\mathscr{E}\,d\tau,\]
und man hat nach der Formel (58), wenn \(D x\) und \(\bar{p}\) sich auf die Linie \(\mathfrak{L}_1\), \(p\) auf die Extremale bezieht,
\[\mathscr{E}d\tau = y\left\{ \frac{1-y^2p\bar{p}}{\sqrt{1-y^2p^2}} - \sqrt{1-y^2\bar{p}^2} \right\}D x,\]
wobei die Quadratwurzel im Nenner positiv ist. Nun liegt für jede in Betracht kommende Richtung die Grösse \NFolio{K}{88}\[y\frac{dy}{dx} = \frac{dy}{\sqrt{dy^2+dw^2}}\]
zwischen den Grenzen \(\pm1\) und erreicht diese selbst auf der Extremale des Feldes nur für \(y=0\); so lange also \(y\) nicht verschwindet, ist \(y^2p\bar{p}\) ein echter Bruch und die Grösse \(1-y^2p\bar{p}\) positiv. Dasselbe gilt, da \(y\) und \(D x\) positiv sind, von \(\mathscr{E}d\tau\) offenbar, wenn \(\sqrt{1-y^2\bar{p}^2}\) negativ ist; hat diese Grösse einen positiven Werth, so folgt aus der allgemeinen Ungleichung
\[(1-\alpha\beta)^2\geq(1-\alpha^2)(1-\beta^2),\]
dass \(\mathscr{E}d\tau\) nie negativ ist und nur verschwindet, wenn \(p=\bar{p}\), d. h. nur in ordentlicher Weise, da das auf die Extremale bezügliche Differential \(dx\) ebenso wie \(D x\) positiv ist. Besteht die Gleichung
\[1-y^2\bar{p}^{\,2}=0,\]
so ist zwar der in \(x,y\) ausgedrückte Integrand des Integrals \(J\) singulär; die ursprüngliche Definition
\[J=\int y^2\frac{dw}{d\tau}\,d\tau = \int y\sqrt{1-y^2\bar{p}^{\,2}}\frac{dx}{d\tau}\,d\tau\]
lehrt aber, dass \(J_{23}\) trotzdem eine Function \(\varphi(\tau)\) im Sinne des § 17 bleibt. Die Grösse \(dJ_{23}\) verschwindet in diesem Falle; \(du\) hat den Ausdruck
\[du=a(1-y^2p\bar{p})\,dx,\]
bleibt also positiv. Wenn daher \(\mathscr{E}\) auf der Curve \(\mathfrak{L}_1\) nicht überall ordentlich verschwindet, d. h. wenn diese Curve nicht mit einer der Extremalen (69) zusammenfällt, so wächst die Grösse \(\overline{J}_{02}+J_{23}\) beständig, so lange der Punkt 2 zwischen 1 und 3 liegt; in diesen Punkten selbst gelten freilich unsere Betrachtungen nicht mehr. Nähert sich der Punkt 2 den Lagen 1 und 3, so convergirt jene Grösse gegen die Grenzwerthe \(J_{13}\) und \(\overline{J}_{03}\); denn wenn der Punkt 2 sich einer bestimmten Stelle der Parabel annähert, ergeben die Formeln (69), (71)
\[\lim\frac{x}{a}=0,\quad \lim u=\lim\overline{J}_{02}=0.\]

Aus dem Verhalten der Grösse \(\mathscr{E}\) ergiebt sich also mit Berücksichtigung der Relation (70), wenn \(\mathfrak{L}_1\) nicht eine der Curven (69) ist, \NFolio{K}{89}\[\overline{J}_{03}>J_{13},\quad \overline{J}_{03}>J_{013},\]
d. h. die Kugel hat grösseres Volumen als der durch Rotation der Curve \(\mathfrak{L}\) entstandene Körper von derselben Oberfläche.

\Sect{24}

Geht man die Curve \(\mathfrak{C}\) vom Punkte 0 aus in der Richtung wachsender \(t\) entlang, so sei 6 der erste Punkt, in welchem, nachdem man 0 verlassen hat, die Grösse \(\Delta\) verschwindet. Wir setzen voraus, dass dies eher eintrete, als die Functionen \(\xi\) und \(\eta\) ihre vorausgesetzten Eigenschaften längs der Curve \(\mathfrak{C}\) verlieren, so dass 6 noch ein regulärer Punkt dieser Curve ist, in dessen Umgebung durch Ungleichungen
\[|t-t_6|<\varepsilon,\quad |a-a_0|<\varepsilon\]
für die Grössen \(t,a\) ein Gebiet \(\mathfrak{G}'\) definirt wird, innerhalb dessen die Functionen \(\xi,\eta,F(\xi,\eta,\xi_t,\eta_t)\) regulär bleiben und die Grösse \(\xi_t^2+\eta_t^2\) von Null verschieden ist. Die entsprechenden Punkte \((x,y)\), welche durch die Gleichungen
\[x=\xi(t,a),\quad y=\eta(t,a)\]
bestimmt werden, gehören dem Felde eines Theils der Curve \(\mathfrak{C}\) nicht mehr an, da sie im Allgemeinen gewisse Gebiete der Ebene doppelt bedecken. Nimmt, wie früher, im Punkte 0 die Curve \(\mathfrak{C}_0\) ihren Anfang, welche von den Extremalen des Feldes transversal geschnitten wird, so nennen wir 6 den \emph{\Example{20}extremalen Brennpunkt} der Curve \(\mathfrak{C}_0\) auf der Extremale \(\mathfrak{C}\); zieht die Curve \(\mathfrak{C}_0\) sich in den Punkt 0 zusammen, durch welchen dann auch alle Extremalen des Feldes gehen, so heissen 0 und 6 \emph{\Example{8}conjugirte Punkte} oder ausführlicher \emph{extremal conjugirte Punkte}. Z. B. sind nach § 23 bei der Aufgabe II conjugirte Punkte dadurch charakterisirt, dass ihre Tangenten sich auf der \(x\)-Axe schneiden; der extremale Brennpunkt einer beliebigen Curve \(\mathfrak{C}_0\) wird durch die leicht discutirbare Gleichung (65) definirt.

Wichtige Eigenschaften der conjugirten und Brennpunkte beruhen darauf, dass die Grösse \(\Delta\) einer linearen Differentialgleichung genügt, welche allein durch die Extremale \(\mathfrak{C}\) bestimmt wird. Zu dieser Gleichung führt die geometrische Bedeutung der Grösse \(\Delta\), welche aus folgender Betrachtung erkannt wird. Es seien \NFolio{K}{90}\[\begin{aligned} x&=\xi(t,a),\quad y=\eta(t,a),\\ \bar x&=\xi(\tau,a+\delta a),\quad \bar y=\eta(\tau,a+\delta a) \end{aligned} \tag{72}\]
zwei benachbarte Extremalen des Feldes und liege der Punkt \((\bar x,\bar y)\) auf der Normalen der ersten Curve im Punkte \((x,y)\). Die Richtungscosinus dieser Geraden sind
\[X=\frac{-y'}{\sqrt{x'^2+y'^2}},\quad Y=\frac{x'}{\sqrt{x'^2+y'^2}};\]
nimmt man die Quadratwurzeln positiv, so beziehen sich diese Grössen auf diejenige Richtung, welche zur Richtung wachsender \(t\) so liegt, wie die \(+y\)-Axe zur \(+x\)-Axe. Die Gleichung der Normale ist
\[(\bar x-x)x'+(\bar y-y)y'=0;\]
die Gleichungen (72) kann man schreiben
\[\bar x-x-\{\xi_t(\tau-t)+\xi_a\delta a+[\tau-t,\delta a]_2\}=0,\]
\[\bar y-y-\{\eta_t(\tau-t)+\eta_a\delta a+[\tau-t,\delta a]_2\}=0,\]
wobei die Grössen \(\xi_t,\xi_a,\ldots\) für das Argumentsystem \(t,a\) zu nehmen sind. Die Functionaldeterminante der linken Seiten dieser drei Gleichungen nach \(\bar x,\bar y,\tau\) ist, wenn für diese \(x,y,t\) gesetzt wird:
\[\begin{vmatrix} x'&y'&0\\ 1&0&-\xi_t\\ 0&1&-\eta_t \end{vmatrix}=x'^2+y'^2,\]
also von Null verschieden; man kann daher die Grössen \(\bar x-x\), \(\bar y-y\), \(\tau-t\) nach \(\delta a\) entwickeln, wobei die linearen Glieder dieselben sind, wie wenn die Gleichungen jene drei Differenzen nur streng linear enthielten; somit folgt
\[\bar x-x=\frac{-\eta_t\Delta\delta a}{\xi_t^2+\eta_t^2}+[\delta a]_2,\quad \bar y-y=\frac{\xi_t\Delta\delta a}{\xi_t^2+\eta_t^2}+[\delta a]_2,\]
oder, wenn
\[\omega=\frac{\Delta\delta a}{\sqrt{\xi_t^2+\eta_t^2}} \tag{73}\]
gesetzt wird,
\[\bar x-x=X\omega+[\delta a]_2, \quad \bar y-y=Y\omega+[\delta a]_2;\]
\(\omega\) ist also der Normalabstand der beiden Extremalen, wenn \(\delta a\) unendlich klein wird, positiv oder negativ genommen, je nachdem die Richtung zum Punkte \((\bar x,\bar y)\) hin mit der oben definirten Normalrichtung übereinstimmt oder nicht.

\NFolio{K}{91}Nun beschreibt der durch die Gleichungen (72) definirte Punkt \((\bar x,\bar y)\) bei willkürlich festgelegtem Werth von \(\delta a\) eine Extremale; sind wie in § 4 die Gleichungen einer solchen
\[P=0,\quad Q=0,\]
so kann man in ihnen \(\bar x,\bar y\) für \(x,y\) substituiren und nach \(\delta a\) differenziren; setzt man sodann \(\delta a=0\), so ergiebt z. B. die erste Gleichung
\[\frac{\partial P}{\partial x}\frac{\partial\bar x}{\partial\delta a} +\frac{\partial P}{\partial x'}\frac{\partial\bar x'}{\partial\delta a} +\frac{\partial P}{\partial x''}\frac{\partial\bar x''}{\partial\delta a} +\frac{\partial P}{\partial y}\frac{\partial\bar y}{\partial\delta a}\text{\Sic{K-22}}+\cdots=0.\]
Dies Resultat kann auch in folgender Weise ausgedrückt werden: es gelten die Gleichungen
\[\delta P=0,\quad \delta Q=0,\]
wenn man setzt
\[\delta x=\omega X, \quad \delta y=\omega Y; \tag{74}\]
letztere Gleichungen definiren, wie wir sagen wollen, eine \emph{\Example{48}Normalvariation}. Da nämlich offenbar bis auf Glieder \([\delta a]_2\) die Gleichungen
\[\delta a\frac{\partial\bar x}{\partial\delta a}=\omega X, \quad \delta a\frac{\partial\bar y}{\partial\delta a}=\omega Y\]
gelten, so kann man die Operationen
\[\delta,\quad \delta a\frac{\partial}{\partial\delta a}\]
bei der Voraussetzung (74) als identisch betrachten. Um die angedeuteten Rechnungen durchzuführen, gehen wir von den Identitäten
\[P=F_x-\frac{dF_{x'}}{dt},\quad \delta P=\delta F_x-\frac{d\delta F_{x'}}{dt}\]
aus; letztere ergiebt leicht
\[\begin{aligned} \delta P={}&\left(F_{xx}-\frac{dF_{xx'}}{dt}\right)\delta x +\left(F_{xy}-\frac{dF_{x'y}}{dt}\right)\delta y\\ &-\frac{d}{dt}(F_{x'x'}\delta x'+F_{x'y'}\delta y') +(F_{xy'}-F_{yx'})\delta y' \end{aligned}\]
und analog findet man
\[\begin{aligned} \delta Q={}&\left(F_{yx}-\frac{dF_{xy'}}{dt}\right)\delta x +\left(F_{yy}-\frac{dF_{yy'}}{dt}\right)\delta y\\ &-\frac{d}{dt}(F_{y'x'}\delta x'+F_{y'y'}\delta y') +(F_{yx'}-F_{xy'})\delta x'. \end{aligned}\]
\NFolio{K}{92}Jetzt werde die in § 16 definirte Grösse \(F_1\) eingeführt und berücksichtigt, dass für die Normalvariation (74)
\[y'\delta x'-x'\delta y'=-\omega'\sqrt{x'^2+y'^2};\]
setzt man noch
\[F^1=F_1(x'^2+y'^2),\]
\[\begin{aligned} F_2={}&\left(F_{xx}-\frac{dF_{xx'}}{dt}\right)X^2 +\left(2F_{xy}-\frac{dF_{x'y}}{dt}-\frac{dF_{y'x}}{dt}\right)XY\\ &+\left(F_{yy}-\frac{dF_{yy'}}{dt}\right)Y^2 +(F_{xy'}-F_{yx'})(XY'-YX'), \end{aligned}\]
so ergiebt sich aus den hingeschriebenen Werthen von \(\delta P\) und \(\delta Q\)
\[X\delta P+Y\delta Q =F_2\omega-X\frac{d}{dt}(F^1X\omega')-Y\frac{d}{dt}(F^1Y\omega');\]
mit Berücksichtigung der Identitäten
\[X^2+Y^2=1,\quad XX'+YY'=0\]
folgt hieraus
\[X\delta P+Y\delta Q=F_2\omega-\frac{d}{dt}\left(F^1\frac{d\omega}{dt}\right), \tag{75}\]
und dies ist, was wir später benutzen, eine reine Identität bei der Voraussetzung (74) und beliebigen Werthen von \(\omega\).

Nimmt man für \(\omega\) den Werth (73), so ergiebt sich
\[X\delta P+Y\delta Q=0, \quad F_2\omega-\frac{d}{dt}\left(F^1\frac{d\omega}{dt}\right)=0.\]
Wenn daher längs des betrachteten Stückes der Extremale
\[x=\xi(t,a),\quad y=\eta(t,a),\]
etwa längs des Bogens 06 die Grösse \(F_1\) von Null verschieden ist, so genügt \(\omega\) einer linearen Differentialgleichung, deren Coëfficienten, wenn man sie in der Form
\[\omega''+M\omega'+N\omega=0\]
schreibt, von \(t_0\) bis \(t_6\) reguläre Functionen von \(t\) sind. Die Grösse \(\omega\) kann daher, wenn sie nicht identisch verschwindet, nicht zugleich mit ihrer Ableitung nach \(t\) verschwinden und der Gleichung (73) zufolge gilt dasselbe von \(\Delta\), so dass jedenfalls
\[\Delta_t(t_6,a_0)\gtrless0.\]

\NFolio{K}{93}\Sect{25}

Die erhaltene Ungleichung zeigt, dass man die Gleichung
\[\Delta(t,a)=0, \tag{76}\]
der das Werthsystem \(t_6,a_0\) genügt, in der Umgebung desselben nach \(t\) auflösen kann; schreibt man diese Gleichung in der Form
\[\Delta_t(t_6,a_0)(t-t_6)+\Delta_a(t_6,a_0)(a-a_0)+[a-a_0,t-t_6]_2=0,\]
so ist klar, dass man aus ihr erhält
\[t-t_6=-\left.\frac{\Delta_a}{\Delta_t}\right|^6(a-a_0)+[a-a_0]_2.\]
Substituirt man diesen Werth in die Entwickelungen von \(\xi\) und \(\eta\) für die Umgebung der Stelle 6, so wird durch die Gleichungen
\[\begin{aligned} x&=\xi(t,a)=x_6+[a-a_0]_1,\\ y&=\eta(t,a)=y_6+[a-a_0]_1 \end{aligned} \tag{77}\]
eine Curve definirt, welche den Punkt 6 enthält und durch \(\mathfrak{E}\) bezeichnet werde (Fig. 12). Sie ist in allen Punkten, welche hinreichend kleinen, nicht verschwindenden Werthen von \(|a-a_0|\) entsprechen, regulär; im Punkte 6 selbst kann sie einen Rückkehrpunkt darbieten oder auch speciell sich ganz in diesen Punkt zusammenziehen. Letzteres geschieht in dem Falle, dass die Potenzreihen \([a-a_0]_1\) in den Gleichungen (77) identisch verschwinden. Die Incremente der Coordinaten beim Fortgang längs dieser Curve haben folgenden Ausdruck
\FigLine{\Fig{12}}
\[Dx=\frac{dx}{da}\,da=\left(\xi_a+\xi_t\frac{dt}{da}\right)da =\frac{\xi_t\Delta_a-\xi_a\Delta_t}{-\Delta_t}\,da,\]
\[Dy=\frac{dy}{da}\,da=\left(\eta_a+\eta_t\frac{dt}{da}\right)da =\frac{\eta_t\Delta_a-\eta_a\Delta_t}{-\Delta_t}\,da;\]
da nun \(\xi_t\) und \(\eta_t\) nicht zugleich verschwinden, so kann die Gleichung (76) in einer der Formen
\[\eta_a=\frac{\eta_t\xi_a}{\xi_t},\quad \xi_a=\frac{\xi_t\eta_a}{\eta_t}\]
\NFolio{K}{94}geschrieben, und hieraus eine der Doppelgleichungen
\[\begin{aligned} Dy&=\frac{\eta_t}{\xi_t}\left(\xi_a+\xi_t\frac{dt}{da}\right)da=\frac{\eta_t}{\xi_t}Dx,\\ Dx&=\frac{\xi_t}{\eta_t}\left(\eta_a+\eta_t\frac{dt}{da}\right)da=\frac{\xi_t}{\eta_t}Dy \end{aligned} \tag{78}\]
gefolgert werden; die Curve \(\mathfrak{E}\) wird also in jedem ihrer Punkte, welche von 6 hinreichend wenig entfernt sind, von derjenigen Extremale des Feldes berührt, welche zu demselben Werthe von \(a\) wie der betrachtete Punkt gehört. Die Curve ist also \Example{14}Enveloppe der Extremalen des Feldes, und die Existenz einer solchen unter den eingeführten Voraussetzungen erwiesen.

Längs der Curve \(\mathfrak{E}\) nähert man sich nun dem zu \(a=a_0\) gehörigen Punkte 6, wenn man \(a\) um \(da\) vermehrt und annimmt
\[(a-a_0)da<0. \tag{79}\]
Wenn ferner \(\xi_t\) im Punkte 6 nicht verschwindet und
\[\xi_t\frac{dx}{da}\bigg|^6(a-a_0)<0, \quad \left.\left|\frac{dx}{da}\right|\,\right|^6>0, \tag{80}\]
so ist bei der Annahme (79)
\[\xi_t\frac{dx}{da}\bigg|^6 da>0;\]
bei dem durch die Relation (80) bestimmten Vorzeichen der Grösse \(a-a_0\) haben daher die Grössen \(\xi_t\) und \(Dx\) dasselbe Vorzeichen, und stimmt der nach dem Punkte 6 hin gerichtete Fortgang längs der Curve \(\mathfrak{E}\) überein mit der Richtung wachsender \(t\) längs der berührenden Extremale. Diejenige Hälfte der Curve \(\mathfrak{E}\), für welche die Ungleichung (80) gilt, nennen wir \(\mathfrak{E}_1\); längs derselben hat man nach (78) die beiden Gleichungen
\[Dx=\alpha\cdot\xi_tdt=\alpha dx, \quad Dy=\alpha\cdot\eta_tdt=\alpha dy, \tag{81}\]
wobei \(\alpha\) positiv ist. Zweifelhaft wird die Existenz eines solchen Bogens \(\mathfrak{E}_1\) nur in dem Falle
\[\frac{dx}{da}\bigg|^6=0, \quad \left.\xi_t\Delta_a-\xi_a\Delta_t\right|^6=0,\]
in welchem auch die Gleichung
\[\Delta_t\frac{dy}{da}\bigg|^6=\left.\eta_t\Delta_a-\eta_a\Delta_t\right|^6 =\left.\eta_t\left(\Delta_a-\frac{\Delta_t\xi_a}{\xi_t}\right)\right|^6=0\]
besteht. Dann hat möglicherweise (Fig. 13) die Curve \(\mathfrak{E}\) im Punkte 6 einen Rückkehrpunkt; nur wenn beide Zweige vom \NFolio{K}{95}Punkte 6 in der Richtung fortgehen, welche auf der Curve \(\mathfrak{C}\) wachsenden Werthen von \(t\) entspricht, ist kein Bogen \(\mathfrak{E}_1\) vorhanden. Wir bezeichnen dies als den Ausnahmefall.

\FigLine{\Fig{13}}

Wie früher sei 0 ein Punkt der Curve \(\mathfrak{C}_0\) und 3 ein mit ihm auf derselben Extremale des Feldes liegender Punkt, auf den sich die Argumente \(a\) und \(t\) beziehen. Dann ist die Grösse
\[u=\overline{J}_{03}=\int_0^3F(\xi,\eta,\xi_t,\eta_t)dt\]
nicht nur, wie wir wissen, im Felde, sondern auch in demjenigen Gebiete \(\mathfrak{G}'\) eine reguläre Function von \(a\) und \(t\), in welchem die Grössen \(\xi,\eta\,F(\xi,\eta,\xi_t,\eta_t)\)\Sic{K-23} regulär bleiben. Die Gleichungen
\[\frac{\partial u}{\partial a}=F_{x'}(\xi,\eta,\xi_t,\eta_t)\xi_a +F_{y'}(\xi,\eta,\xi_t,\eta_t)\eta_a,\]
\[\frac{\partial u}{\partial t}=F(\xi,\eta,\xi_t,\eta_t),\]
welche zunächst für das Feld abgeleitet sind, gelten daher auch im Gebiete \(\mathfrak{G}'\), da in diesem ihre rechten wie linken Seiten reguläre Functionen von \(a\) und \(t\) bleiben. Speciell sei 3 ein Punkt der Curve \(\mathfrak{E}\); dann hat man beim Fortgang längs derselben
\[\begin{aligned} du={}&F_{x'}(\xi,\ldots,\eta_t)(\xi_a da+\xi_tdt) +F_{y'}(\xi,\ldots,\eta_t)(\eta_ada+\eta_tdt)\\ ={}&F_{x'}(\xi,\ldots,\eta_t)Dx+F_{y'}(\xi,\ldots,\eta_t)Dy. \end{aligned}\]
Andererseits bilde man längs der Curve \(\mathfrak{E}\) das Integral
\[J_{36}=\int_3^6F(x,y,Dx,Dy),\]
so dass das Zeichen \(D\) der nach dem Punkte 6 hin gerichteten Bewegung längs der Curve \(\mathfrak{E}\) entspricht. Dann ist
\[dJ_{36}=-F(x,y,Dx,Dy)=-F(\xi,\eta,Dx,Dy).\]
Diese Grösse ist der für \(du\) erhaltenen entgegengesetzt, wenn man die Homogeneitätsgleichungen \NFolio{K}{96}\[F_{x'}(\xi,\eta,\xi_t,\eta_t)=F_{x'}(\xi,\eta,Dx,Dy),\]
\[F_{y'}(\xi,\eta,\xi_t,\eta_t)=F_{y'}(\xi,\eta,Dx,Dy)\]
anwenden kann, also wenn die Gleichungen (81) gelten und \(\alpha\) positiv ist, so dass der Punkt 3 dem Bogen \(\mathfrak{E}_1\) angehört. In diesem Falle hat man die Gleichungen
\[\begin{aligned} F_{x'}(\xi,\ldots,\eta_t)Dx+F_{y'}(\xi,\ldots,\eta_t)Dy ={}&F_{x'}(\xi,\eta,Dx,Dy)Dx\\ &+F_{y'}(\xi,\eta,Dx,Dy)Dy\\ ={}&F(\xi,\eta,Dx,Dy), \end{aligned}\]
\[du+dJ_{36}=d(\overline{J}_{03}+J_{36})=0.\]
Da nun, wenn der Abstand der Punkte 3 und 6 unendlich klein wird und damit die Extremalen 03 und \(\mathfrak{C}\) zusammenfallen, offenbar die Gleichung
\[\lim(\overline{J}_{03}+J_{36})=\overline{J}_{06}\]
gilt, so folgt allgemein
\[\overline{J}_{03}+J_{36}=\overline{J}_{06}. \tag{82}\]
Zieht sich die Curve \(\mathfrak{E}\) in den Punkt 6 zusammen, so erhält man offenbar
\[J_{36}=0.\]
Die Werthe von \(\overline{J}_{06}\) auf den verschiedenen Extremalen des Feldes sind also gleich.

Jetzt kann die Curve 036, welche aus dem Extremalenbogen 03 und dem der Curve \(\mathfrak{E}_1\) angehörigen Stücke 36 besteht, als der engeren Nachbarschaft des Bogens 06 angehörig aufgefasst werden; denn sobald der Abstand 36 hinreichend klein geworden ist, sind die Tangenten des Bogens 36 von der des Punktes 6, und die Tangenten der Extremale 03, welche stetig in den Bogen 06 übergeht, von den Tangenten des letzteren beliebig wenig verschieden. Der Bogen 036 gehört also zu denjenigen Curven \(\mathfrak{L}\), mit denen man den Bogen 06 vergleichen müsste, wenn dieser das Integral \(J\) auch nur zu einem schwachen Extremum machen sollte im Vergleich zu anderen die Curve \(\mathfrak{C}_0\) und den Punkt 6 verbindenden Linien. Dann müsste die Differenz
\[\overline{J}_{06}-J_{036}=\overline{J}_{06}-(\overline{J}_{03}+J_{36})\]
ein festes Vorzeichen haben, ohne zu verschwinden, während sie nach (82) den Werth Null hat. Der Extremalenbogen 06 liefert also sicher kein Extremum des Integrals \(J\), auch kein schwaches; das Extremum hört vielmehr in der durch die Gleichung (82) näher bezeichneten Weise im Punkte 6 auf. Hiermit ist, die Existenz des Feldes vorausgesetzt, folgendes Resultat bewiesen.

\NFolio{K}{97}Wird die reguläre Curve \(\mathfrak{C}_0\) von der Extremale \(\mathfrak{C}\) im Punkte 0 transversal geschnitten, und letztere vom Punkte 5 durchlaufen, so hört der Bogen 05 auf, ein schwaches Extremum des Integrals \(J\) unter den vom Punkte 5 zur Curve \(\mathfrak{C}_0\) gehenden Linien zu liefern, sobald der Punkt 5 in den Brennpunkt der Curve \(\mathfrak{C}_0\) hereinrückt. Dasselbe gilt, wenn die Curve \(\mathfrak{C}_0\) sich in einen Punkt 0 zusammenzieht, bezüglich des Extremums unter den die festen Punkte 0 und 5 verbindenden Curven, sobald der Punkt 5 in den zu 0 conjugirten Punkt übergeht. Eine Ausnahme findet nur statt, wenn die stets vorhandene Enveloppe der Curven des Feldes im Brennpunkte einen Rückkehrpunkt von besonderer Art besitzt; in diesem Falle lehrt unsere Betrachtung, dass in beliebiger Nähe des von zwei conjugirten Punkten begrenzten Extremalenstückes andere solche liegen, welche mit jenem den Anfangspunkt gemein haben, und so beschaffen sind, dass sie sicher kein Extremum mehr liefern. In Fig. 13 z. B. hat man offenbar
\[\overline{J}_{13}=\overline{J}_{06}+J_{63}.\]

\Sect{26}

\textbf{Beispiel.} Bei der geradlinigen elastischen Schwingung eines materiellen Punktes führt das Hamilton'sche Princip auf das Integral
\[J=\int dx\,(p^2-y^2),\]
dessen Extremalen durch die einfache Gleichung
\[\frac{dp}{dx}+y=0\]
bestimmt werden. Die Extremalen
\[y=a\sin x\]
gehen alle durch den festen Punkt \(0\ (x=y=0)\), in welchen wir die Curve \(\mathfrak{C}_0\) zusammengezogen denken. Setzt man \(x=t\), so erhält man
\[\Delta=\frac{\partial(x,a\sin x)}{\partial(x,a)}=\sin x;\]
für den dem Punkte 0 conjugirten Punkt 6 ist also \(x=\pi\), in seiner Umgebung sind offenbar \(x\) und \(a\sin x\) reguläre Functionen. Die Curve \(\mathfrak{E}\) zieht sich in den Punkt 6 zusammen, da alle Extremalen \NFolio{K}{98}der betrachteten Schar durch ihn hindurchgehen. Die längs ihrer erhaltenen Integrale \(J\) haben gleichen Werth:
\[J_{06}=\int_0^\pi a^2dx(\cos^2x-\sin^2x) =\frac{a^2\sin2x}{2}\bigg|_0^\pi=0.\]

Derselbe Fall tritt ein bei den grössten Kreisen der Kugel als kürzesten Linien; zu jedem Punkte ist der diametral gegenüberliegende conjugirt. Auf den von einem Nabelpunkte ausgehenden geodätischen Linien eines dreiaxigen Ellipsoids ist der diametral gegenüberliegende Nabelpunkt dem Ausgangspunkte conjugirt, und die beide verbindenden geodätischen Bögen sind von gleicher Länge.

Das einfachste Beispiel für die allgemeine Gleichung (82) bietet die Grundeigenschaft der \Example{17}Evolute, durch ihren Bogen die Differenz der ihren Endpunkten entsprechenden Krümmungsradien der \Example{18}Evolvente zu messen. Man erhält diesen Satz, indem man die Gleichung (82) auf die Aufgabe I anwendet, und die Evolvente als Curve \(\mathfrak{C}_0\) betrachtet.

\textbf{Aufgabe VI (§ 11).} Eine Aehnlichkeitstransformation, deren Centrum auf der \(x\)-Axe liegt und die Abscisse \(x_0\) hat, wird durch die Gleichungen
\[\bar y=\alpha y, \quad \bar x-x_0=\alpha(x-x_0), \quad \bar x=\alpha x-(\alpha-1)x_0\]
definirt. Hat man also durch die Gleichungen
\[y=\frac{a(1+p^2)^2}{2p^3}, \quad x=b+\frac{a}{2}\left(\frac{3}{4p^4}+\frac{1}{p^2}+\lg p\right)\]
eine Extremale dargestellt, so beschreibt der Punkt \((\bar x,\bar y)\) ebenfalls eine Extremale. Eine beliebige Tangente einer solchen hat, wenn \(X,Y\) laufende Coordinaten sind, die Gleichung
\[Y-y=p(X-x),\]
schneidet also die \(x\)-Axe in einem Punkte \(T\), dessen Abscisse
\[X=x-\frac{y}{p}\]
ist. Da nun hiernach
\[\frac{dX}{dp}=\frac{y}{p^2},\]
und die Werthe \(p=0,p=+\infty\) für \(X\) die entsprechenden \(-\infty,+\infty\) ergeben, so durchläuft der Punkt \(T\), wenn \(a\) und damit \(y\) positiv ist, die \(x\)-Axe genau einmal im positiven Sinne, wenn \NFolio{K}{99}\(p\) wachsend alle positiven Werthe, der Berührungspunkt der betrachteten Tangente also (§ 11) die ganze Curve durchläuft.

Jetzt sei (Fig. 14) eine Gerade \(\mathfrak{C}_0\) unter dem spitzen Winkel \(\psi\) gegen die \(+x\)-Axe geneigt; dann wird sie von einer Extremalen \(\mathfrak{C}\) im Punkte 0 transversal geschnitten, wenn in diesem die Gleichung
\[\tg\psi=\frac{2p}{3+p^2}=\frac{p}{1+\frac12(1+p^2)}\]
besteht, welche offenbar
\[\tg\psi<p \tag{83}\]
ergiebt. Zu einem gegebenen Werthe von \(\tg\psi\) gehören zwei reelle Werthe von \(p\), deren Product 3 ist, sobald die Ungleichung
\[\tg\psi<\frac1{\sqrt3},\quad \psi<30^\circ\]
besteht; einer jener Werthe, den wir zur Construction von \(\mathfrak{C}\) benutzen, ist daher kleiner als \(\sqrt3\) und gehört zu einem Punkte desjenigen Zweiges der Extremale, dessen Stücke ein Minimum des Widerstandes (§ 18) ergeben. Ist ferner 7 der Schnittpunkt der Tangente der Extremale im Punkte 0 mit der \(x\)-Axe, 8 der Schnittpunkt dieser mit der Geraden \(\mathfrak{C}_0\), so liegt nach (83) der Punkt 7 rechts von 8, d. h. nach der positiven Seite hin. Durchläuft daher ein Punkt die construirte Extremale \(\mathfrak{C}\) von 0 aus in der Richtung wachsender \(x\), also abnehmender \(p\), so bewegt sich der Punkt \(T\) von der Lage 7 aus nach \(-\infty\) hin, erreicht also inzwischen die Lage 8; der Berührungspunkt der durch 8 gehenden Tangente der Curve \(\mathfrak{C}\) sei 6.

\FigLine{\Fig{14}}

Den Punkt 8 mache man nun zum Centrum einer Schar von Aehnlichkeitstransformationen; dieselben führen die Curve \(\mathfrak{C}\) \NFolio{K}{100}in eine Schar von Extremalen über, welche die Gerade \(\mathfrak{C}_0\) transversal schneiden, und die Tangente 68 berühren. Letztere vertritt also die Enveloppe \(\mathfrak{E}\) der allgemeinen Theorie, 6 ist der Brennpunkt der Geraden \(\mathfrak{C}_0\) auf der Curve \(\mathfrak{C}\), und \(\mathfrak{E}_1\) ist die Strecke 68. Ist 2 irgend ein Punkt dieser Strecke, und schneidet die in ihm berührende Extremale der construirten Schar die Gerade \(\mathfrak{C}_0\) im Punkte 1, so gilt für das Widerstandsintegral die Gleichung
\[\overline{J}_{12}+J_{26}=\overline{J}_{06},\]
wobei \(J_{26}\) längs der Geraden 68 gebildet wird. Lässt man daher den Punkt 5 längs der Curve \(\mathfrak{C}\) laufen, so giebt der Bogen 05 ein schwaches Minimum des Widerstandes, verglichen mit den vom Punkte 5 nach der Geraden \(\mathfrak{C}_0\) gezogenen Curven, so lange der Punkt 5 dem Bogen 06 angehört; rückt er in die Lage 6 hinein, so zeigt die obige Gleichung, in welcher Weise schon für den Bogen 06 die Minimumseigenschaft verloren geht.

Die bei der Aufgabe VI angewandte Methode zur Construction und Begrenzung eines Feldes kann auf jede Aufgabe übertragen werden, bei welcher die Extremalen einer Schar durch eine bekannte continuirliche Gruppe von Transformationen in einander übergehen. Wo die sogenannten Bahncurven der Transformation die Extremalen der Schar berühren, liegen die Grenzen des Feldes.

\Sect{27}

Dass sich die Extremalen wenigstens stückweise mit Feldern umgeben lassen, ist bei den einzelnen Aufgaben meist leicht ersichtlich. Um aber über diese Verhältnisse allgemeine Sätze aufstellen zu können, stellen wir eine functionentheoretische Betrachtung allgemeinen Charakters an, von der auch später noch Gebrauch zu machen sein wird.

In den Differentialgleichungen
\[\frac{dy}{dx}=f(x,y,z,\ldots),\quad \frac{dz}{dx}=g(x,y,z,\ldots),\ldots, \tag{84}\]
deren Anzahl \(n\) sei, ebenso wie die Anzahl der Unbekannten \(y,z,\ldots\), seien die rechten Seiten regulär in der Umgebung der Stelle
\[x=x_0,\quad y=Y_0,\quad z=Z_0,\ldots; \tag{85}\]
\NFolio{K}{101}dann existirt bekanntlich ein Integralsystem, dessen Glieder für \(x=x_0\) die willkürlich vorgeschriebenen Werthe
\[y=y_0,\quad z=z_0,\ldots\]
annehmen, sobald die Grössen
\[|y_0-Y_0|,\quad |z_0-Z_0|,\ldots\]
unterhalb einer gewissen Grenze liegen. Für diese Integrale erhält man Reihen, indem man die Gleichungen (84) nach \(x\) differenzirt, und rechts alles durch Functionen von \(x,y,z,\ldots\) allein unter Elimination der Differentialquotienten darstellt. Setzt man in den so erhaltenen Ausdrücken, welche ebenfalls in der Stelle (85) regulär sind, für \(x,y,z,\ldots\) die Werthe \(x_0,y_0,z_0,\ldots\), so erhält man die Coëfficienten der Taylor'schen Entwickelungen jener bestimmten Lösungen \(y,z,\ldots\) nach Potenzen von \(x-x_0\). Diese Coëfficienten sind, wie in den Beweisen für die Existenz der Integrale gezeigt wird, dem absoluten Betrage nach kleiner als die entsprechenden einer gewissen convergenten Potenzreihe des Arguments \(x-x_0\), welche von der speciellen Wahl der Grössen \(y_0,z_0,\ldots\) unabhängig ist. Sieht man also letztere als variabel an, so convergiren die für \(y,z,\ldots\) erhaltenen Reihen in einem gewissen Gebiete gleichmässig; ihre Werthe für ein bestimmtes Argument \(x\) sind also als Potenzreihen von \(y_0-Y_0,z_0-Z_0,\ldots\) darstellbar; offenbar kann man setzen
\[\begin{aligned} y&=y_0+(x-x_0)[x-x_0,y_0-Y_0,z_0-Z_0,\ldots]_0,\\ z&=z_0+(x-x_0)[x-x_0,y_0-Y_0,z_0-Z_0,\ldots]_0,\ldots, \end{aligned}\]
so dass die Functionaldeterminante
\[\frac{\partial(y,z,\ldots)}{\partial(y_0,z_0,\ldots)}\]
für \(x=x_0\) den Werth \(1\) erhält. Die Werthe von \(y,z,\ldots\) für irgend ein bestimmtes Argument \(x\) sind also als Functionen der Grössen \(y_0,z_0,\ldots\) von einander unabhängig.

Nun seien die Grössen \(Y,Z,\ldots\) als reguläre, den Gleichungen (84) genügende Functionen von \(x\) in einem reellen Intervalle \(\mathfrak J\) definirt, welches nach unten durch den Werth \(x_0\) begrenzt wird; für diesen sei
\[Y=Y_0,\quad Z=Z_0,\ldots,\]
für \(x=x_1\) dagegen
\[Y=Y_1,\quad Z=Z_1,\ldots,\]
und jedes im Intervalle \(\mathfrak J\) erhaltene Werthsystem \((x,Y,Z,\ldots)\) gehöre zu denjenigen, in deren Umgebung die Functionen \(f,g,\ldots\) \NFolio{K}{102}regulär sind. Alsdann giebt es der durchgeführten Ueberlegung zufolge positive Grössen \(\delta,\varepsilon\) von der Beschaffenheit, dass ein in dem Intervall
\[x_0\leq x\leq x_0+\varepsilon \tag{86}\]
reguläres Integralsystem existirt, welches, wenn \(x_1\) irgend eine Stelle dieses Intervalls bedeutet, und die Ungleichungen
\[|y_1-Y_1|<\delta,\quad |z_1-Z_1|<\delta,\ldots\]
bestehen, für \(x=x_1\) die vorgeschriebenen Werthe \(y_1,z_1,\ldots\) annimmt. Die Werthe \(y,z,\ldots\) an irgend einer bestimmten Stelle des Intervalls (86) sind dann in der Umgebung des Werthsystems \((Y_1,Z_1,\ldots)\) reguläre, von einander unabhängige Functionen von \(y_1,z_1,\ldots\). Es sei ferner \(\gamma\) die obere Grenze aller möglichen Werthe \(\varepsilon\); dann kann die Grösse
\[\bar x=x_0+\gamma\]
nicht im Inneren des Intervalls \(\mathfrak J\) liegen. Denn wäre dies der Fall, so könnten positive Grössen \(\bar\varepsilon,\bar\delta\) so bestimmt werden, dass für das Intervall
\[-\bar\varepsilon<x-\bar x<\bar\varepsilon \tag{87}\]
die Grösse \(\bar\delta\) dieselbe Bedeutung hätte, wie \(\delta\) für das Gebiet (86). Da letzteres aber beliebig nahe an den Punkt \(\bar x\) heranreicht, so giebt es in ihm Stellen \(x_1\), welche zugleich dem Gebiete (87) angehören; ist daher \(\delta_1\) die kleinere der Grössen \(\delta,\bar\delta\), und nimmt man an, es sei
\[|y_1-Y_1|<\delta_1\text{\Sic{K-24}}\quad |z_1-Z_1|<\delta_1,\ldots,\]
so ist durch jedes diesen Ungleichungen genügende Werthsystem \(y_1,z_1,\ldots\) ein Integralsystem definirt, welches in den beiden Gebieten (86), (87), also in dem ganzen Gebiete
\[x_0\leq x<\bar x+\bar\varepsilon\]
regulär und so beschaffen ist, dass seine Werthe an einer bestimmten Stelle reguläre, von einander unabhängige Functionen der Grössen \(y_1,z_1,\ldots\) sind. Setzte man daher
\[\varepsilon_1=\gamma+\bar\varepsilon,\quad \bar x+\bar\varepsilon=x_0+\varepsilon_1,\]
so hätte für das Gebiet
\[0\leq x-x_0<\varepsilon_1\]
die Grösse \(\delta_1\) dieselbe Bedeutung wie \(\delta\) für das Gebiet (86); das widerspräche aber dem Begriffe der oberen Grenze, da \(\varepsilon_1>\gamma\). Die obere Grenze aller Werthe \(x_0+\varepsilon\) liegt also ausserhalb des \NFolio{K}{103}Intervalles \(\mathfrak J\) oder an der Grenze desselben. Mit dem Intervall (86) kann daher jedes andere identificirt werden, welches von \(x_0\) beliebig nahe an die Grenze des Intervalles \(\mathfrak J\) heranreicht.

Hiermit ist gezeigt, dass die Integralmannigfaltigkeit \((x,Y,Z,\ldots)\) in folgender Weise mit benachbarten umgeben werden kann. Es giebt Integrale
\[y=\Phi(x,a,b,\ldots,k),\quad z=\Psi(x,a,b,\ldots,k),\ldots,\]
welche \(n\) Constante \(a,b,\ldots,k\) enthalten, und für ein gewisses specielles Werthsystem
\[a=A,\quad b=B,\ldots,\quad k=K\]
in die Integrale \(Y,Z,\ldots\) übergehen, welche ferner reguläre Functionen ihrer \(n+1\) Argumente sind, sobald \(x\) dem Inneren des Intervalles \(\mathfrak J\) angehört, die Differenzen
\[|a-A|,\quad |b-B|,\ldots,\quad |k-K|\]
aber hinreichend klein sind. Unter diesen Voraussetzungen ist die Functionaldeterminante
\[\frac{\partial(\Phi,\Psi,\ldots)}{\partial(a,b,\ldots)}\]
von Null verschieden.

\Sect{28}

In dem Integral
\[J+\Delta J=\int F(x+\delta x,y+\delta y,x'+\delta x',y'+\delta y')\,dt\]
werde der Integrand nach der Taylor'schen Reihe entwickelt, dann ist das Integral der doppelten Summe aller in den Variationen quadratischen Glieder
\[\int dt\{F_{xx}\delta x^2+2F_{xy}\delta x\delta y+\cdots+F_{x'x'}\delta x'^2+\cdots\}.\]
Dieser Ausdruck entsteht aus der Variation
\[\delta J=\int(F_x\delta x+F_y\delta y+F_{x'}\delta x'+F_{y'}\delta y')\,dt,\]
indem man die Operation \(\delta\) nach den Regeln der Differentiation anwendet und \(t,\delta x,\delta x',\delta y,\delta y'\), als dieser Operation gegenüber constant ansieht. Man bezeichnet demgemäss jenen Ausdruck durch \(\delta^2J\) und nennt ihn die \emph{\Example{72}zweite Variation} von \(J\). Enthalten die Variationen \(\delta x,\delta y\) einen constanten Factor \(\varepsilon\), so ist offenbar
\[\Delta J=\delta J+\frac12\delta^2J+[\varepsilon]_3, \tag{88}\]
\NFolio{K}{104}und \(\delta^2J\) enthält den Factor \(\varepsilon^2\). Nun kann man setzen:
\[\delta J=F_{x'}\delta x+F_{y'}\delta y+ \int dt(P\delta x+Q\delta y),\]
also folgt, da das Zeichen \(\delta\) mit dem der Integration nach \(t\) zu vertauschen ist
\[\delta^2J=\delta F_{x'}\delta x+\delta F_{y'}\delta y+ \int dt(\delta P\delta x+\delta Q\delta y),\]
eine Formel, die sehr leicht durch Rechnung zu verificiren ist. Speciell in dem Falle
\[\left.\delta x\right|^0=\left.\delta x\right|^1= \left.\delta y\right|^0=\left.\delta y\right|^1=0\]
erhält man
\[\delta^2J_{01}=\int_0^1dt(\delta P\delta x+ \delta Q\delta y).\]

Diese Formel werde auf eine Normalvariation angewandt, welche durch die Gleichungen
\[\delta x=\omega X, \quad \delta y=\omega Y\]
definirt ist, wobei \(X,Y\) dieselbe Bedeutung wie in § 24 haben und \(\omega\) an den Stellen 0 und 1 verschwindet. Dann ist nach der dort abgeleiteten Identität (75)
\[\delta^2J_{01}=\int_0^1\omega(X\delta P+Y\delta Q)\,dt =\int_0^1\omega\left(F_2\omega-\frac{d(F^1\omega')}{dt}\right)dt \tag{89}\]
oder nach einer partiellen Integration
\[\delta^2J_{01}=\int_0^1dt\,(F^1\omega'^2+F_2\omega^2). \tag{90}\]

Jetzt seien wiederum 0 und 6 conjugirte Punkte; über letzteren reiche der Bogen 02 hinaus. Dann hat nach § 24 die Gleichung
\[F_2\omega-\frac{d(F^1\omega')}{dt}=0 \tag{91}\]
ein in den Punkten 0 und 6 verschwindendes Integral, welches im Punkte 6 sein Zeichen ändert; der Bogen 02 sei so begrenzt, dass 0 und 6 die einzigen ihm angehörigen Nullstellen des Integrals \(\omega\) sind. Ist dann \(\varepsilon\) eine hinreichend kleine Constante und \(F^1\) längs des ganzen Bogens 02 von Null verschieden, so hat die Gleichung
\[(F_2-\varepsilon)w-\frac{d(F^1w')}{dt}=0\]
nach § 27 ein Integral, welches wie \(\omega\) auf der Strecke 02 regulär ist, der Gleichung \NFolio{K}{105}\[\left.w\right|^0=\left.\omega\right|^0=0\]
genügt, und ebenfalls zwischen 0 und 2 eine einzige Nullstelle 7 besitzt, welche für \(\varepsilon=0\) mit 6 zusammenfällt. Dann hat man nach den allgemeinen Formeln (89) bei der Normalvariation
\[\delta x=Xw\alpha, \quad \delta y=Yw\alpha,\]
in welcher \(\alpha\) constant sei, die Formel
\[\delta^2J_{07}=\alpha^2\int_0^7 w\left(F_2w-\frac{d(F^1w')}{dt}\right)dt =\alpha^2\varepsilon\int_0^7w^2dt.\]
Setzt man daher in dem Intervall 72
\[\delta x=\delta y=0,\]
so hat man, da der Punkt 7 bei hinreichend kleinem \(\varepsilon\) dem Inneren des Intervalles 02 angehört,
\[\delta^2J_{02}=\delta^2J_{07}=\alpha^2\varepsilon\int_0^7\omega^2dt\text{\Sic{K-25}},\]
und da die variirte Curve eine Extremale ist, nach (88)
\[\delta J_{02}=0, \quad \Delta J_{02}=\frac12\delta^2J_{07}+[\alpha]_3 =\frac{\alpha^2\varepsilon}{2}\int_0^7\omega^2dt+[\alpha]_3.\]
Diese Grösse hat offenbar, sobald \(\alpha\) klein genug ist, das Vorzeichen mit \(\varepsilon\) gemein, kann also sowohl positiv wie negativ werden, so dass der Bogen 02 sicher kein Extremum des Integrals \(J\) liefert.

Diese in ihren Grundgedanken von Erdmann und Weierstrass herrührende Betrachtung unterscheidet sich von den in §§ 24, 25 gegebenen dadurch, dass letztere im Allgemeinen schon für einen von zwei conjugirten Punkten begrenzten Bogen das Extremum als nicht vorhanden nachweisen, aber einen Ausnahmefall ausschliessen; die soeben durchgeführte Entwickelung erstreckt sich auch auf den Ausnahmefall, verlangt aber stets, dass der betrachtete Bogen über den zu seinem Anfangspunkte conjugirten Punkt hinausreiche.

Falls der Bogen 01 kein Paar conjugirter Punkte enthält, und \(F^1\) auf ihm nicht verschwindet, lehrt die Formel (90), dass das Vorzeichen der zweiten Variation mit dem der Grösse \(F_1\) oder \(F^1\) übereinstimmt. Wenn nämlich \(u\) eine von \(t_0\) bis \(t_1\) reguläre Function von \(t\) ist, hat man offenbar
\[\int_0^1(u'\omega^2+2u\omega\omega')\,dt =\int_0^1\frac{d}{dt}(u\omega^2)\,dt =u\omega^2\bigg|_0^1=0,\]
\NFolio{K}{106}\[\delta^2J_{01}=\int_0^1dt\,[F^1\omega'^2+2u\omega\omega'+(F_2+u')\omega^2], \tag{92}\]
und in diesem Ausdruck hat der Integrand dasselbe Vorzeichen wie \(F_1\), wenn man \(u\) der Gleichung
\[(F_2+u')F^1-u^2=0 \tag{93}\]
gemäss bestimmen kann; dann hat man einfach
\[\delta^2J_{01}=\int_0^1F^1\left(\omega'+\frac{u\omega}{F^1}\right)^2dt. \tag{94}\]
Die Gleichung (93) kann aber wie jede Gleichung von der Form
\[u'=Lu^2+Mu+N\]
auf eine lineare Differentialgleichung zweiter Ordnung zurückgeführt werden; indem man setzt:
\[u=-\frac1L\frac{\omega'}{\omega},\]
erhält man
\[\omega''-\left(M+\frac{L'}L\right)\omega'+LN\omega=0;\]
von der Gleichung (93) aus kommt man auf diese Weise genau zu der Gleichung (91), welcher die Grösse \(\Delta(t,a):\sqrt{\xi_t^2+\eta_t^2}\) genügt. Diese ist bei der eingeführten Voraussetzung längs des Bogens 01 von Null verschieden, ergiebt somit eine im Integrationsintervall reguläre Grösse \(u\):
\[u=-\frac{F^1\sqrt{\xi_t^2+\eta_t^2}}{\Delta(t,a)}\frac{d}{dt}\left(\frac{\Delta(t,a)}{\sqrt{\xi_t^2+\eta_t^2}}\right).\]
Wenn also eine Schar von Extremalen bekannt ist, so kann für einen Bogen von der vorausgesetzten Beschaffenheit und für eine Normalvariation die Formel (94) explicite hergestellt werden.

Einen Beweis für das Eintreten des Extremums gegenüber allen Curven, welche durch eine Normalvariation aus \(\mathfrak C\) hervorgehen und einer engeren Nachbarschaft angehören, erhält man, wenn man die Gleichung (93), indem man unter \(\varepsilon\) eine hinreichend kleine Constante versteht, durch folgende ersetzt:
\[(F_2+u')F^1-u^2=\varepsilon^2.\]
Diese hat nach § 27, wenn \(\varepsilon\) hinreichend klein ist, ebenso wie jene ein von 0 bis 1 reguläres Integral; führt man dasselbe in die Formel (92) ein, so ist die unter dem Integralzeichen stehende quadratische Form definit, und die Formel \NFolio{K}{107}\[\Delta J_{01}=\frac12\delta^2J_{01}+\int_0^1[\omega,\omega']_3\,dt\]
ergiebt leicht, dass das Extremum wirklich eintritt.

\Sect{29}

Ist 02 irgend ein Curvenstück, das in der Umgebung jedes seiner Punkte regulär ist (§ 1), so können längs desselben \(x\) und \(y\) stets als reguläre eindeutige Functionen eines Parameters \(t\) dargestellt werden, z. B. der von 0 nach 2 hin gemessenen Bogenlänge. Diese wird durch die Gleichungen
\[\frac{dt}{dx}=\sqrt{1+\left(\frac{dy}{dx}\right)^2}, \quad \frac{dt}{dy}=\sqrt{1+\left(\frac{dx}{dy}\right)^2}\]
definirt, in welchen jede der Quadratwurzeln dasselbe Zeichen hat, wie das unter ihr im Nenner stehende Differential beim Fortgang in der Richtung 02. Ist nämlich an der Stelle 1 die Grösse \(dy:dx\) endlich, also \(y\) eine reguläre Function von \(x\), so gilt dasselbe von \(\frac{dt}{dx}\), und diese Grösse ist von Null verschieden:
\[\frac{dt}{dx}=\left.\frac{dt}{dx}\right|^1+[x-x_1]_1, \quad t-t_1=\left.\frac{dt}{dx}\right|^1(x-x_1)+[x-x_1]_2,\]
die zweite Gleichung ergiebt aber
\[x-x_1=[t-t_1]_1,\]
so dass \(x\) und \(y\) an der Stelle 1 reguläre Functionen von \(t\) sind. Dasselbe Resultat erhält man natürlich durch eine ähnliche Entwickelung, wenn \(dx:dy\) endlich und demnach \(x\) als reguläre Function von \(y\) darstellbar ist. Die Festsetzung über die Vorzeichen der Quadratwurzeln bewirkt, dass \(dt\) beim Fortgang in der Richtung 02 immer positiv ist, so dass zu verschiedenen Werthen von \(t\) verschiedene Punkte des Bogens gehören.

Bildet nun der Bogen 02 einen Theil einer Extremale und definirt er nur Werthsysteme \((x,y,x',y')\), in deren Umgebung der Integrand \(F\) regulär ist, so gelten die Gleichungen
\[x'^2+y'^2=1, \quad F_1=F^1, \quad F_x-F_{x'}'=F_y-F_{y'}'=0,\]
aus denen wir die beiden gleichbedeutenden Systeme ableiten:
\[\begin{aligned} F_x-F_{x'x}x'-F_{x'y}y'-F_{x'x'}x''-F_{x'y'}y''&=0,\\ x'x''+y'y''&=0; \end{aligned} \tag{95}\]
\NFolio{K}{108}\[\begin{aligned} F_y-F_{y'x}x'-F_{y'y}y'-F_{y'x'}x''-F_{y'y'}y''&=0,\\ x'x''+y'y''&=0. \end{aligned} \tag{96}\]
Aus jedem derselben können \(x'',y''\) als Functionen von \(x,y,x',y'\) berechnet werden, und erscheinen als Brüche, deren Zähler längs des Bogens 02 reguläre Functionen von \(t\), und deren Nenner die Determinanten
\[\begin{vmatrix} F_{x'x'}&F_{x'y'}\\ x'&y' \end{vmatrix}, \quad \begin{vmatrix} F_{y'x'}&F_{y'y'}\\ x'&y' \end{vmatrix}\]
sind, welche mit Berücksichtigung der in § 16 abgeleiteten Identitäten in folgende Form gebracht werden können:
\[F_1y'(x'^2+y'^2)=F_1y'=\frac{\bar f_{qq}}{y'^2}, \quad F_1x'(x'^2+y'^2)=F_1x'=\frac{f_{pp}}{x'^2}\text{\Sic{K-87}}.\]
Führen wir daher die in § 17 geltende Beschränkung wieder ein, dass für jedes Linienelement des Bogens 02 die Grösse \(F_1\) von Null verschieden sei, womit möglicherweise gewisse singuläre Lösungen der Gleichungen (95), (96) ausgeschlossen werden, so erhält man für \(x''\) und \(y''\), indem man das eine oder andere der Systeme (95), (96) zu Grunde legt, Ausdrücke, die in der Umgebung jedes durch ein Element des Bogens 02 definirten Werthsystemes \((x,y,x',y')\) regulär sind. Schreibt man für diese Ausdrücke
\[\frac{dx'}{dt}=M(x,y,x',y'), \quad \frac{dy'}{dt}=N(x,y,x',y')\]
und fügt die Gleichungen
\[\frac{dx}{dt}=x', \quad \frac{dy}{dt}=y'\]
hinzu, deren rechte Seiten stets regulär sind, so erhält man ein System von der in § 27 betrachteten Beschaffenheit, in welchem \(x\) durch \(t\) ersetzt ist, und das Intervall \(\mathfrak J\) von \(t_0\) oder 0 bis \(t_2\) reicht. Es giebt daher ein Integralsystem von der Form
\[x=X(t,a,b,\alpha,\beta), \quad y=Y(t,a,b,\alpha,\beta), \tag{97}\]
in welchem die Functionen \(X,Y\) regulär sind, sobald \(t\) dem bezeichneten Intervall angehört, und die Differenzen
\[|a-x_0|, \quad |b-y_0|, \quad |\alpha-x'_0|, \quad |\beta-y'_0|\]
hinreichend klein sind; dabei gelten die Identitäten
\[\begin{aligned} X(0,a,b,\alpha,\beta)&=a, &X_t(0,a,b,\alpha,\beta)&=\alpha,\\ Y(0,a,b,\alpha,\beta)&=b, &Y_t(0,a,b,\alpha,\beta)&=\beta. \end{aligned} \tag{98}\]
Führt man daher die Bedingung \NFolio{K}{109}\[\alpha^2+\beta^2=1\]
ein, so hat man nach der zweiten Gleichung (95) allgemein
\[X_t^2+Y_t^2=1,\]
und die Grösse \(t\) repräsentirt auch auf allen Curven
\[x=X, \quad y=Y\]
die Bogenlänge, gemessen vom Punkte \((a,b)\) an.

\Sect{30}

Setzen wir nun die Gleichung
\[\Gamma(a,b)=0 \tag{99}\]
an, welche, wenn \(a\) und \(b\) Coordinaten sind, eine in der Stelle \(a=x_0,b=y_0\) reguläre Curve \(\mathfrak C_0\) darstelle, längs deren \(\Gamma_a\) und \(\Gamma_b\) nirgends zugleich verschwinden, so definiren die Gleichungen (97) eine Schar von Extremalen, welche von den Punkten der Curve \(\mathfrak C_0\) mit dem Werthe \(t=0\) ausgehen. Sie schneiden diese Curve transversal, wenn die weitere Annahme
\[\Lambda(a,b,\alpha,\beta)=\Gamma_bF_{x'}(\alpha,b,\alpha\,\beta)\text{\Sic{K-26}}-\Gamma_aF_{y'}(a,b,\alpha,\beta)=0 \tag{100}\]
eingeführt wird. Offenbar hat man
\[\begin{aligned} \Lambda_{\alpha} &=\Gamma_bF_{x'x'}(a,b,\alpha,\beta)-\Gamma_aF_{y'x'}(a,b,\alpha,\beta)\\ &=\beta F_1(a,b,\alpha,\beta)(\alpha\Gamma_a+ \beta\Gamma_b),\\ \Lambda_{\beta} &=-\alpha F_1(a,b,\alpha,\beta)(\alpha\Gamma_a+ \beta\Gamma_b); \end{aligned}\]
die Functionaldeterminante
\[\frac{\partial(\Lambda,\alpha^2+\beta^2)}{\partial(\alpha,\beta)} =2F_1(a,b,\alpha,\beta)(\alpha\Gamma_a+ \beta\Gamma_b)\]
ist also von Null verschieden, wenn dies von dem Ausdrucke

\[\alpha\Gamma_a+\beta\Gamma_b\]
gilt, mithin auch, wenn die Grösse
\[x'_0\Gamma_a(x_0,y_0)+y'_0\Gamma_b(x_0,y_0)\]
nicht verschwindet, d. h. wenn die Curve \(\mathfrak C_0\) im Punkte 0 vom Bogen 02 nicht berührt wird. Das könnte nur eintreten, wenn die Gleichungen
\[\begin{gathered} x'_0\Gamma_a(x_0,y_0)+y'_0\Gamma_b(x_0,y_0)=0,\\ F_{y'}(x_0,y_0,x'_0,y'_0)\Gamma_a(x_0,y_0) -F_{x'}(x_0,\ldots,y'_0)\Gamma_b(x_0,y_0)=0 \end{gathered}\]
zusammen bestünden, woraus die Gleichung
\[F(x_0,y_0,x'_0,y'_0)=0\]
folgen würde. Schliessen wir diese wie in § 15 aus, so ergeben die Gleichungen \NFolio{K}{110}\[\alpha^2+\beta^2=1, \quad \Lambda(a,b,\alpha,\beta)=0, \tag{101}\]
für \(\alpha\) und \(\beta\) reguläre Ausdrücke mit den Argumenten \(a,b\). Da ferner die Gleichung (99) eine der Grössen \(a,b\) als reguläre Function der anderen definirt, z. B. \(b\) als Function von \(a\), wenn die Ungleichung
\[\Gamma_b(x_0,y_0)\gtrless0\]
gilt, so erscheinen auf Grund der Gleichungen (99), (100), (101) alle vier in \(X\) und \(Y\) auftretenden Constanten durch \(a\) allein ausgedrückt, so dass die Gleichungen der Extremalenschar die Form
\[x=X=\xi(t,a), \quad y=Y=\eta(t,a)\]
annehmen, und die Functionen \(\xi\) und \(\eta\) in der Stelle \((0,x_0)\) regulär sind. Dabei ist offenbar
\[\xi_t=X_t, \quad \xi_a=X_a+X_b\frac{db}{da}+X_{\alpha}\frac{d\alpha}{da}+X_{\beta}\frac{d\beta}{da},\]
und diese Gleichungen bleiben gültig, wenn man \(\xi\) durch \(\eta\) und \(X\) durch \(Y\) ersetzt.

Jetzt bilden wir die Functionaldeterminante
\[2D=\frac{\partial(X,Y,\alpha^2+\beta^2,\Gamma,\Lambda)}{\partial(t,a,b,\alpha,\beta)} = \begin{vmatrix} X_t&X_a&X_b&X_{\alpha}&X_{\beta}\\ Y_t&Y_a&Y_b&Y_{\alpha}&Y_{\beta}\\ 0&0&0&2\alpha&2\beta\\ 0&\Gamma_a&\Gamma_b&0&0\\ 0&\Lambda_a&\Lambda_b&\Lambda_{\alpha}&\Lambda_{\beta} \end{vmatrix}\]
und berücksichtigen, dass den Gleichungen (98) zufolge gesetzt werden kann
\[X=a+\alpha t+[t]_2, \quad Y=b+\beta t+[t]_2;\]
dann ergiebt sich für \(t=0\):
\[\begin{gathered} X_a=1, \quad X_b=X_{\alpha}=X_{\beta}=0, \quad X_t=\alpha,\\ Y_b=1, \quad Y_a=Y_{\alpha}=Y_{\beta}=0, \quad Y_t=\beta, \end{gathered}\]
mithin auf Grund der obigen Werthe \(\Lambda_{\alpha},\Lambda_{\beta}\):
\[D\big|^{t=0}= \begin{vmatrix} \alpha&1&0&0&0\\ \beta&0&1&0&0\\ 0&0&0&\alpha&\beta\\ 0&\Gamma_a&\Gamma_b&0&0\\ 0&\Lambda_a&\Lambda_b&\beta&-\alpha \end{vmatrix} F_1(\alpha\Gamma_a+\beta\Gamma_b) =-F_1(\alpha\Gamma_a+ \beta\Gamma_b)^2,\]
\NFolio{K}{111}ein Werth, der offenbar von Null verschieden ist. Multiplicirt man nun in \(D\) die dritte, vierte und fünfte Verticalreihe mit

\[\frac{db}{da},\quad \frac{d\alpha}{da},\quad \frac{d\beta}{da}\]
und addirt sie zur zweiten, so ergiebt sich:
\[\begin{aligned} D &= \begin{vmatrix} \xi_t&\xi_a\\ \eta_t&\eta_a \end{vmatrix} \begin{vmatrix} 0&\alpha&\beta\\ \Gamma_b&0&0\\ \Lambda_b&\Lambda_{\alpha}&\Lambda_{\beta} \end{vmatrix}\\ &= \begin{vmatrix} \xi_t&\xi_a\\ \eta_t&\eta_a \end{vmatrix} \Gamma_bF_1(\alpha\Gamma_a+\beta\Gamma_b); \end{aligned}\]
mithin ist auch die Grösse
\[\Delta=\frac{\partial(\xi,\eta)}{\partial(t,a)}\]
in der Nähe der Stelle 0 von Null verschieden. Die construirten Extremalen, welche die Curve \(\mathfrak C_0\) transversal schneiden, bilden also, wenn man sie nicht über eine gewisse Grenze hinaus in Betracht zieht, genau im Sinne des § 14 ein Feld des Bogens 02 oder eines in 0 beginnenden endlichen Theiles desselben.

Die Grösse \(D\) enthält, wenn man sie für die Curven\Sic{K-88} 02 bildet, nur die ersten und zweiten Ableitungen von \(\Gamma\) für das Werthsystem \(a=x_0,b=y_0\); man schliesst daraus leicht, dass irgend zwei Curven \(\mathfrak C_0\), welche sich im Punkte 0 osculiren, auf der Extremale 02 dieselben Brennpunkte haben. Zieht sich die Curve \(\mathfrak C_0\) in einen Punkt 0 zusammen, so sind \(a\) und \(b\) nicht mehr frei veränderlich und können unter den Functionszeichen \(X,Y\) weggelassen werden. Die Determinante
\[D_0(t)= \begin{vmatrix} X_t&X_{\alpha}&X_{\beta}\\ Y_t&Y_{\alpha}&Y_{\beta}\\ 0&\alpha&\beta \end{vmatrix} =\frac{\partial(X,Y,\alpha^2+\beta^2)}{\partial(t,\alpha,\beta)}\text{\Sic{K-89}}\]
kann den Gleichungen (98) zufolge geschrieben werden:
\[D_0(t)= \begin{vmatrix} \alpha+[t]_1&t+[t]_2&[t]_2\\ \beta+[t]_1&[t]_2&t+[t]_2\\ 0&\alpha&\beta \end{vmatrix} =\begin{vmatrix} \alpha&t&0\\ \beta&0&t\\ 0&\alpha&\beta \end{vmatrix}+[t]_2=-t+[t]_2,\]
sie verschwindet also zwar im Punkte 0 selbst, nicht aber in der Umgebung desselben. Ist nun z. B. \(y'_0\) von Null verschieden, \(\beta\) als Function von \(\alpha\) also an der Stelle \(x'_0\) regulär, und setzen wir \NFolio{K}{112}\[X(t,\alpha,\sqrt{1-\alpha^2})=\xi(t,\alpha), \quad Y(t,\alpha,\sqrt{1-\alpha^2})=\eta(t,\alpha),\]
so sind \(\xi\) und \(\eta\) an der Stelle \((0,x'_0)\) regulär, und es ist
\[\alpha+\beta\frac{d\beta}{d\alpha}=0,\]
\[\xi_{\alpha}=X_{\alpha}+X_{\beta}\frac{d\beta}{d\alpha}, \quad \eta_{\alpha}=Y_{\alpha}+Y_{\beta}\frac{d\beta}{d\alpha};\]
hieraus folgt leicht:
\[D_0(t)=\frac{\partial(\xi,\eta)}{\partial(t,\alpha)}\beta=\beta\Delta.\]

Mithin ist auch \(\Delta\) in der Umgebung des Punktes 0 von Null verschieden, und wenn 1 ein hinreichend nahe bei 0 liegender Punkt des Bogens 02 ist, kann der Bogen 12 wenigstens in der Nähe des Punktes 1 mit einem Felde umgeben werden, dessen Extremalen alle durch den Punkt 0 gehen.

\Sect{31}

Beschränken wir die vier in \(X\) und \(Y\) auftretenden Constanten nur durch die Relationen
\[\alpha^2+\beta^2=1, \quad \Gamma(a,b)=0,\]
so können wir sie durch zwei Constante ausdrücken, etwa \(a\) und
\[c=\frac{\beta}{\alpha},\]
wenn die Grössen
\[x'_0, \quad \Gamma_b(x_0,y_0)\]
von Null verschieden sind. Erhalten wir dann
\[x=\mathfrak{x}(t,a,c), \quad y=\mathfrak{y}(t,a,c), \tag{102}\]
so sind \(\mathfrak{x}\) und \(\mathfrak{y}\) regulär an der Stelle
\[t=0, \quad a=x_0, \quad c=\frac{y'_0}{x'_0},\]
und haben die Form
\[\mathfrak{x}(t,a,c)=a+\frac{t}{\sqrt{1+c^2}}+[t]_2,\]
\[\mathfrak{y}(t,a,c)=b+\frac{ct}{\sqrt{1+c^2}}+[t]_2,\]
wobei die Quadratwurzel beide Male dasselbe Vorzeichen hat. Hieraus ergiebt sich für \(t=0\) \NFolio{K}{113}\[\frac{\partial(\mathfrak{x},\mathfrak{y})}{\partial(t,a)}= \begin{vmatrix} \dfrac{1}{\sqrt{1+c^2}}&1\\[6pt] \dfrac{c}{\sqrt{1+c^2}}&\dfrac{db}{da} \end{vmatrix} =\frac{\dfrac{db}{da}-c}{\sqrt{1+c^2}};\]
dieser Werth ist, wenn die Grösse

\[\left|c-\frac{y'_0}{x'_0}\right|\]
hinreichend klein bleibt, von Null verschieden, da die Extremale \(\mathfrak C\) und die Curve \(\Gamma=0\) nach Voraussetzung sich nicht berühren. Man kann daher die Gesammtheit aller Extremalen, welche von einer bestimmten, etwa \(\mathfrak C\), hinreichend wenig verschieden sind, in der Umgebung eines bestimmten, der letzteren angehörigen Punktes 0 in der Form (102) darstellen, wobei, wenn man \(\mathfrak C\) selbst für \(a=a_0,c=c_0\) erhält und dem Punkte 0 der Parameter \(t_{00}\) zugehört, an der Stelle \((t_{00},a_0,c_0)\) die Functionen \(\mathfrak{x},\mathfrak{y}\) regulär sind, und mindestens eine der Grössen
\[\theta_1(t,a,c)=\frac{\partial(\mathfrak{x},\mathfrak{y})}{\partial(t,a)}, \quad \theta_2(t,a\,c)\text{\Sic{K-27}}=\frac{\partial(\mathfrak{x},\mathfrak{y})}{\partial(t,c)}\]
von Null verschieden ist. Jedoch brauchen die Functionen \(\mathfrak{x}\) und \(\mathfrak{y}\) nicht nothwendig die oben angegebene specielle Form zu haben, welche nur als concretes Beispiel die ausgesprochene Behauptung erweist.

Fasst man nun speciell die durch den Punkt 0 gehenden Extremalen ins Auge, so ist für dieselben
\[x_0=\mathfrak{x}(t_0,a,c), \quad y_0=\mathfrak{y}(t_0,a,c);\]
diese Gleichungen kann man zufolge der für die Grössen \(\theta\) geltenden Voraussetzung nach \(t_0\) und \(a\) oder \(t_0\) und \(c\) auflösen; hat man etwa
\[\theta_2(t_{00},a_0,c_0)\gtrless0,\]
so erhält man für \(t_0-t_{00}\) und \(c-c_0\) Ausdrücke von der Form \([a-a_0]_1\), und die mit diesen gebildeten Werthe
\[\mathfrak{x}(t,a,c)=\xi(t,a), \quad \mathfrak{y}(t,a,c)=\eta(t,a)\]
sind an der Stelle
\[t=t_{00}, \quad a=a_0\]
regulär. Da ferner
\[\xi_t=\mathfrak{x}_t, \quad \xi_a=\mathfrak{x}_a+\mathfrak{x}_c\frac{dc}{da}, \quad \eta_t=\mathfrak{y}_t, \quad \eta_a=\mathfrak{y}_a+\mathfrak{y}_c\frac{dc}{da},\]
\[\left.\mathfrak{x}_tdt_0+\mathfrak{x}_ada+\mathfrak{x}_cdc\right|^0=0, \quad \left.\mathfrak{y}_tdt_0+\mathfrak{y}_ada+\mathfrak{y}_cdc\right|^0=0,\]
\NFolio{K}{114}und letztere Gleichungen ergeben
\[\frac{dc}{da}=-\frac{\theta_1(t_0,a,c)}{\theta_2(t_0,a,c)},\]
so erhält man
\[\Delta=\frac{\partial(\xi,\eta)}{\partial(t,a)} =\theta_1(t,a,c)+\theta_2(t,a,c)\frac{dc}{da} =\frac{D(t_0,t)}{\theta_2(t_0,a,c)},\]
wobei gesetzt ist
\[D(t_0,t)= \begin{vmatrix} \theta_1(t,a,c)&\theta_2(t,a,c)\\ \theta_1(t_0,a,c)&\theta_2(t_0,a,c) \end{vmatrix} =-D(t,t_0).\]
Dieser von Weierstrass betrachtete Ausdruck ist auch die Determinante der Coëfficienten von \(dt,dt_0,da,dc\) in den Linearformen \(dx_0,dy_0,dx,dy\); man verificirt nämlich leicht die Identität
\[-D(t_0,t)= \begin{vmatrix} \mathfrak{x}_t(t)&0&\mathfrak{x}_a(t)&\mathfrak{x}_c(t)\\ \mathfrak{y}_t(t)&0&\mathfrak{y}_a(t)&\mathfrak{y}_c(t)\\ 0&\mathfrak{x}_t(t_0)&\mathfrak{x}_a(t_0)&\mathfrak{x}_c(t_0)\\ 0&\mathfrak{y}_t(t_0)&\mathfrak{y}_a(t_0)&\mathfrak{y}_c(t_0) \end{vmatrix}.\]

Der für \(\Delta\) erhaltene Ausdruck zeigt, dass die \Example{38}Jacobi'sche Bedingung des Extremums auf irgend einer Extremale für den Bogen 12 erfüllt ist, wenn die Punkte 0, 1, 2 in der Richtung wachsender \(t\) auf einander folgen und die Gleichung
\[D(t_0,t)=0\]
in dem Intervall von \(t_0\) bis \(t_2\) keine andere Wurzel als \(t=t_0\) besitzt. Diese Form der Jacobi'schen Bedingung benutzt den ausserhalb des untersuchten Bogens 12 liegenden Punkt 0, ein Uebelstand, dem in folgender Weise abzuhelfen ist. Liegen \(t\) und \(t_0\) in der Nähe eines festen Werthes \(t_1\), so kann man entwickeln
\[\begin{aligned} D(t,t_0)&=[t-t_1,t_0-t_1]_1\\ &=[(t-t_0)+(t_0-t_1),t_0-t_1]_1 =\sum_{\mathfrak{a}}^{1,\infty}f_{\mathfrak{a}}(t_0)(t-t_0)^{\mathfrak{a}}; \end{aligned} \tag{103}\]
die Coëfficienten dieser Reihe erscheinen zunächst als Functionen von \(t_0\) und \(t_1\), müssen aber von letzterem Argument ebenso wie \(D(t,t_0)\) unabhängig sein. Da ferner \(\theta_1\) und \(\theta_2\) als specielle Fälle der Grösse \(\Delta\) angesehen werden können, welche nach § 24 nicht mit ihrer Ableitung nach \(t\) zugleich verschwindet, so gilt dasselbe von \(D(t,t_0)\), wenn dieser Ausdruck nicht identisch verschwindet, und es folgt \NFolio{K}{115}\[|f_1(t_0)|>0.\]
Beschränkt man daher die Grösse \(t_0\) auf ein gewisses Intervall
\[|t_0-t_1|<\varepsilon, \tag{104}\]
so liegt die Grösse \(|f_1(t_0)|\) oberhalb einer positiven Grenze \(\gamma\). Der ursprünglichen Entwickelung (103) zu Folge giebt es ferner solche positive Constante \(g,\rho\), dass bei der Voraussetzung
\[|t_0-t_1|<\rho, \quad |t-t_1|<\rho \tag{105}\]
die Ungleichung
\[\frac1{\mathfrak{a}!}\left|\frac{\partial^{\mathfrak{a}}D(t_0,t)}{\partial t^{\mathfrak{a}}}\right|<g\rho^{-\mathfrak{a}}\]
besteht, und da die linke Seite für \(t=t_0\) in \(|f_{\mathfrak{a}}(t_0)|\) übergeht, folgt bei Voraussetzung der ersten Ungleichung (105)
\[|f_{\mathfrak{a}}(t_0)|<g\rho^{-\mathfrak{a}},\]
\[\left|\sum_{\mathfrak{a}}^{2,\infty}f_{\mathfrak{a}}(t_0)(t-t_0)^{\mathfrak{a}-1}\right| <\frac{g}{\rho}\sum_{\mathfrak{a}}^{2,\infty}\left|\left(\frac{t-t_0}{\rho}\right)^{\mathfrak{a}-1}\right|.\]
Es giebt daher eine nur von \(g,\rho,\gamma\), nicht aber von \(t_0\) abhängige positive Constante \(\delta\) von der Beschaffenheit, dass bei der Annahme
\[|t-t_0|<\delta\]
und den Voraussetzungen (104), (105) die Ungleichung
\[\left|f_1(t_0)+\sum_{\mathfrak{a}}^{2,\infty}f_{\mathfrak{a}}(t_0)(t-t_0)^{\mathfrak{a}-1}\right|>0\]
besteht, die Gleichung
\[D(t_0,t)=0\]
also zwischen \(t_0-\delta\) und \(t_0+\delta\) keine andere Wurzel besitzt, als \(t=t_0\).

Jetzt werde \(t_0\) so nahe bei \(t_1\) angenommen, dass nicht nur die Relationen (104), (105) erfüllt sind, sondern auch, wenn \(\delta_0\) eine zwischen 0 und \(\delta\) liegende Constante ist, die Ungleichungen
\[t_0<t_1<t_0+\delta, \quad t_0+\delta>t_1+\delta_0 \tag{106}\]
bestehen. Vorausgesetzt werde ferner, dass die Gleichung
\[D(t_1,t)=0 \tag{107}\]
in dem Intervall von \(t_1\) bis \(t_2\) allein die Wurzel \(t=t_1\) habe, in dem Intervall von \(t_1+\delta_0\) bis \(t_2\) also gar keine. Dann gilt letzteres auch, sobald \(|t_1-t_0|\) hinreichend klein ist, für die Gleichung
\[D(t_0,t)=0,\]
\NFolio{K}{116}welche zwischen \(t_0-\delta\) und \(t_0+\delta\), mithin auch nach (106) zwischen \(t_0-\delta\) und \(t_1+\delta_0\) nur die eine Wurzel \(t_0\) besitzt; diese ist also auch die einzige Wurzel der letzten Gleichung für das ganze Intervall von \(t_0\) bis \(t_2\). Damit ist gezeigt, dass unter der für die Gleichung (107) eingeführten Voraussetzung die Jacobi'sche Bedingung in der oben angegebenen Form erfüllt ist, d. h. dass die durch einen passend gewählten Punkt 0 gehenden Extremalen ein Feld des Bogens 12 bilden. Die Jacobi'sche Bedingung kann daher auch, wenn es sich um das Extremum für den Bogen 12 bei festen Endpunkten handelt, durch die Forderung ersetzt werden, dass die Gleichung (107) auf der Strecke von \(t_1\) bis \(t_2\) keine andere Wurzel als \(t=t_1\) besitze.

Kann man speciell \(x=t\) setzen, so erhält man
\[y=\mathfrak{y}(x,a,c), \quad \theta_1=\frac{\partial y}{\partial a}, \quad \theta_2=\frac{\partial y}{\partial c},\]
\[D(t_0,t)=\Delta(x_0,x)= \begin{vmatrix} \dfrac{\partial y}{\partial a}&\dfrac{\partial y}{\partial c}\\[6pt] \left.\dfrac{\partial y}{\partial a}\right|^0& \left.\dfrac{\partial y}{\partial c}\right|^0 \end{vmatrix};\]
setzt man diesen Ausdruck gleich Null, so hat man das Kriterium der conjugirten Punkte in der von Hesse gegebenen Form.

\setcounter{footnote}{0}\PaperStart{5}{Das einfachste relative Extremum}
\NFolio{K}{117}\PartTitle{Vierter Abschnitt.}{Das einfachste relative Extremum.}

\Sect{32}

Die \Example{36}isoperimetrische Aufgabe im weiteren Sinne des Wortes verlangt, ein Integral
\[J=\int f(x,y,p)\,dx=\int F(x,y,x',y')\,dt\]
zu einem Extremum zu machen, wenn ein anderes Integral derselben Form
\[K=\int g(x,y,p)\,dx=\int G(x,y,x',y')\,dt\]
einen vorgeschriebenen Werth hat; d. h. unter allen Curven, welche dem Integral \(K\) den vorgeschriebenen Werth geben, diejenige zu finden, längs deren \(J\) einen extremen Werth erhält. Ein solches Extremum heisst ein \textbf{relatives}, die bisher betrachteten im Gegensatz dazu \textbf{absolute} Extrema. Die isoperimetrische Aufgabe im engeren Sinne erhält man, wenn \(J\) das Flächenintegral und \(K\) die Bogenlänge ist.

Um nun zunächst nothwendige Bedingungen dieses Extremums abzuleiten, sei \(\mathfrak{B}\) ein Curvenstück von den in §§ 2 und 4 für den ebenso bezeichneten Bogen geforderten Eigenschaften; die Functionen \(F\) und \(G\) seien regulär für die durch die Elemente dieses Bogens definirten Argumentsysteme. Längs desselben mögen die Punkte 0, 1, 2, 3 in der Richtung wachsender Werthe von \(t\) auf einander folgen; dann variiren wir die beiden Bögen 01 und 23 nach der in § 8 benutzten Methode.

Bezeichnen wir durch \(\varepsilon,\eta,\bar\varepsilon,\bar\eta\) Constante, und setzen
\[T=(t-t_0)^3(t_1-t)^3, \quad U=(t-t_2)^3(t_3-t)^3,\]
so sei für den Bogen 01 \NFolio{K}{118}\[\delta x=\varepsilon T, \quad \delta y=\eta T,\]
ferner für den Bogen 23
\[\delta x=\bar\varepsilon U, \quad \delta y=\bar\eta U,\]
ausserhalb der Strecken 01 und 23 aber überall
\[\delta x=\delta y=0.\]
Da die ersten und zweiten Ableitungen der Grössen \(\delta x,\delta y\) in den Stellen 0, 1, 2, 3 verschwinden, so beschreibt der Punkt \((x+\delta x,y+\delta y)\) eine Curve von den für \(\mathfrak{B}\) vorausgesetzten Stetigkeitseigenschaften. Offenbar bestehen in der Bezeichnung der beiden ersten Abschnitte die Gleichungen
\[\Delta J=\Delta J_{01}+\Delta J_{23}, \quad \Delta K=\Delta K_{01}+\Delta K_{23}; \tag{1}\]
damit also längs der variirten Curve das Integral \(K\) denselben Werth habe, wie längs der ursprünglichen, hat man die Gleichung
\[\Delta K=\Delta K_{01}+\Delta K_{23}=0\]
zu erfüllen.

Setzen wir weiter
\[P=F_x-F'_{x'},\quad Q=F_y-F'_{y'},\quad R=G_x-G'_{x'},\quad S=G_y-G'_{y'},\]
so ist nach § 4, wenn die Variationen an den Grenzen der Integration verschwinden,
\[\Delta J=\delta J+\int dt\,[\delta x,\delta y,\delta x',\delta y']_2,\]
\[\delta J=\int dt\,(P\delta x+Q\delta y),\]
und analoge Formeln gelten für das Integral \(K\); hieraus ergiebt sich bei der angegebenen speciellen Variation auf Grund der Formeln (1)
\[\begin{aligned} \Delta J={}&\varepsilon\int_0^1PT\,dt+ \eta\int_0^1QT\,dt+ \bar\varepsilon\int_2^3PU\,dt+ \bar\eta\int_2^3QU\,dt\\ &+[\varepsilon,\eta,\bar\varepsilon,\bar\eta]_2, \end{aligned}\]
\[\begin{aligned} \Delta K={}&\varepsilon\int_0^1RT\,dt+ \eta\int_0^1ST\,dt+ \bar\varepsilon\int_2^3RU\,dt+ \bar\eta\int_2^3SU\,dt\\ &+[\varepsilon,\eta,\bar\varepsilon,\bar\eta]_2. \end{aligned}\]
Soll nun die Curve \(\mathfrak{B}\) ein \Example{56}relatives Extremum des Integrals \(J\) im definirten Sinne liefern, so muss \(\Delta J\) bei allen variirten Curven, für welche \(\Delta K\) verschwindet, ein festes Vorzeichen haben. Hieraus folgt, da die Constanten \(\varepsilon,\eta,\bar\varepsilon,\bar\eta\) frei verfügbar sind, nach § 7, dass die Determinanten zweiter Ordnung, welche aus irgend zwei Verticalreihen des Schemas \NFolio{K}{119}\[\begin{array}{cccc} \displaystyle \int_0^1RT\,dt,&\displaystyle \int_0^1ST\,dt,&\displaystyle \int_2^3RU\,dt,&\displaystyle \int_2^3SU\,dt,\\ \displaystyle \int_0^1PT\,dt,&\displaystyle \int_0^1QT\,dt,&\displaystyle \int_2^3PU\,dt,&\displaystyle \int_2^3QU\,dt, \end{array}\]
gebildet sind, verschwinden müssen. Da die Grösse \(T\) auf der Strecke 01, ebenso \(U\) auf der Strecke 23 positiv ist, kann man dieses Schema in folgende Form bringen:
\[\begin{array}{cccc} \displaystyle R_m\int_0^1T\,dt,&\displaystyle S_m\int_0^1T\,dt,&\displaystyle R_\mu\int_2^3U\,dt,&\displaystyle S_\mu\int_2^3U\,dt,\\ \displaystyle P_m\int_0^1T\,dt,&\displaystyle Q_m\int_0^1T\,dt,&\displaystyle P_\mu\int_2^3U\,dt,&\displaystyle Q_\mu\int_2^3U\,dt, \end{array}\]
wobei das Suffix \(m\) bedeute, dass für \(t\) ein Werth des Intervalls von \(t_0\) bis \(t_1\) genommen werden soll, und \(\mu\) dieselbe Bedeutung für das Intervall von \(t_2\) bis \(t_3\) hat. Die hier auftretenden Integrale sind alle positiv; es verschwinden also auch alle Determinanten zweiter Ordnung, welche aus Verticalen des Systems
\[\begin{array}{cccc} R_m,&S_m,&R_\mu,&S_\mu,\\ P_m,&Q_m,&P_\mu,&Q_\mu, \end{array} \tag{2}\]
gebildet sind.

Jetzt bedenken wir, dass \(P,Q,R,S\) bei den vorausgesetzten Eigenschaften des Bogens \(\mathfrak{B}\) stetige Functionen von \(t\) sind; werden also die Strecken 01 und 23, indem man die Punkte 0 und 2 festhält, unbegrenzt verkleinert, so nähern sich die Grössen mit den Suffixen \(m\) und \(\mu\) bestimmten Grenzwerthen:
\[\lim P_m=P_0, \quad \lim Q_m=Q_0, \quad \lim P_\mu=P_2, \quad \lim Q_\mu=Q_2,\]
\[\lim R_m=R_0, \quad \lim S_m=S_0, \quad \lim R_\mu=R_2, \quad \lim S_\mu=S_2,\]
und es gilt für die aus diesen Grössen gebildeten Determinanten zweiter Ordnung dasselbe, wie betreffs der Grössen (2). Speciell bestehen die Gleichungen
\[P_0S_2-R_0Q_2=0, \quad Q_0S_2-S_0Q_2=0.\]

Wir führen nunmehr die Voraussetzung ein, dass die Curve \(\mathfrak{B}\) nicht Extremale eines der beiden Integrale \(J\) und \(K\) sei, so dass weder die Grössen \(R\) und \(S\), noch die Grössen \(P\) und \(Q\) längs derselben überall verschwinden. Dann kann man den Punkt 2 so wählen, dass eine der Grössen \(P_2,Q_2\), etwa \(Q_2\), von Null verschieden ist, und die letzten Gleichungen ergeben \NFolio{K}{120}\[P_0\frac{S_2}{Q_2}-R_0=Q_0\frac{S_2}{Q_2}-S_0=0.\]
Wäre \(S_2=0\), so würde aus diesen Gleichungen bei willkürlicher Lage des Punktes 0 folgen
\[R_0=S_0=0,\]
die Curve \(\mathfrak{B}\) wäre also, entgegen der Voraussetzung, Extremale des Integrals \(K\). Es giebt daher eine endliche, von Null verschiedene und von der Lage des Punktes 0 unabhängige Grösse
\[\lambda=-\frac{Q_2}{S_2}\]
von der Beschaffenheit, dass die Gleichungen
\[P_0+\lambda R_0=Q_0+\lambda S_0=0\]
bestehen. Dieselbe Folgerung ergiebt sich, wenn \(P_2\) nicht verschwindet, aus den Gleichungen
\[P_0R_2-R_0P_2=0, \quad Q_0R_2-S_0P_2=0.\]
Die Curve \(\mathfrak{B}\) genügt daher den Differentialgleichungen
\[F_x-F'_{x'}+\lambda(G_x-G'_{x'})=0, \quad F_y-F'_{y'}+\lambda(G_y-G'_{y'})=0,\]
oder bei der Bezeichnung
\[H=F+\lambda G\]
den Gleichungen
\[H_x-H'_{x'}=0, \quad H_y-H'_{y'}=0,\]
in welchen \(\lambda\) eine endliche, von Null verschiedene Constante bedeutet. Jede Curve, welche bei willkürlichem, nicht verschwindendem Werth von \(\lambda\) diesen Gleichungen genügt, nennen wir eine \emph{Extremale} für das vorgelegte Problem des relativen Extremums; da man die Gleichungen durch \(\lambda\) dividiren kann, ist ersichtlich, dass die Gesammtheit der Extremalen dieselbe bleibt, wenn die Integrale \(J\) und \(K\) ihre Rollen vertauschen.

Das Resultat der Untersuchung kann jetzt dahin ausgesprochen werden, dass die Curve, welche das gesuchte relative Extremum liefert, bei den vorausgesetzten Stetigkeitseigenschaften nichts anderes sein kann, als ein Stück einer Extremale, wenn sie nicht etwa für eines der Integrale \(J,K\) im Sinne des \Example{1}absoluten Extremums eine Extremale ist. Letzteren Ausnahmefall lassen wir in der allgemeinen Theorie beiseite.

\NFolio{K}{121}\Sect{33}

Das Integral \(J\) sei speciell durch eine Curve 01 zu einem Extremum zu machen, deren Endpunkte nicht gegeben, sondern nur insofern beschränkt sind, als zwischen den Coordinaten \(x_0,y_0,x_1,y_1\) irgend welche Relationen
\[g_{\mathfrak{b}}(x_0,y_0,x_1,y_1)=0\]
vorgeschrieben werden, deren Anzahl nicht grösser als vier sein kann. Eine diese Aufgabe lösende Curve 01 von den Eigenschaften des Bogens \(\mathfrak{B}\), die wir als vorhanden annehmen, muss zunächst, abgesehen von dem am Schluss des § 32 bezeichneten Ausnahmefall, ein Stück einer Extremale sein; denn sonst könnte man sie nach § 32, ohne ihre Endpunkte zu verschieben, so variiren, dass \(J\) bei ungeändertem Werth von \(K\) sowohl zu- wie abnähme. Sollen sodann auch die Endpunkte variirt werden, so müssen die Gleichungen
\[g_{\mathfrak{b}}(x_0+\delta x_0,\ldots,y_1+\delta y_1)=0 \tag{3}\]
bestehen. Speciell setzen wir längs eines Bogens 02 der Curve 01
\[\delta x=\delta x_0\left(\frac{t-t_2}{t_0-t_2}\right)^3, \quad \delta y=\delta y_0\left(\frac{t-t_2}{t_0-t_2}\right)^3 +\varepsilon(t_2-t)^3(t-t_0)^3,\]
und längs eines von diesem getrennten Bogens 31
\[\delta x=\delta x_1\left(\frac{t-t_3}{t_1-t_3}\right)^3, \quad \delta y=\delta y_1\left(\frac{t-t_3}{t_1-t_3}\right)^3,\]
in dem Mittelstück 23 aber
\[\delta x=\delta y=0.\]
Dann sind die Variationen längs der ganzen Curve 01 nebst ihren ersten beiden Ableitungen stetige Functionen von \(t\).

Nun hat man allgemein
\[\Delta K_{01}=G_{x'}\delta x+G_{y'}\delta y\bigg|_0^1+ \int_0^1dt\{R\delta x+S\delta y +[\delta x,\delta y,\delta x',\delta y']_2\},\]
also bei der angegebenen speciellen Variation
\[\Delta K_{01}=[\delta x_0,\delta y_0,\delta x_1,\delta y_1]_1+ \varepsilon\int_0^2S(t_2-t)^3(t-t_0)^3\,dt +[\varepsilon,\delta x_0,\delta y_0,\delta x_1,\delta y_1]_2.\]
\NFolio{K}{122}Hier ist der Factor von \(\varepsilon\) von Null verschieden, da 01 eine reguläre Curve ist, auf welcher die Grösse \(S\) nur getrennte Nullstellen hat, wenn sie nicht überall verschwindet; in letzterem Falle kann, da die betrachtete Curve nicht Extremale des Integrals \(K\) sein soll, die Grösse \(R\) nicht längs der Curve 01 überall verschwinden, und man braucht nur in der ganzen Argumentation \(x\) und \(y\) zu vertauschen. Ist daher \(S\) wenigstens stellenweise von Null verschieden, so kann man das Intervall 02 so wählen, dass \(S\) in seinem Inneren von Null verschieden bleibt. Alsdann kann man aus der Gleichung
\[\Delta K_{01}=0 \tag{4}\]
ausrechnen
\[\varepsilon=[\delta x_0,\delta y_0,\delta x_1,\delta y_1]_1.\]
Andererseits hat man unter der Voraussetzung (4)
\[\Delta J_{01}=\Delta(J_{01}+\lambda K_{01});\]
analog der Formel für \(\Delta K_{01}\) ergiebt sich hieraus, wenn man die Gleichungen der Extremalen berücksichtigt,
\[\Delta J_{01}=H_{x'}\delta x+H_{y'}\delta y\bigg|_0^1+ \int_0^1dt\,[\delta x,\delta y,\delta x',\delta y']_2.\]
Bei der definirten speciellen Variation hat man also, indem man den obigen Ausdruck für \(\varepsilon\) einsetzt,
\[\Delta J_{01}=H_{x'}\delta x+H_{y'}\delta y\bigg|_0^1+ [\delta x_0,\delta y_0,\delta x_1,\delta y_1]_2.\]

Diese Grösse muss, wenn das gesuchte Extremum durch die Curve 01 geliefert werden soll, bei allen den Gleichungen (3) genügenden Werthen \(\delta x_0,\ldots,\delta y_1\) ein festes Vorzeichen haben; das erfordert nach § 7, dass die Gleichung
\[H_{x'}\delta x+H_{y'}\delta y\bigg|_0^1=0\]
eine Folge der linearen Relationen
\[\frac{\partial g_{\mathfrak{b}}}{\partial x_0}\delta x_0+ \frac{\partial g_{\mathfrak{b}}}{\partial y_0}\delta y_0+ \frac{\partial g_{\mathfrak{b}}}{\partial x_1}\delta x_1+ \frac{\partial g_{\mathfrak{b}}}{\partial y_1}\delta y_1=0\]
sei. Sind speciell \(x_0,y_0\) gegeben, und soll der Punkt 1 auf der Curve
\[h(x,y)=0\]
liegen, so dass immer
\[\delta x_0=\delta y_0=0,\]
so muss die Gleichung \NFolio{K}{123}\[H_{x'}\delta x+H_{y'}\delta y\bigg|^1=0\]
unter der Voraussetzung
\[h_x\delta x+h_y\delta y\bigg|^1=0\]
bestehen. Alsdann sagen wir, die Extremale 01 schneide die Curve \(h=0\) \textbf{transversal}. Dass dies eintritt, ist eine nothwendige Bedingung dafür, dass die Extremale 01 unter allen vom Punkte 0 zur Curve \(h=0\) gezogenen Linien, welche den vorgeschriebenen Werth \(K_{01}\) ergeben, ein Extremum des Integrals \(J\) liefere.

\Sect{34}

\textbf{Beispiele. Aufgabe IX.} Die Curve gegebener Länge zu finden, welche das Flächenintegral zum Maximum macht.

Man hat (§ 4) offenbar mit positiver Quadratwurzel
\[J=\int y\,dx=\int yx'\,dt, \quad K=\int dt\sqrt{x'^2+y'^2},\]
\[H=yx'+\lambda\sqrt{x'^2+y'^2}, \quad H_x=0,\]
also ergiebt sich als Gleichung der Extremalen zunächst
\[H_{x'}=y+\frac{\lambda x'}{\sqrt{x'^2+y'^2}}=a, \quad \frac{dx}{dy}=\frac{a-y}{\lambda\sqrt{1-\left(\dfrac{a-y}{\lambda}\right)^2}}, \tag{5}\]
und hieraus durch Integration
\[\frac{x-b}{\lambda}=\sqrt{1-\left(\frac{a-y}{\lambda}\right)^2}, \quad (y-a)^2+(x-b)^2=\lambda^2.\]
Die Gesammtheit aller Extremalen ist also mit der aller Kreise der Ebene identisch, und das Quadrat der \Example{37}isoperimetrischen Constante ist dem des Radius gleich. Sind die Endpunkte 0, 1 vorgeschrieben, so ist das Integral \(J\) gleich dem Flächenraum zwischen der Curve 01 und der geraden Strecke 01, vermehrt um die constante Fläche des von den Ordinaten der geraden Strecke bestrichenen Trapezes; soll also die erstere Fläche ein Maximum werden, so kann die gesuchte Curve mit den Eigenschaften des Bogens \(\mathfrak{C}\)\Sic{K-28} nichts anderes als ein Kreisbogen sein. Die transversale Lage wird durch die Gleichung
\[H_{x'}Dx+H_{y'}Dy= \left(y+\frac{\lambda x'}{\sqrt{x'^2+y'^2}}\right)Dx+ \frac{\lambda y'}{\sqrt{x'^2+y'^2}}Dy=0\]
definirt; an der \(x\)-Axe (\(y=0\)) geht sie in die speciellere Form \NFolio{K}{124}\[x'Dx+y'Dy=0\]
über. Soll also die gesuchte Curve in dem gegebenen Punkte 0 beginnen und in einem nicht vorgeschriebenen Punkte der \(x\)-Axe endigen, so ist die von dieser Axe, der Ordinate des Punktes 0 und der gesuchten Curve begrenzte Fläche bei gegebener Länge der letzteren in keinem anderen Falle ein Maximum, als wenn die Curve ein Kreisbogen ist, dessen Mittelpunkt auf der \(x\)-Axe liegt. (Vergl. Aufgabe III.)

Ist die gesuchte Curve geschlossen, so stellt das Integral \(J\) nach § 4 den von ihr umschlossenen Flächenraum dar, wenn man längs der Curve genau einmal herum integrirt; man hat dann die Bedingungen
\[x_0-x_1=y_0-y_1=0, \quad \delta x_0-\delta x_1=\delta y_0-\delta y_1=0,\]
infolge deren die Bedingung
\[H_{x'}\delta x+H_{y'}\delta y\bigg|_0^1=0\]
von selbst erfüllt ist, wenn die Curve in ihrem ganzen Verlaufe die Eigenschaften des Bogens \(\mathfrak{B}\) hat. Unter dieser Voraussetzung kann sie also bei gegebener Länge einen extremen Inhalt nur dann ergeben, wenn sie ein Kreis ist.

Soll der Inhalt nicht die von der Ordinate bestrichene, sondern die von der gesuchten und einer gegebenen Curve \(\mathfrak{H}\)
\[y=h(x)\]
umschlossene Fläche sein, so hat man
\[J=\int [y-h(x)]x'\,dt\]
zu setzen; es wird dann
\[H=[y-h(x)]x'+\lambda\sqrt{x'^2+y'^2},\]
die Grössen \(H_y,H_{y'}\) und \(H_x-H'_{x'}\) sind also dieselben wie im vorigen Falle, so dass die Extremalen auch jetzt noch Kreise sind. Die Bedingung des transversalen Schnittes ist
\[\left[y-h(x)+\frac{\lambda x'}{\sqrt{x'^2+y'^2}}\right]Dx+ \frac{\lambda y'}{\sqrt{x'^2+y'^2}}Dy=0;\]
die Curve \(\mathfrak{H}\) steht also auf den sie transversal schneidenden Extremalen senkrecht. Geometrisch am interessantesten wird diese Aufgabe, wenn der Endpunkt 1 oder auch beide Endpunkte 0 und 1 nicht vorgeschriebene Punkte der Curve \(\mathfrak{H}\) sind; dann \NFolio{K}{125}ist die Lösung, wenn eine solche existirt, ein zur Curve \(\mathfrak{H}\) in einem oder zwei Punkten normaler Kreis.

Das Vorzeichen der Grösse \(\lambda\) bestimmt die erste Gleichung (5). Ist nämlich die Richtung wachsender \(t\) gegen den nach aussen gehenden Radius des Kreises ebenso gelegen, wie die \(+y\)- zur \(+x\)-Axe, so hat man, da \(|\lambda|\) stets der Radius des Kreises ist,
\[\frac{x'}{\sqrt{x'^2+y'^2}}=-\frac{y-a}{|\lambda|},\]
also \(\lambda=|\lambda|\); das entgegengesetzte ergiebt sich, wenn die Richtung wachsender \(t\) zum Radius so liegt, wie die \(+x\)-Axe zur \(+y\)-Axe.

\textbf{Aufgabe X.} Auf einer gegebenen Fläche eine möglichst kurze Linie zu ziehen, die mit einer gegebenen Curve oder auch, wenn sie geschlossen ist, für sich allein ein Stück von gegebenem Flächeninhalt umschliesst (Curven kürzesten Umrings).

Auf der Fläche seien \(x\) und \(y\) \Example{35}isometrische, krummlinige Coordinaten, d. h. die Lage eines Punktes sei durch diese Grössen in einem gewissen, den Punkt \(x=y=0\) enthaltenden Gebiet eindeutig bestimmt; dabei habe das Linienelement die Form
\[ds=\sqrt{M(dx^2+dy^2)}.\]
Die Ordinate eines Punktes \((x,y)\) nennen wir das von ihm bis zur Linie \(y=0\) gezogene Stück einer Linie \(x=\mathrm{const}\). Dann ist \(Mdx\,dy\) die Grösse eines viereckigen Flächenelements, dessen Seiten Elemente der Linien \(x=\mathrm{const}.\) und \(y=\mathrm{const}.\) sind. Ist daher
\[y=h(x)\]
die Gleichung irgend einer Curve, so ist die von zwei benachbarten Ordinaten derselben begrenzte Fläche
\[dx\cdot\int_0^ydy\,M=dx\,[N(x,y)-N(x,0)],\]
wobei \(N\) eine der Gleichung
\[\frac{\partial N}{\partial y}=M\]
genügende Function von \(x\) und \(y\) ist. Die Gesammtfläche, welche von den Ordinaten der Curve \(y=h(x)\) bedeckt wird, wenn man den Bogen 01 ins Auge fasst, ist demnach \NFolio{K}{126}\[\int_0^1dx\{N[x,h(x)]-N[x,0]\}.\]
Bedeutet sodann \((x,y)\) einen Punkt einer anderen Curve 01, so ist die zwischen beiden liegende Fläche
\[K=\int_0^1dx\{N[x,y]-N[x,h(x)]\};\]
das zum Minimum zu machende Integral ist
\[J=\int_0^1dx\sqrt{M(1+p^2)};\]
man hat also
\[H=\sqrt{M(x'^2+y'^2)}+\lambda\{N[x,y]-N[x,h(x)]\}x',\]
und die eine Gleichung der Extremalen ist
\[H_y-H'_{y'}=\frac{M_y\sqrt{x'^2+y'^2}}{2\sqrt{M}}+ \lambda Mx'-\frac{d}{dt}\left(\frac{y'\sqrt{M}}{\sqrt{x'^2+y'^2}}\right)=0,\]
oder, indem man den Winkel \(\theta\) durch die Gleichungen
\[\cos\theta=\frac{x'}{\sqrt{x'^2+y'^2}}, \quad \sin\theta=\frac{y'}{\sqrt{x'^2+y'^2}}\]
definirt,
\[\lambda Mdx=d(\sqrt{M}\sin\theta)-\frac{ds}{\sqrt{M}}\frac{\partial\sqrt{M}}{\partial y}.\]
Nun ist offenbar
\[\frac{ds}{\sqrt{M}}=\sqrt{dx^2+dy^2}=dx\cos\theta+dy\sin\theta;\]
somit ergiebt die vorletzte Gleichung
\[\begin{aligned} \lambda Mdx={}&\left(\frac{\partial\sqrt{M}}{\partial x}dx+\frac{\partial\sqrt{M}}{\partial y}dy\right)\sin\theta +\sqrt{M}\,d\sin\theta\\ &-\frac{\partial\sqrt{M}}{\partial y}(dx\cos\theta+dy\sin\theta)\\ ={}&\left(\frac{\partial\sqrt{M}}{\partial x}\sin\theta-\frac{\partial\sqrt{M}}{\partial y}\cos\theta\right)dx+ \sqrt{M}\cos\theta\,d\theta, \end{aligned}\]
und da ferner
\[\cos\theta=\sqrt{M}\frac{dx}{ds}, \quad \sin\theta=\sqrt{M}\frac{dy}{ds},\]
so erhält man \NFolio{K}{127}\[\lambda M=\frac{\partial\sqrt{M}}{\partial x}\sin\theta- \frac{\partial\sqrt{M}}{\partial y}\cos\theta+M\frac{d\theta}{ds}.\]
Betrachtet man nun irgend eine Schar von Extremalen, welche zu demselben Werth von \(\lambda\) gehören und einen Theil der Fläche einfach bedecken, so kann \(\theta\) als Function von \(x\) und \(y\) angesehen werden, und man hat
\[\begin{aligned} \frac{d\theta}{ds}&=\frac{\partial\theta}{\partial x}\frac{dx}{ds}+ \frac{\partial\theta}{\partial y}\frac{dy}{ds} =\frac{1}{\sqrt{M}}\left(\cos\theta\frac{\partial\theta}{\partial x}+ \sin\theta\frac{\partial\theta}{\partial y}\right)\\ &=\frac{1}{\sqrt{M}}\left(-\frac{\partial\cos\theta}{\partial y}+ \frac{\partial\sin\theta}{\partial x}\right); \end{aligned}\]
diesen Werth in die vorige Gleichung eingesetzt, erhält man
\[\lambda M=-\frac{\partial(\sqrt{M}\cos\theta)}{\partial y}+ \frac{\partial(\sqrt{M}\sin\theta)}{\partial x}.\]
Hieraus ist auf Grund einer allgemeinen Formel von Bonnet ersichtlich, dass \(\lambda\) die \Example{25}geodätische Krümmung der betrachteten Curve ist. Die Curven kürzesten Umrings haben also constante geodätische Krümmung. Die transversale Lage fällt auch hier mit der senkrechten an der Curve \(y=h(x)\) zusammen.

Dass ein hinreichend begrenztes Stück einer Extremale in eine Schar der bezeichneten Art eingereiht werden kann, folgt aus § 30, da die Extremalen, welche zu einem festen Werth von \(\lambda\) gehören, als Extremalen des Integrals \(J+\lambda K\) im Sinne des absoluten Extremums angesehen werden können.

\Sect{35}

Die Extremalen einer isoperimetrischen Aufgabe hängen im Allgemeinen von drei Parametern ab, der Grösse \(\lambda\) und den beiden Integrationsconstanten, welche die Integration der Differentialgleichung des Problems einführt. Durch einen festen Punkt 0 geht daher im Allgemeinen eine zweifache Mannigfaltigkeit von Extremalen. Eine solche werde, was in vielen Einzelaufgaben leicht durchzuführen ist, durch die Gleichungen
\[x=\xi(t,a,b), \quad y=\eta(t,a,b)\]
dargestellt, über deren rechte Seiten wir folgende Voraussetzungen einführen. Liegt \(t\) in einem gewissen Intervall \(\mathfrak{T}\), so ergeben die Gleichungen
\[x=\xi(t,a_0,b_0), \quad y=\eta(t,a_0,b_0)\]
\NFolio{K}{128}ein nirgends singuläres, den Punkt 0 enthaltendes Stück einer bestimmten Extremale \(\mathfrak{C}\). Die Functionen \(\xi(t,a,b),\eta(t,a,b)\) seien regulär, sobald das Werthsystem \((t,a,b)\) einem beliebig begrenzten Gebiete \((\mathfrak{A})\) angehört, in welchem alle Werthsysteme, bei denen die Grössen \(|a-a_0|,|b-b_0|\) gewisse Grenzen nicht überschreiten, \(t\) aber dem Intervalle \(\mathfrak{T}\) angehört, enthalten sind. In diesem Gebiete \((\mathfrak{A})\) sei stets mindestens eine der Grössen \(\xi_t,\eta_t\) von Null verschieden und mögen die drei Functionaldeterminanten
\[\frac{\partial(\xi,\eta)}{\partial(t,a)}, \quad \frac{\partial(\xi,\eta)}{\partial(t,b)}, \quad \frac{\partial(\xi,\eta)}{\partial(a,b)} \tag{6}\]
niemals zugleich verschwinden; alsdann können auch die beiden ersten von ihnen nicht zugleich verschwinden, da, wenn z. B. \(\xi_t\) an der betreffenden Stelle von Null verschieden ist, aus den Gleichungen
\[\xi_t\eta_a-\eta_t\xi_a=\xi_t\eta_b-\eta_t\xi_b=0\]
folgen würde
\[\eta_a=\frac{\eta_t\xi_a}{\xi_t}, \quad \eta_b=\frac{\eta_t\xi_b}{\xi_t}, \quad \eta_a\xi_b-\eta_b\xi_a=0,\]
so dass alle drei Grössen (6) verschwänden, was wir ausschliessen. Endlich mögen im Gebiete \((\mathfrak{A})\) zu verschiedenen Werthsystemen der Grössen \(a,b\) verschiedene durch den festen Punkt 0 gehende Extremalen gehören, deren Integrations- und isoperimetrische Constanten als Functionen von \(a\) und \(b\) anzusehen sind. Die Gesammtheit dieser Extremalenbögen bezeichnen wir ebenfalls durch \((\mathfrak{A})\).

Die Grösse \(t_0\) kann auf den verschiedenen Extremalen dieser Schar verschiedene Werthe haben; ist sie gleich \(t_{00}\) für die Curve \(\mathfrak{C}\), so kann man aus mindestens einer der Gleichungen
\[x_0=\xi(t_0,a,b), \quad y_0=\eta(t_0,a,b)\]
für \(t_0\) einen Ausdruck von der Form
\[t_0-t_{00}=[a-a_0,b-b_0]_1\]
ableiten, da in mindestens einer jener Gleichungen die Ableitung der rechten Seite nach \(t_0\) für \(a=a_0,b=b_0\) nicht verschwindet. Ist ferner 1 ein von 0 verschiedener, dem Gebiet \((\mathfrak{A})\) angehöriger Punkt der Curve \(\mathfrak{C}\), so hat man bei den eingeführten Voraussetzungen \NFolio{K}{129}\[x_1=\xi(t_1,a_0,b_0), \quad y_1=\eta(t_1,a_0,b_0),\]
\[x-x_1=[t-t_1,a-a_0,b-b_0]_1, \quad y-y_1=[t-t_1,a-a_0,b-b_0]_1;\]
wenn daher z. B. die erste der Determinanten (6) für \(t=t_1,a=a_0,b=b_0\) von Null verschieden ist, so erhält man durch Auflösung dieser Gleichungen für \(a-a_0\) und \(t-t_1\) Ausdrücke von der Form
\[[x-x_1,y-y_1,b-b_0]_1.\]
Eine gewisse Umgebung des Punktes 1 wird also von den Extremalen der Schar \((\mathfrak{A})\) bedeckt, und zwar im Allgemeinen unendlich vielfach.

Jedes Bogenelement irgend einer Extremale der Schar \((\mathfrak{A})\) ergebe nun ein Werthsystem \((x,y,x',y')\), in dessen Umgebung die Functionen \(F\) und \(G\) regulär sind; dann kann man längs irgend einer dieser Curven, welche vom Punkte 3 durchlaufen werde, das Integral
\[\overline{J}_{03}=\int_0^3F\,dt= \int_{t_0}^{t_3}F[\xi(t,a,b),\ldots,\eta_t(t,a,b)]\,dt\]
bilden; dasselbe ist eine reguläre Function von \(t_3,a,b\) und man hat offenbar, da die untere Grenze \(t_0\) eine Function von \(a\) und \(b\) ist,
\[\frac{\partial\overline{J}_{03}}{\partial a} =-F\bigg|^0\frac{\partial t_0}{\partial a}+ \int_{t_0}^{t_3}\frac{\partial F(\xi,\ldots,\eta_t)}{\partial a}\,dt\]
\[=-F\bigg|^0\frac{\partial t_0}{\partial a}+ \int_{t_0}^{t_3}dt\{F_x\xi_a+F_y\eta_a+F_{x'}\xi_{at}+F_{y'}\eta_{at}\},\]
oder, indem man partiell integrirt, und wo keine Argumente hingeschrieben sind, das System \(\xi,\eta,\xi_t,\eta_t\) nimmt,
\[\frac{\partial\overline{J}_{03}}{\partial a} =-F\bigg|^0\frac{\partial t_0}{\partial a}+ F_{x'}\xi_a+F_{y'}\eta_a\bigg|_0^3+ \int_{t_0}^{t_3}dt\{\xi_a(F_x-F'_{x'})+\eta_a(F_y-F'_{y'})\}. \tag{7}\]
In dieser Formel kann offenbar \(a\) durch \(b\) und unabhängig davon \(J,F\) durch \(K,G\) ersetzt werden; dasselbe gilt für die Formel
\[\frac{\partial\overline{J}_{03}}{\partial t_3}=F\bigg|^3=\xi_tF_{x'}+\eta_tF_{y'}\bigg|^3. \tag{8}\]
Nun ergiebt die Definition der Grösse \(t_0\) \NFolio{K}{130}\[\xi_t\bigg|^0\frac{\partial t_0}{\partial a}+\xi_a\bigg|^0 =\eta_t\bigg|^0\frac{\partial t_0}{\partial a}+\eta_a\bigg|^0 =\xi_t\bigg|^0\frac{\partial t_0}{\partial b}+\xi_b\bigg|^0=\cdots=0;\]
andererseits gilt die Identität
\[H(\xi,\ldots,\eta_t)=\xi_tH_{x'}(\xi,\ldots,\eta_t)+\eta_tH_{y'}(\xi,\ldots,\eta_t);\]
somit folgt
\[H\bigg|^0\frac{\partial t_0}{\partial a}+H_{x'}\xi_a+H_{y'}\eta_a\bigg|^0 =H\bigg|^0\frac{\partial t_0}{\partial b}+H_{x'}\xi_b+H_{y'}\eta_b\bigg|^0=0. \tag{9}\]
Combinirt man daher die Formel (7) mit der für \(K\) analog gebildeten und ist \(\lambda\) die isoperimetrische Constante der vom Punkte 3 durchlaufenen Extremale, so verschwinden in dem Ausdruck
\[\frac{\partial\overline{J}_{03}}{\partial a}+\lambda\frac{\partial\overline{K}_{03}}{\partial a} =-H\bigg|^0\frac{\partial t_0}{\partial a}+H_{x'}\xi_a+H_{y'}\eta_a\bigg|_0^3+\int_0^3\]
die auf den Punkt 0 bezüglichen Glieder, ebenso das Integral wegen der Gleichungen der Extremalen, so dass
\[\frac{\partial\overline{J}_{03}}{\partial a}+\lambda\frac{\partial\overline{K}_{03}}{\partial a} =H_{x'}\xi_a+H_{y'}\eta_a\bigg|^3, \tag{10}\]
wobei natürlich \(a\) auch durch \(b\) ersetzt werden kann. Sind \(a,b\) und \(t_3\) Functionen von \(\tau\), so folgt hieraus und aus der Formel (8)
\[\frac{d\overline{J}_{03}}{d\tau}+\lambda\frac{d\overline{K}_{03}}{d\tau} =H_{x'}\left(\xi_a\frac{da}{d\tau}+\xi_b\frac{db}{d\tau}\right) +H_{y'}\left(\eta_a\frac{da}{d\tau}+\eta_b\frac{db}{d\tau}\right)+H\frac{dt}{d\tau}\bigg|^3\]
oder, da die Identität
\[H=\xi_tH_{x'}+\eta_tH_{y'}\]
gilt,
\[\frac{d\overline{J}_{03}}{d\tau}+\lambda\frac{d\overline{K}_{03}}{d\tau} =H_{x'}\frac{dx}{d\tau}+H_{y'}\frac{dy}{d\tau}\bigg|^3. \tag{11}\]

\Sect{36}

Wir setzen, indem wir \(t\) auf den Punkt 3 beziehen,
\[\overline{K}_{03}=\omega(t,a,b)\]
und führen die neue Voraussetzung ein, dass die Functionaldeterminante
\[\Delta=\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}= \begin{vmatrix} \xi_t&\eta_t&\omega_t\\ \xi_a&\eta_a&\omega_a\\ \xi_b&\eta_b&\omega_b \end{vmatrix}\]
\NFolio{K}{131}im Gebiet \((\mathfrak{A})\) nicht verschwinde, abgesehen vom Punkte 0. Darin ist die oben betreffs der Determinanten (6) gemachte Annahme eingeschlossen, und wir sagen jetzt, die Extremalen \((\mathfrak{A})\) bilden ein \emph{Feld} jedes Bogens 12, welcher der Curve \(\mathfrak{C}\) innerhalb des Gebietes \((\mathfrak{A})\) angehört; der Punkt 1 kann der Lage 0 beliebig nahe liegen, ohne sie jedoch zu erreichen. Die Eigenschaft, ein Feld zu bilden, bleibt erhalten, wenn man die Rollen der Integrale \(J\) und \(K\) vertauscht; multiplicirt man nämlich in der Determinante \(\Delta\) die erste und zweite Colonne mit \(H_{x'}\) und \(H_{y'}\) und addirt sie zu der mit \(-\lambda\) multiplicirten dritten, so ergiebt sich auf Grund der Identität
\[H_{x'}\xi_t+H_{y'}\eta_t=\frac{\partial\overline{J}_{03}}{\partial t}+\lambda\omega_t\]
und der Gleichungen (8), (10)
\[-\lambda\Delta= \begin{vmatrix} \xi_t&\eta_t&\dfrac{\partial\overline{J}_{03}}{\partial t}\\[6pt] \xi_a&\eta_a&\dfrac{\partial\overline{J}_{03}}{\partial a}\\[6pt] \xi_b&\eta_b&\dfrac{\partial\overline{J}_{03}}{\partial b} \end{vmatrix}.\]
Da nun \(\lambda\) von Null verschieden ist, so gilt dasselbe für das Gebiet \((\mathfrak{A})\) von der rechts stehenden Determinante; da diese aus \(\Delta\) hervorgeht, indem man \(K\) durch \(J\) ersetzt, ist die Behauptung bewiesen.

Jetzt seien die Punkte 1 und 2 durch eine Curve \(\mathfrak{L}\) verbunden, die innerhalb des von den Extremalen \((\mathfrak{A})\) bedeckten Theiles der Ebene verläuft, und dieselben Stetigkeitseigenschaften besitzt, wie die gleichbezeichnete in § 17; in den durch ihre Elemente definirten Werthsystemen \((x,y,\frac{dx}{d\tau},\frac{dy}{d\tau})\) seien \(F\) und \(G\) regulär. Es sei ferner
\[\overline{K}_{12}=K_{12}, \tag{12}\]
wenn links über die Curve \(\mathfrak{C}\) integrirt wird, das ungestrichene Integral sich aber, wie fortan immer, auf \(\mathfrak{L}\) bezieht. Längs der letzteren wachse der Parameter \(\tau\), dessen Functionen \(x\) und \(y\) sind, in der Richtung von 1 nach 2 hin; 3 sei einer ihrer Punkte, welcher mit 0 durch die dem Inneren des Feldes \((\mathfrak{A})\) angehörige, den Werthen \(a=a_3,b=b_3\) entsprechende Extremale 03 verbunden \NFolio{K}{132}sei. Dann hat man für die Umgebung des Punktes 3 die Gleichungen
\[\begin{aligned} x-x_3&=\xi(t,a,b)-\xi(t_3,a_3,b_3)=[t-t_3,a-a_3,b-b_3]_1,\\ y-y_3&=\eta(t,a,b)-\eta(t_3,a_3,b_3)=[t-t_3,a-a_3,b-b_3]_1,\\ \omega-\omega_3&=\omega(t,a,b)-\omega(t_3,a_3,b_3)=[t-t_3,a-a_3,b-b_3]_1, \end{aligned}\]
und die Coëfficienten der linearen Glieder auf der rechten Seite haben die Determinante \(\Delta\big|^3\); man kann daher aus diesen drei Gleichungen die Grössen \(t-t_3,a-a_3,b-b_3\) in der Form
\[[x-x_3,y-y_3,\omega-\omega_3]_1 \tag{13}\]
ausrechnen, und diese Reihen haben einen nicht verschwindenden Convergenzbereich. Die so erhaltenen Werthsysteme \((t,a,b)\) gehören ebenso wie \((t_3,a_3,b_3)\) dem Inneren des Gebietes \((\mathfrak{A})\) an, so lange die Grössen \(|x-x_3|,|y-y_3|,|\omega-\omega_3|\) gewisse Grenzen nicht überschreiten.
\FigLine{\Fig{15}}
Ist also der Punkt 4 hinreichend nahe bei 3 gelegen (Fig. 15) und \(\alpha\) ein hinreichend kleiner vorgeschriebener Werth, so kann man die Punkte 0 und 4 durch eine solche Extremale des Feldes verbinden, dass das längs dieser gebildete Integral \(\overline{K}_{04}\) den Werth \(\omega_3+\alpha\) hat. Setzt man speciell
\[\alpha=K_{34},\]
indem das Integral längs der Curve \(\mathfrak{L}\) gebildet wird, so sind alle Argumente der Ausdrücke (13), mithin auch die erhaltenen Werthe von \(a\) und \(b\) solche Functionen von \(\tau\), wie sie in § 17 durch \(\varphi(\tau)\) bezeichnet wurden. Dabei gilt für die beiden Extremalen 03 und 04 die Beziehung
\[\overline{K}_{04}=\overline{K}_{03}+K_{34},\]
und hieraus folgt
\[\overline{K}_{03}+K_{32}=\overline{K}_{04}+K_{42}.\]
Lassen wir also den Punkt 3 in eine benachbarte Lage übergehen und verbinden ihn in dieser mit dem Punkte 0 durch die definirte Extremale 03, so bleibt die Grösse \(\overline{K}_{03}+K_{32}\) constant. Können wir den Punkt 3 in dieser Weise den ganzen Bogen \(\mathfrak{L}\) \NFolio{K}{133}durchlaufen lassen und ist \(\mathfrak{C}\) die Anfangs- und Endlage der construirten Extremale 03, so sagen wir, die \Example{70}Weierstrass'sche Construction sei möglich. Die Grössen \(a,b\), die zu der Extremale 03 gehören, sind dann in dem ganzen Intervall von \(\tau_1\) bis \(\tau_2\) Functionen von \(\tau\) mit den Eigenschaften der Grössen \(\varphi(\tau)\) des § 17; ihre Anfangs- und Endwerthe sind \(a_0,b_0\), während die constante Grösse \(\overline{K}_{03}+K_{32}\) für \(\tau=\tau_1\) und \(\tau=\tau_2\) die Werthe
\[\overline{K}_{01}+K_{12}, \quad \overline{K}_{02}=\overline{K}_{01}+\overline{K}_{12}\]
annimmt, welche nach (12) gleich sind. Bei speciellen Aufgaben kann die Weierstrass'sche Construction oft als möglich erkannt werden; eine allgemeine Bedingung ihrer Durchführbarkeit entwickeln wir in § 38.

Um nun der Frage nach dem Extremum des Integrals \(J\) näher zu kommen, bilden wir, die Weierstrass'sche Construction als möglich vorausgesetzt, die Grösse
\[W=\overline{J}_{03}+J_{32},\]
indem das erste Integral längs der construirten Extremale 03, das zweite längs der Curve \(\mathfrak{L}\) gebildet wird. Diese Grösse ist eine Function \(\varphi(\tau)\) im Sinne des § 17, und da die Extremale 03 schliesslich in die Lage \(\mathfrak{C}\) übergeht, so hat man
\[W\bigg|^{\tau_1}=\overline{J}_{01}+J_{12}, \quad W\bigg|^{\tau_2}=\overline{J}_{01}+\overline{J}_{12}=\overline{J}_{02}.\]
Gelingt es daher, das Vorzeichen der Grösse \(dW\) als fest nachzuweisen, so ist die Differenz \(\overline{J}_{12}-J_{12}\) von demselben Vorzeichen. Die Grösse \(dW\) ist aber nach den Formeln des § 35 explicite anzugeben; da nämlich \(\overline{K}_{03}+K_{32}\) constant, also
\[\frac{d(\overline{K}_{03}+K_{32})}{d\tau}=0\]
ist, so hat man
\[\frac{dW}{d\tau}=\frac{d\overline{J}_{03}}{d\tau}+\lambda\frac{d\overline{K}_{03}}{d\tau} +\frac{dJ_{32}}{d\tau}+\lambda\frac{dK_{32}}{d\tau},\]
wobei \(\lambda\) die isoperimetrische Constante der Extremale 03 sei. Mit Benutzung der Formel (11) und der offenbar richtigen Gleichungen
\[\frac{dJ_{32}}{d\tau}=-F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right), \quad \frac{dK_{32}}{d\tau}=-G\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
ergiebt sich hieraus \NFolio{K}{134}\[\frac{dW}{d\tau}=H_{x'}(x,y,\xi_t,\eta_t)\frac{dx}{d\tau} +H_{y'}(x,y,\xi_t,\eta_t)\frac{dy}{d\tau} -H\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right). \tag{14}\]
Dieser Ausdruck ist identisch mit dem früher durch
\[\frac{1}{d\tau}\mathscr{E}(x,y,x',y',Dx,Dy)= \mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
bezeichneten, in welchem \(F\) durch \(H\) ersetzt ist; die oben (§ 21) abgeleiteten Eigenschaften von \(\mathscr{E}\) können daher benutzt und besonders das ordentliche und ausserordentliche Verschwinden unterschieden werden. Hat \(\mathscr{E}\) stets ein constantes Vorzeichen, und verschwindet längs keiner der in Betracht gezogenen Curven \(\mathfrak{L}\) überall, so wird das gesuchte Extremum des Integrals \(J\) durch den Bogen 12 wirklich geliefert.

Wenn \(\mathscr{E}\) längs eines endlichen Theiles der Curve \(\mathfrak{L}\) überall ordentlich verschwände, so hätte man längs desselben
\[\frac{dx}{d\tau}=m\xi_t, \quad \frac{dy}{d\tau}=m\eta_t, \quad m>0;\]
da aber auch die Gleichungen
\[x=\xi, \quad y=\eta\]
nach \(\tau\) differenzirt werden können, so ergiebt sich
\[\begin{aligned} \xi_t\frac{dt}{d\tau}+\xi_a\frac{da}{d\tau}+\xi_b\frac{db}{d\tau}&=m\xi_t,\\ \eta_t\frac{dt}{d\tau}+\eta_a\frac{da}{d\tau}+\eta_b\frac{db}{d\tau}&=m\eta_t. \end{aligned} \tag{15}\]
Ferner ist offenbar
\[\frac{d\omega}{d\tau}=\omega_t\frac{dt}{d\tau}+\omega_a\frac{da}{d\tau}+\omega_b\frac{db}{d\tau}, \quad \omega_t=G(\xi,\eta,\xi_t,\eta_t);\]
da nun \(\overline{K}_{03}+K_{32}\) von \(\tau\) unabhängig ist, so folgt
\[\frac{d\overline{K}_{03}}{d\tau}=-\frac{dK_{32}}{d\tau}=\frac{d\omega}{d\tau}=G\left(\xi,\eta,\frac{dx}{d\tau},\frac{dy}{d\tau}\right) =mG(\xi,\eta,\xi_t,\eta_t)=m\omega_t,\]
oder
\[\frac{d\omega}{d\tau}=\omega_t\frac{dt}{d\tau}+\omega_a\frac{da}{d\tau}+\omega_b\frac{db}{d\tau}=m\omega_t.\]
Diese Gleichung kann aber mit den unter (15) angeführten als homogen linear in den Grössen \NFolio{K}{135}\[\frac{da}{d\tau}, \quad \frac{db}{d\tau}, \quad \frac{dt}{d\tau}-m\]
angesehen werden; da nun die Determinante der Coëfficienten mit \(\Delta\) identisch, also von Null verschieden ist, so können die drei Gleichungen nur zusammen bestehen, wenn
\[\frac{da}{d\tau}=\frac{db}{d\tau}=0.\]
Hieraus aber würde, da \(a\) und \(b\) durch die Weierstrass'sche Construction als Functionen \(\varphi(\tau)\) im Sinne des § 17 bestimmt sind, wenn 3 und 4 irgend zwei Punkte des betrachteten Bogens sind, folgen
\[a\bigg|_4^3=b\bigg|_4^3=0;\]
der Bogen wäre also ein Theil einer Extremale des Feldes. Verschwände \(\mathscr{E}\) längs der ganzen Curve \(\mathfrak{L}\) in ordentlicher Weise, so müsste, da \(a_0,b_0\) die Endwerthe von \(a,b\) sind, \(\mathfrak{L}\) mit \(\mathfrak{C}\) zusammenfallen. Ist dies nicht der Fall, und ist ein ausserordentliches Verschwinden von \(\mathscr{E}\), sowie ein Zeichenwechsel entweder überhaupt oder durch Beschränkung der verglichenen Curven \(\mathfrak{L}\) ausgeschlossen, so ist die Differenz
\[W\bigg|_{\tau_1}^{\tau_2}=\int_{\tau_1}^{\tau_2}\mathscr{E}\,d\tau=\overline{J}_{12}-J_{12}\]
von Null verschieden und hat das Vorzeichen mit \(\mathscr{E}\) gemein, womit das Extremum gesichert ist.

Im Ganzen sind somit drei Bedingungen als hinreichend für den Eintritt des Extremums nachgewiesen, 1) die Existenz eines Feldes oder die Jacobi'sche Bedingung, 2) die Weierstrass'sche Vorzeichenbedingung, d. h. das in dem angegebenen Sinne feste Vorzeichen der Grösse \(\mathscr{E}\), 3) die Möglichkeit der Weierstrass'schen Construction innerhalb des Feldes. Sind diese Bedingungen erfüllt, so liefert die Extremale \(\mathfrak{C}\) ein Extremum des Integrals \(J_{12}\) gegenüber den im Felde verlaufenden Curven 12 oder \(\mathfrak{L}\), welche einen vorgeschriebenen Werth \(K_{12}\) ergeben. Je nachdem das Vorzeichen von \(\mathscr{E}\) überhaupt gesichert ist oder nur, wenn \(\mathfrak{L}\) in engerer Nachbarschaft der Curve \(\mathfrak{C}\) liegt, ist das Extremum stark oder schwach.

Dabei wird das Extremum im Allgemeinen nicht von dem im Punkte 0 beginnenden Bogen geliefert, sondern von dem \NFolio{K}{136}Bogen 12, dessen Anfangspunkt 1 beliebig nahe an die Lage 0 heranrücken kann.

Ersetzt man übrigens in der allgemeinen Untersuchung des § 21 die Function \(F\) durch \(H\), so sieht man, dass die hier betrachtete Grösse \(\mathscr{E}\) ein festes Vorzeichen besitzt, sobald dasselbe von der Grösse
\[H_1=\frac{1}{y'^2}H_{x'x'}=\frac{1}{x'^2}H_{y'y'}= \frac{1}{x'^2}(F_{y'y'}+\lambda G_{y'y'})\]
oder auch, wenn \(x'\) nicht verschwindet, von dem Product \((f_{pp}+\lambda g_{pp})dx\) gilt. Die Weierstrass'sche Vorzeichenbedingung kann daher durch die Legendre'sche des § 17 ersetzt werden, wenn man in dieser \(F+\lambda G\) an Stelle von \(F\) treten lässt.

Sind die Bedingungen 1) und 2) erfüllt, so bleiben sie erfüllt für die Aufgabe, welche man erhält, indem man die Integrale \(J,K\) ihre bisherigen Rollen vertauschen lässt. Für die Bedingung 1) folgt dies unmittelbar aus den obigen Bemerkungen, wonach die Eigenschaft gewisser Extremalen, ein Feld zu bilden, bei jener Vertauschung erhalten bleibt. Analoges ergiebt sich für die Bedingung 2) daraus, dass \(H\) und \(\mathscr{E}\) durch
\[G+\frac{1}{\lambda}F, \quad \frac{1}{\lambda}\mathscr{E}\]
ersetzt werden; letztere Grösse hat offenbar, da \(\lambda\) von Null verschieden ist, ein festes Vorzeichen, wenn dies von \(\mathscr{E}\) gilt, wobei freilich das Vorzeichen nicht das der Grösse \(\mathscr{E}\) zu sein braucht. Das Extremum hat daher in der neuen Aufgabe denselben Charakter wie in der alten, oder den entgegengesetzten, je nachdem \(\lambda\) positiv oder negativ ist. Damit ist der einfachste Fall eines von Mayer aufgestellten Reciprocitätsgesetzes bewiesen.

\Sect{37}

\textbf{Beispiel. Aufgabe IX (§ 34).} Die Extremalen sind Kreise vom Radius \(\pm\lambda\); die durch einen Punkt 0, z. B. den Coordinatenanfangspunkt gehenden können in folgender Weise dargestellt werden. Es seien \(a,b\) die Coordinaten des Mittelpunktes \(m\), der Radius sei \(r\) (Fig. 16); dann kann man setzen
\[x=a+r\cos\theta,\quad y=b+r\sin\theta,\quad r^2=a^2+b^2 \tag{16}\]
und \(\theta\) ist der Winkel, den der Radius, von der zur \(+x\)-Axe parallelen Lage \(mx\) ausgehend, im positiven Drehungssinne beschreiben muss, um seinen Endpunkt in den jeweils betrachteten Punkt 4 des Kreises zu bringen; positiv ist, wie gewöhnlich, derjenige Drehungssinn, welcher nach einer Drehung um \(90^\circ\) die \NFolio{K}{137}\(+x\)-Axe in die \(+y\)-Axe überführt.
\FigLine{\Fig{16}}
Ist ferner \(\varphi\) der Winkel, um welchen der Strahl \(0m\), im positiven Sinne gemessen, von der \(+x\)-Axe abweicht, so hat man
\[a=r\cos\varphi,\quad b=r\sin\varphi, \tag{17}\]
und der Radius \(m0\) ist demnach um \(\varphi+\pi\) gegen \(mx\) geneigt. Setzt man daher
\[t=\pi+\varphi-\theta,\quad \theta=\pi+\varphi-t,\]
so ist \(rt\) der im negativen Sinne vom Punkte 0 ab gemessene Kreisbogen 04 und man hat nach (16), (17)
\[K_{03}=\omega\text{\Sic{K-29}}=t\sqrt{a^2+b^2},\quad \xi(t,a,b)=a-a\cos t-b\sin t,\]
\[\eta(t,a,b)=b-b\cos t+a\sin t.\]
Diese Functionen sind überall regulär, so lange \(r\) zwischen zwei übrigens ganz beliebigen positiven Grenzen verbleibt. Man hat ferner
\[\Delta=\begin{vmatrix} 1-\cos t&\sin t&\dfrac{at}{r}\\[6pt] -\sin t&1-\cos t&\dfrac{bt}{r}\\[6pt] a\sin t-b\cos t&a\cos t+b\sin t&r \end{vmatrix},\]
und wenn man \(a\) und \(b\) durch andere Variable \(\alpha,\beta\) ausdrückt,
\[\frac{\partial(\xi,\eta,\omega)}{\partial(t,\alpha,\beta)}= \frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}\cdot \frac{\partial(t,a,b)}{\partial(t,\alpha,\beta)} =\Delta\frac{\partial(a,b)}{\partial(\alpha,\beta)}; \tag{18}\]
sind speciell \(\alpha,\beta\) die rechtwinkligen Coordinaten des Punktes \(m\) in einem neuen System, so hat der Factor neben \(\Delta\) den Werth \NFolio{K}{138}\(\pm1\). Wenn nun speciell \(b=0\) ist, so hat man \(a^2=r^2\), und es ist
\[\begin{aligned} \Delta&=r\begin{vmatrix} 1-\cos t&\sin t&t\\ -\sin t&1-\cos t&0\\ \sin t&\cos t&1 \end{vmatrix}\\ &=r(2-2\cos t-t\sin t)=4r\sin\frac{t}{2}\left(\sin\frac{t}{2}-\frac{t}{2}\cos\frac{t}{2}\right). \end{aligned}\]
Durchläuft aber der Punkt 4 den betrachteten Kreis, so bewegt sich \(t\) in dem Intervall
\[0\leq t<2\pi, \tag{19}\]
die Factoren des Ausdrucks \(\Delta\) sind also, abgesehen vom Punkte 0, von Null verschieden. Verschwindet \(b\) nicht, so ersetze man das Coordinatensystem \((a,b)\) durch ein neues \((\alpha,\beta)\), dessen Abscissenaxe durch \(m\) geht; dann bleibt \(\Delta\) nach der Formel (18) ebenfalls von Null verschieden. Damit ist gezeigt, dass alle Kreise, die durch den Punkt 0 gehen und, wenn \(\varepsilon,\gamma\) positive Constante bedeuten, einer Ungleichung
\[\varepsilon^2<a^2+b^2<\gamma^2 \tag{20}\]
unterworfen sind, ein Feld im Sinne des § 36 bilden, sobald man \(t\) durch die Ungleichung (19) beschränkt, d. h. keinen der Kreise mehr als einmal durchlaufen denkt.

Da bei dieser Aufgabe
\[F=yx',\quad G=\sqrt{x'^2+y'^2},\quad H=yx'+\lambda\sqrt{x'^2+y'^2},\]
und die Quadratwurzeln positiv sind, so hat man
\[\begin{aligned} \mathscr{E}&=\left(y+\frac{\lambda x'}{\sqrt{x'^2+y'^2}}\right)Dx+ \frac{\lambda y'}{\sqrt{x'^2+y'^2}}Dy- \left(yDx+\lambda\sqrt{Dx^2+Dy^2}\right)\\ &=\lambda\sqrt{Dx^2+Dy^2}\left\{\frac{x'}{\sqrt{x'^2+y'^2}}\frac{Dx}{\sqrt{Dx^2+Dy^2}}+ \frac{y'}{\sqrt{x'^2+y'^2}}\frac{Dy}{\sqrt{Dx^2+Dy^2}}-1\right\}; \end{aligned}\]
die eingeklammerte Grösse ist (§ 23, Aufgabe I) nie positiv, und \(\mathscr{E}\) verschwindet nur, wenn
\[\frac{x'}{\sqrt{x'^2+y'^2}}=\frac{Dx}{\sqrt{Dx^2+Dy^2}},\quad \frac{y'}{\sqrt{x'^2+y'^2}}=\frac{Dy}{\sqrt{Dx^2+Dy^2}},\]
d. h. nur in ordentlicher Weise. Da ferner die Richtung wachsender \(t\) zum auswärts gerichteten Radius so liegt, wie die \NFolio{K}{139}\(+x\)-Axe zur \(+y\)-Axe, so ist \(\lambda\) nach § 34 negativ, also \(\mathscr{E}\) positiv, und das gesuchte Extremum ein Maximum.

Jetzt seien die Punkte 12 durch einen Bogen eines Kreises verbunden; ausserhalb dieses Bogens liege auf dem Kreise der Punkt 0. Durch diesen werde die Abscissenaxe parallel zur Geraden 12 gezogen und die \(y\)-Axe so gelegt, dass auf dieser Geraden \(y\) positiv ist. Dann führt die oben definirte Richtung wachsender \(t\) von 1 durch den Bogen \(\mathfrak{C}\) zum Punkte 2, und das Integral
\[\overline{J}_{12}=\int_1^2 yx'\,dt\]
ist die positive Fläche zwischen \(\mathfrak{C}\) und der geraden Strecke 12, vermehrt um das von den Ordinaten der letzteren bedeckte Rechteck. Es sei ferner \(\mathfrak{L}\) eine beliebige 1 und 2 verbindende Curve von denselben Stetigkeitseigenschaften wie in § 17 und derselben Länge wie \(\mathfrak{C}\), welche nicht in einen Kreis mit dem Radius \(2\varepsilon\) und dem Centrum 0 hineingeht, was durch passende Wahl dieses Punktes stets zu erreichen ist. Dann haben alle Kreise, welche durch 0 und einen der Curve \(\mathfrak{L}\) angehörigen Punkt 3 gehen, einen Radius, der grösser als \(\varepsilon\) ist. Beschränkt man sich auf solche, deren Radien eine gewisse Grenze \(\gamma\) nicht überschreiten, so gehören sie alle dem Felde (20) an.

Durchläuft nun der Punkt 3 den Bogen \(\mathfrak{L}\), so verbinde man ihn in jeder seiner Lagen mit 0 durch einen Kreisbogen von der Länge
\[\overline{K}_{01}+K_{13}=\operatorname{arc}01+\operatorname{arc}13,\]
wobei der erste Bogen auf dem Kreise 012, der zweite auf der Curve \(\mathfrak{L}\) gemessen wird. Diese Grösse ist grösser als der geradlinige Abstand 03, man erhält daher für den gesuchten Bogen einen endlichen Radius, und, da er sich offenbar mit 3 stetig verändert, eine endliche obere Grenze \(\gamma\). Von den beiden zur Geraden 03 symmetrisch gelegenen Kreisbögen der verlangten Beschaffenheit nehmen wir immer den, der aus der Anfangslage \(\mathfrak{C}\) stetig hervorgeht; da der Radius endlich bleibt, ist \(\mathfrak{C}\) auch die Endlage des Bogens 03 und die Weierstrass'sche Construction innerhalb des Feldes (20) in vollem Umfange als möglich erwiesen. Die allgemeine Theorie des § 36 ergiebt daher
\[\overline{J}_{12}>J_{12},\]
d. h. das vom Kreisbogen \(\mathfrak{C}\) und der geraden Strecke 12 begrenzte \NFolio{K}{140}Segment ist grösser als das durch die Curve \(\mathfrak{L}\) definirte. Damit ist offenbar noch mehr als die Maximumseigenschaft erwiesen.

\Sect{38}

Die Weierstrass'sche Construction ist ausführbar, wenn man der Curve \(\mathfrak{L}\) eine Beschränkung auferlegt, die bei vielen Aufgaben naturgemäss erscheint, und darin besteht, dass in benachbarten Punkten der Curven \(\mathfrak{L}\) und \(\mathfrak{C}\) auch die vom Punkte 0 aus längs beider Curven gebildeten Integrale \(K\) nur wenig von einander abweichen. Um diese Festsetzung genauer zu formuliren, nehmen wir an, eine beliebige, vom Punkte 0 ausgehende Curve werde vom Punkte 6 durchlaufen, \(K_{06}\) sei das längs dieser Curve erhaltene Integral, und \(z\) sei die dritte der rechtwinkeligen Raumcoordinaten. Setzen wir dann allgemein
\[x=x_6,\quad y=y_6,\quad z=K_{06},\]
so beschreibt der Punkt \((x,y,z)\) eine gewisse, ebenfalls vom Punkte 0 ausgehende Raumcurve; die auf diese Weise irgend welchen Punkten \(1,\ldots,6\) zugeordneten Punkte des Raumes seien durch \(1^0,\ldots,6^0\) bezeichnet. Es entspricht dann jeder Extremale des Feldes eine Curve
\[x=\xi(t,a,b),\quad y=\eta(t,a,b),\quad z=\omega(t,a,b);\]
für \(a=a_0,b=b_0\) erhält man eine der Curve \(\mathfrak{C}\) entsprechende Raumcurve \(\mathfrak{C}^0\). Der aus dem Extremalenbogen 01 und der Curve \(\mathfrak{L}\) zusammengesetzten Linie entspricht eine Raumcurve, welche bis zum Punkte \(1^0\), dessen Coordinaten
\[x=x_1,\quad y=y_1,\quad z=\overline{K}_{01}=\omega(t_1,a_0,b_0)\]
sind, mit \(\mathfrak{C}^0\) zusammenfällt, dann sich aber von dieser trennt; der Punkt \(3^0\) hat die Coordinaten
\[x=x_3,\quad y=y_3,\quad z=\overline{K}_{01}+K_{13}. \tag{21}\]
Die neue Festsetzung besteht nun darin, dass nur diejenigen Curven \(\mathfrak{L}\) mit \(\mathfrak{C}\) hinsichtlich der Werthe des Integrals \(J\) verglichen werden, deren zugehörige Raumcurven \(\mathfrak{L}^0\) einer gewissen Nachbarschaft (§ 17) der Curve \(\mathfrak{C}^0\) angehören.

Auf der letzteren entspreche einem Punkte 5 des Bogens 12 der Punkt \(5^0\), für welchen
\[x=x_5,\quad y=y_5,\quad z=\overline{K}_{05}=\omega(t_5,a_0,b_0)=z_5;\]
dann können die Gleichungen \NFolio{K}{141}\[\begin{aligned} x-x_5&=\xi(t,a,b)-x_5=[t-t_5,a-a_0,b-b_0]_1,\\ y-y_5&=\eta(t,a,b)-y_5=[t-t_5,a-a_0,b-b_0]_1,\\ z-z_5&=\omega(t,a,b)-z_5=[t-t_5,a-a_0,b-b_0]_1, \end{aligned} \tag{22}\]
in welchen die linearen Glieder rechts die Determinante \(\Delta(t_5,a_0,b_0)\) haben, dadurch erfüllt werden, dass man für \(t-t_5,a-a_0,b-b_0\), gewisse bestimmte Reihen von der Form
\[[x-x_5,\ y-y_5,\ z-z_5]_1\]
einsetzt. Diese Ausdrücke definiren \(t,a,b\) als Functionen von \(x,y,z\), welche an jeder Stelle \(5^0\) regulär sind, welche daher, wenn die Curve \(\mathfrak{C}\) sich selbst nicht schneidet, also zu verschiedenen Werthen \(t_5\) auch verschiedene Punkte \(5^0\) gehören, innerhalb eines gewissen, den Bogen \(1^02^0\) umfassenden Gebietes \(\mathfrak{G}^0\) regulär und eindeutig bestimmt sind, so dass dasselbe von den Extremalen, welche den durch die obigen Ausdrücke definirten \(a,b\) entsprechen, genau einfach erfüllt wird. Fällt der betrachtete Punkt auf die Curve \(\mathfrak{C}^0\) selbst, so gehen \(a\) und \(b\) in \(a_0\) und \(b_0\) über. Das Gebiet \(\mathfrak{G}^0\) kann man sich z. B. als den Raum vorstellen, den eine Kugel von constantem Radius durchstreicht, wenn ihr Mittelpunkt den Bogen \(1^02^0\) durchläuft.

Verläuft nun die Curve \(\mathfrak{L}^0\) ganz im Inneren des Gebietes \(\mathfrak{G}^0\), so liegt jeder Punkt \(3^0\) auf einer bestimmten der definirten Extremalen des Feldes, und man hat die Gleichungen
\[x_3=\xi(t_3,a,b),\quad y_3=\eta(t_3,a,b),\quad z_3=\omega(t_3,a,b).\]
Hieraus folgt nach der dritten Gleichung (21)
\[\omega(t_3,a,b)=\overline{K}_{03}=\overline{K}_{01}+K_{13},\]
mithin
\[\overline{K}_{03}+K_{32}=\overline{K}_{01}+K_{12}=\overline{K}_{01}+\overline{K}_{12}=\overline{K}_{02};\]
die Projection der construirten Curve \(03^0\) auf die \(xy\)-Ebene ist also genau die bei der Weierstrass'schen Construction gesuchte Extremale 03 und sie geht nach den an die Gleichungen (22) geknüpften Bemerkungen in \(\mathfrak{C}\) über, wenn der Punkt \(3^0\) in eine der Lagen \(1^0\) und \(2^0\) rückt. Bei der neu eingeführten Beschränkung der Curven \(\mathfrak{L}\) ist also die Weierstrass'sche Construction immer möglich, und eine der in § 36 angegebenen \Example{30}hinreichenden Bedingungen des Extremums fällt weg.

\textbf{Beispiel. Aufgabe XI.} Einen schweren homogenen Faden von gegebener Länge und gegebenen Endpunkten in einer verticalen \NFolio{K}{142}Ebene so zu legen, dass sein \Example{62}Schwerpunkt möglichst tief liegt (\Example{27}Gleichgewichtsfigur, Kettenlinie).

Ist die \(+y\)-Axe die Richtung der Schwere, \(l\) die Länge des Fadens 01, die Masse der Längeneinheit Eins, so ist die Ordinate des Schwerpunktes
\[\frac{1}{l}\int_0^1 y\sqrt{x'^2+y'^2}\,dt,\]
es ist also das Integral
\[J=\int_0^1 y\sqrt{x'^2+y'^2}\,dt\]
zum Maximum zu machen bei vorgeschriebenem Werth des Bogenintegrals
\[K=\int_0^1 \sqrt{x'^2+y'^2}\,dt,\]
und die \Example{15}erste Variation des Integrals
\[J+\lambda K=\int (y+\lambda)\sqrt{x'^2+y'^2}\,dt\]
ist gleich Null zu setzen. Für die Extremalen erhält man hieraus (§ 9, Aufgabe II) die Gleichung
\[y+\lambda=\frac{a}{2}\left\{e^{\frac{x-b}{a}}+e^{\frac{-x+b}{a}}\right\}=a\Cof\frac{x-b}{a}.\]
Die rechte Seite hat für \(x=\pm\infty\) das Vorzeichen der Grösse \(a\), die Curve ist also convex nach unten für \(a<0\). Dann ist \(y+\lambda\) immer negativ, und die Grösse
\[\mathscr{E}=(y+\lambda)\sqrt{Dx^2+Dy^2}\left\{\frac{x'Dx+y'Dy}{\sqrt{x'^2+y'^2}\sqrt{Dx^2+Dy^2}}-1\right\}\]
positiv, und nur dann \(=0\), wenn die Werthsysteme \((x',y')\) und \((Dx,Dy)\) dieselbe Richtung darstellen. Die Weierstrass'sche Vorzeichenbedingung des starken Maximums ist also erfüllt.

Die weitere Rechnung vereinfacht sich vermittelst der leicht zu beweisenden Formeln
\[\begin{aligned} \Cof(u+v)&=\Cof u\Cof v+\Sin u\Sin v,\\ \Sin(u+v)&=\Sin u\Cof v+\Sin v\Cof u. \end{aligned} \tag{23}\]
Für die Constanten der durch den festen Punkt 0 gehenden Extremalen gilt die Beziehung
\[y_0+\lambda=a\Cof\frac{x_0-b}{a},\]
\NFolio{K}{143}und die allgemeine Gleichung dieser Curvenschar kann demnach geschrieben werden
\[y-y_0=a\left\{\Cof\frac{x-b}{a}-\Cof\frac{x_0-b}{a}\right\}.\]
Die rechte Seite dieser Gleichung ist regulär, sobald \(a\) von Null verschieden ist, und man kann setzen
\[x=\xi(t,a,b)=t,\quad y=\eta(t,a,b)=y_0+a\left\{\Cof\frac{t-b}{a}-\Cof\frac{t_0-b}{a}\right\}.\]
Da nun
\[\xi_t=1,\quad \xi_a=\xi_b=0,\]
so ist
\[\Delta(t,a,b)=\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}=\frac{\partial(\eta,\omega)}{\partial(a,b)}.\]
Weiter ist \(\omega\) die vom Punkte 0 ab gemessene Bogenlänge, also
\[\omega=\int_0\sqrt{1+y'^2}\,dt=\int_0\sqrt{1+\Sin^2\frac{t-b}{a}}\,dt =\int_0 \Cof\frac{t-b}{a}\,dt,\]
\[=a\left\{\Sin\frac{t-b}{a}-\Sin\frac{t_0-b}{a}\right\};\]
man erhält daher, wenn
\[\frac{t-b}{a}=u, \quad \frac{t_0-b}{a}=u_0\]
gesetzt wird, auf Grund der Formeln für die Differentiale der hyperbolischen Functionen (§ 23)
\[-\Delta=\begin{vmatrix} \Cof u-\Cof u_0-(u\Sin u-u_0\Sin u_0)&\Sin u-\Sin u_0\\ \Sin u-\Sin u_0-(u\Cof u-u_0\Cof u_0)&\Cof u-\Cof u_0 \end{vmatrix};\]
differenzirt man ferner und benutzt die Gleichungen (23), so folgt
\[\begin{aligned} -\frac{d\Delta}{du}&=\begin{vmatrix} -u\Cof u&\Sin u-\Sin u_0\\ -u\Sin u&\Cof u-\Cof u_0 \end{vmatrix} +\begin{vmatrix} \Cof u-u\Sin u-\Cof u_0+u_0\Sin u_0&\Cof u\\ \Sin u-u\Cof u-\Sin u_0+u_0\Cof u_0&\Sin u \end{vmatrix}\\ &=(u-u_0)\Cof(u-u_0)-\Sin(u-u_0). \end{aligned}\]
Hieraus ergiebt sich
\[-\frac{d^2\Delta}{du^2}=(u-u_0)\Sin(u-u_0);\]
da die Grössen \(u-u_0\) und \(\Sin(u-u_0)\) dasselbe Vorzeichen haben, so ist immer \NFolio{K}{144}\[\frac{d^2\Delta}{du^2}\leq0;\]
da ferner die Grössen \(\Delta\) und \(d\Delta:du\) für \(u=u_0\) verschwinden, so hat letztere stets das Vorzeichen von \(u_0-u\), und erstere ist negativ, sobald \(u\gtrless u_0\). Geht man nun vom Punkte 0 aus in der Richtung wachsender \(x\) die Kettenlinie entlang, so ist
\[u-u_0=\frac{x-x_0}{a}\]
ebenso wie \(a\) negativ, \(\Delta\) also negativ; es sind daher für ein beliebig langes Stück der nach unten convexen Kettenlinie die hinreichenden Bedingungen des starken Maximums mit der oben angegebenen Beschränkung der Curven \(\mathfrak{L}\) erfüllt. Dabei ergiebt sich, gemäss einer in § 36 gemachten Bemerkung, das Maximum zunächst für jeden Bogen 12, dessen Anfangspunkt beliebig nahe bei 0 liegt; da nun die Lage des letzteren keiner Beschränkung unterliegt, so kann der Bogen 12 als ein beliebiger Theil der Curve angesehen werden.

Die eingeführte Beschränkung der Curve \(\mathfrak{L}\) erscheint hier naturgemäss, weil bei jeder kleinen Verschiebung eines Fadens der einzelne materielle Punkt, der durch eine bestimmte, vom Punkte 0 ab gemessene Fadenlänge definirt ist, als nur wenig verschoben vorgestellt wird. Die Curven \(\mathfrak{L}\) und \(\mathfrak{C}\) sind dann eindeutig so auf einander bezogen, dass entsprechende Punkte kleinen Abstand haben und denselben Werth des Integrals \(K\) ergeben.

\Sect{39}

Die allgemeinen Entwickelungen der letzten Paragraphen bleiben mit geringen Modificationen gültig, wenn man annimmt, dass die Extremalen
\[x=\xi(t,a,b),\quad y=\eta(t,a,b), \tag{24}\]
zu welchen \(\mathfrak{C}\) gehört, nicht durch einen festen Punkt 0 gehen, sondern alle eine feste Curve \(\mathfrak{C}_0\) transversal schneiden; man erhält dann Kriterien dafür, dass ein Stück der Curve \(\mathfrak{C}\) ein Extremum des Integrals liefere unter allen Curven, welche einen festen Punkt mit der Curve \(\mathfrak{C}_0\) verbinden, und dem Integral \(K\) einen vorgeschriebenen Werth geben.

Es sei
\[\Gamma(x,y)=0\]
\NFolio{K}{145}die Gleichung der Curve \(\mathfrak{C}_0\); dieselbe schneide \(\mathfrak{C}\) und die von dieser hinreichend wenig abweichenden Curven der Schar (24) im variablen Punkte 0 unter nicht verschwindenden Winkeln, und sei in diesem Punkte regulär. Dann hat man die Gleichung
\[\Gamma[\xi(t_0,a,b),\eta(t_0,a,b)]=0, \tag{25}\]
welche nach \(t_0\) aufgelöst werden kann, da für die betrachteten Punkte 0 die Ungleichung
\[\Gamma_x\xi_t+\Gamma_y\eta_t\gtrless0\]
gilt. Man erhält daher, wenn \(t_{00}\) der Parameter ist, welcher auf der Curve \(\mathfrak{C}\) zum Schnittpunkt derselben mit \(\mathfrak{C}_0\) gehört,
\[t_0-t_{00}=[a-a_0,b-b_0]_1.\]

Da ferner die Extremalen der Schar (24) die Curve \(\mathfrak{C}_0\) transversal schneiden, so erhält man unter der Voraussetzung
\[\left.\Gamma_xDx+\Gamma_yDy\right|^0=0\]
immer die Gleichung
\[\left.H_{x'}Dx+H_{y'}Dy\right|^0=0;\]
daraus folgt
\[\left.\Lambda=H_{x'}\Gamma_y-H_{y'}\Gamma_x\right|^0=0, \tag{26}\]
wobei die Argumente
\[x=\xi,\quad y=\eta,\quad x'=\xi_t,\quad y'=\eta_t \tag{27}\]
zu nehmen sind. Differenzirt man sodann die Gleichung (25) nach \(a\) und \(b\), so ergiebt sich
\[\left.\Gamma_x\left(\xi_t\frac{\partial t_0}{\partial a}+\xi_a\right)+\Gamma_y\left(\eta_t\frac{\partial t_0}{\partial a}+\eta_a\right)\right|^0=0,\]
\[\left.\Gamma_x\left(\xi_t\frac{\partial t_0}{\partial b}+\xi_b\right)+\Gamma_y\left(\eta_t\frac{\partial t_0}{\partial b}+\eta_b\right)\right|^0=0.\]
In diesen Gleichungen kann man nach (26) die Grössen \(\Gamma_x\) und \(\Gamma_y\) durch \(H_{x'}\) und \(H_{y'}\) ersetzen; sie werden dann genau mit den Formeln (9) identisch. Bildet man daher längs irgend einer Extremale der Schar, welcher der variable Punkt 3 angehört, die Integrale
\[\overline{J}_{03}=\int_0^3 F\,dt=\int_{t_0}^{t}F(\xi,\eta,\xi_t,\eta_t)\,dt,\quad \overline{K}_{03}=\int_{t_0}^{t}G(\xi,\ldots,\eta_t)\,dt,\]
so gilt zunächst die von dem Zusammenhang zwischen \(t_0,a,b\) unabhängige Gleichung (7) auch jetzt noch, und aus ihr folgen \NFolio{K}{146}genau wie in § 35 auf Grund der Formel (9) die Gleichungen (10), (11).

Es werde nun wie oben
\[\overline{K}_{03}=\omega(t,a,b)\]
gesetzt und angenommen, dass die Determinante
\[\Delta=\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}\]
längs des der Curve \(\mathfrak{C}\) angehörigen Bogens 02, abgesehen vom Punkte 0, nicht verschwinde; dann gilt dasselbe für alle auf der Curve \(\mathfrak{C}_0\) beginnenden Bögen von Extremalen der Schar, welche von 02 hinreichend wenig abweichen; die Gesammtheit der Bögen, für welche \(\Delta\) von Null verschieden bleibt, heisse das \emph{Feld} des Bogens 02. Auf der Curve \(\mathfrak{C}_0\) selbst verschwindet \(\Delta\) überall, wie die Formeln (7), (9) leicht ergeben. Eine gewisse Umgebung des Bogens 02 wird dann, wie eine in § 35 durchgeführte Betrachtung auch jetzt zeigt, von den Extremalen des Feldes im Allgemeinen unendlich vielfach bedeckt. Innerhalb dieser Umgebung werde ein der Curve \(\mathfrak{C}_0\) angehöriger Punkt 1 mit 2 durch eine Linie \(\mathfrak{L}\) verbunden, für welche die Gleichung
\[K_{12}=\overline{K}_{02} \tag{28}\]
besteht, auf deren rechter Seite längs der Curve \(\mathfrak{C}\) integrirt ist, während die ungestrichenen Integrale sich auch jetzt stets auf die Curve \(\mathfrak{L}\) beziehen mögen. Diese werde vom Punkte 3 durchlaufen; dann besteht eine der Weierstrass'schen analoge Construction darin, dass eine mit 3 veränderliche Extremale des Feldes construirt wird, für welche die Grösse \(\overline{K}_{03}+K_{32}\) constant bleibt, und welche, wenn die Punkte 3 und 2 zusammenfallen, in die Curve \(\mathfrak{C}\) übergeht. Anfangs- und Endwerth dieser Grösse sind dann offenbar die beiden Seiten der Gleichung (28). Der in § 38 gegebene Beweis für die Möglichkeit der Weierstrass'schen Construction kann jedoch auf die vorliegende Aufgabe nicht ohne Weiteres übertragen werden, da \(\Delta\) auf der Curve \(\mathfrak{C}_0\), wie bemerkt, verschwindet. Dieser Umstand hat keinen Einfluss auf die Argumentation des § 36, nach welcher \(\mathscr{E}\) nur längs einer Extremale des Feldes überall in ordentlicher Weise verschwinden kann; da nun die Grösse \(\overline{K}_{03}+K_{32}\) von \(\tau\) unabhängig ist, da ferner die Gleichungen (7), (10), (11) des § 35, wie gezeigt, auch jetzt gelten, so ergiebt sich, wie in § 36: \NFolio{K}{147}\[\frac{dW}{d\tau}=\frac{d(\overline{J}_{03}+J_{32})}{d\tau} =H_{x'}\frac{dx}{d\tau}+H_{y'}\frac{dy}{d\tau}-H\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right) =\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right).\]
Die Anfangs- und Endwerthe der Grösse \(W\) sind von den früheren verschieden; man hat offenbar jetzt
\[\left.W\right|^{\tau_1}=J_{12},\quad \left.W\right|^{\tau_2}=\overline{J}_{02};\]
die Differenz \(\overline{J}_{02}-J_{12}\) hat also das Vorzeichen der Grösse \(\mathscr{E}\).

Schneiden daher die Extremalen des Feldes die reguläre Curve \(\mathfrak{C}_0\) transversal, ohne sie zu berühren, so haben die in § 36 angegebenen hinreichenden Bedingungen des Extremums dieselbe Bedeutung für das Extremum unter allen die Curve \(\mathfrak{C}_0\) mit einem festen Punkte verbindenden Linien \(\mathfrak{L}\).

\textbf{Beispiele. Aufgabe IX} werde in folgender Weise specialisirt. Von einem Punkte 2 sei nach einer Kreislinie \(\mathfrak{C}_0\) hin eine beliebige feste Curve \(\mathfrak{F}\) gezogen; durch eine zweite Curve gegebener Länge den Punkt 2 mit demselben Kreise \(\mathfrak{C}_0\) zu verbinden, welche mit diesem und der Curve \(\mathfrak{F}\) eine möglichst grosse Fläche einschliesst.

\FigLine{\Fig{17}}

Die Extremalen sind Kreise (Fig. 17) und liegen nach § 34 zum Kreise \(\mathfrak{C}_0\) transversal, wenn sie ihn senkrecht schneiden. Da nun jeder Punkt 3 mit dem Kreise \(\mathfrak{C}_0\) durch einen zu diesem orthogonalen Kreisbogen 03 gegebener Länge verbunden werden kann, sobald diese Länge die kürzeste gerade Verbindungsstrecke zwischen dem Punkte und \(\mathfrak{C}_0\) übersteigt, so ist die Weierstrass'sche Construction längs irgend eines Bogens \(\mathfrak{L}\) oder 12 von der vorgeschriebenen Länge immer in der Weise möglich, dass der Bogen 03 dem längs der Curve \(\mathfrak{L}\) gemessenen Bogen 13 gleich ist; dabei können die Kreisbögen 03 so gewählt werden, dass ein den Kreis \(\mathfrak{C}_0\) in bestimmter Richtung \(\mathfrak{R}\) umlaufender Punkt an jeder Stelle 0 nach der concaven Seite des Bogens 03 geht. Diese Construction ist jedoch nur für ein \NFolio{K}{148}Stück 42 des Bogens \(\mathfrak{L}\) durchzuführen, wenn dieser mit der zum Kreise \(\mathfrak{C}_0\) normalen geraden Strecke 14 beginnt, im Punkte 4 aber die Gerade 14 verlässt; dann ist die Strecke 14 die Grenze der Bögen 03, wenn man 3 und 4 zusammenrücken lässt, so dass
\[\left.\overline{J}_{03}+J_{32}\right|^{\tau_4}=J_{12},\quad \left.\overline{K}_{03}+K_{32}\right|^{\tau_4}=K_{12} \tag{29}\]
gesetzt werden kann. Da ferner, wenn der Punkt 3 in die Lage 2 rückt, die Grenzlage des Bogens 03 der Bogen \(\mathfrak{C}\) oder 02 ist, mit welchem \(\mathfrak{L}\) verglichen wird, also die Gleichung
\[\lim \overline{J}_{03}=\overline{J}_{02}\]
gilt, so ist nach (29)
\[\left.\overline{J}_{03}+J_{32}\right|_{\tau_4}^{\tau_2}=\int_{\tau_4}^{\tau_2}\mathscr{E}\,dt=\overline{J}_{02}-J_{12},\]
woraus, da \(\mathscr{E}\) ein festes Vorzeichen hat, das Extremum folgt, so lange die Jacobi'sche Bedingung erfüllt ist.

Um zu erkennen, in welchem Umfange dies der Fall ist, nehmen wir an, es sei
\[x_0^2+y_0^2=r^2\]
die Gleichung des Kreises \(\mathfrak{C}_0\); ist \(b\) die in der Richtung \(\mathfrak{R}\) wachsende Bogenlänge, so sind
\[\alpha=x_0+a\frac{dx_0}{db},\quad \beta=y_0+a\frac{dy_0}{db}\]
die Coordinaten des Centrums eines Bogens 03 vom Radius \(|a|\); bei der Bedeutung von \(\mathfrak{R}\) ist \(a\) positiv. Nach der in § 37 benutzten Darstellungsweise kann der Kreisbogen 03, indem man den Coordinatenanfangspunkt durch den Punkt 0 ersetzt, durch folgende Gleichungen dargestellt werden:
\[\begin{aligned} x-x_0&=(\alpha-x_0)-(\alpha-x_0)\cos t-(\beta-y_0)\sin t,\\ y-y_0&=(\beta-y_0)+(\alpha-x_0)\sin t-(\beta-y_0)\cos t, \end{aligned}\]
oder, wenn man setzt
\[\xi(t,a,b)=x_0+a\frac{dx_0}{db}-a\frac{dx_0}{db}\cos t-a\frac{dy_0}{db}\sin t,\]
\[\eta(t,a,b)=y_0+a\frac{dy_0}{db}+a\frac{dx_0}{db}\sin t-a\frac{dy_0}{db}\cos t,\]
durch die Gleichungen
\[x=\xi(t,a,b),\quad y=\eta(t,a,b).\]
Offenbar ist \(t=0\) im Punkte 0; also hat man
\[\overline{K}_{03}=at=\omega(t,a,b),\]
\NFolio{K}{149}\[\Delta=\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}= \begin{vmatrix} a\dfrac{dx_0}{db}\sin t-a\dfrac{dy_0}{db}\cos t & a\dfrac{dx_0}{db}\cos t+a\dfrac{dy_0}{db}\sin t & a\\[6pt] \dfrac{dx_0}{db}(1-\cos t)-\dfrac{dy_0}{db}\sin t & \dfrac{dy_0}{db}(1-\cos t)+\dfrac{dx_0}{db}\sin t & t\\[6pt] \dfrac{dx_0}{db}+a\dfrac{d^2x_0}{db^2}(1-\cos t)-a\dfrac{d^2y_0}{db^2}\sin t & \dfrac{dy_0}{db}+a\dfrac{d^2y_0}{db^2}(1-\cos t)+a\dfrac{d^2x_0}{db^2}\sin t & 0 \end{vmatrix}.\]
Wenn nun für den betrachteten Bogen 03 die Gleichungen
\[\frac{dy_0}{db}=0,\quad \frac{dx_0}{db}=1 \tag{30}\]
bestehen, so ergiebt die Identität
\[\frac{dy_0}{db}\frac{d^2y_0}{db^2}+\frac{dx_0}{db}\frac{d^2x_0}{db^2}=0\]
sofort die Folgerung
\[\frac{d^2x_0}{db^2}=0;\]
man erhält daher
\[\Delta=-a(\sin t-t\cos t)+a^2\frac{d^2y_0}{db^2}\begin{vmatrix} \sin t&\cos t&1\\ 1-\cos t&\sin t&t\\ -\sin t&1-\cos t&0 \end{vmatrix},\]
und mit der Bezeichnung
\[\varphi(t)=\sin t-t\cos t\]
ergiebt sich
\[\Delta=-a\varphi(t)+4a^2\frac{d^2y_0}{db^2}\sin\frac{t}{2}\,\varphi\left(\frac{t}{2}\right).\]
Ferner gelten offenbar längs des Kreises \(\mathfrak{C}_0\) die Gleichungen
\[x_0=r\cos\frac{b}{r},\quad y_0=r\sin\frac{b}{r};\]
und wenn für den Punkt 0 die Annahme
\[b=\frac{3r\pi}{2}\]
gemacht wird, so bestehen die Gleichungen (30) und damit auch die folgenden: \NFolio{K}{150}\[\frac{d^2y_0}{db^2}=-\frac{1}{r}\sin\frac{b}{r}=\frac{1}{r},\]
\[\Delta=-\frac{a}{r}\left\{r\varphi(t)-4a\sin\frac{t}{2}\,\varphi\left(\frac{t}{2}\right)\right\}.\]

So lange daher die Kreisbögen 03 in Theilen des Radius \(a\) gemessen die kleinste Wurzel der Gleichung
\[r\varphi(t)-4a\sin\frac{t}{2}\,\varphi\left(\frac{t}{2}\right)=0\]
nicht erreichen, liefert der Bogen 02 wirklich ein Extremum der Fläche, die von ihm, dem Kreise \(\mathfrak{C}_0\) und einer festen, diesen mit 2 verbindenden Linie umschlossen wird.

Man sieht leicht, dass dies Resultat gültig bleibt, wenn \(\mathfrak{C}_0\) eine beliebige reguläre Curve ist, und \(r\) ihr Krümmungsradius in dem Punkte, in welchem sie von dem Kreisbogen 03 orthogonal geschnitten wird.

\textbf{Aufgabe XI (§ 38).} Die Stabilität eines schweren Fadens zu untersuchen, wenn der eine Endpunkt fest, der andere auf einer gegebenen Curve beweglich ist.

Wir gehen von der folgenden allgemeinen Bemerkung aus. Eine zweifach unendliche Schar von Extremalen, welche durch einen Punkt 0 gehen, oder die Curve \(\mathfrak{C}_0\) transversal schneiden, sei durch die Gleichungen
\[x=\xi(t,a,b,c),\quad y=\eta(t,a,b,c),\]
\[\overline{K}_{03}=\omega=\omega(t,a,b,c),\quad g(a,b,c)=0\]
gegeben, \(g_c\) sei von Null verschieden; dann hat die Grösse \(\Delta\) folgende Form:
\[\Delta=\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}= \begin{vmatrix} \xi_t&\xi_a+\xi_c\dfrac{\partial c}{\partial a}&\xi_b+\xi_c\dfrac{\partial c}{\partial b}\\[6pt] \eta_t&\eta_a+\eta_c\dfrac{\partial c}{\partial a}&\eta_b+\eta_c\dfrac{\partial c}{\partial b}\\[6pt] \omega_t&\omega_a+\omega_c\dfrac{\partial c}{\partial a}&\omega_b+\omega_c\dfrac{\partial c}{\partial b} \end{vmatrix},\]
und da offenbar die Gleichungen
\[g_a+g_c\frac{\partial c}{\partial a}=g_b+g_c\frac{\partial c}{\partial b}=0\]
gelten, so folgt \NFolio{K}{151}\[\Delta g_c^2=\begin{vmatrix} \xi_t&\xi_ag_c-\xi_cg_a&\xi_bg_c-\xi_cg_b\\ \eta_t&\eta_ag_c-\eta_cg_a&\eta_bg_c-\eta_cg_b\\ \omega_t&\omega_ag_c-\omega_cg_a&\omega_bg_c-\omega_cg_b \end{vmatrix} =g_c\begin{vmatrix} \xi_t&\xi_a&\xi_b&\xi_c\\ \eta_t&\eta_a&\eta_b&\eta_c\\ \omega_t&\omega_a&\omega_b&\omega_c\\ 0&g_a&g_b&g_c \end{vmatrix},\]
so dass \(g_c\Delta\) der rechts stehenden Determinante vierter Ordnung gleich ist.

Die gegebene Curve \(\mathfrak{C}_0\) habe nun die Gleichung
\[y_0=f(x_0);\]
sie sei an der betrachteten Stelle nicht horizontal, \(f'(x_0)\) also von Null verschieden. Die Extremalen, für welche
\[y+\lambda=a\Cof\frac{x-b}{a},\quad p=\Sin\frac{x-b}{a}\]
ist, müssen von \(\mathfrak{C}_0\) im Punkte 0 senkrecht geschnitten werden, wenn 0 der bewegliche Endpunkt des Fadens ist; man hat daher die Gleichungen
\[\begin{aligned} y_0+\lambda&=a\Cof\frac{x_0-b}{a},\\ 1+f'(x_0)p_0&=1+f'(x_0)\Sin\frac{x_0-b}{a}=0, \end{aligned} \tag{31}\]
und die gesammte Schar der transversal schneidenden Extremalen wird, indem man \(-x=t\) setzt und durch \(\omega\) die vom Punkte 0 aus im Sinne abnehmender \(x\) gemessene Länge bezeichnet, durch folgende Gleichungen definirt:
\[x=-t,\quad y=f(x_0)+a\left(\Cof\frac{x-b}{a}-\Cof\frac{x_0-b}{a}\right),\]
\[\omega=-a\left(\Sin\frac{x-b}{a}-\Sin\frac{x_0-b}{a}\right),\quad 0=1+f'(x_0)\Sin\frac{x_0-b}{a}.\]
Die Grösse \(-\Delta\), multiplicirt mit dem Analogon der oben durch \(g_c\) bezeichneten Grösse, ist daher die Functionaldeterminante der rechten Seiten der letzten drei Gleichungen nach \(a,b,x_0\); setzt man
\[\frac{x-b}{a}=u, \quad \frac{x_0-b}{a}=u_0,\]
so findet man auf Grund der Additionsformeln der Functionen \(\Sin,\Cof\) unmittelbar
\[\Delta=-\Phi(u)+\frac{1}{a}\Ctg^2u_0\,\Phi'(u)\left[f''(x_0)\Sin u_0-\frac{1}{a}\Ctg u_0\right]^{-1},\]
wobei gesetzt ist \NFolio{K}{152}\[\Phi(u)=2-2\Cof(u-u_0)+(u-u_0)\Sin(u-u_0).\]
Für diese Function gelten die Gleichungen
\[\Phi(u_0)=\Phi'(u_0)=0,\quad \Phi''(u)=(u-u_0)\Sin(u-u_0)\]
\[\Phi(u)\Phi''(u)-[\Phi'(u)]^2=[\Phi(u)]^2\frac{d}{du}\left[\frac{\Phi'(u)}{\Phi(u)}\right] = -[u-u_0-\Sin(u-u_0)]^2,\]
\[\frac{\Phi'(u)}{\Phi(u)}=\frac{u-u_0-\Tg(u-u_0)}{(u-u_0)\Tg(u-u_0)-2+[2:\Cof(u-u_0)]},\]
aus welchen unmittelbar folgt, dass für \(u>u_0\) die Grössen \(\Phi(u)\) und \(\Phi'(u)\) stets positiv sind, der Quotient \(\Phi'(u):\Phi(u)\) aber, wenn man \(u\) von \(u_0\) ausgehen und positiv unendlich werden lässt, das Intervall von \(+\infty\) bis \(+1\) beständig abnehmend durchläuft.

Fasst man nun nur solche Gleichgewichtslagen ins Auge, für welche die Legendre'sche Bedingung des Maximums der Schwerpunktsordinate erfüllt ist, so müssen die betrachteten Extremalen nach unten convex sein, mithin, da \(+y\) die Richtung der Schwere ist, \(a<0\). Die Gleichung
\[\Delta=0, \quad \frac{\Phi'(u)}{\Phi(u)}=\Tg u_0\left[\frac{a f''(x_0)\Sin^2u_0}{\Cof u_0}-1\right] \tag{32}\]
hat daher, wenn \(\Sin u_0\) und damit \(\Tg u_0\) ebenso wie \(f''(x_0)\) positiv ist, keine Wurzel oberhalb des Werthes \(u_0\). Dasselbe gilt aber auch, da die Gleichung geschrieben werden kann
\[\Cof u_0\left[\Ctg u_0\frac{\Phi'(u)}{\Phi(u)}+1\right]=a f''(x_0)\Sin^2u_0,\]
wenn \(\Sin u_0\) negativ, \(f''(x_0)\) nicht positiv ist; denn dann ist
\[\Ctg u_0<-1,\]
die linke Seite der letzten Gleichung also für \(u>u_0\) sicher negativ, die rechte dagegen positiv oder Null. Nun haben nach (31) die Grössen \(\Sin u_0\) und \(f'(x_0)\) entgegengesetzte Vorzeichen; in den beiden betrachteten Fällen haben also \(f'(x_0)\) und \(f''(x_0)\) entgegengesetzte Vorzeichen, so dass die Richtung abnehmender \(x\) oder, da \(a\) negativ ist, wachsender \(u\) nach der convexen Seite der Curve \(\mathfrak{C}_0\) hinweist. Die Jacobi'sche Bedingung für die Stabilität des Gleichgewichts ist also immer erfüllt, wenn der Faden im Punkte 0 nach der convexen Seite der Curve \(\mathfrak{C}_0\) hingeht, oder diese im Punkte 0 die Krümmung Null hat, z. B. eine Gerade ist. Wenn in einem dieser Fälle die Weierstrass'sche \NFolio{K}{153}Construction möglich ist, so liegen alle Bögen 03 im Inneren des Feldes, und die Stabilität ist für ein beliebig langes Stück des Fadens gesichert.

Haben \(f''(x_0)\) und \(f'(x_0)\) dasselbe Zeichen, so dass der Faden, für welchen \(u>u_0\) sei, nach der concaven Seite der Curve \(\mathfrak{C}_0\) hingeht, so hat die Gleichung (32) für \(u>u_0\) eine einzige Wurzel \(\bar u\), sobald die Ungleichung
\[\Tg u_0\left[\frac{a f''(x_0)\Sin^2u_0}{\Cof u_0}-1\right]>1\]
besteht. Sieht man daher die Richtung der Curve \(\mathfrak{C}_0\) und die Gestalt des Fadens, d. h. die Grössen \(a\) und \(u_0\) als fest an, und lässt die Krümmung der Curve \(\mathfrak{C}_0\) variiren, so tritt eine Wurzel \(\bar u\) auf, sobald der absolute Werth der Krümmung eine gewisse Grenze erreicht hat. Wächst derselbe über alle Grenzen, so nähert sich \(\bar u\) beständig abnehmend der Grenze \(u_0\) an, d. h. das Stück des Fadens, für welches die Jacobi'sche Bedingung erfüllt ist, wird unendlich klein.

Um nun die Weierstrass'sche Construction zu discutiren, suchen wir eine Kettenlinie, welche im Punkte 0 die feste, weder horizontal noch vertical liegende Gerade \(T\) berührt, und ausserdem den Punkt 1 enthält, der nicht auf derselben Verticalen wie 0 liegt. Die Gleichung der Geraden \(T\) kann man schreiben:
\[y-y_0=(x-x_0)\Sin u_0;\]
der Werth \(u_0\) ist dann eindeutig bestimmt, da die Function \(\Sin\) bei wachsendem Argument alle Werthe von \(-\infty\) bis \(+\infty\) wachsend durchläuft. Die sämmtlichen im Punkte 0 die Gerade \(T\) berührenden Kettenlinien werden durch die Gleichungen
\[y-y_0=a(\Cof u-\Cof u_0),\quad x=x_0+a(u-u_0) \tag{33}\]
dargestellt, in welchen \(u\) ein Parameter ist. Sehen wir \(a\) als veränderlich, \(x\) als fest an, so hat man
\[\frac{\partial y}{\partial a}=\Cof u+a\Sin u\frac{\partial u}{\partial a}-\Cof u_0 =\Cof u-(u-u_0)\Sin u-\Cof u_0;\]
die Ableitung der rechten Seite nach \(u\) ist \((u_0-u)\Cof u\), hat also das Vorzeichen der Differenz \(u_0-u\), die Grösse selbst verschwindet für \(u=u_0\), ist also negativ, so lange \(u\) endlich und von \(u_0\) verschieden bleibt. Für unendlich kleine Werthe von \(a\) erhält man nun, je nachdem \(a\) positiv oder negativ ist, \NFolio{K}{154}\[\Cof u=+\infty,\quad y=\pm\infty.\]
Da ferner die erste Gleichung (33) geschrieben werden kann
\[y-y_0=(x-x_0)\Sin u_0+(x-x_0)[u-u_0]_1,\]
wobei die Coëfficienten der letzten Reihe von \(a\) unabhängig sind, so folgt für \(a=\pm\infty\) die Gleichung
\[y=y_0+(x-x_0)\Sin u_0.\]
Die Grösse \(y\) geht also von diesem Werthe aus abnehmend bis \(-\infty\), dann ebenso von \(+\infty\) bis zu diesem Werthe zurück, wenn man \(a\) von \(-\infty\) bis \(+\infty\) wachsen lässt und für \(x\) einen festen Werth, etwa \(x_1\), festhält. Für einen einzigen, bestimmten Werth von \(a\) erhält man daher, wenn \(x_1-x_0\) von Null verschieden ist, \(y=y_1\), womit die gesuchte Curve gefunden und als eindeutig bestimmt nachgewiesen ist. Sie ist nach unten convex (\(a<0\)), wenn der Punkt \((x_1,y_1)\) oberhalb der Geraden \(T\) liegt, d. h. wenn
\[y_1<y_0+(x_1-x_0)\Sin u_0.\]

Jetzt beschränken wir uns auf den Fall \(f'(x_0)>0\), in welchem die Kettenlinie, in der Richtung abnehmender \(x\) verfolgt, von der Curve \(\mathfrak{C}_0\) aus sich zunächst senkt. Nähert sich (Fig. 18) dann der Punkt 3 auf der Curve \(\mathfrak{L}\) der Lage 1, d. h. ihrem Schnittpunkt mit \(\mathfrak{C}_0\), so wird der längs der Curve \(\mathfrak{L}\) gemessene Abstand 13 oder \(K_{13}\) unendlich klein. Verbindet man daher den Punkt 3 mit einem festen auf der Curve \(\mathfrak{C}_0\) und tiefer als der Punkt 1 liegenden Punkte 4 durch eine zur Curve \(\mathfrak{C}_0\) rechtwinkelige Extremale, so ist diese nach unten convex, da, sobald der Bogen 13 hinreichend klein ist, der Punkt 3 oberhalb der Normale des Punktes 4 liegt, und die Länge des Extremalenbogens 34, welche wir \(\mathfrak{K}_{34}\) nennen, bleibt oberhalb einer positiven Grenze, wenn \(K_{13}\) unendlich abnimmt. Daraus folgt, dass man einen von 1 beginnenden Theil \(\mathfrak{L}_1\) von der Curve \(\mathfrak{L}\) abschneiden kann, für welchen die Ungleichung
\[K_{13}<\mathfrak{K}_{34} \tag{34}\]
gilt, sobald 3 ein Punkt des Bogens \(\mathfrak{L}_1\) ist. Ist ferner 35 die durch 3 gehende Normale der Curve \(\mathfrak{C}_0\), und lässt man längs der
\FigLine{\Fig{18}}
\NFolio{K}{155}Curve \(\mathfrak{C}_0\) den Punkt 6 von 4 bis 5 laufen, so liegt derselbe niemals vertical über oder unter 3 und seine Normale läuft stets unter dem Punkte 3 durch. Es kann daher stets eine die Curve \(\mathfrak{C}_0\) senkrecht schneidende nach unten convexe Extremale 36 construirt werden, für deren Länge \(\mathfrak{K}_{36}\), wenn \(\mathfrak{K}_{35}\) der geradlinige Abstand 35 ist, die Ungleichung
\[\mathfrak{K}_{36}>\mathfrak{K}_{35}\]
gilt, und \(\mathfrak{K}_{36}-\mathfrak{K}_{35}\) kann beliebig klein werden. Da nun offenbar
\[K_{13}\geq \mathfrak{K}_{35},\]
so ergiebt sich der Ungleichung (34) zufolge für mindestens eine Lage des Punktes 6
\[K_{13}=\mathfrak{K}_{36},\]
womit die Weierstrass'sche Construction zunächst für den Bogen \(\mathfrak{L}_1\) durchgeführt ist. Für den Rest der Curve \(\mathfrak{L}\) folgt ihre Möglichkeit aus § 38, wenn man in der dort gegebenen Weise variirt; denn die Grösse \(\Delta\) verschwindet hier nicht mehr, so lange die Jacobi'sche Bedingung für die Kettenlinie 02 erfüllt ist. Der Fall, dass die Curve \(\mathfrak{L}\) mit einer zu \(\mathfrak{C}_0\) normalen geraden Strecke beginnt, kann ebenso leicht wie oben bei der Aufgabe IX erledigt werden.

\Sect{40}

Die folgende Entwickelung gilt, gleichviel ob die Extremalen des Feldes einen festen Punkt 0 gemein haben, oder eine feste Curve \(\mathfrak{C}_0\) in dem veränderlichen Punkte 0 transversal schneiden.

Bewegt man sich längs des Bogens \(\mathfrak{C}\) von dem auf ihm liegenden Punkte 0 aus, so möge die Grösse \(\Delta\) zum ersten Male verschwinden in einem Punkte 1 und für ein solches Argument \(t=t_1\), dass an der Stelle \((t_1,a_0,b_0)\) die Functionen \(\xi,\eta,\omega\) regulär sind und die Grössen \(\xi_t,\eta_t\) nicht beide verschwinden. Dann heisst der Punkt 1 im ersten der oben unterschiedenen Fälle zum Punkte 0 \emph{conjugirt}, im zweiten der \emph{extremale Brennpunkt} der Curve \(\mathfrak{C}_0\) für die vorliegende Aufgabe, und man hat die charakteristische Eigenschaft
\[\Delta(t_1,a_0,b_0)=0. \tag{35}\]
Die in § 36 an die Gleichungen (10), (11) geknüpfte Entwickelung giebt dann Anleitung, eine Curve 01 herzustellen, längs \NFolio{K}{156}deren die Weierstrass'sche Construction möglich ist, die Grösse \(\mathscr{E}\) aber überall verschwindet, so dass sich die Gleichungen
\[\bar J_{01}=J_{01},\quad \bar K_{01}=K_{01} \tag{36}\]
ergeben, und damit das Extremum aufhört. Zu diesem Zwecke werde zunächst \(t\) als Function von \(a\) und \(b\) durch die Gleichung
\[\Delta(t,a,b)=0 \tag{37}\]
definirt; nehmen wir an, es sei
\[\Delta_t(t_1,a_0,b_0)\gtrless 0,\]
so ergiebt sich mit Rücksicht auf die Gleichung (35) für \(t\) ein Ausdruck
\[t=t_1+[a-a_0,b-b_0]_1.\]
Wir setzen ferner die Differentialgleichung
\[\left|\begin{array}{cc} \xi_tdt+\xi_a da+\xi_b db&\eta_tdt+\eta_a da+\eta_b db\\ \xi_t&\eta_t \end{array}\right|=0\]
oder
\[(\xi_t\eta_a-\xi_a\eta_t)\,da+(\xi_t\eta_b-\xi_b\eta_t)\,db=0 \tag{38}\]
an, und substituiren für \(t\) den erhaltenen Ausdruck; dann sind die Factoren von \(da\) und \(db\) Potenzreihen der Argumente \(a-a_0\), \(b-b_0\), welche für \(a=a_0\), \(b=b_0\) nicht beide verschwinden, wenn wir die Voraussetzung einführen, dass die Determinanten zweiter Ordnung in der Matrix
\[\begin{array}{ccc} \xi_t&\xi_a&\xi_b\\ \eta_t&\eta_a&\eta_b \end{array} \tag{39}\]
für das Werthsystem \(t=t_1\), \(a=a_0\), \(b=b_0\) nicht sämmtlich verschwinden. Hätten nämlich jene beiden Factoren den Werth Null, so würde dasselbe für die dritte Determinante der Matrix folgen, da \(\xi_t\) und \(\eta_t\) nicht beide verschwinden. Die Gleichung (38) ergiebt also, wenn \(a_0\) und \(b_0\) zusammengehörige Werthe sein sollen, eine Beziehung von einer der Formen
\[b-b_0=[a-a_0]_1,\quad a-a_0=[b-b_0]_1.\]
Gilt z. B. die erste Gleichung, und substituirt man die erhaltenen Werthe von \(b\) und \(t\) in die Gleichungen
\[x=\xi(t,a,b),\quad y=\eta(t,a,b), \tag{40}\]
so erscheinen \(x\) und \(y\) in der Form von Ausdrücken \([a-a_0]_0\), und man hat für \(a=a_0\) speciell
\[x=x_1,\quad x=y_1\text{\Sic{K-30}}.\]
Die Gleichungen (40) stellen also eine den Punkt 1 enthaltende Curve \(\mathfrak{E}\) dar, welche in der Nähe dieses Punktes, abgesehen von \NFolio{K}{157}ihm selbst, regulär ist. Sollte der Punkt 1 ein Rückkehrpunkt sein, so hätte man für ihn die Gleichungen
\[\xi_tdt+\xi_a da+\xi_b db=0,\quad \eta_tdt+\eta_a da+\eta_b db=0;\]
da nun die Gleichung
\[\Delta_tdt+\Delta_a da+\Delta_b db=0\]
gilt und eine der Grössen \(\dfrac{db}{da}\) und \(\dfrac{da}{db}\) von Null verschieden ist, so würde folgen
\[\frac{\partial(\xi,\eta,\Delta)}{\partial(t,a,b)}=0. \tag{41}\]
Besteht also diese Gleichung für \(t=t_1\), \(a=a_0\), \(b=b_0\) nicht, so hat die Curve \(\mathfrak{E}\) im Punkte 1 keinen Rückkehrpunkt.

Aus der Gleichung (38) folgt nun, da \(\xi_t\) und \(\eta_t\) nicht zugleich verschwinden, dass man setzen kann:
\[\xi_tdt+\xi_a da+\xi_b db=m\xi_tdt,\quad \eta_tdt+\eta_a da+\eta_b db=m\eta_tdt; \tag{42}\]
die Curve \(\mathfrak{E}\) wird also in jedem Punkte von der zu demselben Werthsystem \((a,b)\) gehörigen Extremale (40) berührt, und ist die Enveloppe einer gewissen einfach unendlichen Schar dieser Curven.

Aus den Gleichungen (42) ergiebt sich auf Grund der Gleichung (37) und der betreffs des Systemes (39) eingeführten Voraussetzung
\[\omega_tdt+\omega_a da+\omega_b db=m\omega_tdt,\]
oder, da offenbar
\[\omega_t=G(\xi,\eta,\xi_t,\eta_t)\]
gesetzt werden kann,
\[\omega_tdt+\omega_a da+\omega_b db=mG(\xi,\eta,\xi_t,\eta_t)dt.\]
Wenn nun \(mdt\) positiv ist, so kann man hieraus wegen der Homogeneität der Function \(G\) und der Gleichungen (42) schliessen
\[\omega_tdt+\omega_a da+\omega_b db =G(\xi,\eta,\xi_tdt+\xi_a da+\xi_b db,\eta_tdt+\eta_a da+\eta_b db).\]
Die Differentiale \(dt,da,db\) beziehen sich alle auf den Fortgang längs der Curve \(\mathfrak{E}\); bezeichnet man im Uebrigen die diesem Fortgang entsprechenden Incremente durch \(D\), so kann man die letzte und die Gleichungen (42) schreiben
\[Dx=m\xi_tdt, \quad Dy=m\eta_tdt, \quad D\omega=G(\xi,\eta,Dx,Dy).\]
\NFolio{K}{158}Somit folgt, wenn das ungestrichene Integralzeichen \(K\) auf die Curve \(\mathfrak{E}\) bezogen wird und 3 ein Punkt derselben ist (Fig. 19), aus der Gleichung
\[DK_{31}=-G(x,y,Dx,Dy)\]
für \(mdt>0\) das Resultat
\[D\omega+DK_{31}=D(\bar K_{03}+K_{31})=0, \tag{43}\]
wobei das gestrichene \(K\) sich auf diejenige Extremale 03 bezieht, welche durch das zum Punkte 3 gehörige Werthsystem \((a,b)\) definirt wird. Diese Extremalen liefern also für die Curve \(\mathfrak{E}\) die Weierstrass'sche Construction, und die Grösse
\[\mathscr{E}(x,y,x',y',Dx,Dy)=\mathscr{E}(x,y,\xi_t,\eta_t,Dx,Dy)\]
verschwindet dabei in ordentlicher Weise, wenn \(mdt\) positiv ist.

\FigLine{\Fig{19}}

Um hieraus die Gleichungen (36) erschliessen zu können, muss das Zeichen \(D\) den Fortgang auf der Curve \(\mathfrak{E}\) in der Richtung zum Punkte 1 hin bedeuten. Diese Richtung kann mit der Richtung wachsender \(t\) auf der im Punkte 3 berührenden Extremale übereinstimmen oder nicht. Letzterer Fall wird dann immer eintreten, wenn die Curve \(\mathfrak{E}\) im Punkte 1 einen Rückkehrpunkt hat, von welchem beide Zweige der Curve in der Richtung der mit wachsendem \(t\) durchlaufenen Curve \(\mathfrak{C}\) ausgehen; haben die beiden Zweige die entgegengesetzte Richtung oder ist gar kein Rückkehrpunkt vorhanden, so stimmt in mindestens einer der beiden Hälften, in welche die Curve \(\mathfrak{E}\) in der Umgebung des Punktes 1 durch diesen zerlegt wird, die Richtung der Curve \(\mathfrak{E}\) nach dem Punkte 1 hin überein mit der Richtung wachsender Werthe von \(t\) auf der Extremalen 03; diese Hälfte werde durch \(\mathfrak{E}_1\) bezeichnet. Letztere Richtung wird durch das Werthepaar
\[x'=\xi_t, \quad y'=\eta_t\]
definirt; auf der Hälfte \(\mathfrak{E}_1\) unterscheiden sich also \(Dx\) von \(\xi_t\) und \(Dy\) von \(\eta_t\) um einen positiven Factor, so dass \(mdt\) positiv ist, und demnach die bezeichnete Grösse \(\mathscr{E}\) verschwindet. Ein solcher Bogen \(\mathfrak{E}_1\) ist also jedenfalls dann vorhanden, wenn die Gleichung (41) nicht gilt und damit ein Rückkehrpunkt ausgeschlossen ist.

Es sei nun 3 irgend ein beliebig nahe bei 1 liegender Punkt des Bogens \(\mathfrak{E}_1\); dann bildet die oben construirte Extremale 03 \NFolio{K}{159}mit dem Bogen 31 der Curve \(\mathfrak{E}_1\) einen zusammenhängenden \Example{44}Linienzug mit stetig veränderlicher Tangente, welcher beliebig wenig von dem der Curve \(\mathfrak{C}\) angehörigen Bogen 01 abweicht, und zwar so, dass in benachbarten Punkten beider Linienzüge auch die Tangenten nur wenig verschieden sind. Dabei hat man die Gleichung
\[d(\bar J_{03}+J_{31})=\mathscr{E}(x,y,x',y',Dx,Dy)=0;\]
denn die Ausdrücke für die partiellen Differentialquotienten von \(\bar J_{03}\) und \(J_{31}\), welche oben abgeleitet sind, bleiben auch in der Umgebung der Stelle \((t_1,a_0,b_0)\) gültig, weil die bezeichneten Integrale auch hier reguläre Functionen von \(t,a,b\) sind. Aus der erhaltenen und der für die Weierstrass'sche Construction charakteristischen Gleichung (43) folgt
\[\bar J_{03}+J_{31}=\bar J_{01}, \quad \bar K_{03}+K_{31}=\bar K_{01}.\]
Der Bogen 01 der Curve \(\mathfrak{C}\) liefert also nicht mehr ein Extremum des Integrals \(J\) im Vergleich zu allen Curven, welche denselben Werth des Integrals \(K\) ergeben; vielmehr hört, wegen der angegebenen Eigenschaften des Linienzuges 031, schon das schwache Extremum im Punkte 1 auf.

\textbf{Beispiel. Aufgabe IX} werde in folgender Weise specialisirt. Von einem gegebenen Punkte des einen Schenkels eines Winkels auf der convexen Seite nach dem anderen Schenkel eine Linie gegebener Länge zu ziehen, welche mit den Schenkeln eine grösstmögliche Fläche umschliesst.

Der zweite Schenkel sei die Linie \(y=0\); die extrem zu machende Fläche unterscheidet sich von dem Integral \(\int yx' dt\) nur um die constante Dreiecksfläche, welche das vom gegebenen Punkte auf den zweiten Schenkel gefällte Loth von dem Winkel abschneidet. Die Extremalen, welche die Linie \(y=0\) transversal schneiden, stehen auf ihr (§ 34) senkrecht und sind Kreise, können daher durch die Gleichungen
\[x=a+b\cos t, \quad y=b\sin t \tag{44}\]
dargestellt werden; für den Punkt 0 ist immer \(t=0\), so dass
\[\bar K_{03}=\omega(t,a,b)=bt.\]
Es ergiebt sich hieraus
\[\Delta=\begin{vmatrix} -b\sin t&b\cos t&b\\ 1&0&0\\ \cos t&\sin t&t \end{vmatrix}=b(\sin t-t\cos t);\]
\NFolio{K}{160}der extremale Brennpunkt der Geraden \(y=0\) auf jedem zu ihr orthogonalen Kreise ist also durch die kleinste Wurzel der Gleichung
\[\tg t=t\]
definirt, welche durch \(t_1\) bezeichnet werde und annähernd den Werth
\[t_1=\frac{257\frac{1}{2}}{360}\cdot 2\pi\]
hat, d. h. dem Winkel \(257\frac{1}{2}^{\circ}\) entspricht. Die Gleichung (38), welche den die Curve \(\mathfrak{E}\) definirenden Zusammenhang liefert, wird einfach
\[b\,db+b\cos t_1\,da=0, \quad db+\cos t_1\,da=0.\]

Eine solche Beziehung zwischen \(a\) und \(b\) sondert aus der zweifach unendlichen Schar von Kreisen (44) eine einfach unendliche von solchen aus, welche zwei feste Gerade berühren; ist \(\alpha\) der concave Winkel derselben, so ist
\[\sin\frac{\alpha}{2}=-\cos t_1=\cos(t_1-\pi), \quad \frac{\alpha}{2}=\frac{3\pi}{2}-t_1=12\frac{1}{2}^{\circ}.\]
An dieser Schar kann das Aufhören des Extremums mit elementaren Mitteln zur Evidenz gebracht (Fig. 20) werden. Sind nämlich 1, 3 zwei auf demselben Schenkel des Winkels \(\alpha\) liegende Punkte und 3 dem Scheitel näher gelegen als 1, sind ferner \(0_0,0\) die Schnittpunkte der durch 1, 3 gehenden Kreise der Schar mit der Halbirungslinie des Winkels \(\alpha\), und haben die Bögen \(10_0\), 30 den Centriwinkel \(t_1\), so sind der Bogen \(10_0\) und die zusammengesetzte Linie 130 von gleicher Länge; wenn von 1 auf die Halbirungslinie des Winkels \(\alpha\) das Loth 14 gefällt wird, so ist die horizontal schraffirte Figur \(10_0 41\) und die
\FigLine{\Fig{20}}
\NFolio{K}{161}vertical schraffirte 13041 von gleicher Fläche, so dass der Bogen \(10_0\) sicher kein Extremum der Fläche bei vorgeschriebener Bogenlänge liefert. Der Bogen \(\mathfrak{E}_1\) ist die gerade Strecke 13.

\Sect{41}

Der Punkt 0 sei auf der Extremale \(\mathfrak{C}\) so gewählt, dass \(\xi_t\) nicht verschwindet; dann kann die Differentialgleichung der Extremalen in der Form
\[f_y+\lambda g_y-\frac{d(f_p+\lambda g_p)}{dx}=0\]
geschrieben werden, und ergiebt für \(\dfrac{dp}{dx}\) einen in Bezug auf \(x,y,p\) regulären Ausdruck, wenn die Ungleichung
\[f_{pp}+\lambda g_{pp}\bigg|^0\gtrless 0 \tag{45}\]
besteht. Unter dieser Voraussetzung lehrt dann der allgemeine Satz des § 27, dass die Differentialgleichung ein Integral von der Form
\[y=\Phi(x,a,b,\lambda) \tag{46}\]
besitzt, welches für \(a=a_0\), \(b=b_0\), \(\lambda=\lambda_0\) auf die Curve \(\mathfrak{C}\) führt, und in der Stelle \((x_{00},a_0,b_0,\lambda_0)\) regulär ist, wenn durch \(x_{00}\) die Abscisse des Punktes 0 bezeichnet wird. Nimmt man speciell für \(a\) und \(b\) die Werthe von \(y\) und \(p\) für \(x=x_{00}\), so ist
\[\Phi(x,a,b,\lambda)=a+b(x-x_{00})+[x-x_{00}]_2\]
und für \(x=x_{00}\) ist
\[\Phi_b=0, \quad \Phi_{bx}=1. \tag{47}\]
Wir suchen nun aus der durch die Gleichung (46) gegebenen dreifachen Mannigfaltigkeit von Extremalen eine zweifache auszusondern, welche eine vom Punkte 0 ausgehende reguläre Curve \(\mathfrak{C}_0\), deren Gleichung
\[y_0=\gamma(x_0)\]
ist, transversal schneiden. Das geschieht, wenn die folgenden Gleichungen erfüllt sind:
\[\begin{aligned} M&=\Phi(x_0,a,b,\lambda)-\gamma(x_0)=0,\\ N&=f+\lambda g-p(f_p+\lambda g_p)+(f_p+\lambda g_p)\gamma'(x)\big|^{x=x_0}=0; \end{aligned} \tag{48}\]
\NFolio{K}{162}dabei sind in der zweiten Gleichung für \(y\) und \(p\) die Werthe \(\Phi\) und \(\Phi_x\) einzusetzen. Die linken Seiten dieser Gleichungen sind an der Stelle \(x_0=x_{00}\), \(a=a_0\), \(b=b_0\), \(\lambda=\lambda_0\) regulär; es ist leicht einzusehen, wann man aus ihnen zwei der Grössen \(x,a,b,\lambda\)\Sic{K-90} als Functionen der übrigen ausdrücken kann. Bildet man nämlich
\[\frac{\partial(M,N)}{\partial(x_0,b)}= \left|\begin{array}{cc} \Phi_x-\gamma'(x)&\Phi_b\\[6pt] \dfrac{\partial N}{\partial x}+\Phi_x\dfrac{\partial N}{\partial y}+\Phi_{xx}\dfrac{\partial N}{\partial p}& \dfrac{\partial N}{\partial y}\Phi_b+\dfrac{\partial N}{\partial p}\Phi_{bx} \end{array}\right|^{x=x_0}\]
und beachtet, dass offenbar
\[\frac{\partial N}{\partial p}=[\gamma'(x)-\Phi_x](f_{pp}+\lambda g_{pp})\big|^{x=x_0},\]
so erhält man nach den Gleichungen (47) für \(x=x_{00}\)
\[\frac{\partial(M,N)}{\partial(x_0,b)}=-[\gamma'(x)-\Phi_x]^2(f_{pp}+\lambda g_{pp})\big|^{x=x_{00}}\]
und dieser Ausdruck ist von Null verschieden an der Stelle \((x_{00},a_0,b_0,\lambda_0)\), wenn
\[\Phi_x(x_{00},a_0,b_0,\lambda_0)-\gamma'(x_{00})\gtrless 0,\]
d. h. wenn die Curven \(\mathfrak{C}\) und \(\mathfrak{C}_0\) einander nicht berühren. Alsdann ergeben die Gleichungen (48) für \(b-b_0\) und \(x_0-x_{00}\) Ausdrücke von der Form
\[[a-a_0,\lambda-\lambda_0]_1;\]
setzt man ersteren in \(\Phi\) für \(b-b_0\) ein, so erhält man einen Ausdruck
\[y=\varphi(x,a,\lambda), \tag{49}\]
der in der Stelle \((x_{00},a_0,\lambda_0)\) regulär ist und die zweifach unendlich vielen, die Curve \(\mathfrak{C}_0\) transversal schneidenden Extremalen definirt. Zieht sich die Curve \(\mathfrak{C}_0\) in den Punkt 0 zusammen, so ergiebt sich dasselbe Resultat, d. h. eine Gleichung der durch diesen gehenden Extremalen einfach, indem man die Gleichung
\[\Phi(x_{00},a,b,\lambda)-y_{00}=0 \tag{50}\]
nach \(b\)\Sic{K-91} auflöst.

In jedem dieser Fälle ist zwischen \(a,b,\lambda\) ein Zusammenhang durch eine Gleichung
\[\Omega(a,b,\lambda)=0 \tag{51}\]
hergestellt, für welche \NFolio{K}{163}\[\Omega_b(a_0,b_0,\lambda_0)\gtrless 0 \tag{52}\]
und die linke Seite in der Umgebung der Stelle \((a_0,b_0,\lambda_0)\) regulär ist. Dabei erhält man offenbar
\[\Omega_a+\Omega_b\frac{\partial b}{\partial a}=0, \quad \Omega_\lambda+\Omega_b\frac{\partial b}{\partial \lambda}=0,\]
\[\varphi_a(x,a,\lambda)=\Phi_a+\Phi_b\frac{\partial b}{\partial a}, \quad \varphi_\lambda(x,a,\lambda)=\Phi_\lambda+\Phi_b\frac{\partial b}{\partial\lambda},\]
und analoge Gleichungen gelten für jede Grösse, welche zuerst als Function von \(a,b,\lambda\) erscheint, und dann in eine solche von \(a\) und \(\lambda\) allein übergeht.

Setzt man z. B.
\[\Theta(x,a,b,\lambda)=\int_{x_0}^{x}g(x,\Phi,\Phi_x)\,dx\]
und geht diese Grösse bei der Annahme (51) in \(\omega(x,a,\lambda)\) über, so hat sie für die Extremalen (49), da \(t=x\) gesetzt werden kann, dieselbe Bedeutung wie früher die Grösse \(\omega(t,a,b)\), und man erhält für \(\Delta\), indem man \(b\) durch \(\lambda\) ersetzt, folgenden Ausdruck:
\[\begin{aligned} \Delta&=\frac{\partial(\xi,\eta,\omega)}{\partial(x,a,\lambda)} =\frac{\partial(\varphi,\omega)}{\partial(a,\lambda)} \\ &=\begin{vmatrix} \Phi_a+\Phi_b\dfrac{\partial b}{\partial a}&\Phi_\lambda+\Phi_b\dfrac{\partial b}{\partial\lambda}\\[6pt] \Theta_a+\Theta_b\dfrac{\partial b}{\partial a}&\Theta_\lambda+\Theta_b\dfrac{\partial b}{\partial\lambda} \end{vmatrix}\\ &=\frac{1}{\Omega_b}\begin{vmatrix} \Phi_a&\Phi_b&\Phi_\lambda\\ \Omega_a&\Omega_b&\Omega_\lambda\\ \Theta_a&\Theta_b&\Theta_\lambda \end{vmatrix}=\frac{D}{\Omega_b}. \end{aligned}\]
Gelingt es zu beweisen, dass diese Determinante nicht identisch verschwindet, so ist gezeigt, dass die Extremalen \(x=\varphi(x,a,\lambda)\)\Sic{K-31} wenigstens in der Umgebung des Punktes 0 ein Feld im Sinne des § 39 bilden.

Um die zuletzt erhaltene Determinante zu untersuchen, gehen wir davon aus, dass \(x_0\) als reguläre Function von \(a,b,\lambda\) definirt ist; man hat daher die Gleichung
\[\Theta_a=-g\frac{\partial x_0}{\partial a}\bigg|^0+\int_{x_0}^{x}\frac{\partial g}{\partial a}\,dx =-g\frac{\partial x_0}{\partial a}\bigg|^0+g_p\Phi_a\bigg|_{x_0}^{x}+\int_{x_0}^{x}\left(g_y-\frac{dg_p}{dx}\right)\Phi_a\,dx\]
\NFolio{K}{164}nebst ähnlichen, in welchen \(a\) durch \(b\) oder \(\lambda\) ersetzt ist. Hieraus folgt
\[D=\frac{\partial(\Phi,\Omega,\Theta)}{\partial(a,b,\lambda)}\]
\[=\begin{vmatrix} \Phi_a&\Phi_b&\Phi_\lambda\\[6pt] \Omega_a&\Omega_b&\Omega_\lambda\\[6pt] A+\displaystyle\int_{x_0}^{x}\left(g_y-\frac{dg_p}{dx}\right)\Phi_a\,dx&B+\displaystyle\int_{x_0}^{x}\left(g_y-\frac{dg_p}{dx}\right)\Phi_b\,dx&C+\displaystyle\int_{x_0}^{x}\left(g_y-\frac{dg_p}{dx}\right)\Phi_\lambda\,dx \end{vmatrix},\]
wobei die Grössen \(A,B,C\) von \(x\) unabhängig sind; denn die in den Ausdrücken \(\Theta_a,\Theta_b,\Theta_\lambda\) vor dem Integralzeichen stehenden Glieder, welche von \(x\) abhängen, fallen weg, wenn man die erste Reihe der Determinante mit \(g_p\) multiplicirt und von der letzten subtrahirt. Wenn nun dieser Ausdruck \(D\) identisch verschwände, so könnten erstens zugleich die Determinanten zweiter Ordnung der Matrix
\[\left\|\begin{array}{ccc} \Omega_a&\Omega_b&\Omega_\lambda\\ A+\displaystyle\int_{x_0}^{x}\cdots&B+\displaystyle\int_{x_0}^{x}\cdots&C+\displaystyle\int_{x_0}^{x}\cdots \end{array}\right\| \tag{53}\]
identisch verschwinden. Die Differentialquotienten derselben nach \(x\) sind die Determinanten der Matrix
\[\left\|\begin{array}{ccc} \Omega_a&\Omega_b&\Omega_\lambda\\[6pt] \left(g_y-\dfrac{dg_p}{dx}\right)\Phi_a& \left(g_y-\dfrac{dg_p}{dx}\right)\Phi_b& \left(g_y-\dfrac{dg_p}{dx}\right)\Phi_\lambda \end{array}\right\|;\]
da nun auf der Curve \(\mathfrak{C}\) als Extremale im Problem des relativen Extremums die Grösse
\[R=g_y-\frac{dg_p}{dx}\]
nicht verschwindet, so würden auch die Determinanten der Matrix
\[\left\|\begin{array}{ccc} \Omega_a&\Omega_b&\Omega_\lambda\\ \Phi_a&\Phi_b&\Phi_\lambda \end{array}\right\|\]
verschwinden, z. B.
\[\Omega_a\Phi_b-\Omega_b\Phi_a=0, \quad \Omega_\lambda\Phi_b-\Omega_b\Phi_\lambda=0. \tag{54}\]
Die erste dieser Gleichungen ist aber offenbar unmöglich, da für \(x=x_{00}\), \(a=a_0\), \(b=b_0\), \(\lambda=\lambda_0\) \NFolio{K}{165}\[\Phi_a=1, \quad \Phi_b=0, \quad \Omega_b\gtrless 0; \tag{55}\]
die zweite deshalb, weil \(\Phi_b\) mit der ersten, \(\Phi_\lambda\) mit einer höheren Potenz von \(x-x_{00}\) beginnt; die Grösse \(\Phi_\lambda\) kann nicht identisch verschwinden, weil sonst der Ausdruck \(\Phi\) von \(\lambda\) unabhängig wäre, mithin auch der Gleichung
\[f_y-\frac{df_p}{dx}=0\]
genügen würde, deren linke Seite ebenso wie \(R\) für die Curve \(\mathfrak{C}\) von Null verschieden ist.

Speciell folgt aus dieser Betrachtung, dass keine der Determinanten
\[\left|\begin{array}{cc} \Omega_a&\Omega_b\\ A+\displaystyle\int_{x_0}^{x}R\Phi_a\,dx&B+\displaystyle\int_{x_0}^{x}R\Phi_b\,dx \end{array}\right|, \quad \left|\begin{array}{cc} \Omega_\lambda&\Omega_b\\ C+\displaystyle\int_{x_0}^{x}R\Phi_\lambda\,dx&B+\displaystyle\int_{x_0}^{x}R\Phi_b\,dx \end{array}\right| \tag{56}\]
identisch verschwindet, da ihre Ableitungen die linken Seiten der Gleichungen (54) sind, multiplicirt mit der von Null verschiedenen Grösse \(R\). Nach einem allgemeinen Satze der Determinantentheorie sind aber in einer verschwindenden Determinante die \Example{2}Adjuncten zweier Parallelreihen proportional; wendet man diesen Satz auf die erste und dritte Zeile der Determinante \(D\) an, so ergiebt sich, dass die letzten beiden Determinanten den linken Seiten der Gleichungen (54) proportional sind. Da nun weder eine dieser vier Grössen identisch verschwindet, noch die Grösse \(R\), so ergiebt sich, dass die logarithmischen Ableitungen der Grössen (56) nach \(x\) gleich sind, die Grössen selbst also in der Beziehung
\[\left|\begin{array}{cc} \Omega_a&\Omega_b\\ A+\displaystyle\int_{x_0}^{x}R\Phi_a\,dx&B+\displaystyle\int_{x_0}^{x}R\Phi_b\,dx \end{array}\right| =M \left|\begin{array}{cc} \Omega_\lambda&\Omega_b\\ C+\displaystyle\int_{x_0}^{x}R\Phi_\lambda\,dx&B+\displaystyle\int_{x_0}^{x}R\Phi_b\,dx \end{array}\right|\]
\NFolio{K}{166}stehen, wenn durch \(M\) eine von \(x\) unabhängige, endliche und von Null verschiedene Grösse bezeichnet wird. Hieraus folgt durch Differentiation mit Rücksicht auf den nicht verschwindenden Werth der Grösse \(R\)
\[\Omega_a\Phi_b-\Omega_b\Phi_a=M(\Omega_\lambda\Phi_b-\Omega_b\Phi_\lambda).\]
Setzen wir hier \(x=x_{00}\), so reducirt sich die linke Seite auf \(-\Omega_b\), die rechte auf Null, da die Relationen (55) gelten. Die Annahme, \(D\) verschwinde identisch, führt also stets auf einen Widerspruch.

Auf Grund der Beziehung zwischen \(D\) und \(\Delta\) ist hiermit Folgendes bewiesen. Fügen wir zu den früheren Voraussetzungen betreffs der Extremale \(\mathfrak{C}\) die Ungleichung (45) hinzu, so kann der im Punkte 0 beginnende Bogen stets mit einem Felde umgeben werden, dessen Extremalen entweder alle durch den Punkt 0 gehen, oder eine gegebene, von der Curve \(\mathfrak{C}\) im Punkte 0 transversal geschnittene, nicht berührte reguläre Curve \(\mathfrak{C}_0\) transversal schneiden. Für einen hinreichend kleinen Extremalenbogen ist also die Jacobi'sche Bedingung des Extremums erfüllt, gleichviel ob ein oder beide Endpunkte der gesuchten Curve festgehalten werden.

\Sect{42}

Ist der Punkt 0 fest und wird die Gleichung \(\Omega=0\) demgemäss durch die specielle Relation (50) ersetzt, so hat man
\[\Omega_a=\Phi_a(x_0,a,b,\lambda),\]
\[\Omega_b=\Phi_b(x_0,a,b,\lambda), \quad \Omega_\lambda=\Phi_\lambda(x_0,a,b,\lambda)\]
und erhält daher
\[D=\frac{\partial\left\{\Phi(x,a,b,\lambda),\ \Phi(x_0,a,b,\lambda),\ \displaystyle\int_{x_0}^{x}g[x,\Phi(x,a,b,\lambda),\Phi_x(x,a,b,\lambda)]\,dx\right\}}{\partial(a,b,\lambda)}.\]
Da nun dieser Ausdruck den Werth
\[\Delta\Phi_b(x_0,a,b,\lambda)\]
hat, so verschwindet die Grösse
\[\Delta(x_0,x)=D\big|^{a=a_0,\,b=b_0,\,\lambda=\lambda_0}\]
\NFolio{K}{167}wenn die Punkte 0 und \((x,y)\) conjugirt sind. Damit ist das von Mayer aufgestellte Kennzeichen der conjugirten Punkte abgeleitet. Die analoge Formel von Weierstrass erhält man unter der Annahme, dass die Extremalen in der Form
\[x=X(t,a,b,\lambda), \quad y=Y(t,a,b,\lambda) \tag{57}\]
dargestellt sind; dann hat man die Identität
\[Y=\Phi(X,a,b,\lambda)\]
und die aus ihr folgenden Relationen
\[\begin{gathered} Y_t=\Phi_x(X,a,b,\lambda)X_t, \quad Y_a=\Phi_xX_a+\Phi_a, \quad Y_b=\Phi_xX_b+\Phi_b,\\ Y_\lambda=\Phi_xX_\lambda+\Phi_\lambda; \end{gathered}\]
\[X_t\Phi_a=X_tY_a-X_aY_t=\theta_1(t),\]
\[X_t\Phi_b=X_tY_b-X_bY_t=\theta_2(t), \quad X_t\Phi_\lambda=X_tY_\lambda-X_\lambda Y_t=\theta_3(t).\]
Gehört daher der Punkt 0 zum Argument \(t=t_0\), so ergiebt sich
\[D X_t(t,a,b,\lambda)X_t(t_0,a,b,\lambda)= \begin{vmatrix} \theta_1(t)&\theta_2(t)&\theta_3(t)\\[6pt] \theta_1(t_0)&\theta_2(t_0)&\theta_3(t_0)\\[6pt] \dfrac{\partial K}{\partial a}&\dfrac{\partial K}{\partial b}&\dfrac{\partial K}{\partial\lambda} \end{vmatrix},\]
wobei gesetzt ist
\[K=\int_{x_0}^{x}g\,dx=\int_{t_0}^{t}G(X,Y,X_t,Y_t)\,dt.\]
Nun hat man, da \(x_0\) von \(a,b,\lambda\) nicht abhängt, die Gleichung
\[\frac{\partial K}{\partial a}=\Phi_a g_p\bigg|_{x_0}^{x}+\int_{x_0}^{x}\Phi_a\left(g_y-\frac{dg_p}{dx}\right)dx\]
nebst ähnlichen Formeln, in welchen \(a\) durch \(b\) und \(\lambda\) ersetzt ist; addirt man also in der Determinante \(D\) die ersten Reihen mit passenden Factoren multiplicirt zur letzten, so wird diese:
\[\int_{x_0}^{x}\Phi_a\left(g_y-\frac{dg_p}{dx}\right)dx, \quad \int_{x_0}^{x}\Phi_b\left(g_y-\frac{dg_p}{dx}\right)dx, \quad \int_{x_0}^{x}\Phi_\lambda\left(g_y-\frac{dg_p}{dx}\right)dx.\]
Weiter hat man nach § 5, wenn
\[G(x,y,x',y')=x'g\left(x,y,\frac{y'}{x'}\right)\]
eingeführt wird, \NFolio{K}{168}\[x'\left(g_y-\frac{dg_p}{dx}\right)=G_y-G'_y\text{\Sic{K-32}}=-\frac{x'}{y'}(G_x-G'_{x'});\]
hieraus folgt
\[\Phi_a\left(g_y-\frac{dg_p}{dx}\right)dx=\biggl(Y_a-X_a\frac{Y_t}{X_t}\biggr)(G_y-G'_{y'})dt\]
\[=[X_a(G_x-G'_{x'})+Y_a(G_y-G'_{y'})]dt.\]
Setzt man daher
\[\Theta_1(t_0,t)=\int_{t_0}^{t}dt\,[X_a(G_x-G'_{x'})+Y_a(G_y-G'_{y'})]\]
und lässt hieraus \(\Theta_2\) und \(\Theta_3\) entstehen, indem man \(a\) durch \(b\) und \(\lambda\) ersetzt, so erhält man die Weierstrass'sche Determinante
\[D X_t(t,a,b,\lambda)X_t(t_0,a,b,\lambda)= \begin{vmatrix} \theta_1(t)&\theta_2(t)&\theta_3(t)\\ \theta_1(t_0)&\theta_2(t_0)&\theta_3(t_0)\\ \Theta_1(t_0,t)&\Theta_2(t_0,t)&\Theta_3(t_0,t) \end{vmatrix}=D(t_0,t).\]
Dabei ist zu beachten, dass \(D\) nur definirt ist unter der Voraussetzung, dass in dem Intervall \(t_0\ldots t\) überall \(y\) als reguläre Function von \(x\) durch die Curve \(\mathfrak{C}\) definirt sei. Die rechte Seite dagegen hat für jeden Bogen \(\mathfrak{C}\) Sinn, längs dessen \(x\) und \(y\) reguläre Functionen von \(t\) sind und die Grösse \(H_1(x,y,x',y')\) nicht verschwindet; denn ein solcher kann nach § 27 stets in eine Curvenschar, wie sie durch die Gleichungen (57) dargestellt wird, eingebettet werden.

Wenn \(D(t_0,t)\) nicht identisch verchwindet\Sic{K-33}, so ist mindestens eine der Grössen \(\theta_1(t_0),\theta_2(t_0),\theta_3(t_0)\) von Null verschieden. Es sei dies z. B. die letzte; dann können \(t_0\) und \(\lambda\) aus den Gleichungen
\[x_0=X(t_0,a,b,\lambda), \quad y_0=Y(t_0,a,b,\lambda)\]
als reguläre Functionen von \(a\) und \(b\) ausgerechnet werden; substituirt man dieselben, so erhält man
\[X=\xi(t,a,b), \quad Y=\eta(t,a,b).\]
Dann gelten folgende Gleichungen:
\[X_t\frac{\partial t_0}{\partial a}+X_\lambda\frac{\partial\lambda}{\partial a}+X_a\bigg|^{t_0}=Y_t\frac{\partial t_0}{\partial a}+Y_\lambda\frac{\partial\lambda}{\partial a}+Y_a\bigg|^{t_0}=0,\]
\[X_t\frac{\partial t_0}{\partial b}+X_\lambda\frac{\partial\lambda}{\partial b}+X_b\bigg|^{t_0}=Y_t\frac{\partial t_0}{\partial b}+Y_\lambda\frac{\partial\lambda}{\partial b}+Y_b\bigg|^{t_0}=0,\]
\NFolio{K}{169}\[\xi_t=X_t, \quad \eta_t=Y_t, \quad X_a+X_\lambda\frac{\partial\lambda}{\partial a}=\xi_a, \quad Y_a+Y_\lambda\frac{\partial\lambda}{\partial a}=\eta_a,\]
\[X_b+X_\lambda\frac{\partial\lambda}{\partial b}=\xi_b, \quad Y_b+Y_\lambda\frac{\partial\lambda}{\partial b}=\eta_b.\]
Aus den ersten vier Gleichungen folgt leicht
\[\theta_1(t_0)+\theta_3(t_0)\frac{\partial\lambda}{\partial a}=\theta_2(t_0)+\theta_3(t_0)\frac{\partial\lambda}{\partial b}=0,\]
aus den letzten vier
\[\theta_1(t)+\theta_3(t)\frac{\partial\lambda}{\partial a}=\xi_t\eta_a-\xi_a\eta_t, \quad \theta_2(t)+\theta_3(t)\frac{\partial\lambda}{\partial a}\text{\Sic{K-34}}=\xi_t\eta_b-\xi_b\eta_t,\]
und die Definition der Grössen \(\Theta\) ergiebt
\[\Theta_1(t_0,t)+\frac{\partial\lambda}{\partial a}\Theta_3(t_0,t)= \int_{t_0}^{t}dt\{(G_x-G'_{x'})\xi_a+(G_y-G'_{y'})\eta_a\}=A,\]
\[\Theta_2(t_0,t)+\frac{\partial\lambda}{\partial b}\Theta_3(t_0,t)= \int_{t_0}^{t}dt\{(G_x-G'_{x'})\xi_b+(G_y-G'_{y'})\eta_b\}=B.\]
Addirt man daher in der Determinante \(D(t_0,t)\) die dritte Verticalreihe mit \(\partial\lambda:\partial a\) und \(\partial\lambda:\partial b\) multiplicirt zur ersten und zweiten, so erhält man
\[D(t_0,t)=-\theta_3(t_0)\begin{vmatrix} \xi_t\eta_a-\xi_a\eta_t&\xi_t\eta_b-\xi_b\eta_t\\ A&B \end{vmatrix}.\]
Da nun nach § 35
\[\omega_a=G_{x'}\xi_a+G_{y'}\eta_a+A, \quad \omega_b=G_{x'}\xi_b+G_{y'}\eta_b+B,\]
\[\omega_t=G=\xi_tG_{x'}+\eta_tG_{y'},\]
so folgt endlich
\[D(t_0,t)=-\theta_3(t_0)\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}=-\theta_3(t_0)\Delta.\]
Unter der eingeführten Voraussetzung verschwinden also \(\Delta\) und \(D(t_0,t)\) nur gleichzeitig, und die Gleichung
\[D(t_0,t)=0\]
ist, sobald ihre linke Seite nicht identisch verschwindet, eine hinreichende und nothwendige Bedingung dafür, dass zu den Argumenten \(t_0\) und \(t\) conjugirte Punkte gehören. Ist daher die Grösse \(D(t_0,t)\), abgesehen vom Punkte 0 selbst, auf einem Bogen 02 überall von Null verschieden, so ergiebt sich ein Extremum \NFolio{K}{170}der gesuchten Art für jeden Bogen 12, dessen Anfangspunkt von 0 beliebig wenig verschieden ist.

Hieraus folgt auf Grund der am Schluss des § 31 durchgeführten Betrachtung, dass für den Bogen 12 bei festen Endpunkten die Jacobi'sche Bedingung des Extremums im Allgemeinen auch folgendermaassen formulirt werden kann: die Gleichung
\[D(t_1,t)=0\]
besitzt auf der Strecke 12 keine Wurzel ausser \(t=t_1\); jene Betrachtung lässt sich nämlich ohne jede Abänderung auf die jetzt durch \(D(t_0,t)\) bezeichnete Grösse anwenden, sobald die Ungleichung
\[\frac{\partial D(t_0,t)}{\partial t}\bigg|^{t=t_0}\gtrless 0\]
besteht. Auch wenn die Grössen
\[d_{\mathfrak{a}}(t_0)=\frac{\partial^{\mathfrak{a}} D(t_0,t)}{\partial t^{\mathfrak{a}}}\bigg|^{t=t_0}\]
für \(\mathfrak{a}=1,2,\ldots n\) identisch verschwinden, \(d_{n+1}(t_1)\) aber von Null verschieden ist, braucht die Argumentation des § 31 nur insofern modificirt zu werden, als die Grösse \(d_{n+1}(t_0)\) an Stelle von \(f_1(t_0)\) tritt. Nur wenn \(d_{n+1}(t_0)\) nicht identisch verschwindet, \(d_{n+1}(t_1)\) aber den Werth Null hat, wird es zweifelhaft, ob die citirte Betrachtung anzuwenden ist.

\setcounter{footnote}{0}\PaperStart{6}{Discontinuirliche Lösungen}
\NFolio{K}{171}\PartTitle{Fünfter Abschnitt.}{Discontinuirliche Lösungen.}

\Sect{43}

Die Entwickelungen der vorhergehenden Abschnitte geben nicht immer eine Lösung der ursprünglichen Extremumsaufgabe, zwischen zwei gegebenen Punkten eine Curve zu ziehen, welche ein absolutes oder relatives Extremum des Integrals \(J\) liefert. Es wurde nur gezeigt, dass die gesuchte Curve, wenn sie gewisse Stetigkeitseigenschaften haben soll, nichts anderes sein kann, als ein reguläres Stück einer Extremale; sodann wurden Bedingungen des Extremums abgeleitet unter der Voraussetzung, dass die beiden gegebenen Endpunkte der gesuchten Curve schon durch einen von Singularitäten freien Bogen einer Extremale verbunden seien. Ist diese Voraussetzung nicht erfüllt, was schon bei einfachen Aufgaben vorkommt, so kann das gesuchte Extremum von einer Curve mit den vorausgesetzten Stetigkeitseigenschaften nicht geliefert werden, und so kommt man zu der Frage, ob nicht eine mit Singularitäten, z. B. Ecken behaftete Curve die vorgelegte Aufgabe löst. Gelingt es, diese Frage zu beantworten, indem man bestimmte Gattungen von Singularitäten zulässt, so hat man zwar auch noch keine unfehlbare Methode zur Bestimmung des gesuchten Extremums, aber der Kreis der Fälle, in denen die Aufgabe gelöst werden kann, erweitert sich.

Speciell fragen wir, wann das Integral
\[J=\int Fdt\]
zu einem absoluten Extremum gemacht wird durch eine Curve, welche aus einer endlichen Anzahl in Ecken zusammenstossender \NFolio{K}{172}Stücke besteht, deren jedes die früher für die ganze Curve geforderten Eigenschaften besitzt; d. h. längs jedes Stückes seien \(x\) und \(y\) stetige, mit stetigen ersten und zweiten Ableitungen versehene Functionen eines Parameters \(t\). Für jedes einzelne dieser Stücke bleiben die Betrachtungen des zweiten Abschnitts gültig, da man die Ecken ungeändert lassen und die Variation auf das Innere der Stücke beschränken kann; jedes von ihnen muss daher ein Bogen einer Extremale sein.
\FigLine{\Fig{21}}
Auf den in der Ecke 1 zusammenstossenden Bögen seien die Punkte 0 und 2 so nahe der Ecke angenommen, dass die Bögen 01 und 12 kein Paar conjugirter Punkte enthalten (Fig. 21). Dann können die Punkte 0 und 2 mit jedem von 1 hinreichend wenig entfernten Punkte 3 durch Extremalen 03 und 32 verbunden werden, und diese können nach § 2 als Variation der Bögen 01 und 12 betrachtet werden. Die gebrochene Linie 012 als Theil der gesuchten Curve kann daher, indem die Variationsformeln des § 2 für jeden der Theile 01 und 02\Sic{K-35} gültig bleiben, durch 032 ersetzt werden. Setzt man nun
\[\delta x_1=x_3-x_1,\quad \delta y_1=y_3-y_1\]
und versieht das Symbol irgend einer Grösse mit dem Zeichen \(-\), \(+\), je nachdem dieselbe für den Bogen 01 in der Richtung über 1 hinaus, oder für den Bogen 12 in der Richtung nach 2 hin gebildet werden soll, so hat man die Formeln
\[\Delta \overline{J}_{01}=F_{x'}^-\delta x+F_{y'}^-\delta y\big|^1+[\delta x_1,\delta y_1]_2,\]
\[\Delta \overline{J}_{12}=-F_{x'}^+\delta x-F_{y'}^+\delta y\big|^1+[\delta x_1,\delta y_1]_2,\]
\[F_{x'}^- =F_{x'}(x,y,x'_{-},y'_{-}),\quad F_{x'}^+=F_{x'}(x,y,x'_{+},y'_{+}),\ldots,\]
also wenn man addirt,
\[\Delta\overline{J}_{012}=(F_{x'}^- -F_{x'}^+)\delta x+(F_{y'}^- -F_{y'}^+)\delta y\big|^1+[\delta x_1,\delta y_1]_2.\]

Diese Grösse muss ein constantes Vorzeichen haben, wenn die Curve, welcher der Linienzug 012 angehört, ein Extremum des Integrals \(J\) ergeben soll. Ist daher der Eckpunkt 3 in der Nähe der Lage 1 frei verfügbar, die Grössen \(\delta x_1\), \(\delta y_1\) also von einander unabhängig, so müssen (§ 7) die Coëfficienten der linearen Glieder verschwinden, und man erhält den Satz von Erdmann \NFolio{K}{173}\[F_{x'}^- =F_{x'}^+, \quad F_{y'}^- =F_{y'}^+. \tag{1}\]
Wenn dagegen der Eckpunkt von vornherein an die Curve
\[h(x_1,y_1)=0 \tag{2}\]
gebunden ist, so dass die Gleichung
\[0=h_x(x_1,y_1)\delta x_1+h_y(x_1,y_1)\delta y_1+[\delta x_1,\delta y_1]_2\]
besteht, so kann \(\Delta\overline{J}_{012}\) nach § 7 nur dann ein unabänderliches Vorzeichen haben, wenn
\[\begin{vmatrix} F_{x'}^- -F_{x'}^+&F_{y'}^- -F_{y'}^+\\ h_x(x_1,y_1)&h_y(x_1,y_1) \end{vmatrix}=0,\]
d. h. wenn bei einer unendlich kleinen Verschiebung des Punktes 1 auf der Curve (2) die Gleichung
\[F_{x'}^-\delta x_1+F_{y'}^-\delta y_1=F_{x'}^+\delta x_1+F_{y'}^+\delta y_1 \tag{3}\]
gilt.

Bezeichnet man die Strecke 13 durch \(\delta s\), und nimmt an, dass \(t\) auf jeder der Extremalen 01 und 12 den Bogen bedeute, der immer in der Richtung von 0 über 1 nach 2 hin wachse, so kann man drei Winkel \(\sigma\), \(\theta_+\), \(\theta_-\) einführen, welche folgenden Gleichungen genügen
\[\delta x_1=\delta s\cos\sigma,\quad \delta y_1=\delta s\sin\sigma,\]
\[x'_{-}=\cos\theta_{-},\quad y'_{-}=\sin\theta_{-},\quad x'_{+}=\cos\theta_{+},\quad y'_{+}=\sin\theta_{+}.\]
Man definire ferner die Grössen \(u\), \(v\) durch die Gleichungen
\[\delta x_1=x'_{+}u+x'_{-}v, \quad \delta y_1=y'_{+}u+y'_{-}v; \tag{4}\]
dann ergiebt sich leicht
\[u=\frac{\delta s\sin(\sigma-\theta_{-})}{\sin(\theta_{+}-\theta_{-})}, \quad v=\frac{\delta s\sin(\sigma-\theta_{+})}{\sin(\theta_{-}-\theta_{+})}\]
und diese Grössen sind den Lothen proportional, welche vom Punkte 3 auf die Extremalen 01 und 12 gefällt werden können. Dabei ergeben die Gleichungen (4)
\[(F_{x'}^- -F_{x'}^+)\delta x_1+(F_{y'}^- -F_{y'}^+)\delta y_1\]
\[=u(x'_{+}F_{x'}^-+y'_{+}F_{y'}^- -F^+)-v(x'_{-}F_{x'}^+ + y'_{-}F_{y'}^+ -F^-)\]
\[=u\mathscr{E}(x_1,y_1,x'_{-},y'_{-},x'_{+},y'_{+}) -v\mathscr{E}(x_1,y_1,x'_{+},y'_{+},x'_{-},y'_{-}),\]
und dieser Ausdruck muss nach dem Obigen bei jeder erlaubten Verschiebung des Eckpunktes verschwinden.

\NFolio{K}{174}\textbf{Erstes Beispiel.} Das Princip der \Example{53}kleinsten Action in der Euler-Jacobi'schen Form bei der Centralbewegung eines freien Punktes in der Ebene. Die Abstossung sei z. B. der Entfernung proportional; setzt man
\[r=\sqrt{x^2+y^2},\]
so ist das Potential \(cr\)\Sic{K-36} und das bezeichnete Princip sagt aus, dass die Bahncurven das Integral
\[\int \sqrt{cr+h}\,\sqrt{dx^2+dy^2}\]
zum Minimum machen, wobei \(h\) die Constante der lebendigen Kraft bedeutet. Nimmt man speciell \(h=0\) an, so sind unter den hierdurch definirten Bahncurven die vom Kraftcentrum ausgehenden Radien enthalten, längs deren der bewegte Punkt sich dem Centrum asymptotisch annähern kann, und man hat zu setzen
\[F=\sqrt{x^2+y^2}\,\sqrt{x'^2+y'^2}.\]
Die Gleichungen (1) ergeben, wenn \(r\) von Null verschieden ist, das Resultat
\[\frac{x'_{-}}{\sqrt{x_{-}'{}^2+y_{-}'{}^2}} = \frac{x'_{+}}{\sqrt{x_{+}'{}^2+y_{+}'{}^2}}, \quad \frac{y'_{-}}{\sqrt{x_{-}'{}^2+y_{-}'{}^2}} = \frac{y'_{+}}{\sqrt{x_{+}'{}^2+y_{+}'{}^2}},\]
d. h. die Richtungen \(+\), \(-\) fallen zusammen. Eine Ecke kann also nur im Kraftcentrum (\(r=0\)) auftreten. Für irgend zwei von ihm ausgehende Radien sind die Gleichungen (1) erfüllt. Da nun die Radien die einzigen Bahncurven sind, welche bei der Voraussetzung \(h=0\) durch das Kraftcentrum gehen, so kann eine gebrochene Linie nur dann ein Extremum liefern, wenn sie aus zwei im Centrum zusammenstossenden geraden Stücken besteht.

Aehnliche Betrachtungen kann man anstellen, wenn die Kraft einer beliebigen Potenz der Entfernung proportional ist; man hat dann das Integral
\[\int (x^2+y^2)^n\sqrt{dx^2+dy^2}\]
zu einem Minimum zu machen.

\textbf{Zweites Beispiel. Aufgabe VII (§ 11).} Die kürzeste Linie auf der Fläche, deren Bogenelement durch die Formel
\[ds^2=Edx^2+2Fdxdy+Gdy^2\]
\NFolio{K}{175}gegeben wird, kann nirgends eine frei verfügbare Ecke aufweisen, so lange \(EG-F^2\) von Null verschieden ist. Denn die Gleichungen (1) würden erfordern
\[E\left(\frac{dx}{ds}\right)_{-}+F\left(\frac{dy}{ds}\right)_{-} =E\left(\frac{dx}{ds}\right)_{+}+F\left(\frac{dy}{ds}\right)_{+},\]
\[F\left(\frac{dx}{ds}\right)_{-}+G\left(\frac{dy}{ds}\right)_{-} =F\left(\frac{dx}{ds}\right)_{+}+G\left(\frac{dy}{ds}\right)_{+},\]
woraus bei der angegebenen Voraussetzung folgen würde
\[\left(\frac{dx}{ds}\right)_{-}-\left(\frac{dx}{ds}\right)_{+} = \left(\frac{dy}{ds}\right)_{-}-\left(\frac{dy}{ds}\right)_{+}=0.\]
Wohl aber kann eine Ecke auftreten, wenn verlangt wird, die Punkte 0 und 2 durch die kürzeste Linie zu verbinden, welche mit einer gegebenen Curve einen nicht vorgeschriebenen Punkt 1 gemein hat. Bezeichnet \(D\) den Zuwachs beim Fortgang längs dieser Curve, \(Ds\) das Bogenelement derselben, so muss die Grösse
\[\left\{E\left(\frac{dx}{ds}\right)_{-}+F\left(\frac{dy}{ds}\right)_{-}\right\}Dx + \left\{F\left(\frac{dx}{ds}\right)_{-}+G\left(\frac{dy}{ds}\right)_{-}\right\}Dy\]
der Gleichung (3) zufolge ihren Werth behalten, wenn man das Suffix \(-\) durch \(+\) ersetzt. Sind \(ds_+\), \(ds_-\)\Sic{K-92} die Elemente der geodätischen Curven 01, 12, so ist jene Grösse \(Ds\cos(Ds,ds_-)\); man erhält somit als Bedingung des Extremums
\[\cos(Ds,ds_-)=\cos(Ds,ds_+).\]
Die durch die Vorzeichen \(+\), \(-\) bezeichneten Richtungen der geodätischen Linien liegen also symmetrisch zur Richtung der gegebenen Curve, die beiden Bögen 01, 12 also auf derselben Seite dieser Curve und bilden gleiche spitze Winkel mit ihr.

\Sect{44}

In der Argumentation des § 8 ist es wesentlich, dass der Grösse \(\varepsilon\) positive und negative Werthe beigelegt werden, die gesuchte Curve also mit variirten Curven verglichen wird, welche sowohl nach der einen wie nach der anderen Seite hin von ihr abweichen. Dies ist ausgeschlossen, wenn, wie wir jetzt annehmen wollen, die verglichenen Curven auf ein bestimmtes, durch \Example{60}Schranken umgrenztes Gebiet \(\mathfrak{G}\) beschränkt werden, und die untersuchte Curve theilweise mit einer Schranke zusammenfällt; dann gilt die citirte Argumentation nicht mehr, und die \NFolio{K}{176}gesuchte Curve braucht nicht überall der Differentialgleichung der Extremalen zu genügen. Es muss daher besonders untersucht werden, wann eine Linie, die zum Theil aus Extremalenbögen besteht, zum Theil mit Schranken zusammenfällt, das Integral \(J\) zu einem Extremum machen kann. Dass die mit der Schranke nicht zusammenfallenden Theile Bögen von Extremalen sein müssen, folgt offenbar aus der Erwägung, welche in § 43 zeigte, dass die gesuchte Curve zwischen den Ecken aus Bögen von Extremalen besteht.

\FigLine{\Fig{22}}

Eine Extremale treffe (Fig. 22) die Schranke im Punkte 1; auf ersterer sei der Punkt 0 so wenig von 1 entfernt, dass der Bogen 01 mit einem Felde umgeben werden kann, dessen Extremalen durch den Punkt 0 gehen. Diesem Felde gehören auch die in der Nachbarschaft des Punktes 1 liegenden Theile der Schranke an, etwa bis zum Punkte 2 hin, und die gebrochene Linie 012 sei ein Theil der combinirten Curve, welche auf das Eintreten des Extremums hin untersucht werden soll. Dann kann für den dem Felde angehörigen Bogen der Schranke alles benutzt werden, was in § 20 für die Curve \(\mathfrak{L}\) bewiesen wurde; sind \(x\) und \(y\) längs der Schranke Functionen \(\varphi(\tau)\) im Sinne des § 17, wächst \(\tau\) in der Richtung 12, und passirt der Punkt 3 längs der Schranke laufend die Lage 1, so hat man
\[\frac{d(\overline{J}_{03}+J_{32})}{d\tau} =\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\bigg|^3,\]
wobei sich die Grössen \(x'\), \(y'\) auf die in der Richtung von 0 nach 1 hin durchlaufene Extremale 01 beziehen. Wenn daher diese Grösse \(\mathscr{E}\) von Null verschieden ist, kann die Summe \(\overline{J}_{03}+J_{32}\) bei beliebig kleiner Entfernung der Punkte 1 und 3 sowohl grösser wie kleiner werden, als \(\overline{J}_{01}+J_{12}\), und letztere Grösse bildet sicher kein Extremum des Integrals \(J\). Soll dieses durch den Linienzug 012 geliefert werden, so muss also die Gleichung
\[\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\bigg|^1=0\]
bestehen, d. h. entweder müssen Extremale und Schranke sich berühren, und zwar so, dass die Fortgangsrichtung 012 im \NFolio{K}{177}Punkte 1 sich stetig ändert, oder die Grösse \(\mathscr{E}\) muss in ausserordentlicher Weise verschwinden.

Eine weitere nothwendige Bedingung des Extremums erhält man, wenn man ein der gesuchten Curve angehöriges Stück 34 der Schranke variirt, und zwar so, dass die Endpunkte festgehalten werden und die Variationen der Coordinaten dieselben Eigenschaften haben wie in § 2. Setzt man dann
\[\frac{F_x-F'_{x'}}{y'}=-\frac{F_y-F'_{y'}}{x'}=M,\]
so ergiebt sich
\[\delta J=\int M(y'\delta x-x'\delta y)\,dt,\]
\[\Delta J=\delta J+\int[\delta x,\delta y,\delta x',\delta y']_2\,dt.\]
Dabei muss jeder Punkt \((x+\delta x,y+\delta y)\) dem Gebiet \(\mathfrak{G}\) angehören, an welches die gesuchte Curve gebunden ist. Bezeichnet man durch \(n\) die nach dem Inneren von \(\mathfrak{G}\) weisende Normale der Schranke, durch \(\varepsilon\) eine positive Constante, so werden die ausgesprochenen Forderungen erfüllt durch die Annahme
\[\delta x=\varepsilon\cos(nx)(t-t_3)^3(t_4-t)^3,\]
\[\delta y=\varepsilon\cos(ny)(t-t_3)^3(t_4-t)^3,\]
und man erhält
\[\delta J=\varepsilon\int_3^4 [y'\cos(nx)-x'\cos(ny)]M(t-t_3)^3(t_4-t)^3\,dt,\]
\[\Delta J=\delta J+[\varepsilon]_2.\]
Soll daher \(\Delta J\) ein festes Vorzeichen besitzen, so muss dasselbe von dem Integral \(\delta J:\varepsilon\) gelten, wenn es nicht verschwindet; da nun die Punkte 3 und 4 einander beliebig genähert werden können, so muss die Grösse
\[[y'\cos(nx)-x'\cos(ny)]M,\]
wenn sie nicht verschwindet, das von \(\Delta J\) verlangte Vorzeichen haben, d. h. im Falle des Maximums negativ, des Minimums positiv sein. Nun ist die Determinante
\[\begin{vmatrix} \cos(nx)&\cos(ny)\\ dx&dy \end{vmatrix}\]
positiv oder negativ, je nachdem die Richtung \(n\) zu der des Elements \((dx,dy)\), d. h. zur Integrationsrichtung ebenso oder \NFolio{K}{178}entgegengesetzt liegt wie die \(+x\)-Axe zur \(+y\)-Axe oder, was dasselbe bedeutet, je nachdem das Gebiet \(\mathfrak{G}\) im negativen oder positiven Sinne bei der Integration umlaufen wird. Im ersten Falle folgt also, wenn ein Maximum eintreten soll,
\[M\leqq 0,\]
wenn ein Minimum gesucht wird,
\[M\geqq 0;\]
im zweiten Falle vertauschen diese Ungleichungen ihre Bedeutung.

\textbf{Erstes Beispiel.} Zwischen zwei Punkten der Ebene die kürzeste Linie zu ziehen, welche die Schranken eines gegebenen Gebietes \(\mathfrak{G}\) nicht überschreitet.

Die Aufgabe bietet nur dann Interesse, wenn die gerade Verbindung der beiden Punkte die Schranke schneidet, dann ist sie nicht mehr die gesuchte kürzeste Verbindung, und man muss Combinationen aus geraden Strecken und Theilen der Schranke in Betracht ziehen. Da nun
\[F=\sqrt{x'^2+y'^2},\quad M=\frac{1}{x'}\frac{d}{dt}\left(\frac{y'}{\sqrt{x'^2+y'^2}}\right),\]
so kann \(\mathscr{E}\) nicht in ausserordentlicher Weise verschwinden, die geraden Strecken müssen also die Schranke berühren, wo sie mit ihr zusammenstossen. Bezeichnet man ferner durch \(ds\) ein Element der Schranke in der Richtung der Integration, so hat man
\[M=\frac{1}{x'}\frac{d\cos(ds,y)}{dt}.\]
Ist daher \(x'>0\), die Orientirung der Coordinatenaxen wie gewöhnlich, und tritt der erste der obigen Fälle ein, d. h. liegt das Gebiet \(\mathfrak{G}\) zur Rechten einer in der Richtung \(ds\) fortschreitenden Person, so muss \(\cos(ds,y)\) zunehmen, damit ein Minimum möglich sei, d. h. der Winkel \((ds,y)\) nimmt ab, \(ds\) dreht sich im positiven Sinne nach links hin, und nach derselben Seite hin liegt die concave Seite der Schranke; diese muss also nach dem Inneren des umschränkten Gebietes hin convex sein, soweit sie einen Theil einer kürzesten Verbindung bildet. Dasselbe ergiebt sich bei den anderen möglichen Orientirungen der Figur.

Ebenso findet man leicht für eine Fläche, deren Linienelement in isometrischen Coordinaten dargestellt ist, mittelst des in § 34 benutzten Ausdrucks der geodätischen Krümmung, dass \NFolio{K}{179}eine Schranke, wo sie einer kürzesten Verbindung angehört, ihre geodätisch-convexe Seite dem Inneren des umschränkten Gebietes zuwenden muss, d. h. die Projection des Krümmungsradius der Schranke auf die Tangentialebene der Fläche weist nach der Aussenseite des Gebietes.

\textbf{Zweites Beispiel.} Bei der Aufgabe II (§ 9) ist es offenbar sachgemäss, die verlangte Curve nur im Gebiete \(y\geqq 0\) zu suchen, und die Rotationsaxe \(y=0\) als Schranke anzusehen; letztere wird im Allgemeinen von den Extremalen nicht geschnitten. Da man aber setzt
\[F=y\sqrt{x'^2+y'^2},\]
so werden die Gleichungen der Extremalen
\[F_{x'}=\frac{d}{dt}\frac{yx'}{\sqrt{x'^2+y'^2}}\text{\Sic{K-37}}=0, \quad F_y-F'_{y'}=\sqrt{x'^2+y'^2}-\frac{d}{dt}\left(\frac{yy'}{\sqrt{x'^2+y'^2}}\right)=0\]
durch die Annahme
\[x'=0\]
erfüllt, so dass auch die Geraden \(x=\mathrm{const.}\) als Extremalen anzusehen sind. Auf der \(y\)-Axe\Sic{K-38} verschwindet die Grösse \(\mathscr{E}\) bei beliebiger Richtung der sie bestimmenden Bogenelemente, also in ausserordentlicher Weise, da sie den Factor \(y\) hat; ferner gilt für \(y=0\), \(x'>0\) die Gleichung
\[M=-\frac{1}{x'}(F_y-F'_{y'})=-1. \tag{5}\]
Integrirt man nun längs der \(x\)-Axe in der Richtung wachsender \(x\), so wird das Gebiet \(\mathfrak{G}\) im positiven Sinne umkreist, und der zweite der unterschiedenen Fälle tritt ein; die auf \(M\) bezügliche Bedingung des Minimums ist also erfüllt. Man kann daher als \Example{10}discontinuirliche Lösung der Aufgabe die gebrochene Linie betrachten, welche aus einem Stück der Rotationsaxe und zwei in seinen Endpunkten errichteten positiven Ordinaten von beliebiger Länge besteht, d. h. für diesen Linienzug sind die betrachteten nothwendigen Bedingungen des Minimums erfüllt.
\FigLine{\Fig{23}}
Zwei Punkte der Halbebene \(y>0\) können immer durch eine gebrochene Linie von der angegebenen Beschaffenheit verbunden \NFolio{K}{180}werden, keineswegs aber immer durch einen Bogen einer Extremale; daraus ist ersichtlich, dass die Lösung der Extremumsaufgabe durch die Einführung der gebrochenen Linie gefördert wird.

Führt man als Schranke eine Gerade \(y=c^2\) ein (Fig. 23, S. 179), und ist \(y-c^2\) für die gegebenen Punkte positiv, so gilt für die in der Richtung wachsender \(x\) durchlaufene Schranke die Gleichung (5), während die Grösse \(\mathscr{E}\) nur in ordentlicher Weise verschwinden kann. Die gesuchte Linie muss sich also jetzt zusammensetzen aus Stücken der Geraden \(y=c^2\) und sie berührenden Bögen von Kettenlinien, welche nicht in die Geraden \(x=\mathrm{const.}\) degenerirt sind.

\Sect{45}

Es sei, wie im vierten Abschnitt, das Integral
\[J=\int Fdt\]
bei vorgeschriebenem Werth des Integrals
\[K=\int Gdt\]
zu einem Extremum zu machen. Längs einer durch den Punkt 1 gehenden Extremale \(\mathfrak{C}\) sei in der Umgebung desselben \(y\) als reguläre Function von \(x\) darstellbar und die Grösse
\[F_{y'y'}+\lambda G_{y'y'}=x'^2H_1\]
von Null verschieden; dann ist nach § 27 die Gesammtheit aller Extremalen in der Umgebung des Punktes 1 und der Curve \(\mathfrak{C}\) in der Form
\[y=\Phi(x,a,b,\lambda)\]
darstellbar und die Function \(\Phi\) ist in der Umgebung des durch die Curve \(\mathfrak{C}\) definirten Werthsystemes \((x_1,a^0,b^0,\lambda^0)\) regulär. Speciell betrachten wir alle Extremalen, welche durch 1 und noch einen der Curve \(\mathfrak{C}\) angehörigen Punkt 0 gehen, so dass die Gleichungen
\[y_1=\Phi(x_1,a,b,\lambda),\quad y_0=\Phi(x_0,a,b,\lambda) \tag{6}\]
die Grössen \(a\) und \(b\) als Functionen von \(\lambda\) definiren, sobald die Determinante
\[\Psi(x_0,x_1,a^0,b^0,\lambda^0)= \begin{vmatrix} \Phi_a(x_1,a^0,b^0,\lambda^0)&\Phi_b(x_1,a^0,b^0,\lambda^0)\\ \Phi_a(x_0,a^0,b^0,\lambda^0)&\Phi_b(x_0,a^0,b^0,\lambda^0) \end{vmatrix}\]
\NFolio{K}{181}von Null verschieden ist. Da man nun offenbar setzen kann
\[\Phi(x,a,b,\lambda)=y_1+a+b(x-x_1)+[x-x_1]_2,\]
so folgt
\[\Phi_a(x,a,b,\lambda)=1+[x-x_1]_2, \quad \Phi_b(x,a,b,\lambda)=x-x_1+[x-x_1]_2;\]
jene Determinante erhält also die Form
\[\begin{vmatrix} 1&0\\ 1+[x_0-x_1]_2&x_0-x_1+[x_0-x_1]_2 \end{vmatrix},\]
und ist von Null verschieden, sobald die Grösse \(|x_1-x_0|\) hinreichend klein ist. Alsdann geben die Gleichungen (6)
\[0=\Phi_a(x_1,a,b,\lambda)\frac{da}{d\lambda} +\Phi_b(x_1,a,b,\lambda)\frac{db}{d\lambda} +\Phi_\lambda(x_1,a,b,\lambda),\]
\[0=\Phi_a(x_0,a,b,\lambda)\frac{da}{d\lambda} +\Phi_b(x_0,a,b,\lambda)\frac{db}{d\lambda} +\Phi_\lambda(x_0,a,b,\lambda),\]
ausserdem hat man offenbar \(\overline{K}_{01}\) als eine Function von \(\lambda\) anzusehen, für welche die Gleichung
\[\frac{d\overline{K}_{01}}{d\lambda} =\frac{\partial\overline{K}_{01}}{\partial a}\frac{da}{db}\text{\Sic{K-39}} +\frac{\partial\overline{K}_{01}}{\partial b}\frac{db}{d\lambda} +\frac{\partial\overline{K}_{01}}{\partial\lambda}\]
besteht, wenn die partiellen Ableitungen in der Voraussetzung gebildet sind, dass \(x_0\) und \(x_1\), nicht aber \(y_0\) und \(y_1\) festgehalten werden. Hieraus folgt
\[0=\begin{vmatrix} \Phi_a(x_0,a,b,\lambda)&\Phi_b(x_0,a,b,\lambda)&\Phi_\lambda(x_0,a,b,\lambda)\\[6pt] \Phi_a(x_1,a,b,\lambda)&\Phi_b(x_1,a,b,\lambda)&\Phi_\lambda(x_1,a,b,\lambda)\\[6pt] \dfrac{\partial\overline{K}_{01}}{\partial a}&\dfrac{\partial\overline{K}_{01}}{\partial b}&\dfrac{\partial\overline{K}_{01}}{\partial\lambda}-\dfrac{d\overline{K}_{01}}{d\lambda} \end{vmatrix}\]
oder
\[\Delta(x_0,x_1)=\frac{d\overline{K}_{01}}{d\lambda}\cdot\Psi(x_0,x_1,a,b,\lambda).\]

Die linke Seite dieser Gleichung ist nach § 42 von Null verschieden, sobald der Abstand der Punkte 0 und 1 hinreichend klein geworden ist, und
\[a=a^0,\quad b=b^0,\quad \lambda=\lambda^0 \tag{7}\]
gesetzt wird; dann ist die Grösse \(\Psi\) endlich, und es folgt
\[0\gtrless \frac{d\overline{K}_{01}}{d\lambda}\bigg|^{a=a^0,\,b=b^0,\,\lambda=\lambda^0}. \tag{8}\]
Nun ist offenbar \NFolio{K}{182}\[\begin{aligned} \frac{d\overline{K}_{01}}{d\lambda} &=\frac{d}{d\lambda}\int_{x_0}^{x_1}g(x,y,p)\,dx \\ &=\int_{x_0}^{x_1}\left\{g_y\left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\right.\\ &\left.+g_p\frac{d}{dx}\left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\right\}\,dx \\ &=g_p\left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\bigg|_{x_0}^{x_1}\\ &+\int_{x_0}^{x_1}\left(g_y-\frac{dg_p}{dx}\right) \left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\,dx \\ &=\int_{x_0}^{x_1}\left(g_y-\frac{dg_p}{dx}\right) \left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\,dx. \end{aligned}\]
und ebenso
\[\frac{d\overline{J}_{01}}{d\lambda} =\int_{x_0}^{x_1}\left(f_y-\frac{df_p}{dx}\right) \left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\,dx;\]
da ferner für jede Extremale eine Gleichung
\[f_y-\frac{df_p}{dx}+\lambda\left(g_y-\frac{dg_p}{dx}\right)=0\]
besteht, so ergiebt sich
\[-\frac{d\overline{J}_{01}}{d\lambda}=\lambda\frac{d\overline{K}_{01}}{d\lambda}, \tag{9}\]
und da wir \(\lambda\) als von Null verschieden voraussetzen, ist auch die linke Seite dieser Gleichung von Null verschieden bei der Annahme (7). Dabei gelten offenbar die Entwickelungen
\[\overline{J}_{01}(\lambda)=\overline{J}_{01}(\lambda^0)+(\lambda-\lambda^0)\left(\frac{d\overline{J}_{01}}{d\lambda}\right)_{\lambda=\lambda^0}+[\lambda-\lambda^0]_2,\]
\[\overline{K}_{01}(\lambda)=\overline{K}_{01}(\lambda^0)+(\lambda-\lambda^0)\left(\frac{d\overline{K}_{01}}{d\lambda}\right)_{\lambda=\lambda^0}+[\lambda-\lambda^0]_2.\]

Diese ganze Betrachtung werde für eine zweite Extremale \(\mathfrak{C}_1\), auf welcher die Punkte 2 und 3 liegen, wiederholt; den zu dieser gehörigen Werth von \(\lambda\) bezeichnen wir durch \(\lambda_+^0\), setzen der Symmetrie halber in den bisherigen Formeln \(\lambda_-\) für \(\lambda\), und bezeichnen überhaupt durch die angehefteten Zeichen \(-\), \(+\), dass sich eine Grösse auf die Curve \(\mathfrak{C}\) oder \(\mathfrak{C}_1\) beziehen soll; man erhält dann die Gleichungen \NFolio{K}{183}\[\overline{J}_{23}(\lambda_+)=\overline{J}_{23}(\lambda_+^0)+ (\lambda_+-\lambda_+^0)\left(\frac{d\overline{J}_{23}}{d\lambda_+}\right)_{\lambda_+=\lambda_+^0} +[\lambda_+-\lambda_+^0]_2,\]
\[\overline{K}_{23}(\lambda_+)=\overline{K}_{23}(\lambda_+^0)+ (\lambda_+-\lambda_+^0)\left(\frac{d\overline{K}_{23}}{d\lambda_+}\right)_{\lambda_+=\lambda_+^0} +[\lambda_+-\lambda_+^0]_2.\]

Jetzt werde angenommen, die Curven \(\mathfrak{C}\) und \(\mathfrak{C}_1\) seien Theile eines irgendwie zusammengesetzten Linienzuges, welcher, ohne die Stetigkeitseigenschaften der in § 2 betrachteten Curve \(\mathfrak{B}\) zu haben, das Integral \(J\) bei vorgeschriebenem Werth von \(K\) zum Extremum macht. Dann variire man so, dass man die Bögen 23 und 01 der Curven \(\mathfrak{C}_1\) und \(\mathfrak{C}\) durch andere Extremalenbögen mit denselben Endpunkten ersetzt, für welche die bisherigen Bezeichnungen gelten mögen. Da das Integral \(K\) längs der variirten Linie denselben Werth haben soll, wie längs der ursprünglichen, so hat man
\[\overline{K}_{01}(\lambda_-)+\overline{K}_{23}(\lambda_+) =\overline{K}_{01}(\lambda_-^0)+\overline{K}_{23}(\lambda_+^0),\]
die Grössen \(\lambda_-\), \(\lambda_+\) sind daher durch folgende Relation verbunden:
\[0=(\lambda_- -\lambda_-^0)\left(\frac{d\overline{K}_{01}}{d\lambda_-}\right)_{\lambda_- =\lambda_-^0} +(\lambda_+ -\lambda_+^0)\left(\frac{d\overline{K}_{23}}{d\lambda_+}\right)_{\lambda_+ =\lambda_+^0} +[\lambda_- -\lambda_-^0,\lambda_+ -\lambda_+^0]_2.\]
Das Extremum erfordert, dass die Grösse
\[\overline{J}_{01}(\lambda_-)+\overline{J}_{23}(\lambda_+)-\overline{J}_{01}(\lambda_-^0)-\overline{J}_{23}(\lambda_+^0)\]
ein festes Vorzeichen habe. Da dieselbe in der Form
\[(\lambda_- -\lambda_-^0)\left(\frac{d\overline{J}_{01}}{d\lambda_-}\right)_{\lambda_- =\lambda_-^0} +(\lambda_+ -\lambda_+^0)\left(\frac{d\overline{J}_{23}}{d\lambda_+}\right)_{\lambda_+ =\lambda_+^0}\]
\[+[\lambda_+ -\lambda_+^0,\lambda_- -\lambda_-^0]_2\]
dargestellt werden kann, so ergiebt der allgemeine Satz des § 7, dass
\[0= \begin{vmatrix} \dfrac{d\overline{J}_{01}}{d\lambda_-}&\dfrac{d\overline{J}_{23}}{d\lambda_+}\\[6pt] \dfrac{d\overline{K}_{01}}{d\lambda_-}&\dfrac{d\overline{K}_{23}}{d\lambda_+} \end{vmatrix}\]
für \(\lambda_- =\lambda_-^0\), \(\lambda_+ =\lambda_+^0\). Hieraus folgt nach den Relationen (8), (9) und den analogen auf die Curve 23 bezüglichen
\[0=\frac{d\overline{K}_{01}}{d\lambda_-}\frac{d\overline{K}_{23}}{d\lambda_+} \begin{vmatrix} \lambda_-^0&\lambda_+^0\\ 1&1 \end{vmatrix}, \quad \lambda_-^0=\lambda_+^0.\]
\NFolio{K}{184}Diese Gleichung drückt den einfachsten Fall des von Mayer aufgestellten Gesetzes von der Erhaltung der isoperimetrischen Constante aus, welche nach dem erhaltenen Resultat für \(\mathfrak{C}\) und \(\mathfrak{C}_1\) denselben Werth hat.

\textbf{Beispiel.} Zwischen den Punkten 0 und 2 eine Linie gegebener Länge zu ziehen, welche durch den gegebenen Punkt 1 geht und mit der geraden Strecke 02 eine grösstmögliche Fläche umschliesst.

Hat die gesuchte Curve zwischen 0 und 1, sowie zwischen 1 und 2 keine Unstetigkeit, so müssen die Bögen 01 und 12 Extremalen, also Kreise sein, auf Grund der Erwägungen, die in § 43 das entsprechende Resultat ergaben. Nach dem erhaltenen Satz besteht die gesuchte Linie nothwendig aus zwei Kreisbögen 01, 12 von gleichem Radius. Lässt man diesen variiren, so sieht man leicht, dass die Gesammtlänge der beiden Bögen innerhalb gewisser Grenzen jeden Werth annehmen kann.

\Sect{46}

Die Extremalen \(\mathfrak{C}\) und \(\mathfrak{C}_1\) mögen jetzt den Punkt 1 gemein haben; die Punkte 0 und 2 seien so nahe bei dem Punkte 1 angenommen, dass die durch ersteren gehenden Extremalen jeden Theil des Bogens 01, die durch letzteren gehenden jeden Theil des Bogens 12 als Feld umgeben; das ist nach § 41 möglich, wenn \(H_1\) längs der Bögen 01 und 12 nicht verschwindet (Fig. 21, S. 172). Stellt man die beiden Felder durch die Gleichungssysteme
\[x=\xi_-(t_-,a_-,b_-),\quad y=\eta_-(t_-,a_-,b_-),\]
\[x=\xi_+(t_+,a_+,b_+),\quad y=\eta_+(t_+,a_+,b_+)\]
dar, so kann jeder von 1 hinreichend wenig verschiedene Punkt 3 mit 0 und 2 durch Extremalen der Felder verbunden werden. Sieht man den Punkt 3 als in der Nähe der Lage 1 veränderlich an, so erhält man (§ 35)
\[\frac{\partial\overline K_{03}}{\partial t_-}=G_-\bigg|^3, \quad \frac{\partial\overline K_{03}}{\partial a_-} =\int_0^3\bigl[\xi_a(G_x-G_{x'}')+\eta_a(G_y-G_{y'}')\bigr]_-\,dt_- +\bigl(\xi_aG_{x'}+\eta_aG_{y'}\bigr)_-\bigg|^3 \tag{10}\]
nebst einer analogen Formel, in welcher \(a\) durch \(b\) ersetzt ist; wenn daher dem Uebergang vom Punkte 1 zu 3 und vom Bogen 01 zu 03 die Incremente \(\delta t_-\), \(\delta a_-\), \(\delta b_-\) entsprechen, so ist \NFolio{K}{185}\[\overline K_{03}-\overline K_{01}=\Delta\overline K_{01} =G_{x'}^-\delta x+G_{y'}^-\delta y\bigg|^1 +A_-\delta a_-+B_-\delta b_-+[\delta t_-,\delta a_-,\delta b_-]_2,\]
wobei gesetzt ist
\[\delta x=(\xi_a\delta a+\xi_b\delta b+\xi_t\delta t)_-, \quad \delta y=(\eta_a\delta a+\eta_b\delta b+\eta_t\delta t)_-, \tag{11}\]
\[A_- =\int_0^1\bigl[\xi_a(G_x-G_{x'}')+\eta_a(G_y-G_{y'}')\bigr]_-\,dt_-\]
und \(B_-\) aus \(A_-\) entsteht, indem man \(a\) durch \(b\) ersetzt. Analog ergiebt sich
\[\Delta\overline K_{12} =-G_{x'}^+\delta x-G_{y'}^+\delta y\bigg|^1 +A_+\delta a_+ +B_+\delta b_+ +[\delta t_+,\delta a_+,\delta b_+]_2,\]
wobei die Grössen \(\delta t_+\), \(\delta a_+\), \(\delta b_+\), \(A_+\), \(\ldots\) für die Extremale 12 die analoge Bedeutung haben wie \(\delta t_-\), \(\ldots\) für 01, so dass
\[\delta x=(\xi_a\delta a+\xi_b\delta b+\xi_t\delta t)_+, \quad \delta y=(\eta_a\delta a+\eta_b\delta b+\eta_t\delta t)_+. \tag{12}\]

Soll nun \(J\) bei gegebenem Werthe von \(K\) ein Extremum werden, so ist die aus den Extremalenbögen 03, 32 bestehende gebrochene Linie eine erlaubte Variation der gebrochenen Linie, 012, sobald man die acht Grössen \(\delta x\), \(\delta y\), \(\delta a_\pm\), \(db_\pm\)\Sic{K-40}, \(\delta t_\pm\) so bestimmt, dass die Gleichung
\[\Delta\overline K_{01}+\Delta\overline K_{12}=0\]
besteht, oder
\[\begin{aligned} 0={}&(G_{x'}^- -G_{x'}^+)\delta x+(G_{y'}^- -G_{y'}^+)\delta y\bigg|^1 \\ &+A_-\delta a_-+B_-\delta b_-+A_+\delta a_+ +B_+\delta b_+ \\ &+[\delta a_+,\delta b_+,\delta t_+,\delta a_-,\delta b_-,\delta t_-]_2. \end{aligned} \tag{13}\]
Diese Gleichung in Verbindung mit den unter (11) und (12) angeführten kann dazu dienen, fünf der acht Grössen \(\delta\) durch die drei übrigen auszudrücken. Nimmt man für letztere z. B. \(\delta x\), \(\delta y\), \(\delta a_+\), so ist die Determinante der in den Grössen \(\delta t_-\), \(\delta a_-\), \(\delta b_-\), \(\delta t_+\), \(\delta b_+\) linearen Glieder auf den rechten Seiten der bezeichneten fünf Gleichungen \NFolio{K}{186}\[\begin{vmatrix} 0&A_-&B_-&0&B_+\\ \xi_t^-&\xi_a^-&\xi_b^-&0&0\\ \eta_t^-&\eta_a^-&\eta_b^-&0&0\\ 0&0&0&\xi_t^+&\xi_b^+\\ 0&0&0&\eta_t^+&\eta_b^+ \end{vmatrix} = \begin{vmatrix} 0&A_-&B_-\\ \xi_t^-&\xi_a^-&\xi_b^-\\ \eta_t^-&\eta_a^-&\eta_b^- \end{vmatrix} \left[\frac{\partial(\xi,\eta)}{\partial(t,b)}\right]_+ . \tag{14}\]
Addirt man in der ersten Determinante rechts die zweite und dritte Horizontalreihe, mit \(G_{x'}^-\) und \(G_{y'}^-\) multiplicirt, zur ersten, und bedenkt, dass die Ableitungen von \(\xi\) und \(\eta\) sich wie in den Gleichungen (11) auf den Punkt 1 beziehen, so zeigen die Gleichungen (10), dass die Determinante den Werth
\[\frac{\partial(\overline K_{01},\xi_-,\eta_-)}{\partial(t_-,a_-,b_-)}\]
hat, d. h. der auf das Feld des Bogens 01 bezüglichen Grösse \(\Delta_-\) gleich, also von Null verschieden ist. Da ferner auch der Bogen 12 mit einem Felde umgeben ist, für welches die Grösse
\[\frac{\partial(\xi_+,\eta_+,\overline K_{21})}{\partial(t_+,a_+,b_+)}\]
nicht verschwindet, so sind nach § 35 die Grössen
\[\left[\frac{\partial(\xi,\eta)}{\partial(t,a)}\right]_+, \quad \left[\frac{\partial(\xi,\eta)}{\partial(t,b)}\right]_+\]
nicht beide gleich Null; entweder also ist auch der zweite Factor auf der rechten Seite der Gleichung (14) von Null verschieden, oder man erreicht dies, indem man \(a_+\) und \(b_+\) vertauscht. Man kann also stets fünf der Grössen \(\delta\) durch die drei übrigen, unter welchen \(\delta x\) und \(\delta y\) vorkommen, als Potenzreihen dieser drei Argumente ausdrücken.

Ersetzt man nun in den Ausdrücken \(A\), \(B\) das Functionszeichen \(G\) durch \(F\), so erhalte man \(\mathfrak A\), \(\mathfrak B\); die Gleichung der Extremalen liefert dann
\[\lambda_-A_-+\mathfrak A_-= \lambda_-B_-+\mathfrak B_-= \lambda_+A_+ +\mathfrak A_+= \lambda_+B_+ +\mathfrak B_+=0, \tag{15}\]
und nach dem vorigen Paragraphen hat man für \(\mathfrak C\) und \(\mathfrak C_1\)
\[\lambda_+=\lambda_-=\lambda.\]
Dem in der Gleichung (13) entwickelten Ausdruck \(\Delta\overline K_{01}+\Delta\overline K_{12}\) analog erhält man ferner \NFolio{K}{187}\[\begin{aligned} \Delta\overline J_{01}+\Delta\overline J_{12} ={}&(F_{x'}^- -F_{x'}^+)\delta x+(F_{y'}^- -F_{y'}^+)\delta y\bigg|^1\\ &+\mathfrak A_-\delta a_-+\mathfrak B_-\delta b_-+\mathfrak A_+\delta a_+ +\mathfrak B_+\delta b_+ \\ &+[\delta a_\pm,\delta b_\pm,\delta t_\pm]_2; \end{aligned}\]
multiplicirt man daher die Gleichung (13) mit \(\lambda\) und addirt sie zu der letzten, so ergiebt sich, da \(H=F+\lambda G\), nach (15)
\[\Delta\overline J_{01}+\Delta\overline J_{12} =(H_{x'}^- -H_{x'}^+)\delta x+(H_{y'}^- -H_{y'}^+)\delta y\bigg|^1 +[\delta a_\pm,\delta b_\pm,\delta t_\pm]_2.\]
Diese Grösse muss, wenn das verlangte Extremum vorliegt, bei den Bedingungen (11), (12), (13) ein festes Vorzeichen haben; da hier nur die Grössen \(\delta x\), \(\delta y\) in den linearen Gliedern vorkommen, ergiebt sich nach § 7 für den Punkt 1
\[(H_{x'}^- -H_{x'}^+)\delta x+(H_{y'}^- -H_{y'}^+)\delta y=0. \tag{16}\]
Je nachdem also der Punkt 1 frei beweglich oder an die Curve
\[h(x,y)=0\]
gebunden ist, erhält man die Relationen
\[H_{x'}^- -H_{x'}^+=H_{y'}^- -H_{y'}^+=0\]
oder
\[\begin{vmatrix} H_{x'}^- -H_{x'}^+&H_{y'}^- -H_{y'}^+\\ h_x&h_y \end{vmatrix}=0.\]
Es gelten daher für einen Eckpunkt genau dieselben Beschränkungen wie nach § 43 im Falle des absoluten Extremums, wenn man \(F\) durch \(F+\lambda G\) ersetzt.

\textbf{Beispiel. Aufgabe IX (§ 34).} Man hat
\[H=yx' +\lambda\sqrt{x'^2+y'^2},\]
\[H_{x'}=y+\frac{\lambda x'}{\sqrt{x'^2+y'^2}}, \quad H_{y'}=\frac{\lambda y'}{\sqrt{x'^2+y'^2}};\]
die Gleichung (16) ergiebt also
\[\lambda\left(\frac{x'\delta x+y'\delta y}{\sqrt{x'^2+y'^2}}\right)_- = \lambda\left(\frac{x'\delta x+y'\delta y}{\sqrt{x'^2+y'^2}}\right)_+. \tag{17}\]
Da nun \(\lambda\) von Null verschieden ist, so würde für eine frei verfügbare Ecke folgen
\[\left(\frac{x'}{\sqrt{x'^2+y'^2}}\right)_- = \left(\frac{x'}{\sqrt{x'^2+y'^2}}\right)_+, \quad \left(\frac{y'}{\sqrt{x'^2+y'^2}}\right)_- = \left(\frac{y'}{\sqrt{x'^2+y'^2}}\right)_+,\]
\NFolio{K}{188}d. h. die Richtungen der Extremalen 01 und 12 würden im Punkte 1 übereinstimmen, eine Unstetigkeit also nicht eintreten. Ist dagegen der Punkt 1 an eine Curve \(\mathfrak K\) gebunden, deren Bogenelement \(Ds\) sei, und bezeichnen wir im Punkte 1 durch \(-\), \(+\) die Richtungen der Extremale 01 von 0 nach 1 hin und der Extremale 12 von 1 nach 2 hin, so ergiebt die Gleichung (17)
\[\cos(Ds,-)=\cos(Ds,+).\]
Die Bögen 01 und 12 liegen daher auf derselben Seite der Curve \(\mathfrak K\) und bilden mit deren Tangente gleiche, nach verschiedenen Seiten geöffnete spitze Winkel, d. h. sie liegen wie der einfallende und reflectirte Lichtstrahl.

Soll z. B. vom gegebenen Punkte 5 aus nach einem nicht vorgeschriebenen Punkte 1 der Curve \(\mathfrak K\) und wieder zum Punkte 5 zurück eine geschlossene Linie von gegebener Länge gezogen werden, die eine möglichst grosse Fläche umfasst, so muss sie aus zwei Kreisbögen von gleichem Radius bestehen, welche mit der Curve \(\mathfrak K\) im angegebenen Sinne gleiche Winkel bilden.

\Sect{47}

Es bleibt noch zu untersuchen, wann ein Linienzug 0123 bei der Lösung des isoperimetrischen Problems auftreten kann, wenn die verglichenen Curven an ein von Schranken begrenztes Gebiet \(\mathfrak G\) gebunden sind, und die Strecke 12 einer Schranke angehört, die Bögen 01 und 23 aber nicht, so dass letztere nach § 45 Extremalen mit derselben isoperimetrischen Constante sind. Dann seien (Fig. 24) die Punkte 0 und 3 so nahe bei 1 und 2 angenommen, dass die Bögen 01 und 23 mit Feldern umgeben werden können, deren Extremalen durch 0 und 3 gehen. In der Nähe der Punkte 1 und 2 seien auf der Schranke die Punkte 4 und 5 gelegen; dann giebt es Extremalen 04 und 53, welche den beiden Feldern angehören, und der Linienzug 0453 ist eine erlaubte Variation des Zuges 0123, wenn
\[\overline K_{01}+K_{12}+\overline K_{23}=\overline K_{04}+K_{45}+\overline K_{53},\]
oder
\[K_{12}-K_{45}=\Delta\overline K_{01}+\Delta\overline K_{23}, \tag{18}\]
\FigLine{\Fig{24}}
\NFolio{K}{189}wobei sich die ungestrichenen Integrale stets auf die Schranke beziehen und die Zeichen \(\Delta\) den Zuwachs beim Uebergang von 01 und 23 zu 04 und 53 bedeuten. Um diese Forderung zu discutiren, legen wir den Zeichen \(\xi\), \(\eta\), \(t_+\)\Sic{K-41}, \(a_\pm\), \(b_\pm\), \(A_\pm\), \(\delta t_\pm\ldots\) dieselbe Bedeutung für die Bögen 01 und 23 bei, die sie im vorigen Paragraphen für 01 und 12 hatten, so dass das Zeichen \(-\) dem ersten, das Zeichen \(+\) dem zweiten der bezeichneten Bögen zugehört; demgemäss sei
\[\begin{aligned} \delta x_-+[\delta t_-,\delta a_-,\delta b_-]_2&=x_4-x_1,\\ \delta y_-+[\delta t_-,\delta a_-,\delta b_-]_2&=y_4-y_1,\\ \delta x_++[\delta t_+,\delta a_+,\delta b_+]_2&=x_5-x_2,\\ \delta y_++[dt_+\text{\Sic{K-42}},\delta a_+,\delta b_+]_2&=y_5-y_2, \end{aligned}\]
und die Ausdrücke \(\delta x\), \(\delta y\) in Bezug auf \(\delta t\), \(\delta a\), \(\delta b\) linear. Die rechte Seite der Gleichung (18) findet man dann aus den im § 46 für \(K_{01}\) aufgestellten Formeln; man hat nämlich
\[\begin{aligned} \Delta\overline K_{01}&=G_{x'}^-\delta x_-+G_{y'}^-\delta y_-\bigg|^1 +A_-\delta a_-+B_-\delta b_-+[\delta t_-,\delta a_-,\delta b_-]_2,\\ \Delta\overline K_{23}&=-G_{x'}^+\delta x_+ -G_{y'}^+\delta y_+\bigg|^2 +A_+\delta a_+ +B_+\delta b_+ +[\delta t_+,\delta a_+,\delta b_+]_2; \end{aligned} \tag{19}\]
und es bestehen zwischen den Grössen \(\delta\) jetzt die vier Relationen
\[\delta x_\pm=(\xi_t\delta t+\xi_a\delta a+\xi_b\delta b)_\pm, \quad \delta y_\pm=(\eta_t\delta t+\eta_a\delta a+\eta_b\delta b)_\pm, \tag{20}\]
wobei entweder auf beiden Seiten das obere, oder auf beiden das untere der Zeichen \(\pm\) zu nehmen ist. Sieht man daher hier und in der Gleichung (18) die Grössen \(\delta t_-\), \(\delta a_-\), \(\delta b_-\), \(\delta b_+\), \(\delta t_+\) als bestimmt durch die übrigen Grössen \(\delta\) an, so haben die jene fünf Grössen enthaltenden Glieder in den angesetzten fünf Gleichungen genau dieselbe Determinante wie in den Gleichungen (11), (12), (13) des vorigen Paragraphen. Der dort gegebene Beweis dafür, dass diese Determinante oder die durch Vertauschung von \(a_+\) und \(b_+\) erhaltene von Null verschieden ist, bleibt gültig, wenn man den dort betrachteten Bogen 12 durch 23 ersetzt. Die fünf Gleichungen (18), (20) können daher nach den Grössen \(\delta t_\pm\), \(da_-\)\Sic{K-43}, \(\delta b_\pm\) aufgelöst werden, sobald \(K_{12}-K_{45}\) hinreichend klein ist.

\NFolio{K}{190}Jetzt seien \(x\) und \(y\) längs der Schranke in der Nähe der Punkte 1 und 2 reguläre Functionen der Parameter \(\tau_-\), \(\tau_+\), welche in der Richtung 12 wachsen und beim Uebergang zu 4 und 5 die Incremente \(D\tau_-\) und \(D\tau_+\) erhalten mögen; dann ist
\[\delta x_- =\frac{dx}{d\tau_-}\bigg|^1D\tau_-+[D\tau_-]_2, \quad \delta y_- =\frac{dy}{d\tau_-}\bigg|^1D\tau_-+[D\tau_-]_2,\]
und ähnliche Gleichungen bestehen im Punkte 2. Setzt man noch voraus, dass die Integranden \(F\) und \(G\) in der Umgebung jedes Elementes des Zuges 0123 regulär seien, so ist bei positiven Werthen \(D\tau_-\)
\[K_{14}=G\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_-+[D\tau_-]_2, \tag{21}\]
bei negativen
\[K_{41}=G\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1(-D\tau_-)+[D\tau_-]_2. \tag{22}\]
Wenn nun auf der Schranke der Punkt 6 zwischen 1 und 2 und ausserhalb der Strecken 14, 25 beliebig fixirt wird, so hat man, je nachdem \(D\tau_-\) positiv oder negativ ist, die eine oder andere der Gleichungen
\[K_{46}-K_{16}=-K_{14}, \quad K_{46}-K_{16}=K_{41};\]
in jedem Falle also nach (21), (22)
\[\Delta K_{16}=K_{46}-K_{16} =-G\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_-+[D\tau_-]_2. \tag{23}\]
Auf ähnliche Weise ergiebt sich
\[\Delta K_{62}=K_{65}-K_{62} =+G\left(x,y,\frac{dx}{d\tau_+},\frac{dy}{d\tau_+}\right)\bigg|^2D\tau_+ +[D\tau_+]_2; \tag{24}\]
setzt man die Summe dieser Ausdrücke
\[\Delta K_{16}+\Delta K_{62}=\Delta K_{12}=K_{45}-K_{12}\]
in die Gleichung (18), so folgt nach (19)
\[\begin{aligned} &G\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_- -G\left(x,y,\frac{dx}{d\tau_+},\frac{dy}{d\tau_+}\right)\bigg|^2D\tau_+\\ &\quad=G_{x'}^-\frac{dx}{d\tau_-}+G_{y'}^-\frac{dy}{d\tau_-}\bigg|^1D\tau_- -G_{x'}^+\frac{dx}{d\tau_+}-G_{y'}^+\frac{dy}{d\tau_+}\bigg|^2D\tau_+\\ &\qquad +A_-\delta a_-+B_-\delta b_-+A_+\delta a_+ +B_+\delta b_+ +[\delta a_\pm,\delta b_\pm,\delta t_\pm,D\tau_\pm]_2. \end{aligned} \tag{25}\]
\NFolio{K}{191}Die rechten Seiten der Gleichungen (19) gehen in \(\Delta\overline J_{01}\) und \(\Delta\overline J_{23}\) über, wenn man \(G\) durch \(F\), \(A\) und \(B\) durch \(\mathfrak A\) und \(\mathfrak B\) ersetzt; multiplicirt man daher die letzte Gleichung mit der zu beiden Curven 01 und 23 gehörigen Constante \(\lambda\), und berücksichtigt die Gleichungen (15), so ergiebt sich
\[\begin{aligned} &\Delta\overline J_{01}+\Delta\overline J_{23} +\lambda G\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_-\\ &\quad -\lambda G\left(x,y,\frac{dx}{d\tau_+},\frac{dy}{d\tau_+}\right)\bigg|^2D\tau_+\\ &=H_{x'}^-\frac{dx}{d\tau_-}+H_{y'}^-\frac{dy}{\delta\tau_-}\text{\Sic{K-44}}\bigg|^1D\tau_- -H_{x'}^+\frac{dx}{d\tau_+}-H_{y'}^+\frac{dy}{d\tau_+}\bigg|^2D\tau_+\\ &\quad +[\delta a_\pm,\delta b_\pm,\delta t_\pm,D\tau_\pm]_2. \end{aligned}\]
Nun erhält das Integral \(J_{0123}\) bei der betrachteten Variation den Zuwachs
\[\Delta\overline J_{01}+\Delta\overline J_{23}+J_{45}-J_{12} =\Delta\overline J_{01}+\Delta\overline J_{23}+\Delta J_{16}+\Delta J_{62};\]
da ferner analog den Gleichungen (23), (24) gesetzt werden kann
\[\Delta J_{16}=-F\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_-+[D\tau_-]_2,\]
\[\Delta J_{62}=F\left(x,y,\frac{dx}{d\tau_+},\frac{dy}{d\tau_+}\right)\bigg|^2D\tau_+ +[D\tau_+]_2,\]
so erhält man für jenen Zuwachs den Ausdruck
\[\begin{aligned} &H_{x'}^-\frac{dx}{d\tau_-}+H_{y'}^-\frac{dy}{d\tau_-} -H\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_-\\ &\quad -H_{x'}^+\frac{dx}{d\tau_+}-H_{y'}^+\frac{dy}{d\tau_+} +H\left(x,y,\frac{dx}{d\tau_+},\frac{dy}{d\tau_+}\right)\bigg|^2D\tau_+\\ &\quad +[\delta t_\pm,\delta a_\pm,\delta b_\pm,D\tau_\pm]_2, \end{aligned}\]
oder kurz
\[\Delta J_{0123}=\mathscr E^-D\tau_- -\mathscr E^+D\tau_+ +[\delta t_\pm,\delta a_\pm,\delta b_\pm,D\tau_\pm]_2,\]
wobei die Grösse \(\mathscr E^-\) für das vom Punkte 1 ausgehende über ihn hinausführende Element der Extremale 01 und das den wachsenden Werthen von \(\tau_-\) entsprechende Element der Schranke und \(\mathscr E^+\) im Punkte 2 für das nach 3 hinweisende Element der Extremale und die Richtung wachsender \(\tau_+\) gebildet ist.

Soll das verlangte Extremum vorliegen, so muss \(\Delta J_{0123}\) ein festes Vorzeichen haben bei allen den Relationen (20), (25) unterworfenen Grössen \(\delta\), \(D\). Unter diesen bleiben \(D\tau_+\) und \(D\tau_-\) frei verfügbar; der Satz des § 7 ergiebt also, dass der lineare Theil \NFolio{K}{192}von \(\Delta J_{0123}\), welcher keine der durch jene Relationen bestimmten Variationen enthält, bei beliebigen Werthen von \(D\tau_-\) und \(D\tau_+\) verschwindet, d. h.
\[\mathscr E^- = \mathscr E^+=0.\]
Ist daher ausserordentliches Verschwinden der Grösse \(\mathscr E\) in den Punkten 1 und 2 ausgeschlossen, so muss in diesen die Schranke von den an sie stossenden Extremalen berührt werden, so dass auch hier das für absolute Extrema bewiesene Resultat erhalten bleibt.

\textbf{Beispiele. Aufgabe IX.} Die Grösse \(\mathscr E\) kann nach § 37 nur in ordentlicher Weise verschwinden; soll daher z. B. innerhalb eines ebenen Polygons eine geschlossene Linie von gegebener Länge und grösstmöglichem Inhalt gezogen werden, und hat eine Kreislinie von der vorgeschriebenen Länge innerhalb des Polygons nicht Platz, so kann die gesuchte Linie nur aus Theilen der Polygonseiten und diese berührenden Kreisbögen von gleichem Radius bestehen.

\textbf{Aufgabe X.} Die Grösse \(\mathscr E\) verschwindet, da sie sich in der Bezeichnung des § 34 von der bei der Aufgabe IX auftretenden nur um den Factor \(\sqrt M\) unterscheidet, nur in ordentlicher Weise, so lange \(M\) von Null verschieden bleibt. Gilt dies für ein Gebiet, welches von regulären Curvenstücken begrenzt ist, und soll innerhalb desselben eine geschlossene Linie gegebenen Inhaltes und kleinstmöglicher Länge gezogen werden, so kann dieselbe nur aus Theilen der umschränkenden Curvenstücke und Bögen constanter geodätischer Krümmung bestehen, welch letztere alle dieselbe Grösse der geodätischen Krümmung aufweisen, und die Schranke, wo sie mit ihr zusammentreffen, berühren. Dieser Satz ist von Steiner aufgestellt worden.

\setcounter{footnote}{0}\PaperStart{7}{Das Extremum der Integrale, welche höhere Ableitungen der Unbekannten enthalten}
\NFolio{K}{193}\PartTitle{Sechster Abschnitt.}{Das Extremum der Integrale, welche höhere Ableitungen der Unbekannten enthalten.}

\Sect{48}

Es sei \(\mathfrak B\) ein Stück einer ebenen Curve, längs dessen \(x\) und \(y\) als stetige Functionen eines Parameters \(t\) darstellbar, und ihre Ableitungen bis zur \(n^{\mathrm{ten}}\) Ordnung einschliesslich ebenfalls stetige Functionen von \(t\) sind. Die Function
\[F(x,x',x'',\ldots x^{(n)},y,y',y'',\ldots y^{(n)})\]
sei für jedes durch ein Element des Bogens \(\mathfrak B\) definirte Werthsystem ihrer Argumente regulär, und von den Grössen \(x'\), \(y'\) sei an jeder Stelle des Bogens mindestens eine von Null verschieden. Wir betrachten nur solche Integrale
\[J=\int Fdt,\]
deren Werth durch die Curve \(\mathfrak B\) allein bestimmt ist, nicht aber von der speciellen Natur des Zusammenhanges zwischen \(x\), \(y\) und \(t\) abhängt. Sind dann \(x\) und \(y\) längs des Bogens \(\mathfrak B\) Functionen des Parameters \(\theta\), welche dieselben Eigenschaften haben, wie die vorher eingeführten des Parameters \(t\), und sind 0 und 1 irgend zwei Punkte des Bogens \(\mathfrak B\), so muss die Gleichung
\[J_{01}=\int_0^1 F(x,x',\ldots,y^{(n)})\,dt =\int_0^1 F\left(x,\frac{dx}{d\theta},\ldots,\frac{d^ny}{d\theta^n}\right)d\theta\]
bestehen. Die Werthe der Variablen \(t\) und \(\theta\) werden durch die Punkte der Curve einander zugeordnet, so dass z. B. \(\theta\) als Function von \(t\) angesehen werden kann; lässt man die obere Grenze des Integrals sich ändern, und differenzirt nach dem zu ihr \NFolio{K}{194}gehörigen Werthe von \(t\), so ergiebt sich
\[F(x,x',\ldots y^{(n)}) =F\left(x,\frac{dx}{d\theta},\ldots,\frac{d^ny}{d\theta^n}\right)\frac{d\theta}{dt},\]
oder
\[F\left(x,\frac{dx}{dt},\ldots,\frac{d^ny}{dt^n}\right)dt =F\left(x,\frac{dx}{d\theta},\ldots,\frac{d^ny}{d\theta^n}\right)d\theta. \tag{1}\]
Speciell kann an einer Stelle, für welche \(x'\) nicht verschwindet, \(\theta=x\) gesetzt, d. h. \(y\) als Function von \(x\) betrachtet werden, deren Ableitungen bis zur \(n^{\mathrm{ten}}\) Ordnung als ganze Functionen von \(x\), \(x'\), \(\ldots x^{(n)}\), \(y\), \(y'\), \(\ldots y^{(n)}\), dividirt durch Potenzen von \(x'\), darstellbar, also stetige Functionen von \(x\) sind. Da nun
\[\frac{dx}{d\theta}=1, \quad \frac{d^2x}{d\theta^2}=\cdots=\frac{d^nx}{d\theta^n}=0,\]
so hat man der Gleichung (1) zufolge
\[F(x,x',\ldots y^{(n)})dt =F\left(x,1,0,\ldots,0,y,\frac{dy}{dx},\ldots,\frac{d^ny}{dx^n}\right)dx\]
oder in neuer Bezeichnung
\[F(x,x',\ldots y^{(n)})dt =f\left(x,y,\frac{dy}{dx},\ldots,\frac{d^ny}{dx^n}\right)dx, \quad J=\int fdx.\]

Eine beliebige Darstellung des Bogens \(\mathfrak B\) von den angegebenen Eigenschaften sei durch die Gleichungen
\[x=\varphi(\theta),\quad y=\psi(\theta) \tag{2}\]
gegeben; dann erhält man eine andere Darstellung, wenn man \(\theta=t+\tau\) setzt, und unter \(\tau\) eine beliebige Function von \(t\) versteht, welche in gewissen Constanten \(\varepsilon\) homogen linear sei. Es gelten dann offenbar die Gleichungen
\[x=\varphi(t+\tau),\quad y=\psi(t+\tau),\]
und die Taylor'schen Entwickelungen
\[x=\varphi(t)+\varphi'(t)\tau+\cdots, \quad x-\varphi(t)=\varphi'(t)\tau+\cdots,\]
\[y=\psi(t)+\psi'(t)\tau+\cdots, \quad y-\psi(t)=\psi'(t)\tau+\cdots;\]
aus diesen folgt
\[\frac{d^{\mathfrak{a}} x}{dt^{\mathfrak{a}}}-\varphi^{(\mathfrak{a})}(t) =\frac{d^{\mathfrak{a}}[\varphi'(t)\tau]}{dt^{\mathfrak{a}}}+\cdots, \quad \frac{d^{\mathfrak{a}} y}{dt^{\mathfrak{a}}}-\psi^{(\mathfrak{a})}(t) =\frac{d^{\mathfrak{a}}[\psi'(t)\tau]}{dt^{\mathfrak{a}}}+\cdots,\]
wobei die weggelassenen Glieder in Bezug auf \(\tau\) und die Ableitungen dieser Grösse von mindestens zweiter Dimension sind, \NFolio{K}{195}mithin auch die Grössen \(\varepsilon\) in derselben Weise enthalten. Andererseits ist offenbar
\[\frac{d^{\mathfrak{a}}x}{d\theta^{\mathfrak{a}}}=\varphi^{(\mathfrak{a})}(\theta)=\varphi^{(\mathfrak{a})}(t+\tau), \quad \frac{d^{\mathfrak{a}}y}{d\theta^{\mathfrak{a}}}=\psi^{(\mathfrak{a})}(\theta)=\psi^{(\mathfrak{a})}(t+\tau);\]
die Gleichung (1) ergiebt also
\[F[\varphi(t+\tau),\varphi'(t+\tau),\ldots]\left(1+\frac{d\tau}{dt}\right)\]
\[=F\left(\varphi(t)+\tau\varphi'(t)+[\varepsilon]_2, \varphi'(t)+\frac{d[\tau\varphi'(t)]}{dt}+[\varepsilon]_2, \varphi''(t)+\frac{d^2[\tau\varphi'(t)]}{dt^2}+[\varepsilon]_2,\ldots\right),\]
oder, indem man links nach Potenzen von \(\tau\), rechts nach Potenzen der die Grössen \(\varepsilon\) enthaltenden Theile der Argumente entwickelt, und durch das Suffix \(\varphi\psi\) andeutet, dass
\[x=\varphi(t),\quad x'=\varphi'(t),\ldots, \quad y=\psi(t),\quad y'=\psi'(t),\ldots\]
zu setzen ist,
\[\left(F_{\varphi\psi}+\tau\frac{dF_{\varphi\psi}}{dt}+[\varepsilon]_2\right)\left(1+\frac{d\tau}{dt}\right)\]
\[=F_{\varphi\psi}+\sum_{\mathfrak{a}}^{0,n}\left\{\left(\frac{\partial F}{\partial x^{(\mathfrak{a})}}\right)_{\varphi\psi}\frac{d^{\mathfrak{a}}[\tau\varphi'(t)]}{dt^{\mathfrak{a}}} +\left(\frac{\partial F}{\partial y^{(\mathfrak{a})}}\right)_{\varphi\psi}\frac{d^{\mathfrak{a}}[\tau\psi'(t)]}{dt^{\mathfrak{a}}}\right\}+[\varepsilon]_2.\]
Behält man daher nur die Glieder bei, die in den Constanten \(\varepsilon\) linear sind, so ergiebt sich
\[\tau\frac{dF_{\varphi\psi}}{dt}+F_{\varphi\psi}\frac{d\tau}{dt} =\frac{d(F_{\varphi\psi}\tau)}{dt}\]
\[=\sum_{\mathfrak{a}}^{0,n}\left\{\left(\frac{\partial F}{\partial x^{(\mathfrak{a})}}\right)_{\varphi\psi}\frac{d^{\mathfrak{a}}[\tau\varphi'(t)]}{dt^{\mathfrak{a}}} +\left(\frac{\partial F}{\partial y^{(\mathfrak{a})}}\right)_{\varphi\psi}\frac{d^{\mathfrak{a}}[\tau\psi'(t)]}{dt^{\mathfrak{a}}}\right\},\]
oder, wenn man jetzt den Bogen \(\mathfrak B\) durch die mit den Gleichungen (2) gleichwerthigen
\[x=\varphi(t),\quad y=\psi(t)\]
darstellt, und durch Accente, wie immer, die Differentiation nach \(t\) bezeichnet,
\[(F\tau)'=\sum_{\mathfrak{a}}^{0,n}\left\{\frac{\partial F}{\partial x^{(\mathfrak{a})}}(x'\tau)^{(\mathfrak{a})}+\frac{\partial F}{\partial y^{(\mathfrak{a})}}(y'\tau)^{(\mathfrak{a})}\right\},\]
oder endlich mit unbestimmtem Integralzeichen
\[F\tau=\int dt\sum_{\mathfrak{a}}^{0,n}\left\{\frac{\partial F}{\partial x^{(\mathfrak{a})}}(x'\tau)^{(\mathfrak{a})}+\frac{\partial F}{\partial y^{(\mathfrak{a})}}(y'\tau)^{(\mathfrak{a})}\right\}. \tag{3}\]

\NFolio{K}{196}Die rechte Seite dieser Gleichung transformiren wir mittelst der Identität
\[\int vu^{(\mathfrak{a})}dt=vu^{(\mathfrak{a}-1)}-v'u^{(\mathfrak{a}-2)}+v''u^{(\mathfrak{a}-3)}-\cdots +(-1)^{\mathfrak{a}-1}v^{(\mathfrak{a}-1)}u+(-1)^{\mathfrak{a}}\int v^{(\mathfrak{a})}u\,dt,\]
deren Richtigkeit, wenn \(u\) und \(v\) beliebige Functionen von \(t\) sind, offenbar wird, wenn man beide Seiten nach \(t\) differenzirt. Setzt man speciell
\[v=\frac{\partial F}{\partial x^{(\mathfrak{a})}},\quad u=x'\tau,\]
so ergiebt sich
\[\int\frac{\partial F}{\partial x^{(\mathfrak{a})}}(x'\tau)^{(\mathfrak{a})}dt =\frac{\partial F}{\partial x^{(\mathfrak{a})}}(x'\tau)^{(\mathfrak{a}-1)} -\frac{d}{dt}\frac{\partial F}{\partial x^{(\mathfrak{a})}}(x'\tau)^{(\mathfrak{a}-2)}+\cdots\]
\[+(-1)^{\mathfrak{a}}\int\frac{d^{\mathfrak{a}}}{dt^{\mathfrak{a}}}\left(\frac{\partial F}{\partial x^{(\mathfrak{a})}}\right)x'\tau\,dt.\]
Dabei muss natürlich jede der neu auftretenden Ableitungen nach \(t\) existiren und integrirbar sein; um dies zu bewirken, soweit es nöthig ist, führen wir die neue Annahme ein, dass die Ableitungen von \(x\) und \(y\) bis zur \(2n^{\mathrm{ten}}\) Ordnung einschliesslich endlich und stetig seien.

Alsdann kann man die erhaltene Formel für \(\mathfrak{a}=1,2,\ldots n\) bilden; addirt man, so erscheint rechts die Grösse \((x'\tau)^{(\mathfrak{b})}\) mit dem Factor
\[\frac{\partial F}{\partial x^{(\mathfrak{b}+1)}} -\frac{d}{dt}\frac{\partial F}{\partial x^{(\mathfrak{b}+2)}} +\frac{d^2}{dt^2}\frac{\partial F}{\partial x^{(\mathfrak{b}+3)}}-\cdots;\]
setzt man daher allgemein
\[P_m=\sum_{\mathfrak{a}}^{0,n-m}(-1)^{\mathfrak{a}}\frac{d^{\mathfrak{a}}}{dt^{\mathfrak{a}}}\frac{\partial F}{\partial x^{(m+\mathfrak{a})}}, \quad Q_m=\sum_{\mathfrak{a}}^{0,n-m}(-1)^{\mathfrak{a}}\frac{d^{\mathfrak{a}}}{dt^{\mathfrak{a}}}\frac{\partial F}{\partial y^{(m+\mathfrak{a})}},\]
\[P_0=P,\quad Q_0=Q, \quad P_n=\frac{\partial F}{\partial x^{(n)}}, \quad Q_n=\frac{\partial F}{\partial y^{(n)}},\]
\[P_m=\frac{\partial F}{\partial x^{(m)}}-\frac{dP_{m+1}}{dt}, \quad Q_m=\frac{\partial F}{\partial y^{(m)}}-\frac{dQ_{m+1}}{dt}, \tag{4}\]
so nimmt die Gleichung (3) folgende Form an:
\[0=\int(Px'+Qy')\tau\,dt +\sum_{\mathfrak{a}}^{1,n}\{P_{\mathfrak{a}}(x'\tau)^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}(x'\tau)\text{\Sic{K-45}}^{(\mathfrak{a}-1)}\}-F\tau. \tag{5}\]

\NFolio{K}{197}Alle ausserhalb des Integralzeichens stehenden Glieder können nun in ein lineares Aggregat der Grössen \(\tau\), \(\tau'\), \(\ldots\), \(\tau^{(n-1)}\) verwandelt werden, dessen Coëfficienten von \(\tau\) unabhängig sind. Es sei z. B. \(\tau^{(k)}\) die höchste Ableitung von \(\tau\), deren Factor nicht identisch verschwindet; dann hat das Aggregat die Form
\[T=M\tau^{(k)}+N\tau^{(k-1)}+\cdots,\]
seine Ableitung nach \(t\) ist
\[T'=M\tau^{(k+1)}+(M'+N)\tau^{(k)}+\cdots,\]
und die weggelassenen Glieder enthalten nur Ableitungen von \(\tau\), deren Ordnung kleiner als \(k\) ist. Die Gleichung (5) ergiebt daher, differenzirt,
\[0=(Px'+Qy')\tau+M\tau^{(k+1)}+\cdots.\]
Da nun die Grössen \(\tau\), \(\tau'\), \(\ldots\), \(\tau^{(n)}\) an irgend einer Stelle des Bogens \(\mathfrak B\) willkürliche Werthe erhalten können, so ist die letzte Gleichung nur dadurch möglich, dass der Coëfficient jeder in ihr vorkommenden Ableitung für sich verschwindet. Speciell würde sich, da \(\tau^{(k+1)}\) sicher nur in einem Gliede vorkommt, ergeben
\[M=0,\]
was der Voraussetzung widerspricht. Das Aggregat \(T\) muss also identisch verschwinden, d. h. man hat die Identitäten
\[F\tau=\sum_{\mathfrak{a}}^{1,n}\{P_{\mathfrak{a}}(x'\tau)^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}(y'\tau)^{(\mathfrak{a}-1)}\},\]
\[Px'+Qy'=0. \tag{6}\]
Setzt man in ersterer \(\tau\) constant, so folgt
\[F=\sum_{\mathfrak{a}}^{1,n}[P_{\mathfrak{a}}x^{(\mathfrak{a})}+Q_{\mathfrak{a}}y^{(\mathfrak{a})}]; \tag{7}\]
vergleicht man beiderseits die Factoren von \(\tau^{(n-1)}\), so ergiebt sich für \(n>1\) die Identität
\[P_nx'+Q_ny'=0, \quad x'\frac{\partial F}{\partial x^{(n)}}+y'\frac{\partial F}{\partial y^{(n)}}=0. \tag{8}\]

\Sect{49}

Die Grössen \(\delta x\), \(\delta y\) und ihre Ableitungen bis zur \(n^{\mathrm{ten}}\) Ordnung einschliesslich seien stetige Functionen von \(t\); durchläuft der Punkt \((x,y)\) den Bogen \(\mathfrak B\), so beschreibt der Punkt \((x+\delta x,\) \NFolio{K}{198}\(y+\delta y)\) einen Bogen \(\mathfrak B^0\). Den Zuwachs irgend einer Grösse \(u\) beim Uebergang von \(\mathfrak B\) zu \(\mathfrak B^0\) bezeichnen wir, wie im ersten Abschnitt, durch \(\Delta u\); \(\delta u\) sei der vereinfachte Ausdruck, in welchen \(\Delta u\) übergeht, wenn man die Grössen
\[\delta x,\ (\delta x)',\ldots (\delta x)^{(n)},\ \delta y,\ (\delta y)',\ldots (\delta y)^{(n)}\]
als klein ansieht und demgemäss alle Glieder, welche sie in mindestens zweiter Dimension enthalten, vernachlässigt. Dann ergeben sich offenbar die Formeln
\[\delta x^{(\mathfrak{a})}=\frac{d^{\mathfrak{a}}\delta x}{dt^{\mathfrak{a}}},\quad \delta y^{(\mathfrak{a})}=\frac{d^{\mathfrak{a}}\delta y}{dt^{\mathfrak{a}}},\quad (\mathfrak{a}=1,2,\ldots n)\]
\[\delta F=\sum_{\mathfrak{a}}^{0,n}\left(\frac{\partial F}{\partial x^{(\mathfrak{a})}}\delta x^{(\mathfrak{a})}+\frac{\partial F}{\partial y^{(\mathfrak{a})}}\delta y^{(\mathfrak{a})}\right),\]
\[\Delta F=\delta F+[\delta x,\delta x',\ldots \delta y^{(n)}]_2\]
und als specielle Fälle der letzten Gleichung, wenn \(x'\) von Null verschieden ist,
\[\delta\frac{dy}{dx}=\frac{d\delta y}{dx}-\frac{dy}{dx}\frac{d\delta x}{dx},\]
\[\delta\frac{d^2y}{dx^2}=\frac{d}{dx}\delta\frac{dy}{dx}-\frac{d^2y}{dx^2}\frac{d\delta x}{dx},\ldots;\]
ebenso ist unmittelbar ersichtlich
\[\Delta J_{01}=\int_0^1\Delta Fdt, \quad \delta J_{01}=\int_0^1\delta Fdt,\]
\[\Delta J_{01}=\int_0^1\delta Fdt+\int_0^1dt\,[\delta x,\delta x',\ldots,\delta y^{(n)}]_2. \tag{9}\]

Um das Integral \(\delta J\) durch partielle Integration umzugestalten, ersetzen wir in der im vorigen Paragraphen durchgeführten Rechnung, welche von der Gleichung (3) zur Formel (5) führt, \(x'\tau\) und \(y'\tau\) durch \(\delta x\) und \(\delta y\); dann ergiebt sich
\[\delta J_{01}=\sum_{\mathfrak{a}}^{1,n}(P_{\mathfrak{a}}\delta x^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}\delta y^{(\mathfrak{a}-1)})\bigg|_0^1 +\int_0^1(P\delta x+Q\delta y)dt. \tag{10}\]
Variirt man speciell nur ein Stück 23, und setzt
\[\delta x=\varepsilon(t_3-t)^{2n+1}(t-t_2)^{2n+1},\]
\[\delta y=\eta(t_3-t)^{2n+1}(t-t_2)^{2n+1},\]
ausserhalb desselben aber \NFolio{K}{199}\[\delta x=\delta y=0,\]
indem man durch \(\varepsilon\), \(\eta\) Constante bezeichnet, so sind \(\delta x\), \(\delta y\) längs des ganzen Bogens \(\mathfrak B\) mit ihren \(2n\) ersten Ableitungen stetige Functionen von \(t\), und verschwinden die Variationen der Grössen
\[x_0,x'_0,\ldots x_0^{(n-1)},\ y_0,y'_0,\ldots y_0^{(n-1)},\ x_1,\ldots x_1^{(n-1)},\ y_1,\ldots y_1^{(n-1)}. \tag{11}\]
Die Formel (9) ergiebt daher
\[\Delta J_{01}=\varepsilon\int_2^3P(t_3-t)^{2n+1}(t-t_2)^{2n+1}dt\]
\[+\eta\int_2^3Q(t_3-t)^{2n+1}(t-t_2)^{2n+1}dt+[\varepsilon]_2\text{\Sic{K-93}}.\]
Diese Grösse wird im Allgemeinen für beliebig kleine Werthe \(\varepsilon\), \(\eta\) sowohl positiv wie negativ; soll daher die Curve \(\mathfrak B\) unter allen 0 und 1 verbindenden Curven mit denselben Stetigkeitseigenschaften und denselben Werthen der Grössen (11) ein Extremum des Integrals \(J\) liefern, so müssen die Factoren von \(\varepsilon\) und \(\eta\) in dem Ausdruck \(\Delta J_{01}\) verschwinden. Hieraus folgen durch die in § 8 gemachten Schlüsse die Gleichungen
\[P=0,\quad Q=0,\]
welche wegen der Identität (6) wesentlich gleichbedeutend sind. Eine diesen beiden Gleichungen genügende Curve heisse eine \emph{Extremale}. Sind speciell die Grössen \(x'_0\), \(x'_1\) von Null verschieden, so dass in der Nähe der Endpunkte \(x=t\) gesetzt werden kann, so ist ein Extremum bei vorgeschriebenen Werthen von
\[x,\ y,\ \frac{dy}{dx},\ \ldots \frac{d^{n-1}y}{dx^{n-1}}\bigg|^{0,1}\]
nur dann vorhanden, wenn die Gleichung
\[\frac{\partial f}{\partial y}-\frac{d}{dx}\frac{\partial f}{\partial y'}+\frac{d^2}{dx^2}\frac{\partial f}{\partial y''}-\cdots=0\]
besteht; die linke Seite derselben werde durch \(Q(f)\) bezeichnet.

Soll das Integral \(J\) zu einem Extremum gemacht werden, indem die Grössen (11) nicht gegeben, sondern nur einer Anzahl von Relationen
\[g_{\mathfrak{b}}[x_0,x'_0,\ldots y_0^{(n-1)},x_1,\ldots y_1^{(n-1)}]=0 \tag{12}\]
unterworfen sind, deren linke Seiten für die betrachteten Werthsysteme ihrer Argumente regulär sind, so muss zunächst die gesuchte Curve \(\mathfrak B\) eine Extremale sein, da man sie, ohne die \NFolio{K}{200}Bedingungsgleichungen zu verletzen, so variiren kann, dass die Grössen (11) ihre Werthe behalten. Sodann variiren wir den Bogen \(\mathfrak B\) längs eines Stückes 02 und eines in dieses nicht übergreifenden Stückes 31, und setzen auf ersterem für \(\delta x\) eine ganze rationale Function von \(t\), für welche
\[\frac{d^{\mathfrak{a}}\delta x}{dt^{\mathfrak{a}}}\bigg|^0=\delta x_0^{(\mathfrak{a})},\quad \frac{d^{\mathfrak{e}}\delta x}{dt^{\mathfrak{e}}}\bigg|^2=0;\quad \binom{\mathfrak{a}=0,1,\ldots n-1}{\mathfrak{e}=0,1,\ldots 2n}\]
für \(\delta y\) nehmen wir eine ganze Function, welche den durch Vertauschung von \(x\) und \(y\) aus den hingeschriebenen entstehenden Gleichungen genügt, und treffen analoge Bestimmungen für das Stück 31. Setzen wir dann für den Bogen 23
\[\delta x=\delta y=0,\]
so haben \(\delta x\), \(\delta y\) längs des ganzen Bogens 01 dieselben Stetigkeitseigenschaften wie \(x\) und \(y\) und sind in den Grössen
\[\delta x_0,\ldots \delta y_0^{(n-1)},\ \delta x_1,\ldots \delta y_1^{(n-1)}\]
linear. Die Formeln (9), (10) ergeben daher mit Rücksicht auf die Gleichungen der Extremale
\[\Delta J_{01}=\sum_{\mathfrak{a}}^{1,n}[P_{\mathfrak{a}}\delta x^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}\delta y^{(\mathfrak{a}-1)}]\bigg|_0^1 +[\delta x_0,\ldots \delta y_1^{(n-1)}]_2.\]
Soll diese Grösse bei allen den Bedingungen (12) genügenden Variationssystemen \(\delta x_0\), \(\ldots\delta y_1^{(n-1)}\) ein festes Vorzeichen bewahren, so muss nach § 7 die Gleichung
\[\sum_{\mathfrak{a}}^{1,n}[P_{\mathfrak{a}}\delta x^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}\delta y^{(\mathfrak{a}-1)}]\bigg|_0^1=0\]
bestehen, sobald man die linearen Gleichungen
\[\sum_{\mathfrak{a}}^{0,n-1}\left\{\frac{\partial g_{\mathfrak{b}}}{\partial x_0^{(\mathfrak{a})}}\delta x_0^{(\mathfrak{a})}+\frac{\partial g_{\mathfrak{b}}}{\partial y_0^{(\mathfrak{a})}}\delta y_0^{(\mathfrak{a})}+\frac{\partial g_{\mathfrak{b}}}{\partial x_1^{(\mathfrak{a})}}\delta x_1^{(\mathfrak{a})} +\frac{\partial g_{\mathfrak{b}}}{\partial y_1^{(\mathfrak{a})}}\delta y_1^{(\mathfrak{a})}\right\}=0\]
ansetzt. Damit hat man eine Regel zur Ableitung nothwendiger Bedingungen des durch die Relationen (12) charakterisirten Extremums.

Die ganze Entwickelung der letzten beiden Paragraphen lässt sich auf den Fall übertragen, dass die Function \(F\) noch weitere Unbekannte \(z,w,\ldots\) und deren erste \(n\) Ableitungen enthält; in den allgemeinen Formeln hat man nur Glieder hinzuzufügen, \NFolio{K}{201}welche aus einem den Buchstaben \(y\) enthaltenden hervorgehen, indem man diesen durch \(z,w,\ldots\) ersetzt.

\Sect{50}

Aus der Form der Ausdrücke \(P\) und \(Q\) ist ersichtlich, dass die Gleichungen
\[P=Q=0\]
\((\mathfrak{a}+\mathfrak{b})\) mal integrirt werden können, wenn die Grössen \(x,x',\ldots x^{(\mathfrak{a}-1)}\), \(y,y',\ldots y^{(\mathfrak{b}-1)}\) in der Function \(F\) nicht vorkommen; fehlen z. B. \(x\) und \(y\), so hat man den letzten Relationen (4) zufolge die Integrale
\[P_1=const.,\quad Q_1=const. \tag{13}\]
Setzt man speciell
\[x=t,\quad Fdt=f[x,y,y',\ldots y^{(n)}]dx, \tag{14}\]
und kommt \(x\) in dem Ausdruck \(f\) nicht explicite vor, so hat man zunächst das erste der Integrale (13). Die Gleichung (7) des § 48 geht aber bei der Annahme (14), da
\[\frac{\partial F}{\partial x''}=\frac{\partial F}{\partial x'''}=\cdots=0\text{\Sic{K-94}},\]
in die specielle Form
\[f=P_1+\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})}\]
über; dabei ist
\[Q_{\mathfrak{a}}=\frac{\partial f}{\partial y^{(\mathfrak{a})}}-\frac{d}{dx}\frac{\partial f}{\partial y^{(\mathfrak{a}+1)}}+\frac{d^2}{dx^2}\frac{\partial f}{\partial y^{(\mathfrak{a}+2)}}-\cdots;\]
das bezeichnete Integral kann daher geschrieben werden
\[f-\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})}=const. \tag{15}\]
und findet sich in dieser Form schon bei Euler.

\textbf{Beispiel.} Die Lage eines Systems auf einander wirkender Massen sei durch einen Parameter \(y\) bestimmt, \(x\) sei die Zeit, \(Y\) eine Function von \(x\) und \(-Ydy\) die von gegebenen äusseren Kräften bei einer Verschiebung des Systems geleistete Arbeit. Dann hat das verallgemeinerte Hamilton'sche Princip nach Helmholtz folgende Form \NFolio{K}{202}\[\delta\int(H+Yy)dx=0;\]
dabei ist \(H\), das kinetische Potential, eine gegebene Function von \(y\) und den Ableitungen dieser Grösse nach der Zeit, und enthalte \(x\) nicht explicite. Im gewöhnlichen Falle der älteren Dynamik ist \(H\) die Differenz der potentiellen und kinetischen Energie des Systems. Sieht man \(x\) und \(y\) als Functionen eines Parameters \(t\) an, so hat man
\[(H+Yy)dx=Fdt,\quad F=(H+Yy)x',\]
\[\frac{\partial F}{\partial x}=\frac{dY}{dx}yx'=\frac{d}{dt}(Yy)-Yy'. \tag{16}\]
Nach den allgemeinen Gleichungen (4), (7) ist ferner
\[P_1x'=F-\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})}+\cdots,\quad P=\frac{\partial F}{\partial x}-\frac{dP_1}{dt},\]
und die weggelassenen Glieder enthalten nur die zweite und höhere Ableitungen von \(x\) als Factor; setzt man daher
\[x=t,\quad x'=1,\quad x''=x'''=\cdots=0, \tag{17}\]
so folgt
\[P_1=H+Yy-\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})} \tag{18}\]
und für die Extremalen erhält man
\[Q=Y+\frac{\partial H}{\partial y}-\frac{dQ_1}{dx}=0, \quad P=\frac{\partial F}{\partial x}-\frac{dP_1}{dx}=0.\]
Letztere Gleichung kann nach (16), (18) geschrieben werden
\[Y\frac{dy}{dx}+\frac{d}{dx}\left(H-\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})}\right)=0, \tag{19}\]
dabei ist der Annahme (17) gemäss für \(\mathfrak{a}>0\)
\[y^{(\mathfrak{a})}=\frac{d^{\mathfrak{a}}y}{dx^{\mathfrak{a}}},\quad Q_{\mathfrak{a}}=\frac{\partial H}{\partial\frac{d^{\mathfrak{a}}y}{dx^{\mathfrak{a}}}}-\frac{d}{dx}\frac{\partial H}{\partial\frac{d^{\mathfrak{a}+1}y}{dx^{\mathfrak{a}+1}}}+\cdots.\]
Die Gleichung (19) zeigt, dass man die Grösse
\[\mathfrak E=H-\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})}\]
als Energie des Systems anzusehen hat; denn man hat für jedes Zeitelement
\[d\mathfrak E=-Ydy,\]
\NFolio{K}{203}d. h. \(d\mathfrak E\) ist der von aussen her geleisteten Arbeit gleich. Das Energieprincip ergiebt sich also als Folge des Hamilton'schen Princips. Sind äussere Kräfte nicht vorhanden, so folgt
\[\mathfrak E=const.;\]
das Energieprincip erscheint dann als specieller Fall der Euler'schen Integralgleichung (15).

Nach der am Ende des § 49 gegebenen Regel kann diese Entwickelung sofort auf den Fall übertragen werden, dass das Massensystem von mehreren Parametern \(y,z,\ldots\) abhängt; kommen auch von ihnen im kinetischen Potential keine höheren als die \(n^{\mathrm{ten}}\) Ableitungen nach der Zeit vor, so erhält man für die Energie den Ausdruck
\[\mathfrak E=H-\sum_{\mathfrak{a}}^{1,n}(Q_{\mathfrak{a}}y^{(\mathfrak{a})}+R_{\mathfrak{a}}z^{(\mathfrak{a})}+\cdots),\]
wobei
\[R_{\mathfrak{a}}=\frac{\partial H}{\partial\frac{d^{\mathfrak{a}}z}{dx^{\mathfrak{a}}}}-\frac{d}{dx}\frac{\partial H}{\partial\frac{d^{\mathfrak{a}+1}z}{dx^{\mathfrak{a}+1}}}+\frac{d^2}{dx^2}\frac{\partial H}{\partial\frac{d^{\mathfrak{a}+2}z}{dx^{\mathfrak{a}+2}}}-\cdots\]
und analoge Grössen für die übrigen Parameter einzuführen sind.

\textbf{Aufgabe XII.} Eine Curve 01 zu finden, die mit ihrer Evolute und ihren in den Punkten 0 und 1 gezogenen Normalen einen möglichst kleinen Raum einschliesst.

Ist \(r\) der Krümmungsradius, \(ds\) das Bogenelement, so ist die definirte Fläche die Summe aller unendlich schmalen Dreiecke vom Inhalt \(\frac12 rds\). Da nun
\[\pm r=\frac{(x'^2+y'^2)^{\frac32}}{x'y''-x''y'},\quad ds=\sqrt{x'^2+y'^2}\,dt,\]
so handelt es sich darum, das Integral
\[J=\int\frac{(x'^2+y'^2)^2dt}{x'y''-x''y'}\]
zum Extremum zu machen. Der Integrand ist von \(x\) und \(y\) frei, es bestehen daher die Integralgleichungen (13) oder
\[P_1=a,\quad Q_1=b.\]
Die Identität (7) oder
\[F=P_1x'+Q_1y'+P_2x''+Q_2y''\]
giebt ferner, da \NFolio{K}{204}\[P_2=\frac{\partial F}{\partial x''}=\frac{y'(x'^2+y'^2)^2}{(x'y''-x''y')^2},\quad Q_2=\frac{\partial F}{\partial y''}=\frac{-x'(x'^2+y'^2)^2}{(x'y''-x''y')^2},\]
das Resultat
\[F=ax'+by'-F,\quad 2F=ax'+by'.\]
Setzt man \(x=t\), \(y'=p\), so kann man für diese Gleichung schreiben
\[2(1+p^2)^2=(a+bp)\frac{dp}{dx},\quad dx=\frac{a+bp}{2(1+p^2)^2}\,dp,\]
und hieraus folgt
\[dy=pdx=\frac{(a+bp)pdp}{2(1+p^2)^2}.\]
Aus \(dx\) und \(dy\) kann leicht eine rational integrirbare lineare Verbindung mit constanten Coëfficienten gebildet werden; da nämlich, wenn \(\alpha\), \(\beta\), \(\gamma\) Constante sind, die Identität
\[d\left(\frac{\alpha+\beta p+\gamma p^2}{1+p^2}\right) =\frac{\beta+2(\gamma-\alpha)p-\beta p^2}{(1+p^2)^2}\,dp\]
besteht, so ist der Ausdruck
\[2(bdx-ady)=\frac{ab+(b^2-a^2)p-abp^2}{(1+p^2)^2}\,dp,\]
der in den vorigen übergeht, wenn
\[\beta=ab,\quad \gamma=\frac{b^2}{2},\quad \alpha=\frac{a^2}{2}\]
gesetzt wird, rational integrirbar, und man erhält
\[4(bdx-ady)=d\left[\frac{(a+bp)^2}{1+p^2}\right] =d\left[\frac{(adx+bdy)^2}{dx^2+dy^2}\right].\]
Nun stellen die Gleichungen
\[\sqrt{a^2+b^2}\,\xi=bx-ay, \quad \sqrt{a^2+b^2}\,\eta=ax+by\]
eine Transformation rechtwinkeliger Coordinaten dar, so dass
\[dx^2+dy^2=d\xi^2+d\eta^2;\]
die obige Gleichung kann daher geschrieben werden
\[4\sqrt{a^2+b^2}\,d\xi=d\left[\frac{(a^2+b^2)d\eta^2}{d\xi^2+d\eta^2}\right],\]
woraus durch Integration folgt
\[\xi+c=\frac14\sqrt{a^2+b^2}\,\frac{d\eta^2}{d\xi^2+d\eta^2},\]
\[\frac{d\eta}{d\xi}=\sqrt{\frac{\xi+c}{\frac14\sqrt{a^2+b^2}-(c+\xi)}}.\]
\NFolio{K}{205}Hieraus ergiebt sich nach § 12, dass die gesuchten Curven, d. h. die Extremalen, Cykloiden sind. Wenn in den Endpunkten die Tangenten nicht vorgeschrieben sind, so muss bei den erlaubten Variationen der Ausdruck
\[P_1\delta x+Q_1\delta y+P_2\delta x'+Q_2\delta y'\bigg|_0^1\]
verschwinden; sind nun die Punkte 0 und 1 gegeben, also
\[\delta x_0=\delta y_0=\delta x_1=\delta y_1=0,\]
so muss die Gleichung
\[P_2\delta x'+Q_2\delta y'\bigg|_0^1=0\]
bei beliebigen Variationen \(\delta x'\), \(\delta y'\) bestehen, da über diese frei verfügt werden kann. Somit folgt
\[\frac{y'(x'^2+y'^2)^2}{x'y''-x''y'}\text{\Sic{K-46}}\bigg|^{0,1}=0, \quad \frac{-x'(x'^2+y'^2)^2}{x'y''-x''y'}\bigg|^{0,1}=0;\]
die Punkte 0 und 1 müssen daher Rückkehrpunkte der Cykloide sein.

\Sect{51}

Betrachten wir \(y\) als Function von \(x\) und setzen demgemäss \(x=t\), so genügen die Extremalen der Gleichung
\[Q(f)=\frac{\partial f}{\partial y}-\frac{d}{dx}\frac{\partial f}{\partial y'}+\cdots+(-1)^n\frac{d^n}{dx^n}\frac{\partial f}{\partial y^{(n)}}=0, \tag{20}\]
welche für \(n=0\) eine endliche Gleichung, im Allgemeinen aber eine Differentialgleichung \(2n^{\mathrm{ter}}\) Ordnung darstellt. Die Grösse \(y^{(2n)}\) kommt offenbar nur im letzten Gliede vor, und zwar mit dem Factor
\[(-1)^n\frac{\partial^2f}{\partial y^{(n)}\partial y^{(n)}};\]
die Ordnung der Differentialgleichung erniedrigt sich also dann und nur dann, wenn die Function \(f\) von \(y^{(n)}\) in linearer Weise abhängt, so dass man setzen kann
\[f[x,y,y',\ldots y^{(n)}]=g[x,y,\ldots y^{(n-1)}]+y^{(n)}h[x,y,\ldots y^{(n-1)}].\]
In diesem Falle ist das Integral \(J\) nach Euler durch ein anderes zu ersetzen, dessen Integrand von \(y^{(n)}\) frei ist; setzt man nämlich die Gleichung \NFolio{K}{206}\[\int fdx=G[x,y,\ldots y^{(n-1)}]+\int H[x,y,\ldots y^{(n-1)}]dx \tag{21}\]
an, oder was dasselbe bedeutet,
\[gdx+hdy^{(n-1)}=Hdx +\left\{\frac{\partial G}{\partial x}+\frac{\partial G}{\partial y}y'+\frac{\partial G}{\partial y'}y''+\cdots+\frac{\partial G}{\partial y^{(n-2)}}y^{(n-1)}\right\}dx\]
\[+\frac{\partial G}{\partial y^{(n-1)}}dy^{(n-1)},\]
so braucht man nur, was mittelst einer Quadratur möglich ist, \(G\) als Function der unabhängigen Argumente \(x,y,\ldots y^{(n-1)}\) so zu bestimmen, dass
\[\frac{\partial G}{\partial y^{(n-1)}}=h[x,y,\ldots y^{(n-1)}],\]
und ausserdem
\[H=g[x,y,\ldots y^{(n-1)}]-\frac{\partial G}{\partial x}-\sum_{\mathfrak{a}}^{0,n-2}\frac{\partial G}{\partial y^{(\mathfrak{a})}}y^{(\mathfrak{a}+1)}\]
zu setzen; dann besteht die Gleichung (21) und liefert die angegebene Transformation des Integrals \(J\). Geht man zum bestimmten Integral über, so ergiebt sich
\[J_{01}=G[x,y,\ldots y^{(n-1)}]\bigg|_0^1+ \int_0^1H[x,y,\ldots y^{(n-1)}]dx;\]
bei vorgeschriebenen Werthen der Grössen \(y,y',\ldots y^{(n-1)}\) an den Stellen 0 und 1 sind daher die Integrale
\[J,\quad \int H[x,y,\ldots y^{(n-1)}]dx\]
gleichzeitig Extrema.

Schreibt man ferner die Gleichung (21) in der Form
\[f=H+\frac{dG}{dx}\]
und betrachtet \(Q\) als ein durch die Gleichung (20) definirtes Operationszeichen, so ergiebt sich
\[Q(f)=Q\left(\frac{dG}{dx}\right)+Q(H).\]
Der erste Summand auf der rechten Seite verschwindet identisch; denn setzt man
\[\Phi=\frac{dG}{dx}=\frac{\partial G}{\partial x}+\sum_{\mathfrak{a}}^{0,n-1}\frac{\partial G}{\partial y^{(\mathfrak{a})}}y^{(\mathfrak{a}+1)},\]
\NFolio{K}{207}so ist offenbar für \(\mathfrak{b}=1,2,\ldots n-1\)
\[\frac{\partial\Phi}{\partial y^{(\mathfrak{b})}}=\frac{\partial G}{\partial y^{(\mathfrak{b}-1)}}+\frac{d}{dx}\frac{\partial G}{\partial y^{(\mathfrak{b})}},\]
also
\[\frac{d^{\mathfrak{b}}}{dx^{\mathfrak{b}}}\frac{\partial\Phi}{\partial y^{(\mathfrak{b})}}=\frac{d^{\mathfrak{b}}}{dx^{\mathfrak{b}}}\frac{\partial G}{\partial y^{(\mathfrak{b}-1)}}+\frac{d^{\mathfrak{b}+1}}{dx^{\mathfrak{b}+1}}\frac{\partial G}{\partial y^{(\mathfrak{b})}}.\]
Setzt man hier für \(\mathfrak{b}\) successive die angegebenen Werthe und addirt die erhaltenen Gleichungen, indem man sie mit dem Factor \((-1)^{\mathfrak{b}}\) multiplicirt, zu den Identitäten
\[\frac{\partial\Phi}{\partial y}=\frac{d}{dx}\frac{\partial G}{\partial y}, \quad (-1)^n\frac{d^n}{dx^n}\frac{\partial\Phi}{\partial y^{(n)}}=(-1)^n\frac{d^n}{dx^n}\frac{\partial G}{\partial y^{(n-1)}},\]
so heben sich rechts alle Glieder paarweise weg, und man erhält das Resultat
\[Q(\Phi)=Q\left(\frac{dG}{dx}\right)=0, \quad Q(f)=Q(H). \tag{22}\]
Der Ausdruck \(Q(f)\) enthält daher, da \(H\) von \(y^{(n)}\) frei ist, auch \(y^{(2n-1)}\) nicht, wenn in ihm \(y^{(2n)}\) nicht vorkommt. Im Allgemeinen wird \(y^{(2n-2)}\) in dem Ausdruck \(Q(H)\) auftreten; ist es nicht der Fall, so kann die soeben für \(f\) durchgeführte Schlussreihe auf den Ausdruck \(H\) angewandt werden und man erhält
\[\int Hdx=G_1[x,y,\ldots y^{(n-2)}]+\int H_1[x,y,\ldots y^{(n-2)}]dx,\]
\[Q(f)=Q(H)=Q(H_1).\]
Die Grösse \(Q(f)\) enthält dann keine höhere als die \((2n-4)^{\mathrm{te}}\) Ableitung von \(y\); ist sie auch von dieser frei, so kann man dasselbe Verfahren fortsetzen. Die höchste in dem Ausdruck \(Q(f)\) vorkommende Ableitung von \(y\) ist daher stets von gerader Ordnung, etwa \(y^{(2m)}\); dann hat man
\[\begin{aligned} J={}&G[x,y,\ldots y^{(n-1)}]+\sum_{\mathfrak{a}}^{1,n-m-1}G_{\mathfrak{a}}[x,y,\ldots y^{(n-\mathfrak{a}-1)}] \\ &+\int H_{n-m-1}[x,y,\ldots y^{(m)}]dx, \end{aligned} \tag{23}\]
\[Q(f)=Q(H)=\cdots=Q(H_{n-m-1}),\]
und die Ausdrücke \(G,H,G_1,H_1,\ldots G_{n-m-1},H_{n-m-1}\) können mit Hülfe von \(n-m\) Quadraturen hergestellt werden.

In dem besonderen Falle \(m=0\) hätte man
\[Q(f)=Q(H_{n-1})=\frac{\partial H_{n-1}}{\partial y};\]
wenn daher die Grösse \(Q(f)\) identisch verschwindet, so ist \(H_{n-1}\) von \(y\) frei, und die Gleichung (23) ergiebt \NFolio{K}{208}\[J=G[x,y,\ldots y^{(n-1)}]+\sum_{\mathfrak{a}}^{1,n-1}G_{\mathfrak{a}}[x,y,\ldots y^{(n-\mathfrak{a}-1)}] +\int H_{n-1}(x)dx; \tag{24}\]
\(f[x,y,\ldots y^{(n)}]\) ist daher der vollständige Differentialquotient der rechten Seite nach \(x\). Damit ist bewiesen, dass die Identität
\[Q(f)=0 \tag{25}\]
die \Example{32}Integrabilitätsbedingung darstellt; wenn sie vorausgesetzt wird, ist die Function \(f\) unbeschränkt integrabel, und ihr Integral ist in der Gleichung (24) explicite dargestellt. Das Problem, das Integral \(J\) bei vorgeschriebenen Werthen der Grössen \(y,y',\ldots y^{(n-1)}\) an den Endpunkten zu einem Extremum zu machen, verliert offenbar seinen Sinn, weil \(J\) durch diese Werthe schon bestimmt ist.

Dass die Gleichung (25) auch eine nothwendige Bedingung der Integrabilität der Function \(f\) ist, lehren die Schlüsse, welche zu der Gleichung (22) führten.

\Sect{52}

Führt man als Parameter \(t\) die Bogenlänge ein, so gilt die Gleichung
\[x'^2+y'^2=1.\]
Differenzirt man dieselbe \((m-1)\)mal nach \(t\), so ergiebt sich
\[x'x^{(m)}+y'y^{(m)}+\cdots=0 \tag{26}\]
und die weggelassenen Glieder enthalten nur Ableitungen von niedrigerer als der \(m^{\mathrm{ten}}\) Ordnung. Ist daher z. B. \(x'\) von Null verschieden, so sind die Grössen \(x'',x''',\ldots x^{(m)}\) durch die Grössen \(y',y'',\ldots y^{(m)}\) rational ausdrückbar, und das umgekehrte gilt, wenn \(y'\) nicht verschwindet. Man setze ferner
\[\omega=\int_0^t(x'y''-x''y')dt=\int_0\frac{x'y''-x''y'}{x'^2+y'^2}dt\text{\Sic{K-47}}=\operatorname{arctg}\frac{y'}{x'}\bigg|_0^t;\]
dann ist
\[\omega'=x'y''-x''y'\]
die Krümmung der Curve positiv oder negativ genommen, je nachdem der Krümmungsradius zur Richtung wachsender \(t\) ebenso oder entgegengesetzt liegt, wie die \(+y\)-Axe zur \(+x\)-Axe; \(\omega\) ist daher der Winkel, den die Richtung wachsender \(t\) beschreibt, \NFolio{K}{209}positiv oder negativ genommen, je nachdem diese Richtung im positiven oder negativen Sinne sich dreht, und man hat, wenn \(x'_0=\cos\alpha\), \(y'_0=\sin\alpha\) gesetzt wird, die Gleichungen
\[x'=\cos(\omega+\alpha),\quad y'=\sin(\omega+\alpha).\]
Weiter ergiebt die Gleichung für \(\omega'\), wenn man differenzirt,
\[\omega^{(m-1)}=-y'x^{(m)}+x'y^{(m)}+\cdots, \tag{27}\]
und die weggelassenen Glieder sind von derselben Beschaffenheit, wie in der Gleichung (26). Bestimmt man aus dieser und der Gleichung (27) die Grössen \(x^{(m)}\), \(y^{(m)}\), so ist die Determinante der Coëfficienten \(+1\); durch die Grössen \(\omega,\omega',\ldots\omega^{(m-1)}\) sind daher die Grössen \(x',x'',\ldots x^{(m)}\), \(y',y'',\ldots y^{(m)}\) in eindeutiger Weise bestimmt. Haben die ersteren Grössen für zwei von demselben Punkte ausgehende Bogenelemente dieselben Werthe, so haben die Elemente eine \Example{5}Berührung \(m^{\mathrm{ter}}\) oder eine \Example{50}Osculation \((m-1)^{\mathrm{ter}}\) Ordnung; man nennt daher die Grösse \(\omega^{(\mathfrak{a})}\), d. h. den \((\mathfrak{a}-1)^{\mathrm{ten}}\) Differentialquotienten der Krümmung nach der Bogenlänge, eine \emph{Osculationsinvariante} \(\mathfrak{a}^{\mathrm{ter}}\) Ordnung. Dieselbe Eigenschaft, durch Uebereinstimmung die Berührung bis zu einer gewissen Ordnung zu garantiren, haben im speciellen Falle, dass \(x'\) längs eines Bogens nicht verschwindet, auch z. B. die Grössen
\[\frac{dy}{dx},\quad \frac{d^2y}{dx^2},\ldots;\]
stimmen sie bis zur \(m^{\mathrm{ten}}\) Ableitung überein, so hat man eine Osculation \((m-1)^{\mathrm{ter}}\) Ordnung.

Die Gleichung (26) im Falle \(m=2n\) sei
\[x'x^{(2n)}+y'y^{(2n)}+\cdots=0; \tag{28}\]
wir stellen sie mit den Gleichungen der Extremale
\[P=Q=0\]
zusammen, welche in der Form
\[\begin{aligned} \frac{\partial^2F}{\partial x^{(n)}\partial x^{(n)}}x^{(2n)} +\frac{\partial^2F}{\partial x^{(n)}\partial y^{(n)}}y^{(2n)}+\cdots&=0,\\ \frac{\partial^2F}{\partial y^{(n)}\partial x^{(n)}}x^{(2n)} +\frac{\partial^2F}{\partial y^{(n)}\partial y^{(n)}}y^{(2n)}+\cdots&=0 \end{aligned} \tag{29}\]
geschrieben werden können, indem nur Glieder weggelassen werden, welche \(x^{(2n)}\) und \(y^{(2n)}\) nicht enthalten. Denkt man sich letztere Grössen durch eine dieser Gleichungen und die Gleichung (28) bestimmt, so ist die Determinante der Coëfficienten einer der Ausdrücke \NFolio{K}{210}\[\begin{vmatrix} x'&y'\\[6pt] \dfrac{\partial^2F}{\partial x^{(n)}\partial x^{(n)}}&\dfrac{\partial^2F}{\partial x^{(n)}\partial y^{(n)}} \end{vmatrix},\quad \begin{vmatrix} x'&y'\\[6pt] \dfrac{\partial^2F}{\partial y^{(n)}\partial x^{(n)}}&\dfrac{\partial^2F}{\partial y^{(n)}\partial y^{(n)}} \end{vmatrix}.\]
Differenzirt man nun die Identität (8) (§ 48) nach \(x^{(n)}\) und \(y^{(n)}\), so ergiebt sich
\[x'\frac{\partial^2F}{\partial x^{(n)}\partial x^{(n)}} +y'\frac{\partial^2F}{\partial x^{(n)}\partial y^{(n)}}=0,\]
\[x'\frac{\partial^2F}{\partial y^{(n)}\partial x^{(n)}} +y'\frac{\partial^2F}{\partial y^{(n)}\partial y^{(n)}}=0.\]
Es giebt daher, und zwar auch dann, wenn \(t\) nicht gerade die Bogenlänge ist, eine längs der Curve stets endliche Grösse \(F_1\), für welche die Gleichungen
\[\frac{\partial^2F}{\partial x^{(n)}\partial x^{(n)}}=y'^2F_1, \quad \frac{\partial^2F}{\partial x^{(n)}\partial y^{(n)}}=-x'y'F_1, \quad \frac{\partial^2F}{\partial y^{(n)}\partial y^{(n)}}=x'^2F_1\]
bestehen; hat man speciell \(x=t\), so ist einfach
\[F_1=\frac{\partial^2f}{\partial y^{(n)}\partial y^{(n)}}.\]
Mit diesen Werthen der zweiten Ableitungen von \(F\) werden die obigen beiden Determinanten
\[-y'(x'^2+y'^2)F_1, \quad +x'(x'^2+y'^2)F_1,\]
also wenn \(t\) die Bogenlänge bedeutet
\[-y'F_1, \quad +x'F_1.\]
Da nun mindestens eine der Grössen \(x'\), \(y'\) von Null verschieden ist, so gilt dasselbe von mindestens einer jener Determinanten, wenn die Voraussetzung eingeführt wird, dass \(F_1\) nicht verschwinde. Alsdann erhält man aus zweien der Gleichungen (28), (29) für \(x^{(2n)}\), \(y^{(2n)}\) Ausdrücke, deren Zähler die Grössen
\[x,x',\ldots x^{(2n-1)},\quad y,y',\ldots y^{(2n-1)} \tag{30}\]
enthalten, und regulär sind, wenn dies von \(F\) für das in der Reihe (30) enthaltene Argumentsystem \(x,x',\ldots x^{(n)}\), \(y,y',\ldots y^{(n)}\) gilt. Ist für letzteres \(F_1\) von Null verschieden, so sind auch die für \(x^{(2n)}\), \(y^{(2n)}\) erhaltenen Ausdrücke
\[\begin{aligned} x^{(2n)}&=\Phi[x,x',\ldots x^{(2n-1)},y,y',\ldots y^{(2n-1)}],\\ y^{(2n)}&=\Psi[x,x',\ldots x^{(2n-1)},y,y',\ldots y^{(2n-1)}] \end{aligned} \tag{31}\]
an der betrachteten Stelle (30) regulär. Fügt man die Gleichungen
\[\frac{dx^{(\mathfrak{a})}}{dt}=x^{(\mathfrak{a}+1)},\quad \frac{dy^{(\mathfrak{a})}}{dt}=y^{(\mathfrak{a}+1)}\quad (\mathfrak{a}=0,1,\ldots 2n-2) \tag{32}\]
\NFolio{K}{211}hinzu, so hat man im Ganzen \(4n\) Differentialgleichungen erster Ordnung zur Bestimmung der Grössen (30), auf welche die allgemeinen Sätze des § 27 angewendet werden können.

Ein reguläres Stück einer Extremale \(\mathfrak C\), auf welchem \(F_1\) nicht verschwindet, bestimmt eine Lösung des erhaltenen Gleichungssystemes von speciellem Charakter, wenn noch die Gleichungen
\[\begin{aligned} \varphi_1&=x'^2+y'^2-1=0,\\ \varphi_{\mathfrak{a}}&=x'x^{(\mathfrak{a})}+y'y^{(\mathfrak{a})}+\cdots=0,\quad (\mathfrak{a}=2,3,\ldots 2n-1) \end{aligned} \tag{33}\]
festgesetzt werden, welche durch die Formel
\[\frac{d\varphi_{\mathfrak{a}}}{dt}=\varphi_{\mathfrak{a}+1}\text{\Sic{K-95}}\]
verknüpft sind. Diese Relationen gelten für irgend ein Integralsystem der Gleichungen (31), (32) allgemein, wenn sie z. B. für die Stelle \(t=0\) vorausgesetzt werden:
\[\varphi_{\mathfrak{a}}\bigg|^0=0,\quad \mathfrak{a}=1,2,\ldots 2n-1. \tag{34}\]
Da nämlich aus dem System (31) die Gleichung (28) oder
\[\varphi_{2n}=0\]
folgt, so ist \(\varphi_{2n-1}\) constant; aus der letzten Gleichung (34) folgt daher allgemein
\[\varphi_{2n-1}=\frac{d\varphi_{2n-2}}{dt}=0,\]
also ist auch \(\varphi_{2n-2}\) constant. Hieraus folgt dasselbe für \(\varphi_{2n-3}\) aus der vorletzten jener Gleichungen, u. s. f. Man kann nun nach § 27 das betrachtete Stück der Extremale \(\mathfrak C\) in eine \(4n\)-fache Mannigfaltigkeit von anderen Extremalenstücken einbetten, welche durch Gleichungen von der Form
\[x=X[t,x_0,x'_0,\ldots y_0^{(2n-1)}]\]
\[y=Y[t,x_0,x'_0,\ldots y_0^{(2n-1)}]\]
dargestellt erscheinen; die Functionen \(X\), \(Y\) sind regulär, wenn die Argumente ein dem Bogen \(\mathfrak C\) zugehöriges Werthsystem bilden. Auf diesen Curven ist aber \(t\) im Allgemeinen nicht die Bogenlänge; das wird erst erreicht, indem man die \(4n\) Integrationsconstanten
\[x_0,x'_0,\ldots x_0^{(2n-1)},\quad y_0,y'_0,\ldots y_0^{(2n-1)}\]
den \(2n-1\) Gleichungen (34) unterwirft. Sind diese und damit die Gleichungen (33) erfüllt, so bleiben noch \(2n+1\) Constante \NFolio{K}{212}willkürlich, z. B. wenn \(x'_0\) auf der Curve \(\mathfrak C\) nicht verschwindet, eins der Grössensysteme
\[x_0,y_0,y'_0,\ldots y_0^{(2n-1)};\quad x_0,y_0,\frac{dy}{dx}\bigg|^0,\ldots \frac{d^{2n-1}y}{dx^{2n-1}}\bigg|^0.\]
Man kann daher den Bogen der Curve \(\mathfrak C\), indem man die ersten \(n+1\) dieser Grössen festhält, einbetten in eine Schar von Extremalen, welche durch den Punkt 0 gehen und in ihm die ersten \(n-1\) Osculationsinvarianten mit \(\mathfrak C\) gemein haben, während die folgenden \(n\) Invarianten als willkürliche Constante in der Umgebung der Werthe, welche sie für die Curve \(\mathfrak C\) haben, verfügbar bleiben. Bezeichnen wir diese \(n\) Constanten durch \(a,b,\ldots k\), ihre Werthe für die Curve \(\mathfrak C\) durch \(\alpha,\beta,\ldots\kappa\), so erscheint die Curve \(\mathfrak C\) als Individuum einer Schar
\[x=\xi(t,a,b,\ldots k),\quad y=\eta(t,a,b,\ldots k) \tag{35}\]
und die Grössen
\[\xi\bigg|^0,\frac{\partial\xi}{\partial t}\bigg|^0,\ldots \frac{\partial^{n-1}\xi}{\partial t^{n-1}}\bigg|^0, \eta\bigg|^0,\frac{\partial\eta}{\partial t}\bigg|^0,\ldots \frac{\partial^{n-1}\eta}{\partial t^{n-1}}\bigg|^0\]
sind, da \(t\) die vom Punkte 0 gemessene Bogenlänge ist, von \(a,b,\ldots k\) unabhängig, so dass die Gleichungen
\[\xi_a\bigg|^0=\xi'_a\bigg|^0=\cdots=\xi_a^{(n-1)}\bigg|^0= \eta_a\bigg|^0\cdots\eta_a^{(n-1)}\bigg|=0\text{\Sic{K-96}} \tag{36}\]
gelten und gültig bleiben, wenn man \(a\) durch irgend eine der Grössen \(b,c,\ldots k\) ersetzt.

\Sect{53}

Es seien 0, 1, 2 drei in der Richtung wachsender \(t\) auf einander folgende Punkte der Curve \(\mathfrak{C}\), 3 ein veränderlicher, dem Argument \(t\) zugehöriger Punkt einer beliebigen Curve (35), längs deren das Integral \(\overline{J}_{03}\) gebildet werde; dann ist offenbar
\[\frac{\partial\overline{J}_{03}}{\partial t} =F(\xi,\xi',\ldots\eta^{(n)})\bigg|^3\]
oder nach § 48 (7)
\[\frac{\partial\overline{J}_{03}}{\partial t} =\sum_{\mathfrak{a}}^{1,n}\bigl[P_{\mathfrak{a}}\xi^{(\mathfrak{a})}+Q_{\mathfrak{a}}\eta^{(\mathfrak{a})}\bigr]\bigg|^3;\]
ferner erhält man
\[\frac{\partial\overline{J}_{03}}{\partial a} =\int_0^3 dt\left(\frac{\partial F}{\partial x}\xi_a+ \frac{\partial F}{\partial x'}\xi'_a+\cdots+ \frac{\partial F}{\partial y^{(n)}}\eta_a^{(n)}\right),\]
\NFolio{K}{213}wobei unter den Functionszeichen \(P\), \(Q\), \(F\) die Werthe (35) zu substituiren sind. Integrirt man in der letzten Gleichung partiell nach der Methode des § 48, so ergiebt sich
\[\frac{\partial\overline{J}_{03}}{\partial a} =\sum_{\mathfrak{a}}^{1,n}\bigl[P_{\mathfrak{a}}\xi_a^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}\eta_a^{(\mathfrak{a}-1)}\bigr]\bigg|_0^3 +\int_0^3(P\xi_a+Q\eta_a)\,dt,\]
also mit Rücksicht auf die Gleichungen der Extremalen und die Formeln (36)
\[\frac{\partial\overline{J}_{03}}{\partial a} =\sum_{\mathfrak{a}}^{1,n}\bigl[P_{\mathfrak{a}}\xi_a^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}\eta_a^{(\mathfrak{a}-1)}\bigr]\bigg|^3, \tag{37}\]
wobei natürlich \(a\) durch \(b,c,\ldots k\) ersetzt werden kann. Diese Formel bleibt in manchen Fällen auch dann noch gültig, wenn nicht alle eingeführten Voraussetzungen erfüllt sind, z. B. die Extremalen im Punkte 0 singulär sind. Unsere fernere Argumentation benutzt aber nur diese Gleichung selbst, so dass dieselbe in den bezeichneten Fällen nur verificirt zu werden braucht, um die folgende Theorie anwendbar zu machen.

Sind die Grössen \(t,a,b,\ldots k\) differenzirbare Functionen einer Variablen \(\tau\), so folgt aus den letzten Gleichungen
\[\begin{aligned} \frac{d\overline{J}_{03}}{d\tau} &=\sum_{\mathfrak{a}}^{1,n}\Bigl\{ P_{\mathfrak{a}}\left(\xi^{(\mathfrak{a})}\frac{dt}{d\tau}+\xi_a^{(\mathfrak{a}-1)}\frac{da}{d\tau}+\cdots\right) +Q_{\mathfrak{a}}\left(\eta^{(\mathfrak{a})}\frac{dt}{d\tau}+\eta_a^{(\mathfrak{a}-1)}\frac{da}{d\tau}+\cdots\right) \Bigr\}\\ &=\sum_{\mathfrak{a}}^{1,n}\left(P_{\mathfrak{a}}\frac{dx^{(\mathfrak{a}-1)}}{d\tau} +Q_{\mathfrak{a}}\frac{dy^{(\mathfrak{a}-1)}}{d\tau}\right)\bigg|^3 . \end{aligned} \tag{38}\]

Jetzt seien die Punkte 1 und 2 durch eine Curve \(\mathfrak{L}\) verbunden, welche in ihnen die Curve \(\mathfrak{C}\) berührt und durch folgende Voraussetzungen näher charakterisirt wird. Die \(n-1\) ersten Osculationsinvarianten \(\omega,\omega',\ldots\omega^{(n-2)}\) stimmen in den Punkten 1 und 2 mit denen der Curve \(\mathfrak{C}\) überein und sind längs der Curve \(\mathfrak{L}\) Functionen \(\varphi(\tau)\) im Sinne des § 17. Zu jedem Element der Curve \(\mathfrak{L}\) giebt es ein entsprechendes zwischen 1 und 2 liegendes der Curve \(\mathfrak{C}\), in welchem die Coordinaten des Anfangspunktes und die \(n\) ersten Osculationsinvarianten von denen des ersteren Elementes um Differenzen abweichen, welche dem absoluten Betrage nach unterhalb einer positiven Constante \(\varepsilon\) liegen. Wenn dann die Determinante
\[\Delta=\frac{\partial(\xi,\eta,\omega,\omega',\ldots\omega^{(n-2)})} {\partial(t,a,b,\ldots k)}\]
längs der Curve \(\mathfrak{C}\) zwischen den Punkten 1 und 2 überall von Null verschieden ist, so sagen wir, die Extremalen (35) bilden \NFolio{K}{214}ein \emph{Feld} des Bogens 12. Hat man die durch den Punkt 0 gehenden Extremalen vermittelst eines Parameters \(s\) dargestellt, und ist für das betrachtete Stück der Curve \(\mathfrak{C}\)
\[\left(\frac{dx}{ds}\right)^2+\left(\frac{dy}{ds}\right)^2>0,\]
so ist \(\partial t/\partial s\) endlich und von Null verschieden. Da nun
\[\Delta=\frac{\partial(\xi,\eta,\omega,\ldots)}{\partial(s,a,b,\ldots)} \frac{\partial s}{\partial t},\]
so bleibt der Inhalt der eingeführten Voraussetzung derselbe, wenn \(t\) nicht die Bogenlänge bedeutet.

In der folgenden Argumentation behalten wir jedoch für \(t\) seine bisherige Bedeutung als Bogenlänge bei.

Bilden die Extremalen (35) ein Feld, so kann man über die Argumente \(t,a,b,\ldots k\) so verfügen, dass die Grössen \(x,y,\omega,\omega',\ldots\omega^{(n-2)}\) irgend ein vorgeschriebenes System von Werthen \(\mathfrak{S}\) annehmen, welches von einem auf dem Bogen 12 erreichten hinreichend wenig verschieden ist, z. B. so wenig, dass die Differenzen entsprechender Grössen absolut kleiner als \(\varepsilon_0\) sind; geht das System \(\mathfrak{S}\) stetig in ein der Curve \(\mathfrak{C}\) selbst angehöriges über, so nehmen \(a,b,\ldots k\) die Werthe \(\alpha,\beta,\ldots\kappa\) an. Nimmt man daher die oben eingeführte Grösse \(\varepsilon\) kleiner als \(\varepsilon_0\) an, und lässt den Punkt 3 längs der Curve \(\mathfrak{L}\) laufen, so kann man immer eine der Schar
\[x=\xi(t,a,b,\ldots k),\quad y=\eta(t,a,b,\ldots k)\]
angehörige Extremale 03 construiren, welche mit der Curve \(\mathfrak{L}\) in einer Berührung \((n-1)^{\mathrm{ter}}\) Ordnung steht. Dann sei \(\tau\) der vom Punkte 1 ab gerechnete Bogen der Curve \(\mathfrak{L}\); nach § 52 hat man die Gleichungen
\[\begin{gathered} x'=\frac{dx}{d\tau},\quad x''=\frac{d^2x}{d\tau^2},\ldots x^{(n-1)}=\frac{d^{n-1}x}{d\tau^{n-1}},\\ y'=\frac{dy}{d\tau},\quad y''=\frac{d^2y}{d\tau^2},\ldots y^{(n-1)}=\frac{d^{n-1}y}{d\tau^{n-1}}, \end{gathered} \tag{39}\]
so dass sich für \(\mathfrak{a}=1,2,3,\ldots n-1\) ergiebt:
\[\frac{dx^{(\mathfrak{a}-1)}}{d\tau}=\frac{d^{\mathfrak{a}}x}{d\tau^{\mathfrak{a}}},\quad \frac{dy^{(\mathfrak{a}-1)}}{d\tau}=\frac{d^{\mathfrak{a}}y}{d\tau^{\mathfrak{a}}}.\]
Nun sind, da \(\Delta\) nicht verschwindet, die Grössen \(t,a,b,\ldots k\) reguläre Functionen von \(x,y,\omega,\ldots\omega^{(n-2)}\) in der Umgebung der dem Bogen 12 und der Curve \(\mathfrak{C}\) zugehörigen Werthsysteme, mithin \NFolio{K}{215}auch Functionen \(\varphi(\tau)\) im Sinne des § 17; die Formel (38) kann also angewandt werden, und ergiebt mit Rücksicht auf die letzten Gleichungen (39)
\[\begin{aligned} \frac{d\overline{J}_{03}}{d\tau} &=\sum_{\mathfrak{a}}^{1,n-1}\bigl[P_{\mathfrak{a}}x^{(\mathfrak{a})}+Q_{\mathfrak{a}}y^{(\mathfrak{a})}\bigr] +P_n\frac{dx^{(n-1)}}{d\tau} +Q_n\frac{dy^{(n-1)}}{d\tau},\\ &=\sum_{\mathfrak{a}}^{1,n-1}\bigl[P_{\mathfrak{a}}x^{(\mathfrak{a})}+Q_{\mathfrak{a}}y^{(\mathfrak{a})}\bigr] +P_n\frac{d^n x}{d\tau^n} +Q_n\frac{d^n y}{d\tau^n}. \end{aligned}\]
Setzt man daher
\[F=F(x,x',\ldots y^{(n)}),\quad \overline{F}=F\left(x,\frac{dx}{d\tau},\ldots\frac{d^n y}{d\tau^n}\right),\]
\[p=x^{(n)},\quad q=y^{(n)},\quad \overline{p}=\frac{d^n x}{d\tau^n},\quad \overline{q}=\frac{d^n y}{d\tau^n}\]
und benutzt die Identität (7) des § 48, so folgt
\[\frac{d\overline{J}_{03}}{d\tau} =F+\frac{\partial F}{\partial p}(\overline{p}-p) +\frac{\partial F}{\partial q}(\overline{q}-q).\]
Andererseits erhält man für das längs der Curve \(\mathfrak{L}\) gebildete Integral \(J_{32}\)
\[\frac{dJ_{32}}{d\tau}=-\overline{F};\]
somit folgt:
\[\frac{d(\overline{J}_{03}+J_{32})}{d\tau} =F-\overline{F}+\frac{\partial F}{\partial p}(\overline{p}-p) +\frac{\partial F}{\partial q}(\overline{q}-q)=\mathscr{E}. \tag{40}\]
Nun geht die Extremale 03 in \(\mathfrak{C}\) über, wenn diese mit der Curve \(\mathfrak{L}\) eine Osculation \((n-2)^{\mathrm{ter}}\) Ordnung hat, also z. B. wenn der Punkt 3 die Lagen 1 und 2 annimmt; Anfangs- und Endwerth der Grösse \(\overline{J}_{03}+J_{32}\) sind daher folgende:
\[\overline{J}_{03}+J_{32}\bigg|^{\tau_1} =\overline{J}_{01}+J_{12}\]
\[\overline{J}_{03}+J_{32}\bigg|^{\tau_2} =\overline{J}_{01}+\overline{J}_{12}=\overline{J}_{02}.\]
Daraus folgt, dass die Differenz
\[\overline{J}_{03}+J_{32}\bigg|_{\tau_1}^{\tau_2}=\overline{J}_{12}-J_{12}\]
dasselbe Vorzeichen wie die Grösse \(\mathscr{E}\) hat, wenn diese für alle zum Vergleich herangezogenen Curven \(\mathfrak{L}\) ein festes Vorzeichen besitzt, ohne jemals in der ganzen Länge einer solchen Curve zu verschwinden. Dann liefert die Curve \(\mathfrak{C}\) ein Maximum oder \NFolio{K}{216}Minimum des Integrals \(J\) gegenüber allen Curven \(\mathfrak{L}\), je nachdem \(\mathscr{E}\) positiv oder negativ ist. Dass übrigens das Vorzeichen der Grösse \(\mathscr{E}\) fest ist, folgt schon daraus, dass \(F_1\) als von Null verschieden vorausgesetzt ist. Da nämlich \(\overline{p}-p\) und \(\overline{q}-q\) kleine Grössen sind, so kann man entwickeln
\[\begin{aligned} \overline{F}=F&+\frac{\partial F}{\partial p}(\overline{p}-p) +\frac{\partial F}{\partial q}(\overline{q}-q) +\frac12\left(\frac{\partial^2F}{\partial p^2}\right)_m(\overline{p}-p)^2\\ &+\left(\frac{\partial^2F}{\partial p\,\partial q}\right)_m (\overline{p}-p)(\overline{q}-q) +\frac12\left(\frac{\partial^2F}{\partial q^2}\right)_m(\overline{q}-q)^2, \end{aligned}\]
wobei das angeheftete \(m\) bedeutet, dass für \(p\) und \(q\) ein gewisses System von Werthen
\[p_m=p+\theta(\overline{p}-p),\quad q_m=q+\theta(\overline{q}-q)\]
zu nehmen ist, in welchen \(\theta\) zwischen \(-1\) und \(+1\) liegt. Da nun aber
\[\frac{\partial^2F}{\partial p^2}=y'^2F_1,\quad \frac{\partial^2F}{\partial p\,\partial q}=-x'y'F_1,\quad \frac{\partial^2F}{\partial q^2}=x'^2F_1,\]
so ergiebt die Gleichung (40)
\[\mathscr{E}=-\frac12(F_1)_m\{y'(\overline{p}-p)-x'(\overline{q}-q)\}^2.\]

\Sect{54}

Wenn der zweite Factor des für \(\mathscr{E}\) erhaltenen Ausdrucks verschwindet, so lehrt die Gleichung
\[\omega^{(n-1)}=x'y^{(n)}-y'x^{(n)}+\cdots=x'q-y'p+\cdots,\]
da die weggelassenen Glieder nur Ableitungen von höchstens \((n-1)^{\mathrm{ter}}\) Ordnung enthalten, dass die Grösse \(\omega^{(n-1)}\) für die Curve \(\mathfrak{L}\) und die Extremale 03 denselben Werth hat, die Curven also eine Berührung \(n^{\mathrm{ter}}\) Ordnung haben. Dies kann aber jedenfalls nicht längs der ganzen Curve \(\mathfrak{L}\) überall eintreten. Denn ist in dem betrachteten Punkte 3 z. B. \(x'\) von Null verschieden, so kann von den Grössensystemen
\[\frac{dy}{dx},\frac{d^2y}{dx^2},\ldots\frac{d^{\mathfrak{a}}y}{dx^{\mathfrak{a}}}; \quad \omega,\omega',\ldots\omega^{(\mathfrak{a}-1)}, \tag{41}\]
für jeden Werth von \(\mathfrak{a}\) das erste in eindeutiger Weise durch das zweite ausgedrückt werden; ebenso das zweite durch das erste abgesehen von der Vieldeutigkeit der Grösse
\[\omega=\operatorname{arctg}\frac{dy}{dx}\bigg|_0^3,\]
\NFolio{K}{217}und die Functionaldeterminante
\[\frac{\partial(\omega,\omega',\ldots\omega^{(n-2)})} {\partial\left(\frac{dy}{dx},\frac{d^2y}{dx^2},\ldots\frac{d^{n-1}y}{dx^{n-1}}\right)}\]
ist von Null verschieden. Setzt man daher für die Umgebung der betrachteten Stelle \(x=t\), so unterscheiden sich die Determinanten
\[\Delta= \frac{\partial(x,y,\omega,\omega',\ldots\omega^{(n-2)})} {\partial(x,a,b,c,\ldots k)} = \frac{\partial(y,\omega,\omega',\ldots\omega^{(n-2)})} {\partial(a,b,\ldots k)}\]
und
\[\frac{\partial\left(y,\frac{dy}{dx},\ldots\frac{d^{n-1}y}{dx^{n-1}}\right)} {\partial(a,b,\ldots k)}\]
nur um einen endlichen, von Null verschiedenen Factor, und die letztere ist von Null verschieden. Wenn man daher den Ausdruck
\[y=\eta(x,a,b,\ldots k)\]
\(n\)mal nach \(x\) differenzirt, so kann man die Constanten \(a,b,\ldots k\) eliminiren, und erhält eine für alle Extremalen des Feldes gültige Differentialgleichung
\[y^{(n)}=\Phi[x,y,y',\ldots y^{(n-1)}], \tag{42}\]
deren rechte Seite jedenfalls in der Umgebung des für die betrachtete Abscisse \(x\) auf der Curve \(\mathfrak{C}\) erhaltenen Werthsystemes ihrer Argumente regulär ist; dieses Werthsystem werde durch \(\mathfrak{S}\) bezeichnet. Der Gleichung (42) müsste auch die Curve \(\mathfrak{L}\) genügen, wenn sie mit der Extremale 03 überall eine Berührung \(n^{\mathrm{ter}}\) Ordnung hätte; die Extremalen des Feldes geben aber für den betrachteten Werth von \(x\) den Grössen \(y,y',\ldots y^{(n-1)}\) willkürlich vorgeschriebene Werthe in der Nähe des Systemes \(\mathfrak{S}\), stellen also das allgemeine Integral der Gleichung (42) dar. Da nun auch auf der Curve \(\mathfrak{L}\) das Grössensystem \(y,y',\ldots y^{(n-1)}\) in der Nähe der Stelle \(\mathfrak{S}\) liegt, so muss diese Curve an der betrachteten Stelle mit einem Bogen einer Extremale des Feldes zusammenfallen. Da ferner die Grössen \(\omega,\omega',\ldots\omega^{(n-2)}\) sich auf der Curve \(\mathfrak{L}\) stetig ändern, so kann diese nicht aus Stücken verschiedener Extremalen des Feldes zusammengesetzt sein, und kann, da sie auch im Punkte 1 die Curve \(\mathfrak{C}\) in der \(n^{\mathrm{ten}}\) Ordnung berührt, von letzterer nicht verschieden sein.

Die Grösse \(\mathscr{E}\) ist daher für jede von \(\mathfrak{C}\) verschiedene Curve \(\mathfrak{L}\) von Null verschieden, wenn dies längs der Curve \(\mathfrak{C}\) von der \NFolio{K}{218}Grösse \(F_1\) gilt. Ein von Singularitäten freier Bogen einer Extremale liefert also, wenn erstens ein Feld existirt, zweitens die Grösse \(F_1\) nicht verschwindet, gegenüber den Curven \(\mathfrak{L}\) ein Extremum. Dieses entspricht bei den eingeführten Voraussetzungen dem schwachen Extremum des § 17; auf das Analogon des starken würde man kommen, wenn nur die Grössen \(\omega,\omega',\ldots\omega^{(n-2)}\) auf den Curven \(\mathfrak{L}\) und \(\mathfrak{C}\) benachbarte Werthe hätten.

Dass nun eine Extremale wenigstens stückweise stets mit einem Felde umgeben werden kann, lehrt folgende Betrachtung. Ist z. B. \(x'_0\) von Null verschieden, so kann man zufolge der Beziehung zwischen den Grössensystemen (41) für \(a,b,\ldots k\) die für \(x=t\) gebildeten Grössen
\[y_0^{(n)}=\frac{d^ny}{dx^n}\bigg|^0,\quad y_0^{(n+1)}=\frac{d^{n+1}y}{dx^{n+1}}\bigg|^0,\ldots y_0^{(2n-1)}=\frac{d^{2n-1}y}{dx^{2n-1}}\bigg|^0\]
einführen; die Grösse \(\Delta\) ist dann in der Nähe der Stelle 0 von Null verschieden, wenn dies für die Determinante
\[\frac{\partial(y,y',\ldots y^{(n-1)})} {\partial(y_0^{(n)},y_0^{(n+1)},\ldots y_0^{(2n-1)})}\]
gilt. Dass diese aber nicht identisch verschwindet, sieht man aus den Taylor'schen Entwickelungen
\[y=\sum_{\mathfrak{a}}^{0,\infty}y_0^{(\mathfrak{a})}\frac{(x-x_0)^{\mathfrak{a}}}{\mathfrak{a}!},\quad y^{(\mathfrak{b})}=\sum_{\mathfrak{a}}^{0,\infty}y_0^{(\mathfrak{b}+\mathfrak{a})}\frac{(x-x_0)^{\mathfrak{a}}}{\mathfrak{a}!},\]
welche zeigen, dass in ihr die niedrigste Potenz des Arguments \(x-x_0\) folgenden Coëfficienten hat:
\[\left| \begin{array}{cccc} \dfrac1{n!}&\dfrac1{(n+1)!}&\cdots&\dfrac1{(2n-1)!}\\[6pt] \dfrac1{(n-1)!}&\dfrac1{n!}&\cdots&\dfrac1{(2n-2)!}\\[6pt] \vdots&\vdots&&\vdots\\[6pt] \dfrac1{1!}&\dfrac1{2!}&\cdots&\dfrac1{n!} \end{array} \right|.\]
Dass diese Grösse nicht verschwindet, ist leicht zu zeigen und folgt indirect daraus, dass es möglich ist, eine ganze rationale Function \((2n-1)^{\mathrm{ten}}\) Grades so zu bestimmen, dass sie nebst ihren Ableitungen bis zur \((n-1)^{\mathrm{ten}}\) Ordnung an zwei Stellen gegebene Werthe annimmt.

Damit ist gezeigt, dass ein hinreichend kleines Stück einer Extremale, auf welchem \(F_1\) von Null verschieden ist, immer ein Extremum der definirten Art liefert.

\NFolio{K}{219}\textbf{Beispiel. Aufgabe XII (§ 50).} Ist \(t\) die Bogenlänge, so ist \(F\) der Krümmungsradius, und die früher für \(P_2\), \(Q_2\) abgeleiteten Ausdrücke ergeben
\[p\frac{\partial F}{\partial p}+q\frac{\partial F}{\partial q} =x''\frac{\partial F}{\partial x''}+y''\frac{\partial F}{\partial y''}=-F.\]
Setzt man ferner
\[\overline{F}=\frac{(x'^2+y'^2)^2}{x'\overline{q}-y'\overline{p}},\]
so folgt
\[\overline{p}\frac{\partial F}{\partial p} +\overline{q}\frac{\partial F}{\partial q} =-\frac{F^2}{\overline{F}},\]
also
\[\mathscr{E}=-\frac{F^2}{\overline{F}}+F-\overline{F}+F =-\frac{(F-\overline{F})^2}{\overline{F}}.\]
Nun stellt das Integral \(J\) die zu untersuchende Fläche positiv genommen nur dann dar, wenn der Krümmungsradius \(F\) positiv und endlich bleibt; dann gilt dasselbe von \(\overline{F}\), da \(\overline{F}-F\) eine kleine Grösse ist; \(\mathscr{E}\) ist also negativ. Man hat ferner die Gleichung
\[\frac{\partial^2F}{\partial p^2} =\frac{2y'^2}{(x'y''-x''y')^3} =2y'^2F^3,\quad F_1=2F^3,\]
so dass \(F_1\) zwischen zwei auf einander folgenden Rückkehrpunkten der Cykloide positiv ist.

Eine zweifach unendliche Schar durch einen Punkt gehender Extremalen erhält man in folgender Weise. Im Coordinatensystem \(\overline{x},\overline{y}\) wird durch die Gleichungen
\[\overline{x}=a(t-\sin t),\quad \overline{y}=a(1-\cos t) \tag{43}\]
eine Cykloide dargestellt, welche durch das Rollen eines Kreises auf der \(\overline{x}\)-Axe entsteht, und im Coordinatenanfangspunkte 0 einen Rückkehrpunkt besitzt. Jetzt setze man
\[x=\overline{x}\cos b-\overline{y}\sin b,\quad y=\overline{x}\sin b+\overline{y}\cos b, \tag{44}\]
dann beschreibt der Punkt \((x,y)\) eine Cykloide, deren Basis eine beliebige durch den Anfangspunkt 0 gehende Gerade ist, und es ergiebt sich
\[x=a\{\sin(b-t)+t\cos b-\sin b\},\]
\[y=a\{-\cos(b-t)+t\sin b+\cos b\},\]
\[\frac{dx}{dy}= \frac{\cos b\,\dfrac{d\overline{x}}{dt}-\sin b\,\dfrac{d\overline{y}}{dt}} {\sin b\,\dfrac{d\overline{x}}{dt}+\cos b\,\dfrac{dy}{dt}\text{\Sic{K-48}}} =\tg\left(\frac{t}{2}-b\right),\]
\NFolio{K}{220}\[\omega=-\frac{t}{2}\text{\Sic{K-97}}.\]
Diese Ausdrücke \(x,y,\omega\) führen zu folgender Gleichung für \(\Delta\):
\[-\Delta= \frac{\partial\left(x,y,\dfrac{t}{2}\right)}{\partial(t,a,b)}\text{\Sic{K-98}}\]
\[\left| \begin{array}{ccc} -a\cos(b-t)+a\cos b & -a\sin(b-t)+a\sin b & \frac12\\ \sin(b-t)+t\cos b-\sin b & -\cos(b-t)+t\sin b+\cos b & 0\\ a\cos(b-t)-at\sin b-a\cos b & a\sin(b-t)+at\cos b-a\sin b & -1 \end{array} \right|\]
\[= \left| \begin{array}{cc} \sin(b-t)+t\cos b-\sin b & -\cos(b-t)+t\sin b+\cos b\\ -\cos(b-t)+\cos b-t\sin b & -\sin(b-t)+\sin b+t\cos b \end{array} \right|\text{\Sic{K-99}}.\]
Diese Determinante braucht man nur für eine specielle Extremale zu untersuchen; setzt man z. B. \(b=0\), so erhält man
\[-\Delta=t^2-2(1-\cos t)=4\left\{\left(\frac{t}{2}\right)^2-\sin^2\frac{t}{2}\right\},\]
also eine positive Grösse, sobald \(t\) von Null verschieden ist. Zu beachten ist aber, dass den Werthen \(t=0\), \(t=2\pi\) singuläre Punkte der Extremale entsprechen; es muss also, um auf das Eintreten des Extremums schliessen zu können, erstens die Formel (37) nach einer an sie geknüpften Bemerkung verificirt werden, was mit Hülfe der Formeln (43), (44) sehr leicht durchzuführen ist; zweitens muss man sich auf Bögen beschränken, welche nicht bis an den Punkt \(t=2\pi\) heranreichen. Für einen Cykloidenbogen zwischen zwei auf einander folgenden Rückkehrpunkten zeigen dann die durchgeführten Rechnungen auf Grund der allgemeinen Theorie, dass er wirklich ein Minimum der Fläche \(J\) liefert gegenüber allen Curven, welche mit ihm Endpunkte und Endtangenten gemein haben, und sich bezüglich ihrer Tangenten und Krümmungsradien von dem Cykloidenbogen hinreichend wenig unterscheiden.

\Sect{55}

Eine verallgemeinerte isoperimetrische Aufgabe liegt vor, wenn das Integral \(J\) zum Extremum gemacht werden soll, während der Werth eines anderen von derselben Form
\[K=\int G[x,x',\ldots x^{(n)},y,y',\ldots y^{(n)}]\,dt\]
\NFolio{K}{221}vorgeschrieben ist; dabei habe \(G\) dieselben Eigenschaften, welche für \(F\) vorausgesetzt wurden und die Identität (3) hervorriefen. Insbesondere seien die Grössen \(G_1\), \(R=R_0\), \(R_1,\ldots R_n\), \(S=S_0\), \(S_1,\ldots S_n\) ebenso aus der Function \(G\) gebildet, wie \(F_1\), \(P_0,\ldots Q_n\) aus \(F\), so dass die Identitäten
\[G=\sum_{\mathfrak{a}}^{1,n}\bigl[R_{\mathfrak{a}}x^{(\mathfrak{a})}+S_{\mathfrak{a}}y^{(\mathfrak{a})}\bigr],\]
\[R=R_0=\sum_{\mathfrak{a}}^{0,n}(-1)^{\mathfrak{a}}\frac{d^{\mathfrak{a}}}{dt^{\mathfrak{a}}}\frac{\partial G}{\partial x^{(\mathfrak{a})}}, \quad S=S_0=\sum_{\mathfrak{a}}^{0,n}(-1)^{\mathfrak{a}}\frac{d^{\mathfrak{a}}}{dt^{\mathfrak{a}}}\frac{\partial G}{\partial y^{(\mathfrak{a})}}\]
bestehen. Das gesuchte Extremum kann, wenn dieselben Stetigkeitseigenschaften der gesuchten Curve wie in § 48 verlangt werden, nur geliefert werden durch Stücke der Extremalen des Integrals \(J+\lambda K\), wobei \(\lambda\) eine Constante bedeutet, also durch Curven, welche den Gleichungen
\[P+\lambda R=0,\quad Q+\lambda S=0\]
genügen und bei willkürlichen Werthen von \(\lambda\) im Allgemeinen von \(2n+1\) Constanten abhängen. Dies lehrt die Argumentation des § 32 mit einer sehr leichten Modification; ein anderer auf allgemeineren Principien beruhender Beweis wird in § 58 gegeben werden.

Um hinreichende Bedingungen des Extremums abzuleiten, nehmen wir an, durch den Punkt 0 gehe eine \((n+1)\)fache Schar von Extremalen, welche durch die Gleichungen
\[x=\xi(t,a,b,\ldots k,\lambda),\quad y=\eta(t,a,b,\ldots k,\lambda)\]
dargestellt werden, 1 und 2 seien wie in § 53 zwei Punkte einer bestimmten dieser Extremalen, welche durch \(\mathfrak{C}\) bezeichnet werde, und \(\mathfrak{L}\) eine Curve 12, welche dem der Curve \(\mathfrak{C}\) angehörigen Bogen 12 in derselben Weise wie in § 53 benachbart ist, und ausserdem die Gleichung
\[K_{12}=\overline{K}_{12} \tag{45}\]
ergiebt, wobei links über \(\mathfrak{L}\), rechts über \(\mathfrak{C}\) integrirt wird. Ist 03 eine Extremale der Schar, längs deren die Integrale \(\overline{J}_{03}\), \(\overline{K}_{03}\) gebildet sind, ist ferner 3 ein Punkt der Curve \(\mathfrak{L}\), und sind \(a,b,\ldots k,\lambda\) Functionen der Grösse \(\tau\), welche dieselbe Bedeutung habe wie in § 53, so hat man an Stelle der Gleichung (38) \NFolio{K}{222}\[\begin{aligned} \frac{d\overline{J}_{03}}{d\tau} &=\sum_{\mathfrak{a}}^{1,n}\left[P_{\mathfrak{a}}\frac{dx^{(\mathfrak{a}-1)}}{d\tau} +Q_{\mathfrak{a}}\frac{dy^{(\mathfrak{a}-1)}}{d\tau}\right]\bigg|^3\\ &\quad+\int_0^3dt\left(P\frac{dx}{d\tau}+Q\frac{dy}{d\tau}\right), \end{aligned} \tag{46}\]
und analog
\[\begin{aligned} \frac{d\overline{K}_{03}}{d\tau} &=\sum_{\mathfrak{a}}^{1,n}\left[R_{\mathfrak{a}}\frac{dx^{(\mathfrak{a}-1)}}{d\tau} +S_{\mathfrak{a}}\frac{dy^{(\mathfrak{a}-1)}}{d\tau}\right]\bigg|^3\\ &\quad+\int_0^3dt\left(R\frac{dx}{d\tau}+S\frac{dy}{d\tau}\right). \end{aligned} \tag{47}\]

Wir bestimmen nun die Extremale 03 durch die Forderung, dass sie nicht nur zur Curve \(\mathfrak{L}\) dieselbe geometrische Beziehung haben soll, wie in § 53, sondern ausserdem der Grösse \(\overline{K}_{03}+K_{32}\), deren letzter Summand sich auf \(\mathfrak{L}\) bezieht, einen constanten Werth geben soll. Das ist möglich, wenn längs der Curve \(\mathfrak{C}\), abgesehen vom Punkte 0, die Functionaldeterminante
\[\Delta^0= \frac{\partial(\xi,\eta,\omega,\omega',\ldots\omega^{(n-2)},\overline{K}_{03})} {\partial(t,a,b,\ldots k,\lambda)}\]
von Null verschieden ist. Dann kann man nämlich die Grössen \(\xi,\eta,\omega,\ldots\omega^{(n-2)},\overline{K}_{04}\), welche zu irgend einer zwischen 1 und 2 liegenden Stelle 4 der Curve \(\mathfrak{C}\) gehören, durch Abänderung der Argumente \(t,a,\ldots k,\lambda\) um beliebig gegebene Beträge wachsen lassen, so lange diese gewisse Grenzen nicht überschreiten; z. B. kann man, wenn der Punkt 3 auf der Curve \(\mathfrak{L}\) dem Punkte 4 benachbart ist, die Grössen \(\xi,\ldots\omega^{(n-2)}\) in die entsprechenden, auf der Curve \(\mathfrak{L}\) zum Punkte 3 gehörigen, \(\overline{K}_{04}\) aber in den benachbarten Werth \(\overline{K}_{03}=\overline{K}_{01}+K_{13}\) übergehen lassen, in welchem sich der erste Summand auf \(\mathfrak{C}\), der zweite auf \(\mathfrak{L}\) bezieht. Alsdann ist \(\mathfrak{C}\) der Gleichung (45) zufolge Anfangs- und Endlage der Extremale 03, und man erhält
\[\frac{d(\overline{K}_{03}+K_{32})}{d\tau} =\frac{d\overline{K}_{03}}{d\tau} -G\left(x,\frac{dx}{d\tau},\ldots\frac{d^ny}{d\tau^n}\right)\bigg|^3=0. \tag{48}\]

Multiplicirt man diesen Ausdruck mit \(\lambda\) und addirt ihn zu dem analogen, mit \(J\) gebildeten, so ergiebt sich den Gleichungen (46), (47) zufolge, indem die Bezeichnungen des § 53 gelten, \NFolio{K}{223}\[\begin{aligned} \frac{d(\overline{J}_{03}+J_{32})}{d\tau} &=F+\lambda G +\frac{\partial(F+\lambda G)}{\partial p}(\overline{p}-p) +\frac{\partial(F+\lambda G)}{\partial q}(\overline{q}-q)\\ &\quad-\overline{F}-\lambda\overline{G} =\mathscr{E}^0. \end{aligned}\]
Die rechte Seite dieser Gleichung ist der oben definirte Ausdruck \(\mathscr{E}\), gebildet für die Function \(F+\lambda G\) an Stelle von \(F\); hat derselbe ein festes Vorzeichen, so gilt dasselbe von der Differenz \(J_{12}-\overline{J}_{12}\). Ist ferner \(F_1+\lambda G_1\) längs der Curve \(\mathfrak{C}\) von Null verschieden, so verschwindet \(\mathscr{E}^0\) nach § 54 nur dann längs der ganzen Curve \(\mathfrak{L}\), wenn ausser den Gleichungen (39) noch folgende gelten
\[\frac{d^nx}{d\tau^n}=x^{(n)},\quad \frac{d^ny}{d\tau^n}=y^{(n)};\]
dann hat man für \(\mathfrak{a}=1,2,\ldots n-1\)
\[\omega_t^{(\mathfrak{a}-1)}\frac{dt}{d\tau} +\omega_a^{(\mathfrak{a}-1)}\frac{da}{d\tau} +\cdots+\omega_\lambda^{(\mathfrak{a}-1)}\frac{d\lambda}{d\tau} =\omega_t^{(\mathfrak{a}-1)}\]
nebst zwei weiteren Gleichungen, die entstehen, wenn man in der letzten \(\omega^{(\mathfrak{a}-1)}\) durch \(\xi\) und \(\eta\) ersetzt. Ferner ist nach (48)
\[\frac{d\overline{K}_{03}}{d\tau} =-\frac{dK_{32}}{d\tau} =G(x,x',\ldots x^{(n)},y,\ldots y^{(n)}) =\frac{\partial\overline{K}_{03}}{\partial t}.\]
Diese Gleichung giebt, wenn man sie in der Form
\[\frac{\partial\overline{K}_{03}}{\partial t}\frac{dt}{d\tau} +\frac{\partial\overline{K}_{03}}{\partial a}\frac{da}{d\tau} +\cdots =\frac{\partial\overline{K}_{03}}{\partial t}\]
schreibt, zusammen mit den \(n+1\) vorhergehenden \(n+2\) lineare homogene Gleichungen für die Grössen
\[\frac{dt}{d\tau}-1,\quad \frac{da}{d\tau},\frac{db}{d\tau},\ldots\frac{d\lambda}{d\tau},\]
deren Determinante \(\Delta^0\), also von Null verschieden ist. Diese Grössen verschwinden also, d. h. \(\mathfrak{C}\) und \(\mathfrak{L}\) fallen zusammen, wenn \(\mathscr{E}^0\) überall verschwindet.

Hinreichende Bedingungen dafür, dass der Bogen 12 das gesuchte Extremum liefere, bestehen also darin, dass \(\Delta^0\) von Null verschieden, und \(\mathscr{E}^0\) von festem Vorzeichen sei; erstere Grösse kann auch hier mit einem beliebigen Parameter \(t\) gebildet werden.

\textbf{Aufgabe XIII.} Die Gleichgewichtsfigur einer ebenen elastischen Feder bei gegebenen Endpunkten und Endtangenten zu bestimmen, wenn die potentielle Energie, auf die Einheit der Bogenlänge bezogen, durch das Quadrat der Krümmung gemessen wird.

\NFolio{K}{224}Die gegebene Länge der Feder ist
\[K=\int\sqrt{x'^2+y'^2}\,dt,\]
die Energie, wenn \(\rho\) den Krümmungsradius bedeutet,
\[J=\int\frac{\sqrt{x'^2+y'^2}}{\rho^2}\,dt;\]
dabei ist
\[\rho^2=\frac{(x'^2+y'^2)^3}{(x'y''-x''y')^2}, \quad F+\lambda G=\sqrt{x'^2+y'^2}\left(\frac1{\rho^2}+\lambda\right).\]
Da \(x\) und \(y\) in den Integranden nicht vorkommen, hat man für die Extremalen des Integrals \(J+\lambda K\) nach § 50 die beiden ersten Integrale
\[P_1+\lambda R_1=a,\quad Q_1+\lambda S_1=b;\]
da ferner
\[P_2+\lambda R_2 =\frac{\partial(F+\lambda G)}{\partial x''} =-\frac{2y'(x'y''-x''y')}{(x'^2+y'^2)^{5/2}},\]
\[Q_2+\lambda S_2 =\frac{\partial(F+\lambda G)}{\partial y''} =\frac{2x'(x'y''-x''y')}{(x'^2+y'^2)^{5/2}},\]
so ergiebt die Identität (7) oder
\[F+\lambda G=(P_1+\lambda R_1)x'+(Q_1+\lambda S_1)y' +(P_2+\lambda R_2)x''+(Q_2+\lambda S_2)y''\]
mit Berücksichtigung des Ausdruckes für \(\rho^2\) die Gleichung
\[\left(\frac1{\rho^2}+\lambda\right)\sqrt{x'^2+y'^2} =ax'+by'+\frac{2\sqrt{x'^2+y'^2}}{\rho^2},\]
\[\lambda-\frac{ax'+by'}{\sqrt{x'^2+y'^2}}=\frac1{\rho^2},\]
oder, wenn \(\alpha\) und \(\omega\) dieselbe Bedeutung wie in § 52 haben, und \(ds\) das Bogenelement ist,
\[\lambda-a\cos(\omega+\alpha)-b\sin(\omega+\alpha) =\frac1{\rho^2}=\left(\frac{d\omega}{ds}\right)^2, \tag{49}\]
\[ds=\frac{d\omega}{\sqrt{\lambda-a\cos(\omega+\alpha)-b\sin(\omega+\alpha)}}. \tag{50}\]
Da nun
\[x=\int\cos(\omega+\alpha)\,ds,\quad y=\int\sin(\omega+\alpha)\,ds,\]
so ergiebt sich
\[x=x_0+\int_\alpha^{\omega+\alpha} \frac{\cos\omega\,d\omega}{\sqrt{\lambda-a\cos\omega-b\sin\omega}},\]
\NFolio{K}{225}\[y=y_0+\int^{\omega+\alpha} \frac{\sin\omega\,d\omega}{\sqrt{\lambda-a\cos\omega-b\sin\omega}}\text{\Sic{K-78}}.\]
Diese Gleichungen stellen eine Schar von Extremalen dar, welche vom Punkte 0 mit constanter Richtung ausgehen, also, wenn man \(\lambda,a,b\) variabel lässt, eine Schar von der in der allgemeinen Theorie verlangten Beschaffenheit. Als Parameter \(t\) erscheint die Grösse \(\omega\) selbst; man hat daher
\[\Delta^0= \frac{\partial(x,y,\omega,\overline{K}_{03})}{\partial(\omega,a,b,\lambda)} = \frac{\partial(x,y,\overline{K}_{03})}{\partial(a,b,\lambda)}\]
und aus der Formel (50) ergiebt sich
\[\overline{K}_{03}= \int_\alpha^{\omega+\alpha}\frac{d\omega}{\sqrt{\lambda-a\cos\omega-b\sin\omega}}=s.\]
Die Berechnung von \(\Delta^0\) bietet offenbar keine Schwierigkeit dar; setzt man
\[\sqrt{\lambda-a\cos\omega-b\sin\omega}=\psi,\]
\[A=\int_\alpha^{\omega+\alpha}\frac{\cos^2\omega\,d\omega}{\psi^3},\quad B=\int_\alpha^{\omega+\alpha}\frac{\sin\omega\cos\omega\,d\omega}{\psi^3},\quad C=\int_\alpha^{\omega+\alpha}\frac{\sin^2\omega\,d\omega}{\psi^3},\]
\[M=\int_\alpha^{\omega+\alpha}\frac{\cos\omega\,d\omega}{\psi^3},\quad N=\int_\alpha^{\omega+\alpha}\frac{\sin\omega\,d\omega}{\psi^3},\]
so ist
\[-8\Delta^0= \begin{vmatrix} A&B&M\\ B&C&N\\ M&N&A+C \end{vmatrix} = \begin{vmatrix} A&B&M\\ B&C&N\\ M&N&0 \end{vmatrix} +(A+C)(AC-B^2).\]
Die Grösse \(\mathscr{E}^0\) ist negativ, da
\[\frac{\partial^2(F+\lambda G)}{\partial q^2} =\frac{\partial^2(F+\lambda G)}{\partial y''\,\partial y''} =\frac{2x'^2}{(x'^2+y'^2)^{5/2}}\]
positiv ist; es ist also ein Minimum der potentiellen Energie und damit stabiles Gleichgewicht vorhanden, wenn die Gleichung \(\Delta^0=0\) längs der Feder nur die Wurzel \(t=0\) besitzt.

Die gewöhnliche Gleichung der elastischen Curve erhält man, wenn mittelst der Gleichungen \NFolio{K}{226}\[c=\sqrt{a^2+b^2},\quad a=c\cos\beta,\quad b=c\sin\beta,\]
\[\overline{x}=x\cos\beta+y\sin\beta,\quad \overline{y}=-x\sin\beta+y\cos\beta\]
ein neues rechtwinkeliges Coordinatensystem eingeführt wird; offenbar ergiebt sich
\[\overline{x}-\overline{x}_0= \int_\alpha^{\omega+\alpha} \frac{\cos(\omega-\beta)\,d\omega}{\sqrt{\lambda-c\cos(\omega-\beta)}},\]
\[\overline{y}-\overline{y}_0= \int_\alpha^{\omega+\alpha} \frac{\sin(\omega-\beta)\,d\omega}{\sqrt{\lambda-c\cos(\omega-\beta)}}.\]
Das zweite Integral ist auszurechnen und \(\overline{x}\) erscheint als elliptisches Integral zweiter Gattung mit dem Argument \(\overline{y}\). Man kann auch sagen, dass die Coordinatentransformation den allgemeinen Fall auf den speciellen, in welchem \(b=0\) ist, zurückführt; in letzterem sind die Integrale \(B\) und \(N\) durch elementare Functionen auszudrücken.

Beiläufig erhält man, wenn man die Gleichung (49) nach \(s\) differenzirt,
\[\bigl[a\sin(\omega+\alpha)-b\cos(\omega+\alpha)\bigr]\frac{d\omega}{ds} =-\frac2{\rho^3}\frac{d\rho}{ds},\]
oder, da \(\rho\,d\omega=ds\),
\[a\sin(\omega+\alpha)-b\cos(\omega+\alpha) =a\frac{dy}{ds}-b\frac{dx}{ds} =-\frac2{\rho^2}\frac{d\rho}{ds},\]
also, wenn man integrirt,
\[\frac2{\rho}=ay-bx+\mathrm{const.},\]
eine Gleichung, die eine Haupteigenschaft der elastischen Curve ausdrückt.

\setcounter{footnote}{0}\PaperStart{8}{Die allgemeinsten Probleme der Variationsrechnung bei einer einzigen unabhängigen Variablen}
\NFolio{K}{227}\PartTitle{Siebenter Abschnitt.}{Die allgemeinsten Probleme der Variationsrechnung bei einer einzigen unabhängigen Variablen.}

\Sect{56}

Das Problem des zweiten und dritten Abschnitts kann in folgender Weise formulirt werden. Die Grössen \(z\) und \(y\) sollen als Functionen von \(x\) so bestimmt werden, dass die Gleichung
\[\frac{dz}{dx}=f\left(x,y,\frac{dy}{dx}\right)\]
besteht, und, wenn die Werthe der Unbekannten für \(x=x_0\) und \(x=x_1\) durch die Suffixe 0 und 1 bezeichnet werden, bei gegebenen Werthen \(y_0,z_0,y_1\) die Grösse \(z_1\) ein Extremum wird. Aehnlich verlangt das isoperimetrische Problem, unter Voraussetzung der Gleichungen
\[\frac{dz}{dx}=f\left(x,y,\frac{dy}{dx}\right),\qquad \frac{du}{dx}=g\left(x,y,\frac{dy}{dx}\right)\]
und bei gegebenen Werthen \(y_0,z_0,u_0,u_1,y_1\) die Grösse \(z_1\) zu einem Extremum zu machen. Die Aufgabe des sechsten Abschnitts für \(n=2\) kann so ausgesprochen werden, dass die Gleichungen
\[\frac{dz}{dx}=f\left(x,y,u,\frac{du}{dx}\right),\qquad \frac{dy}{dx}=u\]
vorgeschrieben, die Werthe \(y_0,y_1,u_0,u_1,z_0\) gegeben sind, und wiederum \(z_1\) ein Extremum werden soll. Ein den aufgeführten verwandtes, aber den bisherigen Methoden nicht zugängliches Problem erhält man, wenn ein Integral, dessen Integrand von \NFolio{K}{228}der Länge der gesuchten Curve abhängt, zum Extremum gemacht werden soll; z. B. das Integral
\[\omega=\int_{x_0}^{x_1}f\left(x,y,\frac{dy}{dx},\sigma\right)\text{\Sic{K-75}},\]
wobei gesetzt ist
\[\sigma=\int_{x_0}^{x_1}dx\sqrt{1+\left(\frac{dy}{dx}\right)^2}\text{\Sic{K-76}};\]
offenbar sind die Gleichungen
\[\frac{d\omega}{dx}=f\left(x,y,\frac{dy}{dx},\sigma\right),\qquad \left(\frac{d\sigma}{dx}\right)^2=1+\left(\frac{dy}{dx}\right)^2\]
gegeben, und die Werthe \(y_0,y_1,\omega_0,\sigma_0\) vorgeschrieben, während \(\omega_1\) zu einem Extremum gemacht werden soll, \(\sigma_1\) aber keiner Beschränkung unterliegt.

Alle diese Aufgaben sind specielle Fälle der folgenden sehr allgemeinen. Es seien \(y_0,y_1,\ldots y_{n-1}\) unbekannte Functionen von \(x\), welche den \(r+1\) Gleichungen
\[\psi_{\mathfrak{a}}\left(x,y_0,y_1,\ldots y_{n-1}, \frac{dy_0}{dx},\frac{dy_1}{dx},\ldots\frac{dy_{n-1}}{dx}\right)=0 \quad(\mathfrak{a}=0,1,\ldots r)\]
unterworfen sind. Die Werthe der Grössen \(y_0,y_1,y_2,\ldots y_{n-1}\) seien für \(x=x_0\) gegeben, ebenso die Werthe einiger von ihnen für \(x=x_1\). Dann sollen die unbekannten Functionen so bestimmt werden, dass der Werth von \(y_0\) für \(x=x_1\) ein Extremum wird. Denkt man sich längs der gesuchten Mannigfaltigkeit \(x,y_0,\ldots y_{n-1}\) als eindeutige Functionen eines Parameters \(t\) dargestellt, und schreibt \(y_n\) für \(x\), so sind die obigen Gleichungen in der Form
\[\varphi_{\mathfrak{a}}(y_0,y_1,\ldots y_n,y'_0,y'_1,\ldots y'_n)=0 \tag{1}\]
enthalten; die Functionen \(\varphi_{\mathfrak{a}}\) seien in den Grössen \(y'\) homogen von der Dimension \(q\). Um sicheren Boden zu gewinnen, setzen wir ferner voraus, die Grössen \(y\) seien stetige, mit stetigen ersten und zweiten Ableitungen versehene Functionen des Arguments \(t\); durchläuft letzteres das Intervall von \(t_0\) bis \(t_1\), so seien durch jene Functionen stets solche Werthsysteme
\[y_0,\ldots y_n,\ y'_0,\ldots y'_n \tag{2}\]
definirt, für welche sämmtliche Functionen \(\varphi_{\mathfrak{a}}\) regulär sind; die Gesammtheit dieser Werthsysteme heisse \(\mathfrak{M}\). Setzt man sodann
\NFolio{K}{229}\[\varphi_{\mathfrak{a}\mathfrak{b}}=\frac{\partial\varphi_{\mathfrak{a}}}{\partial y_{\mathfrak{b}}},\qquad \overline{\varphi}_{\mathfrak{a}\mathfrak{b}}=\frac{\partial\varphi_{\mathfrak{a}}}{\partial y'_{\mathfrak{b}}},\]
\[(\mathfrak{a}=0,1,\ldots r,\quad \mathfrak{b}=0,1,\ldots n),\]
so sei die Determinante
\[\sum\!\pm\overline{\varphi}_{00}\overline{\varphi}_{11} \cdots\overline{\varphi}_{rr} =\frac{\partial(\varphi_0,\varphi_1,\ldots\varphi_r)} {\partial(y'_0,y'_1,\ldots y'_r)} \tag{3}\]
für die bezeichneten Werthsysteme (2) von Null verschieden, die Gleichungen (1) also nach \(y'_0,y'_1,\ldots y'_r\) auflösbar. Unter den Grössen \(y_1,\ldots y_r\) seien endlich diejenigen enthalten, deren Werthe für \(t=t_1\) nicht vorgeschrieben sind, etwa die Grössen \(y_{s+1},y_{s+2},\ldots y_r\), so dass allgemein die Relation
\[0\leq s\leq r<n\]
gilt, und im Falle \(r=s\) alle Unbekannten ausser \(y_0\) auch für \(t=t_1\) gegeben sind. Bei dem oben bezeichneten isoperimetrischen Problem hätte man z. B.
\[r=s=1,\quad n=3,\quad z=y_0,\quad u=y_1,\quad y=y_2,\quad x=y_3;\]
beim Problem des Integrals \(\omega\) dagegen
\[s=0,\quad r=1,\quad n=3,\quad \omega=y_0,\quad \sigma=y_1, \quad y=y_2,\quad x=y_3.\]

Allgemein bezeichne jeder der Indices \(\mathfrak{a},\mathfrak{b},\mathfrak{c},\ldots\) fortan eine bestimmte Zahlenreihe, und zwar sei
\[\begin{aligned} \mathfrak{a},\mathfrak{e}&=0,1,\ldots r,\\ \mathfrak{b}&=0,1,\ldots n,\\ \mathfrak{c}&=s+1,s+2,\ldots r,\\ \mathfrak{d}&=r+1,r+2,\ldots n,\\ \mathfrak{g},\mathfrak{f}&=0,1,\ldots s. \end{aligned}\]

Um nun zu untersuchen, ob ein Functionensystem von der angegebenen Beschaffenheit ein Extremum des Werthes von \(y_0\) für \(t=t_1\) ergiebt, ersetzen wir dasselbe durch das System \(y_{\mathfrak{b}}+\Delta y_{\mathfrak{b}}\), für welches in dem ganzen Intervall von \(t_0\) bis \(t_1\) die Gleichungen
\[\varphi_{\mathfrak{a}}(y_{\mathfrak{b}}+\Delta y_{\mathfrak{b}},\ y'_{\mathfrak{b}}+\Delta y'_{\mathfrak{b}})=0, \tag{4}\]
an den Grenzen aber die Gleichungen
\[\left.\Delta y_{\mathfrak{b}}\right|^{t_0}=0,\quad \left.\Delta y_{\mathfrak{d}}\right|^{t_1}=0,\quad \left.\Delta y_1\right|^{t_1}=0,\quad \left.\Delta y_2\right|^{t_1}=\cdots= \left.\Delta y_s\right|^{t_1}=0 \tag{5}\]
bestehen. Die Gleichungen (4) können geschrieben werden
\[\sum_{\mathfrak{b}}^{0,n}\left(\varphi_{\mathfrak{a}\mathfrak{b}}\Delta y_{\mathfrak{b}}+ \overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\Delta y'_{\mathfrak{b}}\right) +[\Delta y_{\mathfrak{b}},\Delta y'_{\mathfrak{b}}]_2=0; \tag{6}\]
\NFolio{K}{230}sind also die Grössen \(\Delta y_{\mathfrak{d}}\) als Functionen von \(t\) gegeben, so sind die Grössen \(\Delta y_0,\Delta y_1,\ldots\Delta y_r\) durch ein System von \(r+1\) Differentialgleichungen erster Ordnung bestimmt, und zwar völlig, da ihre Werthe für \(t=t_0\) gegeben sind; aus den letzten Relationen (5) sieht man, dass, sobald \(s\) von Null verschieden ist, die Grössen \(\Delta y_{\mathfrak{d}}\) nicht völlig willkürliche Functionen von \(t\) sein können, da jene Gleichungen im Allgemeinen nicht zu erwarten sind. Soll das gesuchte Extremum durch die betrachteten Functionen \(y_{\mathfrak{b}}\) geliefert werden, so muss offenbar \(\left.\Delta y_0\right|^{t_1}\) ein festes Vorzeichen besitzen.

Die weitere Argumentation knüpft sich nur an die Gleichungen (5), (6) und beruht darauf, dass die linken Seiten derselben reguläre Functionen der \(4(n+1)\) Grössen \(y,y',\Delta y,\Delta y'\) sind, während der Umstand, dass \(\varphi_{\mathfrak{a}\mathfrak{b}}\) und \(\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\) partielle Ableitungen einer Function \(\varphi_{\mathfrak{a}}\) sind, nicht benutzt wird. Lässt man letztere Voraussetzung fallen, so verallgemeinert sich die oben formulirte Aufgabe beträchtlich, indem Bedingungsdifferentialgleichungen nicht nur für die unbekannten Functionen, sondern theilweise auch für die Incremente gegeben sind, welche jene Functionen beim Uebergang zu benachbarten Mannigfaltigkeiten bestimmter Art erhalten; es werden damit diejenigen Mannigfaltigkeiten definirt, denen gegenüber die ursprüngliche \(\mathfrak{M}\) ein Extremum von \(y_0\) ergeben soll. Solche Probleme mit nicht integrirbaren Bedingungsgleichungen kommen in der Mechanik vor.

Aus den Gleichungen (6) ergeben sich nun, da die Determinante (3) für die in Betracht kommenden Werthsysteme nicht verschwindet, Ausdrücke für \(\Delta y'_0,\Delta y'_1,\ldots\Delta y'_r\) in der Form
\[\Delta y'_{\mathfrak{a}}=[\Delta y_{\mathfrak{b}},\Delta y'_{\mathfrak{d}},y_{\mathfrak{b}}-\eta_{\mathfrak{b}},y'_{\mathfrak{b}}-\eta'_{\mathfrak{b}}]_1=R_{\mathfrak{a}}, \tag{7}\]
wenn \(t=\tau,\ y_{\mathfrak{b}}=\eta_{\mathfrak{b}},\ y'_{\mathfrak{b}}=\eta'_{\mathfrak{b}}\) irgend eine Stelle der Mannigfaltigkeit \(\mathfrak{M}\) ist. Die Reihen \(R_{\mathfrak{a}}\) mögen für alle zwischen \(t_0\) und \(t_1\) liegenden Werthe von \(\tau\) convergiren, wenn die Argumente, gleichviel ob reell oder complex, dem absoluten Betrage nach die positive Constante \(\alpha\) nicht überschreiten; dies kann, da die Argumente \(y_{\mathfrak{b}}-\eta_{\mathfrak{b}},\ y'_{\mathfrak{b}}-\eta'_{\mathfrak{b}}\) stetige Functionen von \(t\) sind, theilweise dadurch erreicht werden, dass zunächst
\[|t-\tau|\leq\beta \tag{8}\]
vorausgesetzt und unter \(\beta\) eine passend gewählte, von \(\tau\) unabhängige positive Constante verstanden wird. Fügt man zu dieser Ungleichung die Forderung
\NFolio{K}{231}\[|\Delta y_{\mathfrak{d}}|\leq\alpha,\qquad |\Delta y'_{\mathfrak{d}}|\leq\alpha, \tag{9}\]
so haben die Reihen \(R_{\mathfrak{a}}\) Werthe, deren absoluter Betrag unter der weiteren Bedingung
\[|\Delta y_{\mathfrak{a}}|<\alpha\]
eine gewisse positive Constante \(\gamma\) nicht überschreitet.

Speciell werde nun gesetzt
\[\Delta y_{\mathfrak{a}}=z_{\mathfrak{a}},\qquad \Delta y_{\mathfrak{d}}=\sum_{\mathfrak{m}}^{0,m}\varepsilon_{\mathfrak{m}} u_{\mathfrak{d}\mathfrak{m}}; \tag{10}\]
dabei seien \(\varepsilon_{\mathfrak{m}}\) reelle oder complexe Constante, \(u_{\mathfrak{d}\mathfrak{m}}\) reelle, zwischen \(t_0\) und \(t_1\) stetige, mit stetigen ersten Ableitungen versehene Functionen von \(t\), welche für \(t=t_0\) und \(t=t_1\) verschwinden, und dem absoluten Betrage nach ebenso wie ihre ersten Ableitungen unter der festen positiven Grenze \(g\) verbleiben. Ist dann \(\zeta\) eine positive Constante, und
\[|\varepsilon_{\mathfrak{m}}|<\zeta<\frac{\alpha}{(m+1)g},\]
so bestehen die Ungleichungen (9); die Reihen \(f_{\mathfrak{a}}(z_0,z_1,\ldots z_r)\), in welche die Ausdrücke \(R_{\mathfrak{a}}\) durch die Substitution (10) übergehen, sind Potenzreihen der Argumente \(z_{\mathfrak{a}},\varepsilon_{\mathfrak{m}}\) mit stetigen Functionen von \(t\) als Coëfficienten, und convergiren, wenn \(t\) dem Intervall (8) angehört, bei der Annahme
\[|z_{\mathfrak{a}}|<\alpha;\]
dabei gelten die Ungleichungen
\[|f_{\mathfrak{a}}(z_0,z_1,\ldots z_r)|<\gamma. \tag{11}\]
Hieraus kann folgender Schluss gezogen werden. Die Grösse \(\alpha\) werde so in zwei positive Summanden zerlegt, dass
\[\alpha=\alpha_1+\alpha_2,\qquad 0<2\alpha_1<\alpha_2.\]
Wenn dann angenommen wird
\[|z_{\mathfrak{a}}|<\alpha_1,\qquad |\overline{z}_{\mathfrak{a}}|<\alpha_1,\qquad |\overline{z}_{\mathfrak{a}}-z_{\mathfrak{a}}|<2\alpha_1, \tag{12}\]
wobei \(z_{\mathfrak{a}}\) und \(\overline{z}_{\mathfrak{a}}\) reelle oder complexe Grössen sein können, so kann man entwickeln
\[f_{\mathfrak{a}}(\overline{z}_0,\overline{z}_1,\ldots\overline{z}_r) =f_{\mathfrak{a}}(z_0,z_1,\ldots z_r) +\sum_{\mathfrak{e}}^{0,r}(\overline{z}_{\mathfrak{a}}-z_{\mathfrak{a}})M_{\mathfrak{a}\mathfrak{e}}\text{\Sic{K-49}},\]
\[M_{\mathfrak{a}\mathfrak{e}}=[\overline{z}_0-z_0,\overline{z}_1-z_1,\ldots \overline{z}_r-z_r]_0,\]
und es bestehen nach einem Fundamentalsatz der Functionentheorie die Ungleichungen
\NFolio{K}{232}\[\frac{1}{\mathfrak{r}_0!\,\mathfrak{r}_1!\ldots} \left|\frac{\partial^{\mathfrak{r}_0+\mathfrak{r}_1+\cdots}f_{\mathfrak{a}}} {\partial z_0^{\mathfrak{r}_0}\partial z_1^{\mathfrak{r}_1}\ldots}\right| <\gamma\alpha_2^{-\mathfrak{r}_0-\mathfrak{r}_1-\cdots}.\]

Die Glieder der Reihen \(M_{\mathfrak{a}\mathfrak{e}}\) sind daher dem absoluten Betrage nach kleiner als die entsprechenden gewisser convergenter, nach positiven Potenzen von \(\dfrac{2\alpha_1}{\alpha_2}\) fortschreitender Reihen mit positiven Gliedern, welche nur von \(\gamma,\alpha_1,\alpha_2\), nicht aber von \(\tau\) abhängen. Es giebt daher eine von \(\tau\) unabhängige Grösse \(\gamma_0\) von der Beschaffenheit, dass bei der Voraussetzung (12) immer
\[|f_{\mathfrak{a}}(\overline{z}_0,\overline{z}_1,\ldots\overline{z}_r) -f_{\mathfrak{a}}(z_0,z_1,\ldots z_r)| <\gamma_0\sum_{\mathfrak{e}}^{0,r}|\overline{z}_{\mathfrak{e}}-z_{\mathfrak{e}}|. \tag{13}\]

Jetzt fixiren wir \(\tau\) irgendwie, zerlegen die Grösse \(\alpha_1\) in zwei positive Summanden, so dass
\[\alpha_1=\alpha_3+\alpha_4,\qquad \alpha_3>0,\quad\alpha_4>0,\]
und bestimmen ein System von Lösungen der Gleichungen (7) oder
\[z'_{\mathfrak{a}}=f_{\mathfrak{a}}(z_0,z_1,\ldots z_r), \tag{14}\]
für welches
\[\left.z_{\mathfrak{a}}\right|^{\tau}=z_{\mathfrak{a}0}=[\varepsilon]_1,\qquad |z_{\mathfrak{a}0}|<\alpha_3. \tag{15}\]
Einem Gedanken von Picard folgend, definiren wir allgemein
\[z_{\mathfrak{a},\mathfrak{n}+1}=z_{\mathfrak{a}0}+\int_{\tau}^t f_{\mathfrak{a}}(z_{0\mathfrak{n}},z_{1\mathfrak{n}},\ldots z_{r\mathfrak{n}})\,dt\]
und nehmen an
\[|t-\tau|<\beta_0<\beta.\]
Dann giebt die Relation (11) zunächst, wenn
\[|z_{\mathfrak{a}\mathfrak{n}}|<\alpha_1 \tag{16}\]
die Folgerung
\[|z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}0}|<\beta_0\gamma;\]
wählt man also \(\beta_0\) so klein, dass
\[\beta_0\gamma<\alpha_4, \tag{17}\]
so folgt mit Rücksicht auf die letzte Relation (15)
\[|z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}0}|<\alpha_4,\qquad |z_{\mathfrak{a},\mathfrak{n}+1}|<\alpha_1,\]
so dass die Beziehung (16) allgemein gilt. Sodann ergiebt die Gleichung
\NFolio{K}{233}\[\begin{aligned} z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}\mathfrak{n}} &=\int_{\tau}^t dt\bigl\{f_{\mathfrak{a}}(z_{0\mathfrak{n}},z_{1\mathfrak{n}},\ldots z_{r\mathfrak{n}})\\ &-f_{\mathfrak{a}}(z_{0,\mathfrak{n}-1},z_{1,\mathfrak{n}-1},\ldots z_{r,\mathfrak{n}-1})\bigr\} \end{aligned}\]
auf Grund der Relationen (13), (16)
\[|z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}\mathfrak{n}}|<\beta_0\gamma_0 \sum_{\mathfrak{e}}^{0,r}|z_{\mathfrak{e}\mathfrak{n}}-z_{\mathfrak{e},\mathfrak{n}-1}|,\]
\[\sum_{\mathfrak{e}}^{0,r}|z_{\mathfrak{e},\mathfrak{n}+1}-z_{\mathfrak{e}\mathfrak{n}}|<(r+1)\beta_0\gamma_0 \sum_{\mathfrak{e}}^{0,r}|z_{\mathfrak{e}\mathfrak{n}}-z_{\mathfrak{e},\mathfrak{n}-1}|.\]
Nimmt man daher weiter an
\[(r+1)\beta_0\gamma_0<1,\]
was offenbar, ebenso wie die Ungleichung (17) erreicht werden kann, indem man unter \(\beta_0\) einen nur von \(\alpha_4,\gamma,\gamma_0\), nicht aber von \(\tau\) abhängigen positiven Werth versteht, so sind die Glieder der Reihe
\[z_{\mathfrak{a}0}+\sum_{\mathfrak{n}}^{0,\infty}(z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}\mathfrak{n}}) \tag{18}\]
dem absoluten Betrage nach kleiner als die entsprechenden einer convergenten geometrischen Progression, deren Verhältniss \((r+1)\beta_0\gamma_0\) ist; die Reihe convergirt also in dem ganzen Gebiet
\[|t-\tau|<\beta_0,\qquad |\varepsilon_{\mathfrak{m}}|<\zeta,\]
in welchem \(\varepsilon_{\mathfrak{m}}\) auch complexe Grössen sein können, gleichmässig.

Da nun die Reihen \(R_{\mathfrak{a}}\) kein von \(\Delta y_{\mathfrak{b}}\) und \(\Delta y'_{\mathfrak{b}}\) freies Glied enthalten, also gesetzt werden kann
\[f_{\mathfrak{a}}(z_0,z_1,\ldots z_r) =[z_0,z_1,\ldots z_r,\varepsilon_0,\varepsilon_1,\ldots\varepsilon_{\mathfrak{m}}]_1\text{\Sic{K-50}},\]
so ist auch
\[f_{\mathfrak{a}}(z_{00},z_{10},\ldots z_{r0})=[\varepsilon]_1\]
und dieselbe Form haben alle Grössen \(z_{\mathfrak{a}\mathfrak{n}}\) mit stetigen Functionen von \(t\) als Coëfficienten; nach dem Weierstrass'schen Doppelreihensatze kann also auch die Reihe (18) in eine einfache Reihe \([\varepsilon]_1\) umgewandelt werden, und aus der gleichmässigen Convergenz bezüglich des Arguments \(t\) folgt, dass bei passender Wahl der Grösse \(\zeta_0\) unter der Voraussetzung
\[|\varepsilon_{\mathfrak{m}}|<\zeta_0,\qquad |t-\tau|<\beta_0 \tag{19}\]
der absolute Werth des Ausdrucks (18) unter einer vorgeschriebenen Grenze, z. B. unter \(\alpha_3\), liegt.

\NFolio{K}{234}Endlich ist klar, dass die Ausdrücke (18) ein System von Integralen der Gleichungen (14) darstellen; bezeichnet man sie nämlich durch \(z_{\mathfrak{a}}\), so hat man offenbar
\[\begin{aligned} z_{\mathfrak{a}}=\lim_{\mathfrak{n}=\infty}z_{\mathfrak{a}\mathfrak{n}} &=z_{\mathfrak{a}0}+\lim_{\mathfrak{n}=\infty}\int_{\tau}^t f_{\mathfrak{a}}(z_{0,\mathfrak{n}-1},z_{1,\mathfrak{n}-1},\ldots z_{r,\mathfrak{n}-1})\,dt\\ &=z_{\mathfrak{a}0}+\int_{\tau}^t f_{\mathfrak{a}}(z_0,z_1,\ldots z_r)\,dt, \end{aligned}\]
womit die ausgesprochene Behauptung erwiesen ist. Die Gleichungen (14) zeigen jetzt, dass auch die Grössen \(z'_{\mathfrak{a}}\) in der Form \([\varepsilon]_1\) darstellbar und stetige Functionen von \(t,\varepsilon_0,\ldots\varepsilon_{\mathfrak{m}}\)\Sic{K-51} sind. Dasselbe gilt auch von \(\partial z_{\mathfrak{a}}:\partial\varepsilon_{\mathfrak{m}}\); denn besteht z. B. in dem Gebiet (19) die Ungleichung
\[\left|\sum_{\mathfrak{n}}^{h,h+k}(z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}\mathfrak{n}})\right|<\sigma,\]
so ist in dieser Summe der Coëfficient von \(\varepsilon_0^{\mathfrak{r}_0}\varepsilon_1^{\mathfrak{r}_1}\ldots\) dem absoluten Betrage nach kleiner als \(\sigma\zeta_0^{-\mathfrak{r}_0-\mathfrak{r}_1-\cdots}\); die Summe der entsprechenden Coëfficienten in allen Ausdrücken \(z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}\mathfrak{n}}\) ist also ebenfalls gleichmässig convergent, wenn \(t\) von \(\tau-\beta_0\) bis \(\tau+\beta_0\) läuft. Die Ableitungen
\[\frac{\partial z_{\mathfrak{a}}}{\partial t},\qquad \frac{\partial z_{\mathfrak{a}}}{\partial\varepsilon_{\mathfrak{m}}},\qquad \frac{\partial}{\partial\varepsilon_{\mathfrak{m}}} \left(\frac{\partial z_{\mathfrak{a}}}{\partial t}\right)\]
existiren also und sind stetig z. B. in der reellen Umgebung der Stelle \(t=\tau,\ \varepsilon_{\mathfrak{m}}=0\); daraus folgt nach einem Satze von Schwarz, dass auch die Ableitung
\[\frac{\partial}{\partial t} \left(\frac{\partial z_{\mathfrak{a}}}{\partial\varepsilon_{\mathfrak{m}}}\right)\]
existirt und der dritten jener Grössen gleich ist. Setzt man also
\[z_{\mathfrak{a}}=\sum_{\mathfrak{m}}^{0,m}v_{\mathfrak{a}\mathfrak{m}}\varepsilon_{\mathfrak{m}}+[\varepsilon]_2,\]
so sind \(v_{\mathfrak{a}\mathfrak{m}}\) stetige, mit stetigen ersten Ableitungen versehene Functionen von \(t\).

Die Voraussetzung (15) ist nun zunächst erfüllt, wenn \(\tau=t_0,\ z_{\mathfrak{a}0}=0\) gesetzt wird; ein Integralsystem von der angegebenen Beschaffenheit existirt also jedenfalls in dem Gebiet
\[t_0\leq t\leq t_0+\beta_0,\qquad |\varepsilon_{\mathfrak{m}}|<\zeta_0\]
\NFolio{K}{235}und giebt für \(t=t_0+\beta_0\) Werthe \(z_{\mathfrak{a}}\), für welche
\[|z_{\mathfrak{a}}|<\alpha_3,\qquad z_{\mathfrak{a}}=[\varepsilon]_1.\]
Setzt man daher \(\tau=t_0+\beta_0\), so gelten die Relationen (15), und man kann das Integralsystem, unbeschadet seiner Eigenschaften, bis zum Werth \(t_0+2\beta_0\) fortsetzen, wobei aber \(\zeta_0\) möglicherweise verkleinert werden muss. Wiederholt man diese Erwägung, so erhält man, da \(\beta_0\) von \(\tau\) unabhängig ist, nach einer endlichen Anzahl von Schritten einen Werth \(\zeta_0\) und ein Integralsystem \(z_{\mathfrak{a}}\), welches in dem ganzen Intervall von \(t_0\) bis \(t_1\) die oben bezeichneten Eigenschaften bei der Annahme \(|\varepsilon_{\mathfrak{m}}|<\zeta_0\) hat; man kann \(z_{\mathfrak{a}}=\Delta y_{\mathfrak{a}}\) setzen, da \(\Delta y_{\mathfrak{a}}\) ebenso wie \(z_{\mathfrak{a}}\) für \(t=t_0\) verschwindet, und die Systeme (7), (14) bei der Annahme (10) zusammenfallen.

Haben so die sämmtlichen Grössen \(\Delta y_{\mathfrak{b}}\) die Gestalt \([\varepsilon]_1\), und erhält irgend eine Grösse \(w\) den Zuwachs \(\Delta w\), wenn man \(y_{\mathfrak{b}}\) durch \(y_{\mathfrak{b}}+\Delta y_{\mathfrak{b}}\) ersetzt, so wollen wir durch \(\delta w\) den Ausdruck bezeichnen, der übrig bleibt, wenn man alle Glieder weglässt, welche in den Grössen \(\varepsilon\) von mindestens zweiter Dimension sind. Danach hat man speciell bei dem oben betrachteten System \(\Delta y\)
\[\delta y_{\mathfrak{d}}=\Delta y_{\mathfrak{d}},\qquad \delta y_{\mathfrak{a}}=\sum_{\mathfrak{m}} v_{\mathfrak{a}\mathfrak{m}}\varepsilon_{\mathfrak{m}};\]
wenn \(\Delta w\) eine Reihe \([\varepsilon]_1\) mit stetigen und differenzirbaren Functionen von \(t\) als Coëfficienten ist, so gilt die Gleichung
\[\frac{d\delta w}{dt}=\delta w'.\]
Die durchgeführten Entwickelungen schaffen eine sichere Grundlage, auf welcher man mit dem Zeichen \(\delta\) an den durch die Gleichungen (1) verbundenen Grössen \(y,y'\) operiren kann, wie mit dem Zeichen der Differentiation nach einem von \(t\) unabhängigen Parameter.

\Sect{57}

Bei der definirten Bedeutung des Zeichens \(\delta\) ergeben die Gleichungen (6)
\[\sum_{\mathfrak{b}}^{0,n}\bigl(\varphi_{\mathfrak{a}\mathfrak{b}}\delta y_{\mathfrak{b}}+\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\delta y'_{\mathfrak{b}}\bigr)=0,\]
also, wenn man mit irgend welchen Factoren \(\mu_{\mathfrak{a}}\) multiplicirt und addirt,
\NFolio{K}{236}\[\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}}\sum_{\mathfrak{b}}^{0,n} \bigl(\varphi_{\mathfrak{a}\mathfrak{b}}\delta y_{\mathfrak{b}}+\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\delta y'_{\mathfrak{b}}\bigr)=0\]
oder nach der für das Zeichen \(\delta\) geltenden Operationsregel
\[0= \sum_{\mathfrak{b}}^{0,n}\delta y_{\mathfrak{b}}\sum_{\mathfrak{a}}^{0,r} \left[ \mu_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{b}}-\frac{d\bigl(\mu_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\bigr)}{dt} \right] +\frac{d}{dt}\sum_{\mathfrak{b}}^{0,n}\delta y_{\mathfrak{b}}\sum_{\mathfrak{a}}^{0,r} \mu_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}. \tag{20}\]
Bestimmen wir nun die \Example{47}Multiplicatoren so, dass
\[\sum_{\mathfrak{a}}^{0,r} \left[ \mu_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{e}}-\frac{d\bigl(\mu_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{e}}\bigr)}{dt} \right]=0, \qquad(\mathfrak{e}=0,1,\ldots, r), \tag{21}\]
so sind hiermit \(r+1\) lineare homogene Differentialgleichungen angesetzt, in welchen die Determinante der Coëfficienten der Grössen \(\mu'_{\mathfrak{a}}\) den Werth
\[\sum\mathord{\pm}\overline{\varphi}_{00}\overline{\varphi}_{11}\cdots \overline{\varphi}_{rr}\]
hat, also nicht verschwindet. Man kann daher \(r+1\) Integralsysteme
\[\mu_{\mathfrak{a}0},\ \mu_{\mathfrak{a}1},\ldots\mu_{\mathfrak{a}r} \tag{22}\]
bestimmen, in denen der zweite Index die Systeme, der erste die Individuen innerhalb eines Systems unterscheidet, und annehmen, dass die Determinante
\[D(\mu)= \left.\sum\mathord{\pm}\mu_{00}\mu_{11}\cdots\mu_{rr}\right|^{t_1}\]
von Null verschieden ist. Dass die Grössen \(\mu\) in dem ganzen Intervall von \(t_0\) bis \(t_1\) stetige Functionen von \(t\) sind, folgt daraus, dass die Gleichungen (21) für die Grössen \(\mu'_{\mathfrak{a}}\) lineare Formen der Argumente \(\mu_{\mathfrak{a}}\) ergeben, deren Coëfficienten in dem bezeichneten Intervall endlich und stetig sind. Die Gleichung (20) ergiebt jetzt
\[0= \sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r} \left[ \mu_{\mathfrak{a}\mathfrak{e}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right] +\frac{d}{dt}\sum_{\mathfrak{b}}^{0,n}\delta y_{\mathfrak{b}}\sum_{\mathfrak{a}}^{0,r} \mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}},\]
\[(\mathfrak{e}=0,1,\ldots r)\]
also auch, indem man von \(t_0\) bis \(t_1\) integrirt,
\[\left. \sum_{\mathfrak{b}}^{0,n}\delta y_{\mathfrak{b}}\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}} \right|_{t_1}^{t_0} = \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r} \left[ \mu_{\mathfrak{a}\mathfrak{e}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right],\]
oder, da die Grössen \(\delta y_{\mathfrak{b}}\) für \(t=t_0\) verschwinden,
\NFolio{K}{237}\[\begin{aligned} -\left. \sum_{\mathfrak{b}}^{0,n}\delta y_{\mathfrak{b}}\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}} \right|^{t_1}&\\ = \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r}& \left[ \mu_{\mathfrak{a}\mathfrak{e}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]. \end{aligned} \tag{23}\]
Setzen wir, um hier die keiner Beschränkung unterworfenen Variationen \(\delta y_{s+1},\delta y_{s+2},\ldots\delta y_r\) aus den \(s+1\) ersten Gleichungen wegzuschaffen,
\[\left.\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{c}}\right|^{t_1}=0, \qquad \left( \begin{gathered} \mathfrak{c}=s+1,\ldots r\\ \mathfrak{g}=0,1,\ldots s \end{gathered} \right), \tag{24}\]
so kann dieser Forderung durch passende Wahl der Grössen (22) stets genügt werden, ohne dass die Determinante \(D(\mu)\) verschwindet, und die ersten \(s+1\) Gleichungen (23) ergeben, da die Grössen \(\delta y_{\mathfrak{d}}\) für \(t=t_1\) verschwinden,
\[\left. \sum_{\mathfrak{f}}^{0,s}\delta y_{\mathfrak{f}}\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{f}} \right|^{t_1} = \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r} \left[ \frac{d\bigl(\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} -\mu_{\mathfrak{a}\mathfrak{g}}\varphi_{\mathfrak{a}\mathfrak{d}} \right]. \tag{25}\]
\[(\mathfrak{g}=0,1,\ldots s)\]

Die Determinante der \((s+1)^2\) Grössen
\[\left.\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{f}}\right|^{t_1} \tag{26}\]
ist von Null verschieden. Denn zunächst gilt dies von der Determinante der \((r+1)^2\) Grössen
\[\left.\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{i}}\right|^{t_1}, \qquad(\mathfrak{e},\mathfrak{i}=0,1,\ldots r), \tag{27}\]
deren Werth offenbar
\[\left. \sum\mathord{\pm}\mu_{00}\mu_{11}\cdots\mu_{rr} \sum\mathord{\pm}\overline{\varphi}_{00}\overline{\varphi}_{11}\cdots \overline{\varphi}_{rr} \right|^{t_1}\]
ist. In dem System (27) verschwinden nun nach (24) die Glieder, in welchen \(\mathfrak{e}\) eine der Zahlen \(0,1,\ldots s\), und \(\mathfrak{i}\) eine der Zahlen \(s+1,s+2,\ldots r\) ist, also, wenn der Index \(\mathfrak{e}\) für die Horizontalreihen constant ist, alle Glieder, welche den ersten \(s+1\) Horizontalreihen und den letzten \(r-s\) Verticalreihen angehören. Die Determinante ist also das Product der beiden Determinanten, welche aus den in den ersten \(s+1\) Horizontal- und Verticalreihen und den in den letzten \(r-s\) Horizontal- und \NFolio{K}{238}Verticalreihen stehenden Gliedern gebildet sind. Erstere ist aber die Determinante der Grössen (26); sie kann also nicht den Werth Null haben. Aus den Gleichungen (25) lassen sich daher die \(s+1\) Grössen \(\delta y_{\mathfrak{f}}\) in folgender Form berechnen:
\[\left.\delta y_{\mathfrak{f}}\right|^{t_1} = \sum_{\mathfrak{g}}^{0,s}c_{\mathfrak{f}\mathfrak{g}}\int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r} \left[ \mu_{\mathfrak{a}\mathfrak{g}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right];\]
wenn man allgemein setzt
\[\nu_{\mathfrak{a}\mathfrak{f}}=\sum_{\mathfrak{g}}^{0,s}c_{\mathfrak{f}\mathfrak{g}}\mu_{\mathfrak{a}\mathfrak{g}}, \quad(\mathfrak{a}=0,\ldots r),\]
so ergiebt sich
\[\left.\delta y_{\mathfrak{f}}\right|^{t_1} = \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r} \left[ \nu_{\mathfrak{a}\mathfrak{f}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]. \tag{28}\]
Dabei bilden die Grössen
\[\nu_{0\mathfrak{f}},\ \nu_{1\mathfrak{f}},\ldots,\nu_{r\mathfrak{f}}\]
ein System von Lösungen der Gleichungen (21), da dies von jedem der Systeme
\[\mu_{0\mathfrak{g}},\ \mu_{1\mathfrak{g}},\ldots,\mu_{r\mathfrak{g}}\]
gilt; multiplicirt man ferner die Gleichungen (24) mit \(c_{\mathfrak{f}\mathfrak{g}}\) und summirt über \(\mathfrak{g}\), so ergiebt sich
\[\left. \sum_{\mathfrak{g}}^{0,s}c_{\mathfrak{f}\mathfrak{g}}\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{c}} \right|^{t_1}=0\]
oder
\[\left. \sum_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{c}}\sum_{\mathfrak{g}} c_{\mathfrak{f}\mathfrak{g}}\mu_{\mathfrak{a}\mathfrak{g}} \right|^{t_1} = \left.\sum_{\mathfrak{a}}\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{c}}\right|^{t_1}=0.\]
Da nun \(\mathfrak{f}\) und \(\mathfrak{g}\) dasselbe Ziffernsystem bedeuten, so bleiben die Gleichungen (24) erhalten, wenn man \(\mu\) durch \(\nu\) ersetzt. Der Vollständigkeit halber setzen wir noch
\[\nu_{\mathfrak{a}\mathfrak{c}}=\mu_{\mathfrak{a}\mathfrak{c}},\quad \nu_{\mathfrak{a}\mathfrak{d}}=\mu_{\mathfrak{a}\mathfrak{d}}\text{\Sic{K-100}}; \qquad \left( \begin{gathered} \mathfrak{c}=s+1,\ldots r\\ \mathfrak{d}=r+1,\ldots n \end{gathered} \right)\]
dann sind die \((r+1)^2\) Grössen \(\nu_{\mathfrak{a}\mathfrak{e}}\) linear durch die \(\mu_{\mathfrak{a}\mathfrak{e}}\) mittelst des Coëfficientensystems
\[\begin{array}{cccccc} c_{00}&c_{01}&\cdots&c_{0s}&0&0\ \cdots\\ c_{10}&c_{11}&\cdots&c_{1s}&0&0\ \cdots\\ \vdots&\vdots&&\vdots&\vdots&\vdots\\ c_{s0}&c_{s1}&\cdots&c_{ss}&0&0\ \cdots\\ 0&0&\cdots&0&1&0\ \cdots\\ 0&0&\cdots&0&0&1\ \cdots\\ \multicolumn{6}{c}{\cdots\quad\cdots\quad\cdots\quad\cdots\quad\cdots} \end{array}\]
\NFolio{K}{239}ausgedrückt, dessen Determinante den Werth
\[\sum\mathord{\pm}c_{00}c_{11}\cdots c_{ss}\]
hat, also bei der Entstehungsweise der Grössen \(c\) von Null verschieden ist. Es ist daher auch die Determinante
\[\left.\sum\mathord{\pm}\nu_{00}\nu_{11}\cdots\nu_{rr}\right|^{t_1}\]
von Null verschieden, und die Grössen \(\nu\) haben alle für die Grössen \(\mu\) vorausgesetzten Eigenschaften.

Die vorgelegte Extremumsaufgabe verlangt nun, dass \(\left.\Delta y_0\right|^{t_1}\) ein festes Vorzeichen habe, wenn alle Grössen \(\Delta y\) für \(t=t_0\), und alle mit Ausnahme von \(\Delta y_0,\Delta y_{s+1},\Delta y_{s+2},\ldots\Delta y_r\) für \(t=t_1\) verschwinden. Bei der im vorigen Paragraphen definirten Abänderung \(\Delta\) verschwinden für \(t=t_1\) die Grössen \(\Delta y_{\mathfrak{d}}\) von selbst; es bleiben also nur die Gleichungen
\[\left.\Delta y_1\right|^{t_1} =\left.\Delta y_2\right|^{t_1} =\cdots =\left.\Delta y_s\right|^{t_1}=0, \tag{29}\]
unter deren Voraussetzung \(\left.\Delta y_0\right|^{t_1}\) ein festes Vorzeichen haben soll. Nun ist nach Definition
\[\Delta y_0=\delta y_0+[\varepsilon]_2, \qquad \Delta y_{\mathfrak{b}}=\delta y_{\mathfrak{b}}+[\varepsilon]_2.\]
Sieht man daher die Grössen \(u\) als fest, die Constanten \(\varepsilon\) als verfügbar an, so lehrt der Satz des § 7, dass aus den Gleichungen
\[\left.\delta y_1\right|^{t_1} =\left.\delta y_2\right|^{t_1} =\cdots =\left.\delta y_s\right|^{t_1}=0, \tag{30}\]
wenn man sie als lineare Relationen zwischen den Grössen \(\varepsilon\) ansieht, die Gleichung
\[\left.\delta y_0\right|^{t_1}=0 \tag{31}\]
folgen muss. Um die Gleichungen (29) erfüllen zu können, verfügen wir über die bisher unbestimmte Anzahl der Grössen \(\varepsilon\) so, dass sie die Anzahl jener Gleichungen übersteigt und setzen
\[m=s,\]
so dass
\[\delta y_{\mathfrak{d}}=\sum_{\mathfrak{g}}^{0,s}\varepsilon_{\mathfrak{g}} u_{\mathfrak{d}\mathfrak{g}};\]
definiren wir ferner
\NFolio{K}{240}\[W_{\mathfrak{f}}(u_{\mathfrak{g}})= \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}u_{\mathfrak{d}\mathfrak{g}}\sum_{\mathfrak{a}}^{0,r} \left[ \nu_{\mathfrak{a}\mathfrak{f}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right],\]
so ergeben die Formeln (28)
\[\begin{aligned} \left.\delta y_{\mathfrak{f}}\right|^{t_1} &= \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n} \left(\sum_{\mathfrak{g}}^{0,s}\varepsilon_{\mathfrak{g}} u_{\mathfrak{d}\mathfrak{g}}\right) \sum_{\mathfrak{a}}^{0,r} \left[ \nu_{\mathfrak{a}\mathfrak{f}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]\\ &= \sum_{\mathfrak{g}}^{0,s}\varepsilon_{\mathfrak{g}} \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}u_{\mathfrak{d}\mathfrak{g}}\sum_{\mathfrak{a}}^{0,r} \left[ \nu_{\mathfrak{a}\mathfrak{f}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]\\ &= \sum_{\mathfrak{g}}^{0,s}\varepsilon_{\mathfrak{g}} W_{\mathfrak{f}}(u_{\mathfrak{g}}); \qquad(\mathfrak{f}=0,1,\ldots s) \end{aligned}\]
bei der angegebenen Beziehung zwischen den Gleichungen (30), (31) folgt daher
\[\left| \begin{matrix} W_0(u_0)&W_0(u_1)&\cdots&W_0(u_s)\\ W_1(u_0)&W_1(u_1)&\cdots&W_1(u_s)\\ \vdots&&&\\ W_s(u_0)&W_s(u_1)&\cdots&W_s(u_s) \end{matrix} \right|=0.\]

Die Functionen \(u\) sind nun keinen anderen Beschränkungen unterworfen, als stetig zu sein, stetige erste Ableitungen zu haben, und für \(t=t_0\) und \(t=t_1\) zu verschwinden; sind daher \(C\) von den Functionen \(u_{\mathfrak{d}0}\) unabhängige Grössen, so hat man
\[\sum_{\mathfrak{f}}^{0,s}C_{\mathfrak{f}}W_{\mathfrak{f}}(u_0)=0\]
oder nach der Definition der Ausdrücke \(W\)
\[\sum_{\mathfrak{f}}^{0,s}C_{\mathfrak{f}} \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}u_{\mathfrak{d}0}\sum_{\mathfrak{a}}^{0,r} \left[ \nu_{\mathfrak{a}\mathfrak{f}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]=0\]
oder endlich, wenn man
\[\sum_{\mathfrak{f}}^{0,s}C_{\mathfrak{f}}\nu_{\mathfrak{a}\mathfrak{f}}=\lambda_{\mathfrak{a}}\]
setzt,
\[\int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}u_{\mathfrak{d}0}\sum_{\mathfrak{a}}^{0,r} \left[ \lambda_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]=0.\]
\NFolio{K}{241}Lässt man alle Grössen \(u_{\mathfrak{d}0}\) bis auf eine identisch verschwinden, so ergeben sich hieraus durch die Schlüsse des § 8 die Gleichungen
\[\sum_{\mathfrak{a}}^{0,r} \left[ \lambda_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]=0, \tag{32}\]
da wir voraussetzen, dass die Grössen \(y,y',y''\) längs der betrachteten Mannigfaltigkeit \(\mathfrak{M}\) stetige Functionen von \(t\) sind. Sodann sind die Grössen \(\lambda_{\mathfrak{a}}\) in derselben Weise aus den Grössen \(\nu_{\mathfrak{a}\mathfrak{f}}\) zusammengesetzt, wie diese aus den Grössen \(\mu_{\mathfrak{a}\mathfrak{f}}\); die oben durchgeführte Argumentation lehrt daher, dass die Grössen \(\lambda_{\mathfrak{a}}\) Lösungen des Systems (21) sind, welche den Gleichungen
\[\left.\sum_{\mathfrak{a}}^{0,r}\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{c}}\right|^{t_1}=0 \quad(\mathfrak{c}=s+1,s+2,\ldots r) \tag{33}\]
genügen; fügt man jenes System zu den erwiesenen Gleichungen (32), so sieht man, dass die \(r+1\) Grössen \(\lambda_{\mathfrak{a}}\) den \(n+1\) Gleichungen
\[\sum_{\mathfrak{a}}^{0,r} \left[ \lambda_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{b}}-\frac{d\bigl(\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\bigr)}{dt} \right]=0 \quad(\mathfrak{b}=0,1,\ldots n) \tag{34}\]
genügen. Das Zusammenbestehen der letzten beiden Gleichungssysteme bildet also für eine Mannigfaltigkeit \(\mathfrak{M}\) von den angegebenen Stetigkeitseigenschaften eine nothwendige Bedingung des gesuchten Extremums. Diese ist übrigens, wie man leicht sieht, von selbst erfüllt, wenn die Grössen \(C_{\mathfrak{f}}\) identisch verschwinden.

Nimmt man jetzt wieder an, dass \(\varphi_{\mathfrak{a}\mathfrak{b}}\) und \(\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\) partielle Ableitungen der Function \(\varphi_{\mathfrak{a}}\) seien, und setzt
\[\Omega=\sum_{\mathfrak{a}}^{0,r}\lambda_{\mathfrak{a}}\varphi_{\mathfrak{a}}, \qquad \Omega_{\mathfrak{b}}=\frac{\partial\Omega}{\partial y'_{\mathfrak{b}}},\]
so ist offenbar
\[\Omega=0 \tag{35}\]
und werden die erhaltenen Gleichungen
\[\left.\Omega_{\mathfrak{c}}\right|^{t_1}=0, \qquad \frac{\partial\Omega}{\partial y_{\mathfrak{b}}}-\frac{d\Omega_{\mathfrak{b}}}{dt}=0. \tag{36}\]

Die letzten dieser Gleichungen sind von einander abhängig; denn da die Functionen \(\varphi_{\mathfrak{a}}\) und damit auch \(\Omega\) in Bezug auf die Argumente \(y'_{\mathfrak{b}}\) homogen von der Dimension \(q\) sind, so hat man
\[\sum_{\mathfrak{b}} y'_{\mathfrak{b}}\Omega_{\mathfrak{b}}=q\Omega=0, \tag{37}\]
\NFolio{K}{242}wenn nur die Gleichungen \(\varphi_{\mathfrak{a}}=0\) gelten, \(\lambda\) aber ganz beliebige Grössen sind. Differenzirt man die letzte Gleichung nach \(t\), so erhält man
\[\sum_{\mathfrak{b}}\left(y''_{\mathfrak{b}}\Omega_{\mathfrak{b}}+y'_{\mathfrak{b}}\frac{d\Omega_{\mathfrak{b}}}{dt}\right)=0;\]
andererseits folgt aus der Gleichung (35)
\[\sum_{\mathfrak{b}}\left(y''_{\mathfrak{b}}\Omega_{\mathfrak{b}}+y'_{\mathfrak{b}}\frac{\partial\Omega}{\partial y_{\mathfrak{b}}}\right)=0,\]
da die Grössen \(\lambda'_{\mathfrak{a}}\) die verschwindenden Factoren \(\varphi_{\mathfrak{a}}\) erhalten; subtrahirt man daher die letzte Gleichung von der vorletzten, so ergiebt sich
\[\sum_{\mathfrak{b}} y'_{\mathfrak{b}} \left( \frac{\partial\Omega}{\partial y_{\mathfrak{b}}}-\frac{d\Omega_{\mathfrak{b}}}{dt} \right)=0, \tag{38}\]
womit die Abhängigkeit der letzten Gleichungen (36) von einander klar wird.

Sind die Grössen \(y_{\mathfrak{b}},\lambda_{\mathfrak{a}}\) als Functionen von \(t\) so bestimmt, dass die Bedingungsgleichungen \(\varphi_{\mathfrak{a}}=0\) und die Gleichungen (36) erfüllt sind, so nennen wir die einfache Mannigfaltigkeit der den verschiedenen Werthen von \(t\) entsprechenden Werthsysteme \(y_{\mathfrak{b}},\lambda_{\mathfrak{a}}\) eine \emph{Extremale}.

Offenbar kann das erhaltene Resultat auch in folgender Weise formulirt werden. Man multiplicire die Gleichungen
\[\sum_{\mathfrak{b}}^{0,n}\bigl(\varphi_{\mathfrak{a}\mathfrak{b}}\delta y_{\mathfrak{b}}+\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\delta y'_{\mathfrak{b}}\bigr)=0,\]
welche entweder direct gegeben oder durch Variation der Gleichungen \(\varphi_{\mathfrak{a}}=0\) erhalten sind, mit Factoren \(\lambda_{\mathfrak{a}}\) und addire; in der resultirenden Gleichung integrire man nach \(t\) von \(t_0\) bis \(t_1\) und schaffe die Grössen \(\delta y'\) durch partielle Integration mittelst der Formel
\[\frac{d\,\delta y}{dt}=\delta y'\]
weg; dann setze man die Factoren, mit denen die Grössen \(\delta y\) unter dem Integralzeichen multiplicirt sind, gleich Null, ebenso die Factoren derjenigen Grössen \(\left.\delta y_{\mathfrak{c}}\right|^{t_1}\) ausserhalb des Integralzeichens, welche nicht von vornherein als verschwindend vorausgesetzt werden. Auf diese Weise erhält man genau die Gleichungen (33) und (34); erstere treten natürlich nur dann auf, wenn \(r\) und \(s\) verschieden sind.

\NFolio{K}{243}\Sect{58}

Ein wichtiger, in den früheren Abschnitten allein behandelter Specialfall ist der, dass eine der Gleichungen \(\varphi_{\mathfrak{a}}=0\) die Form
\[\varphi_0=y'_0-\psi(y_1,y_2,\ldots y'_1,\ldots y'_n)=0\]
hat, und \(y_0\) in den übrigen nicht vorkommt; die erste der Gleichungen (34) lautet dann einfach
\[\frac{d\lambda_0}{dt}=0.\]
Man kann daher, indem man
\[\frac{\lambda_1}{\lambda_0}=l_1,\qquad \frac{\lambda_2}{\lambda_0}=l_2,\qquad\ldots\ \frac{\lambda_r}{\lambda_0}=l_r\text{\Sic{K-101}}\]
setzt, die Differentialgleichungen des Problems aus der Formel
\[\delta\int(\psi+l_1\varphi_1+l_2\varphi_2+\cdots+l_r\varphi_r)\,dt=0\]
erhalten. Wäre \(\lambda_0=0\), so hätte man eine Mannigfaltigkeit im Gebiet der Grössen \(y_1,y_2,\ldots y_n\), für welche die Bedingungen des Extremums einer der Grössen
\[\left.y_1\right|^{t_1},\quad \left.y_2\right|^{t_1},\quad\ldots\ \left.y_n\right|^{t_1}\]
bei gegebenen Werthen der übrigen erfüllt sind. Dieser Fall ist als Ausnahme zu betrachten.

\textbf{Erstes Beispiel.} Das allgemeine isoperimetrische Problem, wenn höhere Ableitungen im Integranden vorkommen.

Es sei z. B. \(x=t\) und das Integral
\[u_0=\int f_0(x,y,y',y'',y''')\,dx\]
zum Extremum zu machen bei gegebenen Werthen der Integrale
\[u_1=\int f_1(x,\ldots y''')\,dx,\qquad u_2=\int f_2(x,\ldots y''')\,dx.\]
Dann hat man die Gleichungen
\[u'_0=f_0(x,y,z,w,w'),\qquad u'_1=f_1(x,y,\ldots w'),\qquad u'_2=f_2(x,y\ldots w'),\]
\[y'-z=0,\qquad z'-w=0,\]
und an den Grenzen sind die Werthe von \(y,z,w,u_1,u_2\) gegeben. Nach der allgemeinen Regel hat man zu bilden
\[\begin{aligned} &\int dx\,[\lambda_0(\delta u'_0-\delta f_0) +\lambda_1(\delta u'_1-\delta f_1) +\lambda_2(\delta u'_2-\delta f_2)\\ &+\mu(\delta y'-\delta z)+\nu(\delta z'-\delta w)]\\ &\qquad=\lambda_0\delta u_0+\lambda_1\delta u_1+\lambda_2\delta u_2+\mu\delta y+\nu\delta z \end{aligned}\]
\NFolio{K}{244}\[-\int dx\,(\lambda'_0\delta u_0+\lambda'_1\delta u_1+\lambda'_2\delta u_2 +\lambda_0\delta f_0+\lambda_1\delta f_1+\lambda_2\delta f_2 +\mu\delta z+\nu\delta w+\mu'\delta y+\nu'\delta z);\]
da nun \(u_0,u_1,u_2\) in den Functionen \(f\) nicht vorkommen, so erhält man zunächst
\[\lambda'_0=\lambda'_1=\lambda'_2=0;\]
setzt man daher
\[g=\lambda_0f_0+\lambda_1f_1+\lambda_2f_2,\]
so ist der Integrand des letzten Integrals
\[\begin{aligned} \delta g+\mu\delta z+\nu\delta w+\mu'\delta y+\nu'\delta z &=\frac{\partial g}{\partial w'}\delta w' +\left(\frac{\partial g}{\partial y}+\mu'\right)\delta y +\left(\frac{\partial g}{\partial z}+\mu+\nu'\right)\delta z\\ &\quad+\left(\frac{\partial g}{\partial w}+\nu\right)\delta w; \end{aligned}\]
integrirt man das erste Glied partiell, so bleibt unter dem Integralzeichen
\[\left(\frac{\partial g}{\partial y}+\mu'\right)\delta y +\left(\frac{\partial g}{\partial z}+\mu+\nu'\right)\delta z +\left(\frac{\partial g}{\partial w}-\frac{d}{dx}\frac{\partial g}{\partial w'}+\nu\right)\delta w.\]
Jetzt sind alle Klammern gleich Null zu setzen, woraus folgt
\[\nu=-\frac{\partial g}{\partial y''}+\frac{d}{dx}\frac{\partial g}{\partial y'''},\qquad \mu=-\frac{\partial g}{\partial y'}+\frac{d}{dx}\frac{\partial g}{\partial y''} -\frac{d^2}{dx^2}\frac{\partial g}{\partial y'''},\]
\[\mu'+\frac{\partial g}{\partial y} =\frac{\partial g}{\partial y}-\frac{d}{dx}\frac{\partial g}{\partial y'} +\frac{d^2}{dx^2}\frac{\partial g}{\partial y''} -\frac{d^3}{dx^3}\frac{\partial g}{\partial y'''}=0.\]
Man erhält also die Differentialgleichung der gesuchten Curve, indem man mit constanten Factoren \(\lambda\) ansetzt
\[\delta\int(\lambda_0f_0+\lambda_1f_1+\lambda_2f_2)\,dx=0;\]
die gesuchten Curven sind mit den Extremalen dieses Integrals im Falle des absoluten Extremums identisch.

\textbf{Zweites Beispiel.} Das Princip der kleinsten Action in seiner weiteren, von Lagrange gegebenen Form sagt Folgendes aus. Die Coordinaten der Massen eines Systems seien als Functionen der Parameter \(y,z,\ldots\) bestimmt, ohne die Zeit explicite zu enthalten; \(x\) sei die Zeit, \(T\) die lebendige Kraft, \(Y\delta y+Z\delta z+\cdots\) die Arbeit der wirkenden Kräfte beim Uebergang von der Lage \((y,z,\ldots)\) zu der benachbarten \((y+\delta y,z+\delta z,\ldots)\). Vergleicht man dann die natürliche Bewegung des Systems im Gebiete der Variablen \(y,z,\ldots\) mit einer benachbarten, nur mathematisch construirten, welche dieselbe Anfangs- und Endlage wie jene \NFolio{K}{245}hat und so beschaffen ist, dass beim Uebergang von der einen zur anderen Bewegung die Gleichung
\[\delta T=Y\delta y+Z\delta z+\cdots \tag{39}\]
besteht, so ist das Zeitintegral der lebendigen Kraft bei der natürlichen Bewegung ein Minimum:
\[\delta\int T\,dx=0.\]
Die Grösse \(x\) kann hier nicht als unabhängige Variable genommen werden, da ihr Werth für die Endlage des Systems nicht vorgeschrieben ist; man muss also alle Grössen \(x,y,z,\ldots\) als Functionen eines Parameters \(t\) ansehen, der bei allen verglichenen Bewegungen dieselben Anfangs- und Endwerthe \(t_0,t_1\) hat. Dann ist die Anzahl der Unbekannten um zwei grösser als die der Parameter \(y,z,\ldots\); die Anzahl der gegebenen Gleichungen ist zwei, da man neben der Relation (39) die Definitionsgleichung der Action \(u\),
\[\frac{du}{dt}=T\frac{dx}{dt},\]
zu berücksichtigen hat; es ist daher
\[r=1,\qquad s=0.\]
Nach der allgemeinen Regel hat man die mit \(\lambda\) multiplicirte Gleichung (39) nach \(t\) zu integriren, und zu der Gleichung
\[\delta\int T\,dx=\int_{t_0}^{t_1}\delta\left(T\frac{dx}{dt}\right)dt=0\]
zu addiren:
\[\int_{t_0}^{t_1}\{\delta T(x'+\lambda)+T\delta x' -\lambda(Y\delta y+Z\delta z+\cdots)\}\,dt=0;\]
die übliche partielle Integration ergiebt mit Berücksichtigung der Gleichungen
\[\left.\delta x\right|^{t_0}=\left.\delta y\right|^{t_0} =\left.\delta z\right|^{t_0}=\cdots =\left.\delta y\right|^{t_1}=\left.\delta z\right|^{t_1}=\cdots=0\]
ein Resultat von der Form
\[\left.\delta x\left\{T+(\lambda+x')\frac{\partial T}{\partial x'}\right\}\right|^{t_1} +\int_{t_0}^{t_1}dt\,\{\xi\delta x+\eta\delta y+\zeta\delta z+\cdots\}=0,\]
und man hat dann die Gleichungen
\[\xi=\eta=\zeta=\cdots=0\]
\NFolio{K}{246}anzusetzen. Da nun bei den eingeführten Voraussetzungen \(T\) eine quadratische Form der Grössen \(\frac{dy}{dx},\frac{dz}{dx},\ldots\) ist, deren Coëfficienten nur von \(y,z,\ldots\) abhängen, etwa
\[T=\Phi\left(\frac{dy}{dx},\frac{dz}{dx},\ldots\right),\]
so hat man offenbar
\[T=\frac{\Phi(y',z',\ldots)}{x'^2}, \tag{40}\]
also
\[\frac{\partial T}{\partial x'}=-\frac{2T}{x'}.\]
Man erhält daher als die der Grösse \(x\) entsprechende Gleichung (33)
\[\left.T-(\lambda+x')\cdot\frac{2T}{x'}\right|^{t_1}=0,\qquad \left.2\lambda+x'\right|^{t_1}=0. \tag{41}\]
Ferner hat man die Differentialgleichung
\[\xi=-\frac{dT}{dt}-\frac{d}{dt}\left\{(\lambda+x')\frac{\partial T}{\partial x'}\right\}=0,\]
oder
\[T-2(\lambda+x')\frac{T}{x'}=\mathrm{const.};\]
aus der Gleichung (41) folgt daher allgemein
\[2\lambda+x'=0. \tag{42}\]
Sodann ergiebt die angedeutete partielle Integration
\[\eta=-\lambda Y+(\lambda+x')\frac{\partial T}{\partial y} -\frac{d}{dt}\left\{(\lambda+x')\frac{\partial T}{\partial y'}\right\};\]
da nun der Gleichung (40) zufolge, wenn
\[\frac{dy}{dx}=p\]
gesetzt wird, die Gleichung
\[x'\frac{\partial T}{\partial y'}=\frac{\partial T}{\partial p}\]
gilt, so ergiebt sich mit Berücksichtigung der Gleichung (42)
\[\begin{aligned} \eta&=-\lambda Y-\lambda\frac{\partial T}{\partial y} -\frac{d}{dt}\left(\frac12\frac{\partial T}{\partial p}\right)\\ &=-\lambda\left\{Y+\frac{\partial T}{\partial y} +\frac{1}{2\lambda}\frac{d}{dt}\left(\frac{\partial T}{\partial p}\right)\right\}\\ &=-\lambda\left\{Y+\frac{\partial T}{\partial y} -\frac{d}{dx}\frac{\partial T}{\partial p}\right\}. \end{aligned}\]
\NFolio{K}{247}Analoge Form haben die Ausdrücke \(\zeta,\ldots\), und man erhält die Lagrange'schen Gleichungen
\[Y+\frac{\partial T}{\partial y}=\frac{d}{dx}\frac{\partial T}{\partial p},\ldots \tag{43}\]

Sind die Parameter \(y,z,\ldots\) nicht völlig frei verfügbar, sondern Bedingungsgleichungen
\[Y_1\delta y+Z_1\delta z+\cdots=0,\qquad Y_2\delta y+Z_2\delta z+\cdots=0,\ldots\]
unterworfen, deren linke Seiten nicht nothwendig Variationen endlicher Ausdrücke zu sein brauchen, so braucht man diese Gleichungen nur zu differenziren, um auf ein Problem der bisher betrachteten Art zu kommen; man erhält
\[\begin{aligned} Y_1\delta y'+Z_1\delta z'+\cdots+Y'_1\delta y+\cdots&=0,\\ Y_2\delta y'+Z_2\delta z'+\cdots+Y'_2\delta y+Z'_2\delta z+\cdots&=0,\ldots \end{aligned}\]
und dieses System ist dem vorigen äquivalent, da die Variationen \(\delta y,\delta z,\ldots\) für \(t=t_0\) verschwinden. Man hat dann die obigen Werthe von \(\eta,\zeta,\ldots\) nur um die Summanden
\[\begin{aligned} \lambda_1Y'_1-\frac{d(\lambda_1Y_1)}{dt} +\lambda_2Y'_2-\frac{d(\lambda_2Y_2)}{dt}+\cdots &=-\lambda'_1Y_1-\lambda'_2Y_2-\cdots,\\ \lambda_1Z'_1-\frac{d(\lambda_1Z_1)}{dt} +\lambda_2Z'_2-\frac{d(\lambda_2Z_2)}{dt}+\cdots &=-\lambda'_1Z_1-\lambda'_2Z_2-\cdots \end{aligned}\]
zu vermehren; die Gleichungen (43) werden daher
\[Y+\frac{\partial T}{\partial y} -\frac{\lambda'_1}{\lambda}Y_1 -\frac{\lambda'_2}{\lambda}Y_2-\cdots =\frac{d}{dx}\left(\frac{\partial T}{\partial p}\right)\text{\Sic{K-77}}\]
u. s. f.

Als Anwendung betrachten wir eine Kugel vom Radius \(a\), welche, ohne zu gleiten, auf der \(yz\)-Ebene des Coordinatensystems rollt, und diese im Punkte \((y,z)\) berührt; \(\theta,\varphi,\psi\) seien die Euler'schen Winkel, welche die Lage dreier in der Kugel festen, auf einander senkrechten Richtungen gegen das Coordinatensystem bestimmen. Ist dann \(M\) die Masse der Kugel und \(m\) ihr \Example{64}Trägheitsmoment bezüglich eines Durchmessers, so ist
\[\begin{aligned} 2T={}&M\left\{\left(\frac{dy}{dx}\right)^2+\left(\frac{dz}{dx}\right)^2\right\}\\ &+m\left\{\left(\frac{d\theta}{dx}\right)^2 +\sin^2\theta\left(\frac{d\varphi}{dx}\right)^2 +\left(\frac{d\psi}{dx}-\cos\theta\frac{d\varphi}{dx}\right)^2\right\}, \end{aligned}\]
\NFolio{K}{248}und es gelten bei einer Rollbewegung die geometrisch leicht ersichtlichen Bedingungsgleichungen
\[\begin{aligned} \delta y&=-a\sin\varphi\sin\theta\,\delta\psi+a\cos\varphi\,\delta\theta,\\ \delta z&= a\cos\varphi\sin\theta\,\delta\psi+a\sin\varphi\,\delta\theta, \end{aligned} \tag{44}\]
deren Multiplicatoren \(\lambda_1,\lambda_2\) seien. Die Arbeit der wirkenden Kräfte sei
\[Y\delta y+Z\delta z+\Phi\delta\varphi+\Psi\delta\psi+\Theta\delta\theta;\]
dann ergiebt die obige Regel, wenn man
\[\lambda\mu=\lambda'_1,\qquad \lambda\nu=\lambda'_2\]
setzt, die Bewegungsgleichungen
\[M\frac{d^2y}{dx^2}=Y+\mu,\qquad M\frac{d^2z}{dx^2}=Z+\nu,\]
\[m\left(\frac{d^2\theta}{dx^2}-\sin\theta\frac{d\varphi}{dx}\frac{d\psi}{dx}\right) =-\mu a\cos\varphi-\nu a\sin\varphi+\Theta,\]
\[m\frac{d}{dx}\left(\frac{d\psi}{dx}-\cos\theta\frac{d\varphi}{dx}\right) =\mu a\sin\varphi\sin\theta-\nu a\cos\varphi\sin\theta+\Psi,\]
\[m\frac{d}{dx}\left(\frac{d\varphi}{dx}-\cos\theta\frac{d\psi}{dx}\right)=\Phi;\]
hierzu kommen die Gleichungen (44), in welchen man das Zeichen \(\delta\) durch \(d:dx\) ersetzen kann.

\textbf{Drittes Beispiel.} Die Brachistochrone (§ 12) im widerstehenden Mittel zu finden, wenn der Widerstand eine gegebene Function der Geschwindigkeit ist.

Es seien \(y,z\) die Coordinaten, \(v\) die Geschwindigkeit, 1 die Masse des Punktes, \(f(v)\) der absolut genommene Widerstand, \(-f(v)\sqrt{dy^2+dz^2}\) also seine Arbeit; \(g\) sei die Constante der Schwere, die \(+z\)-Axe vertical abwärts gerichtet; dann giebt die Gleichung der Energie
\[d\frac{v^2}{2}=g\,dz-f(v)\sqrt{dy^2+dz^2},\]
oder, wenn alle Grössen Functionen des Parameters \(t\) sind,
\[vv'-gz'+f(v)\sqrt{y'^2+z'^2}=0. \tag{45}\]
Jetzt ist das Integral
\[u=\int\frac{\sqrt{dy^2+dz^2}}{v}\]
\NFolio{K}{249}zu einem Minimum zu machen. Die Anfangswerthe von \(u,v,y,z\) und die Endwerthe von \(y,z\) sind gegeben; schreibt man daher die Definition von \(u\) in der Form
\[u'-\frac{\sqrt{y'^2+z'^2}}{v}=0,\]
so hat man in der Bezeichnung des § 56 \(r=1,s=0\), und kann, da \(u\) selbst nicht vorkommt, \(\lambda_0=1\) setzen, also
\[\Omega=u'-\frac{\sqrt{y'^2+z'^2}}{v} +\lambda\left(vv'-gz'+f(v)\sqrt{y'^2+z'^2}\right).\]
Die den Unbekannten \(y,z\) entsprechenden Gleichungen der Extremalen sind
\[\frac{d}{dt}\frac{\partial\Omega}{\partial y'} =\frac{d}{dt}\frac{\partial\Omega}{\partial z'}=0\]
und geben integrirt sofort
\[\begin{aligned} \frac{y'}{\sqrt{y'^2+z'^2}}\left(-\frac1v+\lambda f(v)\right)&=a,\\ -\lambda g+\frac{z'}{\sqrt{y'^2+z'^2}}\left(-\frac1v+\lambda f(v)\right)&=b. \end{aligned} \tag{46}\]
Hieraus folgt
\[b=-\lambda g+\frac{az'}{y'},\qquad \lambda=\frac1g\left(\frac ap-b\right),\]
wenn gesetzt wird
\[\frac{dy}{dz}=p.\]
Die Gleichung (33) ist für die Variable \(v\) zu bilden, da deren Endwerth nicht gegeben ist; man erhält, wenn 1 der Endpunkt der gesuchten Curve ist, und \(v\) in ihm nicht verschwindet,
\[\left.\frac{\partial\Omega}{\partial v'}\right|^1=0,\qquad \left.\lambda\right|^1=0,\qquad \lambda=\frac ag\left(\frac1p-\frac1{p_1}\right).\]
Rechnet man \(p\) und \(\sqrt{1+p^2}\) aus der ersten Gleichung (46) als Functionen von \(v\) aus und substituirt den erhaltenen Werth für \(\sqrt{1+p^2}\) in die der Gleichung (45) äquivalente
\[v\frac{dv}{dz}=g-f(v)\sqrt{1+p^2},\]
so erhält man für \(dz\) und \(p\,dz\) oder \(dy\) einfache Ausdrücke von der Form \(\Phi(v)dv\), womit die Bestimmung der gesuchten Curve auf Quadraturen zurückgeführt ist.

\NFolio{K}{250}\textbf{Viertes Beispiel.} Es sei
\[w=f(u,v),\qquad u=\int F(x,y,x',y')\,dt,\qquad v=\int G(x,y,x',y')\,dt,\]
und werde das Extremum der Grösse \(w\) bei gegebenen Anfangs- und Endwerthen von \(x\) und \(y\) gesucht. Schreibt man die Definitionsgleichungen in der Form
\[\begin{gathered} w'=f_u u'+f_v v',\qquad u'-F(x,y,x',y')=0,\\ v'-G(x,y,x',y')=0, \end{gathered}\]
so erhält man eine Aufgabe der betrachteten Art; es ist \(r=2\), \(n=4\), \(s=0\).

\Sect{59}

Um hinreichende Bedingungen des Extremums aufstellen zu können, beschränken wir uns auf den Fall \(r=s\), d. h. wir nehmen an, dass die Anfangs- und Endwerthe aller Grössen \(y_{\mathfrak{b}}\) mit Ausnahme des Endwerthes von \(y_0\) gegeben sind, letzterer aber zu einem Extremum gemacht werden soll. Für die Indices treffen wir jetzt folgende Festsetzung:
\[\begin{aligned} \mathfrak{a}&=0,1,\ldots r,\\ \mathfrak{p},\mathfrak{b}&=0,1,\ldots n,\\ \mathfrak{d}&=r+1,r+2,\ldots n,\\ \mathfrak{c}&=1,2,\ldots n, \end{aligned}\]
so dass \(\mathfrak{a},\mathfrak{b},\mathfrak{d}\) ihre Bedeutung behalten; \(\mathfrak{e},\mathfrak{f},\ldots\) bleiben zur Verfügung.

Es sei nun im Gebiet der Grössen \(y_{\mathfrak{b}}\) eine \((n-1)\)fache Schar von Extremalen durch die Gleichungen
\[y_{\mathfrak{b}}=\theta_{\mathfrak{b}}(t,a,b,\ldots h), \qquad \lambda_{\mathfrak{a}}=\zeta_{\mathfrak{a}}(t,a,\ldots h) \tag{47}\]
definirt, deren rechte Seiten \(n-1\) willkürliche Constante \(a,b,\ldots h\) enthalten; wenn \(t\) dem Intervall von \(t_{00}\) bis \(t_2\) angehört, seien die Functionen \(\theta_{\mathfrak{b}}\) und \(\zeta_{\mathfrak{a}}\) an der Stelle \((t,a_0,b_0,\ldots h_0)\), die Functionen \(\varphi_{\mathfrak{a}}\) an der Stelle
\[y_{\mathfrak{b}}=\theta_{\mathfrak{b}}(t,a_0,\ldots h_0), \qquad y'_{\mathfrak{b}}=\theta'_{\mathfrak{b}}(t,a_0,\ldots h_0)\]
regulär. Dann ergiebt sich aus den Gleichungen \(\varphi_{\mathfrak{a}}=0\) durch Differentiation nach \(a\)
\[\sum_{\mathfrak{a}}\lambda_{\mathfrak{a}}\sum_{\mathfrak{b}} \left( \varphi_{\mathfrak{a}\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a} +\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\frac{\partial y'_{\mathfrak{b}}}{\partial a} \right)=0,\]
\[\frac{d}{dt}\sum_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a} \sum_{\mathfrak{a}}\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}} +\sum_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a} \sum_{\mathfrak{a}}\left[ \lambda_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{b}}- \frac{d\bigl(\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\bigr)}{dt} \right]=0,\]
\NFolio{K}{251}oder nach den Gleichungen der Extremalen in der Form (36)
\[\frac{d}{dt}\sum_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a} \sum_{\mathfrak{a}}\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}} =\frac{d}{dt}\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a}=0, \tag{48}\]
und die Gleichung bleibt gültig, wenn man \(a\) durch \(b,c,\ldots h\) ersetzt. Wenn die Mannigfaltigkeiten (47) das Werthsystem
\[y_{\mathfrak{b}}^0=\theta_{\mathfrak{b}}(t_{00},a_0,\ldots h_0)\]
gemein haben, welches bei verschiedenen Werthen der Constanten verschiedenen Werthen von \(t_0\) entsprechen kann, so hat man
\[y_{\mathfrak{b}}^0=\theta_{\mathfrak{b}}(t_0,a,b,\ldots h), \tag{49}\]
also
\[0=\theta'_{\mathfrak{b}}\frac{\partial t_0}{\partial a} +\left.\frac{\partial\theta_{\mathfrak{b}}}{\partial a}\right|^{t=t_0},\]
nebst analogen Gleichungen für \(b,c,\ldots h\). Die Identität (37) ergiebt daher
\[\left.\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a}\right|^{t=t_0}=0,\]
also der Gleichung (48) zufolge, indem man nach \(t\) integrirt,
\[\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a} =\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial b}=\cdots=0. \tag{50}\]
Hierbei ist nur implicite benutzt, dass sich aus mindestens einer der Gleichungen (49) die Grösse \(t_0\) als eine an der Stelle \((a_0,b_0,\ldots h_0)\) reguläre Function von \(a,b,\ldots h\) darstellen lasse, dass also nicht alle Grössen \(\theta'_{\mathfrak{b}}(t_{00},a_0,b_0,\ldots h_0)\) verschwinden; diese Voraussetzung werde festgehalten.

Jetzt sei \(t_1\) zwischen \(t_{00}\) und \(t_2\) gelegen; im Gebiet der Grössen \(y_{\mathfrak{d}}\) mögen die Werthsysteme
\[\theta_{\mathfrak{d}}(t_{00},a_0,\ldots), \qquad \theta_{\mathfrak{d}}(t_1,a_0,\ldots), \qquad \theta_{\mathfrak{d}}(t_2,a_0,\ldots)\]
als die Stellen 0, 1, 2 unterschieden werden; dieselben gehören der bestimmten Mannigfaltigkeit
\[y_{\mathfrak{d}}=\theta_{\mathfrak{d}}(t,a_0,b_0,\ldots h_0)\]
an, welche durch \(\mathfrak{C}\) bezeichnet werde. Eine andere, die Stellen 1 und 2 verbindende Mannigfaltigkeit \(\mathfrak{L}\) sei durch die Gleichungen
\[Y_{\mathfrak{d}}=f_{\mathfrak{d}}(\tau)\]
definirt, deren rechte Seiten die Eigenschaften der in § 17 durch \(\varphi(\tau)\) bezeichneten Functionen haben; \(\tau\) nehme an den Stellen 1 und 2 die Werthe \(\tau_1\) und \(\tau_2\) an und die Grössen \(f'_{\mathfrak{d}}(\tau)\) mögen \NFolio{K}{252}nirgends zugleich verschwinden. Die Grössen \(Y_{\mathfrak{a}}\) seien längs der Mannigfaltigkeit \(\mathfrak{L}\) als Functionen \(\varphi(\tau)\) durch die Gleichungen
\[\varphi_{\mathfrak{a}}(Y_{\mathfrak{b}},P_{\mathfrak{b}})=0, \qquad \left.Y_{\mathfrak{b}}\right|^{\tau_1}=\theta_{\mathfrak{b}}(t_1,a_0,b_0,\ldots h_0) \tag{51}\]
definirt, in welchen allgemein
\[P_{\mathfrak{b}}=\frac{dY_{\mathfrak{b}}}{d\tau}\]
gesetzt ist; die letzten Gleichungen (51) sind für \(\mathfrak{b}=r+1,r+2,\ldots n\) schon in den vorher eingeführten Voraussetzungen enthalten. Bestehen ferner die \(n\) Gleichungen
\[\left.Y_{\mathfrak{c}}\right|^2=\theta_{\mathfrak{c}}(t_2,a_0,b_0,\ldots h_0),\]
so ist \(\mathfrak{L}\) eine derjenigen Mannigfaltigkeiten, mit denen das den Gleichungen
\[y_{\mathfrak{b}}=\theta_{\mathfrak{b}}(t,a_0,b_0,\ldots h_0)\]
genügende Stück 12 bei dem Extremumsproblem verglichen wird; wenn die Differenz
\[\left.Y_0\right|^2-\theta_0(t_2,a_0,b_0,\ldots h_0)\]
für alle Mannigfaltigkeiten \(\mathfrak{L}\), die von \(\mathfrak{C}\) nur wenig abweichen, ein festes Vorzeichen besitzt, so wird ein Extremum durch das Stück 12 geliefert. Das Extremum soll stark heissen, wenn alle diejenigen Mannigfaltigkeiten \(\mathfrak{L}\) zum Vergleich herangezogen werden, bei denen jedem Werthe von \(\tau\) zwischen \(\tau_1\) und \(\tau_2\) ein dem Intervall von \(t_1\) bis \(t_2\) angehöriger Werth von \(t\) so zugeordnet werden kann, dass die Grössen
\[\left|Y_{\mathfrak{b}}-\theta_{\mathfrak{b}}(t,a_0,\ldots h_0)\right|\]
eine gewisse positive Constante \(\varepsilon\) nicht übersteigen. Das Extremum werde dagegen als schwach bezeichnet, wenn man für \(\mathfrak{L}\) die weitere Beschränkung einführt, dass für die einander zugeordneten Werthe \(t,\tau\) auch die Ungleichungen
\[\left| \frac{P_{\mathfrak{b}}}{P_{\mathfrak{p}}} -\frac{\theta'_{\mathfrak{b}}(t,a_0,\ldots h_0)}{\theta'_{\mathfrak{p}}(t,a_0,\ldots h_0)} \right|<\varepsilon \tag{52}\]
bestehen, und die beiden Grössen \(P_{\mathfrak{b}},\theta'_{\mathfrak{b}}(t,a_0,\ldots h_0)\) dasselbe Vorzeichen haben, sobald sie beide von Null verschieden sind.

Jetzt werde die neue Voraussetzung eingeführt, dass die Functionaldeterminante
\[\Delta= \frac{\partial(\theta_1,\theta_2,\ldots\theta_n)} {\partial(t,a,\ldots h)} =\Delta(t,a,\ldots h)\]
\NFolio{K}{253}für \(a=a_0,b=b_0,\ldots h=h_0\) in dem Intervall von \(t_1\) bis \(t_2\) von Null verschieden sei; dann bilden, wie wir sagen wollen, die Extremalen (47) ein \emph{Feld}. Ist \(t^0\) eine beliebige Stelle zwischen \(t_1\) und \(t_2\) und setzt man
\[\eta_{\mathfrak{b}}=\theta_{\mathfrak{b}}(t^0,a_0,b_0,\ldots h_0), \qquad \eta'_{\mathfrak{b}}=\theta'_{\mathfrak{b}}(t^0,a_0,b_0,\ldots h_0),\]
so hat man die Gleichungen
\[y_{\mathfrak{c}}-\eta_{\mathfrak{c}}=[t-t^0,a-a_0,\ldots h-h_0]_1,\]
und die Determinante der linearen Glieder rechts ist \(\Delta(t^0,a_0,b_0,\ldots h_0)\); man kann daher diese Gleichungen in der Form
\[\begin{gathered} t-t^0=[y_{\mathfrak{c}}-\eta_{\mathfrak{c}}]_1, \qquad a-a_0=[y_{\mathfrak{c}}-\eta_{\mathfrak{c}}]_1,\\ \ldots h-h_0=[y_{\mathfrak{c}}-\eta_{\mathfrak{c}}]_1 \end{gathered} \tag{53}\]
auflösen. Dann giebt es eine positive Constante \(\varepsilon_0\) von der Beschaffenheit, dass die Reihen (53) für beliebige dem festgesetzten Intervall angehörige Werthe von \(t^0\) convergiren, sobald allgemein
\[|y_{\mathfrak{c}}-\eta_{\mathfrak{c}}|<\varepsilon_0.\]
Giebt man daher der oben eingeführten Grösse \(\varepsilon\) den Werth \(\varepsilon_0\), so kann man in den Gleichungen (53) allgemein \(y_{\mathfrak{c}}\) durch \(Y_{\mathfrak{c}}\) ersetzen, und definirt dadurch \(t,a,b,\ldots h\) als Functionen von \(\tau\), welche dieselben Stetigkeitseigenschaften wie die Functionen \(f_{\mathfrak{d}}(\tau)\) haben. Für \(\tau=\tau_1\) und \(\tau=\tau_2\) gehen offenbar die definirten Werthe \(a,b,\ldots\) in \(a_0,b_0,\ldots\) über. Hiermit ist das Analogon der Weierstrass'schen Construction durchgeführt, da jedes der definirten Werthsysteme \(t,a,b,\ldots\) den Gleichungen
\[Y_{\mathfrak{c}}=\theta_{\mathfrak{c}}(t,a,b,\ldots h) \tag{54}\]
genügt, die Grössen \(a,b,\ldots h\) also im Gebiet der Grössen \(y_{\mathfrak{d}}\) eine Extremale der Schar (47) definiren, welche eine die Mannigfaltigkeit \(\mathfrak{L}\) durchlaufende Stelle 3 enthält und für diese die Gleichungen
\[y_{\mathfrak{c}}=Y_{\mathfrak{c}}\]
ergiebt; \(y_0\) und \(Y_0\) werden natürlich im Allgemeinen verschieden sein.

Beschränkt man sich auf die beim schwachen Extremum in Betracht kommenden Mannigfaltigkeiten \(\mathfrak{L}\), so dass die Ungleichungen (52) bei passender Zuordnung von \(\tau\) und \(t\) bestehen, so folgt aus der Stetigkeit der Functionen \(\theta_{\mathfrak{b}}\) sofort, dass auch die Grössen
\[\left| \frac{P_{\mathfrak{b}}}{P_{\mathfrak{p}}} -\frac{\theta'_{\mathfrak{b}}(t,a,\ldots h)}{\theta'_{\mathfrak{p}}(t,a,\ldots h)} \right|, \tag{55}\]
\NFolio{K}{254}in welchen \(t,a,\ldots h\) die durch die Weierstrass'sche Construction definirten Werthe haben, unterhalb einer Grenze verbleiben, welche mit \(\varepsilon\) zugleich unendlich abnimmt.

\Sect{60}

Sieht man auf Grund der Weierstrass'schen Construction \(t,a,b,\ldots\) als Functionen von \(\tau\) an, so ist offenbar
\[\frac{dy_{\mathfrak{b}}}{d\tau} =\frac{\partial\theta_{\mathfrak{b}}}{\partial a}\frac{da}{d\tau} +\cdots+ \frac{\partial\theta_{\mathfrak{b}}}{\partial h}\frac{dh}{d\tau} +\frac{\partial\theta_{\mathfrak{b}}}{\partial t}\frac{dt}{d\tau},\quad \frac{dy_{\mathfrak{c}}}{d\tau}=\frac{dY_{\mathfrak{c}}}{d\tau}=P_{\mathfrak{c}}, \tag{56}\]
und die Gleichungen (50) ergeben
\[\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}}\frac{dy_{\mathfrak{b}}}{d\tau} =\frac{dt}{d\tau}\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}} y'_{\mathfrak{b}}=0. \tag{57}\]
Andererseits folgt aus der Identität (37), wenn man die Substitution von \(Y_{\mathfrak{b}}\) für \(y_{\mathfrak{b}}\) und \(P_{\mathfrak{b}}\) für \(y'_{\mathfrak{b}}\) durch Ueberstreichen andeutet,
\[\sum_{\mathfrak{b}} P_{\mathfrak{b}}\overline{\Omega}_{\mathfrak{b}}=0,\]
wobei die Argumente \(\lambda_{\mathfrak{a}}\) die oben definirten Werthe \(\zeta_{\mathfrak{a}}\) behalten. Die Gleichung (57) kann daher mit Berücksichtigung der letzten Gleichung (56) geschrieben werden
\[\Omega_0\frac{dy_0}{d\tau}-\overline{\Omega}_0P_0 +\sum_{\mathfrak{c}} P_{\mathfrak{c}}(\Omega_{\mathfrak{c}}-\overline{\Omega}_{\mathfrak{c}})=0\]
oder
\[\Omega_0\frac{d(y_0-Y_0)}{d\tau} =\sum_{\mathfrak{b}} P_{\mathfrak{b}}(\overline{\Omega}_{\mathfrak{b}}-\Omega_{\mathfrak{b}}) =-\sum_{\mathfrak{b}} P_{\mathfrak{b}}\Omega_{\mathfrak{b}};\]
setzt man noch
\[\Omega^0=\Omega(y_0,Y_1,\ldots Y_n,P_0,P_1,\ldots P_n) =\Omega(y_0,y_1,\ldots y_n,P_0,\ldots)\]
\[\mathscr{E}=\Omega^0-\sum_{\mathfrak{b}} P_{\mathfrak{b}}\Omega_{\mathfrak{b}},\]
und lässt den Factoren \(\lambda\) auch hier ihre Werthe (47), so folgt
\[\Omega_0\frac{d(y_0-Y_0)}{d\tau}=-\Omega^0+\mathscr{E}. \tag{58}\]

Die Ausdrücke \(\Omega^0\) und \(\overline{\Omega}\), deren letzter übrigens nach (51) den Werth Null hat, sind nur in ihrem ersten Argument verschieden, die Grösse
\[\frac{-\Omega^0}{y_0-Y_0} =-\frac{\Omega^0-\overline{\Omega}}{y_0-Y_0}=\Phi\]
\NFolio{K}{255}bleibt also für \(y_0=Y_0\) endlich und ist demnach jedenfalls in dem Intervall von \(\tau_1\) bis \(\tau_2\) eine integrirbare Function von \(\tau\). Schreibt man daher die Gleichung (58) in der Form
\[\Omega_0\frac{d(y_0-Y_0)}{d\tau}-\Phi(y_0-Y_0)=\mathscr{E} \tag{59}\]
und nimmt an, dass \(\Omega_0\) in den betrachteten Werthsystemen \(y_{\mathfrak{b}}\) von Null verschieden sei, so kann man setzen
\[\Phi=\Omega_0\Psi,\qquad y_0-Y_0=z e^{\int_{\tau_1}^{\tau}\Psi\,d\tau};\]
das Integral hat die Eigenschaften der Function \(\varphi(\tau)\) des § 17, und die Gleichung (59) reducirt sich auf folgende
\[\frac{dz}{d\tau}=\frac{\mathscr{E}}{\Omega_0} e^{-\int_{\tau_1}^{\tau}\Psi\,d\tau}.\]
Da nun \(y_0-Y_0\) und damit \(z\) für \(\tau=\tau_1\) nach (51) verschwindet, so folgt
\[y_0-Y_0=e^{\int_{\tau_1}^{\tau}\Psi\,d\tau} \int_{\tau_1}^{\tau}\frac{\mathscr{E}}{\Omega_0} e^{-\int_{\tau_1}^{\tau}\Psi\,d\tau}\,d\tau.\]

Diese Differenz würde gleich Null sein, wenn \(\mathscr{E}\) längs der ganzen Mannigfaltigkeit \(\mathfrak{L}\) überall verschwände. Der nächstliegende Fall, in welchem \(\mathscr{E}\) verschwindet, ist der, dass die Gleichungen
\[P_{\mathfrak{b}}=my'_{\mathfrak{b}}=m\theta'_{\mathfrak{b}}(t,a,\ldots h)\]
bestehen; wir sagen dann, \(\mathscr{E}\) verschwinde in ordentlicher Weise. Geschähe dies längs der Mannigfaltigkeit \(\mathfrak{L}\) überall, so würden die Gleichungen (54) ergeben
\[\frac{\partial\theta_{\mathfrak{c}}}{\partial a}\frac{da}{d\tau} +\cdots+ \frac{\partial\theta_{\mathfrak{c}}}{\partial h}\frac{dh}{d\tau} +\frac{\partial\theta_{\mathfrak{c}}}{\partial t} \left(\frac{dt}{d\tau}-m\right)=0.\]
Hieraus aber würde, da \(\Delta\) von Null verschieden ist, folgen
\[\frac{da}{d\tau}=\frac{db}{d\tau}=\cdots=\frac{dh}{d\tau}=0,\]
\(\mathfrak{L}\) und \(\mathfrak{C}\) müssten also zusammenfallen. Ist dies nicht der Fall und ein ausserordentliches Verschwinden der Grösse \(\mathscr{E}\) ausgeschlossen, das Vorzeichen derselben aber constant, so gilt letzteres, da \(\Omega_0\) von Null verschieden ist, auch von \(\mathscr{E}\Omega_0\) und \(y_0-Y_0\), und diese Grössen haben ein gemeinsames festes Vorzeichen. \NFolio{K}{256}Damit ist das Extremum der Grösse \(y_0\) nachgewiesen; als hinreichende Bedingungen erhält man auch hier eine Jacobi'sche Bedingung, die Existenz eines Feldes, und die mittelst der Grösse \(\mathscr{E}\) ausgedrückte Weierstrass'sche Vorzeichenbedingung.

Um nun auch das Analogon der Legendre'schen Bedingung abzuleiten, setzen wir
\[\begin{gathered} \sqrt{P_0^2+P_1^2+\cdots+P_n^2}=S,\qquad \sqrt{y_0'^2+y_1'^2+\cdots+y_n'^2}=s,\\ S>0,\quad s>0, \end{gathered}\]
\[P_{\mathfrak{b}}=SR_{\mathfrak{b}},\qquad y'_{\mathfrak{b}}=sz_{\mathfrak{b}},\qquad \sum_{\mathfrak{b}}R_{\mathfrak{b}}^2=\sum_{\mathfrak{b}}z_{\mathfrak{b}}^2=1; \tag{60}\]
dann kann längs der Mannigfaltigkeit \(\mathfrak{L}\) die Grösse
\[\overline{\tau}=\int_{\tau_1}^{\tau}S\,d\tau\]
als unabhängige Variable eingeführt werden, wobei \(R_{\mathfrak{b}}\) an Stelle von \(P_{\mathfrak{b}}\) tritt. Denkt man die vorhergehende Entwickelung mit der Variablen \(\overline{\tau}\) durchgeführt, und bezeichnet diese durch \(\tau\), so ist \(S=1\); setzt man ferner \(q=1\) voraus, so dass die Grössen \(\Omega_{\mathfrak{b}}(y,y')\) in den Argumenten \(y'\) homogen von der Dimension Null sind, so erhält man
\[\mathscr{E}=\Omega(y,R)-\sum_{\mathfrak{b}}^{0,n}R_{\mathfrak{b}}\Omega_{\mathfrak{b}}(y,z) \tag{61}\]
oder mit Berücksichtigung der Identität (37)
\[\mathscr{E}=\Omega(y,R)-\sum_{\mathfrak{b}}^{0,n}(R_{\mathfrak{b}}-z_{\mathfrak{b}})\Omega_{\mathfrak{b}}(y,z).\]
Handelt es sich speciell um ein schwaches Extremum, so sind nach den über die Grössen (55) gemachten Bemerkungen die Differenzen \(R_{\mathfrak{p}}-z_{\mathfrak{p}}\) beliebig klein, sobald \(\varepsilon\) hinreichend klein angenommen ist; man kann daher die Grösse \(\Omega(y,R)\) nach Potenzen der Differenzen \(R-z\) entwickeln und erhält
\[\mathscr{E}=\frac12\sum_{\mathfrak{b},\mathfrak{p}}^{0,n}(R_{\mathfrak{b}}-z_{\mathfrak{b}})(R_{\mathfrak{p}}-z_{\mathfrak{p}}) \frac{\partial^2\Omega(y,z)}{\partial z_{\mathfrak{b}}\partial z_{\mathfrak{p}}}+[R-z]_3.\]
Die Differenzen \(R-z\) sind erstens der aus den Identitäten (60) folgenden Gleichung
\[\sum_{\mathfrak{b}} z_{\mathfrak{b}}(R_{\mathfrak{b}}-z_{\mathfrak{b}})+[R-z]_2=0 \tag{62}\]
\NFolio{K}{257}unterworfen, ferner den Gleichungen, welche aus der Taylor'schen Entwickelung des Ausdrucks
\[\varphi_{\mathfrak{a}}(Y_0,y_1,\ldots y_n,R_0,\ldots R_n) -\varphi_{\mathfrak{a}}(y_0,y_1,\ldots y_n,z_0,\ldots z_n)=0\]
folgen, d. h. den Gleichungen
\[\begin{aligned} 0={}&\varphi_{\mathfrak{a}0}(Y_0-y_0)+\sum_{\mathfrak{b}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}(R_{\mathfrak{b}}-z_{\mathfrak{b}})\\ &+[Y_0-y_0,R_{\mathfrak{p}}-z_{\mathfrak{p}}]_2. \end{aligned} \tag{63}\]
Denkt man sich hieraus und aus der Gleichung (62) etwa \(y_0-Y_0\) und \(r+1\) der Grössen \(R-z\) als Potenzreihen der übrigen ausgedrückt, so erhält man für \(\mathscr{E}\) eine Potenzreihe eben dieser Argumente, deren quadratische Glieder genau so gebildet sind, wie wenn in den Gleichungen (62), (63) keine quadratischen, in \(\mathscr{E}\) keine cubischen Glieder vorhanden wären. Die Grösse \(\mathscr{E}\) hat also ein festes Vorzeichen, wenn die quadratische Form
\[Q=\sum_{\mathfrak{p},\mathfrak{q}}^{0,n} \frac{\partial^2\Omega}{\partial y'_{\mathfrak{p}}\partial y'_{\mathfrak{q}}}u_{\mathfrak{p}}u_{\mathfrak{q}}\]
bei den \(r+2\) Bedingungsgleichungen
\[\sum_{\mathfrak{b}} y'_{\mathfrak{b}} u_{\mathfrak{b}}=0,\qquad \varphi_{\mathfrak{a}0}v+\sum_{\mathfrak{b}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}u_{\mathfrak{b}}=0 \tag{64}\]
sich auf eine definite Form von \(n-r-1\) oder \(n-r\) der Argumente \(u\) reduciren lässt, je nachdem die Grössen \(\varphi_{\mathfrak{a}0}\) alle identisch verschwinden oder nicht.

In dieser ganzen Entwickelung beziehen sich die Grössen \(y,y'\) stets auf die bei der Weierstrass'schen Construction erhaltene Extremale 03 und den längs der Mannigfaltigkeit \(\mathfrak{L}\) laufenden Punkt 3; man hat also für \(y_{\mathfrak{b}}\) den Ausdruck \(\theta_{\mathfrak{b}}(t,a,\ldots h)\) zu nehmen. Da die Grössen \(\theta\) aber mit ihren Argumenten stetig veränderlich sind, so hat die quadratische Form \(Q\) die verlangten Eigenschaften in einer gewissen Umgebung der Mannigfaltigkeit \(\mathfrak{C}\), wenn dies für die Elemente der letzteren selbst gilt; d. h. man kann in der obigen hinreichenden Bedingung für das feste Vorzeichen des Ausdrucks \(\mathscr{E}\) die Constanten \(a,b,\ldots h\) durch \(a_0,b_0,\ldots h_0\) ersetzen und die Grössen \(y,y'\) auf die zu untersuchende Extremale \(\mathfrak{C}\) selbst beziehen.

Um diese Bedingung weiter zu vereinfachen, setzen wir
\[y'_{\mathfrak{e}}=p_{\mathfrak{e}} y'_n,\qquad u_{\mathfrak{e}}-p_{\mathfrak{e}}u_n=v_{\mathfrak{e}} \quad(\mathfrak{e}=0,1,\ldots n-1),\]
und berücksichtigen, dass im Falle \(q=1\) aus der Homogeneität der Grössen \(\Omega_{\mathfrak{b}}(y,y')\) die Identitäten
\NFolio{K}{258}\[\sum_{\mathfrak{b}}^{0,n}y'_{\mathfrak{b}} \frac{\partial^2\Omega}{\partial y'_{\mathfrak{b}}\partial y'_{\mathfrak{p}}}=0,\qquad \frac{\partial^2\Omega}{\partial y'_n\partial y'_{\mathfrak{p}}} +\sum_{\mathfrak{e}}^{0,n-1}p_{\mathfrak{e}} \frac{\partial^2\Omega}{\partial y'_{\mathfrak{e}}\partial y'_{\mathfrak{p}}}=0\]
folgen; dann ergiebt sich leicht
\[Q=\sum_{\mathfrak{e},\mathfrak{f}}^{0,n-1} \frac{\partial^2\Omega}{\partial y'_{\mathfrak{e}}\partial y'_{\mathfrak{f}}}v_{\mathfrak{e}}v_{\mathfrak{f}}. \tag{65}\]
Setzt man ferner, um \(q=1\) zu machen,
\[\varphi_{\mathfrak{a}}=y'_n f_{\mathfrak{a}}(y_n,y_0,\ldots y_{n-1},p_0,\ldots p_{n-1}),\quad \frac{\partial f_{\mathfrak{a}}}{\partial p_{\mathfrak{e}}}=f_{\mathfrak{a}\mathfrak{e}},\quad vy'_n=w,\]
so gehen die letzten Gleichungen (64) in folgende über:
\[\frac{\partial f_{\mathfrak{a}}}{\partial y_0}w +\sum_{\mathfrak{e}}^{0,n-1}f_{\mathfrak{a}\mathfrak{e}}v_{\mathfrak{e}}=0, \tag{66}\]
da offenbar
\[\overline{\varphi}_{\mathfrak{a}n}=f_{\mathfrak{a}}-\sum_{\mathfrak{e}}^{0,n-1}p_{\mathfrak{e}} f_{\mathfrak{a}\mathfrak{e}},\]
und von der ersten Gleichung (58)\Sic{K-52} kann abgesehen werden. Der gewöhnliche Fall der Variationsrechnung ist nun, dass \(y_0\) durch eine Quadratur definirt wird; man kann dann annehmen, \(y_0\) kommen in keiner Function\Sic{K-53} \(\varphi_{\mathfrak{a}}\) vor, und \(y'_0\) allein in \(\varphi_0\), und zwar so, dass
\[f_0=-\frac{y'_0}{y'_n} +f(y_n,y_1,\ldots y_{n-1},p_1,\ldots p_{n-1});\]
schreibt man \(x\) für \(y_n\), so hat man das Integral
\[y_0=\int F(x\text{\Sic{K-54}},y_1,\ldots y_{n-1},p_1,\ldots p_{n-1})\,dx\]
zum Extremum zu machen bei den Bedingungen
\[f_{\mathfrak{i}}(x,y_1,\ldots y_{n-1},p_1,\ldots p_{n-1})=0 \quad(\mathfrak{i}=1,2,\ldots r).\]
Die erste Gleichung (66) kann weggelassen werden, da die Form \(Q\) nach (65) von \(v_0\) frei ist; die übrigen werden
\[\sum_{\mathfrak{g}}^{1,n-1}\frac{\partial f_{\mathfrak{i}}}{\partial p_{\mathfrak{g}}}v_{\mathfrak{g}}=0, \tag{67}\]
und da \(\lambda_0\) nach § 58 constant ist, so hat man, wenn
\[\lambda_{\mathfrak{i}}=l_{\mathfrak{i}}\lambda_0,\qquad F=f+l_1f_1+\cdots+l_rf_r,\qquad \Omega=\lambda_0(x'F-y'_0)\]
gesetzt wird, als Gleichungen der Extremalen
\[\frac{\partial F}{\partial y_{\mathfrak{g}}} -\frac{d}{dx}\frac{\partial F}{\partial p_{\mathfrak{g}}}=0.\]
Die Formel (59)\Sic{K-55} ergiebt nun
\NFolio{K}{259}\[x'Q=\lambda_0\sum_{\mathfrak{g},\mathfrak{h}}^{1,n-1} \frac{\partial^2F}{\partial p_{\mathfrak{g}}\partial p_{\mathfrak{h}}}v_{\mathfrak{g}}v_{\mathfrak{h}};\]
wenn daher auf einer gewissen Strecke der Extremale \(\mathfrak{C}\) die Grösse \(x'\) positiv ist, und die Form
\[Q^0=\sum_{\mathfrak{g},\mathfrak{h}}^{1,n-1} \frac{\partial^2F}{\partial p_{\mathfrak{g}}\partial p_{\mathfrak{h}}}v_{\mathfrak{g}}v_{\mathfrak{h}}\]
bei den Bedingungen (67) auf eine definite Form von \(n-1-r\) Argumenten reducirbar ist, so hat \(\mathscr{E}\) ein festes Vorzeichen. Dabei ist das Vorzeichen von \(\mathscr{E}\Omega_0\), da \(\Omega_0=-\lambda_0\), dem der Form \(Q^0\) entgegengesetzt; je nachdem also letztere positiv oder negativ ist, wird die Bedingung des Minimums oder Maximums erfüllt. Damit haben wir das dem Legendre'schen analoge Kriterium des schwachen Extremums in der von Clebsch herrührenden Form abgeleitet.

\Sect{61}

Die in § 57 bewiesene Relation (38) zeigt, dass von den Differentialgleichungen der Extremale immer eine aus den übrigen folgt. Setzt man daher speciell
\[y_n=x=t,\qquad y'_n=1,\qquad y'_{\mathfrak{e}}=\frac{dy_{\mathfrak{e}}}{dx},\]
so werden \(y_0,y_1,\ldots y_{n-1},\lambda_{\mathfrak{a}}\) als Functionen von \(x\) durch die \(n+r+1\) Gleichungen
\[\varphi_{\mathfrak{a}}=0,\qquad \frac{\partial\Omega}{\partial y_{\mathfrak{e}}}-\frac{d\Omega_{\mathfrak{e}}}{dx}=0, \qquad(\mathfrak{e}=0,1,\ldots n-1) \tag{68}\]
bestimmt, und die letzte Gleichung der Extremalen ist eine Folge dieser. Das System
\[\frac{d\varphi_{\mathfrak{a}}}{dx}=0,\qquad \frac{\partial\Omega}{\partial y_{\mathfrak{e}}}-\frac{d\Omega_{\mathfrak{e}}}{dx}=0\]
enthält \(n+r+1\) Gleichungen, welche im Allgemeinen nach den \(n+r+1\) Grössen \(y''_{\mathfrak{e}},\lambda'_{\mathfrak{a}}\) aufgelöst werden können; sie ergeben also \(y_{\mathfrak{e}},\lambda_{\mathfrak{a}}\) als Functionen von \(x\) und \(2n+r+1\) willkürlichen Constanten, etwa den Anfangswerthen von \(y_{\mathfrak{e}},y'_{\mathfrak{e}},\lambda_{\mathfrak{a}}\). Von diesen bestimmen sich \(r+1\) durch die übrigen mittelst der Gleichungen \(\varphi_{\mathfrak{a}}=0\), so dass \(2n\) Constante übrig bleiben; da letztere Gleichungen von \(\lambda_{\mathfrak{a}}\) frei sind, so kann man annehmen, dass die Anfangswerthe der Grössen \(\lambda_{\mathfrak{a}}\) unter den übrig gebliebenen \NFolio{K}{260}\(2n\) Constanten vorkommen. Jetzt bleiben die Gleichungen (34) erfüllt, wenn man in einem Lösungssystem die Functionen \(y_{\mathfrak{e}}\) völlig ungeändert lässt, die Grössen \(\lambda_{\mathfrak{a}}\) aber mit einem constanten Factor multiplicirt; man kann daher, ohne die Allgemeinheit zu verringern, eine der \(2n\) Constanten festlegen und demgemäss setzen
\[y_{\mathfrak{e}}=\psi_{\mathfrak{e}}(x,c_1,c_2,\ldots c_{2n-1}). \tag{69}\]

Bei dem gewöhnlichen Problem der Variationsrechnung hat man
\[\varphi_0=-y'_0+f\left(y_{\mathfrak{c}},\frac{y'_{\mathfrak{c}}}{y'_n}\right)\cdot y'_n,\]
d. h. es ist das bestimmte Integral
\[y_0=\int_{x_0}^{x} f\left(x,y_1,\ldots y_{n-1},\frac{dy_1}{dx},\ldots\frac{dy_{n-1}}{dx}\right)\,dx\]
zum Extremum zu machen. Dann ist der Werth von \(y_0\) für \(x=x_0\) von vorn herein Null, es vermindert sich also die Zahl der willkürlichen Constanten auf \(2(n-1)\).

Fasst man im allgemeinen Falle alle Extremalen (69) ins Auge, welche das Werthsystem
\[x=x_0,\qquad y_0=y_0^0,\ldots y_{n-1}=y_{n-1}^0\]
gemein haben, so sind die Constanten \(c\) den Gleichungen
\[y_{\mathfrak{e}}^0=\psi_{\mathfrak{e}}(x_0,c_1,c_2,\ldots c_{2n-1}) \tag{70}\]
unterworfen. Diese sind Identitäten, wenn man \(n\) Constante \(c\) mit den Grössen \(y_{\mathfrak{e}}^0\) identificirt; bezeichnet man die übrigen \(n-1\) durch \(a,b,\ldots h\), so ist leicht ersichtlich
\[\begin{aligned} \frac{\partial(y_1,y_2,\ldots y_{n-1})}{\partial(a,b,\ldots h)} &=\frac{\partial(x,y_1,\ldots y_{n-1})}{\partial(x,a,\ldots h)}\\ &=\frac{\partial(y_0^0,y_1^0,\ldots y_{n-1}^0,y_1,y_2,\ldots y_{n-1})} {\partial(c_1,c_2,\ldots c_{2n-1})}=\Delta. \end{aligned}\]
Soweit letztere Determinante von Null verschieden ist, bilden die durch die Gleichungen (70) definirten Extremalen ein Feld. Es ist aber keineswegs bewiesen, dass diese Determinante nicht auch identisch verschwinden kann. Hinreichende Bedingungen dafür, dass dies nicht eintrete, geben wir in folgendem Beispiel.

\NFolio{K}{261}\textbf{Beispiel.} Es sei das Extremum des Integrals
\[w=\int f(x,y,y',v,v')\,dx\]
bei der Bedingungsgleichung
\[v'=g(x,y,y',v) \tag{71}\]
und gegebenen Anfangs- und Endwerthen der Grössen \(x,y,v\) zu finden; \(\lambda\) sei der eine Multiplicator, der andere kann \(=1\) gesetzt werden, so dass
\[\Omega=w'-f+\lambda(v'-g);\]
dann kann man, indem der Index 0 sich stets auf die Anfangsstelle \(x=x_0\) bezieht, die Grössen \(y_0,v_0,y'_0,\lambda_0\) als Constante der Extremalen ansehen und hat demnach
\[\Delta= \frac{\partial(y_0,v_0,y,v)}{\partial(y_0,v_0,y'_0,\lambda_0)} =\frac{\partial(y,v)}{\partial(y'_0,\lambda_0)}.\]
Bestimmt man nun die Grösse \(\mu\) durch die Gleichung
\[\mu'+\mu\frac{\partial g}{\partial v}=0,\]
und setzt
\[G=\mu\frac{\partial g}{\partial y} -\frac{d}{dx}\left(\mu\frac{\partial g}{\partial y'}\right),\]
so folgt offenbar, indem man die Gleichung (71) nach \(\lambda_0\) differenzirt und mit \(\mu\) multiplicirt,
\[\begin{aligned} \frac{d}{dx}\left(\mu\frac{\partial v}{\partial\lambda_0}\right) &=\frac{d}{dx}\left(\mu\frac{\partial g}{\partial y'} \frac{\partial y}{\partial\lambda_0}\right) +\left\{\mu\frac{\partial g}{\partial y} -\frac{d}{dx}\left(\mu\frac{\partial g}{\partial y'}\right)\right\} \frac{\partial y}{\partial\lambda_0}\\ &=\frac{d}{dx}\left(\mu\frac{\partial g}{\partial y'} \frac{\partial y}{\partial\lambda_0}\right) +G\frac{\partial y}{\partial\lambda_0}, \end{aligned} \tag{72}\]
und diese Gleichung bleibt gültig, wenn \(\lambda_0\) durch \(y'_0\) ersetzt wird. Da ferner
\[y=y_0+y'_0(x-x_0)+[x-x_0]_2, \tag{73}\]
so ergiebt sich für \(x=x_0\)
\[\frac{\partial y}{\partial\lambda_0} =\frac{\partial y}{\partial y'_0}=0;\]
integrirt man daher die Gleichung (72) nach \(x\), so folgt
\[\mu\frac{\partial v}{\partial\lambda_0} =\mu\frac{\partial g}{\partial y'}\frac{\partial y}{\partial\lambda_0} +\int_{x_0}^{x}G\frac{\partial y}{\partial\lambda_0}\,dx,\]
\[\mu\frac{\partial v}{\partial y'_0} =\mu\frac{\partial g}{\partial y'}\frac{\partial y}{\partial y'_0} +\int_{x_0}^{x}G\frac{\partial y}{\partial y'_0}\,dx,\]
\NFolio{K}{262}und hieraus
\[\mu\Delta= \frac{\partial y}{\partial y'_0} \int_{x_0}^{x}G\frac{\partial y}{\partial\lambda_0}\,dx -\frac{\partial y}{\partial\lambda_0} \int_{x_0}^{x}G\frac{\partial y}{\partial y'_0}\,dx.\]
Substituirt man in dieser Gleichung der Entwickelung (73) gemäss
\[\frac{\partial y}{\partial\lambda_0} =L(x-x_0)^l+[x-x_0]_{l+1},\qquad \frac{\partial y}{\partial y'_0}=x-x_0+[x-x_0]_2,\]
und setzt
\[G=M(x-x_0)^m+[x-x_0]_{m+1},\]
wobei \(L\) und \(M\) nicht verschwinden, so ist \(l\geq 2\) und man erhält
\[\begin{aligned} \mu\Delta &=(x-x_0+\cdots) \int_{x_0}^{x}\left\{LM(x-x_0)^{l+m}+\cdots\right\}\,dx\\ &\quad-[L(x-x_0)^l+\cdots] \int_{x_0}^{x}\left\{M(x-x_0)^{m+1}+\cdots\right\}\,dx\\ &=LM(x-x_0)^{l+m+2} \left(\frac{1}{l+m+1}-\frac{1}{m+2}\right) +[x-x_0]_{l+m+3}. \end{aligned}\]
Da nun die Differenz
\[\frac{1}{l+m+1}-\frac{1}{m+2} =\frac{1-l}{(m+2)(l+m+1)}\]
von Null verschieden ist, so kann \(\Delta\) nur dann identisch verschwinden, wenn eine der Gleichungen
\[\frac{\partial y}{\partial\lambda_0}=0,\qquad G=0\]
längs der betrachteten Extremale für alle Werthe von \(x\) besteht.

\setcounter{footnote}{0}\PaperStart{9}{Das Extremum von Doppelintegralen}
\NFolio{K}{263}\PartTitle{Achter Abschnitt.}{Das Extremum von Doppelintegralen.}

\Sect{62}

Eine Oberfläche \(\mathfrak{S}\) sei dadurch definirt, dass die rechtwinkeligen Coordinaten \(x,y,z\) Functionen zweier Parameter \(u,v\) gleichgesetzt werden; die Ableitungen nach letzteren seien in der gewöhnlichen Weise durch Suffixe bezeichnet, so dass
\[\frac{\partial x}{\partial u}=x_u, \qquad \frac{\partial x}{\partial v}=x_v,\ldots\]
Wir betrachten dann solche über die Fläche \(\mathfrak{S}\) hin gebildete \Example{11}Doppelintegrale
\[J=\iint_{\mathfrak{S}} \Phi(x,y,z,x_u,y_u,z_u,x_v,y_v,z_v)\,du\,dv,\]
welche durch die Fläche \(\mathfrak{S}\) allein bestimmt sind, nicht aber von der speciellen Natur des Zusammenhanges zwischen \(x,y,z\) einerseits und \(u,v\) andererseits abhängen; erhält man die Fläche \(\mathfrak{S}\) auch, indem man \(x,y,z\) als Functionen der Parameter \(p,q\) darstellt, so sei
\[J=\iint_{\mathfrak{S}} \Phi(x,y,z,x_p,y_p,z_p,x_q,y_q,z_q)\,dp\,dq,\]
wenn, wie die Bezeichnung andeutet, über das der Fläche \(\mathfrak{S}\) entsprechende Gebiet in den Variabeln \(p,q\) integrirt wird. Sieht man letztere als Functionen von \(u\) und \(v\) an, deren Functionaldeterminante positiv sei, so ergiebt die letzte Gleichung
\[J=\iint_{\mathfrak{S}} \Phi(x,y,z,x_p,y_p,z_p,x_q,y_q,z_q) \frac{\partial(p,q)}{\partial(u,v)}\,du\,dv;\]
hieraus folgt, indem man die Fläche \(\mathfrak{S}\) durch einen beliebig kleinen Theil ersetzt, die Identität
\NFolio{K}{264}\[\begin{aligned} &\Phi(x,y,z,x_u,y_u,z_u,x_v,y_v,z_v)\\ &\qquad= \Phi(x,y,z,x_p,y_p,z_p,x_q,y_q,z_q) \frac{\partial(p,q)}{\partial(u,v)}. \end{aligned} \tag{1}\]
Wenn die Function \(\Phi\) so beschaffen ist, dass diese Relation für jede beliebige Fläche \(\mathfrak{S}\) besteht, können aus ihr eine Reihe nützlicher Identitäten abgeleitet werden.

Es sei speciell durch die Gleichungen
\[x=f(p,q),\qquad y=g(p,q),\qquad z=h(p,q),\]
deren rechte Seiten in einem gewissen Gebiet reguläre Functionen ihrer Argumente sind, ein Flächenstück \(\mathfrak{S}_0\) definirt, dessen Elemente nur solche Werthsysteme
\[x,y,z,x_p,y_p,z_p,x_q,y_q,z_q\]
ergeben, in welchen die Function \(\Phi\) regulär ist. Dasselbe Flächenstück wird dann auch durch die Gleichungen
\[x=f(u+\rho,v+\sigma),\quad y=g(u+\rho,v+\sigma),\quad z=h(u+\rho,v+\sigma)\]
dargestellt, in welchen \(\rho,\sigma\) reguläre Functionen von \(u,v\) bedeuten, welche wir als klein ansehen wollen; sie seien etwa mit einem constanten Factor \(\varepsilon\) behaftet, der beliebig klein gemacht werden kann. Die Werthsysteme \(p,q\) und \(u,v\), welche demselben Punkte von \(\mathfrak{S}_0\) zugehören, sind dann durch die Gleichungen
\[p=u+\rho,\qquad q=v+\sigma\]
verbunden, und die Functionaldeterminante
\[\frac{\partial(p,q)}{\partial(u,v)} = \begin{vmatrix} 1+\rho_u & \sigma_u\\ \rho_v & 1+\sigma_v \end{vmatrix} =1+\rho_u+\sigma_v+[\varepsilon]_2\]
ist positiv. Setzt man ferner
\[\begin{aligned} \xi&=\rho f_p(u,v)+\sigma f_q(u,v),\\ \eta&=\rho g_p(u,v)+\sigma g_q(u,v), &\zeta&=\rho h_p(u,v)+\sigma h_q(u,v), \end{aligned}\]
so hat man die Taylor'schen Entwickelungen
\[\begin{aligned} x&=f(u,v)+\xi+[\varepsilon]_2,\\ y&=g(u,v)+\eta+[\varepsilon]_2, &z&=h(u,v)+\zeta+[\varepsilon]_2; \end{aligned}\]
aus diesen folgt unmittelbar, indem man nach \(u\) und \(v\) differenzirt
\[\begin{aligned} x_u-f_p(u,v)&=\xi_u+[\varepsilon]_2,\\ y_u-g_p(u,v)&=\eta_u+[\varepsilon]_2, &z_u-h_p(u,v)&=\zeta_u+[\varepsilon]_2,\\ x_v-f_q(u,v)&=\xi_v+[\varepsilon]_2,\\ y_v-g_q(u,v)&=\eta_v+[\varepsilon]_2, &z_v-h_q(u,v)&=\zeta_v+[\varepsilon]_2, \end{aligned}\]
\NFolio{K}{265}und die vorausgesetzte Identiät\Sic{K-56} (1) ergiebt
\[\begin{aligned} &\Phi\bigl(f(p,q),\ldots f_p(p,q)\ldots\bigr) \bigl(1+\rho_u+\sigma_v+[\varepsilon]_2\bigr)\\ &\qquad=\Phi(x,\ldots x_u,\ldots)\\ &\qquad=\Phi\left( f(u+\rho,v+\sigma),\ldots \frac{\partial f(u+\rho,v+\sigma)}{\partial u},\ldots \right)\\ &\qquad=\Phi\bigl( f(u,v)+\xi+[\varepsilon]_2,\ldots f_p(u,v)+\xi_u+[\varepsilon]_2,\ldots \bigr). \end{aligned} \tag{2}\]
Der letzte dieser Ausdrücke kann geschrieben werden
\[\begin{aligned} &\Phi+\Phi_x\xi+\Phi_y\eta+\Phi_z\zeta +\Phi_{x_u}\xi_u+\Phi_{y_u}\eta_u+\Phi_{z_u}\zeta_u +\Phi_{x_v}\xi_v\\ &\qquad+\Phi_{y_v}\eta_v+\Phi_{z_v}\zeta_v+[\varepsilon]_2, \end{aligned}\]
wobei die Argumente der Functionszeichen \(\Phi\) seien
\[\begin{aligned} x&=f(u,v),&y&=g(u,v),&z&=h(u,v),\\ x_u&=f_p(u,v),&\ldots\quad x_v&=f_q(u,v),&\ldots \end{aligned} \tag{3}\]
Andererseits kann man entwickeln
\[\Phi\bigl(f(p,q),\ldots f_p(p,q),\ldots\bigr) =\Phi+\rho\frac{\partial\Phi}{\partial u} +\sigma\frac{\partial\Phi}{\partial v}+[\varepsilon]_2,\]
wobei rechts ebenfalls unter dem Zeichen \(\Phi\) die Argumente (3) einzusetzen sind. Lässt man daher in der Gleichung (2) die Glieder \([\varepsilon]_2\) weg, so ergiebt sich
\[\begin{aligned} &\Phi_x\xi+\Phi_y\eta+\Phi_z\zeta +\Phi_{x_u}\xi_u+\Phi_{y_u}\eta_u+\Phi_{z_u}\zeta_u\\ &\quad+\Phi_{x_v}\xi_v+\Phi_{y_v}\eta_v+\Phi_{z_v}\zeta_v\\ &\qquad=\Phi(\rho_u+\sigma_v) +\rho\frac{\partial\Phi}{\partial u} +\sigma\frac{\partial\Phi}{\partial v}\\ &\qquad=\frac{\partial(\rho\Phi)}{\partial u} +\frac{\partial(\sigma\Phi)}{\partial v}. \end{aligned}\]
Die linke Seite dieser Gleichung transformiren wir mittelst der Identität
\[\Phi_{x_u}\xi_u =\frac{\partial(\xi\Phi_{x_u})}{\partial u} -\xi\frac{\partial\Phi_{x_u}}{\partial u}\]
und der dieser analogen und setzen
\[\begin{aligned} P&=\Phi_x-\frac{\partial\Phi_{x_u}}{\partial u} -\frac{\partial\Phi_{x_v}}{\partial v},\\ Q&=\Phi_y-\frac{\partial\Phi_{y_u}}{\partial u} -\frac{\partial\Phi_{y_v}}{\partial v},\\ R&=\Phi_z-\frac{\partial\Phi_{z_u}}{\partial u} -\frac{\partial\Phi_{z_v}}{\partial v}. \end{aligned}\]
Dann erhalten wir
\NFolio{K}{266}\[\begin{aligned} P\xi+Q\eta+R\zeta &=\frac{\partial}{\partial u} \bigl(\rho\Phi-\xi\Phi_{x_u}-\eta\Phi_{y_u}-\zeta\Phi_{z_u}\bigr)\\ &\quad+\frac{\partial}{\partial v} \bigl(\sigma\Phi-\xi\Phi_{x_v}-\eta\Phi_{y_v}-\zeta\Phi_{z_v}\bigr). \end{aligned}\]
Substituiren wir für \(\xi,\eta,\zeta\) ihre Werthe, und berücksichtigen, dass das Argumentsystem (3) zu nehmen ist, dass ferner \(\rho,\sigma\), abgesehen von dem in ihnen enthaltenen Factor \(\varepsilon\), willkürliche Functionen sind, so können in der erhaltenen Gleichung die Factoren der Grössen \(\rho,\sigma,\rho_u,\sigma_u,\rho_v,\sigma_v\) beiderseits gleich gesetzt werden, und es ergeben sich die Identitäten
\[Px_u+Qy_u+Rz_u=0, \qquad Px_v+Qy_v+Rz_v=0. \tag{4}\]
\[\begin{aligned} \Phi &=x_u\Phi_{x_u}+y_u\Phi_{y_u}+z_u\Phi_{z_u} =x_v\Phi_{x_v}+y_v\Phi_{y_v}+z_v\Phi_{z_v},\\ 0 &=x_u\Phi_{x_v}+y_u\Phi_{y_v}+z_u\Phi_{z_v} =x_v\Phi_{x_u}+y_v\Phi_{y_u}+z_v\Phi_{z_u}, \end{aligned} \tag{5}\]
in welchen \(x,y,z\) als willkürliche Functionen von \(u\) und \(v\) anzusehen sind.

\Sect{63}

Jetzt werde das Integral \(J\) gebildet, indem man über ein bestimmtes Flächenstück \(\mathfrak{S}\) integrirt, auf welchem \(x\) und \(y\)\Sic{K-57} eindeutige, stetige, mit ebensolchen ersten und zweiten Ableitungen versehene Functionen von \(u\) und \(v\) sind, und die Functionaldeterminanten
\[\frac{\partial(y,z)}{\partial(u,v)},\qquad \frac{\partial(z,x)}{\partial(u,v)},\qquad \frac{\partial(x,y)}{\partial(u,v)} \tag{6}\]
nirgends zugleich verschwinden. Deutet man \(u\) und \(v\) als rechtwinkelige Coordinaten in der Ebene, so mögen die Punkte des Flächenstückes \(\mathfrak{S}\) einem Gebiet \(\mathfrak{U}\) entsprechen, welches von einer in sich zurücklaufenden, sich selbst nicht schneidenden Curve \(\mathfrak{K}\) begrenzt wird. Diese begegne keiner der Geraden \(u=\operatorname{const.}\), \(v=\operatorname{const.}\) unendlich oft und bestehe aus einer endlichen Anzahl von Stücken, längs deren \(u\) und \(v\) stetige, mit stetigen ersten Ableitungen versehene Functionen eines Parameters \(t\) sind. Der Curve \(\mathfrak{K}\) entspreche die Begrenzungslinie der Fläche \(\mathfrak{S}\), welche durch \(\mathfrak{C}\) bezeichnet werde.

Es seien ferner \(\delta x,\delta y,\delta z\) Functionen von \(u\) und \(v\), welche dieselben Stetigkeitseigenschaften wie \(x,y,z\) besitzen; dann entspricht dem Gebiet \(\mathfrak{U}\) ein auf \(\mathfrak{S}\) in eindeutig umkehrbarer Weise bezogenes Flächenstück \(\mathfrak{S}^0\), welches vom Punkte \((x+\delta x,\) \NFolio{K}{267}\(y+\delta y,z+\delta z)\) durchlaufen wird. Irgend eine Grösse \(\omega\), deren Werth durch das Flächenstück \(\mathfrak{S}\) bestimmt ist, gehe, wenn dieses durch \(\mathfrak{S}^0\) ersetzt wird, in \(\omega+\Delta\omega\) über; sieht man die Grössen \(\delta x,\delta y,\delta z\) und ihre ersten Ableitungen als klein an, d. h. vernachlässigt man in jeder nach diesen Grössen fortschreitenden Taylor'schen Entwickelung alle Glieder von zweiter und höherer Dimension, so gehe \(\Delta\omega\) in die Variation \(\delta\omega\) über. Da nun offenbar \(x\) in \(x+\delta x\) und \(x_u\) in \(\frac{\partial(x+\delta x)}{\partial u}\) übergeht, so hat man
\[\delta x=\Delta x,\quad \delta x_u=\Delta x_u=\frac{\partial\delta x}{\partial u},\quad \delta x_v=\Delta x_v=\frac{\partial\delta x}{\partial v}\]
und ähnliche Gleichungen gelten für \(y\) und \(z\). Das Flächenstück \(\mathfrak{S}^0\) hat alle für \(\mathfrak{S}\) vorausgesetzten Eigenschaften; auch die auf die Grössen (6) bezügliche Annahme ist erfüllt, wenn die Grössen \(\delta x,\delta x_u,\ldots\delta z_v\) dem absoluten Betrage nach klein genug sind.

Die angegebene Vernachlässigung werde speciell in der Taylor'schen Entwickelung
\[\Delta\Phi=\Phi_x\delta x+\Phi_{x_u}\delta x_u+\Phi_{x_v}\delta x_v +\cdots+[\delta x,\delta x_u,\delta x_v,\ldots]_2\]
durchgeführt, wobei, wie fortan oft geschehen soll, den \(x\) enthaltenden Gliedern gleichgebildete weggelassen sind, in welchen \(x\) durch \(y\) und \(z\) ersetzt ist. Dann ergiebt die Definition des Zeichens \(\delta\)
\[\delta\Phi=\Phi_x\delta x+\Phi_{x_u}\delta x_u+\Phi_{x_v}\delta x_v+\cdots\]
Das Integral \(J\) erhält beim Uebergang von \(\mathfrak{S}\) zu \(\mathfrak{S}^0\) den Zuwachs
\[\iint_{\mathfrak{S}}\Delta\Phi\,du\,dv =\iint_{\mathfrak{S}}du\,dv \bigl(\delta\Phi+[\delta x,\delta x_u,\ldots\delta z_v]_2\bigr);\]
daraus folgt
\[\delta J=\iint_{\mathfrak{S}}du\,dv\,\delta\Phi.\]
Diesen Ausdruck transformiren wir mittelst der Identität
\[\Phi_{x_u}\delta x_u +\delta x\frac{\partial\Phi_{x_u}}{\partial u} =\frac{\partial(\Phi_{x_u}\delta x)}{\partial u},\]
und der analogen; wir erhalten so
\[\delta J=\iint_{\mathfrak{S}}du\,dv \bigl(P\delta x+Q\delta y+R\delta z\bigr) +\iint_{\mathfrak{S}}du\,dv \left(\frac{\partial U}{\partial u}+\frac{\partial V}{\partial v}\right),\]
wobei gesetzt ist
\[U=\Phi_{x_u}\delta x+\Phi_{y_u}\delta y+\Phi_{z_u}\delta z, \qquad V=\Phi_{x_v}\delta x+\Phi_{y_v}\delta y+\Phi_{z_v}\delta z.\]

\NFolio{K}{268}Der letzte Summand des Ausdrucks \(\delta J\) kann in ein einfaches Integral umgewandelt werden. Wählt man nämlich auf der Curve \(\mathfrak{K}\), d. h. der Begrenzung des Gebiets \(\mathfrak{U}\), die Richtung wachsender Parameter \(t\) so, dass sie zu der nach dem Inneren des Gebiets \(\mathfrak{U}\) gerichteten Normale so liegt, wie die \(+u\)-Axe zur \(+v\)-Axe, so bildet die Richtung wachsender \(t\) mit der \(+u\)-Axe denselben concaven Winkel, wie die bezeichnete Normale mit der Richtung \(+v\). Nun ist \(du:dt\) positiv oder negativ, je nachdem die Richtung wachsender \(t\) mit der \(+u\)-Axe einen spitzen oder stumpfen Winkel bildet; bewegt man sich also auf einer Geraden \(u=\operatorname{const.}\), welche in das Gebiet \(\mathfrak{U}\) ein- und wieder austritt, in der Richtung wachsender \(v\), so ist \(du:dt\) positiv in den Eintritts-, negativ in den Austrittspunkten. Man bilde nun das Integral
\[\iint\frac{\partial V}{\partial v}\,du\,dv,\]
indem man zuerst längs eines Streifens von der Breite \(|du|\), welcher von zwei Geraden \(u=\operatorname{const.}\) begrenzt wird, integrirt; ist 0 beim Fortgang in der Richtung \(+v\) ein Eintrittspunkt, 1 der nächstfolgende Austrittspunkt, so liefert das zwischen beiden liegende Stück des Streifens für das Integral den Beitrag
\[|du|\int\frac{\partial V}{\partial v}\,dv =|du|\left.V\right|_0^1,\]
und man hat nach dem Obigen, wenn \(dt\) positiv ist,
\[|du|=\left.\frac{du}{dt}\,dt\right|^0 =-\left.\frac{du}{dt}\,dt\right|^1;\]
das erhaltene Theilintegral kann daher geschrieben werden
\[-\left.dt\,\frac{du}{dt}V\right|^1 -\left.dt\,\frac{du}{dt}V\right|^0.\]
Die Summe aller dieser Theilintegrale ist
\[\iint_{\mathfrak{S}}\frac{\partial V}{\partial v}\,du\,dv =-\int_0^{t_0}V\frac{du}{dt}\,dt,\]
wenn die ganze Curve \(\mathfrak{K}\) dem Intervall von 0 bis \(t_0\) entspricht. Diese Argumentation ist bei den vorausgesetzten Eigenschaften der Curve \(\mathfrak{K}\) berechtigt und das Integral rechts hat einen bestimmten Sinn und Werth.

\NFolio{K}{269}Vertauscht man die Axen \(v\) und \(u\), so muss die Richtung wachsender \(t\) umgekehrt werden, damit ihre bisherige Beziehung zu den Axen erhalten bleibe; setzt man
\[t'=-t+t_0,\]
so erhält man zunächst
\[\iint_{\mathfrak{S}}\frac{\partial U}{\partial u}\,du\,dv =-\int_0^{t_0}U\frac{dv}{dt'}\,dt',\]
und wenn man hier wieder \(t\) einführt,
\[\iint_{\mathfrak{S}}\frac{\partial U}{\partial u}\,du\,dv =-\int_{t_0}^{0}U\frac{dv}{dt}\,dt =+\int_0^{t_0}U\frac{dv}{dt}\,dt.\]
Versteht man daher in einfachen Integralen unter \(du,dv\) die mit positivem \(dt\) gebildeten Differentiale
\[du=\frac{du}{dt}\,dt,\qquad dv=\frac{dv}{dt}\,dt,\]
so kann man den erhaltenen Ausdruck für \(\delta J\) in folgende Gestalt bringen:
\[\delta J=\iint_{\mathfrak{S}}du\,dv \bigl(P\delta x+Q\delta y+R\delta z\bigr) +\int_{\mathfrak{C}}(U\,dv-V\,du).\]

Der Sinn, in welchem das einfache Integral zu bilden ist, bestimmt sich an der Fläche \(\mathfrak{S}\) in folgender Weise. Ein Punkt ihres Inneren sei 0, der entsprechende der \(uv\)-Ebene \(u_0,v_0\); den von 0 ausgehenden Elementen
\[dv=0,\quad du>0;\qquad du=0,\quad dv>0,\]
welche \((u)\) und \((v)\) heissen mögen, entsprechen die Richtungen \(+u,+v\), vom Punkte \((u_0,v_0)\) aus gezogen. Geht ein Linienelement durch den von \((u)\) und \((v)\) gebildeten concaven Winkel hindurch aus ersterem in letzteres über, wodurch ein bestimmter positiver Drehungssinn definirt wird, so fällt das Element unterwegs in keine der Linien \(u=\operatorname{const.}\), \(v=\operatorname{const.}\); die entsprechende Richtung in der \(uv\)-Ebene geht also aus der Lage \(+u\) durch den von dieser mit der Richtung \(+v\) gebildeten rechten Winkel in letztere über, dreht sich also in dem Sinne, in welchem eine Richtung, die zu Anfang mit derjenigen wachsender \(t\) längs der Curve \(\mathfrak{K}\) übereinstimmt, gedreht werden muss, um in eine nach dem Inneren des Gebiets \(\mathfrak{U}\) weisende überzugehen. Letzterer entspricht auf der Fläche \(\mathfrak{S}\) eine nach ihrem Inneren von einem \NFolio{K}{270}Punkte der \Example{54}Randlinie \(\mathfrak{C}\) ausgehende Richtung; eine solche liegt daher zur Integrationsrichtung wie \((v)\) zu \((u)\). Die gegenseitige Orientirung der Richtungen \((u),(v)\) ist übrigens in allen Punkten der Fläche \(\mathfrak{S}\) dieselbe, da die Linien \(u=\operatorname{const.}\), \(v=\operatorname{const.}\) wegen der auf die Grössen (6) bezüglichen Voraussetzung nirgends dieselbe Richtung haben. Von einer bestimmten Seite der Fläche \(\mathfrak{S}\) gesehen, liegt \((v)\) zu \((u)\) wie Süd zu West; von dieser Seite gesehen erscheint die Integrationsrichtung übereinstimmend mit dem Umlauf von Westen über Süden nach Osten.

Diejenige Normale, welche zu \((u)\) und \((v)\) so liegt, wie die Axe \(+z\) zu \(+x\) und \(+y\), bezeichnen wir stets durch \(n\), ihre Richtungscosinus durch \(X,Y,Z\); sie behält ihre Richtung, wenn man für \(u\) und \(v\) neue Parameter einführt, deren nach \(u\) und \(v\) gebildete Functionaldeterminante positiv ist.

\Sect{64}

Soll die Fläche \(\mathfrak{S}\) im Vergleich zu allen benachbarten Flächen mit derselben Randlinie \(\mathfrak{C}\) ein Extremum des Integrals \(J\) liefern, so muss \(\Delta J\) ein festes Vorzeichen besitzen, sobald die Grössen \(\delta x,\delta y,\delta z\) und ihre ersten Ableitungen dem absoluten Werthe nach unterhalb einer gewissen Grenze liegen. Um hieraus Folgerungen zu ziehen, nehmen wir an, das Rechteck, in welchem
\[u_0\leq u\leq u_1,\qquad v_0\leq v\leq v_1, \tag{7}\]
gehöre ganz dem Inneren von \(\mathfrak{U}\) an; und es sei für dieses Rechteck
\[\delta x=\varepsilon T,\quad T=(u-u_0)^3(u_1-u)^3(v_1-v)^3(v-v_0)^3, \quad \delta y=\delta z=0,\]
ausserhalb desselben aber
\[\delta x=\delta y=\delta z=0.\]
Dann sind die Grössen \(\delta x,\delta y,\delta z\) nebst ihren ersten und zweiten Ableitungen in der ganzen Fläche \(\mathfrak{S}\) stetig und verschwinden längs der Curve \(\mathfrak{C}\); die Fläche \(\mathfrak{S}^0\) hat daher alle für \(\mathfrak{S}\) vorausgesetzten Eigenschaften, und muss bei hinreichend kleinen Werthen der Constanten \(\varepsilon\) das Vorzeichen der Grösse \(\Delta J\) constant machen. Dies erfordert, da
\[\Delta J=\delta J+[\varepsilon]_2,\]
und \(\delta J\) das einzige in \(\varepsilon\) lineare Glied ist, nach § 7
\[\delta J=\varepsilon\iint PT\,du\,dv=0,\]
\NFolio{K}{271}wobei über das Gebiet (7) zu integriren ist. Da letzteres beliebig klein und an beliebiger Stelle abgegrenzt werden kann, \(T\) aber in seinem Inneren positiv ist, so folgt für die ganze Fläche \(\mathfrak{S}\)
\[P=0,\qquad \Phi_x-\frac{\partial\Phi_{x_u}}{\partial u} -\frac{\partial\Phi_{x_v}}{\partial v}=0.\]
Ebenso ergiebt sich
\[Q=0,\qquad \Phi_y-\frac{\partial\Phi_{y_u}}{\partial u} -\frac{\partial\Phi_{y_v}}{\partial v}=0,\]
\[R=0,\qquad \Phi_z-\frac{\partial\Phi_{z_u}}{\partial u} -\frac{\partial\Phi_{z_v}}{\partial v}=0,\]
und die Identitäten (4) zeigen, dass immer eine dieser Gleichungen eine Folge der beiden übrigen ist. Eine diesen drei Gleichungen genügende Fläche heisse eine \emph{Extremale} des Integrals \(J\).

In ähnlicher Weise kann man auch nothwendige Bedingungen für ein gewisses relatives Extremum des Integrals \(J\) ableiten. Die für dieses und seinen Integranden eingeführten Voraussetzungen mögen auch für das Integral
\[K=\iint_{\mathfrak{S}} \Psi(x,y,z,x_u,y_u,z_u,x_v,y_v,z_v)\,du\,dv\]
gelten; die Grössen \(P,Q,R\) mögen, wenn man \(\Phi\) durch \(\Psi\) ersetzt, in \(\bar P,\bar Q,\bar R\) übergehen. Dann variiren wir ausser dem Gebiet (7) auch das durch die Ungleichungen
\[u_2\leq u\leq u_3,\qquad v_2\leq v\leq v_3 \tag{8}\]
definirte, welches von jenem getrennt liege, aber ebenfalls noch im Inneren von \(\mathfrak{U}\), und setzen
\[T_0=(u-u_2)^3(u_3-u)^3(v-v_2)^3(v_3-v)^3;\]
für das Gebiet (7) sei, indem wir unter \(\alpha,\alpha_0,\ldots\) Constante verstehen,
\[\delta x=\alpha T,\qquad \delta y=\beta T,\qquad \delta z=\gamma T,\]
für das Gebiet (8) dagegen
\[\delta x=\alpha_0T_0,\qquad \delta y=\beta_0T_0, \qquad \delta z=\gamma_0T_0;\]
ausserhalb beider sei überall
\[\delta x=\delta y=\delta z=0.\]
Dann haben die Variationen in der ganzen Fläche \(\mathfrak{S}\) dieselben Stetigkeitseigenschaften wie oben, und verschwinden auf der Randlinie \(\mathfrak{C}\); setzt man
\NFolio{K}{272}\[\begin{aligned} p&=\int_{u_0}^{u_1}\!\int_{v_0}^{v_1}TP\,du\,dv, &\bar p&=\int_{u_0}^{u_1}\!\int_{v_0}^{v_1}T\bar P\,du\,dv,\\ p_0&=\int_{u_2}^{u_3}\!\int_{v_2}^{v_3}T_0P\,du\,dv, &\bar p_0&=\int_{u_2}^{u_3}\!\int_{v_2}^{v_3}T_0\bar P\,du\,dv \end{aligned}\]
und definirt in ähnlicher Weise die Grössen \(q,\bar q,\ldots r,\bar r,\ldots\) indem man \(P\) durch \(Q\) und \(R\) ersetzt, so hat man
\[\begin{aligned} \delta J &=\iint_{\mathfrak{S}}(P\delta x+Q\delta y+R\delta z)\,du\,dv\\ &=\alpha p+\beta q+\gamma r+\alpha_0p_0+\beta_0q_0+\gamma_0r_0,\\ \delta K &=\alpha\bar p+\beta\bar q+\gamma\bar r +\alpha_0\bar p_0+\beta_0\bar q_0+\gamma_0\bar r_0; \end{aligned}\]
ferner ist
\[\Delta J=\delta J+[\alpha,\beta,\ldots\gamma_0]_2, \qquad \Delta K=\delta K+[\alpha,\beta,\ldots\gamma_0]_2.\]
Soll daher bei der Voraussetzung
\[\Delta K=0\]
die Grösse \(\Delta J\) ein festes Vorzeichen haben, so ergiebt der Satz des § 7 unmittelbar, dass jede Determinante, welche aus zwei Verticalen des Schemas
\[\begin{array}{cccccc} p,&q,&r,&p_0,&q_0,&r_0,\\ \bar p,&\bar q,&\bar r,&\bar p_0,&\bar q_0,&\bar r_0, \end{array} \tag{9}\]
gebildet ist, verschwindet. Da nun die Gebiete (7) und (8), indem man die Stellen \(0\ (u_0,v_0)\) und \(2\ (u_2,v_2)\) festhält, unendlich verkleinert werden können, so lehrt die in § 32 benutzte Betrachtung gewisser Mittelwerthe, dass für die Determinanten des Schemas
\[\begin{array}{cccccc} P\!\mid^0,&Q\!\mid^0,&R\!\mid^0,&P\!\mid^2,&Q\!\mid^2,&R\!\mid^2\\ \bar P\!\mid^0,&\bar Q\!\mid^0,&\bar R\!\mid^0, &\bar P\!\mid^2,&\bar Q\!\mid^2,&\bar R\!\mid^2 \end{array}\]
dieselben Gleichungen gelten wie für die des Schemas (9). Hieraus folgt, wenn man 0 als veränderlich und 2 als fest ansieht, dass bei angemessener Wahl der Constanten \(\mu,\bar\mu\) längs der ganzen Fläche \(\mathfrak{S}\) die Differentialgleichungen
\[\mu P+\bar\mu\bar P =\mu Q+\bar\mu\bar Q =\mu R+\bar\mu\bar R=0\]
bestehen. Eine Fläche, die diesen Gleichungen bei einem beliebigen System von Null verschiedener Werthe \(\mu,\bar\mu\) genügt, heisse eine \emph{Extremale} für das vorgelegte Problem des relativen Extremums. Sieht man von den Fällen ab, in welchen \(\mathfrak{S}\) für eins
\NFolio{K}{273}der Integrale \(J,K\) Extremale im Sinne des absoluten Extremums ist, so hat man als nothwendige Bedingungen des relativen Extremums die Differentialgleichungen
\[P+\lambda\bar P=Q+\lambda\bar Q=R+\lambda\bar R=0,\]
in welchen \(\lambda\) eine endliche, nicht verschwindende Constante bedeutet.

\textbf{Aufgabe XIV.} Die Fläche kleinsten Inhalts bei gegebener Begrenzung zu finden. Setzen wir mit Gauss
\[\begin{aligned} E&=x_u^2+y_u^2+z_u^2, &F&=x_ux_v+y_uy_v+z_uz_v,\\ G&=x_v^2+y_v^2+z_v^2, \end{aligned}\]
so ist das Flächenintegral
\[J=\iint\sqrt{EG-F^2}\,du\,dv;\]
wir haben also
\[\begin{aligned} \Phi&=\sqrt{EG-F^2}\\ &=\sqrt{(y_uz_v-z_uy_v)^2+(z_ux_v-x_uz_v)^2+(x_uy_v-y_ux_v)^2} \end{aligned}\]
zu setzen; da \(J\) von der Wahl der Variablen \(u,v\) unabhängig ist, gelten die in § 62 abgeleiteten Identitäten. Die mit positiver Quadratwurzel gebildeten Grössen
\[X=\frac{y_uz_v-y_vz_u}{\sqrt{EG-F^2}},\qquad Y=\frac{z_ux_v-z_vx_u}{\sqrt{EG-F^2}},\qquad Z=\frac{x_uy_v-x_vy_u}{\sqrt{EG-F^2}}\]
sind die Richtungscosinus der in § 63 definirten Normale \(n\). Man findet ferner
\[\begin{aligned} \Phi_{x_u}&=y_vZ-z_vY,& \Phi_{y_u}&=z_vX-x_vZ,& \Phi_{z_u}&=x_vY-y_vX,\\ \Phi_{x_v}&=-y_uZ+z_uY,& \Phi_{y_v}&=-z_uX+x_uZ,& \Phi_{z_v}&=-x_uY+y_uX; \end{aligned} \tag{10}\]
die Gleichungen der Extremalen sind daher
\[-P=\frac{\partial(y_vZ-z_vY)}{\partial u} -\frac{\partial(y_uZ-z_uY)}{\partial v}=0,\ldots\]
oder ausgerechnet:
\[\begin{aligned} y_vZ_u-z_vY_u-(y_uZ_v-z_uY_v)&=0,\\ z_vX_u-x_vZ_u-(z_uX_v-x_uZ_v)&=0,\\ x_vY_u-y_vX_u-(x_uY_v-y_uX_v)&=0. \end{aligned}\]
Multiplicirt man mit \(X,Y,Z\) und addirt, so folgt
\NFolio{K}{274}\[\begin{vmatrix} X&Y&Z\\ x_v&y_v&z_v\\ X_u&Y_u&Z_u \end{vmatrix} - \begin{vmatrix} X&Y&Z\\ x_u&y_u&z_u\\ X_v&Y_v&Z_v \end{vmatrix} =-PX-QY-RZ=0. \tag{11}\]
In der ersten Determinante setze man für \(X,Y,Z\) ihre oben angegebenen Werthe, und lasse den Factor \((EG-F^2)^{-\frac12}\) weg; dann erhält man
\[\begin{vmatrix}y_u&z_u\\y_v&z_v\end{vmatrix} \begin{vmatrix}y_v&z_v\\Y_u&Z_u\end{vmatrix} + \begin{vmatrix}z_u&x_u\\z_v&x_v\end{vmatrix} \begin{vmatrix}z_v&x_v\\Z_u&X_u\end{vmatrix} + \begin{vmatrix}x_u&y_u\\x_v&y_v\end{vmatrix} \begin{vmatrix}x_v&y_v\\X_u&Y_u\end{vmatrix} = \begin{vmatrix} F&x_uX_u+y_uY_u+z_uZ_u\\ G&x_vX_u+y_vY_u+z_vZ_u \end{vmatrix}.\]
Nun werde weiter gesetzt
\[\begin{aligned} D&=Xx_{uu}+Yy_{uu}+Zz_{uu} =-x_uX_u-y_uY_u-z_uZ_u,\\ D'&=-X_vx_u-Y_vy_u-Z_vz_u =-x_vX_u-y_vY_u-z_vZ_u,\\ D''&=Xx_{vv}+Yy_{vv}+Zz_{vv} =-x_vX_v-y_vY_v-z_vZ_v, \end{aligned}\]
wobei die Gleichheit des zweiten und dritten Aggregats jeder Reihe aus den Identitäten
\[x_uX+y_uY+z_uZ=x_vX+y_vY+z_vZ=0\]
folgt, indem man nach \(u\) und \(v\) differenzirt; operirt man sodann an der zweiten Determinante in der Gleichung (11) ebenso wie an der ersten, so ergiebt sich
\[\begin{vmatrix}F&-D\\G&-D'\end{vmatrix} +\begin{vmatrix}F&-D''\\E&-D'\end{vmatrix}=0, \qquad DG+D''E-2D'F=0.\]
Sind nun \(\varrho,\varrho'\) die Hauptkrümmungsradien, positiv oder negativ genommen, je nachdem die Richtung \(n\) nach der concaven oder convexen Seite des zugehörigen Hauptschnittes weist, so ist
\[\frac{1}{\varrho}+\frac{1}{\varrho'} =\frac{2FD'-ED''-GD}{EG-F^2}\text{\Sic{K-58}}; \tag{12}\]
die Extremalen unseres Problems, die \Example{45}Minimalflächen, haben also die \Example{46}mittlere Krümmung Null.

\textbf{Aufgabe XV.} Die Gleichgewichtsfigur einer schweren Flüssigkeit unter der Wirkung der Capillarkräfte zu finden. Die Flüssigkeit sei theils von einer festen Wand, theils von einer freien Oberfläche \(\mathfrak{S}\) begrenzt, welche in der Curve \(\mathfrak{C}\) an die Wand grenzt. Es sei \(d\tau\) ein Raumelement der Flüssigkeit, \(n\) die innere Normale ihrer freien Oberfläche, \(ds\) ein Element der letzteren; alle auf die Wand bezüglichen Grössen seien von
\NFolio{K}{275}den entsprechenden auf die freie Oberfläche bezüglichen nur durch den Index 0 unterschieden. Die Dichtigkeit der Flüssigkeit sei 1, die Schwere habe die Richtung \(+z\); dann ist nach Gauss die potentielle Energie aller wirkenden Kräfte
\[J=a\int ds+b\int ds^0+c\int z\,d\tau,\]
wobei \(a,b,c\) Constante bedeuten, und jedes Integral über das ganze Gebiet erstreckt ist, dessen Element in dem Integranden vorkommt. Es ist also \(J\) zum Extremum zu machen bei gegebenem Werth des Volumens
\[K=\int d\tau.\]
Nun findet man mittelst der in § 63 angewandten partiellen Integration
\[\begin{aligned} \int z\,d\tau &=-\int\frac{z^2}{2}\cos(nz)\,ds -\int\frac{z^0z^0}{2}\cos(n^0z)\,ds^0,\\ \int d\tau &=-\int x\cos(nx)\,ds -\int x^0\cos(n^0x)\,ds^0, \end{aligned}\]
und für \(K\) findet sich, wenn man die analogen Ausdrücke mit \(y\) und \(z\) bildet
\[\begin{aligned} 3K=3\int d\tau &=-\int[x\cos(nx)+y\cos(ny)+z\cos(nz)]\,ds\\ &\quad-\int[x^0\cos(n^0x)+y^0\cos(n^0y)+z^0\cos(nz)\text{\Sic{K-59}}]\,ds^0. \end{aligned}\]
Führt man ferner auf der Wand und der freien Oberfläche solche Coordinaten \(u^0,v^0\) und \(u,v\) ein, dass die in § 63 definirte Normale \(n\) überall nach dem Inneren der Flüssigkeit hineingeht, so hat man bei positiven Quadratwurzeln
\[\begin{aligned} \cos(nx)&=X=(EG-F^2)^{-\frac12}(y_uz_v-y_vz_u),\\ \cos(n^0x)&=X^0=(E^0G^0-F^0F^0)^{-\frac12} (y_u^0z_v^0-y_v^0z_u^0), \end{aligned}\]
und analoge Gleichungen; somit ergiebt sich
\[\begin{aligned} J={}&a\iint_{\mathfrak{S}}du\,dv\sqrt{EG-F^2} -c\iint_{\mathfrak{S}^0}\frac{z^2}{2}\text{\Sic{K-60}}(x_uy_v-x_vy_u)\,du\,dv\\ &+b\iint_{\mathfrak{S}^0}du^0\,dv^0\sqrt{E^0G^0-F^0F^0} -c\iint_{\mathfrak{S}^0}\frac{z^0z^0}{2} (x_u^0y_v^0-x_v^0y_u^0)\,du^0\,dv^0, \end{aligned}\]
\[K=-\iint_{\mathfrak{S}}\frac{du\,dv}{3} \begin{vmatrix} x&y&z\\x_u&y_u&z_u\\x_v&y_v&z_v \end{vmatrix} -\iint_{\mathfrak{S}}\frac{du^0\,dv^0}{3}\text{\Sic{K-61}} \begin{vmatrix} x^0&y^0&z^0\\x_u^0&y_u^0&z_u^0\\x_v^0&y_v^0&z_v^0 \end{vmatrix}.\]

\NFolio{K}{276}Variirt man die freie Oberfläche so, dass die Trennungslinie \(\mathfrak{C}\) fest bleibt, so sind in dem Ausdruck \(J\) der dritte und vierte, in dem Ausdruck \(K\) der zweite Summand constant, können also unbeachtet bleiben. Bilden wir nun den Ausdruck \(PX+QY+RZ\) für das Integral \(J\), so geben nach den bei der Aufgabe XIV durchgeführten Rechnungen die mit \(a\) multiplicirten Glieder den Beitrag
\[-a\frac{ED''-2FD'+GD}{\sqrt{EG-F^2}};\]
die Berechnung der mit \(c\) multiplicirten Glieder ist leicht und man erhält auf Grund der Formel (12)
\[PX+QY+RZ=-\sqrt{EG-F^2} \left[a\left(\frac{1}{\varrho}+\frac{1}{\varrho'}\right)+cz\right].\]
Analog ergiebt sich für das Integral \(K\)
\[\bar PX+\bar QY+\bar RZ=-\sqrt{EG-F^2},\]
und die Gleichung der Extremalen ist
\[\begin{aligned} (P+\lambda\bar P)X+(Q+\bar Q\lambda)Y+(R+\lambda\bar R)Z&=0,\\ a\left(\frac{1}{\varrho}+\frac{1}{\varrho'}\right)+cz&=-\lambda. \end{aligned}\]

Setzt man die Constante der Schwerkraft gleich Null, so verschwindet \(c\), und man erhält die Gleichung
\[a\left(\frac{1}{\varrho}+\frac{1}{\varrho'}\right)=-\lambda.\]
als Lösung der Aufgabe, bei gegebenem Volumen kleinste Oberfläche zu erzielen; die gesuchten Flächen haben dann constante mittlere Krümmung.

\Sect{65}

Ist die Randlinie \(\mathfrak{C}\) nicht gegeben, sondern nur durch gewisse Bedingungen beschränkt, und werden diese durch eine Fläche \(\mathfrak{S}\) erfüllt, welche das geforderte Extremum liefert, so bleiben die Bedingungen erfüllt, wenn man \(\mathfrak{S}\) so variirt, dass die Randlinie ungeändert bleibt, z. B. so, wie es in § 64 geschehen ist; es ergiebt sich also auch in diesem Falle zunächst, dass die gesuchte Fläche \(\mathfrak{S}\) eine Extremale sein muss. Dies vorausgesetzt, hat man jetzt nach § 63 im Falle des absoluten Extremums die Formel
\NFolio{K}{277}\[\Delta J=\int_{\mathfrak{C}}(U\,dv-V\,du) +\iint_{\mathfrak{S}}du\,dv\, [\delta x,\delta x_u,\ldots,\delta z_v]_2;\]
wird ein relatives Extremum gesucht, und haben \(\bar U,\bar V\) dieselbe Bedeutung für das Integral \(K\) wie \(U,V\) für \(J\), so ist
\[\begin{aligned} \Delta(J+\lambda K) &=\int_{\mathfrak{C}} \{(U+\lambda\bar U)\,dv-(V+\lambda\bar V)\,du\}\\ &\quad+\iint_{\mathfrak{S}}du\,dv\, [\delta x,\delta x_u,\ldots,\delta z_v]_2, \end{aligned} \tag{13}\]
und dieser Ausdruck geht in \(\Delta J\) über, wenn \(\Delta K\) verschwindet. Soll nun ein Extremum vorliegen, so muss die Grösse \(\Delta J\) bei allen mit den vorgeschriebenen Bedingungen verträglichen Variationen ein festes Vorzeichen haben. Aus dieser Forderung ergeben sich auf Grund des § 7 neue nothwendige Bedingungen des Extremums, wenn nur die Beschränkungen der Randlinie \(\mathfrak{C}\) unter der Annahme
\[\delta x=\sum_{\mathfrak{a}}\varepsilon_{\mathfrak{a}}\xi_{\mathfrak{a}},\qquad \delta y=\sum_{\mathfrak{a}}\varepsilon_{\mathfrak{a}}\eta_{\mathfrak{a}},\qquad \delta z=\sum_{\mathfrak{a}}\varepsilon_{\mathfrak{a}}\zeta_{\mathfrak{a}}\]
für die Constanten \(\varepsilon\) Relationen von der Form
\[[\varepsilon]_1=0\]
nach sich ziehen.

Die wichtigsten Fälle sind diejenigen, in denen die Curve \(\mathfrak{C}\) an eine feste Oberfläche gebunden ist, oder ein längs dieser Curve gebildetes Integral einen vorgeschriebenen Werth hat. Im ersteren Falle hätte man eine Gleichung von der Form
\[p\delta x+q\delta y+r\delta z+[\delta x,\delta y,\delta z]_2=0; \tag{14}\]
man könnte dieselbe mit einem unbestimmten Factor \(l\) multipliciren (§ 13) und integriren; dann würde sich ergeben
\[\begin{aligned} \Delta J &=\int_{\mathfrak{C}} [U\,dv-V\,du+l(p\delta x+q\delta y+r\delta z)\,dt]\\ &\quad+\int_{\mathfrak{C}}[\delta x,\delta y,\delta z]_2\,dt +\iint_{\mathfrak{S}}du\,dv\,[\delta x,\delta y,\ldots]_2. \end{aligned}\]
Da nun \(U,V\) in den Variationen \(\delta x,\delta y,\delta z\) linear sind, so kann man den willkürlichen Factor \(l\) so bestimmen, dass unter dem ersten Integralzeichen diejenige Variation wegfällt, welche der Gleichung (14) zufolge durch die beiden anderen ausgedrückt werden kann, etwa \(\delta z\); dann müssen auch die Factoren der Variationen \(\delta x\) und \(\delta y\) verschwinden, wenn diese keinen weiteren Beschränkungen unterliegen. Setzt man nämlich
\NFolio{K}{278}\[\delta x=\varepsilon\xi,\qquad \delta y=\varepsilon\eta,\]
und bezeichnet durch \(\xi,\eta\) willkürliche Functionen von \(t\), so liefern das zweite und dritte Integral in dem Ausdruck \(\Delta J\) nur Ausdrücke \([\varepsilon]_2\), und damit \(\Delta J\) ein festes Vorzeichen habe, muss das in \(\varepsilon\) lineare Glied verschwinden. Man kann also einfach die Gleichung
\[0=\int_{\mathfrak{C}} [U\,dv-V\,du+l(p\delta x+q\delta y+r\delta z)\,dt] \tag{15}\]
ansetzen, und sie behandeln wie die Gleichung \(\delta J=0\) beim absoluten Extremum des einfachen Integrals.

Soll ferner ein Integral
\[L=\int_{\mathfrak{C}} W\left(x,y,z,\frac{dx}{dt},\frac{dy}{dt},\frac{dz}{dt}\right)dt\]
längs der Curve \(\mathfrak{C}\) einen vorgeschriebenen Werth annehmen, so ergiebt die Argumentation des § 32 ohne jede Modification, dass eine Constante \(\mu\) existirt, für welche bei willkürlichen Variationen \(\delta x,\ldots\) die Gleichung
\[\int_{\mathfrak{C}}(U\,dv-V\,du+\mu\delta W\,dt)=0\]
besteht.

\textbf{Beispiel.} Die Fourier'schen Gleichungen der Wärmeleitung als Lösungen einer isoperimetrischen Aufgabe. Es sei \(ds\) das Element eines gegebenen ebenen Flächenstücks \(\mathfrak{M}\), \(dt\) ein Bogenelement seines Umfangs \(\mathfrak{L}\), \(n\) die innere Normale desselben. Das Integral
\[J=\int_{\mathfrak{M}}ds \left[\left(\frac{\partial f}{\partial x}\right)^2 +\left(\frac{\partial f}{\partial y}\right)^2\right]\]
soll zu einem Minimum gemacht werden bei vorgeschriebenen Werthen von
\[K=\int_{\mathfrak{M}}f^2\,ds,\qquad L=\int_{\mathfrak{L}}f^2\,dt.\]
Will man die bisherige Anschauung festhalten, so ist \(f\) als dritte rechtwinklige Raumcoordinate anzusehen; \(\mathfrak{C}\) ist eine Raumcurve, deren Projection auf die \(xy\)-Ebene \(\mathfrak{L}\) ist. Offenbar ist
\[\delta J+\lambda\delta K =\delta\int_{\mathfrak{M}}ds \left[\left(\frac{\partial f}{\partial x}\right)^2 +\left(\frac{\partial f}{\partial y}\right)^2+\lambda f^2\right]\]
\NFolio{K}{279}\[\begin{aligned} &=2\int_{\mathfrak{M}}ds \left(-\frac{\partial^2f}{\partial x^2} -\frac{\partial^2f}{\partial y^2}+\lambda f\right)\delta f\\ &\quad-2\int_{\mathfrak{C}}dt \left(\frac{\partial f}{\partial x}\cos(nx) +\frac{\partial f}{\partial y}\cos(ny)\right)\delta f; \end{aligned}\]
wenn daher zunächst \(\mathfrak{C}\) festgehalten wird, ergiebt sich
\[\frac{\partial^2f}{\partial x^2}+\frac{\partial^2f}{\partial y^2} =\lambda f.\]
Ist diese Gleichung erfüllt, und wird \(\mathfrak{C}\) variirt, so hat man
\[\Delta(J+\lambda K) =-2\int_{\mathfrak{L}}dt\,\frac{\partial f}{\partial n}\delta f +\int_{\mathfrak{M}}[\delta f,\delta f_x,\delta f_y]_2\,ds.\]
Nun ist
\[\delta L=2\int_{\mathfrak{L}}f\delta f\,dt,\]
also ergiebt sich als letzte nothwendige Bedingung des Extremums
\[\int_{\mathfrak{L}}dt\,\delta f \left(\frac{\partial f}{\partial n}+\mu f\right)=0,\qquad \frac{\partial f}{\partial n}+\mu f=0.\]

\textbf{Aufgabe XIV.} Man findet aus den in § 64 gegebenen Formeln unmittelbar
\[\begin{aligned} U\,dv-V\,du &=\delta x\{(y_vZ-z_vY)\,dv+(y_uZ-z_uY)\,du\}+\cdots\\ &=\begin{vmatrix} \delta x&\delta y&\delta z\\ dx&dy&dz\\ X&Y&Z \end{vmatrix}. \end{aligned}\]
Soll also \(\mathfrak{C}\) einer gegebenen Fläche angehören, welche die Relation
\[p\delta x+q\delta y+r\delta z+[\delta x,\delta y,\delta z]_2=0\]
ergiebt, so hat man in der Gleichung (15) die Coëfficienten der Variationen gleich Null zu setzen:
\[Z\,dy-Y\,dz+lp=0,\qquad X\,dz-Z\,dx+lq=0,\qquad Y\,dx-X\,dy+lr=0.\]
Hieraus folgt, da \(l\) offenbar nicht verschwinden kann,
\[pX+qY+rZ=0,\]
d. h. die gegebene Fläche steht auf der gesuchten Minimalfläche senkrecht.

\textbf{Aufgabe XV (§ 64).} Variirt man \(\mathfrak{C}\), so sind auch die letzten Summanden der Ausdrücke \(J\) und \(K\) veränderlich.

\NFolio{K}{280}Man erhält zunächst
\[3(\bar U\,dv-\bar V\,du) =\delta x(z\,dy-y\,dz)\text{\Sic{K-102}} +\delta x^0(z^0\,dy^0-y^0\,dz^0)+\cdots;\]
nun ist längs der Curve \(\mathfrak{C}\)
\[x=x^0,\quad \delta x=\delta x^0,\quad y=y^0,\ldots; \tag{16}\]
die Integrationsrichtung, in welcher man das in der Differenz \(\Delta K\) auftretende einfache Integral zu nehmen hat, ist aber bei der Wand und der freien Oberfläche entgegengesetzt, da sie jedesmal um die Richtung \(n\) im positiven Sinne herumlaufen muss. Man hat daher
\[dx=-dx^0,\qquad dy=-dy^0,\qquad dz=-dz^0 \tag{17}\]
zu setzen, so dass der obige Ausdruck verschwindet. Aehnliches gilt von den Theilen des Ausdrucks \(U\,dv-V\,du\), welche von dem zweiten und vierten Summanden der Grösse \(J\) herrühren; dieselben sind
\[\frac{cz^2}{2}(-\delta x\,dy+\delta y\,dx) +\frac{cz^0z^0}{2}(-\delta x^0\,dy^0+\delta y^0\,dx^0),\]
geben also nach (16), (17) die Summe Null. Demnach bleibt im Ausdruck (13) unter dem einfachen Integralzeichen nur das übrig, was von den mit \(a\) und \(b\) multiplicirten Gliedern herrührt:
\[\begin{aligned} &\delta x\{a(y_vZ-z_vY)\,dv-a(z_uY-y_uZ)\,du\\ &\qquad\quad+b(y_v^0Z^0-z_v^0Y^0)\,dv^0 -b(z_u^0Y^0-y_u^0Z^0)\,du^0\}+\cdots\\ &=a\begin{vmatrix} \delta x&\delta y&\delta z\\ dx&dy&dz\\ X&Y&Z \end{vmatrix} +b\begin{vmatrix} \delta x&\delta y&\delta z\\ -dx&-dy&-dz\\ X^0&Y^0&Z^0 \end{vmatrix}. \end{aligned}\]
Jetzt sei \(dt\) ein Bogenelement der Curve \(\mathfrak{C}\), \(\nu\) und \(\nu^0\) diejenigen ihrer Normalen, welche die Wand und die freie Oberfläche\Sic{K-62} berühren; dann hat man
\[\cos(\nu x)=Z\frac{dy}{dt}-Y\frac{dz}{dt},\qquad \cos(\nu^0x)=Z^0\frac{dy}{dt}-Y^0\frac{dz}{dt},\ldots\]
und man kann sagen, das Integral
\[\begin{aligned} \int_{\mathfrak{C}}dt\{&a[\delta x\cos(\nu x)+\delta y\cos(\nu y) +\delta z\cos(\nu z)]\\ &-b[\delta x\cos(\nu^0x)+\delta y\cos(\nu^0y) +\delta z\cos(\nu^0z)]\} \end{aligned}\]
muss verschwinden, sobald
\[X^0\delta x+Y^0\delta y+Z^0\delta z=0.\]
Hieraus folgt bei passender Wahl von \(l\)
\NFolio{K}{281}\[\begin{aligned} a\cos(\nu x)-b\cos(\nu^0x)&=lX^0,\\ a\cos(\nu y)-b\cos(\nu^0y)&=lY^0,\\ a\cos(\nu z)-b\cos(\nu^0z)&=lZ^0. \end{aligned}\]
Nun ist die Richtung \(\nu^0\) zur festen Wand tangential, also
\[X^0\cos(\nu^0x)+Y^0\cos(\nu^0y)+Z^0\cos(\nu^0z)=0;\]
die vorigen Gleichungen geben daher
\[a\cos(\nu\nu^0)-b=0,\]
d. h. der Neigungswinkel der freien Oberfläche gegen die Wand ist constant.

\Sect{66}

Es sei
\[e_{\mathfrak{a}\mathfrak{b}}=e_{\mathfrak{b}\mathfrak{a}}\quad(\mathfrak{a},\mathfrak{b}=1,2,3)\]
irgend ein symmetrisches Grössensystem; bestehen dann die Gleichungen
\[\begin{aligned} e_{\mathfrak{a}1}a+e_{\mathfrak{a}2}b+e_{\mathfrak{a}3}c&=0,\\ e_{\mathfrak{a}1}\alpha+e_{\mathfrak{a}2}\beta+e_{\mathfrak{a}3}\gamma&=0,\quad(\mathfrak{a}=1,2,3) \end{aligned} \tag{18}\]
setzt man
\[b\gamma-c\beta=\xi,\qquad c\alpha-a\gamma=\eta, \qquad a\beta-b\alpha=\zeta,\]
und ist mindestens eine dieser Grössen von Null verschieden, so folgt
\[e_{\mathfrak{a}1}:e_{\mathfrak{a}2}:e_{\mathfrak{a}3}=\xi:\eta:\zeta,\]
oder auch
\[\begin{aligned} e_{11}:e_{12}:e_{13}&=\xi^2:\xi\eta:\xi\zeta, &e_{21}:e_{22}:e_{23}&=\eta\xi:\eta^2:\eta\zeta,\\ e_{31}:e_{32}:e_{33}&=\zeta\xi:\zeta\eta:\zeta^2; \end{aligned}\]
es giebt daher eine solche endliche Grösse \(m\), dass die folgenden Gleichungen bestehen:
\[\begin{aligned} e_{11}&=m\xi^2,&e_{12}&=m\xi\eta,&e_{13}&=m\xi\zeta,&e_{22}&=m\eta^2,\\ e_{23}&=m\eta\zeta,&e_{33}&=m\zeta^2. \end{aligned}\]

Von dieser allgemeinen Bemerkung machen wir Gebrauch bei den Gleichungen, welche aus den Gleichungen (5) des § 62 durch Differentiation nach \(x_u,y_u,\ldots z_v\) folgen. Wir setzen zur Abkürzung
\[x_u=a,\quad y_u=b,\quad z_u=c,\quad x_v=\alpha,\quad y_v=\beta,\quad z_v=\gamma;\]
dann haben \(\xi,\eta,\zeta\) zufolge der in § 63 betreffs der Grössen (6) eingeführten Voraussetzung nicht alle den Werth Null. Differenziren wir die Gleichungen (5) nach \(a\) und \(\alpha\), so erhalten wir die acht Gleichungen
\NFolio{K}{282}\[\begin{aligned} 0&=a\Phi_{aa}+b\Phi_{ba}+c\Phi_{ca},\\ \Phi_\alpha&=a\Phi_{a\alpha}+b\Phi_{b\alpha}+c\Phi_{c\alpha},\\ 0&=\alpha\Phi_{aa}+\beta\Phi_{ba}+\gamma\Phi_{ca},\\ 0&=\alpha\Phi_{a\alpha}+\beta\Phi_{b\alpha}+\gamma\Phi_{c\alpha}+\Phi_a,\\ \Phi_a&=\alpha\Phi_{\alpha a}+\beta\Phi_{\beta a}+\gamma\Phi_{\gamma a},\\ 0&=\alpha\Phi_{\alpha\alpha}+\beta\Phi_{\beta\alpha}+\gamma\Phi_{\gamma\alpha},\\ 0&=a\Phi_{\alpha a}+b\Phi_{\beta a}+c\Phi_{\gamma a}+\Phi_\alpha,\\ 0&=a\Phi_{\alpha\alpha}+b\Phi_{\beta\alpha}+c\Phi_{\gamma\alpha}. \end{aligned} \tag{19}\]
Diesen reihen sich sechzehn andere an, welche entstehen, wenn man die zweiten Suffixe \(a\) und \(\alpha\) gleichzeitig durch \(b\) und \(\beta\) oder durch \(c\) und \(\gamma\) ersetzt und dieselben Substitutionen in den vorkommenden ersten Ableitungen macht. Letztere sind leicht zu eliminiren; man erhält offenbar die Gleichungen
\[\begin{aligned} a(\Phi_{a\alpha}+\Phi_{\alpha a}) +b(\Phi_{b\alpha}+\Phi_{\beta a}) +c(\Phi_{c\alpha}+\Phi_{\gamma a})&=0,\\ \alpha(\Phi_{a\alpha}+\Phi_{\alpha a}) +\beta(\Phi_{b\alpha}+\Phi_{\beta a}) +\gamma(\Phi_{c\alpha}+\Phi_{\gamma a})&=0, \end{aligned}\]
aus denen wieder vier ähnliche durch die oben angegebenen Substitutionen entstehen. Die so erhaltenen sechs Gleichungen bilden ein System von der Form (18), wenn man den Grössen \(e_{\mathfrak{a}\mathfrak{b}}\) folgende Werthe giebt:
\[\begin{array}{ccc} 2\Phi_{a\alpha},&\Phi_{b\alpha}+\Phi_{\beta a},&\Phi_{c\alpha}+\Phi_{\gamma a},\\ \Phi_{a\beta}+\Phi_{\alpha b},&2\Phi_{b\beta},&\Phi_{c\beta}+\Phi_{\gamma b},\\ \Phi_{a\gamma}+\Phi_{\alpha c},&\Phi_{b\gamma}+\Phi_{\beta c},&2\Phi_{c\gamma}; \end{array}\]
es folgt daher nach der obigen allgemeinen Bemerkung, wenn wir die Werthe
\[\xi=X\sqrt{EG-F^2},\ldots\]
einführen, dass eine gewisse Grösse \(\Phi_{12}\) folgenden Gleichungen genügt:
\[\begin{aligned} \Phi_{a\alpha}&=\Phi_{12}X^2, &\Phi_{b\alpha}+\Phi_{\beta a}&=2\Phi_{12}XY, &\Phi_{c\alpha}+\Phi_{\gamma a}&=2\Phi_{12}XZ,\\ \Phi_{a\beta}+\Phi_{\alpha b}&=2\Phi_{12}YX, &\Phi_{b\beta}&=\Phi_{12}Y^2, &\Phi_{c\beta}+\Phi_{\gamma b}&=2\Phi_{12}YZ,\\ \Phi_{a\gamma}+\Phi_{\alpha c}&=2\Phi_{12}ZX, &\Phi_{b\gamma}+\Phi_{c\beta}\text{\Sic{K-63}}&=2\Phi_{12}ZY, &\Phi_{c\gamma}&=\Phi_{12}Z^2. \end{aligned}\]

Die von ersten Ableitungen der Function \(\Phi\) freien der Gleichungen (19) und der aus ihnen abgeleiteten, zwölf an der Zahl, zerfallen ebenso in zwei Systeme von der Form (18), in welchen die Grössen \(e_{\mathfrak{a}\mathfrak{b}}\) durch eines der folgenden beiden Grössensysteme ersetzt sind:
\[\begin{array}{ccc@{\qquad}ccc} \Phi_{aa},&\Phi_{ab},&\Phi_{ac},& \Phi_{\alpha\alpha},&\Phi_{\alpha\beta},&\Phi_{\alpha\gamma},\\ \Phi_{ba},&\Phi_{bb},&\Phi_{bc},& \Phi_{\beta\alpha},&\Phi_{\beta\beta},&\Phi_{\beta\gamma},\\ \Phi_{ca},&\Phi_{cb},&\Phi_{cc};& \Phi_{\gamma\alpha},&\Phi_{\gamma\beta},&\Phi_{\gamma\gamma}; \end{array}\]
\NFolio{K}{283}es giebt daher solche Grössen \(\Phi_{11},\Phi_{22}\), dass folgende Gleichungen bestehen:
\[\begin{aligned} \Phi_{aa}&=\Phi_{11}X^2,&\Phi_{ab}&=\Phi_{11}XY,& \Phi_{ac}&=\Phi_{11}XZ,&\Phi_{bb}&=\Phi_{11}Y^2,\\ \Phi_{bc}&=\Phi_{11}YZ,&\Phi_{cc}&=\Phi_{11}Z^2; \end{aligned}\]
\[\begin{aligned} \Phi_{\alpha\alpha}&=\Phi_{22}X^2,&\Phi_{\beta\beta}&=\Phi_{22}Y^2,& \Phi_{\gamma\gamma}&=\Phi_{22}Z^2,&\Phi_{\beta\gamma}&=\Phi_{22}YZ,\\ \Phi_{\gamma\alpha}&=\Phi_{22}ZX,&\Phi_{\alpha\beta}&=\Phi_{22}XY. \end{aligned}\]
Aus einigen von diesen und den obigen analogen Gleichungen kann offenbar mit Rücksicht auf die Identität
\[X^2+Y^2+Z^2=1\]
geschlossen werden
\[\begin{aligned} \Phi_{11}&=\Phi_{aa}+\Phi_{bb}+\Phi_{cc}, &\Phi_{22}&=\Phi_{\alpha\alpha}+\Phi_{\beta\beta}+\Phi_{\gamma\gamma},\\ \Phi_{12}&=\Phi_{a\alpha}+\Phi_{b\beta}+\Phi_{c\gamma}. \end{aligned} \tag{20}\]

\textbf{Beispiel.} Setzt man, wie in der Aufgabe XIV,
\[\Phi=\sqrt{EG-F^2},\]
so erhält man aus den Gleichungen (10) unmittelbar
\[\begin{aligned} \frac{\partial^2\Phi}{\partial x_u^2}=\Phi_{aa} &=\frac{y_v^2+z_v^2}{\Phi} -\frac{(y_vZ-z_vY)^2}{\Phi},\\ \frac{\partial^2\Phi}{\partial x_u\partial x_v}=\Phi_{a\alpha} &=\frac{-y_uy_v-z_uz_v}{\Phi} +\frac{(y_vZ-z_vY)(y_uZ-z_uY)}{\Phi},\\ \frac{\partial^2\Phi}{\partial x_v^2}=\Phi_{\alpha\alpha} &=\frac{y_u^2+z_u^2}{\Phi} -\frac{(y_uZ-z_uY)^2}{\Phi}. \end{aligned}\]
In jedem dieser Ausdrücke verschiebe man gleichzeitig die Buchstaben \(x,y,z\) und \(X,Y,Z\) cyklisch; dann erhält man \(\Phi_{bb},\Phi_{cc}\), \(\Phi_{b\beta},\Phi_{c\gamma},\Phi_{\beta\beta},\Phi_{\gamma\gamma}\) und die Gleichungen (20) ergeben
\[\Phi_{11}=\frac{G}{\sqrt{EG-F^2}},\qquad \Phi_{12}=\frac{-F}{\sqrt{EG-F^2}},\qquad \Phi_{22}=\frac{E}{\sqrt{EG-F^2}}.\]

Die Grössen \(\Phi_{11},\Phi_{12},\Phi_{22}\) hängen offenbar von der Wahl des Variablensystems \(u,v\) ab, haben aber gewisse von diesem unabhängige Eigenschaften. Wenn insbesondere die Form
\[\psi=\Phi_{11}h^2+2\Phi_{12}hk+\Phi_{22}k^2\]
definit ist, so gilt, wie wir zeigen wollen, dasselbe von der entsprechend gebildeten Form \(\psi^0\), zu welcher man von einem anderen System unabhängiger Variablen \(r,s\) gelangt. Die Form \(\psi\) ist nämlich, wenn z. B. \(X\) nicht verschwindet, dann und nur dann definit, wenn dies von der Form
\[\theta=\Phi_{aa}h^2+2\Phi_{a\alpha}hk+\Phi_{\alpha\alpha}k^2=X^2\psi\]
gilt; setzt man nun
\NFolio{K}{284}\[\frac{\partial x}{\partial r}=l,\quad \frac{\partial y}{\partial r}=m,\quad \frac{\partial z}{\partial r}=n,\quad \frac{\partial x}{\partial s}=\lambda,\quad \frac{\partial y}{\partial s}=\mu,\quad \frac{\partial z}{\partial s}=\nu,\]
so hat man
\[l=au_r+\alpha v_r,\qquad \lambda=au_s+\alpha v_s,\]
sowie zwei\Sic{K-103} ähnliche Gleichungen, die aber \(a\) und \(\alpha\) nicht enthalten, und es gilt zufolge der für die Function \(\Phi\) eingeführten Voraussetzung (1) die Identität
\[\Phi(x,y,z,a,b,c,\alpha,\beta,\gamma) =\Phi(x,y,z,l,m,n,\lambda,\mu,\nu) \frac{\partial(r,s)}{\partial(u,v)}\]
oder kürzer geschrieben
\[\Phi=\Phi^0\cdot\rho.\]
Hieraus folgt, da \(\Phi^0\) die Grössen \(a\) und \(\alpha\) nur in den Argumenten \(l,\lambda\) enthält:
\[\begin{aligned} \Phi_a &=\left(\Phi_l^0\frac{\partial l}{\partial a} +\Phi_\lambda^0\frac{\partial\lambda}{\partial a}\right)\rho =\rho(\Phi_l^0u_r+\Phi_\lambda^0u_s),\\ \Phi_{aa} &=\rho\left(\Phi_{ll}^0u_r^2+2\Phi_{l\lambda}^0u_ru_s +\Phi_{\lambda\lambda}^0u_s^2\right),\\ \Phi_{a\alpha} &=\rho\left(\Phi_{ll}^0u_rv_r +\Phi_{l\lambda}^0(u_rv_s+u_sv_r) +\Phi_{\lambda\lambda}^0u_sv_s\right),\\ \Phi_{\alpha\alpha} &=\rho\left(\Phi_{ll}^0v_r^2+2\Phi_{l\lambda}^0v_rv_s +\Phi_{\lambda\lambda}^0v_s^2\right). \end{aligned}\]
Die Form \(\theta\) ist also mit der Form
\[\rho\left(\Phi_{ll}^0h_0^2+2\Phi_{l\lambda}\text{\Sic{K-64}}h_0k_0 +\Phi_{\lambda\lambda}^0k_0^2\right)=\rho\theta^0\]
identisch, wenn man setzt
\[h_0=u_rh+v_rk,\qquad k_0=u_sh+v_sk,\]
und die Formen \(\theta\) und \(\theta^0\) sind stets zugleich definit. Von letzterer unterscheidet sich aber die Form \(\psi^0\) nur um einen positiven Factor, womit die ausgesprochene Behauptung erwiesen ist. Die Vorzeichen von \(\psi\) und \(\psi^0\) sind identisch oder verschieden, je nachdem die Functionaldeterminante \(\rho\) positiv oder negativ ist.

\Sect{67}

Wie schon in § 28 benutzt wurde, entsteht in der Taylor'schen Entwickelung einer Function \(f(x+h,y+k,\ldots)\) die doppelte Summe der in \(h,k,\ldots\) quadratischen Glieder aus den linearen, indem man die Operation
\[h\frac{\partial}{\partial x}+k\frac{\partial}{\partial y}+\cdots\]
\NFolio{K}{285}anwendet und \(h,k,\ldots\) ihr gegenüber als constant betrachtet. Die entsprechende Operation bei der Taylor'schen Entwickelung der Grösse
\[\Phi(x+\delta x,y+\delta y,z+\delta z,x_u+\delta x_u,\ldots) \tag{21}\]
ist offenbar
\[\delta x\frac{\partial}{\partial x}+\cdots +\delta x_u\frac{\partial}{\partial x_u}+\cdots,\]
also mit der Operation \(\delta\) selbst identisch, so dass man die doppelte Summe der in den Variationen quadratischen Glieder des Ausdrucks (21) schreiben kann
\[\delta(\delta\Phi) =\delta(\Phi_x\delta x+\cdots+\Phi_{x_u}\delta x_u+\cdots),\]
wobei
\[\delta(\delta x)=\delta(\delta x_u)=\cdots=0\]
gesetzt wird. Den erhaltenen Ausdruck bezeichnen wir durch \(\delta^2\Phi\) und nennen ihn die zweite Variation von \(\Phi\), sein über die Fläche \(\mathfrak{S}\) erstrecktes Doppelintegral die zweite Variation des Integrals \(J\) und setzen
\[\delta^2J=\iint_{\mathfrak{S}}\delta^2\Phi\,du\,dv =\iint_{\mathfrak{S}}\delta(\delta\Phi)\,du\,dv; \tag{22}\]
man erhält dann offenbar
\[\Delta J=\delta J+\frac12\delta^2J +\iint_{\mathfrak{S}}du\,dv\,[\delta x,\ldots,\delta z_v]_3.\]
Nun ist das Zeichen \(\delta\) mit dem der Integration und Differentiation nach \(u\) und \(v\) vertauschbar; wendet man diese Bemerkung auf das äussere Zeichen \(\delta\) an, welches in der Formel (22) rechts auftritt, so ergiebt sich
\[\delta^2J=\delta\iint\delta\Phi\,du\,dv =\delta(\delta J),\]
und da nach § 63 geschrieben werden kann
\[\delta J=\int_{\mathfrak{C}}(U\,dv-V\,du) +\iint_{\mathfrak{S}}du\,dv\,(P\delta x+Q\delta y+R\delta z), \tag{23}\]
so folgt die durch Rechnung leicht verificirte Formel
\[\delta^2J=\int_{\mathfrak{C}}(\delta U\,dv-\delta V\,du) +\iint_{\mathfrak{S}}du\,dv\, (\delta P\delta x+\delta Q\delta y+\delta R\delta z).\]
Verschwinden die Grössen \(\delta x,\delta y,\delta z\) längs der Randlinie \(\mathfrak{C}\), so gilt dasselbe von \(\delta U\) und \(\delta V\), da jedes Glied dieser Ausdrücke eine jener drei Variationen als Factor enthält, und es bleibt
\[\delta^2J=\iint_{\mathfrak{S}}du\,dv\, (\delta P\delta x+\delta Q\delta y+\delta R\delta z).\]

\NFolio{K}{286}Diesen Ausdruck gestalten wir um unter der Voraussetzung
\[\delta x=X\omega,\qquad \delta y=Y\omega,\qquad \delta z=Z\omega; \tag{24}\]
eine solche Variation heisse nach Analogie des in § 24 eingeführten Begriffs eine \emph{Normalvariation}. Bei einer solchen schneidet die Verbindungslinie der Punkte \((x,y,z)\) und \((x+\delta x,y+\delta y,z+\delta z)\) die Fläche \(\mathfrak{S}\) senkrecht, und der Abstand der beiden Punkte ist \(\pm\omega\), je nachdem die Richtung vom ersten zum zweiten mit der Normale \(n\) übereinstimmt oder ihr entgegengesetzt ist. Wenn dann \(\delta x,\delta y,\delta z\) an der Randlinie verschwinden, so gilt dasselbe von \(\omega\). Bei der Bezeichnung
\[\Omega=X\delta P+Y\delta Q+Z\delta R\]
hat man also
\[\delta^2J=\iint_{\mathfrak{S}}\Omega\omega\,du\,dv. \tag{25}\]
Der Ausdruck \(\Omega\) ist, wie man leicht übersieht, in Bezug auf die Grösse \(\omega\) und ihre Ableitungen erster und zweiter Ordnung linear homogen. Setzt man für \(\omega\) die partielle Differentialgleichung
\[\Omega=0 \tag{26}\]
an, so erhält man aus den Formeln (23) und (25), wenn die betrachtete Fläche eine Extremale ist,
\[\Delta J=\iint_{\mathfrak{S}}du\,dv\,[\omega,\omega_u,\omega_v]_3;\]
ist also die Randcurve \(\mathfrak{C}\) durch das Verschwinden eines Integrals der Gleichung (25)\Sic{K-65} definirt, so muss man, da auch \(-\omega\) eine Lösung dieser Gleichung ist, im Allgemeinen erwarten, dass \(\Delta J\) sowohl positiv wie negativ wird. Ein Extremalenstück liefert daher im Allgemeinen kein Extremum des Integrals \(J\) mehr, wenn es eine geschlossene Curve enthält, längs deren ein bestimmtes Integral der Gleichung (26) verschwindet.

Um letztere übersichtlich zu gestalten, differenziren wir die Gleichungen (24), wodurch wir erhalten
\[\begin{aligned} \delta a&=\omega_uX+\omega X_u,& \delta b&=\omega_uY+\omega Y_u,& \delta c&=\omega_uZ+\omega Z_u,\\ \delta\alpha&=\omega_vX+\omega X_v,& \delta\beta&=\omega_vY+\omega Y_v,& \delta\gamma&=\omega_vZ+\omega Z_v. \end{aligned}\]

Sodann werde eine abgekürzte Bezeichnung für dreigliedrige lineare Ausdrücke eingeführt, deren Argumente \(\delta x,\delta y,\delta z\) oder \(X,Y,Z\) oder die Ableitungen eines dieser Grössensysteme nach \(u\) oder \(v\) sind; als Coëfficienten treten hauptsächlich zweite Ableitungen von \(\Phi\) auf. Wir bezeichnen ein solches Trinom durch
\NFolio{K}{287}sein eingeklammertes erstes Glied, und setzen fest, dass in allen Coëfficienten eines Trinoms das erste Suffix von \(\Phi\) stets dasselbe sein soll, das zweite aber die Werthe \(x,y,z\) oder \(a,b,c\) oder \(\alpha,\beta,\gamma\) durchläuft. So ist z. B.
\[\begin{aligned} [\Phi_{a\alpha}\delta x]&=\Phi_{a\alpha}\delta x+\Phi_{a\beta}\delta y +\Phi_{a\gamma}\delta z,\\ [\Phi_{\beta a}X_u]&=\Phi_{\beta a}X_u+\Phi_{\beta b}Y_u +\Phi_{\beta c}Z_u. \end{aligned}\]
In derselben Weise können wir auch solche Trinome darstellen, deren Coëfficienten aus den bisher betrachteten durch Differentiation nach \(u\) oder \(v\) entstehen, z. B.
\[\left[\frac{\partial\Phi_{a\alpha}}{\partial u}X\right] =\frac{\partial\Phi_{a\alpha}}{\partial u}X +\frac{\partial\Phi_{a\beta}}{\partial u}Y +\frac{\partial\Phi_{a\gamma}}{\partial u}Z.\]
Offenbar kann das zweite Suffix von \(\Phi\) innerhalb der Klammer stets nur \(a\) oder \(x\) oder \(\alpha\) sein, während das erste jedes der neun in \(\Phi\) auftretenden Argumente bezeichnen kann.

In dieser Bezeichnung gilt, da
\[P=\Phi_x-\frac{\partial\Phi_a}{\partial u} -\frac{\partial\Phi_\alpha}{\partial v},\]
die Gleichung
\[\begin{aligned} \delta P={}&[\Phi_{xx}\delta x]+[\Phi_{xa}\delta a] +[\Phi_{x\alpha}\delta\alpha]\\ &-\frac{\partial}{\partial u} \{[\Phi_{ax}\delta x]+[\Phi_{aa}\delta a] +[\Phi_{a\alpha}\delta\alpha]\}\\ &-\frac{\partial}{\partial v} \{[\Phi_{\alpha x}\delta x]+[\Phi_{\alpha a}\delta a] +[\Phi_{\alpha\alpha}\delta\alpha]\}; \end{aligned}\]
hieraus erhält man die Grössen \(\delta Q\) und \(\delta R\), indem man in den ersten Suffixen die Buchstaben \(x,a,\alpha\) gleichzeitig durch \(y,b,\beta\) oder \(z,c,\gamma\) ersetzt, alles andere aber ungeändert lässt. Wir fassen nun zunächst die Glieder ins Auge, welche die Trinome
\[[\Phi_{xa}\delta a]-\frac{\partial}{\partial u}[\Phi_{ax}\delta x] \tag{27}\]
ergeben. Offenbar ist
\[\frac{\partial}{\partial u}[\Phi_{ax}\delta x] =\left[\frac{\partial\Phi_{ax}}{\partial u}\delta x\right] +[\Phi_{ax}\delta a];\]
lassen wir daher Glieder weg, welche nach der Substitution (24) den Factor \(\omega\) enthalten, so liefern die Aggregate (27) und die ihnen analogen in \(\delta Q\) und \(\delta R\) zu der Summe \(\Omega\) den Beitrag
\[\begin{aligned} X\{[\Phi_{xa}\delta a]-[\Phi_{ax}\delta a]\} &+Y\{[\Phi_{ya}\delta a]-[\Phi_{bx}\delta a]\}\\ &+Z\{[\Phi_{za}\delta a]-[\Phi_{cx}\delta a]\} \end{aligned}\]
oder, indem man abermals Glieder mit dem Factor \(\omega\) abscheidet
\NFolio{K}{288}\[\omega_u\{X([\Phi_{xa}X]-[\Phi_{ax}X]) +Y([\Phi_{ya}X]-[\Phi_{bx}X]) +Z([\Phi_{za}X]-[\Phi_{cx}X])\},\]
und dieser Ausdruck verschwindet, da z. B. \(X^2\) und \(XY\) mit den Factoren
\[\Phi_{xa}-\Phi_{ax},\qquad \Phi_{xb}-\Phi_{ay}+\Phi_{ya}-\Phi_{bx}\]
behaftet sind, deren Werth Null ist. Die Glieder (27) und ebenso die Glieder
\[[\Phi_{x\alpha}\delta\alpha] -\frac{\partial}{\partial v}[\Phi_{\alpha x}\delta x]\]
geben also mit den ihnen analogen in \(\delta Q\) und \(\delta R\) für \(\Omega\) einen Beitrag, der \(\omega\) enthält, multiplicirt mit einer von \(\omega\) unabhängigen Grösse. Dasselbe gilt von den Gliedern \([\Phi_{xx}\delta x],[\Phi_{yx}\delta x],[\Phi_{zx}\delta x]\); man kann daher setzen
\[\begin{aligned} \Omega-\omega(\cdots)={}&-X\Biggl\{ \frac{\partial}{\partial u}([\Phi_{aa}\delta a]+[\Phi_{a\alpha}\delta\alpha]) +\frac{\partial}{\partial v}([\Phi_{\alpha a}\delta a]+[\Phi_{\alpha\alpha}\delta\alpha])\Biggr\}\\ &-Y\Biggl\{ \frac{\partial}{\partial u}([\Phi_{ba}\delta a]+[\Phi_{b\alpha}\delta\alpha]) +\frac{\partial}{\partial v}([\Phi_{\beta a}\delta a]+[\Phi_{\beta\alpha}\delta\alpha])\Biggr\}\\ &-Z\Biggl\{ \frac{\partial}{\partial u}([\Phi_{ca}\delta a]+[\Phi_{c\alpha}\delta\alpha]) +\frac{\partial}{\partial v}([\Phi_{\gamma a}\delta a]+[\Phi_{\gamma\alpha}\delta\alpha])\Biggr\}. \end{aligned}\]
Benutzt man die Gleichungen (24), so wird der Factor von \(-X\)
\[\begin{aligned} &\frac{\partial}{\partial u}\{\omega[\Phi_{aa}X_u] +\omega_u[\Phi_{aa}X]+\omega[\Phi_{a\alpha}X_v] +\omega_v[\Phi_{a\alpha}X]\}\\ &\quad+\frac{\partial}{\partial v}\{\omega[\Phi_{\alpha a}X_u] +\omega_u[\Phi_{\alpha a}X]+\omega[\Phi_{\alpha\alpha}X_v] +\omega_v[\Phi_{\alpha\alpha}X]\}. \end{aligned}\]
Die Definition der Grösse \(\Phi_{11}\) (§ 66) ergiebt aber
\[\begin{aligned} [\Phi_{aa}X_u]&=\Phi_{11}(X^2X_u+XYY_u+XZZ_u)=0;\\ [\Phi_{aa}X]&=\Phi_{11}(X^3+XY^2+XZ^2)=\Phi_{11}X; \end{aligned}\]
ebenso erhält man
\[[\Phi_{\alpha\alpha}X_v]=0,\qquad [\Phi_{\alpha\alpha}X]=\Phi_{22}X;\]
der Factor von \(-X\) ist also
\NFolio{K}{289}\[\begin{aligned} &\frac{\partial}{\partial u}\{\Phi_{11}\omega_uX +\omega[\Phi_{a\alpha}X_v]+\omega_v[\Phi_{a\alpha}X]\}\\ &\quad+\frac{\partial}{\partial v}\{\Phi_{22}\omega_vX +\omega[\Phi_{\alpha a}X_u]+\omega_u[\Phi_{\alpha a}X]\}. \end{aligned} \tag{28}\]
Weiter gilt nach § 66 die Identität
\[[\Phi_{a\alpha}X]+[\Phi_{\alpha a}X]=2\Phi_{12}X;\]
der Ausdruck (28) kann daher wie folgt geschrieben werden:
\[\begin{aligned} &X(\Phi_{11}\omega_{uu}+2\Phi_{12}\omega_{uv} +\Phi_{22}\omega_{vv})\\ &\quad+\omega_u\left\{[\Phi_{a\alpha}X_v] +\frac{\partial}{\partial v}[\Phi_{\alpha a}X] +\frac{\partial(\Phi_{11}X)}{\partial u}\right\}\\ &\quad+\omega_v\left\{[\Phi_{\alpha a}X_u] +\frac{\partial}{\partial u}[\Phi_{a\alpha}X] +\frac{\partial(\Phi_{22}X)}{\partial v}\right\} +\omega(\cdots). \end{aligned}\]
Eine weitere Verkürzung ergiebt die Identität
\[\begin{aligned} [\Phi_{a\alpha}X_v]+[\Phi_{\alpha a}X_v] &=2\Phi_{a\alpha}X_v+(\Phi_{a\beta}+\Phi_{\alpha b})Y_v +(\Phi_{\alpha\gamma}\text{\Sic{K-66}}+\Phi_{\alpha c})Z_v\\ &=2\Phi_{12}(X^2X_v+XYY_v+XZZ_v)=0, \end{aligned}\]
und die analoge
\[[\Phi_{a\alpha}X_u]+[\Phi_{\alpha a}X_u]=0;\]
der Factor von \(-X\omega_u\) wird daher einfach
\[\left[\frac{\partial\Phi_{\alpha a}}{\partial v}X\right] +\frac{\partial(\Phi_{11}X)}{\partial u},\]
und in dem ganzen Aggregat \(\Omega\) erscheint \(\omega_u\) mit dem Factor
\[\begin{aligned} &-X\frac{\partial(\Phi_{11}X)}{\partial u} -Y\frac{\partial(\Phi_{11}Y)}{\partial u} -Z\frac{\partial(\Phi_{11}Z)}{\partial u}\\ &\quad-X\left[\frac{\partial\Phi_{\alpha a}}{\partial v}X\right] -Y\left[\frac{\partial\Phi_{\beta a}}{\partial v}X\right] -Z\left[\frac{\partial\Phi_{\gamma a}}{\partial v}X\right]\\ &=-\frac{\partial\Phi_{11}}{\partial u} -\Biggl\{\frac{\partial\Phi_{\alpha a}}{\partial v}X^2 +\frac{\partial\Phi_{\beta b}}{\partial v}Y^2 +\frac{\partial\Phi_{\gamma c}}{\partial v}Z^2\\ &\qquad+\frac{\partial(\Phi_{\alpha b}+\Phi_{\beta a})}{\partial v}XY +\frac{\partial(\Phi_{\alpha c}+\Phi_{\gamma a})}{\partial v}XZ +\frac{\partial(\Phi_{\beta c}+\Phi_{\gamma b})}{\partial v}YZ\Biggr\}. \end{aligned}\]
Diese Grösse kann nach der Definition der Grössen \(\Phi_{11},\Phi_{12}\) geschrieben werden
\[\begin{aligned} &-\frac{\partial\Phi_{11}}{\partial u} -\left(\frac{\partial(\Phi_{12}X^2)}{\partial v}X^2 +2\frac{\partial(\Phi_{12}XY)}{\partial v}XY+\cdots\right)\\ &=-\frac{\partial\Phi_{11}}{\partial u} -\frac{\partial\Phi_{12}}{\partial v}(X^2+Y^2+Z^2)^2\\ &\qquad-2\Phi_{12}(X^2+Y^2+Z^2)(XX_v+YY_v+ZZ_v)\\ &=-\frac{\partial\Phi_{11}}{\partial u} -\frac{\partial\Phi_{12}}{\partial v}. \end{aligned}\]
\NFolio{K}{290}Analog ergiebt sich als Factor von \(\omega_v\) der Ausdruck
\[-\frac{\partial\Phi_{21}}{\partial u} -\frac{\partial\Phi_{22}}{\partial v}\]
und man erhält schliesslich
\[\begin{aligned} \Omega={}&\omega(\cdots) -\omega_u\left(\frac{\partial\Phi_{11}}{\partial u} +\frac{\partial\Phi_{12}}{\partial v}\right) -\omega_v\left(\frac{\partial\Phi_{12}}{\partial u} +\frac{\partial\Phi_{22}}{\partial v}\right)\\ &-\Phi_{11}\omega_{uu}-2\Phi_{12}\omega_{uv}-\Phi_{22}\omega_{vv}\\ ={}&\Phi_0\omega -\frac{\partial}{\partial u}(\Phi_{11}\omega_u+\Phi_{12}\omega_v) -\frac{\partial}{\partial v}(\Phi_{12}\omega_u+\Phi_{22}\omega_v). \end{aligned} \tag{29}\]
Der explicite Ausdruck für \(\Phi_0\) ist aus der durchgeführten Rechnung leicht zu entnehmen; man erhält ihn, indem man, bevor die Differentiation nach \(u\) und \(v\) ausgeführt wird, \(\delta x,\delta y,\delta z,\delta a, \delta b,\delta c,\delta\alpha,\delta\beta,\delta\gamma\) durch \(X,Y,Z,X_u,Y_u,Z_u,X_v,Y_v,Z_v\) ersetzt, aus dem ursprünglichen Ausdruck
\[\begin{aligned} \Omega={}&X\left(\delta\Phi_x -\frac{\partial\delta\Phi_a}{\partial u} -\frac{\partial\delta\Phi_\alpha}{\partial v}\right) +Y\left(\delta\Phi_y -\frac{\partial\delta\Phi_b}{\partial u} -\frac{\partial\delta\Phi_\beta}{\partial v}\right)\\ &+Z\left(\delta\Phi_z -\frac{\partial\delta\Phi_c}{\partial u} -\frac{\partial\delta\Phi_\gamma}{\partial v}\right). \end{aligned}\]

\textbf{Beispiel.} Um \(\Phi_0\) bei der Aufgabe XIV zu berechnen, beachten wir zunächst, dass die Identität
\[x_uX+y_uY+z_uZ=0\]
bei der vorliegenden Normalvariation ergiebt
\[x_u\delta X+y_u\delta Y+z_u\delta Z +X(X\omega_u+\omega X_u)+\cdots=0\]
oder
\[x_u\delta X+y_u\delta Y+z_u\delta Z=-\omega_u;\]
ebenso erhält man die Gleichung
\[x_v\delta X+y_v\delta Y+z_v\delta Z=-\omega_v.\]
Hieraus und aus der Identität
\[X\delta X+Y\delta Y+Z\delta Z=0\]
folgt, dass die Grössen \(\delta X,\delta Y,\delta Z\) und ihre Ableitungen nach \(u,v\) in keinem Gliede den Factor \(\omega\) enthalten, sondern in den Ableitungen dieser Grösse homogen linear sind. Der Coëfficient von \(\omega\) in dem Ausdruck \(\Omega\) ist daher derselbe wie in dem erweiterten
\[\Omega+P\delta X+Q\delta Y+R\delta Z=\delta(PX+QY+RZ). \tag{30}\]
Nun hat man (§ 64) bei der vorausgesetzten Form von \(\Phi\) die Identität
\NFolio{K}{291}\[PX+QY+RZ= \begin{vmatrix}X&Y&Z\\x_u&y_u&z_u\\X_v&Y_v&Z_v\end{vmatrix} -\begin{vmatrix}X&Y&Z\\x_v&y_v&z_v\\X_u&Y_u&Z_u\end{vmatrix};\]
die rechte Seite der Gleichung (30) setzt sich daher aus sechs Determinanten zusammen, welche aus den hingeschriebenen entstehen, indem man jeweils den Gliedern einer Horizontalreihe das Zeichen \(\delta\) vorsetzt. Von diesen Determinanten liefern aber bei der angegebenen Beschaffenheit der Variationen \(\delta X,\delta X_u,\delta X_v,\ldots\) nur die folgenden beiden Glieder mit dem Factor \(\omega\):
\[\begin{aligned} &\begin{vmatrix}X&Y&Z\\ \delta x_u&\delta y_u&\delta z_u\\X_v&Y_v&Z_v\end{vmatrix} -\begin{vmatrix}X&Y&Z\\ \delta x_v&\delta y_v&\delta z_v\\X_u&Y_u&Z_u\end{vmatrix}\\ &=\begin{vmatrix}X&\cdots\\ \omega X_u+X\omega_u&\cdots\\X_v&\cdots\end{vmatrix} -\begin{vmatrix}X&\cdots\\ \omega X_v+X\omega_v&\cdots\\X_u&\cdots\end{vmatrix}\\ &=2\omega\begin{vmatrix}X&Y&Z\\X_u&Y_u&Z_u\\X_v&Y_v&Z_v\end{vmatrix} \end{aligned}\]
und man erhält schliesslich
\[\begin{aligned} \Phi_0&=2\sum\!\pm XY_uZ_v,\\ \Omega&=2\omega\sum\!\pm XY_uZ_v -\frac{\partial}{\partial u}\left( \frac{G\omega_u-F\omega_v}{\sqrt{EG-F^2}}\right)\\ &\qquad-\frac{\partial}{\partial v}\left( \frac{-F\omega_u+E\omega_v}{\sqrt{EG-F^2}}\right). \end{aligned}\]

Die Fläche, für welche die Grösse \(\Omega\) gebildet ist, sei, was bisher nicht vorausgesetzt wurde, speciell eine Extremale, d. h. eine Minimalfläche. Auf einer solchen können die Variablen \(u,v\) so gewählt werden, dass
\[F=0,\qquad E=G,\qquad \frac{X\pm Yi}{1-Z}=u\pm vi,\]
\[X=\frac{2u}{1+u^2+v^2},\qquad Y=\frac{2v}{1+u^2+v^2},\qquad Z=\frac{u^2+v^2-1}{1+u^2+v^2};\]
es folgt dies nach Bonnet und Weierstrass leicht aus dem Verschwinden der mittleren Krümmung. In diesen Variablen nimmt der Ausdruck (29) folgende specielle Form an:
\[\Omega=-\frac{8\omega}{(1+u^2+v^2)^2} -\frac{\partial^2\omega}{\partial u^2} -\frac{\partial^2\omega}{\partial v^2}.\]
\NFolio{K}{292}Wenn also im Inneren eines Minimalflächenstücks eine geschlossene Linie \(\omega=0\) liegt, und \(\omega\) der Gleichung
\[\frac{\partial^2\omega}{\partial u^2} +\frac{\partial^2\omega}{\partial v^2} +\frac{8\omega}{(1+u^2+v^2)^2}=0\]
genügt, so wird das Minimalflächenstück im Allgemeinen kein Minimum der Oberfläche mehr liefern.

\Sect{68}

Da die Function \(\Phi\) für jedes auf der Fläche \(\mathfrak{S}\) erreichte Werthsystem \(x,y,\ldots,z_v\) regulär ist, kann man die Grösse
\[\Phi(x+\delta x,y+\delta y,\ldots,z_v+\delta z_v)\]
in eine Taylor'sche Reihe entwickeln, in welcher die Glieder, die in den Variationen von erster und zweiter Dimension sind, ausgeschrieben, die Glieder höherer Dimension aber mittelst der Lagrange'sche\Sic{K-67} Restformel zu einem Ausdruck
\[\rho(\delta x,\ldots,\delta x_u,\ldots,\delta z_v)\]
zusammengefasst werden, der eine cubische Form der neun Variationen ist. Die Coëfficienten derselben sind gewisse Ableitungen von \(\Phi\), gebildet für ein Werthsystem
\[x+\theta\delta x,\ldots,x_u+\theta\delta x_u,\ldots, z_v+\theta\delta z_v,\]
in welchem \(\theta\) zwischen den Grenzen 0 und 1 liegt; da nun die Ableitungen der Function \(\Phi\) auf der Fläche \(\mathfrak{S}\) endlich und stetig sind, so liegen die Coëfficienten der Form \(\rho\) dem absoluten Betrage nach unter einer positiven Grenze, die von der Wahl des betrachteten Flächenelements unabhängig ist. Dasselbe gilt von den Coëfficienten der cubischen Form der Argumente \(\omega,\omega_u,\omega_v\), in welche \(\rho\) bei der Normalvariation
\[\delta x=\omega X,\qquad \delta y=\omega Y,\qquad \delta z=\omega Z \tag{31}\]
übergeht. Da nun die Grössen
\[\frac{\omega\omega_u}{\omega^2+\omega_u^2+\omega_v^2},\qquad \frac{\omega\omega_v}{\omega^2+\omega_u^2+\omega_v^2},\qquad \frac{\omega_u\omega_v}{\omega^2+\omega_u^2+\omega_v^2},\]
wenn \(\omega,\omega_u,\omega_v\) nicht zugleich verschwinden, dem Intervall von \(-1\) bis \(+1\) angehören, so kann man die Grösse
\[\frac{\rho}{\omega^2+\omega_u^2+\omega_v^2}\]
auch als lineare Form der Argumente \(\omega,\omega_u,\omega_v\) auffassen, deren Coëfficienten zwischen endlichen, von \(\omega\) unabhängigen Grenzen
\NFolio{K}{293}liegen. Der absolute Werth dieses Ausdrucks wird also bei der Annahme
\[|\omega|<\varepsilon,\qquad |\omega_u|<\varepsilon,\qquad |\omega_v|<\varepsilon \tag{32}\]
mit \(\varepsilon\) unendlich klein.

Jetzt sei \(\varphi(\omega,\omega_u,\omega_v)\) eine quadratische Form, welche auf der ganzen Fläche \(\mathfrak{S}\) endliche und stetige Coëfficienten hat und definit ist; dann besteht für beliebige Werthe \(\omega,\omega_u,\omega_v\), welche nicht alle verschwinden, die Ungleichung
\[\left|\frac{\varphi(\omega,\omega_u,\omega_v)} {\omega^2+\omega_u^2+\omega_v^2}\right|>\gamma,\]
in welcher rechts eine von \(u,v,\omega\) unabhängige positive Grösse steht. Hieraus folgt, dass die Grösse
\[\frac{\varphi(\omega,\omega_u,\omega_v)+\rho} {\omega^2+\omega_u^2+\omega_v^2}\]
bei der Annahme (32) das Vorzeichen der Form \(\varphi\) hat, sobald \(\varepsilon\) hinreichend klein angenommen wird. Der Zähler dieses Ausdrucks hat daher, auch wenn die Grössen \(\omega,\omega_u,\omega_v\) zugleich verschwinden dürfen, niemals ein anderes Vorzeichen als die Form \(\varphi\).

Diese allgemeine Betrachtung benutzen wir zur Bestimmung des Vorzeichens der Grösse \(\Delta J\) bei der Normalvariation (31). Nach § 67 ist nämlich
\[\begin{aligned} \Delta J &=\iint_{\mathfrak{S}}du\,dv \left\{\tfrac12\delta^2\Phi+[\delta x,\ldots,\delta z_v]_3\right\}\\ &=\iint_{\mathfrak{S}}du\,dv\left\{\tfrac12\omega\Omega+\rho\right\}; \end{aligned}\]
wenn nun \(\omega\) am Rande der Fläche \(\mathfrak{S}\) verschwindet, so ergiebt sich durch partielle Integration mittelst des Ausdrucks (29)
\[\delta^2J=\iint_{\mathfrak{S}}\Omega\omega\,du\,dv =\iint_{\mathfrak{S}}du\,dv \left\{\Phi_0\omega^2+\psi(\omega_u,\omega_v)\right\}, \tag{33}\]
wobei gesetzt ist
\[\psi(h,k)=\Phi_{11}h^2+2\Phi_{12}hk+\Phi_{22}k^2;\]
somit folgt
\[2\Delta J=\iint_{\mathfrak{S}}du\,dv \left\{\Phi_0\omega^2+\psi(\omega_u,\omega_v)+2\rho\right\}.\]
Da ferner bei der vorausgesetzten Beschaffenheit der Grösse \(\omega\) die Gleichung
\NFolio{K}{294}\[\iint_{\mathfrak{S}}du\,dv \left(\frac{\partial(\alpha\omega^2)}{\partial u} +\frac{\partial(\beta\omega^2)}{\partial v}\right)=0\]
gilt, wenn \(\alpha\) und \(\beta\) beliebige, auf der Fläche \(\mathfrak{S}\) stetige, mit stetigen ersten Ableitungen versehene Functionen von \(u\) und \(v\) sind; so erhält man, indem man die letzten beiden Gleichungen addirt,
\[2\Delta J=\iint_{\mathfrak{S}}du\,dv [\theta(\omega,\omega_u,\omega_v)+2\rho] =\delta^2J+2\iint_{\mathfrak{S}}\rho\,du\,dv \tag{34}\]
mit der Bezeichnung
\[\theta(h,k,l)=(\Phi_0+\alpha_u+\beta_v)h^2 +2\alpha hk+2\beta hl+\psi(k,l).\]
Gelingt es daher, die Functionen \(\alpha\) und \(\beta\) so zu bestimmen, dass die Form \(\theta\) auf der ganzen Fläche \(\mathfrak{S}\) definit ist, so hat \(\Delta J\) ein festes Vorzeichen; damit ist ein Kriterium für das Eintreten des Extremums abgeleitet, das wir nach Brunacci benennen wollen. Dasselbe ist auch bei isoperimetrischen Aufgaben anzuwenden; denn liegt eine Normalvariation vor, bei welcher in der Bezeichnung des § 64 die Grösse \(\Delta K\) verschwindet, so ist
\[\Delta J=\Delta(J+\lambda K),\qquad \delta(J+\lambda K)=0,\]
und die Formel (34) bleibt gültig, wenn man rechts \(\Phi\) durch \(\Phi+\lambda\Psi\) ersetzt.

Das Extremum, welches durch ein festes Vorzeichen der Grösse \(\Delta J\) unter den eingeführten Voraussetzungen gesichert ist, hat einen besonderen Charakter und ist dem schwachen Extremum des § 17 verwandt. Man vergleicht die Fläche \(\mathfrak{S}\) mit allen, welche durch eine hinreichend kleine Normalvariation, also durch Verschiebung jedes Punktes in normaler Richtung aus ihr entstehen; dabei bleiben nicht nur die Grösse der Verschiebung, sondern auch die absoluten Werthe ihrer Ableitungen nach \(u\) und \(v\) unter einer gewissen Grenze. Letztere Grössen brauchen übrigens nur solche Eigenschaften zu haben, dass die über die Fläche \(\mathfrak{S}\) erstreckten Integrale ganzer rationaler Functionen von \(\omega,\omega_u,\omega_v\) einen Sinn behalten und nach den gewöhnlichen Regeln der Integralrechnung, insbesondere durch partielle Integration, transformirt werden können. Das hiermit definirte Extremum reicht für viele Anwendungen, insbesondere die mechanischen, aus; übrigens dürfte unschwer zu zeigen sein, dass durch eine Normalvariation der betrachteten Art jede Fläche entsteht, welche
\NFolio{K}{295}hinsichtlich ihrer Punkte und Tangentialebenen von \(\mathfrak{S}\) hinreichend wenig abweicht.

Um nun die Brunacci'sche Bedingung für die Anwendung geeignet zu machen, gehen wir davon aus, dass die Form \(\psi(k,l)\) offenbar, wenn die Bedingung erfüllbar sein soll, definit sein muss; dann ist
\[\Phi_{11}\Phi_{22}-\Phi_{12}^{2}>0\]
und die Form \(\theta(h,k,l)\) ist ebenfalls definit, wenn ihre Determinante das Vorzeichen der Form \(\psi\) hat. Um dies zu erreichen, kann die Gleichung
\[\begin{aligned} &(\Phi_{11}\Phi_{22}-\Phi_{12}^{2}) (\Phi_0+\alpha_u+\beta_v)-\Phi_{11}\beta^2 +2\Phi_{12}\alpha\beta-\Phi_{22}\alpha^2\\ &=\gamma (\Phi_{11}\Phi_{22}-\Phi_{12}^{2}) \end{aligned}\]
angesetzt werden, in welcher \(\gamma\) eine Constante bedeutet, deren Vorzeichen mit dem der Form \(\psi\) übereinstimmt; denn die linke Seite ist die Determinante der Form \(\theta\). Setzt man hier
\[\alpha=\frac{\sigma}{w},\qquad \beta=\frac{\tau}{w},\]
so ergiebt sich
\[\begin{aligned} &(\Phi_{11}\Phi_{22}-\Phi_{12}^{2}) [\Phi_0w^2+w(\sigma_u+\tau_v)]\\ &\quad+\sigma[-(\Phi_{11}\Phi_{22}-\Phi_{12}^{2})w_u +\Phi_{12}\tau-\Phi_{22}\sigma]\\ &\quad+\tau[-(\Phi_{11}\Phi_{22}-\Phi_{12}^{2})w_v -\Phi_{11}\tau+\Phi_{12}\sigma]\\ &=\gamma w^2 (\Phi_{11}\Phi_{22}-\Phi_{12}^{2}); \end{aligned}\]
diese Gleichung wird erfüllt, wenn
\[\sigma=-\Phi_{11}w_u-\Phi_{12}w_v,\qquad \tau=-\Phi_{21}w_u-\Phi_{22}w_v,\]
\[\Phi_0w+\sigma_u+\tau_v=\gamma w,\]
oder auch, wenn \(w\) ein Integral der Gleichung
\[(\Phi_0-\gamma)w -\frac{\partial}{\partial u}(\Phi_{11}w_u+\Phi_{12}w_v) -\frac{\partial}{\partial v}(\Phi_{21}w_u+\Phi_{22}w_v)=0 \tag{35}\]
ist, und \(\sigma,\tau\) durch die vorausgehenden Gleichungen definit\Sic{K-68} werden. Gelingt es also, ein auf der ganzen Fläche \(\mathfrak{S}\) nicht verschwindendes, mit seinen ersten Ableitungen stetiges Integral der Gleichung (35) zu finden, so wird bei der obigen Bestimmung der Functionen \(\alpha,\beta\) die Form \(\theta(h,k,l)\) definit positiv\Sic{K-104}, und die Brunacci'sche Bedingung des oben definirten Extremums ist erfüllt.

\NFolio{K}{296}Eine nähere Discussion ist überflüssig, wenn \(\Phi_0\) auf der ganzen Fläche \(\mathfrak{S}\) das Vorzeichen der Form \(\psi\) hat; dann ist die Form \(\Phi_0h^2+\psi(k,l)\) schon definit, so dass einfach \(\alpha=\beta=0\) gesetzt werden kann. Nimmt die Grösse \(\Phi_0\) auch Werthe von anderem Vorzeichen an, so ist die Beziehung der Gleichung (35) zur Gleichung \(\Omega=0\) zu beachten, in welche sie übergeht, indem man \(\gamma=0,w=\omega\) setzt. Hat die Gleichung \(\Omega=0\) ein auf der Fläche \(\mathfrak{S}\) nirgends verschwindendes Integral \(w\), so findet man leicht
\[w^2\theta(h,k,l)=\psi(wk-w_uh,wl-w_vk)\text{\Sic{K-69}};\]
die Grösse \(\delta^2J\) hat also der Gleichung (34) zufolge das Vorzeichen der Form \(\psi\) und verschwindet nur, wenn auf der ganzen Fläche \(\mathfrak{S}\)
\[w\omega_u-w_u\omega=w\omega_v-w_v\omega=0,\]
d. h. \(w\) und \(\omega\) sich nur um einen constanten Factor unterscheiden. Das ist, da \(\omega\) am Rande verschwindet, nur möglich, wenn überall \(\omega=0\).

Ein Integral der Gleichung \(\Omega=0\) von der angegebenen Beschaffenheit kann unter einer leicht aufzustellenden Bedingung gebildet werden. Das Flächenstück \(\mathfrak{S}\) sei ein Individuum einer Schar von Extremalenstücken, welche durch die Gleichungen
\[x=\xi(u,v,a),\qquad y=\eta(u,v,a),\qquad z=\zeta(u,v,a) \tag{36}\]
dargestellt werden; die Functionen \(\xi,\eta,\zeta\) seien regulär, wenn das Werthsystem \((u,v,a)\) einem gewissen Gebiet \((\mathfrak{A})\) angehört, innerhalb dessen auch die zur Fläche \(\mathfrak{S}\) gehörigen Werthsysteme liegen. Es sei ferner innerhalb des Gebiets \((\mathfrak{A})\) die Functionaldeterminante
\[\Delta=\frac{\partial(\xi,\eta,\zeta)}{\partial(u,v,a)}\]
von Null verschieden; dann sagen wir, die betrachteten Extremalenstücke bilden ein \emph{Feld}. Zwei von ihnen, welche zu den Parametern \(a\) und \(a+\delta a\) gehören, und deren erste wir mit \(\mathfrak{S}\) identificiren, seien durch die Gleichungssysteme (36) und
\[\bar x=\xi(\bar u,\bar v,a+\delta a),\qquad \bar y=\eta(\bar u,\bar v,a+\delta a),\]
\[\bar z=\zeta(\bar u,\bar v,a+\delta a)\]
dargestellt, und es werde zwischen den Argumenten \(u,v\) und \(\bar u,\bar v\) ein solcher Zusammenhang hergestellt, dass der Punkt \((\bar x,\bar y,\bar z)\) auf der im Punkte \((x,y,z)\) errichteten Normale der Fläche \(\mathfrak{S}\)
\NFolio{K}{297}liegt. Dafür ist es nothwendig und hinreichend, dass die drei Gleichungen
\[\begin{aligned} (\bar x-x)Y-(\bar y-y)X&=0,\\ (\bar y-y)Z-(\bar z-z)Y&=0,\\ (\bar z-z)X-(\bar x-x)Z&=0 \end{aligned} \tag{37}\]
bestehen. Bei den vorausgesetzten Eigenschaften von \(\xi,\eta,\zeta\) kann man ferner entwickeln
\[-(\bar x-x)+\xi_a\delta a+\xi_u(\bar u-u)+\xi_v(\bar v-v) +[\delta a,\bar u-u,\bar v-v]_2=0, \tag{38}\]
nebst analogen Gleichungen für \(y\) und \(z\). Stellt man diese Gleichungen, wenn z. B. \(Z\) von Null verschieden ist, mit der zweiten und dritten Gleichung (37) zusammen, so hat die Functionaldeterminante der linken Seiten nach den Argumenten \(\bar u,\bar v,\bar x,\bar y,\bar z\), wie man leicht sieht, den von Null verschiedenen Werth \(Z\sqrt{EG-F^2}\), und man erhält für \(\bar u-u,\bar v-v,\bar x-x,\bar y-y,\bar z-z\) Entwickelungen von der Form \([\delta a]_1\). Sodann sei
\[\bar x-x=\nu X,\qquad \bar y-y=\nu Y,\qquad \bar z-z=\nu Z,\]
so dass \(\nu\) der Abstand der Punkte \((x,y,z)\) und \((\bar x,\bar y,\bar z)\) ist, positiv oder negativ genommen, je nachdem die Richtung \(n\) vom ersten dieser Punkte zum zweiten führt, oder umgekehrt; multiplicirt man dann die Gleichung (38) und die ihr analogen mit \(X,Y,Z\) und addirt, so ergiebt sich,
\[\begin{aligned} \nu &=\frac{\delta a}{\sqrt{EG-F^2}} \frac{\partial(\xi,\eta,\zeta)}{\partial(u,v,a)}+[\delta a]_2\\ &=\frac{\Delta\delta a}{\sqrt{EG-F^2}}+[\delta a]_2, \end{aligned}\]
und hieraus folgt
\[\left.\frac{\partial\bar x}{\partial\delta a}\right|^{\delta a=0} \delta a=\omega X,\quad \left.\frac{\partial\bar y}{\partial\delta a}\right|^{\delta a=0} \delta a=\omega Y,\quad \left.\frac{\partial\bar z}{\partial\delta a}\right|^{\delta a=0} \delta a=\omega Z, \tag{39}\]
wobei gesetzt ist
\[\omega=\frac{\Delta\delta a}{\sqrt{EG-F^2}}. \tag{40}\]
Nun bestehen, da der Punkt \((\bar x,\bar y,\bar z)\) eine Extremale beschreibt, die Gleichungen
\[P=Q=R=0,\]
wenn man \(x,y,z\) durch \(\bar x,\bar y,\bar z\) ersetzt; man kann sie daher nach \(\delta a\) differenziren, und erhält so z. B. die Gleichung
\[\frac{\partial P}{\partial x}\frac{\partial\bar x}{\partial\delta a} +\frac{\partial P}{\partial x_u}\frac{\partial\bar x_u}{\partial\delta a} +\frac{\partial P}{\partial x_v}\frac{\partial\bar x_v}{\partial\delta a} +\cdots=0, \tag{41}\]
\NFolio{K}{298}wobei in den Ableitungen nach \(\delta a\) diese Grösse den Werth Null hat. Da nun das Zeichen \(\partial:\partial\delta a\) denselben Operationsregeln unterliegt wie das Variationszeichen \(\delta\), insbesondere wie dieses mit dem Zeichen der Differentiation nach \(u\) und \(v\) vertauscht werden kann, so kann das erhaltene Resultat (41) auf Grund der Gleichungen (39) in folgender Weise ausgesprochen werden: es besteht die Gleichung
\[\delta P=0,\]
wenn die Annahme
\[\delta x=\omega X,\qquad \delta y=\omega Y,\qquad \delta z=\omega Z \tag{42}\]
bei der Bezeichnung (40) eingeführt wird. Alsdann kann dieselbe Argumentation für die Ausdrücke \(Q\) und \(R\) durchgeführt werden, und es folgt die Gleichung
\[X\delta P+Y\delta Q+Z\delta R=0,\]
deren linke Seite bei der Annahme (42) in den Werth \(\Omega\) übergeht. Damit ist gezeigt, dass die Grösse (40) ein Integral der Differentialgleichung \(\Omega=0\) ist, und zwar offenbar ein auf der ganzen Fläche \(\mathfrak{S}\) von Null verschiedenes.

Wenn daher aus der Existenz eines Integrals der Gleichung \(\Omega=0\) von der angegebenen Beschaffenheit auf die Existenz eines auf der Fläche \(\mathfrak{S}\) nicht verschwindenden, mit stetigen ersten Ableitungen versehenen Integrals der Gleichung (35) oder
\[\Omega-\gamma\omega=0 \tag{43}\]
bei hinreichend kleinen Werthen von \(|\gamma|\) geschlossen werden kann, so ist das oben definirte Extremum unter folgenden Bedingungen gesichert. 1. Das Extremalenstück \(\mathfrak{S}\) kann mit einem Felde umgeben werden; 2. die Form \(\psi(k,l)\) ist auf der Fläche \(\mathfrak{S}\) überall definit.

Der angedeutete Schluss bezüglich der Gleichung (43) kann in voller Strenge gezogen werden, wenn bei angemessener Wahl der Parameter \(u,v\)
\[\Omega=\Phi_0\omega-\frac{\partial^2\omega}{\partial u^2} -\frac{\partial^2\omega}{\partial v^2},\qquad \psi(k,l)=k^2+l^2,\]
und \(\Phi_0\) auf der Fläche \(\mathfrak{S}\) regulär und negativ ist; dies trifft nach § 67 bei den Minimalflächen zu. Alsdann kann man annehmen, dass auch die Grösse \(\Phi_0-\gamma\) auf der Fläche \(\mathfrak{S}\) negativ ist, und folgenden Satz von Schwarz anwenden. In dem der Fläche \(\mathfrak{S}\) entsprechenden Gebiet \(\mathfrak{U}\) (§ 65\Sic{K-105}) sei die Grösse \NFolio{K}{299}\(p\) regulär und positiv; \(\varphi\) sei eine im Gebiet \(\mathfrak{U}\) mit ihren ersten Ableitungen stetige, am Rande desselben, aber nicht überall im Inneren verschwindende Function von \(u\) und \(v\). Setzt man dann
\[J_0=\iint_{\mathfrak{U}}p\varphi^2\,du\,dv,\qquad J_1=\iint_{\mathfrak{U}}du\,dv(\varphi_u^2+\varphi_v^2),\]
so hat der Quotient \(J_0:J_1\) ein bestimmtes endliches Maximum \(c\). Wenn \(c\) ein echter Bruch ist, existirt ein stetiges, mit stetigen ersten Ableitungen versehenes Integral der Gleichung
\[\frac{\partial^2\omega}{\partial u^2} +\frac{\partial^2\omega}{\partial v^2}+p\omega=0,\]
welches auf dem Gebiet \(\mathfrak{U}\) überall von Null verschieden ist.

Aus diesem Satze folgt zunächst, wenn \(p=+1\) gesetzt wird, dass das Verhältniss
\[\iint_{\mathfrak{U}}\varphi^2\,du\,dv: \iint_{\mathfrak{U}}(\varphi_u^2+\varphi_v^2)\,du\,dv\]
ein bestimmtes, endliches Maximum \(m\) hat, bei jeder Wahl der Function \(\varphi\) also in der Form \(\mu m\) geschrieben werden kann, wenn \(\mu\) der Ungleichung
\[0<\mu\leq 1\]
genügt. Setzt man sodann \(p=-\Phi_0\) und \(p=-\Phi_0+\gamma\), und bezeichnet die zugehörigen Werthe von \(J_0\) und \(c\) durch die Suffixe 0 und \(\gamma\), so hat man offenbar, da \(J_1\) von \(p\) unabhängig ist,
\[\frac{J_{0\gamma}}{J_1}=\frac{J_{00}}{J_1}+\gamma\mu m, \tag{44}\]
also, wenn \(\gamma>0\)
\[\frac{J_{0\gamma}}{J_1}\geq\frac{J_{00}}{J_1},\qquad c_\gamma\geq c_0.\]
Hieraus folgt
\[\lim_{\gamma=0}c_\gamma=c_0; \tag{45}\]
denn wäre das nicht der Fall, so gäbe es eine solche positive Constante \(\gamma^0\), dass, wie klein auch \(\gamma^1\) gewählt werden möge, immer Werthe \(\gamma\) vorhanden sind, für welche die Ungleichungen
\[c_\gamma-c_0>\gamma^0,\qquad \gamma<\gamma^1 \tag{46}\]
bestehen. Für diejenige Function \(\varphi\), welche dem Verhältniss \(J_{0\gamma}:J_1\) seinen grössten Werth \(c_\gamma\) giebt, wäre dann aber der Relation (44) zufolge
\[\frac{J_{00}}{J_1}=c_\gamma-\gamma\mu m,\qquad c_\gamma-\gamma\mu m\leq c_0,\qquad c_\gamma-c_0\leq\gamma\mu m,\]
\NFolio{K}{300}was, da \(\gamma^1\) beliebig klein sein kann, der ersten Ungleichung (46) widerspricht; ein analoger Widerspruch würde sich für \(\gamma<0\) ableiten lassen, indem man \(c_0\) und \(c_\gamma\) vertauscht. Die Beziehung (45) ist somit bewiesen; ist \(c_0\) ein echter Bruch, so gilt dasselbe bei hinreichend kleinen Werthen \(\gamma\) von \(c_\gamma\) und die Gleichung (43) hat ein in dem Gebiet \(\mathfrak{U}\) oder auf der Fläche \(\mathfrak{S}\) nicht verschwindendes Integral.

Bei den Minimalflächen ist nun, wenn \(\omega=\varepsilon\varphi\) gesetzt wird,
\[\delta^2J=(J_1-J_{00})\varepsilon^2;\]
diese Grösse könnte, wenn \(c_0\geq 1\), negativ werden oder verschwinden, ohne dass \(\omega\) identisch verschwände. Das ist nach dem Obigen unmöglich, \(\delta^2J\) vielmehr positiv, wenn die Gleichung \(\Omega=0\) ein auf der Fläche \(\mathfrak{S}\) nicht verschwindendes Integral besitzt, also speciell, wenn die Fläche \(\mathfrak{S}\) mit einem Felde umgeben werden kann. Bei letzterer Voraussetzung ist daher \(c_0\) und damit auch \(c_\gamma\) ein echter Bruch, das Minimum des Flächeninhalts im definirten Sinne also gesichert.

\Sect{69}

Ist das Extremalenstück \(\mathfrak{S}\) mit einem Felde umgeben, und entspricht ihm der Werth \(a=a_0\), so kann man es, wie leicht einzusehen ist, in ein solches Gebiet \(\mathfrak{G}\) einschliessen, dass durch jeden Punkt des letzteren eine bestimmte Extremale des Feldes hindurchgeht, die Grösse \(a\) demnach als eindeutige Function des Ortes angesehen werden kann.

Wir vergleichen nun \(\mathfrak{S}\) mit einem Flächenstück \(\mathfrak{T}\), welches ganz im Gebiet \(\mathfrak{G}\) verläuft, und mit \(\mathfrak{S}\) die Randlinie \(\mathfrak{C}\), sonst aber keinen Punkt gemein hat, so dass \(a-a_0\) für die ganze Fläche \(\mathfrak{T}\) von festem Vorzeichen, etwa positiv ist, und sein Maximum mit dem Werthe \(a_1-a_0\) erreicht. Jede Extremale des Feldes, für welche \(a\) zwischen \(a_0\) und \(a_1\) liegt, schneide die Fläche \(\mathfrak{T}\) in einer geschlossenen Linie \(\mathfrak{C}_a\), welche das Extremalenstück \(\mathfrak{S}_a\) umgrenzt, die Fläche \(\mathfrak{T}\) aber in die beiden Theile \(\mathfrak{T}_a^0\) und \(\mathfrak{T}_a\) zerlegt, deren letzterer an die Randlinie \(\mathfrak{C}\) grenze; offenbar reducirt sich \(\mathfrak{T}_{a_0}\) auf die Linie \(\mathfrak{C}\), \(\mathfrak{T}_{a_1}\) ist mit der ganzen Fläche \(\mathfrak{T}\) identisch. Bildet man daher, indem man an dem Zeichen \(J\) das Integrationsgebiet in Evidenz setzt, die veränderliche Grösse
\NFolio{K}{301}\[W(a)=J(\mathfrak{S}_a)+J(\mathfrak{T}_a),\]
so hat man
\[\begin{gathered} W(a_0)=J(\mathfrak{S}_{a_0})=J(\mathfrak{S}),\qquad W(a_1)=J(\mathfrak{T}_{a_1})=J(\mathfrak{T}),\\ W(a_1)-W(a_0)=J(\mathfrak{T})-J(\mathfrak{S}). \end{gathered}\]
Ist letztere Differenz von festem Vorzeichen, so liefert die Fläche \(\mathfrak{S}\) gegenüber allen Flächen \(\mathfrak{T}\) ein Extremum des Integrals \(J\); offenbar wird dies dann eintreten, wenn das Differential \(dW(a)\) einen Sinn und festes Vorzeichen hat, und die Function \(W(a)\) solche Stetigkeitseigenschaften besitzt, dass aus dem Vorzeichen des Differentials der gewöhnliche Schluss auf das Wachsen oder Abnehmen der Function gezogen werden kann. Wir unterlassen eine genaue Festsetzung der Eigenschaften der Fläche \(\mathfrak{T}\), welche der Grösse \(W(a)\) die angegebene Beschaffenheit verleiht; man sieht leicht, dass dies jedenfalls dann eintritt, wenn \(\mathfrak{T}\) aus einer endlichen Anzahl regulärer Flächenstücke zusammengesetzt ist.

Nun ist offenbar
\[dW(a)=J(\mathfrak{S}_{a+da})-J(\mathfrak{S}_a) +J(\mathfrak{T}_{a+da})-J(\mathfrak{T}_a); \tag{47}\]
können wir, was wir wiederum nicht allgemein beweisen wollen, \(\mathfrak{S}_{a+da}\) im Sinne des § 63 als Variation von \(\mathfrak{S}_a\) ansehen, so ist
\[\begin{aligned} dJ(\mathfrak{S}_a)=\delta J &=\int_{\mathfrak{C}_a}(U\,dv-V\,du)\\ &=\int_{\mathfrak{C}_a}dt\left\{ (\Phi_{x_u}\delta x+\Phi_{y_u}\delta y+\Phi_{z_u}\delta z)\frac{dv}{dt} -(\Phi_{x_v}\delta x+\Phi_{y_v}\delta y+\Phi_{z_v}\delta z)\frac{du}{dt} \right\}, \end{aligned}\]
wobei die Integration denselben Sinn hat wie in § 63. Die Differenz \(J(\mathfrak{T}_{a+da})-J(\mathfrak{T}_a)\) kann ferner angesehen werden als das Integral \(J\), erstreckt über den Streifen der Fläche \(\mathfrak{T}\) zwischen den zu \(a\) und \(a+da\) gehörigen Extremalen des Feldes; nimmt man daher für \(t\) die Bogenlänge des gemeinsamen Randes der Flächen \(\mathfrak{S}_a\) und \(\mathfrak{T}_a\), und bezeichnet durch \(\sigma\) die Breite des Streifens, so kann man, da \(\sqrt{EG-F^2}\,du\,dv\) das Flächenelement ist, setzen
\[dJ(\mathfrak{T}_a)=\int_{\mathfrak{C}_a}dt\cdot\sigma \frac{\Phi^0}{\sqrt{E^0G^0-F^0F^0}},\]
wobei der Zeiger \(0\) andeutet, dass die betreffende Grösse sich auf das Element der Fläche \(\mathfrak{T}\) bezieht. Um \(\sigma\) zu bestimmen,
\NFolio{K}{302}bezeichnen wir, wie früher, durch \(X,Y,Z,X^0,Y^0,Z^0\) die Richtungscosinus der Normalen der Flächen \(\mathfrak{S}_a\) und \(\mathfrak{T}\), durch \(\sigma'\) die Richtung einer zur Curve \(\mathfrak{C}_a\) senkrechten, nach dem Inneren der Fläche \(\mathfrak{T}_a^0\) hinein gerichteten Tangente der letzteren und nehme dabei diejenige Normale \(n^0\) der Fläche \(\mathfrak{T}\), welche zu den Richtungen wachsender \(t\) und \(\sigma'\) ebenso liegt, wie die Axe \(+z\) zu den Axen \(+x\) und \(+y\); dann ist
\[\begin{aligned} \sigma&=\delta x\cos(\sigma'x)+\delta y\cos(\sigma'y) +\delta z\cos(\sigma'z),\\ 0&=X^0\cos(\sigma'x)+Y^0\cos(\sigma'y)+Z^0\cos(\sigma'z), \end{aligned}\]
und wenn das Zeichen \(d\) den Fortgang auf \(\mathfrak{C}_a\) in der Integrationsrichtung bedeutet,
\[0=\cos(\sigma'x)\,dx+\cos(\sigma'y)\,dy+\cos(\sigma'z)\,dz.\]
Löst man die letzten beiden Gleichungen nach den Grössen \(\cos(\sigma'x),\ldots\) auf, so erhält man bei der festgesetzten Orientirung der Richtungen \(n^0\) und \(\sigma'\)
\[\cos(\sigma'x)=Y^0\frac{dz}{dt}-Z^0\frac{dy}{dt},\ldots\]
\[\sigma\,dt= \begin{vmatrix} \delta x&\delta y&\delta z\\ X^0&Y^0&Z^0\\ dx&dy&dz \end{vmatrix}. \tag{48}\]
Mit diesen Werthen ergeben die obigen Differentialformeln
\[\begin{aligned} -dW(a)=\int_{\mathfrak{C}_a}\Bigg\{& (\Phi_{x_v}\delta x+\Phi_{y_v}\delta y+\Phi_{z_v}\delta z)\,du\\ &-(\Phi_{x_u}\delta x+\Phi_{y_u}\delta y+\Phi_{z_u}\delta z)\,dv -\frac{\Phi^0}{\sqrt{E^0G^0-F^0F^0}} \begin{vmatrix} \delta x&\delta y&\delta z\\ X^0&Y^0&Z^0\\ dx&dy&dz \end{vmatrix}\Bigg\}, \end{aligned}\]
\[-dW(a)=\int_{\mathfrak{C}_a}\mathscr{E}\,dt,\]
wobei gesetzt ist
\[\begin{aligned} \mathscr{E}={}& (\Phi_{x_v}\delta x+\Phi_{y_v}\delta y+\Phi_{z_v}\delta z)\frac{du}{dt}\\ &-(\Phi_{x_u}\delta x+\Phi_{y_u}\delta y+\Phi_{z_u}\delta z)\frac{dv}{dt} -\frac{\Phi^0}{\sqrt{E^0G^0-F^0F^0}} \begin{vmatrix} \delta x&\delta y&\delta z\\[6pt] X^0&Y^0&Z^0\\[6pt] \dfrac{dx}{dt}&\dfrac{dy}{dt}&\dfrac{dz}{dt} \end{vmatrix}. \end{aligned} \tag{49}\]

Das Vorzeichen dieser Grösse ist in manchen Fällen festzustellen, z. B. in der Aufgabe XIV. Hier hat man nach (10)
\NFolio{K}{303}\[\begin{aligned} \mathscr{E}={}& \begin{vmatrix} \delta x&\delta y&\delta z\\ X&Y&Z\\ x_u&y_u&z_u \end{vmatrix}\frac{du}{dt} -\begin{vmatrix} \delta x&\delta y&\delta z\\ X&Y&Z\\ -x_v&-y_v&-z_v \end{vmatrix}\frac{dv}{dt}\\ &-\begin{vmatrix} \delta x&\delta y&\delta z\\[6pt] X^0&Y^0&Z^0\\[6pt] \dfrac{dx}{dt}&\dfrac{dy}{dt}&\dfrac{dz}{dt} \end{vmatrix}, \end{aligned}\]
\[\mathscr{E}\,dt= \begin{vmatrix} \delta x&\delta y&\delta z\\ X&Y&Z\\ dx&dy&dz \end{vmatrix} -\begin{vmatrix} \delta x&\delta y&\delta z\\ X^0&Y^0&Z^0\\ dx&dy&dz \end{vmatrix}.\]
Die zweite Determinante ist nach (48) positiv; da nun offenbar
\[X^0\delta x+Y^0\delta y+Z^0\delta z =X^0dx+Y^0dy+Z^0dz=0,\]
so ergiebt sich bei der festgesetzten Orientirung der den Zeichen \(d,\delta,n^0\) entsprechenden Richtungen
\[X^0=\frac{dy\,\delta z-dz\,\delta y}{\rho},\qquad Y^0=\frac{dz\,\delta x-dx\,\delta z}{\rho},\]
\[Z^0=\frac{dx\,\delta y-dy\,\delta x}{\rho},\]
wobei \(\rho\) die positive Quadratwurzel aus der Summe der quadrirten Zähler bedeutet. Hieraus folgt sofort
\[\mathscr{E}\,dt=\rho(XX^0+YY^0+ZZ^0-1)=\rho(\cos\omega-1),\]
wenn \(\omega\) der Winkel\Sic{K-70} zwischen den durch \(X,\ldots,X^0,\ldots\) bestimmten Normalen der Flächen \(\mathfrak{T}\) und \(\mathfrak{S}_a\) bedeutet. Die Grösse \(\mathscr{E}\,dt\) ist also hier stets negativ, wenn sich die beiden Flächen nicht berühren, und niemals positiv; mithin wird auch die Differenz \(J(\mathfrak{S})-J(\mathfrak{T})\) negativ sein, wenn nicht etwa überall die Flächen \(\mathfrak{S}_a\) und \(\mathfrak{T}_a^0\) in Berührung sind. Sehen wir von diesem Falle ab, so ist die Minimumseigenschaft der Fläche \(\mathfrak{S}\) bei den vorausgesetzten Eigenschaften der Grösse \(W(a)\) erwiesen.

Die Grösse \(\mathscr{E}\) behält, wie die Formeln (49), (48) zeigen und durch Rechnung leicht verificirt wird, ihren Werth bei, wenn man ein neues System rechtwinkeliger Coordinaten einführt, ohne die Orientirung der Axen zu ändern, ebenso wenn man für \(u\) und \(v\) neue Parameter \(r,s\) einführt, bei welchen die Normale \(n\) ihre Richtung beibehält, d. h. die Ungleichung
\[\frac{\partial(r,s)}{\partial(u,v)}>0 \tag{50}\]
gilt; letztere Festsetzung bewirkt, dass die Integrationsrichtung längs der Curven \(\mathfrak{C}_a\) dieselbe bleibt. Fassen wir speciell irgend ein Element einer dieser Curven ins Auge nebst den beiden
\NFolio{K}{304}durch dasselbe hindurchgehenden Elementen der Flächen \(\mathfrak{S}_a\) und \(\mathfrak{T}\), welche die Grösse \(\mathscr{E}\) bestimmen, so kann das Coordinatensystem so gelegt werden, dass die \(+z\)-Axe mit den Richtungen \(n\) und \(n^0\) spitze Winkel bildet, also die Ungleichungen
\[Z^0>0,\qquad Z>0\]
gelten. Da nun \(Z\) sich von der Determinante \(\dfrac{\partial(x,y)}{\partial(u,v)}\) nur um einen positiven Factor unterscheidet, so können die Coordinaten \(x\) und \(y\) für \(r\) und \(s\) jedenfalls in der Umgebung der betrachteten Elemente als unabhängige Variable eingeführt werden, welche der Bedingung (50) genügen. Dabei gilt auch die Ungleichung
\[dx\,\delta y-dy\,\delta x>0, \tag{51}\]
da die Normale \(n^0\) nach ihrer Definition zur Integrationsrichtung und zur Richtung nach dem Inneren der Fläche \(\mathfrak{T}_a^0\) ebenso liegt, wie die \(+z\)-Axe zu den Axen \(+x\) und \(+y\).

Führt man nun in dem Integral
\[J=\iint\Phi(x,y,z,x_r,y_r,z_r,x_s,y_s,z_s)\,dr\,ds\]
die specielle Annahme \(r=x\), \(s=y\) durch, und setzt
\[z_x=p,\quad z_y=q,\quad \Phi(x,y,z,1,0,p,0,1,q)=f(x,y,z,p,q),\]
so ist
\[J=\iint f\,dx\,dy.\]
Weiter ergeben die Gleichungen (5) des § 62
\[\begin{aligned} \Phi^0_{x_r}&=f-pf_p,&\qquad \Phi^0_{x_s}&=-pf_q,\\ \Phi^0_{y_r}&=-qf_p,&\qquad \Phi^0_{y_s}&=f-qf_q\text{\Sic{K-106}}; \end{aligned}\]
in der Bezeichnung
\[p^0=-\frac{X^0}{Z^0},\qquad q^0=-\frac{Y^0}{Z^0}\]
erhält man für die Fläche \(\mathfrak{T}\)
\[dz=p^0dx+q^0dy,\]
\[\begin{aligned} dx^2+dy^2+dz^2 &=(1+p^0p^0)\,dx^2+2p^0q^0\,dx\,dy+(1+q^0q^0)\,dy^2,\\ \delta z&=p^0\delta x+q^0\delta y, \end{aligned}\]
also
\[E^0G^0-F^0F^0=1+p^0p^0+q^0q^0,\]
und man hat, da \(Z^0\) positiv, mit positiver Quadratwurzel
\NFolio{K}{305}\[X^0=\frac{-p^0}{\sqrt{1+p^0p^0+q^0q^0}},\qquad Y^0=\frac{-q^0}{\sqrt{1+p^0p^0+q^0q^0}},\qquad Z^0=\frac{1}{\sqrt{1+p^0p^0+q^0q^0}}.\]
Mit Hülfe dieser Gleichungen erhält man für \(\mathscr{E}\) folgenden Ausdruck:
\[\begin{aligned} \mathscr{E}\,dt={}& \{-pf_q\delta x+(f-qf_q)\delta y+f_q(p^0\delta x+q^0\delta y)\}\,dx\\ &-\{(f-pf_p)\delta x-qf_p\delta y+f_p(p^0\delta x+q^0\delta y)\}\,dy\\ &-\frac{f(x,y,z,p^0,q^0)}{1+p^0p^0+q^0q^0} \begin{vmatrix} \delta x&\delta y&\delta z\\ -p^0&-q_0\text{\Sic{K-71}}&1\\ dx&dy&dz \end{vmatrix}. \end{aligned}\]
Die letzte Determinante vereinfacht sich, wenn man die ersten beiden Verticalreihen mit \(-p^0,-q^0\) multiplicirt zur dritten addirt, da die Gleichungen
\[\delta z=p^0\delta x+q^0\delta y,\qquad dz=p^0\,dx+q^0\,dy \tag{52}\]
bestehen; der Werth der Determinante ist einfach
\[(dx\,\delta y-dy\,\delta x)(1+p^0p^0+q^0q^0),\]
und das ganze letzte Glied ist demnach
\[-f(x,y,z,p^0,q^0)(dx\,\delta y-dy\,\delta x).\]
Berücksichtigt man noch die aus der zweiten Gleichung (52) folgende Relation
\[(p-p^0)\,dx+(q-q^0)\,dy=0,\]
so ergiebt sich
\[\mathscr{E}\,dt=\{-f(x,y,z,p^0,q^0)+f(x,y,z,p,q) +(p^0-p)f_p+(q^0-q)f_q\}(dx\,\delta y-dy\,\delta x).\]
Kann man daher eine Taylor'sche Entwickelung von der Form
\[\begin{aligned} f(x,y,z,p^0,q^0)={}&f(x,y,z,p,q)+(p^0-p)f_p+(q^0-q)f_q\\ &+\frac12[\bar f_{pp}(p^0-p)^2 +2\bar f_{pq}(p^0-p)(q^0-q)+\bar f_{qq}(q^0-q)^2] \end{aligned}\]
machen, in welcher durch Ueberstreichen angedeutet ist, dass für \(p,q\) gewisse Werthe \(p_m,q_m\) zu setzen sind, von denen der erste zwischen \(p\) und \(p^0\), der zweite zwischen \(q\) und \(q^0\) liegt, so folgt aus der Ungleichung (51), dass das Vorzeichen von \(-\mathscr{E}\) mit dem der Form
\[\bar f_{pp}h^2+2\bar f_{pq}hk+\bar f_{qq}k^2\]
übereinstimmt. Nach § 66 sind aber wegen der Relation (50), in welcher \(x\) und \(y\) für \(r\) und \(s\) genommen werden können, die Formen
\NFolio{K}{306}\[\psi=\Phi_{11}h^2+2\Phi_{12}hk+\Phi_{22}k^2,\qquad f_{pp}h^2+2f_{pq}hk+f_{qq}k^2\]
immer gleichzeitig definit und von demselben Vorzeichen. Ist die Form \(\psi\) speciell für alle Flächenelemente definit und von festem Vorzeichen, wie dies z. B. nach § 66 bei der Aufgabe XIV eintritt, so hat \(\mathscr{E}\) ebenfalls ein absolut festes Vorzeichen, und zwar das der Form \(-\psi\). Ist ferner die Form \(\psi\) nur definit in allen Elementen des untersuchten Extremalenstückes \(\mathfrak{S}\), und weicht die Richtung \(n^0\) von \(n\) hinreichend wenig ab, so sind die Differenzen \(p^0-p\) und \(q^0-q\) beliebig klein, ebenso die Grössen \(p_m-p\), \(q_m-q\), so dass auch für die durch die Richtungscosinus
\[-\frac{p_m}{\sqrt{1+p_m^2+q_m^2}},\qquad -\frac{q_m}{\sqrt{1+p_m^2+q_m^2}},\qquad \frac{1}{\sqrt{1+p_m^2+q_m^2}}\]
definirte Richtung und das auf ihr senkrechte Flächenelement die Form \(\psi\) dasselbe Vorzeichen hat, wie für ein Element der Fläche \(\mathfrak{S}\) selbst. In diesem Falle erhält \(\mathscr{E}\) ein festes Vorzeichen, wenn jede Tangentialebene der Fläche \(\mathfrak{T}\) von einer solchen der Fläche \(\mathfrak{S}\) hinreichend wenig abweicht. Hierin liegt das Analogon der den Fällen a) und b) des § 16 entsprechenden Beziehungen zwischen der Weierstrass'schen und der Legendre'schen Vorzeichenbedingung.

\setcounter{footnote}{0}\PaperStart{10}{Literatur, Berichtigungen}
\NFolio{K}{307}\HEAD{Literaturverzeichniss.}\HEAD{Zum ersten und zweiten Abschnitt.}

Als klassische Literatur führen wir an:

\Lit{Euler,} Methodus inveniendi lineas curvas maximi minimive proprietate gaudentes (1744). Uebersetzung eines Theils in Nr. 46 von Ostwald's Klassikern der exacten Wissenschaften.

\Lit{Lagrange,} Essai d'une nouvelle méthode pour déterminer les maxima et les minima des fonctions intégrales indefinies\Sic{K-72}, Oeuvres, Bd. 1. Ostwald's Klassiker, Nr. 47.

\Lit{Euler,} Elementa calculi variationum. Analytica explicatio methodi maximorum et minimorum. Novi Commentarii academiae Petropolitanae, Bd. 10.

\Lit{Lagrange,} Sur la méthode des variations, Oeuvres, Bd. 2. Ostwald's Klassiker, Nr. 47.

\Lit{Euler,} Institutiones calculi integralis, Bd. 3. Appendix de calculo variationum (1793).

\Lit{Lagrange,} Leçons sur le calcul des fonctions, leçon 22. Oeuvres, Bd. 10.

\Lit{Lagrange,} Théorie des fonctions analytiques, Theil 2, Cap. 12. Oeuvres, Bd. 9.

\HEAD{Zum dritten Abschnitt.}

\SmallHead{§ 17.}

\Lit{Scheeffer,} Ueber die Bedeutung der Begriffe Maximum und Minimum in der Variationsrechnung. Math. Annalen, Bd. 26.

\Lit{Dini,} Fondamenti per la teorica delle funzioni di variabili reali (1878), §§ 31, 79.

\Lit{Legendre,} Mémoire sur la distinction des maxima et minima dans le calcul des variations, Mémoires de l'académie des sciences (Paris), Jahrg. 1786. Ostwald's Klassiker, Nr. 47.

\SmallHead{§ 19.}

\Lit{Jacobi,} Vorlesungen über Dynamik, Vorl. 19.

\Lit{Clebsch,} Ueber diejenigen Probleme der Variationsrechnung, welche nur eine unabhängige Variable enthalten. Crelle's Journal, Bd. 55.

\NFolio{K}{308}\Lit{Darboux,} Leçons sur la théorie générale des surfaces, Bd. 2, Buch 5, Cap. 5, 6.

\SmallHead{§§ 20, 21.}

\Lit{Zermelo,} Untersuchungen zur Variationsrechnung. Berlin 1894.

\SmallHead{§ 25.}

\Lit{Jacobi,} Zur Theorie der Variationsrechnung und der Differentialgleichungen, Werke, Bd. 4.

\SmallHead{§ 28.}

\Lit{Erdmann,} Untersuchung der zweiten Variation einfacher Integrale, Schlömilch's Zeitschr., Bd. 23. Die entsprechende Untersuchung von Weierstrass findet sich, angewandt auf Doppelintegrale bei Kobb, Acta math., Bd. 16, S. 111.

\Lit{Scheeffer,} Die Maxima und Minima der einfachen Integrale zwischen festen Grenzen. Math. Annalen, Bd. 25.

Zur Theorie der zweiten Variation vergleiche man:

\Lit{Hesse,} Ueber die Kriterien des Maximums und Minimums der einfachen Integrale. Crelle's Journal, Bd. 54, Werke.

\Lit{Clebsch,} Ueber die Reduction der zweiten Variation auf ihre einfachste Form. Crelle's Journal, Bd. 55.

\Lit{Mayer,} Beiträge zur Theorie der Maxima und Minima der einfachen Integrale. Leipzig 1866.

\Lit{Mayer,} Ueber die Kriterien des Maximums und Minimums der einfachen Integrale. Crelle's Journal, Bd. 69.

\Lit{Kneser,} Ableitung hinreichender Bedingungen des Maximums oder Minimums einfacher Integrale aus der Theorie der zweiten Variation. Math. Annalen, Bd. 51.

\SmallHead{§ 31.}

Die Weierstrass'sche Determinante ist zu entnehmen aus ihrer Verallgemeinerung bei Zermelo, Untersuchungen, S. 84.

\HEAD{Zum vierten Abschnitt.}

\SmallHead{§ 34.}

Die Formel für die geodätische Krümmung findet sich bei

\Lit{Darboux,} Leçons, Bd. 3, Nr. 648. Bianchi, Vorlesungen über Differentialgeometrie, § 76.

\SmallHead{§ 36.}

\Lit{Mayer,} Die Kriterien des Maximums und Minimums der einfachen Integrale in den isoperimetrischen Problemen. Math. Annalen, Bd. 13.

Ueber die Untersuchungen von Weierstrass siehe

\Lit{Howe,} Die Rotationsflächen, welche bei vorgeschriebener Flächengrösse ein möglichst grosses oder kleines Volumen enthalten. Berlin 1887.

\Lit{Hormann,} Untersuchung über die Grenzen, zwischen welchen Unduloide und Nodoide, die von zwei festen Parallelkreisflächen begrenzt sind, \NFolio{K}{309}bei gegebenem Volumen ein Minimum der Oberfläche besitzen. Göttingen 1887.

\Lit{Venske,} Behandlung einiger Aufgaben der Variationsrechnung, welche sich auf Raumcurven constanter erster Krümmung beziehen. Göttingen 1891.

\Lit{Schwarz,} Beweis des Satzes, dass die Kugel kleinere Oberfläche besitzt, als jeder andere Körper gleichen Volumens. Ges. Abhandlungen, Bd. 2.

\SmallHead{§ 39.}

\Lit{Lundström,} Distinction des maxima et des minima dans un problème isopérimétrique. Nova acta soc. scient. Upsaliensis, Ser. 3, Bd. 7 (1869).

\Lit{Erdmann,} Untersuchung der höheren Variationen einfacher Integrale. Schlömilch's Zeitschrift, Bd. 22.

\Lit{Mayer,} Zur Aufstellung der Kriterien des Maximums und Minimums der einfachen Integrale bei variablen Grenzwerthen. Ber. d. Sächs. Ges. d. Wiss. (phys.-math.), Bd. 36 (1884).

\Lit{Mayer,} Die Kriterien des Minimums einfacher Integrale bei variablen Grenzwerthen. Ber. d. Sächs. Ges. d. Wiss. (phys.-math.), Bd. 48 (1896).

\SmallHead{§ 42.}

Ueber die Beziehung zwischen der Mayer'schen und Weierstrass'schen Determinante siehe

\Lit{Howe,} Die Rotationsflächen, V, S. 17.

\HEAD{Zum fünften Abschnitt.}

\SmallHead{§ 43.}

\Lit{Erdmann,} Ueber unstetige Lösungen in der Variationsrechnung. Crelle's Journal, Bd. 82.

\Lit{Weierstrass'} zu diesem und den folgenden Paragraphen gehörige Untersuchungen auf Doppelintegrale angewandt bei Kobb, Acta math., Bd. 17.

\Lit{Todhunter,} Researches in the calculus of variations (1871).

\SmallHead{§ 45.}

\Lit{Mayer,} Math. Annalen, Bd. 13.

\SmallHead{§ 47.}

\Lit{Steiner,} Ueber einige allgemeine Eigenschaften der Curven von doppelter Krümmung. Werke, Bd. 2.

\Lit{Minding,} Ueber die Curven kürzesten Umrings auf Umdrehungsflächen. Bulletin de l'académie (St. Pétersbourg), Bd. 21. Einige isoperimetrische Aufgaben, ebenda Bd. 24. Zur Theorie der Curven kürzesten Umrings auf krummen Flächen, ebenda Bd. 25.

\HEAD{Zum sechsten Abschnitt.}

\SmallHead{§ 48.}

\Lit{Zermelo,} Untersuchungen.

\SmallHead{§ 50.}

\Lit{Euler,} Methodus inveniendi, § 66.

\NFolio{K}{310}\Lit{Helmholtz,} Ueber die physikalische Bedeutung des Princips der kleinsten Wirkung. Wiss. Abhandlungen, Bd. 3.

\Lit{Königsberger,} Ueber die Principien der Mechanik. Crelle's Journal, Bd. 118, 119.

\SmallHead{§ 51.}

\Lit{Euler,} Methodus inveniendi, § 50.

\HEAD{Zum siebenten Abschnitt.}

\SmallHead{§ 56.}

\Lit{Picard,} Traité d'analyse, Bd. 2, Cap. 11, II; Bd. 3, Cap. 5, I, Cap. 8, 1\Sic{K-73}.

\Lit{Schwarz,} Ueber ein vollständiges System von einander unabhängiger Voraussetzungen zum Beweise des Satzes
\[\frac{\partial}{\partial y}\left(\frac{\partial f(x,y)}{\partial x}\right) =\frac{\partial}{\partial x}\left(\frac{\partial f(x,y)}{\partial y)}\text{\Sic{K-74}}\right).\]
Ges. Abhandlungen, Bd. 2.

\SmallHead{§ 57.}

\Lit{Mayer,} Begründung der Lagrange'schen Multiplicatorenmethode in der Variationsrechnung. Math. Annalen, Bd. 26.

\Lit{Mayer,} Die Lagrange'sche Multiplicatorenmethode und das allgemeinste Problem der Variationsrechnung bei einer unabhängigen Variablen. Ber. d. Sächs. Ges. d. Wiss. (phys.-math.), Bd. 47 (1895).

\Lit{Turksma,} Begründung der Lagrange'schen Multiplicatorenmethode in der Variationsrechnung durch Vergleich derselben mit einer neuen Methode, welche zu den nämlichen Lösungen führt. Math. Annalen, Bd. 47.

\SmallHead{§ 58.}

\Lit{Helmholtz,} Zur Geschichte des Princips der kleinsten Wirkung. Wiss. Abhandlungen, Bd. 3.

\Lit{Routh,} Elementary rigid dynamics, § 431. Diese Stelle scheint Hertz bei seiner Erörterung der rollenden Kugel im Verhältniss zum Hamilton'schen Princip entgangen zu sein.

\Lit{Hölder,} Ueber die Principien von Hamilton und Maupertuis. Göttinger Nachrichten (phys.-math.) 1896.

\Lit{Mayer,} Die beiden allgemeinen Sätze der Variationsrechnung, welche den beiden Formen des Princips der kleinsten Action in der Dynamik entsprechen. Ber. d. Sächs. Ges. d. Wiss., Bd. 38 (1886).

Ueber die Brachistochrone im widerstehenden Mittel siehe

\Lit{Lagrange,} Calcul des fonctions, leçon 22.

\Lit{Haton de la Goupillière,} Recherche de la brachistochrone d'un corps pesant, eu égard des résistances passives. Mémoires prés. p. div. savants (Paris), Bd. 27 (1883).

\SmallHead{§ 61.}

\Lit{Mayer,} Ueber das allgemeinste Problem der Variationsrechnung bei einer einzigen unabhängigen Variabeln. Ber. d. Sächs. Ges. d. Wiss. Bd. 30 (1878).

\NFolio{K}{311}\HEAD{Zum achten Abschnitt.}

\SmallHead{§§ 62, 66, 69.}

\Lit{Kobb,} Sur les maxima et les minima des intégrales doubles. Acta math., Bd. 16, 17.

\SmallHead{§§ 63, 64, 65.}

\Lit{Poisson,} Mémoire sur le calcul des variations. Mémoires de l'académie des sciences (Paris), Bd. 12.

\Lit{Gauss,} Principia generalia theoriae figurae fluidorum in statu aequilibrii. Werke, Bd. 5.

\SmallHead{§ 67.}

Ueber besondere Variablen auf Minimalflächen siehe

\Lit{Schwarz,} Miscellen aus dem Gebiete der Minimalflächen. Ges. Abhandlungen, Bd. 1.

\SmallHead{§ 68.}

\Lit{Schwarz,} Ueber ein die Flächen kleinsten Flächeninhalts betreffendes Problem der Variationsrechnung. Ges. Abhandlungen, Bd. 1.

\Lit{Picard,} Traité d'analyse, Bd. 2, Cap. 1, III.

\Lit{Brunacci,} Memoria sopra i criterj dei massimi dai minimi delle formole integrali doppie. Memorie dell' istituto nazionale italiano, classe fisica e matematica, Bd. 2, Abth. 2 (1810).

\Lit{Delaunay,} Mémoire sur le calcul des variations. Journal de l'école polytechnique, Bd. 17, Cah. 29.

\NFolio{K}{312}\HEAD{Berichtigungen.}

\begin{tabular}{@{}r@{ }l@{ }r@{ }l@{ }l@{}} Seite & 5, & Zeile & 9 v. o. & lies § 1 für § 2.\\ \glqq{} & 13, & \glqq{} & 14 v. o. & lies \(y'-y'_0\) für \(y-y'_0\).\\ \glqq{} & 13, & \glqq{} & 6 v. u. & lies \(\Delta p\) für \(\delta p\).\\ \glqq{} & 18, & \glqq{} & 9 und 14 v. o.& lies \(dt\) für \(dx\).\\ \glqq{} & 65, & \glqq{} & 1 v. o. & lies \(\dfrac{x}{\pi}\) für 0.\\ \glqq{} & 65, & \glqq{} & 5 v. o. & lies \glqq{}Werthe, die grösser als \(\dfrac{x}{\pi}\) sind\grqq{}, für\\ & & & & \glqq{}Werthe\grqq{}.\\ \glqq{} & 102, & \glqq{} & 14 v. u. & lies \(\delta_1\), für \(\delta_1\).\\ \glqq{} & 105, & \glqq{} & 12 und 14 v. o.& lies \(w^2\) für \(\omega^2\).\\ \glqq{} & 169, & \glqq{} & 6 v. o. & lies \(\dfrac{\partial\lambda}{\partial b}\) für den zweiten Bruch \(\dfrac{\partial\lambda}{\partial a}\).\\ \end{tabular}

\NFolio{K}{313}\HEAD{Nachtrag zum Verzeichniss der Berichtigungen Seite 312.}

\begin{tabular}{@{}r@{ }l@{ }r@{ }l@{ }l@{}} Seite & 258, & Zeile & 1 v. u. & lies (65) für (59).\\ \glqq{} & \glqq{} & \glqq{} & 11 \glqq{} & lies \(f\) für \(F\).\\ \glqq{} & \glqq{} & \glqq{} & 15 \glqq{} & lies \glqq{}komme\grqq{} für \glqq{}kommen\grqq{}.\\ \glqq{} & \glqq{} & \glqq{} & 18 \glqq{} & lies (64) für (58).\\ \end{tabular}

\clearpage\endgroup
\begingroup\renewcommand{\Here}{en}\renewcommand{\Other}{de}\csname L@en@words\endcsname\renewcommand{\HereName}{English}\renewcommand{\OtherName}{German}
\bookmark[dest=Kneser-1900-en-1,level=0]{English AI translation}
\setcounter{footnote}{0}\selectlanguage{english}
\setcounter{footnote}{0}\PaperStart{1}{Preface and contents}

\NFolio{K}{III}\TitleOfPrint{Textbook of the Calculus of Variations}{by Adolf Kneser}{Professor of Applied Mathematics at the University in Dorpat}{With 24 figures printed in the text}{Braunschweig}{Printed and published by Friedrich Vieweg und Sohn}{1900}

\NFolio{K}{IV}{\centering\small All rights, in particular that of translation into foreign languages, are reserved.\par}

\NFolio{K}{V}\HEAD{P R E F A C E.}

For more than 30 years no book on the calculus of variations has appeared in Germany or France; of the accounts published elsewhere in the scientific world, probably none could replace or surpass the valuable and still instructive work of Moigno and Lindelöf. It therefore seems timely to attempt an account of the calculus of variations that draws on the new insights gained in the last 30 years and gives the proofs with the rigor that, chiefly under the influence of Weierstrass, ever wider circles of mathematicians have come to regard as necessary.

I was led to take up the calculus of variations in earnest chiefly because the customary division of lectures at the University of Dorpat fairly often gave me occasion to lecture on the calculus of variations and to use in practical exercises the problems within reach of this discipline, which are so stimulating for students. Once I had become familiar in this way with the difficulties of teaching the subject and with the difficulties of the subject itself, I gladly undertook to prepare for the Encyklopädie der Mathematischen Wissenschaften a survey of the development of the calculus of variations, which led me to study its interesting history and literature in depth. Finally, a \NFolio{K}{VI}proposal from the firm of Friedr. Vieweg u. Sohn, originally aimed in a different direction, gave rise to the plan for the work I now present to the mathematical world.

A special word is needed about how my work relates to the investigations of Weierstrass, who in the calculus of variations, as in other fields, not only acted as a critic but broke new ground with positive, creative work. As is well known, his investigations are not available in a systematic account; my richest sources were Zermelo's dissertation (Berlin 1894) and a paper by Kobb (Acta mathematica, vols. 16 and 17). These works are primarily devoted to their authors' own investigations, but they also contain, in modified and generalized form, all of Weierstrass's essential ideas on our subject. I made it a rule to take nothing from the widely circulated lecture notes prepared by the mathematical society at the University of Berlin that had not already been made generally available in print. This restriction, however, had no serious drawbacks; the wealth of material in the works just mentioned and in a few other dissertations allowed me to draw on Weierstrass's ideas as fully as possible. I could not, to be sure, make any attempt to retain the great investigator's original manner of presentation, since that seemed inappropriate given the connection with the parts of the calculus of variations he did not treat.

In choosing the material I thought I might count on the readers' approval if I avoided empty generalities and worked out in detail in each Section a number of particular problems that, with the possible exception of the problem of the brachistochrone, venerable for its history, have a geometric or mechanical significance of their own and were not simply made up to show the fruitfulness of the method. I thought I could dispense with detailed historical information and with a discussion of questions of priority, since \NFolio{K}{VII}the surveys by Todhunter (History of the calculus of variations, 1861) and Pascal (Variationsrechnung, 1899), as well as the section of the Encyklopädie I have mentioned, which will appear shortly, make it easy to find out where the most important theorems come from. In the list of the literature I have therefore included only those works that seemed to me best suited to give the reader substantive information beyond the scope of my account.

I am glad to say that in completing this work I had the help of two of my former students. Mr. Heinrich Karstens helped me with great dedication and understanding in correcting all the proof sheets; with Mr. Erhard Schmidt I went through part of the manuscript in the final revision. Both gentlemen gave me valuable help by suggesting changes in presentation and substance, and I offer them my heartfelt thanks.

December 1899.

\NFolio{K}{IX}\AtKey{en-toc}\TocH{First Section.}{Concept and basic rules of the calculus of variations.}

\hfill Page\par
\TocE{1}{Difference between differential and variation; stipulations concerning the notation}{1}
\TocE{2}{Representation of plane curves by means of a parameter. Special kind of variation; variation of the simplest expressions formed with differentials and integrals. Example}{3}
\TocE{3}{Integrals that are independent of the choice of the parameter. Vectorial conception of the element of arc. Various kinds of homogeneity. Different behavior of the integrals under reversal of the direction of integration. Notations}{6}
\TocE{4}{The variation of the integral \(J=\int F(x,y,x',y')dt\) transformed by integration by parts. Examples: the length and area integrals}{10}
\TocE{5}{The integral \(J\) in the form \(\int f\left(x,y,{\dfrac{dy}{dx}}\right)dx\); properties of the function \(f\) derived from those of the function \(F\). New form of \(\delta J\). Truncated variations. Application to the examples of § 4}{12}
\TocE{6}{Integrals containing several unknown functions. Examples: the integrand dependent on a parameter; arc length of a space curve}{17}

\TocH{Second Section.}{The simplest extremum problem accessible to the calculus of variations.}

\TocE{7}{Connection between the extremum and the variation. Function-theoretic lemma on the form of a power series of fixed sign}{20}
\TocE{8}{The equation \(\delta J=0\) as a necessary condition for the extremum of the integral \(J\) under a special variation. Concept \NFolio{K}{X}and differential equations of the extremals. First integrals and reduction to quadratures in special cases}{22}
\TocE{9}{Examples. Problems I to V}{25}
\TocE{10}{The extremum with variable end points constrained by equations of condition. Concept of the transversal position}{30}
\TocE{11}{Examples. Problems I, II, VI, VII}{33}
\TocE{12}{The integrand dependent on the limits of integration. Problem VIII}{35}
\TocE{13}{Extension of the preceding investigations to the case in which several unknowns, subject to finite equations of condition, occur in the integrand. Method of multipliers. Problem VII}{39}

\TocH{Third Section.}{Sufficient conditions for the extremum in the simplest problem.}

\TocE{14}{Simply infinite family of arcs of extremals that simply covers a piece of the plane. Concept of the field. Differential of the integral \(J\) formed along an arc of the family}{43}
\TocE{15}{Generalization of Gauss's theorem on the orthogonal trajectories of a simply infinite family of geodesics}{46}
\TocE{16}{Introduction of new coordinates that are constant on the extremals of the field and on the curves cut transversally by them. Definition and transformation of the expression \(F_1\). Form of the integrand that makes the extremum property evident}{49}
\TocE{17}{Strong and weak extremum. Singularities admitted for the compared curves. Sufficient conditions for the extremum when both end points are fixed or one of them lies on a given curve. Jacobi's and Legendre's conditions}{54}
\TocE{18}{Examples. Problem I, with fixed and variable limits; Problems III, VI, VII}{60}
\TocE{19}{Generalized Jacobi-Hamilton method. Each integral of a certain partial differential equation defines a simply infinite family of extremals and conversely; a complete solution defines all extremals. Example}{69}
\TocE{20}{Method of Weierstrass. Whether the extremum occurs, with fixed end points and with one variable end point, depends on the behavior of the expression \(\mathscr{E}\)}{74}
\TocE{21}{Investigation and geometric interpretation of the expression \(\mathscr{E}\); connection of its sign with that of the quantity \(F_1\). Ordinary and extraordinary vanishing}{77}

\NFolio{K}{XI}\TocE{22}{Ordinary vanishing of the quantity \(\mathscr{E}\) along a curve. Replacement of Legendre's condition of the extremum by Weierstrass's condition}{80}
\TocE{23}{Problems I, II, IV}{82}
\TocE{24}{Conjugate points, extremal focal points. Normal variation. The normal distance of neighboring extremals of the field as a solution of a linear differential equation}{89}
\TocE{25}{Envelope of the extremals of the field near the conjugate and focal points. Cessation of the extremum at these points. Exceptional case}{93}
\TocE{26}{Examples. Problem VI. Infinitesimal transformation in the field}{97}
\TocE{27}{A system of regular solutions of a simultaneous system of ordinary differential equations can be surrounded by similar systems of solutions}{100}
\TocE{28}{Second proof of the cessation of the extremum. Transformation of the second variation under a normal variation}{103}
\TocE{29}{Application of § 27 to the equations of the extremals. A regular piece of an extremal surrounded by other, similar pieces}{107}
\TocE{30}{Construction of a field whose extremals cut a given curve transversally}{109}
\TocE{31}{Jacobi's condition in the forms of Weierstrass and Hesse}{112}

\TocH{Fourth Section.}{The simplest relative extremum.}

\TocE{32}{Isoperimetric problems. Necessary conditions for the extremum of the integral \(J\) with fixed end points and given value of the integral \(K\). Concept of the extremals}{117}
\TocE{33}{Necessary conditions for the extremum with variable limits. Concept of the transversal position}{121}
\TocE{34}{Problems IX, X}{123}
\TocE{35}{Doubly infinite family of arcs of extremals; differential formulas for the integrals \(J\), \(K\) formed along them}{127}
\TocE{36}{Concept of the field. Weierstrass construction. How the expression \(\mathscr{E}\) shows that the extremum occurs. Vanishing of \(\mathscr{E}\) along a curve. Sufficient conditions for the extremum. Mayer's reciprocity law}{130}
\TocE{37}{Problem IX with fixed end points; proof of the extremum}{136}
\TocE{38}{Condition for the possibility of the Weierstrass construction. Problem XI}{140}
\TocE{39}{Sufficient conditions for the extremum when one end point is movable on a curve. Problems IX, XI}{144}

\NFolio{K}{XII}\TocE{40}{Conjugate points, extremal focal points. Near these the extremals of the field have an envelope of a special character. Cessation of the relative extremum. Problem IX}{155}
\TocE{41}{Existence of a field whose extremals cut a given curve transversally}{161}
\TocE{42}{Jacobi's condition for the relative extremum in the forms of Mayer and Weierstrass}{166}

\TocH{Fifth Section.}{Discontinuous solutions.}

\TocE{43}{Necessary condition for a curve with a corner to furnish an absolute extremum of \(J\). Examples. Problem VII}{171}
\TocE{44}{The required curve is confined to a bounded region and contains parts of the barrier. Conditions concerning the end points of these parts and concerning their interior. Problems I, II}{175}
\TocE{45}{The relative extremum for a curve made up of parts of different kinds. Theorem on the conservation of the isoperimetric constant. Problem IX}{180}
\TocE{46}{Extension of the results of § 43 to the relative extremum. Problem IX}{184}
\TocE{47}{Extension of the theorems of § 44 to the relative extremum. Problems IX, X. Steiner's theorems}{188}

\TocH{Sixth Section.}{The extremum of integrals that contain higher derivatives of the unknowns.}

\TocE{48}{Conditions under which the integral \(J=\int F(x,x',x'',\ldots,y,y',y'',\ldots)\,dt\), taken along any curve, retains its value when a new parameter is introduced for \(t\)}{193}
\TocE{49}{Formation of \(\delta J\). Necessary conditions for the extremum of the integral \(J\). Extremals. Variable limits}{197}
\TocE{50}{Cases in which the equations of the extremals admit immediate integration. Example from dynamics. Problem XII}{201}
\TocE{51}{Cases in which the order of the differential equations of the extremals is reduced. Sufficient and necessary conditions of integrability}{205}
\TocE{52}{The arc length \(s\) as independent variable. Elements of arc characterized by the derivatives of curvature with respect to \(s\), osculating invariants. Special form of the differential equations of the extremals. \NFolio{K}{XIII}\(n\)-fold infinite family of extremals that at a fixed point have contact of order \((n-1)\)}{208}
\TocE{53}{Differential formulas for the integral \(J\) formed along an arc of the defined family. Field. Whether the extremum occurs depends on the behavior of the generalized expression \(\mathscr{E}\)}{212}
\TocE{54}{\(\mathscr{E}\) vanishes everywhere along a curve only when that curve is an extremal of the field. Sufficient conditions for the extremum. Existence of the field. Problem XII}{216}
\TocE{55}{Relative extremum. Necessary conditions; method of the multiplier. The expression \(\mathscr{E}\); its vanishing along a curve. Concept of the field. Sufficient conditions for the extremum. Problem XIII}{220}

\TocH{Seventh Section.}{The most general problems of the calculus of variations with a single independent variable.}

\TocE{56}{Formulation of the problem. A system of quantities characterized by differential equations can always be varied so that the increments of all quantities are power series in arbitrary constants. Definition of the symbol \(\delta\); its operational rules}{227}
\TocE{57}{Necessary conditions for the extremum of a quantity defined by differential equations. Method of multipliers}{235}
\TocE{58}{Examples. Most general isoperimetric problems. The principle of least action according to Lagrange and Helmholtz. The rolling ball. Brachistochrone with resistance. Function of several integrals}{243}
\TocE{59}{Concept and properties of the field in the problem of § 56}{250}
\TocE{60}{Sufficient conditions for the extremum; the quantity \(\mathscr{E}\); Legendre's and Weierstrass's conditions}{254}
\TocE{61}{Dependence of the most general systems of quantities satisfying the conditions of the extremum on the constants of integration; existence of the field. Example}{259}

\TocH{Eighth Section.}{The extremum of double integrals.}

\TocE{62}{Representation of a surface by parameters. Conditions for a double integral formed over the surface to be independent of the choice of the parameters}{263}
\TocE{63}{Variation of a double integral; its transformation by integration by parts}{266}

\NFolio{K}{XIV}\TocE{64}{Necessary conditions for the absolute and relative extremum when the boundary line is given. Problems XIV, XV}{270}
\TocE{65}{The boundary line is not given, but is only subject to conditions. Multiplier method. Example from Fourier's theory of heat. Problems XIV, XV}{276}
\TocE{66}{Definition and properties of three quantities \(\Phi_{11}\), \(\Phi_{12}\), \(\Phi_{22}\), by which certain second derivatives of the integrand can be expressed. The form \(\psi=\Phi_{11}h^2+2\Phi_{12}hk+\Phi_{22}k^2\) when new parameters are introduced}{281}
\TocE{67}{Second variation. Its transformation for a normal variation. Cessation of the extremum in connection with a partial differential equation \(\Omega=0\). Problem XIV}{284}
\TocE{68}{Transformation of the second variation that makes its sign evident. Sufficient conditions for a special extremum. Connection between the solutions of the equation \(\Omega=0\) and the existence of a field}{292}
\TocE{69}{The quantity \(\mathscr{E}\); its sign agrees with that of the form \(\psi\)}{300}

\NFolio{K}{XV}\HEAD{List of the problems treated in detail.}

\TaskEntry{I.}{Shortest line in the plane §§ 9, 11, 18, 23, 44.}
\TaskEntry{II.}{Smallest surface of revolution §§ 9, 11, 23, 44.}
\TaskEntry{III.}{Isoperimetric problem; only one end point of the required line given §§ 9, 18.}
\TaskEntry{IV.}{Largest solid of revolution with given surface area §§ 9, 23.}
\TaskEntry{V.}{Solid of revolution of greatest attractive force for given mass § 9.}
\TaskEntry{VI.}{Surface of least resistance §§ 11, 18, 26.}
\TaskEntry{VII.}{Geodesic on an arbitrary surface §§ 11, 13, 18, 43.}
\TaskEntry{VIII.}{Brachistochrone without and with resistance §§ 12, 58.}
\TaskEntry{IX.}{Isoperimetric problem; both end points of the required curve given §§ 34, 37, 39, 40, 45, 46, 47.}
\TaskEntry{X.}{Curve of shortest perimeter for given area on an arbitrary surface §§ 34, 47.}
\TaskEntry{XI.}{Equilibrium shape of a heavy string §§ 38, 39.}
\TaskEntry{XII.}{The curve that, together with its evolute and the normals at its end points, encloses as small an area as possible §§ 50, 54.}
\TaskEntry{XIII.}{Equilibrium shape of an elastic spring § 55.}
\TaskEntry{XIV.}{Surface of least area with given boundary §§ 64, 65, 66, 67, 69.}
\TaskEntry{XV.}{Shape of the drop §§ 64, 65.}

\TaskEntry{}{The general principles of mechanics together with special applications §§ 19, 26, 43, 50, 58.}

\setcounter{footnote}{0}\PaperStart{2}{Concept and basic rules of the calculus of variations}
\NFolio{K}{1}\PartTitle{First Section.}{Concept and basic rules of the calculus of variations}

\Sect{1}

In differential calculus we take the dependent variables as determined as soon as the values of certain arguments are given; the differential is the increment the function undergoes when the arguments are changed slightly. The calculus of variations, by contrast, deals with quantities that depend on functional relations that can vary; the increment brought about by a small change in these relations is called a \Example{67}variation and is denoted by \(\delta u\) when \(u\) is the quantity in question.

If, for example, \(y=\varphi(x)\) is the equation of a given curve, then the quantity
\[dy=\varphi(x+dx)-\varphi(x),\]
with \(dx\) small, is the differential of \(y\). If, on the other hand, we let the curve vary and replace it by the curve
\[\eta=\varphi(x)+\psi(x),\]
which differs only slightly from it, then the difference
\[\eta-y=\delta y=\psi(x),\]
formed with \(x\) held fixed, is the variation of \(y\) caused by the change in the relation between the two variables. If we now form
\[J=\int_a^b \varphi(x)\,dx,\]
\NFolio{K}{2}then under the first interpretation of \(\varphi(x)\) this quantity depends only on \(a\) and \(b\), and its differential is
\[dJ=f(b)\,db-f(a)\,da\text{\Sic{K-2}}.\]
If, on the other hand, we let the functional relation denoted by \(\varphi\) vary, then \(J\) depends on the form of that relation over the whole interval from \(a\) to \(b\); if the function \(\varphi(x)\) is given the small increment \(\psi(x)\), then \(J\) increases by the variation
\[\delta J=\int_a^b \psi(x)\,dx=\int_a^b \delta y\,dx.\]

Let us adopt the following notation. We may denote points and sets of values of variables at our disposal by the numerals 0, 1, \ldots{}; if \(x,t,\ldots\) are any dependent or independent variables, let their values at points 0, 1, \ldots{} always be \(x_0,x_1,\ldots t_0,t_1,\ldots\). We then use a substitution sign, putting
\[x_0=\left.x\right|^{0},\quad x_1-x_0=\left.x\right|_{0}^{1},\]
and, if \(\Phi\) is a function of \(x\),
\[\Phi(x_1)-\Phi(x_0)=\left.\Phi(x)\right|_{x_0}^{x_1}=\left.\Phi(x)\right|_{0}^{1}.\]
The substitution sign applies to all preceding terms as far back as the nearest preceding substitution or equality sign, or, if no such sign precedes it, to the whole expression at the end of which it stands, so that, for example, we are to put
\[\begin{aligned} \left.\Phi(t)+\Psi(t)\right|^0&=\Phi(t_0)+\Psi(t_0),\\ \left.\Theta(t)\right|^1+\left.\Phi(t)+\Psi(t)\right|^0&=\Theta(t_1)+\Phi(t_0)+\Psi(t_0). \end{aligned}\]

Further, when \(k\) is a nonnegative integer, we denote by
\[[u,v,\ldots]_k\]
a \Example{52}power series in the arguments in brackets that contains only terms of degree at least \(k\) and converges for all values of the arguments whose absolute values do not exceed a certain positive quantity. If a function of the quantities \(u,v,\ldots\) can be written in the form
\[f(u,v,\ldots)=[u-a,v-b\ldots]_k,\]
that is, can be expanded in a Taylor series, we call it, as usual, \Example{55}regular at \((a,b,\ldots)\); we call a \NFolio{K}{3}curve regular in the neighborhood of a point if it defines one of the coordinates as a regular function of the other.

For partial derivatives we will often use the abbreviated notation
\[\frac{\partial f(u,v,\ldots)}{\partial u}=f_u,\]
in which particular values of the arguments can be given after the sign \(f_u\), for example:
\[\left(\frac{\partial f(u,v,\ldots)}{\partial u}\right)_{u=a,v=b,\ldots}=f_u(a,b,\ldots).\]

\Sect{2}

Let \(x,y\) be the rectangular coordinates of a point in the plane, and let \(\mathfrak{B}\) be an arc with end points 0 and 1. Along the arc let \(x\) and \(y\) be continuous functions of a variable \(t\), with continuous first derivatives. Derivatives with respect to this variable will always be denoted by primes; the quantities \(x'\) and \(y'\) are never both to vanish on the arc \(\mathfrak{B}\). In the notation we have adopted, the arguments \(t_0,t_1\) correspond to the end points; replacing \(t\) by \(-t\) if necessary, we can assume that
\[t_1>t_0,\]
so that the variable \(t\) increases steadily along the arc \(\mathfrak{B}\) in the direction from 0 to 1.

Further, let \(\delta x,\delta y\) be continuous functions of \(t\), with continuous first derivatives, on the interval from \(t_0\) to \(t_1\); as the variable runs through that interval, the point \((x+\delta x,y+\delta y)\) describes an arc \(\mathfrak{B}^0\) that also has the continuity properties required of the arc \(\mathfrak{B}\) and is to be taken as a variation of it. The values of \(t\) put the points of the two arcs in one-to-one correspondence. If \(u\) is any quantity formed for a point of the arc \(\mathfrak{B}\), let \(u+\Delta u\) be the quantity formed in the same way for the corresponding point, that is, the point with the same value of \(t\), on the arc \(\mathfrak{B}^0\). We use the same notation when \(u\) depends not on a single point but on the whole arc \(\mathfrak{B}\), for example when it is the length of the arc; in that case too \(u\) has the increment \(\Delta u\) when we replace \(\mathfrak{B}\) by \(\mathfrak{B}^0\). If we treat \(\delta x,\delta y\) and their first \NFolio{K}{4}derivatives as small quantities and neglect terms accordingly, then \(\Delta u\) reduces to \(\delta u\), which we shall call the variation of \(u\); of course, we have to show in each case that it has a definite value.

Obviously, since corresponding points give the same values of \(t\),
\[\Delta t=\delta t=0.\]
When we pass from \(\mathfrak{B}\) to \(\mathfrak{B}^0\), the quantities \(x',y'\) become
\[\frac{d(x+\delta x)}{dt},\quad \frac{d(y+\delta y)}{dt};\]
it follows that
\[\Delta x'=\delta x'=\frac{d\delta x}{dt},\quad \Delta y'=\delta y'=\frac{d\delta y}{dt}.\]
If we further put
\[p=\frac{y'}{x'},\quad q=\frac{x'}{y'},\]
taking each of these expressions only where its denominator does not vanish, then
\[\Delta p=\frac{y'+\delta y'}{x'+\delta x'}-\frac{y'}{x'} =\frac{x'\delta y'-y'\delta x'}{x'^2}\,\frac{1}{1+\dfrac{\delta x'}{x'}},\]
or, if we expand the last fraction in powers of \(\delta x'\),
\[\Delta p=\frac{x'\delta y'-y'\delta x'}{x'^2}\{1+[\delta x']_1\}.\]
If we now neglect the terms in which \(\delta x',\ \delta y'\) occur to degree at least two, \(\Delta p\) reduces to \(\delta p\), and we have
\[\delta p=\frac{x'\delta y'-y'\delta x'}{x'^2}=\frac{1}{x'}\frac{d\delta y}{dt}-\frac{p}{x'}\frac{d\delta x}{dt}.\]
At a point where \(x'\) does not vanish, \(t\) can be treated as a single-valued function of \(x\), and the latter quantity can be introduced as the independent variable; thus
\[\delta p=\frac{d\delta y}{dx}-p\frac{d\delta x}{dx} =\frac{dx\,d\delta y-dy\,d\delta x}{dx^2},\]
and similarly, where \(y'\) does not vanish,
\[\delta q=\frac{d\delta x}{dy}-q\frac{d\delta y}{dy}.\]

\NFolio{K}{5}More generally, let \(F(x,y,x',y')\) be a function that is regular in the neighborhood of every set of values \((x,y,x',y')\) defined by an element of the arc \(\mathfrak{B}\). This does not rule out a singularity at \(x'=y'=0\), since this set of values does not occur on the arc \(\mathfrak{B}\). Then by the definition of the sign \(\Delta\) we have
\[\begin{aligned} \Delta F(x,y,x',y') &=F(x+\delta x,y+\delta y,x'+\delta x',y'+\delta y')\\ &\quad{}-F(x,y,x',y'), \end{aligned}\]
or, since \(F\) is regular, in the notation of \S~2\Sic{K-3},
\[\Delta F(x,y,x',y') =F_x\delta x+F_y\delta y+F_{x'}\delta x'+F_{y'}\delta y' +[\delta x,\delta y,\delta x',\delta y']_2.\]
This expression reduces to the variation \(\delta F\) when we neglect the last term on the right, so that we have
\[\delta F=F_x\delta x+F_{x'}\delta x'+F_y\delta y+F_{y'}\delta y'.\]

Finally, put
\[J=\int_{t_0}^{t} F(x,y,x',y')\,dt,\]
where, as noted above, we may restrict ourselves to integrals for which \(t-t_0\) is positive. We then find at once that
\[\Delta J=\int_{t_0}^{t}\Delta F\,dt,\]
and, since \(\Delta F\) reduces to \(\delta F\) when we neglect the terms already specified several times,
\[\delta J=\int_{t_0}^{t}\delta F\,dt,\quad \Delta J=\delta J+\int_{t_0}^{t}[\delta x,\delta y,\delta x',\delta y']_2\,dt.\]

In calculating the expressions for \(\delta p,\delta F,\delta J\), we therefore have the following rule: we can operate with the sign \(\delta\) as we do with the sign of differentiation with respect to a parameter independent of \(t\); in particular, the sign \(\delta\) commutes with differentiation and integration with respect to \(t\).

The most important example of a variation of the kind we have been considering is the case in which the equations
\[\bar{x}=\xi(\tau,a,b,\ldots),\quad \bar{y}=\eta(\tau,a,b,\ldots) \tag{1}\]
define a family of curves to which the curve \(\mathfrak{B}\) belongs. Let the latter be represented by the particular equations \NFolio{K}{6}\[x=\xi(t,a_0,b_0,\ldots),\quad y=\eta(t,a_0,b_0,\ldots),\]
and suppose the functions \(\xi(t,a,b,\ldots),\eta(t,a,b,\ldots)\) are regular at \((t,a_0,b_0,\ldots)\) when \(t\) lies in the interval from \(t_0\) to \(t_1\). The curve represented by equations (1) can then serve as a variation of the arc \(\mathfrak{B}\) in the sense defined above, if \(\tau\) runs through an interval from \(\tau_2\) to \(\tau_3\) and the quantities
\[\tau_2-t_0=\delta t_0,\quad \tau_3-t_1=\delta t_1,\quad a-a_0=\delta a,\ldots\]
are sufficiently small in absolute value. Indeed, if we define \(\tau\) as a function of \(t\) by the equation
\[\left|\begin{array}{ccc} \tau-t & t & 1\\ \delta t_0 & t_0 & 1\\ \delta t_1 & t_1 & 1 \end{array}\right|=0,\]
then \(\tau\) runs through the interval from \(\tau_2\) to \(\tau_3\) as \(t\) takes all values between \(t_0\) and \(t_1\); this puts the arc \(\mathfrak{B}\) in one-to-one correspondence with the varied arc (1), or
\[\bar{x}=x+\delta x=\xi(\tau,a_0+\delta a,\ldots),\quad \bar{y}=y+\delta y=\eta(\tau,a_0+\delta a,\ldots).\]
Now, since \(\tau-t\) is linear in \(\delta t_0\) and \(\delta t_1\), with coefficients that are very simple regular functions of \(t\), we have
\[\delta x=\xi(\tau-t+t,a_0+\delta a,\ldots)-\xi(t,a_0,\ldots)=[\delta t_0,\delta t_1,\delta a,\ldots]_1,\]
and likewise
\[\delta y=[\delta t_0,\delta t_1,\delta a,\ldots]_1.\]
The coefficients of these power series are also regular functions of \(t\) between \(t_0\) and \(t_1\). The quantities \(\delta x,\delta y\) therefore have the required properties as soon as \(|\delta t_0|,|\delta t_1|,|\delta a|,\ldots\) are sufficiently small.

\Sect{3}

By far the most important integrals \(J\) are those determined solely by the curve \(\mathfrak{B}\) and the direction of integration along it, and not by the particular choice of the parameter \(t\). That is, if \(x\) and \(y\) can also be represented along the curve \(\mathfrak{B}\) as functions of a new parameter \(s\), with the directions of increasing \(s\) and \(t\) the same, these integrals give the equation \NFolio{K}{7}\[\int_{t_0}^{t}F(x,y,x'\,y')\text{\Sic{K-4}}\,dt =\int_{s_0}^{s}F\left(x,y,\frac{dx}{ds},\frac{dy}{ds}\right)\,ds\]
whenever the upper limits correspond to the same point of the arc \(\mathfrak{B}\). Differentiating this equation gives
\[F(x,y,x',y')\,dt =F\left(x,y,\frac{dx}{ds},\frac{dy}{ds}\right)\,ds =F\left(x,y,\frac{x'}{s'},\frac{y'}{s'}\right)s'\,dt,\]
where \(s'\) can take any positive value at each point of the curve \(\mathfrak{B}\). Thus, if \(\alpha\) is an arbitrary positive constant, we have the identity
\[F(x,y,\alpha x',\alpha y')=\alpha F(x,y,x',y'), \tag{2}\]
and on differentiating it with respect to \(x'\) and \(y'\) we have
\[\begin{aligned} F_{x'}(x,y,\alpha x',\alpha y')&=F_{x'}(x,y,x',y'),\\ F_{y'}(x,y,\alpha x',\alpha y')&=F_{y'}(x,y,x',y'). \end{aligned} \tag{3}\]
Equation (2) characterizes the functions that are \Example{31}homogeneous of degree one in \(x',y'\); if \(x'\) is nonzero, we can put
\[\alpha=\pm\frac{1}{x'}=\left|\frac{1}{x'}\right|\]
and find
\[F(x,y,x',y')=x'F\left(x,y,\pm1,\pm\frac{y'}{x'}\right)\text{\Sic{K-79}}=x'f(x,y,p).\]

Since \(dt\) is positive, the element of the integral \(J\) can be written
\[F(x,y,x',y')\,dt=F(x,y,dx,dy)=dx\,f(x,y,p).\]
In general it is not determined by the quantities \(x,y,p\), but only by one of the sets
\[x,y,dx,dy;\quad x,y,p,dx,\]
since \(dx=x'dt\) can be positive or negative. For in general we must distinguish two \Example{43}line elements that coincide but have opposite directions; the elements of the curve are treated, as it were, as infinitely small vectors. The value \(F(x,y,x',y')\), as equation (2) shows, is not yet determined by the line element itself, but it is, for example, if we impose the relation
\[x'^2+y'^2=1,\]
which a suitable choice of the parameter \(t\) can secure at any point. We can then put \NFolio{K}{8}\[x'=\cos\varphi,\quad y'=\sin\varphi;\]
if a ray turns from the \(+x\)-axis in the sense in which a rotation of 90\(^\circ\) brings it into the \(+y\)-axis, it has turned through the angle \(\varphi\) when it points in the same direction as the element in question. The quantity \(F(x,y,\cos\varphi,\sin\varphi)\) is therefore a continuous function of the position and direction of the element in question and is obviously regular in \(x,y,\varphi\) if \(F\) is regular at the set of values \((x,y,x',y')\) representing that element.

There are now two cases to distinguish among homogeneous functions: equations (2) and (3) either remain valid for negative values of \(\alpha\) as well, or they do not. The first case occurs, for example, if \(F\) is a rational function of the arguments \(x',y'\); then the same is true of \(f\) in the argument \(p\). The second case is illustrated by taking
\[F=\sqrt{x'^2+y'^2},\]
with the positive square root. Then \(F\) is single-valued everywhere over the reals, since the two values of the root appear only on analytic continuation through complex values; moreover, \(F\) is regular everywhere except at
\[x'=y'=0.\]
On the other hand,
\[f(x,y,p)=\frac{F(x,y,x',y')}{x'}=\sqrt{1+p^2}\]
is not a single-valued function of \(p\); rather, the square root has the sign of \(x'\), and for negative \(\alpha\) we have not equations (2) and (3), but
\[\begin{aligned} F(x,y,\alpha x',\alpha y')&=-\alpha F(x,y,x',y'),\\ F_{x'}(x,y,\alpha x',\alpha y')&=-F_{x'}(x,y,x',y'). \end{aligned}\]
In other cases a different, more complicated relation holds between \(F(x,y,\alpha x',\alpha y')\) and \(F(x,y,x',y')\). For example, if
\[F=yx'+\sqrt{x'^2+y'^2},\]
then for \(\alpha<0\) we have
\[F(x,y,\alpha x',\alpha y')+\alpha F(x,y,x',y')=2\alpha yx'.\]

In the two cases we have distinguished, the integral \NFolio{K}{9}\[J_{01}=\int_{t_0}^{t_1}F(x,y,x',y')\,dt\]
behaves differently when the direction of integration is reversed. In the first case we have
\[-F(x,y,-x',-y')=F(x,y,x',y');\]
the differential \(dJ=Fdt\) thus has opposite values for two elements of arc that coincide in position but have opposite directions. If, then, we put
\[-t=s,\quad s_0=-t_0,\quad s_1=-t_1,\]
so that \(s_0>s_1\), we have
\[\begin{aligned} J_{10} &=\int_{s_1}^{s_0}ds\,F\left(x,y,\frac{dx}{ds},\frac{dy}{ds}\right) =-\int_{t_1}^{t_0}dt\,F\left(x,y,\frac{dx}{ds},\frac{dy}{ds}\right)\\ &=\int_{t_0}^{t_1}dt\,F\left(x,y,\frac{dx}{ds},\frac{dy}{ds}\right)=-J_{01}. \end{aligned}\]
In the second case this relation need not hold. For example, for the length integral we have
\[J_{01}=+J_{10};\quad F(x,y,x',y')\,dt=F(x,y,-x',-y')\,dt.\]
For other integrals \(J\) in this case the relation between \(J_{01}\) and \(J_{10}\) can be more complicated. The distinction between these two cases is very important for \Example{21}extremum problems accessible to the calculus of variations.

We will keep the meaning just assigned to the sign \(J\) with two subscripts even when we integrate between points other than 0 and 1, for example:
\[J_{23}=\int_{t_2}^{t_3}F(x,y,x',y')\,dt.\]
We will also often indicate the limits of integration simply by the labels of the points between which we integrate, for example:
\[J_{23}=\int_2^3 F\,dt,\]
since numerical values of the limits of integration occur only in examples.

\NFolio{K}{10}\Sect{4}

By \S~2 we have the formula
\[\delta J_{01}=\int_0^1 dt\left(F_x\delta x+F_y\delta y+F_{x'}\frac{d\delta x}{dt}+F_{y'}\frac{d\delta y}{dt}\right);\]
integrating the last terms by parts gives
\[\delta J_{01}=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+\int_0^1dt\,(P\delta x+Q\delta y), \tag{4}\]
where we have put
\[P=F_x-F_{x'}',\quad Q=F_y-F_{y'}'.\]
These quantities contain \(x'',y''\); so that no singularities that would interfere with integration occur under the integral sign in formula (4), we will assume from now on that \(x'',y''\) too are continuous functions of \(t\) along the arc \(\mathfrak B\).

If we further differentiate equation (2) with respect to \(\alpha\) and take account of relations (3), it follows that
\[F=x'F_{x'}+y'F_{y'},\]
and hence, differentiating with respect to \(t\),
\[F'=x''F_{x'}+y''F_{y'}+x'F_{x'}'+y'F_{y'}'.\]
On the other hand, obviously
\[F'=F_xx'+F_yy'+F_{x'}x''+F_{y'}y''.\]
Subtracting this equation from the preceding one gives the identity
\[Px'+Qy'=0, \tag{5}\]
and we can write the expression above for \(\delta J_{01}\) in the following forms:
\[\begin{aligned} \delta J_{01} &=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+\int_0^1dt\,.\,Q(\delta y-p\delta x)\\ &=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+\int_0^1dt\,.\,P(\delta x-q\delta y). \end{aligned} \tag{6}\]

\textbf{First example.} Find the variation of arc length.

The length of the arc \(\mathfrak B\) is given, with the positive square root, by the formula \NFolio{K}{11}\[J_{01}=\int_0^1dt\,\sqrt{x'^2+y'^2}.\]
We therefore have
\[\begin{aligned} \delta J_{01} &=\int_0^1dt\,\delta\sqrt{x'^2+y'^2} =\int_0^1dt\,\frac{x'\delta x'+y'\delta y'}{\sqrt{x'^2+y'^2}}\\ &=\frac{x'\delta x+y'\delta y}{\sqrt{x'^2+y'^2}}\bigg|_0^1 -\int_0^1dt\left[\delta x\frac{d}{dt}\left(\frac{x'}{\sqrt{x'^2+y'^2}}\right)+\delta y\frac{d}{dt}\left(\frac{y'}{\sqrt{x'^2+y'^2}}\right)\right], \end{aligned}\]
\[P=\frac{d}{dt}\left(\frac{-x'}{\sqrt{x'^2+y'^2}}\right),\quad Q=\frac{d}{dt}\left(\frac{-y'}{\sqrt{x'^2+y'^2}}\right).\]

Now let the positive sense of rotation be the one in which a ray turns through 90\(^{\circ}\) from the \(+x\)-axis to the \(+y\)-axis, and let \(\theta\) be the angle through which a ray must turn in the positive sense to go from the \(+x\)-axis to the direction of motion of a point traversing the curve 01 from 0 to 1. Then
\[\cos\theta=\frac{x'}{\sqrt{x'^2+y'^2}},\quad \sin\theta=\frac{y'}{\sqrt{x'^2+y'^2}};\]
in this notation the formula above can be written
\[\delta J_{01}=\delta x\cos\theta+\delta y\sin\theta\bigg|_0^1 -\int_0^1d\theta\left[\delta x\cos\left(\theta+\frac{\pi}{2}\right)+\delta y\sin\left(\theta+\frac{\pi}{2}\right)\right].\]
The factor of \(d\theta\), which we will call \(\delta n\), is the component of the vector pointing from the point \((x,y)\) to the point \((x+\delta x,y+\delta y)\) along the normal to the curve obtained by turning through 90\(^{\circ}\) in the positive sense from the tangent pointing in the direction of increasing \(t\); under the substitution sign stands the component of that vector in the specified direction of the tangent. If \(d\theta\) has a fixed sign, say positive, then the concave side of the curve lies in the specified direction of the normal; hence if
\[\delta x\big|^0=\delta x\big|^1=\delta y\big|^0=\delta y\big|^1=0\]
and \(\delta n\) has a fixed sign, \(\delta J_{01}\) has the opposite sign. It is therefore positive or negative \NFolio{K}{12}according as \(\mathfrak B^0\) lies entirely on the convex or on the concave side of \(\mathfrak B\). Only if \(d\theta=0\), so that the curve \(\mathfrak B\) is a straight line, does \(\delta J\) always vanish.

\textbf{Second example.} The integral
\[J=\int y\,dx=\int_0^1yx'\,dt\]
represents the area swept out by the ordinate of a point traversing the arc 01, when each element of that area is counted with the sign of \(y\,dx\). If we have a closed curve along which the direction of increasing \(t\) is to the inward normal as the \(+y\)-axis is to the \(+x\)-axis, then the integral represents the enclosed area taken positively. Here we have
\[\begin{aligned} \delta J &=\int_0^1\left(x'\delta y+y\frac{d\delta x}{dt}\right)dt,\\ &=y\delta x\bigg|_0^1+\int_0^1(x'\delta y-y'\delta x)\,dt\\ &=y\delta x\bigg|_0^1+\int_0^1(dx\delta y-dy\delta x), \end{aligned}\]
or, if \(ds\) is the element of arc,
\[\delta J=y\delta x\bigg|_0^1+\int_0^1ds\,\delta n,\]
which can be discussed much as in the previous example. Of the cases in \S~3, this is obviously the first.

\Sect{5}

If we want to express the integrals \(J\) without using the parameter \(t\), solely in terms of the quantities \(x,y\) and their differentials, we must start from the equation
\[F(x,y,x',y')=x'f\left(x,y,\frac{y'}{x'}\right)=x'f(x,y,p)\]
as the definition of the function \(f\). This function, as we \NFolio{K}{13}will show, is regular at any point \((x,y,p_0)\) if \(F\) is regular at the point \((x,y,x'_0,y'_0)\), \(x'_0\) is nonzero, and we put
\[p_0=\frac{y'_0}{x'_0}.\]
If we then define new variables by the equations
\[x'=r\cos\varphi,\quad y'=r\sin\varphi,\quad x'_0=r_0\cos\varphi_0,\quad y'_0=r_0\sin\varphi_0,\]
we can expand
\[\begin{aligned} x'-x'_0&=(r-r_0+r_0)\cos(\varphi-\varphi_0+\varphi_0)-r_0\cos\varphi_0\\ &=[r-r_0,\varphi-\varphi_0]_1, \end{aligned}\]
and get a similar expression for \(y'-y'_0\). Now by hypothesis, with \(x,y\) taken as constant, we have an equation
\[F(x,y,x',y')=[x'-x'_0,y-y'_0]_0\text{\Sic{K-5}},\]
so that we also have
\[f(x,y,p)=\frac{F(x,y,x',y')}{x'-x'_0+x'_0}=[x'-x'_0,y'-y'_0]_0=[r-r_0,\varphi-\varphi_0]_0.\]
This quantity, like \(p\), does not depend on \(r\), so it follows that
\[f(x,y,p)=[\varphi-\varphi_0]_0.\]
On the other hand, since \(p_0\) is finite, we can solve the equation
\[p-p_0=\operatorname{tg}(\varphi-\varphi_0+\varphi_0)-\operatorname{tg}\varphi_0 =\frac{\varphi-\varphi_0}{\cos^2\varphi_0}+[\varphi-\varphi_0]_2\]
for \(\varphi-\varphi_0\), and get
\[\varphi-\varphi_0=[p-p_0]_1;\]
thus
\[f(x,y,p)=[p-p_0]_0.\]
Now \(f\) depends on \(x,y\) in the same way as \(F\) does, and this proves the claim.

It follows that at every point of the arc \(\mathfrak B\) where \(x'\) does not vanish we have the expansion
\[\begin{aligned}\Delta f(x,y,p)&=f_x\delta x+f_y\delta y+f_p\delta p+[\delta x,\delta y,\delta p]_2\text{\Sic{K-6}}\\ &=f_x\delta x+f_y\delta y+f_p\delta p+[\delta x,\delta y,\delta x',\delta y']_2,\end{aligned}\]
and that
\[\delta f=f_x\delta x+f_y\delta y+f_p\delta p\]
is a definite quantity. Thus, if \(x'\) does not vanish along the arc 23, we can put the integral \(J\) into the form \NFolio{K}{14}\[J_{23}=\int_2^3(fx')\,dt\]
and get
\[\delta J_{23}=\int_2^3\delta(fx')\,dt=\int_2^3(x'\delta f+f\delta x')\,dt. \tag{7}\]
The following general notation makes it easier to work with this and similar formulas. If \(u,v\) are any continuous and differentiable functions of \(t\) between \(t_0\) and \(t_1\), let the equation
\[\int_0^1u\,dv=\int_{t_0}^{t_1}uv'\,dt \tag{8}\]
define its left side even when \(v\) cannot be introduced as the independent variable over the whole segment 01; the formula for \Example{51}integration by parts is then
\[\int_0^1u\,dv=uv\bigg|_0^1-\int_0^1v\,du.\]
In this notation the formulas
\[J=\int f\,dx,\quad \delta J=\int(dx\delta f+f\,d\delta x),\]
the latter of which includes formula (7), apply even on an arc on which \(x'\), and with it \(dx\), changes sign, and fail only at the points where \(x'\) vanishes. At these exceptional points \(f\) is not defined, and we must use the function formed in the same way,
\[\frac{F(x,y,x',y')}{y'}=\bar f\left(x,y,\frac{x'}{y'}\right)=\bar f(x,y,q).\]
For it the equations
\[J=\int \bar f\,dy,\quad \delta J=\int(dy\delta\bar f+\bar f\,d\delta y)\]
hold; by definition (8), the latter means exactly
\[\delta J=\int\left(y'\delta\bar f+\bar f\frac{d\delta y}{dt}\right)dt.\]
The expressions we have found for \(\delta J\) show that the sign \(\delta\) commutes with \(d\) and with the integration sign if we start from definition (8), for example: \NFolio{K}{15}\[d\delta x=\frac{d\delta x}{dt}\cdot dt=\delta x'.\,dt=\delta(x'dt)=\delta dx.\]
On the other hand, \(\delta\) does not in general commute with differentiation with respect to \(x\), since obviously
\[\delta\left(\frac{dy}{dx}\right)=\delta p=\frac{d\delta y}{dx}-p\frac{d\delta x}{dx};\]
only if \(\delta x\) vanishes identically do we have
\[\delta\frac{dy}{dx}=\frac{d}{dx}\delta y.\]

To introduce \(f\) and \(\bar f\) into the formulas of \S~4, differentiate the identity
\[F=x'f\left(x,y,\frac{y'}{x'}\right)=y'\bar f\left(x,y,\frac{x'}{y'}\right).\]
This gives
\[F_x=y'\bar f_x,\quad F_y=x'f_y,\quad F_{x'}=\bar f_q=f-pf_p,\quad F_{y'}=f_p=\bar f-q\bar f_q,\]
and from this it follows that
\[F_{x'}'=y'\frac{dF_{x'}}{dy}=y'\frac{d\bar f_q}{dy},\quad F_{y'}'=x'\frac{dF_{y'}}{dx}=x'\frac{df_p}{dx},\]
\[P=y'\left(\bar f_x-\frac{d\bar f_q}{dy}\right),\quad Q=x'\left(f_y-\frac{df_p}{dx}\right),\quad f_y-\frac{df_p}{dx}=-\left(\bar f_x-\frac{d\bar f_q}{dy}\right),\]
and so, by (4) and (6),
\[\begin{aligned} \delta J_{01}&=(f-pf_p)\delta x+f_p\delta y\bigg|_0^1+\int_0^1dx\left(f_y-\frac{df_p}{dx}\right)(\delta y-p\delta x)\\ &=\bar f_q\delta x+(\bar f-q\bar f_q)\delta y\bigg|_0^1+\int_0^1dy\left(\bar f_x-\frac{d\bar f_q}{dy}\right)(\delta x-q\delta y). \end{aligned}\]

The quantity
\[\delta_0y=\delta y-p\delta x\]
that occurs here has a meaning that is easy to describe. If \(x'\) is nonzero and the variations are sufficiently small, then in a neighborhood of the point in question both curves \(\mathfrak B\) and \(\mathfrak B^0\) define \(y\) as a single-valued function of \(x\) with a continuous derivative, so that we can put
\[y=\varphi(x),\quad y+\delta y=\Phi(x+\delta x).\]
Neglecting all quantities that vanish in comparison with \(\delta x\), we have \NFolio{K}{16}\[\varphi(x+\delta x)=y+p\delta x=\Phi(x+\delta x)-\delta y+p\delta x,\]
\[\delta_0y=\delta y-p\delta x=\Phi(x+\delta x)-\varphi(x+\delta x).\]
Thus the quantity \(\delta_0y\) measures the distance between the curves \(\mathfrak B\) and \(\mathfrak B^0\) in the direction of the \(y\)-axis; it is sometimes called the truncated (tronquée) variation of \(y\). If in general we put
\[\delta_0u=\delta u-\frac{du}{dx}\delta x,\]
we find
\[\frac{d\delta_0u}{dx}=\frac{d\delta u}{dx}-\frac{du}{dx}\frac{d\delta x}{dx}-\frac{d^2u}{dx^2}\delta x =\delta\left(\frac{du}{dx}\right)-\frac{d^2u}{dx^2}\delta x,\]
or
\[\delta_0\left(\frac{du}{dx}\right)=\frac{d\delta_0u}{dx}.\]
The sign \(\delta_0\) thus commutes with differentiation with respect to \(x\). If \(x'\) is nonzero everywhere along the arc \(\mathfrak B\), we can put \(x=t\), and the operation \(\delta_0\) is identical with \(\delta\), since \(\delta x=\delta t=0\).

\textbf{First example of \S~4.} Obviously,
\[J_{01}=\int_0^1dx\sqrt{1+p^2}=\int_0^1dy\sqrt{1+q^2},\quad f=\sqrt{1+p^2},\quad \bar f=\sqrt{1+q^2},\]
where the square roots have the sign of the differential beside them. Applying the sign \(\delta\) to the first formula according to the rule above, we get
\[\delta J_{01}=\int_0^1\left(d\delta x\,.\sqrt{1+p^2}+dx\delta\sqrt{1+p^2}\right)\]
\[=\int_0^1\left(d\delta x\sqrt{1+p^2}+\frac{p\delta p\,dx}{\sqrt{1+p^2}}\right).\]
Now by \S~2 we have
\[\delta p=\frac{d\delta y}{dx}-p\frac{d\delta x}{dx},\]
so that
\[\delta J_{01}=\int_0^1\left(\frac{d\delta x}{\sqrt{1+p^2}}+\frac{p\,d\delta y}{\sqrt{1+p^2}}\right),\]
\NFolio{K}{17}and if we integrate by parts,
\[\begin{aligned} \delta J_{01} &=\frac{\delta x}{\sqrt{1+p^2}}+\frac{\delta y\cdot p}{\sqrt{1+p^2}}\bigg|_0^1 -\int_0^1\left[\delta x\,d\left(\frac{1}{\sqrt{1+p^2}}\right)+\delta y\,d\left(\frac{p}{\sqrt{1+p^2}}\right)\right]\\ &=\frac{\delta x}{\sqrt{1+p^2}}+\frac{p\delta y}{\sqrt{1+p^2}}\bigg|_0^1 -\int_0^1(\delta y-p\delta x)\,d\left(\frac{p}{\sqrt{1+p^2}}\right), \end{aligned}\]
which of course agrees with the result in \S~4.

\Sect{6}

The general arguments above extend without difficulty to the case in which, instead of a plane curve, we consider a \Example{13}one-dimensional manifold in the region of any number of variables \(x,y,z,\ldots,w\); let such a manifold be defined by setting all these quantities equal to continuous functions, with continuous first and second derivatives, of a parameter \(t\). The concept of variation carries over at once if we give the quantities \(x+\delta x,y+\delta y,z+\delta z,\ldots\), as functions of \(t\), the same continuity properties as the quantities \(x,y,z,\ldots\) themselves, and we have
\[\begin{aligned} &\delta F(x,y,z,\ldots,w,x',y',\ldots,w')\\ &\quad=F_x\delta x+F_{x'}\delta x'+F_y\delta y+F_{y'}\delta y'+\cdots+F_{w'}\delta w'. \end{aligned}\]
Further, if we put
\[P=F_x-F_{x'}',\quad Q=F_y-F_{y'}',\quad R=F_z-F_{z'}',\ldots,\]
formula (4) of \S~4 takes the extended form
\[\delta J=\delta\int_0^1F\,dt\]
\[=F_{x'}\delta x+F_{y'}\delta y+\cdots+F_{w'}\delta w\bigg|_0^1+\int_0^1dt(P\delta x+Q\delta y+R\delta z+\cdots),\]
and the exact equation
\[\Delta J=\delta J+\int_0^1dt\,[\delta x,\delta x',\delta y,\delta y',\ldots,\delta w']_2\]
holds when \(\Delta\) denotes the increment on passing from the one-dimensional manifold \((x,y,z,\ldots)\) to the varied manifold \((x+\delta x,y+\delta y,\ldots,w+\delta w)\).

\NFolio{K}{18}Here too the most important case is the one in which we can write
\[F(x,y,\ldots,w,x',y',\ldots,w')\,dt=f(x,y,\ldots,w,\eta,\zeta,\ldots,\omega)\,dx,\]
where \(x'\) is nonzero and we put
\[\eta=\frac{dy}{dx}=\frac{y'}{x'},\quad \zeta=\frac{dz}{dx}=\frac{z'}{x'},\ldots,\quad \omega=\frac{dw}{dx}=\frac{w'}{x'}.\]
Then, just as in \S~5, we get
\[Px'+Qy'+\cdots=0,\]
\[F_{x'}=f-\eta f_\eta-\zeta f_\zeta-\cdots-\omega f_\omega, \quad F_{y'}=f_\eta,\quad F_{z'}=f_\zeta,\ldots,\]
\[\delta J=F_{x'}\delta x+F_{y'}\delta y+\cdots\bigg|_0^1+\int_0^1dx\text{\Sic{K-7}}\{Q(\delta y-\eta\delta x)+R(\delta z-\zeta\delta x)+\cdots\};\]
if we also introduce the notation
\[\delta_0y=\delta y-\eta\delta x,\quad \delta_0z=\delta z-\zeta\delta x,\ldots,\quad \delta_0w=\delta w-\omega\delta x,\]
the last equation can be written
\[\delta J=f\delta x+f_\eta\delta_0y+f_\zeta\delta_0z+\cdots\bigg|_0^1 +\int_0^1(Q\delta_0y+R\delta_0z+\cdots)\,dx\text{\Sic{K-8}}.\]

\textbf{Third example.} Find the variation of the integral containing a parameter \(c\),
\[J=\int_0^1F(x,y,x',y',c)\,dt,\]
by replacing \(c\) with \(c+\delta c\). We can take \(c\) to be a function of \(t\) for which
\[F_{c'}=0,\quad c'=\frac{d\delta c}{dt}=0;\]
applying the formula above with \(z=c\), we get
\[\delta J=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+\int_0^1dt\,(P\delta x+Q\delta y)+\delta c\int_0^1F_c\,dt.\]

\textbf{Fourth example.} The length of a space curve 01 is given by the expression
\[J=\int_0^1dt\sqrt{x'^2+y'^2+z'^2}=\int_0^1\sqrt{dx^2+dy^2+dz^2},\]
\NFolio{K}{19}in which we take the positive square root. Operating with the sign \(\delta\) as with a differential sign, and putting
\[\sqrt{dx^2+dy^2+dz^2}=ds,\]
we find
\[\delta J=\int_0^1\left(\frac{dx}{ds}d\delta x+\frac{dy}{ds}d\delta y+\frac{dz}{ds}d\delta z\right)\]
\[=\frac{dx}{ds}\delta x+\frac{dy}{ds}\delta y+\frac{dz}{ds}\delta z\bigg|_0^1 -\int_0^1\left[\delta x\,d\left(\frac{dx}{ds}\right)+\delta y\,d\left(\frac{dy}{ds}\right)+\delta z\,d\left(\frac{dz}{ds}\right)\right].\]
Now the positive quantity
\[d\theta=\sqrt{\left(d\frac{dx}{ds}\right)^2+\left(d\frac{dy}{ds}\right)^2+\left(d\frac{dz}{ds}\right)^2}\]
is the angle of contingence, and
\[\frac{1}{d\theta}d\left(\frac{dx}{ds}\right),\quad \frac{1}{d\theta}d\left(\frac{dy}{ds}\right),\quad \frac{1}{d\theta}d\left(\frac{dz}{ds}\right)\]
are the direction cosines of the principal normal pointing toward the center of curvature; so if \(\delta n\) is the component in this direction of the vector pointing from \((x,y,z)\) to \((x+\delta x,y+\delta y,z+\delta z)\), it follows that
\[\delta J=\frac{dx}{ds}\delta x+\cdots\bigg|_0^1-\int_0^1d\theta\,\delta n.\]
Thus if the original and the varied curve have the same end points and \(\delta n\) has a fixed sign, \(\delta J\) has the opposite sign. Only when \(d\theta=0\) everywhere, that is, when the curve is straight, is it impossible for \(\delta J\) to take both signs in this way.

\setcounter{footnote}{0}\PaperStart{3}{The simplest extremum problem accessible to the calculus of variations}
\NFolio{K}{20}\PartTitle{Second Section.}{The simplest extremum problem accessible to the calculus of variations}

\Sect{7}

Just as the problem of finding the greatest or least value of a given function gave a strong impetus to the development of differential calculus, so the calculus of variations owes its origin to an analogous problem of maximum or minimum, or extremum, as we shall say. Let a quantity whose value is determined by a functional relation at our disposal (\S~1), such as an integral \(J\) of the kind we have been considering, be made an extremum by a suitable choice of that relation, and thus of the curve \(\mathfrak{B}\) or its generalization in a higher-dimensional manifold. The sense is that the quantity calculated with the curve \(\mathfrak{B}\) always has a greater value or always has a smaller value than when we replace the curve \(\mathfrak{B}\) by a neighboring curve \(\mathfrak{B}^0\). Various kinds of restriction may be imposed on the required curve. For a maximum, in the notation we have introduced, the inequality
\[J>J+\Delta J,\quad \Delta J<0\]
must always hold, whereas a minimum requires that \(\Delta J\) always be positive. The first service the calculus of variations renders is to let us infer from the sign of \(\delta J\) the sign of \(\Delta J\), provided that the curves \(\mathfrak{B}\) and \(\mathfrak{B}^0\) differ sufficiently little. If \(\delta J\) is nonzero, it will turn out that \(\Delta J\) can in general be either positive or negative, so an extremum is out of the question. We thus get the equation
\[\delta J=0\]
\NFolio{K}{21}as a necessary condition for an extremum, much as in extremum problems of differential calculus we set the differential of the function under study equal to zero.

The following general observation gives the connection between the signs of \(\delta J\) and \(\Delta J\). A real power series in any arguments \(\varepsilon_1,\varepsilon_2,\ldots\) that also contains terms linear in them and vanishes when all the arguments vanish can take both positive and negative values with the absolute values of the quantities \(\varepsilon\) remaining below an arbitrarily small positive constant. Indeed, let all the arguments vanish except one that occurs linearly. If, for example, \(\varepsilon_1\) is the argument that does not vanish, the power series reduces to the form
\[a\varepsilon_1+[\varepsilon_1]_2=\varepsilon_1(a+[\varepsilon_1]_1),\]
where \(a\) is nonzero. Since \([\varepsilon_1]_1\) tends to zero along with \(\varepsilon_1\), the expression in parentheses on the right has the sign of \(a\) as soon as \(|\varepsilon_1|\) is sufficiently small. The whole right side then has the sign of \(a\varepsilon_1\), and so can be either positive or negative.

If, further, the quantities \(\varepsilon\), of which there are \(m\), are subject to the \(n\) equations
\[\begin{gathered} 0=a_{\mathfrak{a} 1}\varepsilon_1+a_{\mathfrak{a} 2}\varepsilon_2+\cdots+a_{\mathfrak{a} m}\varepsilon_m+[\varepsilon_1,\varepsilon_2,\ldots]_2\\ (\mathfrak{a}=1,2,\ldots,n), \end{gathered} \tag{9}\]
where \(m>n\) and a determinant formed from the array of \(mn\) quantities \(a\), for example
\[\sum \pm a_{11}a_{22}\cdots a_{nn},\]
is nonzero, then a power series
\[\mathfrak{P}=b_1\varepsilon_1+b_2\varepsilon_2+\cdots+b_m\varepsilon_m+[\varepsilon_1,\varepsilon_2,\ldots]_2\]
can be expressed in terms of the quantities \(\varepsilon_{n+1},\varepsilon_{n+2},\ldots,\varepsilon_m\) alone, and the linear terms are the same as if the terms of degree two and higher were absent. Thus the linear terms in the transformed series \(\mathfrak{P}\) vanish if and only if the equations
\[a_{\mathfrak{a}1}u_1+a_{\mathfrak{a}2}u_2+\cdots+a_{\mathfrak{a} m}u_m=0\]
always imply the equation
\[b_1u_1+b_2u_2+\cdots+b_mu_m=0,\]
\NFolio{K}{22}that is, if all determinants of order \(n+1\) formed from the matrix
\[\begin{matrix} a_{\mathfrak{a}1} & a_{\mathfrak{a}2},\ldots, a_{\mathfrak{a} m}\\ b_1 & b_2,\ldots, b_m \end{matrix}\]
vanish. Only in this case, by the result we have just found, can \(\mathfrak{P}\) have a fixed sign for all quantities \(\varepsilon\) that are subject to conditions (9) and whose absolute values are below a certain positive constant. In the case \(m=2\), \(n=1\), for example, \(\mathfrak{P}\) can always take both positive and negative values for arbitrarily small values of \(|\varepsilon_1|\) and \(|\varepsilon_2|\) unless the equation
\[\begin{vmatrix} a_{11} & a_{12}\\ b_1 & b_2 \end{vmatrix}=0\]
holds.

\Sect{8}

Let us first pose the problem of drawing a plane curve 01 between the given points 0 and 1 so that the integral formed along it,
\[J=\int_0^1 f(x,y,p)\,dx=\int_0^1 F(x,y,x',y')\,dt,\]
in which \(f\) is a given function, is made an extremum. We approach the solution step by step, first asking: what properties must a curve 01 with the continuity properties assumed for the arc \(\mathfrak{B}\) in \S\S~2 and 4 have if this extremum is to be possible? We compare the curve 01 with a curve \(\mathfrak{B}^0\) that runs between the same end points and has the same continuity properties, that the point \((x+\delta x,y+\delta y)\) traverses, and that gives the integral \(\int f(x,y,p)\,dx\) the value \(J+\Delta J\). By \S~2, then,
\[\Delta J=\delta J+\int_0^1 dt\,[\delta x,\delta y,\delta x',\delta y']_2. \tag{10}\]
Now let \(\varepsilon\) be an arbitrarily small constant, consider the curve traversed by the point \((x+\varepsilon\delta x,y+\varepsilon\delta y)\), and let it give the integral under consideration the value \(J+\Delta_\varepsilon J\). This curve too can be taken \NFolio{K}{23}for \(\mathfrak{B}^0\), and we have
\[\Delta_\varepsilon J=\varepsilon\delta J+[\varepsilon]_2.\]
Thus if \(\delta J\) is nonzero, \(\Delta_\varepsilon J\) can by \S~7 take both positive and negative values for arbitrarily small values of \(|\varepsilon|\). There are then curves arbitrarily close to the curve 01, with the same continuity properties and end points, that give the integral \(J\) values both greater and smaller than the original curve 01 gives. We therefore find, as a necessary condition for an extremum,
\[\delta J=0, \tag{11}\]
where \(\delta x,\delta y,\delta x',\delta y'\) need only lie within limits such that the power series in formula (10) converges. Applied to the first example of \S~4, this result shows that the shortest line between two points, if it is to have the properties of the arc \(\mathfrak{B}\), can only be the straight line.

In general, let 23 be a segment of the arc \(\mathfrak{B}\), and along this segment let
\[\delta x=0,\quad \delta y=\varepsilon(t-t_2)^3(t_3-t)^3,\]
but everywhere outside it let
\[\delta x=\delta y=0.\]
Then \(\delta x\) and \(\delta y\), together with their derivatives through the second order, are continuous over the whole interval from \(t_0\) to \(t_1\); the varied arc \(\mathfrak{B}^0\) thus has the continuity properties of \(\mathfrak{B}\). If further \(\varepsilon\) is a sufficiently small constant, formula (10) applies. By \S~4 we have
\[\delta J_{23}=F_{x'}\delta x+F_{y'}\delta y\bigg|_2^3+\int_2^3 dt\,Q\delta y,\]
so that, since \(\delta x\) and \(\delta y\) vanish at points 2 and 3, we can put
\[\delta J_{23}=\int_2^3 dt\,Q\delta y=\varepsilon\int_2^3 dt\cdot Q(t-t_2)^3(t_3-t)^3.\]
And since obviously
\[\delta J=\delta J_{01}=\delta J_{23},\]
equation (11) gives
\[\int_2^3 dt\cdot Q(t-t_2)^3(t_3-t)^3=0. \tag{12}\]
\NFolio{K}{24}Now under our assumptions \(Q=F_y-F_{y'}'\) is a continuous function of \(t\) along the arc 01. Thus if \(Q\) does not vanish everywhere, we can choose the interval 23 so that in its interior \(Q\) always has a fixed sign and never vanishes. But then the left side of equation (12) is certainly nonzero, since \(t-t_2\) and \(t_3-t\) are positive in the interior of that interval. Equation (12) therefore gives
\[Q=0;\]
a similar argument gives the equation
\[P=0,\]
which follows from the preceding one by virtue of identity (5) of \S~4 if \(x'\) is nonzero. If this is also true of \(y'\), then by \S~5 we can replace the two equations by the mutually equivalent differential equations, free of \(t\),
\[f_y-\frac{df_p}{dx}=0,\quad \bar f_x-\frac{d\bar f_q}{dy}=0,\]
which are in general of the second order.

We call a plane curve that satisfies the equations \(P=Q=0\) an \emph{\Example{19}extremal} of the integral \(J\). We have thus proved that an arc 01 with the properties of the curve \(\mathfrak{B}\) can make the integral \(J\) an extremum in comparison with all sufficiently nearby curves with the same end points and continuity properties only if 01 is part of an extremal. As the expressions for \(P\) and \(Q\) in \S~5 show, whether a curve is an extremal does not depend on the choice of the parameter \(t\).

A \Example{16}first integral of the differential equation we have found can be given at once in two cases. If \(f\) is independent of \(y\), we have
\[\frac{df_p}{dx}=0,\quad f_p=\mathrm{const.};\]
if \(f\), and hence also \(F\), is independent of \(x\), we have
\[F_{x'}'=0,\quad F_{x'}=f-pf_p=\mathrm{const.}\]

These integrals are used in most of the examples investigated so far. Since, besides the derivative, they contain only one of the quantities \(x,y\), they lead by a quadrature to the general finite equation of the extremals.

\NFolio{K}{25}From now on we will always denote the \Example{34}constants of integration by \(a,b,c,\ldots\).

\Sect{9}

\textbf{Problem I.} Find the shortest line in the plane between two given points.

We have
\[J=\int \sqrt{x'^2+y'^2}\,dt.\]
Since \(F\) is independent of \(x\) and \(y\), we have the first integrals
\[F_{x'}=\frac{x'}{\sqrt{x'^2+y'^2}}=\mathrm{const.},\quad F_{y'}=\mathrm{const.},\]
hence \(p=\mathrm{const.}\); the extremals are straight lines.

\textbf{Problem II.} Between two given points in the plane, draw a curve that, when rotated about a given axis, generates the \Example{57}surface of revolution of least area.

Let the axis of rotation be the \(x\)-axis. If \(ds\) is an \Example{6}element of arc of the required line, it generates an element of the surface of revolution bounded by two circles and having area \(2\pi y\,ds\). Thus we are to minimize the integral
\[J=\int y\,ds=\int y\sqrt{1+p^2}\,dx=\int y\sqrt{x'^2+y'^2}\,dt.\]
The \Example{33}integrand is independent of \(x\), so for the extremals the first integral is given by the equation
\[f-pf_p=\mathrm{const.},\quad y\sqrt{1+p^2}-\frac{yp^2}{\sqrt{1+p^2}}=a,\]
or
\[\frac{dy}{dx}=p=\sqrt{\left(\frac{y}{a}\right)^2-1},\]
\[\frac{dx}{a}=\frac{d\left(\frac{y}{a}\right)}{\sqrt{\left(\frac{y}{a}\right)^2-1}}=d\lg\left\{\frac{y}{a}+\sqrt{\left(\frac{y}{a}\right)^2-1}\right\},\]
where the square root has the sign of \(p\). It follows that
\[e^{\frac{x-b}{a}}=\frac{y}{a}+\sqrt{\left(\frac{y}{a}\right)^2-1}.\]
\NFolio{K}{26}Taking reciprocals on both sides of this equation gives
\[e^{-\frac{x-b}{a}}=\frac{y}{a}-\sqrt{\left(\frac{y}{a}\right)^2-1},\quad y=\frac{a}{2}\left(e^{\frac{x-b}{a}}+e^{-\frac{x-b}{a}}\right).\]
The extremals are therefore \Example{39}catenaries with the \(x\)-axis as their base.

\textbf{Problem III.} Draw a curve of given length that starts at a given point 0 and ends on a fixed straight line through that point, with the position of the end point left free, and that encloses the greatest possible area with the straight line.

For the moment let \(u,y\) be rectangular coordinates, let \(x\) be the length of the required curve measured from 0, \(y=0\) the fixed straight line, and \(l\) the prescribed arc length. If \(x,y\) are rectangular coordinates in a second plane, then to an arc \(\mathfrak{B}\) in the first plane there corresponds an arc \(\mathfrak{B}'\) of the same kind in the second. The latter is to be chosen so that the integral
\[J=\int y\,du\]
is made an extremum. Now obviously
\[\left(\frac{du}{dx}\right)^2=1-\left(\frac{dy}{dx}\right)^2=1-p^2, \tag{13}\]
so we may put
\[J=\int y\sqrt{1-p^2}\,dx.\]
The end points of \(\mathfrak{B}'\) in the second plane are given, for point 0 corresponds to the set of values \(x=0,y=0\), and the end point of the arc \(\mathfrak{B}\) to the set \(x=l,y=0\); thus in the second plane we have to solve an extremum problem of the kind considered so far.

Now the integrand of \(J\) in its new form is independent of \(x\). We thus have the first integral
\[F_{x'}=f-pf_p=\mathrm{const.},\]
and since
\[f=y\sqrt{1-p^2},\quad F=y\sqrt{x'^2-y'^2},\]
it follows that
\[\frac{yx'}{\sqrt{x'^2-y'^2}}=\frac{y}{\sqrt{1-p^2}}=a.\]
From this we readily conclude \NFolio{K}{27}that
\[dx=\frac{a\,dy}{\sqrt{a^2-y^2}},\quad y=a\sin\frac{x+b}{a},\]
that is, the extremals in the second plane are sine curves. Further, equation (13) gives
\[\left(\frac{du}{dx}\right)^2=\sin^2\frac{x+b}{a},\quad u-c=\pm a\cos\frac{x+b}{a},\]
\[y^2+(u-c)^2=a^2.\]
In the first plane we thus find, as the curves \(\mathfrak{B}\) that might give the required extremum, the semicircles whose centers lie on the fixed straight line \(y=0\).

\textbf{Problem IV.} Construct a solid of revolution with given surface area and the greatest possible volume, its surface meeting the axis of rotation exactly twice.

If \(u,y\) are rectangular coordinates in the meridian plane and \(y=0\) is the axis of rotation, we must determine points 0 and 1 on it so that the integral
\[\int_0^1 y\sqrt{dy^2+du^2}\]
has a prescribed value \(\omega\) and
\[J=\int_0^1 y^2\,du\]
is made an extremum. We put
\[x=\int_0 y\sqrt{1+\left(\frac{dy}{du}\right)^2}\,du,\]
integrating up to a variable point of the arc 01; then we have
\[\begin{gathered} dx^2=y^2(du^2+dy^2),\quad du=\sqrt{-dy^2+\left(\frac{dx}{y}\right)^2},\\ J=\int y^2\sqrt{\frac{1}{y^2}-p^2}\,dx, \quad p=\frac{dy}{dx}. \end{gathered} \tag{14}\]
If we again take \(x\) and \(y\) as rectangular coordinates in a second plane, the points 0 and 1 in the first plane correspond to the points \NFolio{K}{28}\[x=y=0,\quad x=\omega,\ y=0,\]
which are given. In the second plane, then, we are to find the curve between given points that makes the transformed integral \(J\) an extremum. Since the integrand is independent of \(x\), we immediately find the first integral
\[y\sqrt{1-p^2y^2}+\frac{y^3p^2}{\sqrt{1-p^2y^2}}=a=\frac{y}{\sqrt{1-y^2p^2}},\]
\[-\frac{dx}{a^2}=\frac{-\dfrac{y}{a}\,d\left(\dfrac{y}{a}\right)}{\sqrt{1-\left(\dfrac{y}{a}\right)^2}},\quad b-\frac{x}{a^2}=\sqrt{1-\left(\frac{y}{a}\right)^2}.\]
The extremals in the second plane are therefore certain ellipses that are easy to characterize. For those that pass through the point \(x=y=0\), we get \(b^2=1\). Now since obviously
\[-2\left(b-\frac{x}{a^2}\right)\frac{dx}{a^2}=-\frac{2y\,dy}{a^2}\]
and \(y\) increases with \(x\) at the point \(x=y=0\), it follows that \(b=+1\). Further, by (14), we have
\[\frac{y^2dy^2}{1-\left(\frac{y}{a}\right)^2}=y^2(du^2+dy^2),\quad \frac{y\,dy}{\sqrt{1-\left(\frac{y}{a}\right)^2}}=a\,du,\]
\[\sqrt{1-\left(\frac{y}{a}\right)^2}=\frac{u}{a}+b\text{\Sic{K-80}}.\]
This equation represents a circle whose center lies on the axis of rotation. Thus the required solid, if it exists at all and its meridian has the properties of the arc \(\mathfrak{B}\), can only be a sphere.

\textbf{Problem V.} From a given quantity of homogeneous matter that attracts according to Newton's law, form a solid of revolution that exerts the greatest possible \Example{3}attraction on a point at which its surface and its axis intersect.

If \(\theta,\varphi\) on the globe are the angular distance from the North Pole and the geographic longitude, then the surface element of a sphere concentric with the Earth and of radius \(r\) is, as we know,
\[r^2\sin\theta\,d\theta\,d\varphi,\]
\NFolio{K}{29}and the volume element is
\[r^2dr\sin\theta\,d\theta\,d\varphi.\]
The volume of an infinitely thin cone with its tip at \(r=0\) is thus \(\frac13 r^3\sin\theta\,d\theta\,d\varphi\). If we therefore keep \(\theta\) constant and integrate with respect to \(\varphi\) from 0 to \(2\pi\), we get \(\frac23\pi r^3\sin\theta\,d\theta\) as the volume of the region \(v\) bounded by two neighboring coaxial cones \(\theta=\mathrm{const.}\) The Newtonian attraction exerted by the volume element on the point \(r=0\), when the density is one, is \(dr\sin\theta\,d\theta\,d\varphi\), and so its component along the axis \(\theta=0\) is \(dr\sin\theta\cos\theta\,d\theta\,d\varphi\). The component of the attraction of the region \(v\) in this same direction is therefore
\[\int_{\varphi=0}^{2\pi}\int_{r=0}^{r}dr\sin\theta\cos\theta\,d\theta\,d\varphi=2\pi r\sin\theta\cos\theta\,d\theta.\]

Now let the meridian of the required surface of revolution leave the axis \(\theta=0\) at the point \(r=0\), and let \(r=0\) also be the point at which we seek to make the attraction as great as possible. As a point traverses the meridian from its second intersection with the axis to the point \(r=0\), let \(\theta\) go from 0 to \(\theta_0\). Then the integral formed along the meridian,
\[J=\int_0^{\theta_0} r\sin\theta\cos\theta\,d\theta,\]
is to be made an extremum, while the value
\[\int_0^{\theta_0} r^3\sin\theta\,d\theta=\omega\]
is given. To bring this problem into the form our methods can handle, we put
\[\int_0^\theta r^3\sin\theta\,d\theta=y, \quad \cos\theta=x, \quad \cos\theta_0=x_0.\]
Then we have
\[J=-\int_1^{x_0}\sqrt[3]{-\frac{dy}{dx}}\cdot x\,dx,\]
and in the \(xy\)-plane we seek a curve whose end points, corresponding to the values \(\theta=0\) and \(\theta=\theta_0\), have the coordinates
\[x=0,\ y=0\text{\Sic{K-9}},\quad x=x_0,\ y=\omega\]
\NFolio{K}{30}and are thus given once \(\theta_0\) has been specified.

As extremals of the problem
\[\delta\int \sqrt[3]{p}\,x\,dx=0\]
we find at once the curves
\[y=ax^{\frac52}+b,\quad \frac{dy}{dx}=\frac52 ax^{\frac32}.\]
From the last equation we get
\[r=-\sqrt[3]{\frac{dy}{dx}}=-\sqrt[3]{\frac52 a}\,x^{\frac12}=-\sqrt[3]{\frac52a}\sqrt{\cos\theta},\]
which expresses in polar coordinates the meridian of the required surface of revolution corresponding to the extremals in the \(xy\)-plane.

\Sect{10}

More general than the problem we have considered so far is that of finding, among all plane curves 01 whose end points have coordinates subject to the equations
\[g_{\mathfrak{a}}(x_0,y_0,x_1,y_1)=0, \tag{15}\]
the one that makes the integral \(J\) an extremum. If we are not to return to the earlier problem, the number of these equations must not exceed three; the most important special case is that \(x_0\) and \(y_0\) are given, but a given equation relates \(x_1\) and \(y_1\). Geometrically speaking, the problem then is to draw, from a given point to a given curve, the curve that gives an extreme value of \(J\).

First of all, even for the most general equations (15), the curve 01 must make \(J\) an extremum in comparison with nearby curves that have the same end points; for holding fixed the end points whose coordinates satisfy equations (15) leaves those equations satisfied. Thus if the required curve has the properties of the arc \(\mathfrak{B}\), it must be part of an extremal of the integral \(J\).

But the equations of condition give further information about the arc 01. Let the functions \(g_{\mathfrak{a}}\) be regular in a \Example{66}neighborhood of the set of values \(x_0,y_0,x_1,y_1\) in question, and let the quantities \(\delta x_0,\delta x_1,\delta y_0,\delta y_1\) be subject to the equations \NFolio{K}{31}\[g_{\mathfrak{a}}(x_0+\delta x_0,y_0+\delta y_0,x_1+\delta x_1,y_1+\delta y_1)=0. \tag{16}\]
At the beginning of the arc 01, vary a piece 02, and at its end a piece 31, as follows. For the first let
\[\delta x=\delta x_0\left(\frac{t-t_2}{t_0-t_2}\right)^3, \quad \delta y=\delta y_0\left(\frac{t-t_2}{t_0-t_2}\right)^3,\]
for the last
\[\delta x=\delta x_1\left(\frac{t-t_3}{t_1-t_3}\right)^3, \quad \delta y=\delta y_1\left(\frac{t-t_3}{t_1-t_3}\right)^3,\]
and for the middle part 23
\[\delta x=\delta y=0.\]
The quantities \(\delta x,\delta y\) thus defined for the whole arc 01, together with their first and second derivatives, are continuous functions of \(t\), so that the curve \(\mathfrak{B}^0\) described by the point \((x+\delta x,y+\delta y)\) also has the continuity properties of the arc \(\mathfrak{B}\). Further, since
\[\delta x|^0=\delta x_0,\quad \delta y|^0=\delta y_0,\quad \delta x|^1=\delta x_1,\quad \delta y|^1=\delta y_1,\]
the varied arc \(\mathfrak{B}^0\) also satisfies the \Example{28}boundary conditions by (16), and thus belongs to the curves in comparison with which the curve 01 is to make the integral \(J\) an extremum. Hence the quantity \(\Delta J\) formed with the specified variations \(\delta x,\delta y\) must have a fixed sign however the quantities \(\delta x_0,\delta y_0,\delta x_1,\delta y_1\) are chosen in accordance with (16).

Now by \S~4 we have
\[\delta J=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+\int_0^1(P\delta x+Q\delta y)\,dt.\]
Thus, since the equations
\[P=Q=0\]
hold for the extremal 01, we have
\[\delta J=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1,\]
and further
\[\Delta J=\delta J+\int_0^1[\delta x,\delta y,\delta x',\delta y']_2\,dt,\]
so that with the values we have introduced for \(\delta x,\delta y\) we have
\[\Delta J=F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1+[\delta x_0,\delta y_0,\delta x_1,\delta y_1]_2.\]
By \S~7, however, this expression can have a fixed sign for arbitrary quantities \(\delta x_0,\delta y_0,\delta x_1,\delta y_1\) \NFolio{K}{32}subject to equations (16) only if the equations
\[\frac{\partial g_{\mathfrak{a}}}{\partial x_0}u_0+\frac{\partial g_{\mathfrak{a}}}{\partial y_0}v_0+\frac{\partial g_{\mathfrak{a}}}{\partial x_1}u_1+\frac{\partial g_{\mathfrak{a}}}{\partial y_1}v_1=0\]
always imply the further equation
\[-F_{x'}|^0u_0-F_{y'}|^0v_0+F_{x'}|^1u_1+F_{y'}|^1v_1=0;\]
or, as one usually says, if for all infinitely small variations satisfying the equations
\[\delta g_{\mathfrak{a}}=0\]
the equation
\[F_{x'}\delta x+F_{y'}\delta y\bigg|_0^1=0\]
holds. This is a new \Example{49}necessary condition for an extremum in the present problem.

If, in particular, the initial point 0 is prescribed, so that \(\delta x_0=\delta y_0=0\), and the end point is constrained to a given curve
\[g(x_1,y_1)=0,\]
then the result we have found shows that the equations
\[F_{x'}\delta x+F_{y'}\delta y\bigg|^1=f-pf_p\big|^1\delta x_1+f_p\big|^1\delta y_1=0,\]
\[\frac{\partial g}{\partial x_1}\delta x_1+\frac{\partial g}{\partial y_1}\delta y_1=0\]
hold together. For the particular position of the extremal relative to the curve \(g=0\) defined in this way, we will introduce the term \textbf{transversal}. More generally, if two elements of arc \(\lambda,\mu\) issuing from a point have components \(\delta x,\delta y\) and \(dx,pdx\) along the coordinate axes, and the equation
\[F_{x'}\delta x+F_{y'}\delta y=(f-pf_p)\delta x+f_p\delta y=0\]
holds, then we say that \(\mu\) is \emph{\Example{65}transversal} to the element \(\lambda\), and that every curve containing that element is cut transversally by every curve containing \(\mu\). In this terminology we can state the result of the preceding argument as follows. An extremal 01 can make the integral \(J\) an extremum among all curves connecting point 0 to the given curve \(g=0\) containing point 1 only if the extremal cuts the given curve transversally at point 1. This is true even if we compare the extremal only with curves that have the properties of the arc \(\mathfrak{B}\).

\NFolio{K}{33}\Sect{11}

In Problem I (\S~9) we have
\[F_{x'}=\frac{x'}{\sqrt{x'^2+y'^2}},\quad F_{y'}=\frac{y'}{\sqrt{x'^2+y'^2}}.\]
The transversal position requires the equation
\[x'\delta x+y'\delta y=0,\quad 1+p\frac{\delta y}{\delta x}=0\]
and is the same as meeting at right angles. So the shortest line drawn from a point to a curve, if it has the continuity properties of the arc \(\mathfrak{B}\), can only be a normal to the curve.

Something similar follows for Problem II (\S~9). Here we have
\[f=y\sqrt{1+p^2},\quad f-pf_p=\frac{y}{\sqrt{1+p^2}},\quad f_p=\frac{yp}{\sqrt{1+p^2}},\]
so the condition for a transversal position is
\[\delta x+p\delta y=0,\]
just as in Problem I.

\textbf{Problem VI.} Find the surface of revolution that meets with the least \Example{71}resistance as it advances through a liquid in the direction of its axis, with that axis fixed in position, if each \Example{23}element of area experiences a normal resistance proportional to the size of the element and to the square of the normal component of the velocity.

If the \(x\)-axis is the axis of rotation and \(ds\) is an element of the meridian of the required surface, then \(2\pi yds\) is the area of the zone of the surface bounded by two circles of latitude. Further, if \(\theta\) is the angle a normal to the surface makes with the \(x\)-axis, we have
\[\frac{dy}{ds}=\cos\theta.\]
The component of the velocity along this normal is \(v\cos\theta\), and the normal resistance experienced by the zone just defined is proportional to the quantity
\[v^2y\,ds\left(\frac{dy}{ds}\right)^2=yds(v\cos\theta)^2,\]
while its component along the \(x\)-axis is proportional to the quantity \NFolio{K}{34}\[v^2y\,ds\left(\frac{dy}{ds}\right)^3.\]
Thus, for a given value of \(v\), we are to make the integral
\[J=\int y\,ds\left(\frac{dy}{ds}\right)^3=\int \frac{yp^3dx}{1+p^2}\]
an extremum. Since the integrand is independent of \(x\), we have the first integral
\[f-pf_p=-a,\quad y=\frac{a(1+p^2)^2}{2p^3}. \tag{17}\]
It follows that
\[x=\int \frac{dy}{p}=b+\frac{a}{2}\left(\frac{3}{4p^4}+\frac{1}{p^2}+\operatorname{lg}p\right),\text{\Sic{K-10}} \tag{17}\]
and we can view the equations for \(x\) and \(y\) as a parametric representation of the required curve. The expression for \(x\) shows that \(p\) can neither vanish nor become infinite at any finite point. If we let \(p\) run through all positive values, we get a curve that, as the equations
\[\frac{dx}{dp}=\frac{a(1+p^2)(p^2-3)}{2p^5},\quad \frac{dy}{dp}=\frac{a(1+p^2)(p^2-3)}{2p^4} \tag{18}\]
show, has a \Example{58}cusp at \(p=\sqrt{3}\), but everywhere else defines \(y\) as a regular function of \(x\). Since, further, the last equation readily gives
\[\frac{d^2y}{dx^2}=\frac{2p^5}{a(1+p^2)(p^2-3)},\]
the curve, when \(a\) and hence \(y\) are positive, turns its concave or convex side toward the \(x\)-axis according as \(p<\sqrt{3}\) or \(p>\sqrt{3}\).

Since
\[f-pf_p=\frac{\partial}{\partial p}\left(\frac{yp^3}{1+p^2}\right)\text{\Sic{K-11}}=\frac{-2p^3y}{(1+p^2)^2},\quad f_p=\frac{yp^2(p^2+3)}{(1+p^2)^2},\]
we find as the condition for a transversal position the equation
\[-2p\delta x+(p^2+3)\delta y=0.\]
If we put
\[p=\operatorname{tg}\varphi,\quad \frac{\delta y}{\delta x}=\operatorname{tg}\psi,\]
so that \(\psi\) denotes the inclination of the given curve and \(\varphi\) that of the extremal cutting it transversally at any point, both measured from the \(x\)-axis, then we have
\[\operatorname{tg}\psi=\frac{2\operatorname{tg}\varphi}{3+\operatorname{tg}^2\varphi}=\frac{\sin 2\varphi}{2+\cos 2\varphi}.\]
\NFolio{K}{35}Here, then, the transversal position has a geometrically less simple character than in Problems I and II. If one direction is transversal to another, the second is not in general transversal to the first, unlike in the problems just mentioned.

Since \(\varphi\) depends on \(\psi\) alone, it is clear that a straight line is cut at the same angle by every extremal transversal to it.

\textbf{Problem VII.} Represent the shortest line on a given surface in curvilinear coordinates.

Let \(x\), \(y\), \(z\) along the surface be regular functions of Gauss's coordinates \(\varphi\), \(\psi\); put
\[E=x_\varphi^2+y_\varphi^2+z_\varphi^2,\]
\[F=x_\varphi x_\psi+y_\varphi y_\psi+z_\varphi z_\psi,\quad G=x_\psi^2+y_\psi^2+z_\psi^2.\]
Then two line elements of the surface whose components have the values
\[\begin{gathered} dx=x_\varphi d\varphi+x_\psi d\psi,\quad dy=y_\varphi d\varphi+y_\psi d\psi,\quad dz=z_\varphi d\varphi+z_\psi d\psi,\\ \delta x=x_\varphi \delta\varphi+x_\psi \delta\psi,\quad \delta y=y_\varphi \delta\varphi+y_\psi \delta\psi,\quad \delta z=z_\varphi \delta\varphi+z_\psi \delta\psi \end{gathered}\]
are perpendicular to one another if
\[dx\delta x+dy\delta y+dz\delta z=0,\]
or
\[Ed\varphi\delta\varphi+F(d\varphi\delta\psi+d\psi\delta\varphi)+Gd\psi\delta\psi=0.\]
If we further put, with the positive square root,
\[\Phi(\varphi,\psi,d\varphi,d\psi)=\sqrt{Ed\varphi^2+2Fd\varphi d\psi+Gd\psi^2},\]
then we are to minimize the length integral
\[J=\int \Phi(\varphi,\psi,\varphi',\psi')dt.\]
The condition for a transversal position is
\[\Phi_{\varphi'}\delta\varphi+\Phi_{\psi'}\delta\psi=0,\quad (E\varphi'+F\psi')\delta\varphi+(F\varphi'+G\psi')\delta\psi=0,\]
which thus, when multiplied by \(dt\), coincides with the condition for a perpendicular intersection. The equations of the extremals, that is, of the \Example{26}geodesics, are easy to form.

\Sect{12}

The argument of \S~10 also gives necessary conditions for an extremum when the integrand depends on the limits of integration, that is, when the integral \NFolio{K}{36}\[J=\int_0^1 F(x,y,x',y',x_0,y_0,x_1,y_1)dt\]
is to be made an extremum under the \Example{4}equations of condition
\[g_{\mathfrak{a}}(x_0,y_0,x_1,y_1)=0. \tag{19}\]
We assume here that \(F\) is regular at the points in question with respect to its last four arguments as well, and that \(g_{\mathfrak{a}}\) is regular there too. Then obviously
\[\begin{split} J+\Delta J ={}&\int_0^1 F(x+\delta x,y+\delta y,x'+\delta x',y'+\delta y',x_0+\delta x_0,\ldots,y_1+\delta y_1)dt. \end{split}\]
If we first vary the curve so as to keep the end points fixed, we find, as in \S~10, that the required curve must be an extremal of the integral \(J\) when \(x_0\) and \(y_0\), \(x_1\) and \(y_1\) are treated as constants in it. From the equations of the extremals it then follows that
\[\int_0^1 dt(F_x\delta x+F_y\delta y+F_{x'}\delta x'+F_{y'}\delta y')=\bigl. F_{x'}\delta x+F_{y'}\delta y\bigr|_0^1,\]
and the expression above for \(\Delta J\) becomes
\[\Delta J=\bigl. F_{x'}\delta x+F_{y'}\delta y\bigr|_0^1+\delta x_0\int_0^1 F_{x_0}dt+\cdots+\delta y_1\int_0^1 F_{y_1}dt\]
\[{}+\int_0^1dt[\delta x,\ldots \delta y',\delta x_0,\ldots \delta y_1]_2.\]
Thus if we make the particular choice of \(\delta x\), \(\delta y\) used in \S~10, we find
\[\Delta J=\bigl. F_{x'}\delta x+F_{y'}\delta y\bigr|_0^1+\delta x_0\int_0^1 F_{x_0}dt+\cdots+\delta y_1\int_0^1 F_{y_1}dt\]
\[{}+[\delta x_0,\ldots,\delta y_1]_2.\]
If this quantity is to have a fixed sign for all sets of values \(\delta x_0\), \(\ldots\), \(\delta y_1\) compatible with equations (19), the general theorem of \S~7 shows that under the assumptions
\[\frac{\partial g_{\mathfrak{a}}}{\partial x_0}\delta x_0+\frac{\partial g_{\mathfrak{a}}}{\partial y_0}\delta y_0+\frac{\partial g_{\mathfrak{a}}}{\partial x_1}\delta x_1+\frac{\partial g_{\mathfrak{a}}}{\partial y_1}\delta y_1=0\]
the equation \NFolio{K}{37}\[\bigl. F_{x'}\delta x+F_{y'}\delta y\bigr|_0^1+\delta x_0\int_0^1 \frac{\partial F}{\partial x_0}dt+\cdots+\delta y_1\int_0^1 \frac{\partial F}{\partial y_1}dt=0\]
must hold.

\textbf{Problem VIII.} Find the \Example{7}brachistochrone in a vertical plane, that is, the curve that a point subject to gravity, if constrained to stay on it, traverses in the shortest time. Let the end points of the curve be given or free to move on given curves.

For the motion of a point of unit mass under gravity along a prescribed curve, assumed to be smooth, the equation of \Example{41}vis viva holds in the form
\[\frac{v^2}{2}=gx+\mathrm{const.},\]
where \(v\) is the speed, \(g\) the constant acceleration of gravity, and the \(+x\)-axis points vertically downward. If, then, the speed at the initial point 0 is \(v_0\), we have
\[\frac{v_0^2}{2}=gx_0+\mathrm{const.},\quad \frac{v^2}{2}=g(x-x_0)+\frac{v_0^2}{2},\]
or
\[v=\sqrt{2g(x-\alpha)},\quad \alpha=x_0-\frac{v_0^2}{2g},\]
and the time of descent, if \(ds\) is the element of arc of the required curve, is given by
\[J=\int\frac{ds}{v}=\int\frac{\sqrt{dx^2+dy^2}}{\sqrt{2g(x-\alpha)}}=\int\frac{dt\sqrt{x'^2+y'^2}}{\sqrt{2g(x-\alpha)}}=\int Fdt.\]
Since \(F\) is independent of \(y\), for the extremals of this integral we have
\[\sqrt{2g}F_{y'}=\frac{dy}{ds}\frac{1}{\sqrt{x-\alpha}}=c,\quad p=\frac{dy}{dx}=\sqrt{\frac{x-\alpha}{c^{-2}-(x-\alpha)}}, \tag{20}\]
and the first equation shows that the quantity \(c^2(x-\alpha)\) lies between 0 and 1. We can therefore put
\[c^2(x-\alpha)=\sin^2\frac{u}{2},\quad x-\alpha=a(1-\cos u),\quad 2ac^2=1;\]
equations (20) are then satisfied by taking
\[dy=a\sin u\sqrt{\frac{1-\cos u}{1+\cos u}}du=a(1-\cos u)du,\]
\[y=b+a(u-\sin u).\]
\NFolio{K}{38}The extremals are therefore \Example{9}cycloids generated by rolling a circle of arbitrary radius along the fixed horizontal line \(x=\alpha\).

Now let us make the problem more precise by prescribing the equations
\[g(x_0,y_0)=0,\quad h(x_1,y_1)=0,\]
that is, the point is to fall from one given curve to another, with neither end point prescribed. Let the initial speed \(v_0\), and hence \(\alpha\), be given in some way as a function of \(x_0\), \(y_0\); the natural special case will obviously be
\[v_0=0,\quad \alpha=x_0. \tag{21}\]
The general theory then shows that under the assumptions
\[\frac{\partial g}{\partial x_0}\delta x_0+\frac{\partial g}{\partial y_0}\delta y_0=0, \quad \frac{\partial h}{\partial x_1}\delta x_1+\frac{\partial h}{\partial y_1}\delta y_1=0 \tag{22}\]
the equation
\[\begin{split} 0={}&\left.\frac{x'}{\sqrt{x'^2+y'^2}}\frac{\delta x}{\sqrt{x-\alpha}}+\frac{y'}{\sqrt{x'^2+y'^2}}\frac{\delta y}{\sqrt{x-\alpha}}\right|_0^1\\ &+\delta x_0\int_0^1\frac{\partial}{\partial x_0}\left(\frac{\sqrt{x'^2+y'^2}}{\sqrt{x-\alpha}}\right)\cdot dt +\delta y_0\int_0^1\frac{\partial}{\partial y_0}\left(\frac{\sqrt{x'^2+y'^2}}{\sqrt{x-\alpha}}\right)\cdot dt \end{split} \tag{23}\]
holds, since \(F\) is independent of \(x_1\) and \(y_1\). If we first put \(\delta x_0=\delta y_0=0\), which is compatible with equations (22), we get
\[\bigl. x'\delta x+y'\delta y\bigr|^1=0,\]
that is, the curve \(h=0\) on which the end point 1 is to lie must be cut at right angles by the extremal.

Further, we have
\[\begin{split} \int_0^1\frac{\partial}{\partial x_0}\left(\frac{\sqrt{x'^2+y'^2}}{\sqrt{x-\alpha}}\right)\cdot dt ={}&\frac{\partial\alpha}{\partial x_0}\int_0^1\frac{1}{2}\frac{\sqrt{x'^2+y'^2}dt}{(\sqrt{x-\alpha})^3}\\ ={}&-\frac{\partial\alpha}{\partial x_0}\int_0^1\frac{\partial}{\partial x}\left(\frac{\sqrt{x'^2+y'^2}}{\sqrt{x-\alpha}}\right)\cdot dt. \end{split}\]
Now, since for the extremals the equation
\[P=F_x-F_{x'}'=0,\quad \frac{\partial F}{\partial x}dt=d\left(\frac{\partial F}{\partial x'}\right)\]
holds, \NFolio{K}{39}the expression we found can be written
\[-\frac{\partial\alpha}{\partial x_0}\left.\frac{x'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1 =\left.\frac{-x'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1\frac{\partial\alpha}{\partial x_0},\]
and equation (23), after the corresponding calculation for the coefficient of \(\delta y_0\), takes the following form:
\[\left.\frac{x'\delta x+y'\delta y}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1 -\left.\frac{x'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1\left(\frac{\partial\alpha}{\partial x_0}\delta x_0+\frac{\partial\alpha}{\partial y_0}\delta y_0\right)=0.\]
Under the particular assumption (21), this gives
\[\left.\frac{x'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|^1(\delta x_1-\delta x_0) +\left.\frac{y'\delta y}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1=0.\]
Now the first equation (20) gives
\[\left.\frac{y'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|_0^1=0,\]
so it follows that
\[\left.\frac{x'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|^1(\delta x_1-\delta x_0) +\left.\frac{y'}{\sqrt{x'^2+y'^2}\sqrt{x-\alpha}}\right|^1(\delta y_1-\delta y_0)=0.\]
If, then, we put \(\delta x_1=\delta y_1=0\), which does not conflict with equations (22), we get
\[\left.\frac{x'}{\sqrt{x'^2+y'^2}}\right|^1\delta x_0+ \left.\frac{y'}{\sqrt{x'^2+y'^2}}\right|^1\delta y_0=0,\]
that is, the tangent to the extremal at point 1 and the tangent at point 0 to the curve \(g=0\), the locus of the initial points, meet at right angles.

The assumption
\[\alpha=0,\quad v_0=\sqrt{2gx_0},\]
on the other hand, would imply that the extremal is perpendicular to both curves \(g=0\), \(h=0\).

\Sect{13}

The argument of \S~8 carries over directly to the case in which the integral
\[J=\int f\left(x,y,z\ldots \frac{dy}{dx},\frac{dz}{dx},\ldots\right)dx=\int F(x,y,z,\ldots,x',y',z',\ldots)dt,\]
whose integrand contains an arbitrary number, say \(m-1\), of unknown functions of \(x\), is to be made an extremum by suitably choosing those functions. In keeping with our earlier assumptions \NFolio{K}{40}about the nature of the required curve, we assume here that, along the required one-dimensional manifold in the region of the quantities \(x\), \(y\), \(z\), \(\ldots\), \(w\), all these quantities can be represented as continuous functions of \(t\) with continuous first and second derivatives. Then the particular variation used in \S~8 need only be written in the form
\[\delta x=\delta z=\cdots=\delta w=0,\quad \delta y=\varepsilon(t_3-t)^3(t-t_2)^3,\]
and in the notation of \S~6, letting \(x\), \(z\), \(\ldots\), \(w\) take the place of \(y\) in turn, we get the equations
\[P=Q=R=\cdots=W=0.\]

This argument needs to be modified if a number of finite equations of condition hold among \(x\), \(y\), \(z\), \(\ldots\), \(w\), say
\[g_{\mathfrak{a}}(x,y,z,\ldots,w)=0,\quad \mathfrak{a}=1,2,\ldots,n, \tag{24}\]
whose left sides are regular in the neighborhood of all sets of values under consideration. Then for the \(m\) variations we have the \(n\) relations
\[g_{\mathfrak{a}}(x+\delta x,\ldots,w+\delta w)=0,\]
\[\frac{\partial g_{\mathfrak{a}}}{\partial x}\delta x+\cdots+\frac{\partial g_{\mathfrak{a}}}{\partial w}\delta w+[\delta x,\ldots,\delta w]_2=0, \tag{25}\]
from which, as we shall assume, \(n\) variations can be expressed as power series in the remaining \(m-n\); we call the former the dependent variations and the latter the independent variations. If the latter, together with their first two derivatives, are continuous functions of \(t\) and contain a constant factor \(\varepsilon\), then the dependent variations too have the form \([\varepsilon]_1\). Now, taking \(l_{\mathfrak{a}}\) to be arbitrary quantities, we can infer from equations (25) that
\[\int_0^1 dt\left[l_{\mathfrak{a}}\left(\frac{\partial g_{\mathfrak{a}}}{\partial x}\delta x+\cdots+\frac{\partial g_{\mathfrak{a}}}{\partial w}\delta w\right)+[\delta x,\ldots,\delta w]_2\right]=0,\]
and thus by \S~6 that
\[\Delta J=\left. F_{x'}\delta x+\cdots+F_{w'}\delta w\right|_0^1+\int_0^1dt\left\{\delta x\left(P+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial x}\right)+\cdots \right.\]
\[\left.{}+\delta w\left(W+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial w}\right)\right\}+\int_0^1dt[\delta x,\delta x',\ldots,\delta w,\delta w']_2.\]
\NFolio{K}{41}If we choose the quantities \(l_{\mathfrak{a}}\) so that all the dependent variations drop out under the first integral sign on the right, we get as many linear equations as there are unknowns \(l_{\mathfrak{a}}\), namely \(n\), and by the assumptions on equations (24) their determinant does not vanish. If \(\delta x\), \(\delta y\) are among the independent variations, vary \(y\) as in \S~8, letting the other independent variations vanish. Then, with the stated choice of the quantities \(l_{\mathfrak{a}}\), we have
\[\Delta J=\varepsilon\int_2^3 dt\left(Q+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial y}\right)(t-t_2)^3(t_3-t)^3+[\varepsilon]_2,\]
and if this quantity is to have a fixed sign,
\[Q+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial y}=0.\]
We get the corresponding equations for all those quantities \(x\), \(y\), \(\ldots\), \(w\) whose variations are independent; for the others we have already set up these equations to determine the quantities \(l_{\mathfrak{a}}\).

Thus a necessary condition for the relation between the quantities \(x\), \(y\), \(\ldots\), \(w\) under consideration to make the integral \(J\) an extremum subject to conditions (24) is that there exist quantities \(l_{\mathfrak{a}}\) for which the equations
\[P+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial x}=0,\quad Q+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial y}=0,\ \ldots,\ W+\sum_{\mathfrak{a}} l_{\mathfrak{a}}\frac{\partial g_{\mathfrak{a}}}{\partial w}=0\]
hold.

\textbf{Problem VII (\S~11).} Let the equation of the given surface be
\[g(x,y,z)=0. \tag{26}\]
Then the integral for the arc is
\[J=\int_0^1\sqrt{dx^2+dy^2+dz^2}=\int_0^1ds,\]
and by \S~4 we have
\[\Delta J=\delta J+\int_0^1[\delta x,\delta y,\delta z,\delta x',\delta y',\delta z']_2dt\]
\[{}=\left.\frac{dx}{ds}\delta x+\frac{dy}{ds}\delta y+\frac{dz}{ds}\delta z\right|_0^1\]
\NFolio{K}{42}\[{}+\int_0^1\left\{\delta x\left(\frac{dx}{ds}\right)'+\delta y\left(\frac{dy}{ds}\right)'+\delta z\left(\frac{dz}{ds}\right)'+[\delta x,\ldots,\delta z']_2\right\}dt\text{\Sic{K-81}}.\]
On the other hand, equation (26) gives
\[0=\int_0^1\left\{\frac{\partial g}{\partial x}\delta x+\frac{\partial g}{\partial y}\delta y+\frac{\partial g}{\partial z}\delta z+[\delta x,\delta y,\delta z]_2\right\}l\,dt,\]
so in general
\[\begin{split} \Delta J={}&\left.\frac{dx}{ds}\delta x+\cdots\right|_0^1+\int_0^1dt\left\{\delta x\left[\left(\frac{dx}{ds}\right)'+l\frac{\partial g}{\partial x}\right] \right.\\ &+\delta y\left[\left(\frac{dy}{ds}\right)'+l\frac{\partial g}{\partial y}\right] +\delta z\left[\left(\frac{dz}{ds}\right)'+l\frac{\partial g}{\partial z}\right] +[\delta x,\ldots,\delta z']_2\Bigg\}. \end{split}\]
If, then, we take \(\delta z\) as the dependent variation and determine \(l\) by the equation
\[\left(\frac{dz}{ds}\right)'+l\frac{\partial g}{\partial z}=0,\]
we get the further equations
\[\left(\frac{dy}{ds}\right)'+l\frac{\partial g}{\partial y}=0,\quad \left(\frac{dx}{ds}\right)'+l\frac{\partial g}{\partial x}=0.\]
If \(\nu\) is the principal normal to the required curve and \(n\) the normal to the surface (26), the first terms on the left of these three equations are proportional to \(\cos(\nu x)\), \(\cos(\nu y)\), \(\cos(\nu z)\), and the second terms to \(\cos(nx)\), \(\cos(ny)\), \(\cos(nz)\); hence the lines \(n\) and \(\nu\) coincide.

\setcounter{footnote}{0}\PaperStart{4}{Sufficient conditions for the extremum in the simplest problem}
\NFolio{K}{43}\PartTitle{Third Section.}{Sufficient conditions for the extremum in the simplest problem}

\Sect{14}

Let the equations
\[x=\xi(t,a),\quad y=\eta(t,a) \tag{27}\]
represent a \Example{59}family of extremals of the integral
\[J=\int F(x,y,x',y')dt=\int f(x,y,p)dx.\]
For pairs of arguments \((t,a)\) in a region \((\mathfrak{A})\) defined by the inequalities
\[\tau\leqq t\leqq T,\quad |a-a_0|\leqq \gamma,\]
let the functions \(\xi,\eta\) be regular, the quantity
\[x'^2+y'^2=\xi_t^2+\eta_t^2\]
nonzero, and the function \(F\) regular at the points \((x,y,x'\,y')\)\Sic{K-12} defined by all the elements of the curves (27). In particular, as \(t\) runs from \(\tau\) to \(T\), let the equations
\[x=\xi(t,a_0),\quad y=\eta(t,a_0)\]
define a regular piece of a particular extremal \(\mathfrak{C}\) that does not intersect itself, and let this piece be denoted by \(\mathfrak{B}\). Along it, then, distinct values of \(t\) correspond to distinct points, so that to each point there corresponds a uniquely determined pair \((t,a_0)\).

If we make the further assumption that the quantity
\[\Delta=\frac{\partial(\xi,\eta)}{\partial(t,a)}=\xi_t\eta_a\text{\Sic{K-13}}-\xi_a\eta_t\]
is nonzero in the region \((\mathfrak{A})\), then the pieces \NFolio{K}{44}of the curves (27) that correspond to this region together form what we shall call a \emph{\Example{22}field} of the arc \(\mathfrak{B}\), and are called the extremals of the field. Now if \((t_1,a_1)\) is any point in the interior of \((\mathfrak{A})\), and we set
\[x_1=\xi(t_1,a_1),\quad y_1=\eta(t_1,a_1),\]
the equations (27) can be put in the form
\[x-x_1=[t-t_1,a-a_1]_1, \quad y-y_1=[t-t_1,a-a_1]_1 \tag{28}\]
and, since \(\Delta(t_1,a_1)\) is the determinant of the linear terms on the right, solved for \(t-t_1\) and \(a-a_1\), giving the expressions
\[t-t_1=[x-x_1,y-y_1]_1, \quad a-a_1=[x-x_1,y-y_1]_1. \tag{29}\]
If in particular we set \(a_1=a_0\), then, as we noted, \(t_1\) is uniquely determined by the point \((x_1,y_1)\); the same is therefore true of the expansions (28) and their solutions (29). The latter define the quantities \(t,a\) as regular functions of the coordinates in a neighborhood of the point \((x_1,y_1)\); these quantities are therefore regular and single-valued throughout a certain region containing the arc \(\mathfrak{B}\), for example the surface \(\mathfrak{G}\) swept out by a circle of sufficiently small constant radius \(\rho\) as its center traces the arc \(\mathfrak{B}\). If \(\varepsilon\) is the least upper bound in this region of the quantities \(|t-t_1|\) and \(|a-a_0|\) defined by equations (29), then \(\varepsilon\) becomes infinitely small along with \(\rho\), so it can certainly be taken smaller than \(\gamma\). If we then restrict the extent of the field by setting \(\gamma=\varepsilon\), and replace the interval from \(\tau\) to \(T\) by the interval from \(\tau-\varepsilon\) to \(T+\varepsilon\), which leaves the properties of \((\mathfrak{A})\) intact if \(\varepsilon\) is small enough, then the region \(\mathfrak{G}\) is covered exactly once by the extremals of the field represented by equations (29). We will sometimes call the surface \(\mathfrak{G}\) a field of the arc \(\mathfrak{B}\), although strictly speaking it can be covered by different fields defined by equations (27).

Now let \(\mathfrak{C}_0\) be a regular curve in the interior of the field, traced by point 0, and let its equation be
\[g(x_0,y_0)=0.\]
In each of its positions, then, point 0 lies on a particular extremal of the field and thus uniquely determines a pair of values \(t_0,a\) for which the equations
\[x_0=\xi(t_0,a),\quad y_0=\eta(t_0,a)\]
\NFolio{K}{45}and hence also
\[g[\xi(t_0,a),\eta(t_0,a)]=0\]
hold. Let the pair of values \(t_{00},a_0\) correspond to the intersection of the curves \(\mathfrak{C}\) and \(\mathfrak{C}_0\), so that
\[g[\xi(t_{00},a_0),\eta(t_{00},a_0)]=0.\]
Since \(g,\xi,\eta\) are regular functions of their arguments, the preceding equation can then be written
\[[t_0-t_{00},a-a_0]_1=0,\]
and from it we find, in a neighborhood of the pair \(t_{00},a_0\), that
\[t_0-t_{00}=[a-a_0]_1,\]
provided the derivative of the left side with respect to \(t_0\) does not vanish at \(t_0=t_{00}\), \(a=a_0\). But this derivative is
\[\left.\frac{\partial}{\partial t}g[\xi(t,a),\eta(t,a)]\right|^0 =\left.g_x\xi_t+g_y\eta_t\right|^0,\]
so it can vanish only if one of the equations
\[p=\frac{\eta_t}{\xi_t}=-\frac{g_x}{g_y}, \quad q=\frac{\xi_t}{\eta_t}=-\frac{g_y}{g_x}\]
holds, that is, if the extremal of the field through point 0 is tangent to the curve \(\mathfrak{C}_0\) there. If we exclude this, the quantity \(t_0\) is a regular function of \(a\), so the integral
\[u=\int_{t_0}^{t}F(\xi,\eta,\xi_t,\eta_t)dt\]
is a function of \(t\) and \(a\) that is regular everywhere in the field. If we denote the point \((t,a)\) by 1, then in our notation
\[u=\int_0^1 Fdt=\overline{J}_{01};\]
from now on, the bar over \(J\) will indicate that the integral is taken along an extremal of the field.

Differentiating \(u\), and taking into account that the lower limit \(t_0\) depends on \(a\), we find
\[\frac{\partial u}{\partial t}=F(\xi,\eta,\xi_t,\eta_t)=\xi_tF_{x'}+\eta_tF_{y'}\]
and
\[\frac{\partial u}{\partial a} =-\left.F\right|^0\frac{dt_0}{da} +\int_{t_0}^{t}\frac{\partial F(\xi,\eta,\xi_t,\eta_t)}{\partial a}\,dt \tag{30}\]
\NFolio{K}{46}\[=-\left.F\right|^0\frac{dt_0}{da} +\int_{t_0}^{t}\left(F_x\xi_a+F_y\eta_a+F_{x'}\xi_{at}+F_{y'}\eta_{at}\right)dt\]
\[=-\left.F\right|^0\frac{dt_0}{da} +\left.F_{x'}\xi_a+F_{y'}\eta_a\right|_0^1 +\int_{t_0}^{t}\left[(F_x-F_{x'}')\xi_a+(F_y-F_{y'}')\eta_a\right]dt\text{\Sic{K-82}}. \tag{30}\]
The integral here vanishes, since setting \(x=\xi\), \(y=\eta\) gives an extremal; we are left, then, with
\[\frac{\partial u}{\partial a} =-\left.F\right|^0\frac{dt_0}{da} +\left.F_{x'}\xi_a+F_{y'}\eta_a\right|_0^1, \tag{31}\]
or, since \(F=x'F_{x'}+y'F_{y'}\),
\[\frac{\partial u}{\partial a} =\left.F_{x'}\xi_a+F_{y'}\eta_a\right|^1 -\left.F_{x'}\left(\xi_a+\xi_t\frac{dt_0}{da}\right) -F_{y'}\left(\eta_a+\eta_t\frac{dt_0}{da}\right)\right|^0.\]
If we set
\[Dx=\left.\xi_a+\xi_t\frac{dt_0}{da}\right|^0da, \quad Dy=\left.\eta_a+\eta_t\frac{dt_0}{da}\right|^0da,\]
these quantities are the differentials corresponding to motion along the curve \(\mathfrak{C}_0\), and we have
\[\frac{\partial u}{\partial a}da= \left.F_{x'}\xi_a+F_{y'}\eta_a\right|^1da -\left.F_{x'}Dx-F_{y'}Dy\right|^0. \tag{32}\]
In all these formulas, of course, \(\xi,\eta,\xi_t,\eta_t\) are the arguments of the functions \(F,F_{x'},F_{y'}\).

\Sect{15}

Since every regular function of \(t\) and \(a\) in the field can also be expressed as a regular function of \(x\) and \(y\), the same is true of the quantities
\[F_{x'}(\xi,\eta,\xi_t,\eta_t),\quad F_{y'}(\xi,\eta,\xi_t,\eta_t).\]
If they do not both vanish, the equation
\[F_{x'}(\xi,\eta,\xi_t,\eta_t)Dx+F_{y'}(\xi,\eta,\xi_t,\eta_t)Dy=0 \tag{33}\]
defines either \(Dy:Dx\) or its reciprocal as a regular function of \(x\) and \(y\); we thus get at the point in question a regular piece of curve \(\mathfrak{C}_0\) that the extremals of the field meet transversally. By the identity
\[x'F_{x'}+y'F_{y'}=F,\]
\NFolio{K}{47}however, the quantities \(F_{x'}\) and \(F_{y'}\) vanish simultaneously only where the quantity \(F\) vanishes too. If, as we shall assume, the latter is nonzero everywhere along the curve \(\mathfrak{C}\), we can draw the curve \(\mathfrak{C}_0\) from any point of the arc \(\mathfrak{B}\). Since \(a\) and \(t\) are regular functions of the coordinates, we can arrange, by restricting the curve \(\mathfrak{C}_0\) and the field if necessary, for each extremal of the field to meet the curve \(\mathfrak{C}_0\) a single time. Clearly there is then no contact between the extremals and \(\mathfrak{C}_0\), either: if there were, the equation
\[\xi_tDy-\eta_tDx=0\]
would hold, so by equation (33) the quantity \(F(\xi,\eta,\xi_t,\eta_t)\) would once again have to vanish, which does not happen on any extremal of the field if the field is sufficiently restricted.

Formula (32) now reduces simply to
\[\frac{\partial u}{\partial a}=\left.F_{x'}\xi_a+F_{y'}\eta_a\right|^1,\]
and from this, by (30), it follows that
\[\begin{split} du&=F_{x'}(\xi_tdt+\xi_a da)+F_{y'}(\eta_tdt+\eta_a da)\\ &=F_{x'}dx+F_{y'}dy, \end{split} \tag{34}\]
with the function symbols \(F_{x'}\), \(F_{y'}\) understood, as above, to take the arguments \(\xi,\eta,\xi_t,\eta_t\).

Under certain assumptions this equation still holds when the curve \(\mathfrak{C}_0\) shrinks to a point 0 through which all the extremals of the field pass. We then have the equations
\[x_0=\xi(t_0,a),\quad y_0=\eta(t_0,a),\]
where the value of \(t_0\) can differ from one extremal of the field to another. If, for example, this value is \(t_{00}\) for the curve \(\mathfrak{C}\), the functions \(\xi,\eta\) are regular at \((t_{00},a_0)\), and the quantity \(\xi_t^2+\eta_t^2\) is nonzero there too, then one of the last two equations gives \(t_0\) as a regular function of \(a\) satisfying the equations
\[\xi_t(t_0,a)\frac{dt_0}{da}+\xi_a(t_0,a)=0, \quad \eta_t(t_0,a)\frac{dt_0}{da}+\eta_a(t_0,a)=0. \tag{35}\]
It follows at once that
\[\Delta(t_0,a)=0,\]
so that point 0 itself no longer belongs to the field, and the arc \(\mathfrak{B}\) can approach it as closely as we like, but cannot reach it \NFolio{K}{48}without the extremals through that point ceasing to form a field of the arc \(\mathfrak{B}\) in the sense of the definition above. If we now set
\[u=\int_{t_0}^{t}F(\xi,\eta,\xi_t,\eta_t)dt\]
and assume that \(F\) is regular also in the elements of the extremals issuing from point 0, we get formula (31) just as above, and formulas (35) again give expression (34) for \(du\). In some problems, as special arguments show, this expression remains correct even when the assumptions just made for point 0 do not hold, for example when \(F\) and the extremals are singular there; the integral \(u\) must, of course, still make sense and have a finite value. In what follows we shall always assume that the validity of formula (34) can be established when we shrink \(\mathfrak{C}_0\) to a point.

Since the curve \(\mathfrak{C}_0\) can start at any point of the arc \(\mathfrak{B}\), the equation
\[du=F_{x'}dx+F_{y'}dy=0, \quad u=\text{const.}\]
defines at every point of the field a curve \(\mathfrak{C}_1\) of the same kind as \(\mathfrak{C}_0\), which the extremals of the field meet transversally at the variable point 1; when 0 and 1 belong to the same extremal of the field and the former point runs along the curve \(\mathfrak{C}_0\), the quantity \(\overline{J}_{01}\) is constant. \FigLine{\Fig{1}} Thus, if we mark off on the extremals of the field that meet the curve \(\mathfrak{C}_0\) transversally arcs 01 for which the integrals \(\overline{J}_{01}\) have the same value, the locus of the points 1 is again a regular curve that the extremals of the field meet transversally. (Cf. Fig. 1, in which, as in most of the later figures, the extremals appear as straight lines and the transversal position is indicated by intersection at right angles.)

We recognize in this result the generalization of Gauss's well-known theorem that a family of equal-length geodesic arcs perpendicular to the line containing their initial points \NFolio{K}{49}also meets the locus of their end points at right angles; for (\S~11) with geodesics the transversal and perpendicular positions coincide.

\Sect{16}

Let the integrand \(F(x,y,x',y')\) be regular and nonzero, say positive, either a) in all elements of the arc \(\mathfrak{B}\) corresponding to the direction of increasing \(t\), or b) in all line elements issuing in arbitrary directions from points of that arc. If the field is sufficiently restricted, the function \(F\) retains these properties in case a) for all elements issuing from points of the field that make a sufficiently small angle with the specified elements of the arc \(\mathfrak{B}\), and in case b) for all elements issuing from points of the field. For by \S~3 we can assume for each individual line element that
\[x'^2+y'^2=1, \quad x'=\cos\varphi, \quad y'=\sin\varphi;\]
then \(\varphi\) is the inclination of the element to the \(+x\)-axis, measured in the positive sense of rotation (\S~4), and \(F\) is a regular function of \(x,y,\varphi\) if \(F(x,y,x',y')\) is regular in the line element characterized by \(x,y,\varphi\). The assertion follows, since a function regular at a point retains that property in some neighborhood of the point.

Under the narrower assumption as well as under the wider one,
\[\frac{\partial u}{\partial t}=F(\xi,\eta,\xi_t,\eta_t)\]
is now nonzero within the field. Thus for every pair of values \((t,a)\) in the field, if the extremals of the field meet the curve \(\mathfrak{C}_0\) transversally as before, we can solve the equation
\[u=\int_{t_0}^{t}F(\xi,\eta,\xi_t,\eta_t)dt\]
for \(t\), and hence express \(x\) and \(y\) as well, as regular functions of \(u\) and \(a\). Since the \Example{24}functional determinant
\[\frac{\partial(t,a)}{\partial(u,a)}=1:\frac{\partial u}{\partial t}\]
is nonzero, so is \NFolio{K}{50}\[\frac{\partial(x,y)}{\partial(u,a)} =\frac{\partial(\xi,\eta)}{\partial(t,a)}\frac{\partial(t,a)}{\partial(u,a)} =\Delta:\frac{\partial u}{\partial t} =\frac{\Delta}{F(\xi,\eta,\xi_t,\eta_t)}. \tag{36}\]
If we introduce the expressions for \(x\) and \(y\) in terms of \(u\) and \(a\) into the function \(F(x,y,dx,dy)\), and set
\[v=a, \quad \frac{dv}{du}=s,\]
let the result be
\[F(x,y,dx,dy)=G(u,v,du,dv)=g(u,v,s)du\]
and
\[J=\int G(u,v,u',v')dt.\]
Then \(G\) is regular in the same line elements as \(F\), and by \S~5 so is \(g(u,v,s)\), as long as \(du\) does not vanish.

Along the extremals of the field we now have
\[v=a=\text{const.},\quad s=0,\]
and since \(F\) is positive, \(u\) increases in the direction of increasing \(t\); thus
\[u=\int_0^1G(u,v,du,0)=\int_0^1g(u,v,0)du,\]
where the function \(g\) is to be formed for a positive value of \(du\). Differentiating with respect to \(u\), and bearing in mind that 0, as the intersection of the curve \(\mathfrak{C}_0\) and a line \(v=\text{const.}\), is independent of \(u\), we find the identity
\[1=g(u,v,0),\]
or, for \(du>0\),
\[G(u,v,du,0)=du.\]

We can determine something more about the function \(g\) by expressing in the variables \(u,v\) the fact that, by \S~15, all lines \(u=\text{const.}\) are met transversally by the extremals \(v=\text{const.}\) For if the sets of values
\[x,y,x',y';\quad u,v,u',v',\]
in which the derivatives are taken with respect to an arbitrary parameter, represent the same line element, then the identities
\[F(x,y,x',y')=G(u,v,u',v'),\]
\[x'=x_u u'+x_v v',\quad y'=y_u u'+y_v v',\]
and
\[u'=u_xx'+u_yy',\quad v'=v_xx'+v_yy'\]
hold, and we can differentiate the first of them with respect to \(x'\) and \(y'\). This gives \NFolio{K}{51}\[F_{x'}=G_{u'}\frac{\partial u'}{\partial x'}+G_{v'}\frac{\partial v'}{\partial x'} =u_xG_{u'}+v_xG_{v'}, \quad F_{y'}=u_yG_{u'}+v_yG_{v'}.\]
On the other hand, for motion in an arbitrary direction we have
\[Dx=x_uDu+x_vDv, \quad Dy=y_uDu+y_vDv,\]
so the identity
\[F_{x'}Dx+F_{y'}Dy =\{G_{u'}(u_xx_u+u_yy_u)+G_{v'}(v_xx_u+v_yy_u)\}Du+\cdots\]
follows, or, since clearly
\[\frac{\partial u}{\partial u}=u_xx_u+u_yy_u=1, \quad \frac{\partial v}{\partial u}=v_xx_u+v_yy_u=0\]
and two more such equations hold, the identity
\[F_{x'}Dx+F_{y'}Dy=G_{u'}Du+G_{v'}Dv.\]
By \S~15 this quantity vanishes when \(D\) denotes motion along the curve \(u=\text{const.}\) and the derivatives refer to the extremals of the field. The equation
\[G_{u'}Du+G_{v'}Dv=(g-sg_s)Du+g_sDv=0\]
must therefore be satisfied when we take \(s=0\), \(Du=0\), and it follows that
\[g_s(u,v,0)=0.\]
In view of the value we found for \(g(u,v,0)\), the Taylor expansion of the function \(g\) thus has, with \(\theta\) in the interval from 0 to \(+1\), the form
\[g(u,v,s)=1+\frac{s^2}{2}g_{ss}(u,v,\theta s). \tag{37}\]
Under assumption a) this equation holds as long as \(|s|\) does not exceed a certain positive quantity, but under assumption b) it holds for every finite value of \(s\). Clearly the argument so far remains valid when \(\mathfrak{C}_0\) degenerates into a point.

\FigLine{\Fig{2}}

Now (Fig. 2) let 12 be an arbitrary arc \(\mathfrak{B}\) belonging to the field, let 0 be, as before, the intersection of the extremal \(\mathfrak{C}\) containing it with \(\mathfrak{C}_0\), and let 3 be a fixed point of the latter curve joined to 2 by a curve \(\mathfrak{L}\). This curve is not to leave the field; along it let \(x,y\) be functions of a parameter \(\tau\) increasing in the direction of integration such that the integral \NFolio{K}{52}\[J_{32}=\int_{\tau_3}^{\tau_2}F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)d\tau =\int_{\tau_3}^{\tau_2}G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right)d\tau\]
has a definite finite value and the equation
\[\int_{\tau_3}^{\tau_2}\frac{du}{d\tau}d\tau =\left.u\right|_3^2 =\left.u\right|_0^2 \tag{38}\]
holds. Then clearly
\[J_{32}-\overline{J}_{02} =\int_3^2\left[G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right)-\frac{du}{d\tau}\right]d\tau; \tag{39}\]
whenever \(\frac{du}{d\tau}\) is positive, the integrand can be written, by (37), as
\[\frac{s^2}{2}g_{ss}(u,v,\theta s)\frac{du}{d\tau}. \tag{40}\]
If \(\frac{du}{d\tau}\) is negative or zero, the integrand is positive, as is \(G\).

To decide the sign of this integral, we need not form the function \(g\), which would often be difficult, but can start from the linear relations above between \(x',y',u',v'\). Applying them twice gives
\[\frac{\partial^2G}{\partial v'^2}=G_{v'v'}=F_{x'x'}x_v^2+2F_{x'y'}x_vy_v+F_{y'y'}y_v^2.\]
Now differentiating the identity
\[F=x'F_{x'}+y'F_{y'}\]
with respect to \(x'\) and \(y'\) gives
\[x'F_{x'x'}+y'F_{x'y'}=x'F_{y'x'}+y'F_{y'y'}=0.\]
Since \(x'\) and \(y'\) do not both vanish, one of the quantities
\[F_{x'x'}:y'^2, \quad F_{y'y'}:x'^2\]
must have a finite value \(F_1(x,y,x',y')\) for which the equations
\[F_{x'x'}=F_1y'^2, \quad F_{x'y'}=-x'y'F_1, \quad F_{y'y'}=x'^2F_1, \quad F_1dt=\frac{f_{pp}dx}{x'^4}\]
hold. Substituting these values into the expression for \(G_{v'v'}\) gives \NFolio{K}{53}\[G_{v'v'}=F_1(x_vy'-y_vx')^2,\]
and since
\[G=u'g\left(u,v,\frac{v'}{u'}\right),\]
it follows for nonzero \(u'\) that
\[\frac{g_{ss}(u,v,s)}{u'}=F_1(x_vy'-y_vx')^2,\]
or, by the linear equations relating \(x',y'\) and \(u',v'\), that
\[\frac{g_{ss}(u,v,s)}{u'}=F_1\cdot(x_vy_u-x_uy_v)^2u'^2.\]
By (36), the factor in parentheses on the right is nonzero.

Let us now assume in each of cases a) and b) that \(F_1\) has a constant sign and does not vanish in the very line elements in which \(F\) is regular in that case. An argument like the one at the beginning of this section shows that we need assume this property of \(F_1\) in case a) only for the elements of the arc \(\mathfrak{B}\), and in case b) only for the elements issuing from its points. Along this arc \(s=0\); if, then, \(|s|\) does not exceed a certain constant along the curve \(\mathfrak{L}\), the quantities
\[g_{ss}(u,v,\theta s), \quad \int\frac{s^2}{2}g_{ss}(u,v,\theta s)du\]
have the same sign as \(F_1\) under assumption a), and \(u'\) always remains positive. The quantity
\[G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right)-\frac{du}{d\tau} \tag{41}\]
can always be written in the form (40) and likewise has the same sign as \(F_1\). If, on the other hand, \(\frac{du}{d\tau}\) ceases to be positive in places, we introduce assumption b); then for \(u'>0\) we have the equation
\[G(u,v,u',v')-u'=\frac{s^2}{2}g_{ss}(u,v,\theta s)u' =\frac{v'^2}{2u'}g_{ss}(u,v,\theta s).\]
If, then, the line element \((u,v,u',v')\) turns about a fixed point and \(u'\) tends to zero from the positive side, the left side approaches the limit \(G(u,v,0,v')\), while the right side has the sign of \(F_1\). That sign \NFolio{K}{54}must therefore agree with that of the integrand \(G\) or \(F\), which we assume to be positive; that is, \(F_1\) is positive too. Thus for positive values of \(\frac{du}{d\tau}\), the quantity (41) is positive, vanishing only for \(s=0\); for negative or zero values of \(\frac{du}{d\tau}\) it is plainly positive. The same therefore holds for the difference \(J_{32}-\overline{J}_{02}\), provided equation (38) holds and the integral representation (39) makes sense.

\Sect{17}

To make the notion of an extremum more precise, we must specify the whole class of curves we intend to bring into the comparison. The general idea of an extremum leads us first to compare nearby curves; to say what it means for them to be nearby, we introduce the following definitions. If 12 is an arbitrary plane arc and the arc \(\mathfrak{L}\) lies wholly inside the surface covered by a circle of constant radius \(\rho\) whose center traces the arc 12, then we say that all curves \(\mathfrak{L}\) for which the corresponding quantities \(\rho\) do not exceed a certain constant belong to a wider neighborhood of the arc 12. If there is also a positive constant \(\rho_1\) such that each tangent to the arc \(\mathfrak{L}\) makes an angle less than \(\rho_1\) with at least one tangent to the arc 12 whose point of contact is less than \(\rho\) from its own, we say that the arc \(\mathfrak{L}\) lies in a narrower neighborhood of the arc 12 whenever \(\rho\) and \(\rho_1\) remain below certain constants. These definitions clearly carry over at once to space curves. Further, if the difference between the integrals \(J\) taken along the two arcs has a constant sign whenever \(\mathfrak{L}\) lies in a wider neighborhood of the arc 12, we say that the arc 12 gives a \emph{\Example{63}strong extremum} of the integral \(J\). If, on the other hand, that difference has a fixed sign only when \(\mathfrak{L}\) lies in a narrower neighborhood of 12, we say there is a \emph{\Example{61}weak extremum}. In the latter case, clearly, we have brought a narrower range of curves \(\mathfrak{L}\) into comparison with the arc 12 than in the former.

To prove that there is an extremum, however, we must assume certain continuity properties for the curves \(\mathfrak{L}\), \NFolio{K}{55}which amount essentially to this: along these curves, integrals of the form \(J\) can be formed and handled by the ordinary rules of calculus. To state these properties precisely, consider in general a function \(\varphi(\tau)\) having the following properties on an interval \(\mathfrak{J}\) with arbitrary bounds. Let it be continuous, and let the quotient
\[\frac{\varphi(\tau+\varepsilon)-\varphi(\tau)}{\varepsilon}\]
approach a definite finite limit \(\varphi'(\tau)\) for every value of \(\tau\) as \(\varepsilon\) tends to zero through positive values. We need not rule out the possibility that the quotient
\[\frac{\varphi(\tau-\varepsilon)-\varphi(\tau)}{-\varepsilon}\]
approaches a different limit or none at all. We call the quantity \(\varphi'(\tau)\), as it has sometimes been called, the right-hand derivative. The theorem for the ordinary derivative holds for it too: the continuous function \(\varphi(\tau)\) must be constant on the interval from \(\tau_0\) to \(\tau_1\) if its right-hand derivative has the definite value zero everywhere on that interval. For if we set
\[\psi(\tau)=\varphi(\tau)+\alpha(\tau-\tau_0), \quad \theta(\tau)=\varphi(\tau)-\alpha(\tau-\tau_0)\]
and take \(\alpha\) to be a positive constant, then \(\psi(\tau)\) has right-hand derivative \(\alpha\) and \(\theta(\tau)\) has right-hand derivative \(-\alpha\); the former function therefore increases and the latter decreases between \(\tau_0\) and \(\tau_1\), so that if \(\tau_1>\tau_0\), the inequalities
\[\psi(\tau_1)>\psi(\tau_0), \quad \theta(\tau_1)<\theta(\tau_0),\]
\[\varphi(\tau_1)+\alpha(\tau_1-\tau_0)>\varphi(\tau_0), \quad \varphi(\tau_1)-\alpha(\tau_1-\tau_0)<\varphi(\tau_0),\]
and
\[\alpha(\tau_1-\tau_0)>\varphi(\tau_0)-\varphi(\tau_1)>-\alpha(\tau_1-\tau_0)\]
hold. Since \(\alpha\) can be arbitrarily small, the last of these gives \(\varphi(\tau_1)=\varphi(\tau_0)\), which proves the assertion.

Apart from this special case, let the function \(\varphi'(\tau)\) have the following property. Let its oscillation in any interval be the least upper bound of the absolute differences between any two values the function takes in that interval. Assume that the total length of all the parts of the interval \(\mathfrak{J}\) in which the oscillation of \(\varphi'(\tau)\) exceeds a positive constant \NFolio{K}{56}can always be made infinitely small. Then, by Riemann, the function \(\varphi'(\tau)\) is integrable, and the integral
\[\Phi(\tau)=\int_{\tau_0}^{\tau}\varphi'(\tau)d\tau,\]
whose interval of integration is part of \(\mathfrak{J}\), is a finite, continuous function of \(\tau\). We assume further that, for positive \(\varepsilon\),
\[\lim_{\varepsilon=0}\varphi'(\tau+\varepsilon)=\varphi'(\tau).\]
This restricts the discontinuities of the function \(\varphi'(\tau)\) in a certain way, but it is still possible, for example, for infinitely many other points of discontinuity to lie arbitrarily close to one such point. Under this assumption the quantity \(\varphi'(\tau)\) is positive over a finite interval if it is positive at a single point. Further, for \(\varepsilon>0\) we have
\[\Phi(\tau+\varepsilon)-\Phi(\tau) =\int_{\tau}^{\tau+\varepsilon}\varphi'(\tau)d\tau=M\varepsilon,\]
where \(M\) lies between the least upper and greatest lower bounds of the values that \(\varphi'(\tau)\) takes between \(\tau\) and \(\tau+\varepsilon\); by the preceding equation, \(M\) tends to \(\varphi'(\tau)\) as \(\varepsilon\) vanishes. The quantity \(\Phi(\tau)\) therefore has the right-hand derivative
\[\Phi'(\tau)=\varphi'(\tau),\]
the difference \(\Phi(\tau)-\varphi(\tau)\) is constant, and since \(\Phi(\tau_0)\) vanishes, we have
\[\Phi(\tau)=\varphi(\tau)-\varphi(\tau_0)=\int_{\tau_0}^{\tau}\varphi'(\tau)d\tau.\]
Thus the usual fundamental relation between differentiation and integration holds when we take differentiation to mean taking right-hand derivatives.

Now let \(x\) and \(y\) along the curve \(\mathfrak{L}\) be functions of the parameter \(\tau\) with the properties of the function \(\varphi(\tau)\), so that they have integrable right-hand derivatives, which we denote by the usual differential symbols; the sum
\[\left(\frac{dx}{d\tau}\right)^2+ \left(\frac{dy}{d\tau}\right)^2\]
is always to stay above a positive constant. Since \(\varphi'(\tau)\) need not be continuous, this by no means rules out the possibility that the \NFolio{K}{57}curve \(\mathfrak{L}\) has finitely or infinitely many \Example{12}corners; but at every point it has a definite direction, corresponding to increasing values of \(\tau\). If \(\mathfrak{L}\) lies in a sufficiently restricted, narrower or wider neighborhood of the arc \(\mathfrak{B}\), according as assumption a) or b) of the preceding section applies, then in the first case every set of values

\[\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
differs arbitrarily little from one that represents an element of the curve \(\mathfrak{C}\); in the second case \(F\) is regular for line elements in any direction issuing from points of the field; in both cases, then, the same holds for every set of values defined by the curve \(\mathfrak{L}\)

\[\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\]
and over a variable interval of the argument \(\tau\) the oscillation of the quantity

\[F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
becomes infinitely small along with the oscillation over the same interval of the quantities

\[\frac{dx}{d\tau},\quad \frac{dy}{d\tau}.\]
If we further set
\[F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)=\Theta(\tau),\]
then for \(\varepsilon>0\) we plainly have
\[\Theta(\tau)=\lim_{\varepsilon=0}\Theta(\tau+\varepsilon),\]
since an equation of this kind holds for \(\frac{dx}{d\tau}\) and \(\frac{dy}{d\tau}\); so \(\Theta(\tau)\) has all the properties assumed above for \(\varphi'(\tau)\), is integrable, and gives the equation
\[\frac{d}{d\tau}\int_{\tau_0}^{\tau}\Theta(\tau)d\tau =\frac{d}{d\tau}\int_{\tau_0}^{\tau}F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\text{\Sic{K-14}} =F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\]
in accordance with the usual rules of integral calculus. If \(\Phi(x,y)\) is a regular function of the coordinates along the curve \(\mathfrak{L}\), the quantity
\[\frac{d\Phi}{d\tau}=\Phi_x\frac{dx}{d\tau}+\Phi_y\frac{dy}{d\tau}\]
has the same properties as \(F\); applying these remarks to the quantities \(u,v\), which are regular functions of the coordinates, we find that the quantities \NFolio{K}{58}\[G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right), \quad \frac{du}{d\tau},\quad \frac{dv}{d\tau}\]
also have the properties of \(\varphi'(\tau)\), and in particular that the difference of the first two quantities is positive along a finite stretch if it is positive at a single point. It follows as well that equations (38), (39) hold under the assumptions we have made if we always take the sign for differentiation with respect to \(\tau\) to refer to right-hand derivatives. This is quite natural in forming \(J_{32}\), since we integrate in the direction of increasing \(\tau\).

On the basis of these considerations we must now prove rigorously that the quantity
\[J_{32}-\overline{J}_{02} =\int_3^2\left[G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right)-\frac{du}{d\tau}\right]d\tau\]
has the same sign as \(F_1\) and vanishes only when the curves \(\mathfrak{L}\) and \(\mathfrak{B}\) coincide completely. In case a) this is immediately clear, since throughout the interval of integration the integrand can be replaced by
\[\frac{s^2}{2}g_{ss}(u,v,\theta s)\frac{du}{d\tau}, \tag{42}\]
and by assumption the quantity \(g_{ss}du\) does not vanish. In case b) the integrand is never negative either, and if \(J_{32}-\overline{J}_{02}\) is to vanish, the quantity \(\frac{dv}{d\tau}\) certainly cannot be nonzero where \(\frac{du}{d\tau}\) is positive; for in that case the integrand can again be written in the form (42), and so is positive. But if \(\frac{du}{d\tau}\) is negative at any point, the integrand in the above integral is again positive; and since, as noted above, it stays positive along a finite stretch if it is positive at a single point, the integral \(J_{32}-\overline{J}_{02}\) can certainly vanish only if \(v\) is constant along the curve \(\mathfrak{L}\), so that this curve coincides with \(\mathfrak{B}\).

This completes the proof of the extremum, whether we compare the arc 02 with all arcs having the same end points or with all those leading from the curve \(\mathfrak{C}_0\) to point 2. But if the curve \(\mathfrak{C}_0\) shrinks to \NFolio{K}{59}point 0, so that all the extremals of the field pass through it, we must also assume explicitly that the curve \(\mathfrak{L}\) stays within the region covered just once by the extremals of the field (Fig. 3). We can ensure this, for example, by requiring all the curves \(\mathfrak{L}\) to have an arbitrarily small, fixed piece 01 in common with the curve \(\mathfrak{C}\) (Fig. 4); then we have \FigLine{\Fig{3}\hfil \Fig{4}}
\[J_{32}-\overline{J}_{02}=J_{02}-\overline{J}_{02}=\overline{J}_{01}+J_{12}-\overline{J}_{02}=J_{12}-\overline{J}_{12},\]
and for the arc 12 the extremum is secured in comparison with all arcs with the same end points, in the unrestricted sense of the definitions above. This holds even when the extremals become singular at point 0, provided the assumptions stated for this case in \S~15 hold. Finally, it is easy to see that the argument does not change if we allow point 2, as the end point of the arc \(\mathfrak{L}\), to vary on a curve \(\mathfrak{C}_2\) that the extremals of the field meet transversally, while point 0 is held fixed, so that, contrary to our assumption up to now, the direction of integration leads from the fixed point to the fixed curve.

In \S~16 we restricted the extent of the field within which the curves \(\mathfrak{L}\) must run so that assumptions a) and b) could be carried over from points or elements of the arc \(\mathfrak{C}\) to all the extremals of the field; we did the same in \S~15 to ensure that the curves \(u=\text{const.}\) remain regular and meet each extremal of the field only once. If these properties, which can always be secured by restricting the field, can in a particular problem be established for a given field of finite extent, then our argument applies to every curve \(\mathfrak{L}\) that runs in this field and gives more than a proof of the extremum; for the extremum is already secured once we have constructed a field, however small its extent.

\NFolio{K}{60}We sum up the most important results as follows. 1. Jacobi's condition. Let a nowhere singular piece of an extremal, with end points 0 and 2, be surrounded by a field. 2. \Example{42}Legendre's condition. Either a) for all elements of the arc 02, traversed in the direction from 0 to 2, or b) for all line elements issuing from points of that arc, let the quantity \(F_1\) or \(f_{pp}dx\) have a fixed sign without vanishing, and let \(F\) be regular and nonzero. Then the arc 02 gives an extremum of the integral \(J\), both in comparison with all curves \(\mathfrak{L}\) with the same end points and with all those leading to point 2 from the curve \(\mathfrak{C}_0\), which starts at point 0 and is met transversally by the extremals of the field. A strong or weak extremum is secured according as assumption b) or a) is made; a maximum or a minimum occurs according as \(F_1\) is negative or positive.

\Sect{18}

\textbf{Examples. Problem I (\S~9).} Here we have
\[Fdt=\sqrt{x'^2+y'^2}\,dt;\]
the square root is positive, so we have
\[y'^2F_1=F_{x'x'}=\frac{\partial}{\partial x'} \left(\frac{x'}{\sqrt{x'^2+y'^2}}\right) =\frac{y'^2}{\left(\sqrt{x'^2+y'^2}\right)^3}\]
and
\[F_1=\left(\frac{1}{\sqrt{x'^2+y'^2}}\right)^3,\]
again with a positive square root. Further,
\[Fdt=f\,dx,\quad f=\sqrt{1+p^2},\quad f_{pp}=\left(\frac{1}{\sqrt{1+p^2}}\right)^3,\]
where the square root has the sign of \(dx\), so that for every element of arc \(f_{pp}dx\) is positive, just as \(F_1\) is. Thus Legendre's sign condition for a strong minimum is satisfied.

To find out whether a straight segment 12 gives the shortest line between 1 and 2, suppose (Fig. 5) that \(\mathfrak{L}\) is any line 12 with the continuity properties specified in \S~17, giving the arc integral \(J_{12}\); the length \NFolio{K}{61}of the segment 12 is \(\overline{J}_{12}\). Further, let 0 be a point of the straight line 12 that does not belong to the line \(\mathfrak{L}\) and lies outside the segment 12. Take it as the origin of rectangular and polar coordinates, setting
\[x=t\cos v,\quad y=t\sin v\]
and choosing the constants \(\alpha,\beta\) so that
\[0<\alpha<\beta\]
and the curve \(\mathfrak{L}\) lies entirely in the interior of the annulus between the circles \(t=\alpha\), \(t=\beta\). This region, which is covered exactly once by the extremals \(v=\text{const.}\), can be taken as a field for the straight segment 12, since the quantity
\[\frac{\partial(x,y)}{\partial(t,v)} = \begin{vmatrix} \cos v & \sin v\\ -t\sin v & t\cos v \end{vmatrix} =t\]
does not vanish in it. \FigLine{\Fig{5}} The curves \(\mathfrak{C}_0\) of the general theory correspond to the circles \(t=\text{const.}\), each of which meets each extremal of the field at one point; \(u\) is the length along a straight line \(v=\text{const.}\) measured from the circle \(t=\alpha\), so we have
\[u+\alpha=t,\quad Fdt=\sqrt{dt^2+t^2dv^2}=\sqrt{du^2+(u+\alpha)^2dv^2} =G(u,v,du,dv),\]
\[g(u,v,s)=\sqrt{1+(u+\alpha)^2s^2},\]
where this last square root is positive too, since the expression \(g\) is formed only in the case \(du>0\). In the difference
\[J_{12}-\overline{J}_{12} = \int_{\tau_1}^{\tau_2} \left[ G\left(u,v,\frac{du}{d\tau},\frac{dv}{d\tau}\right) -\frac{du}{d\tau} \right]d\tau\]
the integrand is positive of itself as soon as \(\frac{du}{d\tau}\) is negative or vanishes, which characterizes the parts of the curve \(\mathfrak{L}\) in which the radius \(t\) decreases. If \(\frac{du}{d\tau}\) is positive, the integrand can be written as \NFolio{K}{62}\[\sqrt{1+(u+\alpha)^2s^2}-1\text{\Sic{K-83}},\]
so it too is nonnegative and vanishes only for \(s=0\). If at any point \(s\) were nonzero or the integrand positive, then by \S~17 the same would hold for a finite stretch of the curve \(\mathfrak{L}\), so the difference \(\overline{J}_{12}-J_{12}\) could vanish only if \(du\) were positive and \(s=0\) everywhere. Apart from this case we plainly have
\[J_{12}>\overline{J}_{12},\]
which proves the strong minimum, and more besides.

Next let \(\mathfrak{C}_1\) be any curve traced by point 1, so that \(x_1,y_1\) are regular functions of a parameter \(v\), and let \(n\) be the direction of the normal, which is to the direction of increasing \(v\) as the \(+y\)-axis is to the \(+x\)-axis; if we then set
\[x=\xi(t,v)=x_1+t\cos(nx),\quad y=\eta(t,v)=y_1+t\cos(ny),\]
\(v=\text{const.}\) is a normal to the curve \(\mathfrak{C}_1\), and we have
\[\Delta=\frac{\partial(\xi,\eta)}{\partial(t,v)} = \begin{vmatrix} \cos(nx) & \dfrac{dx_1}{dv}+t\,\dfrac{d\cos(nx)}{dv}\\[6pt] \cos(ny) & \dfrac{dy_1}{dv}+t\,\dfrac{d\cos(ny)}{dv} \end{vmatrix}.\]
If in particular \(v\) is arc length on the curve \(\mathfrak{C}_1\), we have
\[\cos(nx)=-\frac{dy_1}{dv},\quad \cos(ny)=\frac{dx_1}{dv},\]
\[\Delta=-1+t\left( \frac{dx_1}{dv}\frac{d^2y_1}{dv^2} -\frac{dy_1}{dv}\frac{d^2x_1}{dv^2} \right) =-1+\frac{t}{r},\]
where \(r\) is the \Example{40}radius of curvature at point 1, taken positive or negative according as the center of curvature lies in the direction \(n\) or in the opposite direction.

Now suppose that on some normal \(v=\text{const.}\) the direction from 1 to point 2 agrees with \(n\), so that \(t_2\) is positive. Then the straight segment 12, whose length is \(t_2\), can be surrounded by a field in which \(\Delta\) does not vanish if either \(r\) is negative or the inequality
\[0<t_2<r\]
holds, that is, whenever the segment 12 does not contain the center of curvature at point 1 (Fig. 6). The extremals \NFolio{K}{63}of the field are the normals \(v=\text{const.}\), which meet the curve \(\mathfrak{C}_1\) transversally. The general theory thus shows that the straight segment 12 gives a strong minimum of the distance between \(\mathfrak{C}_1\) and point 2, and is shorter than any line \(\mathfrak{L}\) in the field with the continuity properties described above that leads from the curve \(\mathfrak{C}_1\) to point 2. The quantity \(u\) is the normal distance from the curve \(\mathfrak{C}_1\); we easily find the formula \FigLine{\Fig{6}}
\[\sqrt{dx^2+dy^2} = \sqrt{du^2+(u-r)^2dv^2} =G(u,v,du,dv)\text{\Sic{K-84}},\]
from which we can draw the same conclusions as from the earlier transformation of the element of arc.

\textbf{Problem III (\S~9).} If in the \(wy\)-plane \(\mathfrak{L}\) is any line of length \(l\) drawn from point 0 through the half-plane \(y>0\) to the \(w\)-axis, and if along it \(w,y\), as functions of a parameter \(\tau\), have the properties of \(\varphi(\tau)\) (\S~17), we must show that the area integral is smaller than the area of the semicircle of length \(l\). If \(\frac{dw}{d\tau}\) is negative on stretches of the curve, we consider the curve \(\mathfrak{L}^0\) defined by the equations
\[y=\int_{\tau_0}^{\tau}\frac{dy}{d\tau}\,d\tau,\quad w=\int_{\tau_0}^{\tau}\left|\frac{dw}{d\tau}\right|\,d\tau;\]
when \(\tau\) runs through the same interval as on the curve \(\mathfrak{L}\), this curve has the same length \(l\) and the same continuity properties, since, as we easily see, \(|\varphi(\tau)|\) also has the properties required of \(\varphi(\tau)\) in \S~17. The area integral of the curve \(\mathfrak{L}^0\) is finite and consists entirely of positive elements; evidently we have \NFolio{K}{64}\[\int_{\tau_0}^{\tau}y\left|\frac{dw}{d\tau}\right|\,d\tau \geqq \int_{\tau_0}^{\tau}y\frac{dw}{d\tau}\,d\tau,\]
that is, the area bounded by the curve \(\mathfrak{L}^0\) and the \(w\)-axis is not smaller than that bounded by the curve \(\mathfrak{L}\). So we need only show that the former is smaller than the area of the semicircle specified above; we now have the advantage that in the integral
\[J=\int y\sqrt{1-p^2}\,dx=\int y\,dw\]
the square root is always to be taken positive. To the curve \(\mathfrak{L}^0\) there corresponds in the \(xy\)-plane a curve \(\mathfrak{L}_0\) along which, since \(x\) measures arc length along the curve \(\mathfrak{L}^0\), we have everywhere
\[\frac{dx}{d\tau}>0,\quad -1\leqq\frac{dy}{dx}\leqq +1;\quad x>0,\quad 0\leqq y\leqq x; \tag{43}\]
there is no need at all, then, to prove a strong extremum in the \(xy\)-plane, but only the curves described by these inequalities are to be compared. Legendre's condition for a maximum is satisfied for all the curves \(\mathfrak{L}_0\) in question in that for them the quantity \FigLine{\Fig{7}}
\[f_{pp}\,dx=\frac{-y\,dx}{\left(\sqrt{1-p^2}\right)^3}\]
is negative.

The octant of the \(xy\)-plane (Fig. 7) in which the last inequalities (43) place the curve \(\mathfrak{L}_0\) is now covered exactly once by the extremals
\[y=a\sin\frac{x}{a},\quad a>0,\quad p=\cos\frac{x}{a},\]
on each of which we assume
\[0\leqq\frac{x}{a}\leqq\pi; \tag{44}\]
for if we hold \(x\) fixed,
\[\frac{\partial y}{\partial a} =\sin\frac{x}{a}-\frac{x}{a}\cos\frac{x}{a}\]
is \NFolio{K}{65}always positive by the inequality (44) that holds for \(x\). For \(a=0\)\Sic{K-16} we have \(y=0\), whereas for \(a=\infty\) we have \(y=x\); thus as \(a\) runs through all positive values\Sic{K-17}, the point \((x,y)\) runs through all the points of the line \(x=\text{const.}\) belonging to that octant, and through each one once. We can also set \(x=t\), and then we have
\[\Delta=\frac{\partial(x,y)}{\partial(t,a)} =\frac{\partial y}{\partial a},\]
which, as noted, is positive as long as \(y\) neither vanishes nor becomes equal to \(x\). If points 0 and 3 correspond to the values \(x=0\) and \(x=a\pi\), every part of the extremal arc 03 that contains neither end point is surrounded by a field; the end points themselves call for separate consideration, since \(p=\pm1\) there, so the function \(F\) becomes singular.

Following the general theory for the case in which the curve \(\mathfrak{C}_0\) shrinks to point 0, let us set
\[u=\int_0^x y\sqrt{1-p^2}\,dx =a\int_0^x\sin^2\frac{x}{a}\,dx =\frac{ax}{2}-\frac{a^2}{2}\sin\frac{x}{a}\cos\frac{x}{a},\]
taking the positive square root; then, using the expressions
\[F=y\sqrt{x'^2-y'^2},\quad F_{x'}=\frac{yx'}{\sqrt{x'^2-y'^2}},\quad F_{y'}=\frac{-yy'}{\sqrt{x'^2-y'^2}},\]
we easily verify the equations
\[\frac{\partial u}{\partial a} = F_{x'}\frac{\partial x}{\partial a} + F_{y'}\frac{\partial y}{\partial a}, \quad du=F_{x'}\,dx+F_{y'}\,dy.\]
Now this differential \(du\) cannot vanish or become negative on any curve \(\mathfrak{L}_0\) between 0 and 3. For if \(d\) refers to motion along the curve \(\mathfrak{L}_0\), and \(x',y',p\) to the extremal of the field, then, since \(dx\) is positive and since for the extremal we can set \(x=t\) and hence take \(F_{x'}\) as positive, we would find
\[F_{x'}+F_{y'}\frac{dy}{dx}\leqq0,\quad 1+\frac{F_{y'}}{F_{x'}}\frac{dy}{dx}\leqq0,\quad p\frac{dy}{dx}\geqq1,\]
which, by the second inequality in (43) and the value of \(p\) given above, can occur only when \(p=\pm1\), that is, at points of the \(x\)-axis. The quantity \(du:d\tau\) is therefore always positive between \NFolio{K}{66}points 0 and 3, so that we can write everywhere
\[dJ_{02}=du\left[1+\frac{s^2}{2}\,g_{ss}(u,v,\theta s)\right],\]
from which, given what we found above about the expression \(f_{pp}dx\), it follows that
\[\frac{d(J_{02}-u)}{d\tau}<0.\]

We can no longer transform the differential \(dJ_{02}\) to the variables \(u,v\) when
\[dw=0,\quad dx=\pm dy,\]
since the integrand \(F\) is then singular. Nevertheless, at such points, as the original definition
\[J=\int y\,\frac{dw}{d\tau}\,d\tau\]
shows, \(J_{02}\) is still a function \(\varphi(\tau)\) in the sense of \S~17. Here \(dJ_{02}:d\tau\) plainly vanishes, and for \(du\) we find
\[du=dx(F_{x'}\pm F_{y'})=a\,dx\left(1\pm\cos\frac{x}{a}\right)\text{\Sic{K-85}},\]
so that \(d(u-J_{02})\) stays positive in this case too. The quantity \(u-J_{02}\) therefore increases as point 2 runs along the curve \(\mathfrak{L}_0\) from 0 to 3.

Because point 0 is singular, the initial value of \(u\) calls for closer examination. To begin with, it is plainly zero if the inequality
\[\left.\left(\frac{dy}{d\tau}:\frac{dx}{d\tau}\right)\right|^0<1\]
holds; for then, since the quantity \(a\) becomes infinite only when \(x=y\), it stays below a finite bound as we approach point 0 along the curve \(\mathfrak{L}_0\); the expression for \(u\) thus shows at once that \(u\) tends to the limit zero with \(x\). If, on the other hand, the equations
\[\left.\left(\frac{dy}{d\tau}:\frac{dx}{d\tau}\right)\right|^0=1,\quad \lim_{\tau=\tau_0}\frac{y}{x}=1\]
hold, then the equation defining \(a\)—that is, if we set
\[\varphi(z)=\frac{\sin z-z}{z},\]
\NFolio{K}{67}the equation
\[\frac{y}{x}=1+\varphi\left(\frac{x}{a}\right)\]
—shows that we must have
\[\left.\varphi\left(\frac{x}{a}\right)\right|^0=0.\]
Now the quantity \(\varphi(z)\) is negative as long as \(z\) lies between 0 and \(\pi\); it follows, since inequality (44) holds, that

\[\varphi\left(\frac{x}{a}\right)\]
vanishes only when the equation
\[\frac{x}{a}=0\]
holds, which is thus proved for point 0. This plainly holds even when the curve \(\mathfrak{L}_0\) has a finite piece in common with the straight line \(y=x\) and 0 denotes the point at which the line and the curve part. Substituting the value just found for \(\frac{x}{a}\) into the equation
\[u=\frac{a^2}{4}\left\{\frac{2x}{a}-\sin\frac{2x}{a}\right\} = \frac{1}{4}\left\{ \frac{(2x)^2}{3!}\cdot\frac{2x}{a} - \frac{(2x)^2}{5!}\left(\frac{2x}{a}\right)^3 +\cdots \right\},\]
we see that in this case too the quantity \(u\), as a function of \(\tau\), starts with the value 0 at point 0. Since the same plainly holds for \(J_{02}\), we also have
\[\left.u-J_{02}\right|^{\tau_0}=0;\]
the difference \(u-J_{02}\), then, since it increases, is positive as soon as point 2, running along the arc \(\mathfrak{L}_0\), has left the straight line \(y=x\); the limiting value
\[\left.u\right|^3-J_{03}=\overline{J}_{03}-J_{03}\]
is positive as well. Thus the lines \(\mathfrak{L}\) and \(\mathfrak{L}^0\), together with the \(w\)-axis, enclose a smaller area than the semicircle of the same length.

The theorem that a closed curve always encloses a smaller area than a circle of the same length follows immediately from this result if the curve can be divided by two of its points 1 and 2 into two pieces of equal length in such a way that the straight segment 12 lies entirely inside; this segment can then be identified with the \(w\)-axis.

\textbf{Problem VI (\S~11).} Every piece of an extremal that does not contain the cusp can be surrounded by a field, \NFolio{K}{68}for example by holding the quantity \(a\) constant in equations (17) and letting \(b\) alone vary. The extremals of the field are then curves that can be obtained from one another by translation parallel to the \(x\)-axis; thus, setting \(t=p\), we have the equations
\[\frac{\partial x}{\partial b}=1,\quad \frac{\partial y}{\partial b}=0,\quad \Delta=-\frac{dy}{dp},\]
and by (18) \(\Delta\) can vanish only at the cusp. We also find
\[f_{pp}\,dx=-\frac{2yp(p^2-3)}{(1+p^2)^3}\,dx.\]
This quantity takes opposite values on oppositely directed elements of arc, since the first case of \S~3 applies. So Legendre's sign condition for a strong extremum is not satisfied, but that for a weak extremum is, since \(p^2-3\) changes sign only at the cusp. A piece of the extremal that does not contain the cusp therefore gives a weak maximum or minimum, according as it belongs to one or the other of the halves into which the cusp divides the curve. If \(p^2<3\), we have the required minimum.

\textbf{Problem VII (\S~11).} On introducing new variables \(u,v\), we have a transformation of the form
\[\sqrt{E\,d\varphi^2+2F\,d\varphi\,d\psi+G\,d\psi^2} = \sqrt{E^0\,du^2+2F^0\,du\,dv+G^0\,dv^2} = du\sqrt{E^0+2F^0s+G^0s^2};\]
the equations
\[g(u,v,0)=1,\quad g_s(u,v,0)=0\]
therefore give
\[E^0=1,\quad F^0=0.\]
The relation between \(E,E^0,F,\ldots\) and the derivatives of the rectangular coordinates with respect to \(\varphi,\psi,u,v\) gives the equation
\[E^0G^0-F^0F^0=(EG-F^2)\left(\frac{\partial(\varphi,\psi)}{\partial(u,v)}\right)^2,\]
or, if we set
\[G^0=m^2,\]
\[\Delta=\frac{\partial(\varphi,\psi)}{\partial(u,v)} =\frac{m}{\sqrt{EG-F^2}}.\]
\NFolio{K}{69}Thus the special form of the integrand considered in \S~17\Sic{K-18} is Gauss's form of the line element
\[\sqrt{du^2+m^2dv^2},\]
and the geodesics perpendicular to a given line form a field in a neighborhood of one of them as long as \(m\) is finite and nonzero.

Legendre's condition for a strong minimum is satisfied, since in the notation of \S~11 we have
\[\frac{\partial^2\Phi}{\partial\varphi'^2} = \frac{E}{\Phi} - \frac{(E\varphi'+F\psi')^2}{\Phi^3} = \frac{EG-F^2}{\Phi^3}\,\psi'^2,\]
and this quantity is always positive.

\Sect{19}

The right-hand sides of the equations for \(u\),
\[\frac{\partial u}{\partial x}=F_{x'},\quad \frac{\partial u}{\partial y}=F_{y'},\]
depend only on the ratio \(y':x'\); if we eliminate this ratio, we get a first-order partial differential equation for \(u\), which we will call the Jacobi-Hamilton equation. If \(U\) is any solution of it, we can take the first of the equations
\[\frac{\partial U}{\partial x}=F_{x'},\quad \frac{\partial U}{\partial y}=F_{y'} \tag{45}\]
and use it to determine the value of \(y':x'\); the second is then satisfied of itself. If we take \(U\) as given, we can treat the first equation as an ordinary differential equation between \(x\) and \(y\), with integral, say,
\[\varphi(x,y,a)=0, \tag{46}\]
represented by a one-parameter family of curves \(\mathfrak{K}\). If \(D\) denotes motion along a curve \(U=\text{const.}\), we have
\[\frac{\partial U}{\partial x}Dx+\frac{\partial U}{\partial y}Dy=0,\quad F_{x'}Dx+F_{y'}Dy=0;\]
the curves \(\mathfrak{K}\) therefore lie transversally to the curves \(U=\text{const.}\) If we now introduce the values of an arbitrary function
\[t=\psi(x,y) \tag{47}\]
\NFolio{K}{70}along a particular curve \(\mathfrak{K}\) as a parameter whose values determine \(x\) and \(y\), then
\[x'=\frac{\partial x}{\partial t},\quad y'=\frac{\partial y}{\partial t},\]
where \(x\) and \(y\) are understood to have been calculated from equations (46) and (47) as functions of \(a\) and \(t\). Clearly, from these same equations we can also regard \(t\) and \(a\), and hence \(x'\) and \(y'\), as functions of \(x\) and \(y\). If we use the sign \(\partial\) for differentiation in this sense, while subscripts continue to denote derivatives in their former sense, we have the equations
\[\frac{\partial F_{x'}}{\partial y}=\frac{\partial F_{y'}}{\partial x}, \tag{48}\]
\[\begin{aligned} \frac{\partial F_{x'}}{\partial x} &= F_{x'x}+F_{x'x'}\frac{\partial x'}{\partial x} +F_{x'y'}\frac{\partial y'}{\partial x},\\ \frac{\partial F_{y'}}{\partial x} &= F_{y'x}+F_{y'x'}\frac{\partial x'}{\partial x} +F_{y'y'}\frac{\partial y'}{\partial x}. \end{aligned} \tag{49}\]
Further, as noted in \S~16, the homogeneity of the functions \(F_{x'}\), \(F_{y'}\) gives
\[F_{x'x'}x'+F_{x'y'}y'=0,\quad F_{y'x'}x'+F_{y'y'}y'=0, \tag{50}\]
and from these, using equations (49) and the analogous ones in which differentiation is with respect to \(y\), we have
\[x'\frac{\partial F_{x'}}{\partial x} +y'\frac{\partial F_{y'}}{\partial x} = x'F_{x'x}+y'F_{y'x}=F_x,\]
\[x'\frac{\partial F_{x'}}{\partial y} +y'\frac{\partial F_{y'}}{\partial y}=F_y.\]
By equation (48), however, we can also put these last equations in the form
\[F_x= \frac{\partial F_{x'}}{\partial x}x' +\frac{\partial F_{x'}}{\partial y}y' =\frac{dF_{x'}}{dt},\]
\[F_y= \frac{\partial F_{y'}}{\partial x}x' +\frac{\partial F_{y'}}{\partial y}y' =\frac{dF_{y'}}{dt},\]
which shows that the curves \(\mathfrak{K}\) are extremals of the integral \(J\). So if \(V\) is any solution of the partial differential equation that results from eliminating \(x':y'\) from equations (45), the curves \(V=\text{const.}\) are met transversally by a family of extremals of the integral \(J\). Now plainly, as we move along a curve \(\mathfrak{K}\), we have \NFolio{K}{71}\[dV=(F_{x'}x'+F_{y'}y')\,dt=Fdt,\]
so we can set
\[V=\int Fdt,\]
where the integration is along an extremal of the family.

If the function \(V\) contains a constant \(c\), the Jacobi-Hamilton equation says that \(p\) can be determined as a function of \(x\) and \(c\)\Sic{K-19} so that identities (45) hold. Differentiating them with respect to \(c\) gives
\[\frac{\partial^2 V}{\partial x\,\partial c} = \frac{\partial F_{x'}}{\partial p}\frac{\partial p}{\partial c},\quad \frac{\partial^2 V}{\partial y\,\partial c} = \frac{\partial F_{y'}}{\partial p}\frac{\partial p}{\partial c}.\]
Now we can set
\[F_{x'}=\psi\left(\frac{y'}{x'}\right)=\psi(p),\]
so
\[F_{x'y'}=\frac{1}{x'}\psi'(p)=\frac{1}{x'}\frac{\partial F_{x'}}{\partial p},\]
and similarly for \(F_{y'}\); thus we have
\[\frac{\partial^2 V}{\partial x\,\partial c} = x'F_{x'y'}\frac{\partial p}{\partial c},\quad \frac{\partial^2 V}{\partial y\,\partial c} = x'F_{y'y'}\frac{\partial p}{\partial c},\]
and since equations (50) hold,
\[x'\frac{\partial^2V}{\partial x\,\partial c} + y'\frac{\partial^2V}{\partial y\,\partial c}=0.\]
So along each individual curve \(\mathfrak{K}\) an equation
\[\frac{\partial V}{\partial c}=b\]
holds; if its left-hand side is not constant, it represents the whole family of extremals, so that they are known once a function \(V\) with the stated properties has been found.

The generalization of this theory suggests itself, and we will sketch it for the case of three variables. Let the function \(F(x,y,z,x',y',z')\) be homogeneous of degree one in its last three arguments, so that the derivatives \(F_{x'}\), \(F_{y'}\), \(F_{z'}\) depend only on \(x,y,z\) and on the ratios
\[p=\frac{y'}{x'},\quad q=\frac{z'}{x'}.\]
If the equations
\[\frac{\partial V}{\partial x}=F_{x'},\quad \frac{\partial V}{\partial y}=F_{y'},\quad \frac{\partial V}{\partial z}=F_{z'} \tag{51}\]
then hold for a function \(V\), \NFolio{K}{72}together with the Jacobi-Hamilton differential equation that follows from them by eliminating \(p\) and \(q\), then, interpreting differentiation \(\partial\) in much the same way as above, we have
\[\frac{\partial F_{x'}}{\partial y}=\frac{\partial F_{y'}}{\partial x},\quad \frac{\partial F_{y'}}{\partial z}=\frac{\partial F_{z'}}{\partial y},\quad \frac{\partial F_{z'}}{\partial x}=\frac{\partial F_{x'}}{\partial z};\]
from this follow
\[\frac{\partial F_{x'}}{\partial x}x' +\frac{\partial F_{y'}}{\partial x}y' +\frac{\partial F_{z'}}{\partial x}z' = \frac{\partial F_{x'}}{\partial x}x' +\frac{\partial F_{x'}}{\partial y}y' +\frac{\partial F_{x'}}{\partial z}z'\]
and two analogous equations. These, combined with the equations corresponding to those given in (49) and (50), yield
\[F_x-\frac{dF_{x'}}{dt}=0,\quad F_y-\frac{dF_{y'}}{dt}=0,\quad F_z-\frac{dF_{z'}}{dt}=0.\]
If, then, we treat two of equations (51) as ordinary differential equations between \(x,y,z\), the curves that represent their integrals are extremals of the integral \(\int Fdt\). If, further, \(V\) contains two constants \(c_1,c_2\), equations (51) give
\[\frac{\partial^2V}{\partial x\,\partial c_1} = \frac{\partial F_{x'}}{\partial p}\frac{\partial p}{\partial c_1} + \frac{\partial F_{x'}}{\partial q}\frac{\partial q}{\partial c_1} = x'\left( F_{y'x'}\frac{\partial p}{\partial c_1} + F_{z'x'}\frac{\partial q}{\partial c_1} \right)\]
and two similar equations, from which, by the analogues of equations (50), we find
\[x'\frac{\partial^2V}{\partial x\,\partial c_{\mathfrak{a}}} + y'\frac{\partial^2V}{\partial y\,\partial c_{\mathfrak{a}}} + z'\frac{\partial^2V}{\partial z\,\partial c_{\mathfrak{a}}} =0,\quad \mathfrak{a}=1,2.\]
The equations
\[\frac{\partial V}{\partial c_1}=b_1,\quad \frac{\partial V}{\partial c_2}=b_2\]
therefore represent the extremals of the integral \(\int Fdt\). If the latter contains \(n+1\) quantities \(x,y,z,\ldots\), then \(V\) must contain \(n\) arbitrary constants if it is to serve to represent all the extremals.

\textbf{Example.} If \(x\) is time and \(y,z,\ldots\) are the independent parameters of a system of masses, and if we set
\[p=\frac{dy}{dx},\quad q=\frac{dz}{dx},\ldots,\]
\Example{29}Hamilton's principle is usually an equation of the form \NFolio{K}{73}\[\delta\int H(x,y,z,\ldots,p,q,\ldots)\,dx=0,\]
where the integration is between two given sets of values \((x,y,z,\ldots)\); following Helmholtz, \(H\) is called the kinetic potential. If we want to bring the integral to the form
\[\int Fdt,\]
we must set
\[p=\frac{y'}{x'},\quad q=\frac{z'}{x'},\ldots,\quad F=x'H(x,\ldots,p,q\ldots),\]
so that
\[F_{x'}=H-p\frac{\partial H}{\partial p}-q\frac{\partial H}{\partial q}-\cdots,\quad F_{y'}=\frac{\partial H}{\partial p},\quad F_{z'}=\frac{\partial H}{\partial q},\ldots.\]

The Jacobi-Hamilton equation thus comes from eliminating \(p,q,\ldots,\) from the equations
\[\frac{\partial V}{\partial x} = H-p\frac{\partial H}{\partial p} -q\frac{\partial H}{\partial q}-\cdots,\quad \frac{\partial V}{\partial y} = \frac{\partial H}{\partial p},\ldots. \tag{52}\]
If the time \(x\) does not appear explicitly in \(H\), the extremals satisfy the equation
\[F_{x'}=\text{const.},\quad p\frac{\partial H}{\partial p} + q\frac{\partial H}{\partial q} +\cdots-H=-h, \tag{53}\]
and \(h\) is the generalized constant of vis viva. Now since in equations (52), too, the quantities \(p,q,\ldots\) refer to the extremals, we have
\[\frac{\partial V}{\partial x}=h,\quad V=hx+W,\]
where \(W\) does not contain the time explicitly and satisfies the equations
\[\frac{\partial W}{\partial y} = \frac{\partial H}{\partial p},\quad \frac{\partial W}{\partial z} = \frac{\partial H}{\partial q},\ldots.\]
If \(n+1\) is the number of quantities \(x,y,\ldots\), so that the system has \(n\) degrees of freedom, and if \(W\) contains \(n-1\) constants \(c_1,c_2,\ldots,c_{n-1}\), then the motions of the system are represented by the following equations:
\[\frac{\partial V}{\partial c_1}=\frac{\partial W}{\partial c_1}=b_1,\quad \frac{\partial V}{\partial c_2}=\frac{\partial W}{\partial c_2}=b_2,\ldots,\quad \frac{\partial V}{\partial h}=x+\frac{\partial W}{\partial h}=x_0,\]
with arbitrary constants on the right.

This argument is independent of the form of the function \(H\). If in particular we have \NFolio{K}{74}\[-H=T+U\]
and \(T\) is a quadratic form in the quantities \(p,q,\ldots\), while \(U\) is independent of them, then equation (53), since we now have
\[2T=p\frac{\partial T}{\partial p}+q\frac{\partial T}{\partial q}+\cdots,\]
becomes the usual equation of vis viva:
\[T=U+h.\]

\Sect{20}

As in \S~14, whose assumptions alone we now retain, let \(\mathfrak{C}_0\) be any regular curve (Fig. 8) issuing from \(\mathfrak{C}\), meeting the extremals of the field at a nonzero angle, and traced by point 0; let 12 be any piece of the curve \(\mathfrak{C}\) that does not contain point 0. \FigLine{\Fig{8}} Let points 1 and 2 be joined by another curve \(\mathfrak{L}\) belonging to the field, along which point 3 runs from 1 to 2. Let this curve have the properties of the curve denoted in the same way in \S~17, so that \(x_3,y_3\) are functions of a parameter \(\tau\) of the kind studied there under the name \(\varphi(\tau)\); the parameter \(\tau\) is to increase in the direction from 1 to 2. Through each position of point 3 there then passes a definite extremal of the field, whose parameter \(a\), like the argument \(t\) corresponding to point 3 on it, is by \S~14 a regular function of \(x_3,y_3\). This extremal meets the curve \(\mathfrak{C}_0\) at a point 0 whose coordinates, like the corresponding argument \(t_0\), are regular functions of \(a\) and are uniquely determined if we restrict the field and the piece of curve \(\mathfrak{C}_0\) sufficiently. If we therefore set
\[\omega(a)= F(\xi,\eta,\xi_t,\eta_t)\frac{dt_0}{da} +F_{x'}(\xi,\ldots,\eta_t)\xi_a +F_{y'}(\xi,\ldots,\eta_t)\eta_a\bigg|^0,\]
this expression is a regular function of \(a\); if we again set
\[u=\overline{J}_{03},\]
\NFolio{K}{75}formula (31) gives
\[\frac{\partial u}{\partial a} = \frac{\partial\overline{J}_{03}}{\partial a} = -\omega(a)+F_{x'}(\xi,\ldots,\eta_t)\xi_a +F_{y'}(\xi,\ldots,\eta_t)\eta_a\bigg|^3,\]
and if we think of point 3 as moving on a particular extremal 03, we find at once
\[\frac{\partial u}{\partial t}=F(\xi,\eta,\xi_t,\eta_t)\bigg|^3.\]

Now \(a,t\), like \(x_3,y_3\), are functions of \(\tau\) of the kind denoted in \S~17 by \(\varphi(\tau)\); so if all differentiation with respect to \(\tau\) refers to right-hand derivatives, the last two equations give
\[\frac{d\overline{J}_{03}}{d\tau} = -\omega(a)\frac{da}{d\tau} +F_{x'}(\xi,\ldots,\eta_t)\frac{dx}{d\tau} +F_{y'}(\xi,\ldots,\eta_t)\frac{dy}{d\tau}\bigg|^3.\]
Further, the integral \(J_{32}\) taken along the curve \(\mathfrak{L}\), which as a function of \(\tau\) likewise has the properties of \(\varphi(\tau)\), satisfies the equation
\[\frac{dJ_{32}}{d\tau} = -F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\bigg|^3;\]
hence, replacing \(\xi_t,\eta_t\) by \(x',y'\), we have
\[\frac{d(\overline{J}_{03}+J_{32})}{d\tau} = -\omega(a)\frac{da}{d\tau} +F_{x'}(x,y,x',y')\frac{dx}{d\tau}\]
\[\qquad +F_{y'}(x,y,x',y')\frac{dy}{d\tau} -F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right).\]
Let the sum of the last three terms be called \(\mathscr{E}\), or more precisely
\[\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right).\]

If we now take point 3 first at its initial position 1 and then at its final position 2, the corresponding values of the sum \(\overline{J}_{03}+J_{32}\) are
\[\overline{J}_{01}+J_{12},\quad \overline{J}_{02}=\overline{J}_{01}+\overline{J}_{12},\]
so for their difference we have
\[\overline{J}_{12}-J_{12} = \int_{\tau_1}^{\tau_2} \frac{d(\overline{J}_{03}+J_{32})}{d\tau}\,d\tau = -\int_{\tau_1}^{\tau_2}\omega(a)\frac{da}{d\tau}\,d\tau +\int_{\tau_1}^{\tau_2}\mathscr{E}\,d\tau.\]
But the first term on the right vanishes; for if we set
\[\int \omega(a)\,da=\zeta(a),\]
\NFolio{K}{76}then \(\zeta\) is also a regular function at \(a=a_0\), and we have
\[\int_{\tau_1}^{\tau_2}\omega(a)\frac{da}{d\tau}\,d\tau = \int_{\tau_1}^{\tau_2}\frac{d\zeta(a)}{d\tau}\,d\tau = \zeta(a)\bigg|_1^2;\]
this quantity, however, has the value 0, since \(a\) has the same value \(a_0\) at points 1 and 2. It follows that
\[J_{12}-\overline{J}_{12} = -\int_{\tau_1}^{\tau_2} \mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right)d\tau, \tag{54}\]
and the left-hand side has a fixed sign if \(\mathscr{E}\) does.

If, in the case where all the extremals of the field come together at point 0, we want to examine the extremal arc 02 itself, we simply replace the curve \(\mathfrak{C}_0\) by the fixed point 0; the formula
\[d\overline{J}_{03}=du=F_{x'}\,dx+F_{y'}\,dy, \tag{55}\]
which, if necessary, we must have proved by special considerations, gives at once
\[\frac{d(\overline{J}_{03}+J_{32})}{d\tau}=\mathscr{E},\quad J_{02}-\overline{J}_{02} = -\int_{\tau_0}^{\tau_2}\mathscr{E}\,d\tau, \tag{56}\]
as long as the comparison curve \(\mathfrak{L}\) stays within the area covered just once by the extremals issuing from point 0.

By \S~15 the simple formula (55) for \(du\) still holds when the curve \(\mathfrak{C}_0\) is met transversally by the extremals of the field (Fig. 9); then \(\omega(a)\) vanishes identically. \FigLine{\Fig{9}} We use this to derive, by means of the expression \(\mathscr{E}\), a criterion for an extremum with a variable limit as well. Let point 4 lie on the curve \(\mathfrak{C}_0\) and let 2 lie as before on the curve \(\mathfrak{C}\); let them be joined by a curve \(\mathfrak{L}\) that stays in the field and that point 3 traverses in the direction from 4 to 2. Then the initial and final values of the sum \(\overline{J}_{03}+J_{32}\) are the quantities
\[J_{42},\quad \overline{J}_{02},\]
\NFolio{K}{77}and as before we have
\[\frac{d\overline{J}_{03}}{d\tau} = F_{x'}\frac{dx}{d\tau} +F_{y'}\frac{dy}{d\tau}, \quad \frac{dJ_{32}}{d\tau} = -F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\]
hence
\[J_{42}-\overline{J}_{02} = -\int_{\tau_4}^{\tau_2}\mathscr{E}\,d\tau. \tag{57}\]

\Sect{21}

The quantity \(\mathscr{E}\), whose examination can thus decide whether the extremum occurs, plainly depends on point 2\Sic{K-20} \((x,y)\) and on the two line elements issuing from it, determined on the extremal of the field and on the curve \(\mathfrak{L}\) by the directions in which the parameters \(t\) and \(\tau\) increase. If both quantities \(x'\) and \(\dfrac{dx}{d\tau}\) are nonzero, so that we can set
\[D x=\frac{dx}{d\tau}\,d\tau,\quad D y=\frac{dy}{d\tau}\,d\tau=\bar{p}\,D x,\quad dy=p\,dx,\]
\[F(x,y,x',y')dt=f(x,y,p)dx,\]
\[F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)d\tau = f(x,y,\bar{p})D x,\]
then we have
\[\mathscr{E}\,d\tau = \{f(x,y,p)+(\bar{p}-p)f_p(x,y,p)-f(x,y,\bar{p})\}D x. \tag{58}\]
To be sure, the quantities \(x'\) and \(y'\) that characterize the first line element occur only in \(F_{x'}\) and \(F_{y'}\), which depend only on \(x':y'\). But it does not follow that \(\mathscr{E}\) keeps the same value if we replace the element of the extremal by its opposite; for even if \(F\) is a single-valued function of \(x'\) and \(y'\), \(F_{x'}\) and \(F_{y'}\) need not (\S~3) be single-valued functions of \(x':y'\). So the quantities
\[\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\quad \mathscr{E}\left(x,y,-x',-y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
need not be equal, nor need the quantities
\[\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\quad \mathscr{E}\left(x,y,x',y',-\frac{dx}{d\tau},-\frac{dy}{d\tau}\right)\]
be opposite (examples below).

\NFolio{K}{78}The two line elements on which \(\mathscr{E}\) depends coincide if and only if there is a positive quantity \(\alpha\) satisfying the equations
\[x'=\alpha\frac{dx}{d\tau},\quad y'=\alpha\frac{dy}{d\tau}. \tag{59}\]
In that case we have
\[F_{x'}(x,y,x',y') = F_{x'}\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\]
\[F_{y'}(x,y,x',y') = F_{y'}\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right);\]
and since we always have
\[\frac{dx}{d\tau}F_{x'}\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
\[+ \frac{dy}{d\tau}F_{y'}\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right) - F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)=0,\]
it follows that
\[\mathscr{E}=0.\]
We then say that \(\mathscr{E}\) vanishes \emph{ordinarily}. If \(\mathscr{E}\) takes the value zero without equations (59) holding for a positive value of \(\alpha\), we call the vanishing \emph{\Example{68}extraordinary}.

We can describe geometrically what the quantity \(\mathscr{E}\) means if we anticipate a fact that we will prove later (\S~30), but have no other use for now: in general, every sufficiently small piece of an extremal can be surrounded by a field. Let 78 and 79 be the line elements (Fig. 10) corresponding to the sets of values \((x,y,dx,dy)\), \((x,y,Dx,Dy)\); \FigLine{\Fig{10}} then draw an extremal in the direction 78 and surround it near point 7 with a field whose extremals are to meet transversally both the curve \(\mathfrak{C}^0\) through point 7 and a curve 89. Let the extremal of the field through 9 meet the former curve at point 0; then we can take \(\overline{J}_{09}\) or \(\overline{J}_{78}\) as the differential of the quantity \(u\) measured from the curve \(\mathfrak{C}^0\), in the sense of \NFolio{K}{79}\S~15, and by formula (34) we have
\[\overline{J}_{09}=\overline{J}_{78} = F_{x'}(x,y,dx,dy)D x+F_{y'}(x,y,dx,dy)D y.\]
If the extremals 78 and 09 meet at a point 1 on the opposite side of 7 from 8, then by \S~15 we have
\[\overline{J}_{17}=\overline{J}_{10},\quad \mathscr{E}\,d\tau = \overline{J}_{78}-J_{79} = \overline{J}_{19}-\overline{J}_{17}-J_{79}.\]
We see from this that the quantity \(\mathscr{E}d\tau\) is independent of the coordinate system, as is also clear from the identity derived in \S~16:
\[F_{x'}(x,y,dx,dy)D x+F_{y'}(x,y,dx,dy)D y\]
\[= G_{u'}(u,v,du,dv)D u+G_{v'}(u,v,du,dv)D v.\]

In particular, we may therefore imagine the coordinate system rotated so that the differential \(dx\) has the same sign for the two elements 78 and 79, that is, so that both elements point toward the same side of a line parallel to the \(y\)-axis. Then
\[p=\frac{dy}{dx},\quad \bar{p}=\frac{dy}{d\tau}:\frac{dx}{d\tau}=D y:D x\]
are finite quantities, and the elements are defined by the sets of values \((x,y,p,dx)\), \((x,y,\bar{p},dx)\). Now if \(F\) is regular for all elements of arc issuing from point \((x,y)\), then by \S~5 the same is true of
\[f(x,y,p)=\frac{F}{x'}\]
for all elements lying within the smaller angle formed by the directions 78 and 79, since \(x'\) is nonzero for them; thus \(f\) is regular on the interval from \(p\) to \(\bar{p}\), and by (58) we can write, with \(\theta\) a proper fraction,
\[f(x,y,\bar{p})=f(x,y,p)+(\bar{p}-p)f_p(x,y,p) +\frac{1}{2}(\bar{p}-p)^2 f_{pp}[x,y,p+\theta(\bar{p}-p)],\]
\[\mathscr{E}d\tau = -\frac{1}{2}(\bar{p}-p)^2 f_{pp}[x,y,p+\theta(\bar{p}-p)]\,dx. \tag{60}\]
The quantity \(\mathscr{E}\) has the fixed sign of \(-F_1\) and vanishes only \Example{69}ordinarily if Legendre's condition for a strong extremum is satisfied; for the product
\[f_{pp}[x,y,p+\theta(\bar{p}-p)]\,dx\]
is identical with the quantity \(F_1(x,y,dx,dy)dx^4\) belonging to the element of arc through point \((x,y)\) whose components are
\[dx,\ [p+\theta(\bar{p}-p)]dx=dy,\]
\NFolio{K}{80}which proves the assertion. If, however, only Legendre's condition for a weak extremum is assumed to hold, \(\mathscr{E}\) has these two properties only as long as the two elements 78, 79 that determine it differ sufficiently little in position and direction from an element of the curve \(\mathfrak{C}\) taken in the direction of integration. Conversely, we cannot infer the sign of the quantity \(F_1\) from the sign of the quantity \(\mathscr{E}\) in the same way.

\Sect{22}

In general, if \(t\) and \(a\) refer to point 3 as it runs along the curve \(\mathfrak{L}\), we have
\[x=\xi(t,a),\quad y=\eta(t,a),\]
\[\frac{dx}{d\tau}=\xi_t\frac{dt}{d\tau}+\xi_a\frac{da}{d\tau},\quad \frac{dy}{d\tau}=\eta_t\frac{dt}{d\tau}+\eta_a\frac{da}{d\tau},\]
\[x'=\xi_t,\quad y'=\eta_t.\]
Now if the quantity \(\mathscr{E}\) vanished ordinarily at every point along the whole curve \(\mathfrak{L}\), equations (59) would follow, and with them
\[\begin{vmatrix} x' & \dfrac{dx}{d\tau}\\[6pt] y' & \dfrac{dy}{d\tau} \end{vmatrix} = \begin{vmatrix} \xi_t & \xi_a\dfrac{da}{d\tau}\\[6pt] \eta_t & \eta_a\dfrac{da}{d\tau} \end{vmatrix} = \Delta\frac{da}{d\tau}=0.\]
Since \(\Delta\) does not vanish, it follows for a finite interval of the argument \(\tau\) that
\[\frac{da}{d\tau}=0.\]
From this it follows, since \(a\) as a function of \(\tau\) has the properties of the function \(\varphi(\tau)\) defined in \S~17, that \(a\) must be constant along the entire curve \(\mathfrak{L}\) and equal to its initial value \(a_0\).

If, then, the curve \(\mathfrak{L}\) does not coincide completely with \(\mathfrak{C}\), if extraordinary vanishing of the quantity \(\mathscr{E}\) is ruled out either altogether or by restricting the curves \(\mathfrak{L}\), and if there is no change of sign when it vanishes ordinarily along the curve \(\mathfrak{L}\), then the right-hand sides of equations (54), (56), (57) in \S~20 are nonzero and \NFolio{K}{81}of fixed sign. Thus in comparison with the curves \(\mathfrak{L}\) restricted as indicated, the extremals 12, 02 do indeed give an extremum of the integral \(J\), a maximum or a minimum according as \(\mathscr{E}\) is positive or negative.

Suppose in particular that the curve \(\mathfrak{L}\) lies in a narrower neighborhood of the arc 12 of the curve \(\mathfrak{C}\), defined by \(\rho\) and \(\rho_1\) as in \S~17. Take a tangent to the arc in the direction of increasing \(t\), and a tangent, taken in the same sense, to an extremal of the field whose point of contact is less than \(\rho\) from that of the first tangent. The angle between them is below a bound \(\rho_2\) that decreases to zero with \(\rho\). Now to each tangent to the curve \(\mathfrak{L}\) there corresponds a tangent to the arc 12 whose point of contact is also less than \(\rho\) from that of the tangent to \(\mathfrak{L}\) and which makes with the latter an angle no greater than \(\rho_1\); so the angle between the tangent to the curve \(\mathfrak{L}\) and the extremal passing through its point of contact is less than \(\rho_1+\rho_2\) and becomes arbitrarily small if we restrict the neighborhood sufficiently. To secure the weak extremum, then, \(\mathscr{E}\) need only have a fixed sign and vanish only ordinarily when the two line elements that determine its value make arbitrarily small angles with each other and with an element of the curve \(\mathfrak{C}\) taken in the direction of integration. In case a) of \S~17 this requirement can take the place of the one concerning \(F_1\), from which it follows by \S~21.

Further, to infer a strong extremum from equations (54), (56), (57) of \S~20, first the integrand must be regular for line elements of the field in arbitrary directions, and in addition the quantity \(\mathscr{E}(x,y,x',y',D x,D y)\) must have the properties stated above when \((D x,D y)\) is an arbitrary line element issuing from point \((x,y)\), while \(x',y'\) refer to the extremal of the field through that point. Thus in the criteria for a strong extremum given earlier (\S~17), Legendre's condition in case b) can be replaced by Weierstrass's less demanding condition that the quantity \(\mathscr{E}(x,y,x',y',D x,D y)\) have a fixed sign at all points of a certain region containing the arc 02 and vanish only when the line elements \((x',y')\) and \((D x,D y)\) coincide.

In both cases a) and b) we can also drop the requirement, \NFolio{K}{82}essential to the arguments of \S\S~16 and 17, that the integrand \(F\) not vanish, since the present argument plainly does not depend on this assumption.

\Sect{23}

\textbf{Examples. Problem I (\S~9).} Here, with the positive square root, we set
\[F=\sqrt{x'^2+y'^2},\]
\[\mathscr{E} = \frac{x'}{\sqrt{x'^2+y'^2}}\frac{dx}{d\tau} + \frac{y'}{\sqrt{x'^2+y'^2}}\frac{dy}{d\tau} - \sqrt{\left(\frac{dx}{d\tau}\right)^2+\left(\frac{dy}{d\tau}\right)^2}\]
\[= \sqrt{\left(\frac{dx}{d\tau}\right)^2+\left(\frac{dy}{d\tau}\right)^2} \{\cos(ds,Ds)-1\},\]
where \(ds,Ds\) are the elements of arc corresponding to the positive differentials \(dt,d\tau\). The quantity \(\mathscr{E}\) is therefore never positive, and vanishes only when \(ds\) and \(Ds\) coincide. Formula (58) of \S~21 gives the same result if we set
\[Fdt=\sqrt{1+p^2}\,dx,\quad F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)d\tau = \sqrt{1+\bar{p}^2}\,D x,\]
where the square roots must have the signs of the differentials beside them; we have
\[\mathscr{E}d\tau = \left\{\sqrt{1+p^2}+\frac{(\bar{p}-p)p}{\sqrt{1+p^2}}-\sqrt{1+\bar{p}^2}\right\}D x\]
\[= \sqrt{1+\bar{p}^2}\,D x \left\{\frac{\bar{p}p+1}{\sqrt{1+p^2}\sqrt{1+\bar{p}^2}}-1\right\},\]
and this expression, too, is never positive, since
\[\sqrt{1+\bar{p}^2}\,D x\]
is positive, while the expression in braces next to it is negative or zero by the inequality
\[(1+p\bar{p})^2\leq (1+p^2)(1+\bar{p}^2).\]
Geometrically, by \S~21 this result means that in a triangle 179 whose side 79 is small compared with the other sides, the inequality
\[\overline{J}_{19}-\overline{J}_{17}-J_{79}<0 \tag{61}\]
holds, that is, the sum of sides 17 and 79 is greater than side 19. The proof, by means of the expression \(\mathscr{E}\), that the \NFolio{K}{83}extremum occurs has an entirely elementary geometric interpretation in this problem. If 1, 4, and 5 are three points (Fig. 11) on a straight line, and 7, 9 are two positions of point 2 as it runs along an arbitrary curve 45 from 4 to 5, \FigLine{\Fig{11}} then by (61), denoting lengths of straight segments by \(\overline{J}\), we have
\[\overline{J}_{17}+J_{75}>\overline{J}_{19}+J_{95};\]
so the quantity \(\overline{J}_{12}+J_{25}\) decreases, and has a greater value at the beginning of the motion of point 2 than at the end.

\textbf{Problem II (\S~9).} The quantity \(\mathscr{E}\) differs from the one found for Problem I only by the positive factor \(y\), so Weierstrass's condition for a strong minimum is satisfied.

If we introduce the hyperbolic functions by setting
\[\Cof z=\frac{e^z+e^{-z}}{2},\quad \Sin z=\frac{e^z-e^{-z}}{2},\quad \Tg z=\frac{1}{\Ctg z}=\frac{\Sin z}{\Cof z},\]
so that the equations
\[\Cof^2z-\Sin^2z=1,\quad d\Cof z=\Sin z\,dz,\quad d\Sin z=\Cof z\,dz\]
and
\[d\Tg z=\frac{dz}{\Cof^2z},\quad d\Ctg z=\frac{-dz}{\Sin^2z}\]
hold, then the extremals satisfy the equations
\[y=a\Cof\frac{x-b}{a},\quad p=\Sin\frac{x-b}{a}. \tag{62}\]
We consider in particular those extremals that meet the given curve \(\mathfrak{C}_0\) transversally, that is, at right angles (\S~11). Let the equation of this curve be
\[y_0=f(x_0);\]
the constants of the extremals that meet it at right angles must then satisfy the equations
\[y_0=a\Cof\frac{x_0-b}{a},\quad 1+p_0f'(x_0)=0,\]
or, if we set
\[u=\frac{x-b}{a},\quad u_0=\frac{x_0-b}{a},\]
\NFolio{K}{84}the equations
\[f(x_0)=a\Cof u_0,\quad 1+f'(x_0)\Sin u_0=0. \tag{63}\]
Differentiating here and in the first equation of (62) with respect to \(x,x_0,a,b\), we find
\[dy=\Sin u\,dx+0\cdot dx_0+(\Cof u-u\Sin u)\,da-\Sin u\,db,\]
\[0=[\Sin u_0-f'(x_0)]\,dx_0+(\Cof u_0-u_0\Sin u_0)\,da-\Sin u_0\,db,\]
and
\[0= \left[\frac{f'(x_0)}{a}\Cof u_0+f''(x_0)\Sin u_0\right]dx_0 -\frac{f'(x_0)}{a}u_0\Cof u_0\,da -\frac{f'(x_0)}{a}\Cof u_0\,db. \tag{64}\]
The determinant of the coefficients of \(da,db\) in the last two equations is
\[M= \frac{f'(x_0)\Cof u_0}{a} \begin{vmatrix} \Cof u_0-u_0\Sin u_0 & -\Sin u_0\\ -u_0 & -1 \end{vmatrix} = \frac{f'(x_0)\Cof^2u_0}{-a},\]
and so is nonzero if, as we shall assume, the curve \(\mathfrak{C}_0\) is not parallel to the \(x\)-axis at the point in question. We may therefore think of \(a\) and \(b\) as regular functions of \(x_0\) determined by equations (63), and thus express \(y\) in terms of \(x\) and \(x_0\). Since \(y\) is also a single-valued function of \(x\) along each catenary, we can set \(t=x\); for the family of extremals meeting \(\mathfrak{C}_0\) at right angles we therefore have
\[\Delta=\frac{\partial(x,y)}{\partial(x,x_0)}=\frac{\partial y}{\partial x_0},\quad dy=p\,dx+\Delta\,dx_0.\]
Now if we eliminate \(da\) and \(db\) from equations (64) by an elementary calculation, we find
\[M\,dy=M\Sin u\,dx+dx_0(\ldots),\]
where the factor multiplying \(dx_0\) is the determinant of the coefficients of \(dx_0,da,db\) in the equations cited. We therefore have
\[M\Delta= \begin{vmatrix} 0 & \Cof u-u\Sin u & -\Sin u\\[6pt] \Sin u_0-f'(x_0) & \Cof u_0-u_0\Sin u_0 & -\Sin u_0\\[6pt] \dfrac{f'(x_0)}{a}\Cof u_0+f''(x_0)\Sin u_0 & -\dfrac{f'(x_0)}{a}u_0\Cof u_0 & -\dfrac{f'(x_0)}{a}\Cof u_0 \end{vmatrix}.\]
As long as this expression does not vanish, the extremal arc 02, which meets the curve \(\mathfrak{C}_0\) at right angles at point 0, gives a strong minimum of the surface of revolution compared with all curves joining \(\mathfrak{C}_0\) to point 2.

If we also take the second equation of (63) into account and put \NFolio{K}{85}\[\frac{f''(x_0)}{\left(\sqrt{1+[f'(x_0)]^2}\right)^3} = \frac{f''(x_0)}{(1+\Sin^{-2}u_0)^{3/2}} = f''(x_0)\Tg^3u_0 = \frac{1}{r},\]
then \(|r|\) is the radius of curvature of the curve \(\mathfrak{C}_0\), and we can write
\[M\Delta = -\frac{\Cof^3u_0}{r\Sin^2u_0} \begin{vmatrix} \Cof u-u\Sin u & \Sin u\\ \Cof u_0-u_0\Sin u_0 & \Sin u_0 \end{vmatrix}\]
\[\qquad +\frac{\Cof^2u_0}{y_0\Sin u_0} \begin{vmatrix} 0 & \Cof u-u\Sin u & -\Sin u\\ \Cof u_0\Ctg u_0 & \Cof u_0-u_0\Sin u_0 & -\Sin u_0\\ -1 & u_0 & 1 \end{vmatrix}.\]
If \(\mathfrak{C}_0\) becomes an infinitely small circle, then \(r=0\), and the equation \(\Delta=0\) requires
\[\begin{vmatrix} \Cof u-u\Sin u & \Sin u\\ \Cof u_0-u_0\Sin u_0 & \Sin u_0 \end{vmatrix} =0,\quad \Ctg u-u=\Ctg u_0-u_0,\]
or
\[\frac{y}{p}-x=\frac{y_0}{p_0}-x_0.\]
This equation says that the tangents to the extremal at point 0 and at \((x,y)\) intersect on the \(x\)-axis. So long, then, as no two tangents to arc 02 intersect in this way, the extremals through point 0 form a field for every arc 12 that is part of 02. Now points 0 and 1 can be brought arbitrarily close together, so it follows that any arc of the extremal with no two tangents intersecting on the \(x\)-axis gives an extremum with fixed end points.

In the general case where the curve \(\mathfrak{C}_0\) has finite curvature, the equation \(\Delta=0\) has the form
\[A(\Cof u-u\Sin u)+B\Sin u=0,\]
where \(A\) and \(B\) depend only on \(u_0,y_0\) and \(1:r\), and are linear in the last quantity. If \(A\) is nonzero, we can write the equation as
\[\Ctg u-u+\frac{B}{A}=0; \tag{65}\]
the left-hand side then has derivative
\[-\frac{1}{\Sin^2u}-1,\]
so it decreases steadily as \(u\) increases. Now we readily find \NFolio{K}{86}\[\Ctg(\mp\infty)=\mp1,\quad \Ctg(\pm0)=\pm\infty,\]
so equation (65) has a single finite root if
\[|B|>|A|;\]
otherwise it has no root\Sic{K-86}. If we also fix \(u_0\) and \(y_0\), that is, if we keep point 0 and the direction of the curve \(\mathfrak{C}_0\) fixed, we can choose the curvature of this curve so that \(B:A\) takes a prescribed value. Thus by choosing \(r\) suitably we can always arrange that, at a given point 2, it is no longer certain that the extremal perpendicular to the curve \(\mathfrak{C}_0\) gives a minimum compared with the curves joining the curve \(\mathfrak{C}_0\) to point 2.

\textbf{Problem IV (\S~9).} Let \(\mathfrak{L}\) be any curve in the \(wy\)-plane that goes from the point \(w=y=0\) through the half-plane \(y>0\) back down to the line \(y\)\Sic{K-21}, with the same continuity properties as the curve denoted by the same symbol in \S~17. If the parameter \(\tau\) has the value \(\tau_0\) at the origin, then, writing \(w\) for the symbol \(u\) of \S~9, we have
\[x=\int_{\tau_0}^{\tau} y\sqrt{\left(\frac{dw}{d\tau}\right)^2+\left(\frac{dy}{d\tau}\right)^2}\,d\tau \tag{66}\]
with the positive square root, so certainly
\[x\geq \int_{\tau_0}^{\tau}y\frac{dy}{d\tau}\,d\tau,\quad x\geq \frac{y^2}{2}. \tag{67}\]
Equality holds only if between \(\tau_0\) and \(\tau\) we always have
\[\frac{dw}{d\tau}=0.\]
Thus the corresponding curve \(\mathfrak{L}_1\) in the \(xy\)-plane lies in the first quadrant \((x>0,y>0)\) and in the interior, that is, on the concave side, of the parabola
\[y^2=2x. \tag{68}\]
The interior of this parabola is covered exactly once by the extremals issuing from point \(0(x=y=0)\),
\[1-\frac{x}{a^2} = \sqrt{1-\left(\frac{y}{a}\right)^2},\quad \frac{x^2}{a^2}=2x-y^2, \tag{69}\]
since these equations give a single positive value of \(a^2\) when \(x,y\) are given and \NFolio{K}{87}\(2x-y^2\) is positive. If the curve \(\mathfrak{L}\) first runs some distance parallel to the \(y\)-axis, the curve \(\mathfrak{L}_1\) has a corresponding piece 01 in common with the parabola (68), and this piece contributes zero to \(J\). Thus, if 3 is the end point of the curve \(\mathfrak{L}_1\), so that \(y_3=0\), then along that curve we have
\[J_{03}=J_{13}. \tag{70}\]
Once the curve \(\mathfrak{L}_1\) has left the parabola, it cannot reach it again, since \(dw:d\tau\) is then nonzero along at least part of the curve, so equality can no longer hold in relation (67).

The ellipses (69) form a field inside the half of the parabola (68) for which \(y>0\); for there we have
\[x=\xi=t,\quad y=\eta=\sqrt{2t-\left(\frac{t}{a}\right)^2},\]
which gives
\[\Delta=\frac{\partial(\xi,\eta)}{\partial(t,a)} =\frac{\partial y}{\partial a} = \frac{t^2}{a^3}\left(2t-\frac{t^2}{a^2}\right)^{-1/2},\]
a value that is obviously nonzero. Moreover, if \(a\) and the square root are positive and 2 is any point of the region under consideration, we find
\[u=\overline{J}_{02} = \int_0^x y\sqrt{1-y^2p^2}\,dx = \int_0^x\frac{y^2}{a}\,dx = \frac{x^2}{a}-\frac{x^3}{3a^3}. \tag{71}\]
If we use equation (69) to express \(dy\) in terms of \(dx\) and \(da\), and take \(x',y',p\) along the extremals of the field, we readily verify the equations
\[F_{x'}=a,\quad F_{y'}=-ay^2p,\quad du=F_{x'}dx+F_{y'}dy.\]
It follows that, as point 2 runs along the curve \(\mathfrak{L}_1\) from 1 to 3,
\[d(\overline{J}_{02}+J_{23})=\mathscr{E}\,d\tau.\]
By formula (58), if \(D x\) and \(\bar{p}\) refer to the curve \(\mathfrak{L}_1\) and \(p\) to the extremal, we have
\[\mathscr{E}d\tau = y\left\{ \frac{1-y^2p\bar{p}}{\sqrt{1-y^2p^2}} - \sqrt{1-y^2\bar{p}^2} \right\}D x,\]
with the positive square root in the denominator. Now for every direction under consideration the quantity \NFolio{K}{88}\[y\frac{dy}{dx} = \frac{dy}{\sqrt{dy^2+dw^2}}\]
lies between the bounds \(\pm1\), and on the extremal of the field it reaches the bounds themselves only when \(y=0\); so as long as \(y\) does not vanish, \(y^2p\bar{p}\) is a proper fraction and the quantity \(1-y^2p\bar{p}\) is positive. Since \(y\) and \(D x\) are positive, the same obviously holds for \(\mathscr{E}d\tau\) when \(\sqrt{1-y^2\bar{p}^2}\) is negative. If this quantity is positive, the general inequality
\[(1-\alpha\beta)^2\geq(1-\alpha^2)(1-\beta^2)\]
shows that \(\mathscr{E}d\tau\) is never negative and vanishes only when \(p=\bar{p}\), that is, only ordinarily, since the differential \(dx\) on the extremal is positive, just as \(D x\) is. If the equation
\[1-y^2\bar{p}^{\,2}=0\]
holds, the integrand of the integral \(J\), as expressed in \(x,y\), is indeed singular; but the original definition
\[J=\int y^2\frac{dw}{d\tau}\,d\tau = \int y\sqrt{1-y^2\bar{p}^{\,2}}\frac{dx}{d\tau}\,d\tau\]
shows that \(J_{23}\) is still a function \(\varphi(\tau)\) in the sense of \S~17. The quantity \(dJ_{23}\) vanishes in this case; \(du\) is given by
\[du=a(1-y^2p\bar{p})\,dx,\]
so it remains positive. Thus if \(\mathscr{E}\) does not vanish ordinarily everywhere on the curve \(\mathfrak{L}_1\), that is, if this curve does not coincide with one of the extremals (69), the quantity \(\overline{J}_{02}+J_{23}\) increases steadily as long as point 2 lies between 1 and 3; at those points themselves, of course, our argument no longer applies. As point 2 approaches positions 1 and 3, this quantity tends to the limiting values \(J_{13}\) and \(\overline{J}_{03}\); for when point 2 approaches a particular point on the parabola, formulas (69) and (71) give
\[\lim\frac{x}{a}=0,\quad \lim u=\lim\overline{J}_{02}=0.\]

Thus, if \(\mathfrak{L}_1\) is not one of the curves (69), the behavior of the quantity \(\mathscr{E}\), together with relation (70), gives \NFolio{K}{89}\[\overline{J}_{03}>J_{13},\quad \overline{J}_{03}>J_{013}.\]
That is, the sphere has a greater volume than the solid of the same surface area formed by rotating the curve \(\mathfrak{L}\).

\Sect{24}

As we follow the curve \(\mathfrak{C}\) from point 0 in the direction of increasing \(t\), let 6 be the first point after we leave 0 at which the quantity \(\Delta\) vanishes. We assume that this happens before the functions \(\xi\) and \(\eta\) lose the properties assumed for them along the curve \(\mathfrak{C}\), so that 6 is still a regular point of this curve. In its neighborhood the inequalities
\[|t-t_6|<\varepsilon,\quad |a-a_0|<\varepsilon\]
for the quantities \(t,a\) define a region \(\mathfrak{G}'\) in which the functions \(\xi,\eta,F(\xi,\eta,\xi_t,\eta_t)\) remain regular and the quantity \(\xi_t^2+\eta_t^2\) is nonzero. The corresponding points \((x,y)\), determined by the equations
\[x=\xi(t,a),\quad y=\eta(t,a),\]
no longer belong to the field of a part of the curve \(\mathfrak{C}\), since in general they cover certain regions of the plane twice. If, as before, the curve \(\mathfrak{C}_0\), which the extremals of the field meet transversally, begins at point 0, we call 6 the \emph{\Example{20}extremal focal point} of the curve \(\mathfrak{C}_0\) on the extremal \(\mathfrak{C}\); if the curve \(\mathfrak{C}_0\) contracts to point 0, through which all the extremals of the field then pass, 0 and 6 are called \emph{\Example{8}conjugate points}, or more fully \emph{extremally conjugate points}. For example, by \S~23, conjugate points in Problem II are characterized by the fact that their tangents intersect on the \(x\)-axis; the extremal focal point of an arbitrary curve \(\mathfrak{C}_0\) is defined by equation (65), which is easy to analyze.

Important properties of conjugate points and focal points depend on the fact that the quantity \(\Delta\) satisfies a linear differential equation determined by the extremal \(\mathfrak{C}\) alone. We are led to this equation by the geometric meaning of the quantity \(\Delta\), which we can see as follows. Let \NFolio{K}{90}\[\begin{aligned} x&=\xi(t,a),\quad y=\eta(t,a),\\ \bar x&=\xi(\tau,a+\delta a),\quad \bar y=\eta(\tau,a+\delta a) \end{aligned} \tag{72}\]
be two neighboring extremals of the field, and let the point \((\bar x,\bar y)\) lie on the normal to the first curve at the point \((x,y)\). The direction cosines of this line are
\[X=\frac{-y'}{\sqrt{x'^2+y'^2}},\quad Y=\frac{x'}{\sqrt{x'^2+y'^2}};\]
if we take the square roots to be positive, these quantities refer to the direction that is to the direction of increasing \(t\) as the \(+y\)-axis is to the \(+x\)-axis. The equation of the normal is
\[(\bar x-x)x'+(\bar y-y)y'=0,\]
and we can write equations (72) as
\[\bar x-x-\{\xi_t(\tau-t)+\xi_a\delta a+[\tau-t,\delta a]_2\}=0\]
and
\[\bar y-y-\{\eta_t(\tau-t)+\eta_a\delta a+[\tau-t,\delta a]_2\}=0,\]
where the quantities \(\xi_t,\xi_a,\ldots\) are to be evaluated at the pair of arguments \(t,a\). The functional determinant of the left-hand sides of these three equations with respect to \(\bar x,\bar y,\tau\), evaluated at \(x,y,t\), is
\[\begin{vmatrix} x'&y'&0\\ 1&0&-\xi_t\\ 0&1&-\eta_t \end{vmatrix}=x'^2+y'^2,\]
and so is nonzero. We can therefore expand the quantities \(\bar x-x\), \(\bar y-y\), \(\tau-t\) in powers of \(\delta a\); the linear terms are the same as if the equations were strictly linear in those three differences. Thus we have
\[\bar x-x=\frac{-\eta_t\Delta\delta a}{\xi_t^2+\eta_t^2}+[\delta a]_2,\quad \bar y-y=\frac{\xi_t\Delta\delta a}{\xi_t^2+\eta_t^2}+[\delta a]_2,\]
or, if we set
\[\omega=\frac{\Delta\delta a}{\sqrt{\xi_t^2+\eta_t^2}}, \tag{73}\]
\[\bar x-x=X\omega+[\delta a]_2, \quad \bar y-y=Y\omega+[\delta a]_2.\]
Thus \(\omega\) is the normal distance between the two extremals when \(\delta a\) becomes infinitely small, taken as positive or negative according as the direction toward the point \((\bar x,\bar y)\) agrees with the normal direction defined above or not.

\NFolio{K}{91}Now the point \((\bar x,\bar y)\) defined by equations (72) traces an extremal for an arbitrarily fixed value of \(\delta a\). If its equations, as in \S~4, are
\[P=0,\quad Q=0,\]
we can substitute \(\bar x,\bar y\) for \(x,y\) in them and differentiate with respect to \(\delta a\); if we then set \(\delta a=0\), the first equation, for example, gives
\[\frac{\partial P}{\partial x}\frac{\partial\bar x}{\partial\delta a} +\frac{\partial P}{\partial x'}\frac{\partial\bar x'}{\partial\delta a} +\frac{\partial P}{\partial x''}\frac{\partial\bar x''}{\partial\delta a} +\frac{\partial P}{\partial y}\frac{\partial\bar y}{\partial\delta a}\text{\Sic{K-22}}+\cdots=0.\]
We can also express this result as follows: the equations
\[\delta P=0,\quad \delta Q=0\]
hold if we set
\[\delta x=\omega X, \quad \delta y=\omega Y. \tag{74}\]
The latter equations define what we shall call a \emph{\Example{48}normal variation}. Indeed, up to terms \([\delta a]_2\), the equations
\[\delta a\frac{\partial\bar x}{\partial\delta a}=\omega X, \quad \delta a\frac{\partial\bar y}{\partial\delta a}=\omega Y\]
obviously hold, so under assumption (74) we can treat the operations
\[\delta, \quad \delta a\frac{\partial}{\partial\delta a}\]
as identical. To carry out the calculations just indicated, we start from the identities
\[P=F_x-\frac{dF_{x'}}{dt},\quad \delta P=\delta F_x-\frac{d\delta F_{x'}}{dt}.\]
The latter readily gives
\[\begin{aligned} \delta P={}&\left(F_{xx}-\frac{dF_{xx'}}{dt}\right)\delta x +\left(F_{xy}-\frac{dF_{x'y}}{dt}\right)\delta y\\ &-\frac{d}{dt}(F_{x'x'}\delta x'+F_{x'y'}\delta y') +(F_{xy'}-F_{yx'})\delta y', \end{aligned}\]
and similarly we find
\[\begin{aligned} \delta Q={}&\left(F_{yx}-\frac{dF_{xy'}}{dt}\right)\delta x +\left(F_{yy}-\frac{dF_{yy'}}{dt}\right)\delta y\\ &-\frac{d}{dt}(F_{y'x'}\delta x'+F_{y'y'}\delta y') +(F_{yx'}-F_{xy'})\delta x'. \end{aligned}\]
\NFolio{K}{92}Now we introduce the quantity \(F_1\) defined in \S~16 and take into account that for the normal variation (74) we have
\[y'\delta x'-x'\delta y'=-\omega'\sqrt{x'^2+y'^2}.\]
If we also set
\[F^1=F_1(x'^2+y'^2)\]
and
\[\begin{aligned} F_2={}&\left(F_{xx}-\frac{dF_{xx'}}{dt}\right)X^2 +\left(2F_{xy}-\frac{dF_{x'y}}{dt}-\frac{dF_{y'x}}{dt}\right)XY\\ &+\left(F_{yy}-\frac{dF_{yy'}}{dt}\right)Y^2 +(F_{xy'}-F_{yx'})(XY'-YX'), \end{aligned}\]
the expressions we have written for \(\delta P\) and \(\delta Q\) give
\[X\delta P+Y\delta Q =F_2\omega-X\frac{d}{dt}(F^1X\omega')-Y\frac{d}{dt}(F^1Y\omega').\]
Taking the identities
\[X^2+Y^2=1, \quad XX'+YY'=0\]
into account, we find from this
\[X\delta P+Y\delta Q=F_2\omega-\frac{d}{dt}\left(F^1\frac{d\omega}{dt}\right). \tag{75}\]
This is a pure identity under assumption (74) for arbitrary values of \(\omega\), a fact we shall use later.

If we take the value (73) for \(\omega\), we find
\[X\delta P+Y\delta Q=0, \quad F_2\omega-\frac{d}{dt}\left(F^1\frac{d\omega}{dt}\right)=0.\]
Thus if, along the piece of the extremal
\[x=\xi(t,a),\quad y=\eta(t,a)\]
under consideration, say along arc 06, the quantity \(F_1\) is nonzero, then \(\omega\) satisfies a linear differential equation whose coefficients, when the equation is written in the form
\[\omega''+M\omega'+N\omega=0,\]
are regular functions of \(t\) from \(t_0\) to \(t_6\). Hence, unless the quantity \(\omega\) vanishes identically, it cannot vanish at the same time as its derivative with respect to \(t\). By equation (73) the same holds for \(\Delta\), so in any case
\[\Delta_t(t_6,a_0)\gtrless0.\]

\NFolio{K}{93}\Sect{25}

The inequality we have found shows that the equation
\[\Delta(t,a)=0, \tag{76}\]
which is satisfied by the pair of values \(t_6,a_0\), can be solved for \(t\) in a neighborhood of that pair. If we write this equation in the form
\[\Delta_t(t_6,a_0)(t-t_6)+\Delta_a(t_6,a_0)(a-a_0)+[a-a_0,t-t_6]_2=0,\]
it is clear that it gives
\[t-t_6=-\left.\frac{\Delta_a}{\Delta_t}\right|^6(a-a_0)+[a-a_0]_2.\]
Substituting this value in the expansions of \(\xi\) and \(\eta\) in the neighborhood of point 6, we find that the equations
\[\begin{aligned} x&=\xi(t,a)=x_6+[a-a_0]_1,\\ y&=\eta(t,a)=y_6+[a-a_0]_1 \end{aligned} \tag{77}\]
define a curve through point 6, which we shall denote by \(\mathfrak{E}\) (Fig. 12). It is regular at every point corresponding to a sufficiently small, nonzero value of \(|a-a_0|\); at point 6 itself it may have a cusp or, in a special case, contract entirely to that point. The latter happens when the power series \([a-a_0]_1\) in equations (77) vanish identically. The increments of the coordinates as we move along this curve are given by the following expressions: \FigLine{\Fig{12}}
\[Dx=\frac{dx}{da}\,da=\left(\xi_a+\xi_t\frac{dt}{da}\right)da =\frac{\xi_t\Delta_a-\xi_a\Delta_t}{-\Delta_t}\,da,\]
\[Dy=\frac{dy}{da}\,da=\left(\eta_a+\eta_t\frac{dt}{da}\right)da =\frac{\eta_t\Delta_a-\eta_a\Delta_t}{-\Delta_t}\,da.\]
Now since \(\xi_t\) and \(\eta_t\) do not vanish simultaneously, equation (76) can be written in one of the forms
\[\eta_a=\frac{\eta_t\xi_a}{\xi_t}, \quad \xi_a=\frac{\xi_t\eta_a}{\eta_t},\]
\NFolio{K}{94}and from it we can infer one of the chains of equalities
\[\begin{aligned} Dy&=\frac{\eta_t}{\xi_t}\left(\xi_a+\xi_t\frac{dt}{da}\right)da=\frac{\eta_t}{\xi_t}Dx,\\ Dx&=\frac{\xi_t}{\eta_t}\left(\eta_a+\eta_t\frac{dt}{da}\right)da=\frac{\xi_t}{\eta_t}Dy. \end{aligned} \tag{78}\]
Thus at each point of the curve \(\mathfrak{E}\) sufficiently close to 6, the extremal of the field with the same value of \(a\) as that point is tangent to the curve. The curve is therefore an \Example{14}envelope of the extremals of the field, and this proves that such an envelope exists under the assumptions we have made.

Now along the curve \(\mathfrak{E}\) we approach point 6, which corresponds to \(a=a_0\), if we change \(a\) by \(da\) and assume
\[(a-a_0)da<0. \tag{79}\]
If, in addition, \(\xi_t\) does not vanish at point 6 and
\[\xi_t\frac{dx}{da}\bigg|^6(a-a_0)<0, \quad \left.\left|\frac{dx}{da}\right|\,\right|^6>0, \tag{80}\]
then under assumption (79) we have
\[\xi_t\frac{dx}{da}\bigg|^6 da>0.\]
Thus, for the sign of the quantity \(a-a_0\) prescribed by relation (80), the quantities \(\xi_t\) and \(Dx\) have the same sign, and the direction of motion along the curve \(\mathfrak{E}\) toward point 6 agrees with the direction of increasing \(t\) along the tangent extremal. We call the half of the curve \(\mathfrak{E}\) for which inequality (80) holds \(\mathfrak{E}_1\); along it we have, by (78), the two equations
\[Dx=\alpha\cdot\xi_tdt=\alpha dx, \quad Dy=\alpha\cdot\eta_tdt=\alpha dy, \tag{81}\]
where \(\alpha\) is positive. The existence of such an arc \(\mathfrak{E}_1\) is in doubt only in the case
\[\frac{dx}{da}\bigg|^6=0, \quad \left.\xi_t\Delta_a-\xi_a\Delta_t\right|^6=0,\]
in which the equation
\[\Delta_t\frac{dy}{da}\bigg|^6=\left.\eta_t\Delta_a-\eta_a\Delta_t\right|^6 =\left.\eta_t\left(\Delta_a-\frac{\Delta_t\xi_a}{\xi_t}\right)\right|^6=0\]
also holds. The curve \(\mathfrak{E}\) may then have a cusp at point 6 (Fig. 13); only if both branches lead away from \NFolio{K}{95}point 6 in the direction that corresponds to increasing values of \(t\) on the curve \(\mathfrak{C}\) is there no arc \(\mathfrak{E}_1\). We call this the exceptional case.

\FigLine{\Fig{13}}

As before, let 0 be a point on the curve \(\mathfrak{C}_0\), and let 3 be a point on the same extremal of the field as 0, to which the arguments \(a\) and \(t\) refer. Then the quantity
\[u=\overline{J}_{03}=\int_0^3F(\xi,\eta,\xi_t,\eta_t)dt\]
is a regular function of \(a\) and \(t\), not only in the field, as we know, but also in the region \(\mathfrak{G}'\) in which the quantities \(\xi,\eta\,F(\xi,\eta,\xi_t,\eta_t)\)\Sic{K-23} remain regular. The equations
\[\frac{\partial u}{\partial a}=F_{x'}(\xi,\eta,\xi_t,\eta_t)\xi_a +F_{y'}(\xi,\eta,\xi_t,\eta_t)\eta_a,\]
\[\frac{\partial u}{\partial t}=F(\xi,\eta,\xi_t,\eta_t),\]
first derived for the field, therefore hold in the region \(\mathfrak{G}'\) as well, since their right- and left-hand sides remain regular functions of \(a\) and \(t\) there. In particular, let 3 be a point on the curve \(\mathfrak{E}\); then as we move along it we have
\[\begin{aligned} du={}&F_{x'}(\xi,\ldots,\eta_t)(\xi_a da+\xi_tdt) +F_{y'}(\xi,\ldots,\eta_t)(\eta_ada+\eta_tdt)\\ ={}&F_{x'}(\xi,\ldots,\eta_t)Dx+F_{y'}(\xi,\ldots,\eta_t)Dy. \end{aligned}\]
On the other hand, form the integral
\[J_{36}=\int_3^6F(x,y,Dx,Dy)\]
along the curve \(\mathfrak{E}\), with the symbol \(D\) indicating motion along the curve \(\mathfrak{E}\) toward point 6. Then
\[dJ_{36}=-F(x,y,Dx,Dy)=-F(\xi,\eta,Dx,Dy).\]
This quantity is the negative of the one found for \(du\) if we can apply the homogeneity equations \NFolio{K}{96}\[F_{x'}(\xi,\eta,\xi_t,\eta_t)=F_{x'}(\xi,\eta,Dx,Dy),\]
\[F_{y'}(\xi,\eta,\xi_t,\eta_t)=F_{y'}(\xi,\eta,Dx,Dy),\]
that is, if equations (81) hold and \(\alpha\) is positive, so that point 3 belongs to the arc \(\mathfrak{E}_1\). In this case we have the equations
\[\begin{aligned} F_{x'}(\xi,\ldots,\eta_t)Dx+F_{y'}(\xi,\ldots,\eta_t)Dy ={}&F_{x'}(\xi,\eta,Dx,Dy)Dx\\ &+F_{y'}(\xi,\eta,Dx,Dy)Dy\\ ={}&F(\xi,\eta,Dx,Dy), \end{aligned}\]
\[du+dJ_{36}=d(\overline{J}_{03}+J_{36})=0.\]
Now as the distance between points 3 and 6 becomes infinitely small and the extremals 03 and \(\mathfrak{C}\) consequently coincide, the equation
\[\lim(\overline{J}_{03}+J_{36})=\overline{J}_{06}\]
obviously holds, so in general
\[\overline{J}_{03}+J_{36}=\overline{J}_{06}. \tag{82}\]
If the curve \(\mathfrak{E}\) shrinks to point 6, we obviously get
\[J_{36}=0.\]
Thus the values of \(\overline{J}_{06}\) along the different extremals of the field are equal.

We can now count the curve 036, which consists of the extremal arc 03 and the piece 36 belonging to the curve \(\mathfrak{E}_1\), as lying in the narrower neighborhood of the arc 06. For once the distance 36 is small enough, the tangents to the arc 36 differ as little as we please from the tangent at point 6, and the tangents to the extremal 03, which passes continuously into the arc 06, differ as little as we please from those to that arc. The arc 036 is thus one of the curves \(\mathfrak{L}\) with which we would have to compare the arc 06 if the latter were to make the integral \(J\) so much as a weak extremum among the other lines joining the curve \(\mathfrak{C}_0\) to point 6. The difference
\[\overline{J}_{06}-J_{036}=\overline{J}_{06}-(\overline{J}_{03}+J_{36})\]
would then have to have a fixed sign without vanishing, whereas by (82) its value is zero. Thus the extremal arc 06 certainly gives no extremum of the integral \(J\), not even a weak one; rather, the extremum ceases at point 6 in the manner specified more precisely by equation (82). This proves the following result, assuming the existence of the field.

\NFolio{K}{97}If the extremal \(\mathfrak{C}\) cuts the regular curve \(\mathfrak{C}_0\) transversally at point 0 and point 5 moves along the extremal, then the arc 05 ceases to give a weak extremum of the integral \(J\) among lines from point 5 to the curve \(\mathfrak{C}_0\) as soon as point 5 reaches the focal point of the curve \(\mathfrak{C}_0\). When the curve \(\mathfrak{C}_0\) shrinks to a point 0, the same holds for the extremum among curves joining the fixed points 0 and 5, as soon as point 5 reaches the point conjugate to 0. There is an exception only when the envelope of the curves of the field, which always exists, has a cusp of a special kind at the focal point. In that case our argument shows that arbitrarily close to the piece of extremal bounded by two conjugate points there are other such pieces which have the same initial point and which certainly no longer give an extremum. In Fig. 13, for example, we obviously have
\[\overline{J}_{13}=\overline{J}_{06}+J_{63}.\]

\Sect{26}

\textbf{Example.} For the rectilinear elastic oscillation of a material point, Hamilton's principle leads to the integral
\[J=\int dx\,(p^2-y^2),\]
whose extremals are determined by the simple equation
\[\frac{dp}{dx}+y=0.\]
The extremals
\[y=a\sin x\]
all pass through the fixed point \(0\ (x=y=0)\), to which we suppose the curve \(\mathfrak{C}_0\) to have shrunk. If we set \(x=t\), we get
\[\Delta=\frac{\partial(x,a\sin x)}{\partial(x,a)}=\sin x;\]
hence \(x=\pi\) at point 6, conjugate to point 0, and in its neighborhood \(x\) and \(a\sin x\) are obviously regular functions. The curve \(\mathfrak{E}\) shrinks to point 6, since all the extremals \NFolio{K}{98}of the family under consideration pass through it. The integrals \(J\) taken along them have the same value:
\[J_{06}=\int_0^\pi a^2dx(\cos^2x-\sin^2x) =\frac{a^2\sin2x}{2}\bigg|_0^\pi=0.\]

The same case occurs for the great circles of the sphere as shortest lines; for each point, the diametrically opposite point is conjugate to it. On the geodesics issuing from an umbilic of a triaxial ellipsoid, the diametrically opposite umbilic is conjugate to the initial point, and the geodesic arcs joining the two are of equal length.

The simplest example of the general equation (82) is the basic property of the \Example{17}evolute: its arc measures the difference between the radii of curvature of the \Example{18}involute corresponding to the end points of the arc. We get this theorem by applying equation (82) to Problem I and taking the involute as the curve \(\mathfrak{C}_0\).

\textbf{Problem VI (\S~11).} A similarity transformation whose center lies on the \(x\)-axis and has abscissa \(x_0\) is defined by the equations
\[\bar y=\alpha y, \quad \bar x-x_0=\alpha(x-x_0), \quad \bar x=\alpha x-(\alpha-1)x_0.\]
Thus if the equations
\[y=\frac{a(1+p^2)^2}{2p^3}, \quad x=b+\frac{a}{2}\left(\frac{3}{4p^4}+\frac{1}{p^2}+\lg p\right)\]
represent an extremal, the point \((\bar x,\bar y)\) likewise describes an extremal. Any tangent to such an extremal, with \(X,Y\) as variable coordinates, has the equation
\[Y-y=p(X-x),\]
and so meets the \(x\)-axis at a point \(T\) whose abscissa is
\[X=x-\frac{y}{p}.\]
Now, since it follows from this that
\[\frac{dX}{dp}=\frac{y}{p^2},\]
and the values \(p=0,p=+\infty\) give the corresponding values \(-\infty,+\infty\) for \(X\), the point \(T\), when \(a\) and hence \(y\) are positive, runs along the \(x\)-axis exactly once in the positive direction as \NFolio{K}{99}\(p\) increases through all positive values and the point of contact of the tangent in question thus traces the whole curve (\S~11).

Now let \(\mathfrak{C}_0\) be a straight line (Fig. 14) inclined at an acute angle \(\psi\) to the \(+x\)-axis. An extremal \(\mathfrak{C}\) cuts it transversally at point 0 if the equation
\[\tg\psi=\frac{2p}{3+p^2}=\frac{p}{1+\frac12(1+p^2)}\]
holds there, which obviously gives
\[\tg\psi<p. \tag{83}\]
To a given value of \(\tg\psi\) there correspond two real values of \(p\) whose product is 3 whenever the inequality
\[\tg\psi<\frac1{\sqrt3},\quad \psi<30^\circ\]
holds. One of those values, which we use to construct \(\mathfrak{C}\), is therefore less than \(\sqrt3\) and belongs to a point on the branch of the extremal whose pieces give a minimum of resistance (\S~18). Further, if 7 is the point where the tangent to the extremal at point 0 meets the \(x\)-axis, and 8 is where this axis meets the line \(\mathfrak{C}_0\), then by (83) point 7 lies to the right of 8, that is, on the positive side. If, then, a point runs along the extremal \(\mathfrak{C}\) we have constructed, starting at 0 in the direction of increasing \(x\), and thus of decreasing \(p\), the point \(T\) moves from position 7 toward \(-\infty\) and so reaches position 8 on the way. Let 6 be the point of contact of the tangent to the curve \(\mathfrak{C}\) through 8.

\FigLine{\Fig{14}}

Now make point 8 the center of a family of similarity transformations. These carry the curve \(\mathfrak{C}\) \NFolio{K}{100}into a family of extremals that cut the line \(\mathfrak{C}_0\) transversally and touch the tangent 68. This tangent thus serves as the envelope \(\mathfrak{E}\) of the general theory, 6 is the focal point of the line \(\mathfrak{C}_0\) on the curve \(\mathfrak{C}\), and \(\mathfrak{E}_1\) is the segment 68. If 2 is any point on this segment and the extremal of the constructed family that touches it there meets the line \(\mathfrak{C}_0\) at point 1, then for the resistance integral we have the equation
\[\overline{J}_{12}+J_{26}=\overline{J}_{06},\]
where \(J_{26}\) is taken along the line 68. Thus if we let point 5 run along the curve \(\mathfrak{C}\), the arc 05 gives a weak minimum of resistance among the curves drawn from point 5 to the line \(\mathfrak{C}_0\) as long as point 5 belongs to the arc 06. When it reaches position 6, the equation above shows how the minimum property is lost already for the arc 06.

The method used in Problem VI to construct and delimit a field can be carried over to any problem in which the extremals of a family are carried into one another by a known continuous group of transformations. The boundaries of the field lie where the so-called trajectories of the transformation touch the extremals of the family.

\Sect{27}

In particular problems it is usually easy to see that extremals can be surrounded by fields, at least piece by piece. But to state general theorems about this, we turn to an argument of a general kind from the theory of functions, which we will use again later.

In the differential equations
\[\frac{dy}{dx}=f(x,y,z,\ldots),\quad \frac{dz}{dx}=g(x,y,z,\ldots),\ldots, \tag{84}\]
let the number of equations and the number of unknowns \(y,z,\ldots\) both be \(n\), and let the right-hand sides be regular in the neighborhood of the point
\[x=x_0,\quad y=Y_0,\quad z=Z_0,\ldots. \tag{85}\]
\NFolio{K}{101}Then, as we know, there is a system of solutions whose members take, at \(x=x_0\), the arbitrarily prescribed values
\[y=y_0,\quad z=z_0,\ldots,\]
provided the quantities
\[|y_0-Y_0|,\quad |z_0-Z_0|,\ldots\]
lie below a certain bound. To find series for these solutions, we differentiate equations (84) with respect to \(x\) and eliminate the derivatives, so that everything on the right is expressed in functions of \(x,y,z,\ldots\) alone. If in the expressions so found, which are also regular at the point (85), we substitute for \(x,y,z,\ldots\) the values \(x_0,y_0,z_0,\ldots\), we get the coefficients of the Taylor expansions of those particular solutions \(y,z,\ldots\) in powers of \(x-x_0\). As the proofs of existence of the solutions show, these coefficients are smaller in absolute value than the corresponding coefficients of a certain convergent power series in the argument \(x-x_0\) that is independent of the particular choice of the quantities \(y_0,z_0,\ldots\). If we take the latter as variable, then the series found for \(y,z,\ldots\) converge uniformly in a certain region. Their values at a given argument \(x\) can thus be represented as power series in \(y_0-Y_0,z_0-Z_0,\ldots\). Obviously we can write
\[\begin{aligned} y&=y_0+(x-x_0)[x-x_0,y_0-Y_0,z_0-Z_0,\ldots]_0,\\ z&=z_0+(x-x_0)[x-x_0,y_0-Y_0,z_0-Z_0,\ldots]_0,\ldots, \end{aligned}\]
so that the functional determinant
\[\frac{\partial(y,z,\ldots)}{\partial(y_0,z_0,\ldots)}\]
takes, at \(x=x_0\), the value \(1\). Thus the values of \(y,z,\ldots\) at any particular argument \(x\) are independent of one another as functions of the quantities \(y_0,z_0,\ldots\).

Now let the quantities \(Y,Z,\ldots\) be defined as regular functions of \(x\) satisfying equations (84) on a real interval \(\mathfrak J\) bounded below by the value \(x_0\). At that value let
\[Y=Y_0,\quad Z=Z_0,\ldots,\]
and at \(x=x_1\) let
\[Y=Y_1,\quad Z=Z_1,\ldots;\]
let every set of values \((x,Y,Z,\ldots)\) attained in the interval \(\mathfrak J\) be one in whose neighborhood the functions \(f,g,\ldots\) \NFolio{K}{102}are regular. The argument just given then shows that there are positive quantities \(\delta,\varepsilon\) such that a system of solutions exists which is regular on the interval
\[x_0\leq x\leq x_0+\varepsilon \tag{86}\]
and which, if \(x_1\) denotes any point of that interval and the inequalities
\[|y_1-Y_1|<\delta,\quad |z_1-Z_1|<\delta,\ldots\]
hold, takes at \(x=x_1\) the prescribed values \(y_1,z_1,\ldots\). The values \(y,z,\ldots\) at any given point of the interval (86) are then, in a neighborhood of the set of values \((Y_1,Z_1,\ldots)\), regular, mutually independent functions of \(y_1,z_1,\ldots\). Furthermore, let \(\gamma\) be the least upper bound of all possible values of \(\varepsilon\); then the quantity
\[\bar x=x_0+\gamma\]
cannot lie in the interior of the interval \(\mathfrak J\). For if it did, we could choose positive quantities \(\bar\varepsilon,\bar\delta\) such that for the interval
\[-\bar\varepsilon<x-\bar x<\bar\varepsilon \tag{87}\]
the quantity \(\bar\delta\) would have the same meaning as \(\delta\) has for the region (86). But since the latter comes arbitrarily close to the point \(\bar x\), it contains points \(x_1\) that also belong to the region (87). If, then, \(\delta_1\) is the smaller of the quantities \(\delta,\bar\delta\), and we assume
\[|y_1-Y_1|<\delta_1\text{\Sic{K-24}}\quad |z_1-Z_1|<\delta_1,\ldots,\]
every set of values \(y_1,z_1,\ldots\) satisfying these inequalities defines a system of solutions regular in both regions (86), (87), and hence in the entire region
\[x_0\leq x<\bar x+\bar\varepsilon,\]
whose values at a given point are regular, mutually independent functions of the quantities \(y_1,z_1,\ldots\). If, then, we set
\[\varepsilon_1=\gamma+\bar\varepsilon,\quad \bar x+\bar\varepsilon=x_0+\varepsilon_1,\]
the quantity \(\delta_1\) would have the same meaning for the region
\[0\leq x-x_0<\varepsilon_1\]
as \(\delta\) has for the region (86). But that would contradict the definition of the least upper bound, since \(\varepsilon_1>\gamma\). Thus the least upper bound of all the values \(x_0+\varepsilon\) lies outside the \NFolio{K}{103}interval \(\mathfrak J\) or at its boundary. We can therefore identify the interval (86) with any other interval that extends from \(x_0\) to within an arbitrarily small distance of the boundary of the interval \(\mathfrak J\).

This shows that we can surround the integral manifold \((x,Y,Z,\ldots)\) with neighboring ones in the following way. There are solutions
\[y=\Phi(x,a,b,\ldots,k),\quad z=\Psi(x,a,b,\ldots,k),\ldots\]
containing \(n\) constants \(a,b,\ldots,k\) which reduce to the solutions \(Y,Z,\ldots\) for a certain particular set of values
\[a=A,\quad b=B,\ldots,\quad k=K\]
and are regular functions of their \(n+1\) arguments whenever \(x\) lies in the interior of the interval \(\mathfrak J\) and the differences
\[|a-A|,\quad |b-B|,\ldots,\quad |k-K|\]
are small enough. Under these assumptions the functional determinant
\[\frac{\partial(\Phi,\Psi,\ldots)}{\partial(a,b,\ldots)}\]
is nonzero.

\Sect{28}

Expand the integrand in the integral
\[J+\Delta J=\int F(x+\delta x,y+\delta y,x'+\delta x',y'+\delta y')\,dt\]
in a Taylor series. Then the integral of twice the sum of all the terms quadratic in the variations is
\[\int dt\{F_{xx}\delta x^2+2F_{xy}\delta x\delta y+\cdots+F_{x'x'}\delta x'^2+\cdots\}.\]
This expression comes from the variation
\[\delta J=\int(F_x\delta x+F_y\delta y+F_{x'}\delta x'+F_{y'}\delta y')\,dt\]
if we apply the operation \(\delta\) according to the rules of differentiation, treating \(t,\delta x,\delta x',\delta y,\delta y'\) as constant under this operation. We accordingly denote that expression by \(\delta^2J\) and call it the \emph{\Example{72}second variation} of \(J\). If the variations \(\delta x,\delta y\) contain a constant factor \(\varepsilon\), then obviously
\[\Delta J=\delta J+\frac12\delta^2J+[\varepsilon]_3, \tag{88}\]
\NFolio{K}{104}and \(\delta^2J\) contains the factor \(\varepsilon^2\). Now we can write
\[\delta J=F_{x'}\delta x+F_{y'}\delta y+ \int dt(P\delta x+Q\delta y),\]
so, since the symbol \(\delta\) can be interchanged with that of integration with respect to \(t\), it follows that
\[\delta^2J=\delta F_{x'}\delta x+\delta F_{y'}\delta y+ \int dt(\delta P\delta x+\delta Q\delta y),\]
a formula very easily checked by calculation. In the particular case
\[\left.\delta x\right|^0=\left.\delta x\right|^1= \left.\delta y\right|^0=\left.\delta y\right|^1=0\]
we get
\[\delta^2J_{01}=\int_0^1dt(\delta P\delta x+ \delta Q\delta y).\]

Apply this formula to a normal variation defined by the equations
\[\delta x=\omega X, \quad \delta y=\omega Y,\]
where \(X,Y\) have the same meaning as in \S~24 and \(\omega\) vanishes at points 0 and 1. Then, by identity (75) derived there,
\[\delta^2J_{01}=\int_0^1\omega(X\delta P+Y\delta Q)\,dt =\int_0^1\omega\left(F_2\omega-\frac{d(F^1\omega')}{dt}\right)dt, \tag{89}\]
or, after an integration by parts,
\[\delta^2J_{01}=\int_0^1dt\,(F^1\omega'^2+F_2\omega^2). \tag{90}\]

Now let 0 and 6 again be conjugate points, and let the arc 02 extend beyond the latter. Then by \S~24 the equation
\[F_2\omega-\frac{d(F^1\omega')}{dt}=0 \tag{91}\]
has a solution that vanishes at points 0 and 6 and changes sign at point 6; let the arc 02 be bounded so that 0 and 6 are the only zeros of the solution \(\omega\) on it. If \(\varepsilon\) is a sufficiently small constant and \(F^1\) is nonzero along the entire arc 02, then by \S~27 the equation
\[(F_2-\varepsilon)w-\frac{d(F^1w')}{dt}=0\]
has a solution which, like \(\omega\), is regular on the stretch 02, satisfies the equation \NFolio{K}{105}\[\left.w\right|^0=\left.\omega\right|^0=0,\]
and likewise has a single zero 7 between 0 and 2, which coincides with 6 for \(\varepsilon=0\). Then by the general formulas (89) we have, for the normal variation
\[\delta x=Xw\alpha, \quad \delta y=Yw\alpha,\]
in which \(\alpha\) is constant, the formula
\[\delta^2J_{07}=\alpha^2\int_0^7 w\left(F_2w-\frac{d(F^1w')}{dt}\right)dt =\alpha^2\varepsilon\int_0^7w^2dt.\]
If, then, on the interval 72 we set
\[\delta x=\delta y=0,\]
we have, since point 7 lies in the interior of the interval 02 when \(\varepsilon\) is small enough,
\[\delta^2J_{02}=\delta^2J_{07}=\alpha^2\varepsilon\int_0^7\omega^2dt\text{\Sic{K-25}},\]
and since the curve being varied is an extremal, by (88)
\[\delta J_{02}=0, \quad \Delta J_{02}=\frac12\delta^2J_{07}+[\alpha]_3 =\frac{\alpha^2\varepsilon}{2}\int_0^7\omega^2dt+[\alpha]_3.\]
This quantity obviously has, as soon as \(\alpha\) is small enough, the same sign as \(\varepsilon\), and can thus be either positive or negative, so the arc 02 certainly gives no extremum of the integral \(J\).

This argument, whose main ideas are due to Erdmann and Weierstrass, differs from those given in \S\S~24, 25 in that they generally show the absence of an extremum even for an arc bounded by two conjugate points, but leave out an exceptional case. The argument just given extends to the exceptional case as well, but always requires the arc under consideration to extend beyond the point conjugate to its initial point.

If the arc 01 contains no pair of conjugate points and \(F^1\) does not vanish on it, formula (90) shows that the sign of the second variation agrees with that of the quantity \(F_1\) or \(F^1\). For if \(u\) is a regular function of \(t\) from \(t_0\) to \(t_1\), then obviously
\[\int_0^1(u'\omega^2+2u\omega\omega')\,dt =\int_0^1\frac{d}{dt}(u\omega^2)\,dt =u\omega^2\bigg|_0^1=0,\]
\NFolio{K}{106}\[\delta^2J_{01}=\int_0^1dt\,[F^1\omega'^2+2u\omega\omega'+(F_2+u')\omega^2], \tag{92}\]
and in this expression the integrand has the same sign as \(F_1\) if \(u\) can be chosen to satisfy the equation
\[(F_2+u')F^1-u^2=0; \tag{93}\]
then we simply have
\[\delta^2J_{01}=\int_0^1F^1\left(\omega'+\frac{u\omega}{F^1}\right)^2dt. \tag{94}\]
But equation (93), like any equation of the form
\[u'=Lu^2+Mu+N,\]
can be reduced to a second-order linear differential equation. Setting
\[u=-\frac1L\frac{\omega'}{\omega}\]
gives
\[\omega''-\left(M+\frac{L'}L\right)\omega'+LN\omega=0.\]
In this way equation (93) leads to exactly equation (91), which the quantity \(\Delta(t,a):\sqrt{\xi_t^2+\eta_t^2}\) satisfies. Under our assumption this quantity is nonzero along the arc 01, so it gives a quantity \(u\) that is regular in the interval of integration:
\[u=-\frac{F^1\sqrt{\xi_t^2+\eta_t^2}}{\Delta(t,a)}\frac{d}{dt}\left(\frac{\Delta(t,a)}{\sqrt{\xi_t^2+\eta_t^2}}\right).\]
Thus if a family of extremals is known, formula (94) can be worked out explicitly for an arc of the kind assumed and for a normal variation.

To prove that we have an extremum in comparison with all curves that arise from \(\mathfrak C\) by a normal variation and belong to a narrower neighborhood, we replace equation (93) by the following, taking \(\varepsilon\) to be a sufficiently small constant:
\[(F_2+u')F^1-u^2=\varepsilon^2.\]
By \S~27, if \(\varepsilon\) is small enough, this equation, like the former, has a solution regular from 0 to 1. Substituting it into formula (92) makes the quadratic form under the integral sign definite, and from the formula \NFolio{K}{107}\[\Delta J_{01}=\frac12\delta^2J_{01}+\int_0^1[\omega,\omega']_3\,dt\]
it readily follows that the extremum does indeed occur.

\Sect{29}

If 02 is any piece of curve that is regular in the neighborhood of each of its points (\S~1), then along it \(x\) and \(y\) can always be represented as regular, single-valued functions of a parameter \(t\), for example of the arc length measured from 0 toward 2. This length is defined by the equations
\[\frac{dt}{dx}=\sqrt{1+\left(\frac{dy}{dx}\right)^2}, \quad \frac{dt}{dy}=\sqrt{1+\left(\frac{dx}{dy}\right)^2},\]
in which each square root has the same sign as the differential in the denominator beneath it when we proceed in the direction 02. For if at point 1 the quantity \(dy:dx\) is finite and \(y\) is thus a regular function of \(x\), the same is true of \(\frac{dt}{dx}\), and this quantity is nonzero:
\[\frac{dt}{dx}=\left.\frac{dt}{dx}\right|^1+[x-x_1]_1, \quad t-t_1=\left.\frac{dt}{dx}\right|^1(x-x_1)+[x-x_1]_2.\]
But the second equation gives
\[x-x_1=[t-t_1]_1,\]
so that \(x\) and \(y\) are regular functions of \(t\) at point 1. We naturally get the same result by a similar expansion if \(dx:dy\) is finite and \(x\) can therefore be represented as a regular function of \(y\). The rule for the signs of the square roots makes \(dt\) always positive as we proceed in the direction 02, so that different values of \(t\) correspond to different points of the arc.

Now if the arc 02 forms part of an extremal and defines only sets of values \((x,y,x',y')\) in whose neighborhood the integrand \(F\) is regular, then the equations
\[x'^2+y'^2=1, \quad F_1=F^1, \quad F_x-F_{x'}'=F_y-F_{y'}'=0\]
hold, from which we derive the two equivalent systems:
\[\begin{aligned} F_x-F_{x'x}x'-F_{x'y}y'-F_{x'x'}x''-F_{x'y'}y''&=0,\\ x'x''+y'y''&=0; \end{aligned} \tag{95}\]
\NFolio{K}{108}\[\begin{aligned} F_y-F_{y'x}x'-F_{y'y}y'-F_{y'x'}x''-F_{y'y'}y''&=0,\\ x'x''+y'y''&=0. \end{aligned} \tag{96}\]
From either of these, \(x'',y''\) can be calculated as functions of \(x,y,x',y'\). They come out as fractions whose numerators are regular functions of \(t\) along the arc 02 and whose denominators are the determinants
\[\begin{vmatrix} F_{x'x'}&F_{x'y'}\\ x'&y' \end{vmatrix}, \quad \begin{vmatrix} F_{y'x'}&F_{y'y'}\\ x'&y' \end{vmatrix}.\]
Using the identities derived in \S~16, we can put these in the following form:
\[F_1y'(x'^2+y'^2)=F_1y'=\frac{\bar f_{qq}}{y'^2}, \quad F_1x'(x'^2+y'^2)=F_1x'=\frac{f_{pp}}{x'^2}\text{\Sic{K-87}}.\]
Thus if we reintroduce the restriction in force in \S~17, namely that the quantity \(F_1\) is nonzero for every line element of the arc 02, possibly excluding some singular solutions of equations (95), (96), then, using one or the other of the systems (95), (96), we get expressions for \(x''\) and \(y''\) that are regular in the neighborhood of every set of values \((x,y,x',y')\) defined by an element of the arc 02. If we write these expressions as
\[\frac{dx'}{dt}=M(x,y,x',y'), \quad \frac{dy'}{dt}=N(x,y,x',y')\]
and add the equations
\[\frac{dx}{dt}=x', \quad \frac{dy}{dt}=y',\]
whose right-hand sides are always regular, we have a system of the kind considered in \S~27, with \(x\) replaced by \(t\) and with the interval \(\mathfrak J\) extending from \(t_0\) or 0 to \(t_2\). There is therefore a system of solutions of the form
\[x=X(t,a,b,\alpha,\beta), \quad y=Y(t,a,b,\alpha,\beta), \tag{97}\]
in which the functions \(X,Y\) are regular when \(t\) belongs to that interval and the differences
\[|a-x_0|, \quad |b-y_0|, \quad |\alpha-x'_0|, \quad |\beta-y'_0|\]
are small enough; the identities
\[\begin{aligned} X(0,a,b,\alpha,\beta)&=a, &X_t(0,a,b,\alpha,\beta)&=\alpha,\\ Y(0,a,b,\alpha,\beta)&=b, &Y_t(0,a,b,\alpha,\beta)&=\beta \end{aligned} \tag{98}\]
then hold. Thus if we impose the condition \NFolio{K}{109}\[\alpha^2+\beta^2=1,\]
the second equation (95) gives
\[X_t^2+Y_t^2=1\]
for all \(t\), and the quantity \(t\) represents the arc length on all the curves
\[x=X, \quad y=Y\]
as well, measured from the point \((a,b)\).

\Sect{30}

Now introduce the equation
\[\Gamma(a,b)=0, \tag{99}\]
which, with \(a\) and \(b\) as coordinates, is to represent a curve \(\mathfrak C_0\) regular at the point \(a=x_0,b=y_0\), along which \(\Gamma_a\) and \(\Gamma_b\) never vanish together. Equations (97) then define a family of extremals that issue from points on the curve \(\mathfrak C_0\) at the value \(t=0\). They cut this curve transversally if we impose the further condition
\[\Lambda(a,b,\alpha,\beta)=\Gamma_bF_{x'}(\alpha,b,\alpha\,\beta)\text{\Sic{K-26}}-\Gamma_aF_{y'}(a,b,\alpha,\beta)=0. \tag{100}\]
Obviously
\[\begin{aligned} \Lambda_{\alpha} &=\Gamma_bF_{x'x'}(a,b,\alpha,\beta)-\Gamma_aF_{y'x'}(a,b,\alpha,\beta)\\ &=\beta F_1(a,b,\alpha,\beta)(\alpha\Gamma_a+ \beta\Gamma_b),\\ \Lambda_{\beta} &=-\alpha F_1(a,b,\alpha,\beta)(\alpha\Gamma_a+ \beta\Gamma_b); \end{aligned}\]
the functional determinant
\[\frac{\partial(\Lambda,\alpha^2+\beta^2)}{\partial(\alpha,\beta)} =2F_1(a,b,\alpha,\beta)(\alpha\Gamma_a+ \beta\Gamma_b)\]
is therefore nonzero if the same is true of the expression

\[\alpha\Gamma_a+\beta\Gamma_b,\]
and hence also if the quantity
\[x'_0\Gamma_a(x_0,y_0)+y'_0\Gamma_b(x_0,y_0)\]
does not vanish, that is, if the arc 02 does not touch the curve \(\mathfrak C_0\) at point 0. Such contact could occur only if the equations
\[\begin{gathered} x'_0\Gamma_a(x_0,y_0)+y'_0\Gamma_b(x_0,y_0)=0,\\ F_{y'}(x_0,y_0,x'_0,y'_0)\Gamma_a(x_0,y_0) -F_{x'}(x_0,\ldots,y'_0)\Gamma_b(x_0,y_0)=0 \end{gathered}\]
held together, from which the equation
\[F(x_0,y_0,x'_0,y'_0)=0\]
would follow. If, as in \S~15, we rule this out, the equations \NFolio{K}{110}\[\alpha^2+\beta^2=1, \quad \Lambda(a,b,\alpha,\beta)=0 \tag{101}\]
give \(\alpha\) and \(\beta\) as regular expressions with arguments \(a,b\). Since equation (99) also defines one of the quantities \(a,b\) as a regular function of the other, for example \(b\) as a function of \(a\) if the inequality
\[\Gamma_b(x_0,y_0)\gtrless0\]
holds, equations (99), (100), (101) express all four constants occurring in \(X\) and \(Y\) in terms of \(a\) alone. The equations of the family of extremals thus take the form
\[x=X=\xi(t,a), \quad y=Y=\eta(t,a),\]
and the functions \(\xi\) and \(\eta\) are regular at the point \((0,x_0)\). In this case we obviously have
\[\xi_t=X_t, \quad \xi_a=X_a+X_b\frac{db}{da}+X_{\alpha}\frac{d\alpha}{da}+X_{\beta}\frac{d\beta}{da},\]
and these equations remain valid if we replace \(\xi\) by \(\eta\) and \(X\) by \(Y\).

Now form the functional determinant
\[2D=\frac{\partial(X,Y,\alpha^2+\beta^2,\Gamma,\Lambda)}{\partial(t,a,b,\alpha,\beta)} = \begin{vmatrix} X_t&X_a&X_b&X_{\alpha}&X_{\beta}\\ Y_t&Y_a&Y_b&Y_{\alpha}&Y_{\beta}\\ 0&0&0&2\alpha&2\beta\\ 0&\Gamma_a&\Gamma_b&0&0\\ 0&\Lambda_a&\Lambda_b&\Lambda_{\alpha}&\Lambda_{\beta} \end{vmatrix}\]
and recall that by equations (98) we can write
\[X=a+\alpha t+[t]_2, \quad Y=b+\beta t+[t]_2.\]
Then for \(t=0\) we find
\[\begin{gathered} X_a=1, \quad X_b=X_{\alpha}=X_{\beta}=0, \quad X_t=\alpha,\\ Y_b=1, \quad Y_a=Y_{\alpha}=Y_{\beta}=0, \quad Y_t=\beta \end{gathered}\]
and hence, using the above values of \(\Lambda_{\alpha},\Lambda_{\beta}\),
\[D\big|^{t=0}= \begin{vmatrix} \alpha&1&0&0&0\\ \beta&0&1&0&0\\ 0&0&0&\alpha&\beta\\ 0&\Gamma_a&\Gamma_b&0&0\\ 0&\Lambda_a&\Lambda_b&\beta&-\alpha \end{vmatrix} F_1(\alpha\Gamma_a+\beta\Gamma_b) =-F_1(\alpha\Gamma_a+ \beta\Gamma_b)^2,\]
\NFolio{K}{111}a value that is obviously nonzero. If we now multiply the third, fourth, and fifth columns in \(D\) by

\[\frac{db}{da},\quad \frac{d\alpha}{da},\quad \frac{d\beta}{da}\]
and add them to the second, we get
\[\begin{aligned} D &= \begin{vmatrix} \xi_t&\xi_a\\ \eta_t&\eta_a \end{vmatrix} \begin{vmatrix} 0&\alpha&\beta\\ \Gamma_b&0&0\\ \Lambda_b&\Lambda_{\alpha}&\Lambda_{\beta} \end{vmatrix}\\ &= \begin{vmatrix} \xi_t&\xi_a\\ \eta_t&\eta_a \end{vmatrix} \Gamma_bF_1(\alpha\Gamma_a+\beta\Gamma_b); \end{aligned}\]
hence the quantity
\[\Delta=\frac{\partial(\xi,\eta)}{\partial(t,a)}\]
too is nonzero near point 0. The extremals we have constructed, which cut the curve \(\mathfrak C_0\) transversally, thus form, if we do not consider them beyond a certain limit, a field for the arc 02 or for a finite portion of it beginning at 0, in precisely the sense of \S~14.

When we form the quantity \(D\) for the curves\Sic{K-88} 02, it contains only the first and second derivatives of \(\Gamma\) at the set of values \(a=x_0,b=y_0\). From this we readily infer that any two curves \(\mathfrak C_0\) that osculate at point 0 have the same focal points on the extremal 02. If the curve \(\mathfrak C_0\) shrinks to a point 0, \(a\) and \(b\) are no longer free to vary and can be dropped from the arguments of \(X,Y\). By equations (98), the determinant
\[D_0(t)= \begin{vmatrix} X_t&X_{\alpha}&X_{\beta}\\ Y_t&Y_{\alpha}&Y_{\beta}\\ 0&\alpha&\beta \end{vmatrix} =\frac{\partial(X,Y,\alpha^2+\beta^2)}{\partial(t,\alpha,\beta)}\text{\Sic{K-89}}\]
can be written
\[D_0(t)= \begin{vmatrix} \alpha+[t]_1&t+[t]_2&[t]_2\\ \beta+[t]_1&[t]_2&t+[t]_2\\ 0&\alpha&\beta \end{vmatrix} =\begin{vmatrix} \alpha&t&0\\ \beta&0&t\\ 0&\alpha&\beta \end{vmatrix}+[t]_2=-t+[t]_2;\]
thus it does vanish at point 0 itself, but nowhere else in its neighborhood. Now if, for example, \(y'_0\) is nonzero, so that \(\beta\) is regular as a function of \(\alpha\) at \(x'_0\), and we set \NFolio{K}{112}\[X(t,\alpha,\sqrt{1-\alpha^2})=\xi(t,\alpha), \quad Y(t,\alpha,\sqrt{1-\alpha^2})=\eta(t,\alpha),\]
then \(\xi\) and \(\eta\) are regular at the point \((0,x'_0)\), and we have
\[\alpha+\beta\frac{d\beta}{d\alpha}=0,\]
\[\xi_{\alpha}=X_{\alpha}+X_{\beta}\frac{d\beta}{d\alpha}, \quad \eta_{\alpha}=Y_{\alpha}+Y_{\beta}\frac{d\beta}{d\alpha}.\]
It readily follows that
\[D_0(t)=\frac{\partial(\xi,\eta)}{\partial(t,\alpha)}\beta=\beta\Delta.\]

Thus \(\Delta\) too is nonzero in the neighborhood of point 0, and if 1 is a point of the arc 02 sufficiently close to 0, we can surround the arc 12, at least near point 1, with a field whose extremals all pass through point 0.

\Sect{31}

If we restrict the four constants occurring in \(X\) and \(Y\) only by the relations
\[\alpha^2+\beta^2=1, \quad \Gamma(a,b)=0,\]
we can express them in terms of two constants, say \(a\) and
\[c=\frac{\beta}{\alpha},\]
if the quantities
\[x'_0, \quad \Gamma_b(x_0,y_0)\]
are nonzero. If we then get
\[x=\mathfrak{x}(t,a,c), \quad y=\mathfrak{y}(t,a,c), \tag{102}\]
the functions \(\mathfrak{x}\) and \(\mathfrak{y}\) are regular at the point
\[t=0, \quad a=x_0, \quad c=\frac{y'_0}{x'_0}\]
and have the form
\[\mathfrak{x}(t,a,c)=a+\frac{t}{\sqrt{1+c^2}}+[t]_2,\]
\[\mathfrak{y}(t,a,c)=b+\frac{ct}{\sqrt{1+c^2}}+[t]_2,\]
with the same sign for the square root in both cases. This gives, for \(t=0\), \NFolio{K}{113}\[\frac{\partial(\mathfrak{x},\mathfrak{y})}{\partial(t,a)}= \begin{vmatrix} \dfrac{1}{\sqrt{1+c^2}}&1\\[6pt] \dfrac{c}{\sqrt{1+c^2}}&\dfrac{db}{da} \end{vmatrix} =\frac{\dfrac{db}{da}-c}{\sqrt{1+c^2}};\]
this value is nonzero if the quantity

\[\left|c-\frac{y'_0}{x'_0}\right|\]
remains small enough, since by assumption the extremal \(\mathfrak C\) and the curve \(\Gamma=0\) do not touch. We can therefore represent the whole set of extremals that differ sufficiently little from a given one, say \(\mathfrak C\), in the form (102) near a given point 0 on that extremal. If \(\mathfrak C\) itself is obtained for \(a=a_0,c=c_0\) and the parameter \(t_{00}\) corresponds to point 0, then at the point \((t_{00},a_0,c_0)\) the functions \(\mathfrak{x},\mathfrak{y}\) are regular and at least one of the quantities
\[\theta_1(t,a,c)=\frac{\partial(\mathfrak{x},\mathfrak{y})}{\partial(t,a)}, \quad \theta_2(t,a\,c)\text{\Sic{K-27}}=\frac{\partial(\mathfrak{x},\mathfrak{y})}{\partial(t,c)}\]
is nonzero. The functions \(\mathfrak{x}\) and \(\mathfrak{y}\), however, need not have the particular form given above, which serves only as a concrete example to prove the assertion.

Now consider in particular the extremals that pass through point 0. For them
\[x_0=\mathfrak{x}(t_0,a,c), \quad y_0=\mathfrak{y}(t_0,a,c);\]
by the assumption on the quantities \(\theta\), we can solve these equations for \(t_0\) and \(a\), or for \(t_0\) and \(c\). If, for example,
\[\theta_2(t_{00},a_0,c_0)\gtrless0,\]
we get expressions for \(t_0-t_{00}\) and \(c-c_0\) of the form \([a-a_0]_1\), and the values
\[\mathfrak{x}(t,a,c)=\xi(t,a), \quad \mathfrak{y}(t,a,c)=\eta(t,a)\]
formed with these expressions are regular at the point
\[t=t_{00}, \quad a=a_0.\]
Further, since
\[\xi_t=\mathfrak{x}_t, \quad \xi_a=\mathfrak{x}_a+\mathfrak{x}_c\frac{dc}{da}, \quad \eta_t=\mathfrak{y}_t, \quad \eta_a=\mathfrak{y}_a+\mathfrak{y}_c\frac{dc}{da},\]
\[\left.\mathfrak{x}_tdt_0+\mathfrak{x}_ada+\mathfrak{x}_cdc\right|^0=0, \quad \left.\mathfrak{y}_tdt_0+\mathfrak{y}_ada+\mathfrak{y}_cdc\right|^0=0,\]
\NFolio{K}{114}and the latter equations give
\[\frac{dc}{da}=-\frac{\theta_1(t_0,a,c)}{\theta_2(t_0,a,c)},\]
we find
\[\Delta=\frac{\partial(\xi,\eta)}{\partial(t,a)} =\theta_1(t,a,c)+\theta_2(t,a,c)\frac{dc}{da} =\frac{D(t_0,t)}{\theta_2(t_0,a,c)},\]
where we have set
\[D(t_0,t)= \begin{vmatrix} \theta_1(t,a,c)&\theta_2(t,a,c)\\ \theta_1(t_0,a,c)&\theta_2(t_0,a,c) \end{vmatrix} =-D(t,t_0).\]
This expression, which Weierstrass considered, is also the determinant of the coefficients of \(dt,dt_0,da,dc\) in the linear forms \(dx_0,dy_0,dx,dy\); indeed, the identity
\[-D(t_0,t)= \begin{vmatrix} \mathfrak{x}_t(t)&0&\mathfrak{x}_a(t)&\mathfrak{x}_c(t)\\ \mathfrak{y}_t(t)&0&\mathfrak{y}_a(t)&\mathfrak{y}_c(t)\\ 0&\mathfrak{x}_t(t_0)&\mathfrak{x}_a(t_0)&\mathfrak{x}_c(t_0)\\ 0&\mathfrak{y}_t(t_0)&\mathfrak{y}_a(t_0)&\mathfrak{y}_c(t_0) \end{vmatrix}\]
is easily verified.

The expression found for \(\Delta\) shows that \Example{38}Jacobi's condition for an extremum is satisfied on any extremal for the arc 12 if points 0, 1, 2 follow one another in the direction of increasing \(t\) and the equation
\[D(t_0,t)=0\]
has no root other than \(t=t_0\) in the interval from \(t_0\) to \(t_2\). This form of Jacobi's condition uses point 0, which lies outside the arc 12 under study, a drawback that can be remedied as follows. If \(t\) and \(t_0\) lie near a fixed value \(t_1\), we can expand
\[\begin{aligned} D(t,t_0)&=[t-t_1,t_0-t_1]_1\\ &=[(t-t_0)+(t_0-t_1),t_0-t_1]_1 =\sum_{\mathfrak{a}}^{1,\infty}f_{\mathfrak{a}}(t_0)(t-t_0)^{\mathfrak{a}}; \end{aligned} \tag{103}\]
at first the coefficients of this series appear as functions of \(t_0\) and \(t_1\), but like \(D(t,t_0)\) they must be independent of the latter argument. Further, since \(\theta_1\) and \(\theta_2\) can be regarded as special cases of the quantity \(\Delta\), which by \S~24 does not vanish together with its derivative with respect to \(t\), the same is true of \(D(t,t_0)\) if this expression does not vanish identically, and it follows that \NFolio{K}{115}\[|f_1(t_0)|>0.\]
If we therefore restrict the quantity \(t_0\) to a certain interval
\[|t_0-t_1|<\varepsilon, \tag{104}\]
the quantity \(|f_1(t_0)|\) lies above a positive bound \(\gamma\). The original expansion (103) also gives positive constants \(g,\rho\) such that under the assumption
\[|t_0-t_1|<\rho, \quad |t-t_1|<\rho \tag{105}\]
the inequality
\[\frac1{\mathfrak{a}!}\left|\frac{\partial^{\mathfrak{a}}D(t_0,t)}{\partial t^{\mathfrak{a}}}\right|<g\rho^{-\mathfrak{a}}\]
holds, and since at \(t=t_0\) the left-hand side becomes \(|f_{\mathfrak{a}}(t_0)|\), we have, under the first inequality (105),
\[|f_{\mathfrak{a}}(t_0)|<g\rho^{-\mathfrak{a}},\]
\[\left|\sum_{\mathfrak{a}}^{2,\infty}f_{\mathfrak{a}}(t_0)(t-t_0)^{\mathfrak{a}-1}\right| <\frac{g}{\rho}\sum_{\mathfrak{a}}^{2,\infty}\left|\left(\frac{t-t_0}{\rho}\right)^{\mathfrak{a}-1}\right|.\]
There is therefore a positive constant \(\delta\) that depends only on \(g,\rho,\gamma\), not on \(t_0\), such that under the assumption
\[|t-t_0|<\delta\]
and the assumptions (104), (105) the inequality
\[\left|f_1(t_0)+\sum_{\mathfrak{a}}^{2,\infty}f_{\mathfrak{a}}(t_0)(t-t_0)^{\mathfrak{a}-1}\right|>0\]
holds, so between \(t_0-\delta\) and \(t_0+\delta\) the equation
\[D(t_0,t)=0\]
has no root other than \(t=t_0\).

Now take \(t_0\) so close to \(t_1\) that not only are relations (104), (105) satisfied, but, if \(\delta_0\) is a constant between 0 and \(\delta\), the inequalities
\[t_0<t_1<t_0+\delta, \quad t_0+\delta>t_1+\delta_0 \tag{106}\]
hold as well. Assume further that the equation
\[D(t_1,t)=0 \tag{107}\]
has only the root \(t=t_1\) in the interval from \(t_1\) to \(t_2\), and hence has none at all in the interval from \(t_1+\delta_0\) to \(t_2\). Then as soon as \(|t_1-t_0|\) is small enough, the same is true of the equation
\[D(t_0,t)=0,\]
\NFolio{K}{116}which has only the one root \(t_0\) between \(t_0-\delta\) and \(t_0+\delta\), and hence, by (106), also between \(t_0-\delta\) and \(t_1+\delta_0\). This is therefore the only root of the last equation on the entire interval from \(t_0\) to \(t_2\). This shows that under the assumption made for equation (107), Jacobi's condition is satisfied in the form stated above, that is, the extremals passing through a suitably chosen point 0 form a field for the arc 12. Hence, when we are concerned with the extremum for the arc 12 with fixed end points, we can also replace Jacobi's condition by the requirement that equation (107) have no root other than \(t=t_1\) on the stretch from \(t_1\) to \(t_2\).

If in particular we can set \(x=t\), we get
\[y=\mathfrak{y}(x,a,c), \quad \theta_1=\frac{\partial y}{\partial a}, \quad \theta_2=\frac{\partial y}{\partial c},\]
\[D(t_0,t)=\Delta(x_0,x)= \begin{vmatrix} \dfrac{\partial y}{\partial a}&\dfrac{\partial y}{\partial c}\\[6pt] \left.\dfrac{\partial y}{\partial a}\right|^0& \left.\dfrac{\partial y}{\partial c}\right|^0 \end{vmatrix};\]
setting this expression equal to zero gives the criterion for conjugate points in the form given by Hesse.

\setcounter{footnote}{0}\PaperStart{5}{The simplest relative extremum}
\NFolio{K}{117}\PartTitle{Fourth Section.}{The simplest relative extremum}

\Sect{32}

The \Example{36}isoperimetric problem in the broader sense asks us to make an integral
\[J=\int f(x,y,p)\,dx=\int F(x,y,x',y')\,dt\]
an extremum when another integral of the same form
\[K=\int g(x,y,p)\,dx=\int G(x,y,x',y')\,dt\]
has a prescribed value. That is, among all curves giving the integral \(K\) the prescribed value, we are to find the one along which \(J\) takes an extreme value. Such an extremum is called a \textbf{relative} extremum, as opposed to the \textbf{absolute} extrema we have considered so far. We get the isoperimetric problem in the narrower sense when \(J\) is the area integral and \(K\) the arc length.

To begin by deriving necessary conditions for this extremum, let \(\mathfrak{B}\) be a piece of curve with the properties required in \S\S~2 and 4 of the arc denoted by the same letter. Let the functions \(F\) and \(G\) be regular for the systems of arguments defined by the elements of this arc. Let points 0, 1, 2, 3 follow one another along it in the direction of increasing values of \(t\); we then vary the two arcs 01 and 23 by the method used in \S~8.

Let \(\varepsilon,\eta,\bar\varepsilon,\bar\eta\) denote constants and set
\[T=(t-t_0)^3(t_1-t)^3, \quad U=(t-t_2)^3(t_3-t)^3.\]
For the arc 01 let \NFolio{K}{118}\[\delta x=\varepsilon T, \quad \delta y=\eta T,\]
and for the arc 23 let
\[\delta x=\bar\varepsilon U, \quad \delta y=\bar\eta U;\]
everywhere outside the stretches 01 and 23, however, let
\[\delta x=\delta y=0.\]
Since the first and second derivatives of the quantities \(\delta x,\delta y\) vanish at points 0, 1, 2, 3, the point \((x+\delta x,y+\delta y)\) describes a curve with the continuity properties assumed for \(\mathfrak{B}\). Obviously, in the notation of the first two Sections, the equations
\[\Delta J=\Delta J_{01}+\Delta J_{23}, \quad \Delta K=\Delta K_{01}+\Delta K_{23} \tag{1}\]
hold. To keep the integral \(K\) along the varied curve at the same value as along the original curve, we must therefore satisfy the equation
\[\Delta K=\Delta K_{01}+\Delta K_{23}=0.\]

Set further
\[P=F_x-F'_{x'},\quad Q=F_y-F'_{y'},\quad R=G_x-G'_{x'},\quad S=G_y-G'_{y'}.\]
Then by \S~4, if the variations vanish at the limits of integration,
\[\Delta J=\delta J+\int dt\,[\delta x,\delta y,\delta x',\delta y']_2,\]
\[\delta J=\int dt\,(P\delta x+Q\delta y),\]
and analogous formulas hold for the integral \(K\). Thus for the particular variation specified, formulas (1) give
\[\begin{aligned} \Delta J={}&\varepsilon\int_0^1PT\,dt+ \eta\int_0^1QT\,dt+ \bar\varepsilon\int_2^3PU\,dt+ \bar\eta\int_2^3QU\,dt\\ &+[\varepsilon,\eta,\bar\varepsilon,\bar\eta]_2, \end{aligned}\]
\[\begin{aligned} \Delta K={}&\varepsilon\int_0^1RT\,dt+ \eta\int_0^1ST\,dt+ \bar\varepsilon\int_2^3RU\,dt+ \bar\eta\int_2^3SU\,dt\\ &+[\varepsilon,\eta,\bar\varepsilon,\bar\eta]_2. \end{aligned}\]
Now if the curve \(\mathfrak{B}\) is to give a \Example{56}relative extremum of the integral \(J\) in the sense defined, \(\Delta J\) must have a fixed sign for all varied curves for which \(\Delta K\) vanishes. Since the constants \(\varepsilon,\eta,\bar\varepsilon,\bar\eta\) can be chosen freely, it follows by \S~7 that the second-order determinants formed from any two columns of the array \NFolio{K}{119}\[\begin{array}{cccc} \displaystyle \int_0^1RT\,dt,&\displaystyle \int_0^1ST\,dt,&\displaystyle \int_2^3RU\,dt,&\displaystyle \int_2^3SU\,dt,\\ \displaystyle \int_0^1PT\,dt,&\displaystyle \int_0^1QT\,dt,&\displaystyle \int_2^3PU\,dt,&\displaystyle \int_2^3QU\,dt \end{array}\]
must vanish. Since the quantity \(T\) is positive on the stretch 01, and likewise \(U\) on the stretch 23, we can put this array in the form
\[\begin{array}{cccc} \displaystyle R_m\int_0^1T\,dt,&\displaystyle S_m\int_0^1T\,dt,&\displaystyle R_\mu\int_2^3U\,dt,&\displaystyle S_\mu\int_2^3U\,dt,\\ \displaystyle P_m\int_0^1T\,dt,&\displaystyle Q_m\int_0^1T\,dt,&\displaystyle P_\mu\int_2^3U\,dt,&\displaystyle Q_\mu\int_2^3U\,dt, \end{array}\]
where the subscript \(m\) means that \(t\) is to be given a value in the interval from \(t_0\) to \(t_1\), and \(\mu\) has the same meaning for the interval from \(t_2\) to \(t_3\). The integrals occurring here are all positive, so all second-order determinants formed from columns of the array
\[\begin{array}{cccc} R_m,&S_m,&R_\mu,&S_\mu,\\ P_m,&Q_m,&P_\mu,&Q_\mu \end{array} \tag{2}\]
vanish as well.

Now recall that \(P,Q,R,S\), under the assumptions on the arc \(\mathfrak{B}\), are continuous functions of \(t\). If, then, we shrink the stretches 01 and 23 indefinitely, keeping points 0 and 2 fixed, the quantities with subscripts \(m\) and \(\mu\) approach definite limiting values:
\[\lim P_m=P_0, \quad \lim Q_m=Q_0, \quad \lim P_\mu=P_2, \quad \lim Q_\mu=Q_2,\]
\[\lim R_m=R_0, \quad \lim S_m=S_0, \quad \lim R_\mu=R_2, \quad \lim S_\mu=S_2,\]
and what holds for the second-order determinants formed from the quantities (2) holds also for those formed from these quantities. In particular, the equations
\[P_0S_2-R_0Q_2=0, \quad Q_0S_2-S_0Q_2=0\]
hold.

We now assume that the curve \(\mathfrak{B}\) is not an extremal of either integral \(J\) or \(K\), so that neither the pair \(R\) and \(S\) nor the pair \(P\) and \(Q\) vanishes everywhere along it. We can then choose point 2 so that one of the quantities \(P_2,Q_2\), say \(Q_2\), is nonzero, and the last equations give \NFolio{K}{120}\[P_0\frac{S_2}{Q_2}-R_0=Q_0\frac{S_2}{Q_2}-S_0=0.\]
If \(S_2=0\), these equations, with point 0 arbitrary, would give
\[R_0=S_0=0;\]
thus the curve \(\mathfrak{B}\) would be an extremal of the integral \(K\), contrary to our assumption. There is therefore a finite, nonzero quantity
\[\lambda=-\frac{Q_2}{S_2},\]
independent of the position of point 0, such that the equations
\[P_0+\lambda R_0=Q_0+\lambda S_0=0\]
hold. If \(P_2\) does not vanish, the same conclusion follows from the equations
\[P_0R_2-R_0P_2=0, \quad Q_0R_2-S_0P_2=0.\]
Thus the curve \(\mathfrak{B}\) satisfies the differential equations
\[F_x-F'_{x'}+\lambda(G_x-G'_{x'})=0, \quad F_y-F'_{y'}+\lambda(G_y-G'_{y'})=0\]
or, with the notation
\[H=F+\lambda G,\]
the equations
\[H_x-H'_{x'}=0, \quad H_y-H'_{y'}=0,\]
in which \(\lambda\) is a finite, nonzero constant. We call any curve that satisfies these equations for an arbitrarily chosen nonzero value of \(\lambda\) an \emph{extremal} for the given problem of a relative extremum. Since we can divide the equations by \(\lambda\), it is clear that the set of all extremals remains the same if the integrals \(J\) and \(K\) exchange roles.

We can now state the result of the investigation as follows: with the assumed continuity properties, the curve that gives the required relative extremum can only be a piece of an extremal, unless it happens to be an extremal for one of the integrals \(J,K\) in the sense of an \Example{1}absolute extremum. We leave this last exceptional case aside in the general theory.

\NFolio{K}{121}\Sect{33}

In particular, suppose we are to make the integral \(J\) an extremum by a curve 01 whose end points are not given but are restricted only by whatever relations among the coordinates \(x_0,y_0,x_1,y_1\) are prescribed:
\[g_{\mathfrak{b}}(x_0,y_0,x_1,y_1)=0.\]
There can be at most four of these. Assume there is a curve 01 with the properties of the arc \(\mathfrak{B}\) that solves this problem. First of all, apart from the exceptional case mentioned at the end of \S~32, it must be a piece of an extremal. Otherwise, by \S~32, we could vary it without moving its end points so as to make \(J\) increase or decrease at will while keeping the value of \(K\) unchanged. If the end points are now to vary as well, the equations
\[g_{\mathfrak{b}}(x_0+\delta x_0,\ldots,y_1+\delta y_1)=0 \tag{3}\]
must hold. In particular, along an arc 02 of the curve 01 we set
\[\delta x=\delta x_0\left(\frac{t-t_2}{t_0-t_2}\right)^3, \quad \delta y=\delta y_0\left(\frac{t-t_2}{t_0-t_2}\right)^3 +\varepsilon(t_2-t)^3(t-t_0)^3,\]
and along a separate arc 31 we set
\[\delta x=\delta x_1\left(\frac{t-t_3}{t_1-t_3}\right)^3, \quad \delta y=\delta y_1\left(\frac{t-t_3}{t_1-t_3}\right)^3,\]
but on the middle piece 23
\[\delta x=\delta y=0.\]
Then along the entire curve 01 the variations and their first two derivatives are continuous functions of \(t\).

Now in general we have
\[\Delta K_{01}=G_{x'}\delta x+G_{y'}\delta y\bigg|_0^1+ \int_0^1dt\{R\delta x+S\delta y +[\delta x,\delta y,\delta x',\delta y']_2\},\]
and thus for the particular variation specified,
\[\Delta K_{01}=[\delta x_0,\delta y_0,\delta x_1,\delta y_1]_1+ \varepsilon\int_0^2S(t_2-t)^3(t-t_0)^3\,dt +[\varepsilon,\delta x_0,\delta y_0,\delta x_1,\delta y_1]_2.\]
\NFolio{K}{122}Here the coefficient of \(\varepsilon\) is nonzero, since 01 is a regular curve on which the quantity \(S\) has only isolated zeros if it does not vanish everywhere. In the latter case, since the curve under consideration is not to be an extremal of the integral \(K\), the quantity \(R\) cannot vanish everywhere along the curve 01, and we need only interchange \(x\) and \(y\) throughout the argument. If, then, \(S\) is nonzero at least in places, we can choose the interval 02 so that \(S\) remains nonzero in its interior. We can then solve the equation
\[\Delta K_{01}=0 \tag{4}\]
to find
\[\varepsilon=[\delta x_0,\delta y_0,\delta x_1,\delta y_1]_1.\]
On the other hand, under assumption (4) we have
\[\Delta J_{01}=\Delta(J_{01}+\lambda K_{01}).\]
Just as for \(\Delta K_{01}\), we find from this, using the equations of the extremals,
\[\Delta J_{01}=H_{x'}\delta x+H_{y'}\delta y\bigg|_0^1+ \int_0^1dt\,[\delta x,\delta y,\delta x',\delta y']_2.\]
For the particular variation defined above, then, substituting the expression for \(\varepsilon\) gives
\[\Delta J_{01}=H_{x'}\delta x+H_{y'}\delta y\bigg|_0^1+ [\delta x_0,\delta y_0,\delta x_1,\delta y_1]_2.\]

If the required extremum is to be given by the curve 01, this quantity must have a fixed sign for all values \(\delta x_0,\ldots,\delta y_1\) satisfying equations (3). By \S~7 this requires that the equation
\[H_{x'}\delta x+H_{y'}\delta y\bigg|_0^1=0\]
follow from the linear relations
\[\frac{\partial g_{\mathfrak{b}}}{\partial x_0}\delta x_0+ \frac{\partial g_{\mathfrak{b}}}{\partial y_0}\delta y_0+ \frac{\partial g_{\mathfrak{b}}}{\partial x_1}\delta x_1+ \frac{\partial g_{\mathfrak{b}}}{\partial y_1}\delta y_1=0.\]
If, in particular, \(x_0,y_0\) are given and point 1 is to lie on the curve
\[h(x,y)=0,\]
so that we always have
\[\delta x_0=\delta y_0=0,\]
then the equation \NFolio{K}{123}\[H_{x'}\delta x+H_{y'}\delta y\bigg|^1=0\]
must hold under the assumption
\[h_x\delta x+h_y\delta y\bigg|^1=0.\]
In this case we say that the extremal 01 cuts the curve \(h=0\) \textbf{transversally}. That it does so is a necessary condition for the extremal 01 to give an extremum of the integral \(J\) among all lines drawn from point 0 to the curve \(h=0\) that give the prescribed value \(K_{01}\).

\Sect{34}

\textbf{Examples. Problem IX.} Find the curve of given length that makes the area integral a maximum.

With the positive square root, we obviously have (\S~4)
\[J=\int y\,dx=\int yx'\,dt, \quad K=\int dt\sqrt{x'^2+y'^2},\]
\[H=yx'+\lambda\sqrt{x'^2+y'^2}, \quad H_x=0,\]
so we first find as the equation of the extremals
\[H_{x'}=y+\frac{\lambda x'}{\sqrt{x'^2+y'^2}}=a, \quad \frac{dx}{dy}=\frac{a-y}{\lambda\sqrt{1-\left(\dfrac{a-y}{\lambda}\right)^2}}, \tag{5}\]
and from this by integration
\[\frac{x-b}{\lambda}=\sqrt{1-\left(\frac{a-y}{\lambda}\right)^2}, \quad (y-a)^2+(x-b)^2=\lambda^2.\]
The set of all extremals thus coincides with the set of all circles in the plane, and the square of the \Example{37}isoperimetric constant equals the square of the radius. If the end points 0, 1 are prescribed, the integral \(J\) equals the area between the curve 01 and the straight segment 01, plus the constant area of the trapezoid swept out by the ordinates of the straight segment. Thus if the former area is to be a maximum, the required curve, with the properties of the arc \(\mathfrak{C}\)\Sic{K-28}, can only be a circular arc. The transversal position is defined by the equation
\[H_{x'}Dx+H_{y'}Dy= \left(y+\frac{\lambda x'}{\sqrt{x'^2+y'^2}}\right)Dx+ \frac{\lambda y'}{\sqrt{x'^2+y'^2}}Dy=0;\]
at the \(x\)-axis (\(y=0\)) it takes the more particular form \NFolio{K}{124}\[x'Dx+y'Dy=0.\]
Thus if the required curve is to begin at the given point 0 and end at an unspecified point on the \(x\)-axis, then the area bounded by this axis, the ordinate of point 0, and the required curve can be a maximum for a given length of that curve only if the curve is a circular arc whose center lies on the \(x\)-axis. (Cf. Problem III.)

If the required curve is closed, then by \S~4 the integral \(J\) represents the area it encloses when we integrate exactly once around the curve. We then have the conditions
\[x_0-x_1=y_0-y_1=0, \quad \delta x_0-\delta x_1=\delta y_0-\delta y_1=0,\]
which make the condition
\[H_{x'}\delta x+H_{y'}\delta y\bigg|_0^1=0\]
hold of itself if the curve has the properties of the arc \(\mathfrak{B}\) throughout. Under this assumption, then, it can give an extreme area for a given length only if it is a circle.

If the area is to be not the one swept out by the ordinate but the area enclosed by the required curve and a given curve \(\mathfrak{H}\)
\[y=h(x),\]
we must set
\[J=\int [y-h(x)]x'\,dt.\]
Then
\[H=[y-h(x)]x'+\lambda\sqrt{x'^2+y'^2};\]
the quantities \(H_y,H_{y'}\) and \(H_x-H'_{x'}\) are therefore the same as in the preceding case, so the extremals are still circles. The condition for a transversal intersection is
\[\left[y-h(x)+\frac{\lambda x'}{\sqrt{x'^2+y'^2}}\right]Dx+ \frac{\lambda y'}{\sqrt{x'^2+y'^2}}Dy=0;\]
the curve \(\mathfrak{H}\) is thus perpendicular to the extremals that cut it transversally. The problem is most interesting geometrically when the end point 1, or even both end points 0 and 1, are unspecified points on the curve \(\mathfrak{H}\). Then \NFolio{K}{125}the solution, if there is one, is a circle normal to the curve \(\mathfrak{H}\) at one or two points.

The first equation (5) determines the sign of the quantity \(\lambda\). For if the direction of increasing \(t\) lies relative to the outward radius of the circle as the \(+y\)-axis does to the \(+x\)-axis, then, since \(|\lambda|\) is always the radius of the circle, we have
\[\frac{x'}{\sqrt{x'^2+y'^2}}=-\frac{y-a}{|\lambda|},\]
so \(\lambda=|\lambda|\). The opposite holds if the direction of increasing \(t\) lies relative to the radius as the \(+x\)-axis does to the \(+y\)-axis.

\textbf{Problem X.} On a given surface, draw the shortest possible line that encloses a piece of prescribed area, either together with a given curve or, if it is closed, on its own (curves of least perimeter).

On the surface let \(x\) and \(y\) be \Example{35}isometric, curvilinear coordinates, that is, let these quantities uniquely determine the position of a point in a certain region containing the point \(x=y=0\), and let the line element have the form
\[ds=\sqrt{M(dx^2+dy^2)}.\]
By the ordinate of a point \((x,y)\) we mean the piece of a line \(x=\mathrm{const}\) drawn from that point to the line \(y=0\). Then \(Mdx\,dy\) is the size of a quadrilateral element of area whose sides are elements of the lines \(x=\mathrm{const}.\) and \(y=\mathrm{const}.\) Thus if
\[y=h(x)\]
is the equation of any curve, the area bounded by two neighboring ordinates of that curve is
\[dx\cdot\int_0^ydy\,M=dx\,[N(x,y)-N(x,0)],\]
where \(N\) is a function of \(x\) and \(y\) satisfying the equation
\[\frac{\partial N}{\partial y}=M.\]
Hence the total area covered by the ordinates of the curve \(y=h(x)\), when we consider the arc 01, is \NFolio{K}{126}\[\int_0^1dx\{N[x,h(x)]-N[x,0]\}.\]
Now if \((x,y)\) denotes a point of another curve 01, the area between the two is
\[K=\int_0^1dx\{N[x,y]-N[x,h(x)]\};\]
the integral to be minimized is
\[J=\int_0^1dx\sqrt{M(1+p^2)}.\]
Thus we have
\[H=\sqrt{M(x'^2+y'^2)}+\lambda\{N[x,y]-N[x,h(x)]\}x',\]
and one of the equations of the extremals is
\[H_y-H'_{y'}=\frac{M_y\sqrt{x'^2+y'^2}}{2\sqrt{M}}+ \lambda Mx'-\frac{d}{dt}\left(\frac{y'\sqrt{M}}{\sqrt{x'^2+y'^2}}\right)=0,\]
or, defining the angle \(\theta\) by the equations
\[\cos\theta=\frac{x'}{\sqrt{x'^2+y'^2}}, \quad \sin\theta=\frac{y'}{\sqrt{x'^2+y'^2}},\]
\[\lambda Mdx=d(\sqrt{M}\sin\theta)-\frac{ds}{\sqrt{M}}\frac{\partial\sqrt{M}}{\partial y}.\]
Now obviously
\[\frac{ds}{\sqrt{M}}=\sqrt{dx^2+dy^2}=dx\cos\theta+dy\sin\theta;\]
hence the next-to-last equation gives
\[\begin{aligned} \lambda Mdx={}&\left(\frac{\partial\sqrt{M}}{\partial x}dx+\frac{\partial\sqrt{M}}{\partial y}dy\right)\sin\theta +\sqrt{M}\,d\sin\theta\\ &-\frac{\partial\sqrt{M}}{\partial y}(dx\cos\theta+dy\sin\theta)\\ ={}&\left(\frac{\partial\sqrt{M}}{\partial x}\sin\theta-\frac{\partial\sqrt{M}}{\partial y}\cos\theta\right)dx+ \sqrt{M}\cos\theta\,d\theta, \end{aligned}\]
and since furthermore
\[\cos\theta=\sqrt{M}\frac{dx}{ds}, \quad \sin\theta=\sqrt{M}\frac{dy}{ds},\]
we get \NFolio{K}{127}\[\lambda M=\frac{\partial\sqrt{M}}{\partial x}\sin\theta- \frac{\partial\sqrt{M}}{\partial y}\cos\theta+M\frac{d\theta}{ds}.\]
Now consider any family of extremals that belong to the same value of \(\lambda\) and cover a part of the surface just once. Then \(\theta\) can be regarded as a function of \(x\) and \(y\), and we have
\[\begin{aligned} \frac{d\theta}{ds}&=\frac{\partial\theta}{\partial x}\frac{dx}{ds}+ \frac{\partial\theta}{\partial y}\frac{dy}{ds} =\frac{1}{\sqrt{M}}\left(\cos\theta\frac{\partial\theta}{\partial x}+ \sin\theta\frac{\partial\theta}{\partial y}\right)\\ &=\frac{1}{\sqrt{M}}\left(-\frac{\partial\cos\theta}{\partial y}+ \frac{\partial\sin\theta}{\partial x}\right). \end{aligned}\]
Substituting this value in the preceding equation gives
\[\lambda M=-\frac{\partial(\sqrt{M}\cos\theta)}{\partial y}+ \frac{\partial(\sqrt{M}\sin\theta)}{\partial x}.\]
From this, by a general formula of Bonnet's, it is clear that \(\lambda\) is the \Example{25}geodesic curvature of the curve in question. Thus the curves of least perimeter have constant geodesic curvature. Here too, the transversal position coincides with the perpendicular to the curve \(y=h(x)\).

It follows from \S~30 that a sufficiently short piece of an extremal can be included in a family of the kind just described, since the extremals belonging to a fixed value of \(\lambda\) can be regarded as extremals of the integral \(J+\lambda K\) in the sense of an absolute extremum.

\Sect{35}

The extremals of an isoperimetric problem generally depend on three parameters: the quantity \(\lambda\) and the two constants of integration introduced by integrating the differential equation of the problem. Through a fixed point 0 there thus passes, in general, a two-dimensional manifold of extremals. Let such a manifold be represented, as it easily can be in many particular problems, by the equations
\[x=\xi(t,a,b), \quad y=\eta(t,a,b),\]
and make the following assumptions about their right-hand sides. When \(t\) lies in a certain interval \(\mathfrak{T}\), the equations
\[x=\xi(t,a_0,b_0), \quad y=\eta(t,a_0,b_0)\]
\NFolio{K}{128}give a nowhere singular piece of a particular extremal \(\mathfrak{C}\) containing point 0. Let the functions \(\xi(t,a,b),\eta(t,a,b)\) be regular whenever the set of values \((t,a,b)\) belongs to a region \((\mathfrak{A})\), bounded as we please, which contains all sets of values for which the quantities \(|a-a_0|,|b-b_0|\) do not exceed certain bounds and \(t\) belongs to the interval \(\mathfrak{T}\). In this region \((\mathfrak{A})\), let at least one of the quantities \(\xi_t,\eta_t\) always be nonzero and let the three functional determinants
\[\frac{\partial(\xi,\eta)}{\partial(t,a)}, \quad \frac{\partial(\xi,\eta)}{\partial(t,b)}, \quad \frac{\partial(\xi,\eta)}{\partial(a,b)} \tag{6}\]
never vanish together. Then the first two cannot vanish together either, since if, for example, \(\xi_t\) is nonzero at the point in question, the equations
\[\xi_t\eta_a-\eta_t\xi_a=\xi_t\eta_b-\eta_t\xi_b=0\]
would imply
\[\eta_a=\frac{\eta_t\xi_a}{\xi_t}, \quad \eta_b=\frac{\eta_t\xi_b}{\xi_t}, \quad \eta_a\xi_b-\eta_b\xi_a=0,\]
so that all three quantities (6) would vanish, which we rule out. Finally, in the region \((\mathfrak{A})\), let different sets of values of the quantities \(a,b\) correspond to different extremals through the fixed point 0, whose constants of integration and isoperimetric constants are to be regarded as functions of \(a\) and \(b\). We also denote the collection of these extremal arcs by \((\mathfrak{A})\).

The quantity \(t_0\) can take different values on the different extremals of this family. If it equals \(t_{00}\) for the curve \(\mathfrak{C}\), then from at least one of the equations
\[x_0=\xi(t_0,a,b), \quad y_0=\eta(t_0,a,b)\]
we can derive an expression for \(t_0\) of the form
\[t_0-t_{00}=[a-a_0,b-b_0]_1,\]
since in at least one of those equations the derivative of the right-hand side with respect to \(t_0\) does not vanish for \(a=a_0,b=b_0\). If, further, 1 is a point of the curve \(\mathfrak{C}\) distinct from 0 and belonging to the region \((\mathfrak{A})\), then under the assumptions we have made \NFolio{K}{129}\[x_1=\xi(t_1,a_0,b_0), \quad y_1=\eta(t_1,a_0,b_0),\]
\[x-x_1=[t-t_1,a-a_0,b-b_0]_1, \quad y-y_1=[t-t_1,a-a_0,b-b_0]_1;\]
thus if, for example, the first determinant (6) is nonzero for \(t=t_1,a=a_0,b=b_0\), solving these equations for \(a-a_0\) and \(t-t_1\) gives expressions of the form
\[[x-x_1,y-y_1,b-b_0]_1.\]
A certain neighborhood of point 1 is thus covered by the extremals of the family \((\mathfrak{A})\), and in general it is covered infinitely many times.

Let every element of arc of any extremal of the family \((\mathfrak{A})\) give a set of values \((x,y,x',y')\) in whose neighborhood the functions \(F\) and \(G\) are regular. Then as point 3 moves along any one of these curves, we can form the integral
\[\overline{J}_{03}=\int_0^3F\,dt= \int_{t_0}^{t_3}F[\xi(t,a,b),\ldots,\eta_t(t,a,b)]\,dt.\]
It is a regular function of \(t_3,a,b\), and since the lower limit \(t_0\) is a function of \(a\) and \(b\), we obviously have
\[\frac{\partial\overline{J}_{03}}{\partial a} =-F\bigg|^0\frac{\partial t_0}{\partial a}+ \int_{t_0}^{t_3}\frac{\partial F(\xi,\ldots,\eta_t)}{\partial a}\,dt\]
\[=-F\bigg|^0\frac{\partial t_0}{\partial a}+ \int_{t_0}^{t_3}dt\{F_x\xi_a+F_y\eta_a+F_{x'}\xi_{at}+F_{y'}\eta_{at}\},\]
or, integrating by parts and using the system \(\xi,\eta,\xi_t,\eta_t\) wherever no arguments are written,
\[\frac{\partial\overline{J}_{03}}{\partial a} =-F\bigg|^0\frac{\partial t_0}{\partial a}+ F_{x'}\xi_a+F_{y'}\eta_a\bigg|_0^3+ \int_{t_0}^{t_3}dt\{\xi_a(F_x-F'_{x'})+\eta_a(F_y-F'_{y'})\}. \tag{7}\]
In this formula we can obviously replace \(a\) by \(b\) and, independently, \(J,F\) by \(K,G\); the same holds for the formula
\[\frac{\partial\overline{J}_{03}}{\partial t_3}=F\bigg|^3=\xi_tF_{x'}+\eta_tF_{y'}\bigg|^3. \tag{8}\]
Now the definition of the quantity \(t_0\) gives \NFolio{K}{130}\[\xi_t\bigg|^0\frac{\partial t_0}{\partial a}+\xi_a\bigg|^0 =\eta_t\bigg|^0\frac{\partial t_0}{\partial a}+\eta_a\bigg|^0 =\xi_t\bigg|^0\frac{\partial t_0}{\partial b}+\xi_b\bigg|^0=\cdots=0;\]
on the other hand, the identity
\[H(\xi,\ldots,\eta_t)=\xi_tH_{x'}(\xi,\ldots,\eta_t)+\eta_tH_{y'}(\xi,\ldots,\eta_t)\]
holds, so it follows that
\[H\bigg|^0\frac{\partial t_0}{\partial a}+H_{x'}\xi_a+H_{y'}\eta_a\bigg|^0 =H\bigg|^0\frac{\partial t_0}{\partial b}+H_{x'}\xi_b+H_{y'}\eta_b\bigg|^0=0. \tag{9}\]
If, then, we combine formula (7) with the analogous one for \(K\), and if \(\lambda\) is the isoperimetric constant of the extremal that point 3 is traversing, the terms referring to point 0 in the expression
\[\frac{\partial\overline{J}_{03}}{\partial a}+\lambda\frac{\partial\overline{K}_{03}}{\partial a} =-H\bigg|^0\frac{\partial t_0}{\partial a}+H_{x'}\xi_a+H_{y'}\eta_a\bigg|_0^3+\int_0^3\]
vanish, as does the integral by the equations of the extremals, so that
\[\frac{\partial\overline{J}_{03}}{\partial a}+\lambda\frac{\partial\overline{K}_{03}}{\partial a} =H_{x'}\xi_a+H_{y'}\eta_a\bigg|^3, \tag{10}\]
where of course \(a\) can also be replaced by \(b\). If \(a,b\) and \(t_3\) are functions of \(\tau\), then this and formula (8) give
\[\frac{d\overline{J}_{03}}{d\tau}+\lambda\frac{d\overline{K}_{03}}{d\tau} =H_{x'}\left(\xi_a\frac{da}{d\tau}+\xi_b\frac{db}{d\tau}\right) +H_{y'}\left(\eta_a\frac{da}{d\tau}+\eta_b\frac{db}{d\tau}\right)+H\frac{dt}{d\tau}\bigg|^3,\]
or, since the identity
\[H=\xi_tH_{x'}+\eta_tH_{y'}\]
holds,
\[\frac{d\overline{J}_{03}}{d\tau}+\lambda\frac{d\overline{K}_{03}}{d\tau} =H_{x'}\frac{dx}{d\tau}+H_{y'}\frac{dy}{d\tau}\bigg|^3. \tag{11}\]

\Sect{36}

Referring \(t\) to point 3, we set
\[\overline{K}_{03}=\omega(t,a,b)\]
and introduce the new assumption that the functional determinant
\[\Delta=\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}= \begin{vmatrix} \xi_t&\eta_t&\omega_t\\ \xi_a&\eta_a&\omega_a\\ \xi_b&\eta_b&\omega_b \end{vmatrix}\]
\NFolio{K}{131}does not vanish in the region \((\mathfrak{A})\), except at point 0. This includes the assumption made above about the determinants (6), and we now say that the extremals \((\mathfrak{A})\) form a \emph{field} for every arc 12 of the curve \(\mathfrak{C}\) within the region \((\mathfrak{A})\). Point 1 can lie arbitrarily close to position 0 without reaching it, however. The property of forming a field remains when we exchange the roles of the integrals \(J\) and \(K\). For if we multiply the first and second columns of the determinant \(\Delta\) by \(H_{x'}\) and \(H_{y'}\) and add them to the third column, multiplied by \(-\lambda\), then by the identity
\[H_{x'}\xi_t+H_{y'}\eta_t=\frac{\partial\overline{J}_{03}}{\partial t}+\lambda\omega_t\]
and equations (8), (10) we find
\[-\lambda\Delta= \begin{vmatrix} \xi_t&\eta_t&\dfrac{\partial\overline{J}_{03}}{\partial t}\\[6pt] \xi_a&\eta_a&\dfrac{\partial\overline{J}_{03}}{\partial a}\\[6pt] \xi_b&\eta_b&\dfrac{\partial\overline{J}_{03}}{\partial b} \end{vmatrix}.\]
Now since \(\lambda\) is nonzero, the same is true in the region \((\mathfrak{A})\) of the determinant on the right; since this is formed from \(\Delta\) by replacing \(K\) with \(J\), the assertion is proved.

Now let points 1 and 2 be joined by a curve \(\mathfrak{L}\) that lies within the part of the plane covered by the extremals \((\mathfrak{A})\) and has the same continuity properties as the curve denoted by the same symbol in \S~17. Let \(F\) and \(G\) be regular at the sets of values \((x,y,\frac{dx}{d\tau},\frac{dy}{d\tau})\) defined by its elements. Assume further that
\[\overline{K}_{12}=K_{12}, \tag{12}\]
where the integral on the left is taken along the curve \(\mathfrak{C}\), while the unbarred integral refers to \(\mathfrak{L}\), as it always will from now on. Along the latter curve let the parameter \(\tau\), of which \(x\) and \(y\) are functions, increase in the direction from 1 to 2. Let 3 be a point of this curve joined to 0 by the extremal 03, which belongs to the interior of the field \((\mathfrak{A})\) and corresponds to the values \(a=a_3,b=b_3\)\NFolio{K}{132}. Then in a neighborhood of point 3 we have the equations
\[\begin{aligned} x-x_3&=\xi(t,a,b)-\xi(t_3,a_3,b_3)=[t-t_3,a-a_3,b-b_3]_1,\\ y-y_3&=\eta(t,a,b)-\eta(t_3,a_3,b_3)=[t-t_3,a-a_3,b-b_3]_1,\\ \omega-\omega_3&=\omega(t,a,b)-\omega(t_3,a_3,b_3)=[t-t_3,a-a_3,b-b_3]_1, \end{aligned}\]
and the determinant of the coefficients of the linear terms on the right-hand side is \(\Delta\big|^3\). We can therefore solve these three equations for the quantities \(t-t_3,a-a_3,b-b_3\) in the form
\[[x-x_3,y-y_3,\omega-\omega_3]_1, \tag{13}\]
and these series have a nontrivial region of convergence. The sets of values \((t,a,b)\) found in this way, like \((t_3,a_3,b_3)\), belong to the interior of the region \((\mathfrak{A})\) as long as the quantities \(|x-x_3|,|y-y_3|,|\omega-\omega_3|\) do not exceed certain bounds. \FigLine{\Fig{15}} Thus if point 4 lies sufficiently close to 3 (Fig. 15) and \(\alpha\) is a sufficiently small prescribed value, we can join points 0 and 4 by an extremal of the field such that the integral \(\overline{K}_{04}\) along it has the value \(\omega_3+\alpha\). If in particular we set
\[\alpha=K_{34},\]
taking the integral along the curve \(\mathfrak{L}\), then all the arguments of the expressions (13), and hence the resulting values of \(a\) and \(b\) as well, are functions of \(\tau\) of the kind denoted by \(\varphi(\tau)\) in \S~17. The two extremals 03 and 04 then satisfy the relation
\[\overline{K}_{04}=\overline{K}_{03}+K_{34},\]
from which it follows that
\[\overline{K}_{03}+K_{32}=\overline{K}_{04}+K_{42}.\]
Thus if we move point 3 to a neighboring position and join it there to point 0 by the extremal 03 just defined, the quantity \(\overline{K}_{03}+K_{32}\) stays constant. If we can in this way let point 3 traverse the whole arc \(\mathfrak{L}\) \NFolio{K}{133}and if \(\mathfrak{C}\) is both the initial and the final position of the constructed extremal 03, we say that the \Example{70}Weierstrass construction is possible. The quantities \(a,b\) belonging to the extremal 03 are then, throughout the interval from \(\tau_1\) to \(\tau_2\), functions of \(\tau\) with the properties of the quantities \(\varphi(\tau)\) of \S~17. Their initial and final values are \(a_0,b_0\), while the constant quantity \(\overline{K}_{03}+K_{32}\) takes, for \(\tau=\tau_1\) and \(\tau=\tau_2\), the values
\[\overline{K}_{01}+K_{12}, \quad \overline{K}_{02}=\overline{K}_{01}+\overline{K}_{12},\]
which are equal by (12). In particular problems we can often see that the Weierstrass construction is possible; in \S~38 we develop a general condition for carrying it out.

To come now to the question of the extremum of the integral \(J\), let us assume that the Weierstrass construction is possible and form the quantity
\[W=\overline{J}_{03}+J_{32},\]
taking the first integral along the constructed extremal 03 and the second along the curve \(\mathfrak{L}\). This quantity is a function \(\varphi(\tau)\) in the sense of \S~17, and since the extremal 03 eventually takes the position \(\mathfrak{C}\), we have
\[W\bigg|^{\tau_1}=\overline{J}_{01}+J_{12}, \quad W\bigg|^{\tau_2}=\overline{J}_{01}+\overline{J}_{12}=\overline{J}_{02}.\]
Thus if we can show that the quantity \(dW\) has a fixed sign, the difference \(\overline{J}_{12}-J_{12}\) has the same sign. But the formulas of \S~35 give the quantity \(dW\) explicitly. For since \(\overline{K}_{03}+K_{32}\) is constant, so that
\[\frac{d(\overline{K}_{03}+K_{32})}{d\tau}=0,\]
we have
\[\frac{dW}{d\tau}=\frac{d\overline{J}_{03}}{d\tau}+\lambda\frac{d\overline{K}_{03}}{d\tau} +\frac{dJ_{32}}{d\tau}+\lambda\frac{dK_{32}}{d\tau},\]
where \(\lambda\) is the isoperimetric constant of the extremal 03. Using formula (11) and the obviously correct equations
\[\frac{dJ_{32}}{d\tau}=-F\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right), \quad \frac{dK_{32}}{d\tau}=-G\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\]
gives \NFolio{K}{134}\[\frac{dW}{d\tau}=H_{x'}(x,y,\xi_t,\eta_t)\frac{dx}{d\tau} +H_{y'}(x,y,\xi_t,\eta_t)\frac{dy}{d\tau} -H\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right). \tag{14}\]
This expression is identical to the one previously denoted by
\[\frac{1}{d\tau}\mathscr{E}(x,y,x',y',Dx,Dy)= \mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right),\]
with \(F\) replaced by \(H\). We can therefore use the properties of \(\mathscr{E}\) derived above (\S~21) and in particular distinguish its ordinary and extraordinary vanishing. If \(\mathscr{E}\) always has a constant sign and does not vanish everywhere along any of the curves \(\mathfrak{L}\) under consideration, then the arc 12 does indeed give the required extremum of the integral \(J\).

If \(\mathscr{E}\) were to vanish ordinarily everywhere along a finite part of the curve \(\mathfrak{L}\), we would have along that part
\[\frac{dx}{d\tau}=m\xi_t, \quad \frac{dy}{d\tau}=m\eta_t, \quad m>0.\]
But the equations
\[x=\xi, \quad y=\eta\]
can also be differentiated with respect to \(\tau\), which gives
\[\begin{aligned} \xi_t\frac{dt}{d\tau}+\xi_a\frac{da}{d\tau}+\xi_b\frac{db}{d\tau}&=m\xi_t,\\ \eta_t\frac{dt}{d\tau}+\eta_a\frac{da}{d\tau}+\eta_b\frac{db}{d\tau}&=m\eta_t. \end{aligned} \tag{15}\]
Further, we obviously have
\[\frac{d\omega}{d\tau}=\omega_t\frac{dt}{d\tau}+\omega_a\frac{da}{d\tau}+\omega_b\frac{db}{d\tau}, \quad \omega_t=G(\xi,\eta,\xi_t,\eta_t).\]
Now since \(\overline{K}_{03}+K_{32}\) is independent of \(\tau\), it follows that
\[\frac{d\overline{K}_{03}}{d\tau}=-\frac{dK_{32}}{d\tau}=\frac{d\omega}{d\tau}=G\left(\xi,\eta,\frac{dx}{d\tau},\frac{dy}{d\tau}\right) =mG(\xi,\eta,\xi_t,\eta_t)=m\omega_t,\]
or
\[\frac{d\omega}{d\tau}=\omega_t\frac{dt}{d\tau}+\omega_a\frac{da}{d\tau}+\omega_b\frac{db}{d\tau}=m\omega_t.\]
This equation and those listed under (15) can be regarded as homogeneous linear equations in the quantities \NFolio{K}{135}\[\frac{da}{d\tau}, \quad \frac{db}{d\tau}, \quad \frac{dt}{d\tau}-m.\]
Now since the determinant of the coefficients is identical to \(\Delta\) and thus nonzero, the three equations can hold together only if
\[\frac{da}{d\tau}=\frac{db}{d\tau}=0.\]
But since the Weierstrass construction determines \(a\) and \(b\) as functions \(\varphi(\tau)\) in the sense of \S~17, it would follow for any two points 3 and 4 of the arc in question that
\[a\bigg|_4^3=b\bigg|_4^3=0.\]
The arc would thus be part of an extremal of the field. If \(\mathscr{E}\) vanished ordinarily along the whole curve \(\mathfrak{L}\), then, since \(a_0,b_0\) are the final values of \(a,b\), \(\mathfrak{L}\) would have to coincide with \(\mathfrak{C}\). If this is not the case and both extraordinary vanishing of \(\mathscr{E}\) and a change of sign are ruled out, either altogether or by restricting the curves \(\mathfrak{L}\) being compared, then the difference
\[W\bigg|_{\tau_1}^{\tau_2}=\int_{\tau_1}^{\tau_2}\mathscr{E}\,d\tau=\overline{J}_{12}-J_{12}\]
is nonzero and has the same sign as \(\mathscr{E}\), which secures the extremum.

Altogether, then, we have shown three conditions to be sufficient for the extremum to occur: 1) the existence of a field, or Jacobi's condition; 2) Weierstrass's sign condition, that is, the fixed sign of the quantity \(\mathscr{E}\) in the sense specified; 3) the possibility of the Weierstrass construction within the field. If these conditions hold, the extremal \(\mathfrak{C}\) gives an extremum of the integral \(J_{12}\) among the curves 12, or \(\mathfrak{L}\), that run within the field and give a prescribed value \(K_{12}\). The extremum is strong or weak according as the sign of \(\mathscr{E}\) is assured without restriction or only when \(\mathfrak{L}\) lies in a narrower neighborhood of the curve \(\mathfrak{C}\).

In general, however, the extremum is not given by the arc starting at point 0, but by the \NFolio{K}{136}arc 12, whose initial point 1 can be brought arbitrarily close to position 0.

Incidentally, if we replace the function \(F\) by \(H\) in the general investigation in \S~21, we see that the quantity \(\mathscr{E}\) considered here has a fixed sign as soon as the same is true of the quantity
\[H_1=\frac{1}{y'^2}H_{x'x'}=\frac{1}{x'^2}H_{y'y'}= \frac{1}{x'^2}(F_{y'y'}+\lambda G_{y'y'}),\]
or, when \(x'\) does not vanish, of the product \((f_{pp}+\lambda g_{pp})dx\). Weierstrass's sign condition can therefore be replaced by Legendre's condition of \S~17 if in the latter we put \(F+\lambda G\) in place of \(F\).

If conditions 1) and 2) are satisfied, they remain so for the problem we get by letting the integrals \(J,K\) exchange their former roles. For condition 1) this follows immediately from our remarks above: the property of forming a field is preserved for the extremals in question under that exchange. The same holds for condition 2), since \(H\) and \(\mathscr{E}\) are replaced by
\[G+\frac{1}{\lambda}F, \quad \frac{1}{\lambda}\mathscr{E}.\]
The latter quantity obviously has a fixed sign, since \(\lambda\) is nonzero, if \(\mathscr{E}\) does, though its sign need not be that of the quantity \(\mathscr{E}\). Thus the extremum in the new problem has the same character as in the old, or the opposite one, according as \(\lambda\) is positive or negative. This proves the simplest case of a law of reciprocity stated by Mayer.

\Sect{37}

\textbf{Example. Problem IX (\S~34).} The extremals are circles of radius \(\pm\lambda\); those passing through a point 0, for example the origin, can be represented as follows. Let \(a,b\) be the coordinates of the center \(m\), and let the radius be \(r\) (Fig. 16). We can then set
\[x=a+r\cos\theta,\quad y=b+r\sin\theta,\quad r^2=a^2+b^2, \tag{16}\]
where \(\theta\) is the angle through which the radius must turn in the positive sense, starting from the position \(mx\) parallel to the \(+x\)-axis, to bring its end point to whichever point 4 on the circle we are considering. As usual, the positive sense of rotation is the one that, after a turn through \(90^\circ\), carries the \NFolio{K}{137}\(+x\)-axis into the \(+y\)-axis. \FigLine{\Fig{16}} If, moreover, \(\varphi\) is the angle by which the ray \(0m\) departs from the \(+x\)-axis, measured in the positive sense, we have
\[a=r\cos\varphi,\quad b=r\sin\varphi, \tag{17}\]
and so the radius \(m0\) is inclined at an angle of \(\varphi+\pi\) to \(mx\). Thus if we set
\[t=\pi+\varphi-\theta,\quad \theta=\pi+\varphi-t,\]
then \(rt\) measures the circular arc 04 from point 0 in the negative sense, and by (16) and (17) we have
\[K_{03}=\omega\text{\Sic{K-29}}=t\sqrt{a^2+b^2},\quad \xi(t,a,b)=a-a\cos t-b\sin t\]
and
\[\eta(t,a,b)=b-b\cos t+a\sin t.\]
These functions are regular everywhere as long as \(r\) stays between two positive bounds that are otherwise entirely arbitrary. We also have
\[\Delta=\begin{vmatrix} 1-\cos t&\sin t&\dfrac{at}{r}\\[6pt] -\sin t&1-\cos t&\dfrac{bt}{r}\\[6pt] a\sin t-b\cos t&a\cos t+b\sin t&r \end{vmatrix},\]
and if we express \(a\) and \(b\) in terms of other variables \(\alpha,\beta\), we have
\[\frac{\partial(\xi,\eta,\omega)}{\partial(t,\alpha,\beta)}= \frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}\cdot \frac{\partial(t,a,b)}{\partial(t,\alpha,\beta)} =\Delta\frac{\partial(a,b)}{\partial(\alpha,\beta)}. \tag{18}\]
In particular, if \(\alpha,\beta\) are the rectangular coordinates of point \(m\) in a new system, the factor multiplying \(\Delta\) has the value \NFolio{K}{138}\(\pm1\). Now in the special case \(b=0\), we have \(a^2=r^2\), and
\[\begin{aligned} \Delta&=r\begin{vmatrix} 1-\cos t&\sin t&t\\ -\sin t&1-\cos t&0\\ \sin t&\cos t&1 \end{vmatrix}\\ &=r(2-2\cos t-t\sin t)=4r\sin\frac{t}{2}\left(\sin\frac{t}{2}-\frac{t}{2}\cos\frac{t}{2}\right). \end{aligned}\]
But as point 4 goes around the circle under consideration, \(t\) ranges over the interval
\[0\leq t<2\pi, \tag{19}\]
so the factors of the expression \(\Delta\) are nonzero except at point 0. If \(b\) does not vanish, replace the coordinate system \((a,b)\) by a new one \((\alpha,\beta)\) whose axis of abscissas passes through \(m\); then formula (18) shows that \(\Delta\) is still nonzero. This shows that all the circles that pass through point 0 and satisfy, for positive constants \(\varepsilon,\gamma\), the inequality
\[\varepsilon^2<a^2+b^2<\gamma^2 \tag{20}\]
form a field in the sense of \S~36 once we restrict \(t\) by inequality (19), that is, once we take none of the circles to be traversed more than once.

Since in this problem
\[F=yx',\quad G=\sqrt{x'^2+y'^2},\quad H=yx'+\lambda\sqrt{x'^2+y'^2}\]
and the square roots are positive, we have
\[\begin{aligned} \mathscr{E}&=\left(y+\frac{\lambda x'}{\sqrt{x'^2+y'^2}}\right)Dx+ \frac{\lambda y'}{\sqrt{x'^2+y'^2}}Dy- \left(yDx+\lambda\sqrt{Dx^2+Dy^2}\right)\\ &=\lambda\sqrt{Dx^2+Dy^2}\left\{\frac{x'}{\sqrt{x'^2+y'^2}}\frac{Dx}{\sqrt{Dx^2+Dy^2}}+ \frac{y'}{\sqrt{x'^2+y'^2}}\frac{Dy}{\sqrt{Dx^2+Dy^2}}-1\right\}; \end{aligned}\]
the quantity in braces is never positive (\S~23, Problem I), and \(\mathscr{E}\) vanishes only if
\[\frac{x'}{\sqrt{x'^2+y'^2}}=\frac{Dx}{\sqrt{Dx^2+Dy^2}},\quad \frac{y'}{\sqrt{x'^2+y'^2}}=\frac{Dy}{\sqrt{Dx^2+Dy^2}},\]
that is, only ordinarily. Further, since the direction of increasing \(t\) lies relative to the outward radius as the \NFolio{K}{139}\(+x\)-axis does to the \(+y\)-axis, \(\lambda\) is negative by \S~34. Thus \(\mathscr{E}\) is positive, and the required extremum is a maximum.

Now let points 1 and 2 be joined by an arc of a circle, and let point 0 lie on the circle outside this arc. Through that point draw the axis of abscissas parallel to the straight line 12, and place the \(y\)-axis so that \(y\) is positive on that line. Then the direction of increasing \(t\) defined above leads from 1 along the arc \(\mathfrak{C}\) to point 2, and the integral
\[\overline{J}_{12}=\int_1^2 yx'\,dt\]
is the positive area between \(\mathfrak{C}\) and the straight segment 12, plus the area of the rectangle covered by the ordinates of that segment. Further, let \(\mathfrak{L}\) be any curve joining 1 and 2, with the same continuity properties as in \S~17 and the same length as \(\mathfrak{C}\), which does not enter a circle of radius \(2\varepsilon\) and center 0. This can always be arranged by choosing this point suitably. Then all circles through 0 and a point 3 belonging to the curve \(\mathfrak{L}\) have a radius greater than \(\varepsilon\). If we restrict ourselves to those whose radii do not exceed a certain bound \(\gamma\), they all belong to the field (20).

Now as point 3 moves along the arc \(\mathfrak{L}\), join it in each of its positions to 0 by a circular arc of length
\[\overline{K}_{01}+K_{13}=\operatorname{arc}01+\operatorname{arc}13,\]
where the first arc is measured on the circle 012 and the second along the curve \(\mathfrak{L}\). This quantity is greater than the straight-line distance 03, so the required arc has a finite radius; and since the radius obviously varies continuously with 3, there is a finite upper bound \(\gamma\). Of the two circular arcs of the required kind lying symmetrically about the straight line 03, we always take the one that arises continuously from the initial position \(\mathfrak{C}\). Since the radius remains finite, \(\mathfrak{C}\) is also the final position of the arc 03, and we have shown that the Weierstrass construction can be carried out in full within the field (20). The general theory of \S~36 therefore gives
\[\overline{J}_{12}>J_{12},\]
that is, the circular arc \(\mathfrak{C}\) and the straight segment 12 bound a \NFolio{K}{140}segment larger than the one defined by the curve \(\mathfrak{L}\). This obviously proves even more than the maximum property.

\Sect{38}

The Weierstrass construction can be carried out if we impose on the curve \(\mathfrak{L}\) a restriction that is natural in many problems. It consists in requiring that, at neighboring points of the curves \(\mathfrak{L}\) and \(\mathfrak{C}\), the integrals \(K\) taken along the two curves from point 0 also differ only a little. To state this stipulation more precisely, suppose point 6 moves along an arbitrary curve issuing from point 0, let \(K_{06}\) be the integral taken along this curve, and let \(z\) be the third of the rectangular coordinates in space. If, then, we set in general
\[x=x_6,\quad y=y_6,\quad z=K_{06},\]
the point \((x,y,z)\) describes a certain space curve, also issuing from point 0. Let the points in space assigned in this way to any points \(1,\ldots,6\) be denoted by \(1^0,\ldots,6^0\). Then to each extremal of the field there corresponds a curve
\[x=\xi(t,a,b),\quad y=\eta(t,a,b),\quad z=\omega(t,a,b);\]
for \(a=a_0,b=b_0\) we get the space curve corresponding to \(\mathfrak{C}\), namely \(\mathfrak{C}^0\). The line made up of the extremal arc 01 and the curve \(\mathfrak{L}\) corresponds to a space curve that coincides with \(\mathfrak{C}^0\) up to point \(1^0\), whose coordinates are
\[x=x_1,\quad y=y_1,\quad z=\overline{K}_{01}=\omega(t_1,a_0,b_0),\]
but then separates from it. Point \(3^0\) has the coordinates
\[x=x_3,\quad y=y_3,\quad z=\overline{K}_{01}+K_{13}. \tag{21}\]
The new stipulation is that the only curves \(\mathfrak{L}\) to be compared with \(\mathfrak{C}\) as to the values of the integral \(J\) are those whose corresponding space curves \(\mathfrak{L}^0\) lie in a certain neighborhood (\S~17) of the curve \(\mathfrak{C}^0\).

On this last curve, let \(5^0\) be the point corresponding to a point 5 of the arc 12, with
\[x=x_5,\quad y=y_5,\quad z=\overline{K}_{05}=\omega(t_5,a_0,b_0)=z_5.\]
Then the equations \NFolio{K}{141}\[\begin{aligned} x-x_5&=\xi(t,a,b)-x_5=[t-t_5,a-a_0,b-b_0]_1,\\ y-y_5&=\eta(t,a,b)-y_5=[t-t_5,a-a_0,b-b_0]_1,\\ z-z_5&=\omega(t,a,b)-z_5=[t-t_5,a-a_0,b-b_0]_1, \end{aligned} \tag{22}\]
in which the linear terms on the right have the determinant \(\Delta(t_5,a_0,b_0)\), can be satisfied by substituting for \(t-t_5,a-a_0,b-b_0\) certain definite series of the form
\[[x-x_5,\ y-y_5,\ z-z_5]_1.\]
These expressions define \(t,a,b\) as functions of \(x,y,z\) that are regular at each point \(5^0\). Thus if the curve \(\mathfrak{C}\) does not intersect itself, so that distinct values \(t_5\) also give distinct points \(5^0\), these functions are regular and single-valued throughout a certain region \(\mathfrak{G}^0\) containing the arc \(1^02^0\). That region is therefore covered exactly once by the extremals corresponding to the \(a,b\) defined by these expressions. If the point under consideration lies on the curve \(\mathfrak{C}^0\) itself, then \(a\) and \(b\) reduce to \(a_0\) and \(b_0\). We can picture the region \(\mathfrak{G}^0\), for example, as the space swept out by a ball of constant radius as its center runs along the arc \(1^02^0\).

Now if the curve \(\mathfrak{L}^0\) runs entirely in the interior of the region \(\mathfrak{G}^0\), each point \(3^0\) lies on a particular one of the extremals of the field that we have defined, and we have the equations
\[x_3=\xi(t_3,a,b),\quad y_3=\eta(t_3,a,b),\quad z_3=\omega(t_3,a,b).\]
From this and the third equation (21) it follows that
\[\omega(t_3,a,b)=\overline{K}_{03}=\overline{K}_{01}+K_{13},\]
and hence
\[\overline{K}_{03}+K_{32}=\overline{K}_{01}+K_{12}=\overline{K}_{01}+\overline{K}_{12}=\overline{K}_{02}.\]
The projection of the constructed curve \(03^0\) onto the \(xy\)-plane is thus exactly the extremal 03 sought in the Weierstrass construction, and by the remarks attached to equations (22) it passes into \(\mathfrak{C}\) when point \(3^0\) moves into one of the positions \(1^0\) and \(2^0\). With the new restriction on the curves \(\mathfrak{L}\), then, the Weierstrass construction is always possible, and one of the \Example{30}sufficient conditions for an extremum given in \S~36 drops out.

\textbf{Example. Problem XI.} Lay a heavy homogeneous string of given length and given end points in a vertical \NFolio{K}{142}plane so that its \Example{62}center of gravity lies as low as possible (\Example{27}equilibrium shape, catenary).

If the \(+y\)-axis points in the direction of gravity, \(l\) is the length of the string 01, and the mass per unit length is one, then the ordinate of the center of gravity is
\[\frac{1}{l}\int_0^1 y\sqrt{x'^2+y'^2}\,dt,\]
so the integral
\[J=\int_0^1 y\sqrt{x'^2+y'^2}\,dt\]
is to be maximized for a prescribed value of the arc length integral
\[K=\int_0^1 \sqrt{x'^2+y'^2}\,dt,\]
and the \Example{15}first variation of the integral
\[J+\lambda K=\int (y+\lambda)\sqrt{x'^2+y'^2}\,dt\]
is to be set equal to zero. This gives for the extremals (\S~9, Problem II) the equation
\[y+\lambda=\frac{a}{2}\left\{e^{\frac{x-b}{a}}+e^{\frac{-x+b}{a}}\right\}=a\Cof\frac{x-b}{a}.\]
For \(x=\pm\infty\) the right-hand side has the sign of the quantity \(a\), so the curve is convex downward for \(a<0\). Then \(y+\lambda\) is always negative, and the quantity
\[\mathscr{E}=(y+\lambda)\sqrt{Dx^2+Dy^2}\left\{\frac{x'Dx+y'Dy}{\sqrt{x'^2+y'^2}\sqrt{Dx^2+Dy^2}}-1\right\}\]
is positive and is \(=0\) only when the pairs of values \((x',y')\) and \((Dx,Dy)\) represent the same direction. The Weierstrass sign condition for a strong maximum is thus satisfied.

The rest of the calculation is simplified by the readily proved formulas
\[\begin{aligned} \Cof(u+v)&=\Cof u\Cof v+\Sin u\Sin v,\\ \Sin(u+v)&=\Sin u\Cof v+\Sin v\Cof u. \end{aligned} \tag{23}\]
For the constants of the extremals passing through the fixed point 0 we have the relation
\[y_0+\lambda=a\Cof\frac{x_0-b}{a},\]
\NFolio{K}{143}so the general equation of this family of curves can be written
\[y-y_0=a\left\{\Cof\frac{x-b}{a}-\Cof\frac{x_0-b}{a}\right\}.\]
The right-hand side of this equation is regular whenever \(a\) is nonzero, and we can set
\[x=\xi(t,a,b)=t,\quad y=\eta(t,a,b)=y_0+a\left\{\Cof\frac{t-b}{a}-\Cof\frac{t_0-b}{a}\right\}.\]
Now since
\[\xi_t=1,\quad \xi_a=\xi_b=0,\]
we have
\[\Delta(t,a,b)=\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}=\frac{\partial(\eta,\omega)}{\partial(a,b)}.\]
Further, \(\omega\) is the arc length measured from point 0, so
\[\omega=\int_0\sqrt{1+y'^2}\,dt=\int_0\sqrt{1+\Sin^2\frac{t-b}{a}}\,dt =\int_0 \Cof\frac{t-b}{a}\,dt,\]
\[=a\left\{\Sin\frac{t-b}{a}-\Sin\frac{t_0-b}{a}\right\};\]
hence, if we set
\[\frac{t-b}{a}=u, \quad \frac{t_0-b}{a}=u_0,\]
the formulas for the differentials of the hyperbolic functions (\S~23) give
\[-\Delta=\begin{vmatrix} \Cof u-\Cof u_0-(u\Sin u-u_0\Sin u_0)&\Sin u-\Sin u_0\\ \Sin u-\Sin u_0-(u\Cof u-u_0\Cof u_0)&\Cof u-\Cof u_0 \end{vmatrix}.\]
Differentiating further and using equations (23), we find
\[\begin{aligned} -\frac{d\Delta}{du}&=\begin{vmatrix} -u\Cof u&\Sin u-\Sin u_0\\ -u\Sin u&\Cof u-\Cof u_0 \end{vmatrix} +\begin{vmatrix} \Cof u-u\Sin u-\Cof u_0+u_0\Sin u_0&\Cof u\\ \Sin u-u\Cof u-\Sin u_0+u_0\Cof u_0&\Sin u \end{vmatrix}\\ &=(u-u_0)\Cof(u-u_0)-\Sin(u-u_0). \end{aligned}\]
From this it follows that
\[-\frac{d^2\Delta}{du^2}=(u-u_0)\Sin(u-u_0);\]
since the quantities \(u-u_0\) and \(\Sin(u-u_0)\) have the same sign, we always have \NFolio{K}{144}\[\frac{d^2\Delta}{du^2}\leq0.\]
Since, moreover, the quantities \(\Delta\) and \(d\Delta:du\) vanish for \(u=u_0\), the latter always has the sign of \(u_0-u\), and the former is negative whenever \(u\gtrless u_0\). Now if we follow the catenary from point 0 in the direction of increasing \(x\), then
\[u-u_0=\frac{x-x_0}{a}\]
is negative, just as \(a\) is, and so \(\Delta\) is negative. Thus for an arbitrarily long piece of the catenary convex downward, the sufficient conditions for a strong maximum are satisfied, with the restriction on the curves \(\mathfrak{L}\) given above. By a remark in \S~36, we get the maximum at first for every arc 12 whose initial point lies arbitrarily close to 0; but since there is no restriction on where point 0 lies, the arc 12 can be taken to be any part of the curve.

The restriction imposed on the curve \(\mathfrak{L}\) seems natural here, since in any small displacement of a string we think of each material point, defined by a definite length of string measured from point 0, as moving only a little. The curves \(\mathfrak{L}\) and \(\mathfrak{C}\) are then put into a single-valued correspondence in which corresponding points lie close to each other and give the same value of the integral \(K\).

\Sect{39}

The general developments of the last few sections remain valid with slight modifications if we assume that the extremals
\[x=\xi(t,a,b),\quad y=\eta(t,a,b) \tag{24}\]
to which \(\mathfrak{C}\) belongs do not pass through a fixed point 0 but all meet a fixed curve \(\mathfrak{C}_0\) transversally. We then get criteria for a piece of the curve \(\mathfrak{C}\) to give an extremum of the integral among all curves that join a fixed point to the curve \(\mathfrak{C}_0\) and give the integral \(K\) a prescribed value.

Let
\[\Gamma(x,y)=0\]
\NFolio{K}{145}be the equation of the curve \(\mathfrak{C}_0\). Suppose that at the variable point 0 it meets \(\mathfrak{C}\) and the curves of the family (24) that differ sufficiently little from it at nonzero angles, and that it is regular at that point. We then have the equation
\[\Gamma[\xi(t_0,a,b),\eta(t_0,a,b)]=0, \tag{25}\]
which can be solved for \(t_0\), since for the points 0 under consideration the inequality
\[\Gamma_x\xi_t+\Gamma_y\eta_t\gtrless0\]
holds. Thus if \(t_{00}\) is the parameter on the curve \(\mathfrak{C}\) corresponding to its intersection with \(\mathfrak{C}_0\), we get
\[t_0-t_{00}=[a-a_0,b-b_0]_1.\]

Since, further, the extremals of the family (24) meet the curve \(\mathfrak{C}_0\) transversally, under the assumption
\[\left.\Gamma_xDx+\Gamma_yDy\right|^0=0\]
we always have the equation
\[\left.H_{x'}Dx+H_{y'}Dy\right|^0=0;\]
from this it follows that
\[\left.\Lambda=H_{x'}\Gamma_y-H_{y'}\Gamma_x\right|^0=0, \tag{26}\]
where the arguments are to be taken as
\[x=\xi,\quad y=\eta,\quad x'=\xi_t,\quad y'=\eta_t. \tag{27}\]
Next, differentiating equation (25) with respect to \(a\) and \(b\) gives
\[\left.\Gamma_x\left(\xi_t\frac{\partial t_0}{\partial a}+\xi_a\right)+\Gamma_y\left(\eta_t\frac{\partial t_0}{\partial a}+\eta_a\right)\right|^0=0,\]
\[\left.\Gamma_x\left(\xi_t\frac{\partial t_0}{\partial b}+\xi_b\right)+\Gamma_y\left(\eta_t\frac{\partial t_0}{\partial b}+\eta_b\right)\right|^0=0.\]
By (26), we can replace the quantities \(\Gamma_x\) and \(\Gamma_y\) in these equations by \(H_{x'}\) and \(H_{y'}\); the equations then become identical with formulas (9). If, then, we form the integrals
\[\overline{J}_{03}=\int_0^3 F\,dt=\int_{t_0}^{t}F(\xi,\eta,\xi_t,\eta_t)\,dt,\quad \overline{K}_{03}=\int_{t_0}^{t}G(\xi,\ldots,\eta_t)\,dt\]
along any extremal of the family on which the variable point 3 lies, equation (7), which is independent of the relation between \(t_0,a,b\), still holds, and from it we get \NFolio{K}{146}equations (10), (11) using formula (9), just as in \S~35.

Now as above set
\[\overline{K}_{03}=\omega(t,a,b)\]
and suppose that the determinant
\[\Delta=\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}\]
does not vanish along the arc 02 of the curve \(\mathfrak{C}\) except at point 0. Then the same holds for all arcs of extremals of the family that start on the curve \(\mathfrak{C}_0\) and differ sufficiently little from 02. Let the totality of the arcs for which \(\Delta\) remains nonzero be called the \emph{field} of the arc 02. On the curve \(\mathfrak{C}_0\) itself, \(\Delta\) vanishes everywhere, as formulas (7), (9) readily show. A certain neighborhood of the arc 02 is then, as an argument in \S~35 shows here too, covered in general infinitely many times by the extremals of the field. Within this neighborhood let a point 1 on the curve \(\mathfrak{C}_0\) be joined to 2 by a curve \(\mathfrak{L}\) for which the equation
\[K_{12}=\overline{K}_{02} \tag{28}\]
holds. The integral on the right is taken along the curve \(\mathfrak{C}\), while the unbarred integrals, here too, are always to refer to the curve \(\mathfrak{L}\). Let point 3 run along this curve. A construction analogous to Weierstrass's then consists in constructing an extremal of the field that varies with 3, for which the quantity \(\overline{K}_{03}+K_{32}\) stays constant, and which becomes the curve \(\mathfrak{C}\) when points 3 and 2 coincide. The initial and final values of this quantity are then clearly the two sides of equation (28). The proof given in \S~38 that the Weierstrass construction is possible cannot, however, be carried straight over to this problem, since, as noted, \(\Delta\) vanishes on the curve \(\mathfrak{C}_0\). This does not affect the argument of \S~36, according to which \(\mathscr{E}\) can vanish ordinarily everywhere only along an extremal of the field. Now since the quantity \(\overline{K}_{03}+K_{32}\) is independent of \(\tau\), and since equations (7), (10), (11) of \S~35 still hold, as we have shown, we find, as in \S~36: \NFolio{K}{147}\[\frac{dW}{d\tau}=\frac{d(\overline{J}_{03}+J_{32})}{d\tau} =H_{x'}\frac{dx}{d\tau}+H_{y'}\frac{dy}{d\tau}-H\left(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\right) =\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right).\]
The initial and final values of the quantity \(W\) differ from the earlier ones; here we clearly have
\[\left.W\right|^{\tau_1}=J_{12},\quad \left.W\right|^{\tau_2}=\overline{J}_{02},\]
so the difference \(\overline{J}_{02}-J_{12}\) has the sign of the quantity \(\mathscr{E}\).

If, then, the extremals of the field meet the regular curve \(\mathfrak{C}_0\) transversally, without being tangent to it, the sufficient conditions for the extremum given in \S~36 have the same meaning for the extremum among all curves \(\mathfrak{L}\) joining the curve \(\mathfrak{C}_0\) to a fixed point.

\textbf{Examples. Problem IX} is specialized as follows. From a point 2 let an arbitrary fixed curve \(\mathfrak{F}\) be drawn to a circle \(\mathfrak{C}_0\); join point 2 to the same circle \(\mathfrak{C}_0\) by a second curve of given length that encloses as large an area as possible with the circle and the curve \(\mathfrak{F}\).

\FigLine{\Fig{17}}

The extremals are circles (Fig. 17), and by \S~34 they are transversal to the circle \(\mathfrak{C}_0\) if they meet it at right angles. Now any point 3 can be joined to the circle \(\mathfrak{C}_0\) by a circular arc 03 of given length orthogonal to the circle, provided that this length exceeds the shortest straight segment joining the point to \(\mathfrak{C}_0\). So the Weierstrass construction is always possible along any arc \(\mathfrak{L}\) or 12 of the prescribed length by making the arc 03 equal to the arc 13 measured along the curve \(\mathfrak{L}\); the circular arcs 03 can be chosen so that a point going around the circle \(\mathfrak{C}_0\) in a specified direction \(\mathfrak{R}\) goes toward the concave side of the arc 03 at each point 0. This construction can, however, be carried out only for a \NFolio{K}{148}piece 42 of the arc \(\mathfrak{L}\) if the arc begins with the straight segment 14 normal to the circle \(\mathfrak{C}_0\) but leaves the line 14 at point 4. The segment 14 is then the limit of the arcs 03 as we bring 3 and 4 together, so we can set
\[\left.\overline{J}_{03}+J_{32}\right|^{\tau_4}=J_{12},\quad \left.\overline{K}_{03}+K_{32}\right|^{\tau_4}=K_{12}. \tag{29}\]
Further, when point 3 moves into position 2, the limiting position of the arc 03 is the arc \(\mathfrak{C}\) or 02 with which \(\mathfrak{L}\) is compared, so the equation
\[\lim \overline{J}_{03}=\overline{J}_{02}\]
holds. Thus by (29)
\[\left.\overline{J}_{03}+J_{32}\right|_{\tau_4}^{\tau_2}=\int_{\tau_4}^{\tau_2}\mathscr{E}\,dt=\overline{J}_{02}-J_{12},\]
from which the extremum follows, since \(\mathscr{E}\) has a fixed sign, as long as Jacobi's condition is satisfied.

To see how far this is so, let us assume that the equation of the circle \(\mathfrak{C}_0\) is
\[x_0^2+y_0^2=r^2.\]
If \(b\) is the arc length increasing in the direction \(\mathfrak{R}\), then
\[\alpha=x_0+a\frac{dx_0}{db},\quad \beta=y_0+a\frac{dy_0}{db}\]
are the coordinates of the center of an arc 03 of radius \(|a|\); given the meaning of \(\mathfrak{R}\), \(a\) is positive. Using the representation of \S~37 and taking point 0 as the origin, we can represent the circular arc 03 by the following equations:
\[\begin{aligned} x-x_0&=(\alpha-x_0)-(\alpha-x_0)\cos t-(\beta-y_0)\sin t,\\ y-y_0&=(\beta-y_0)+(\alpha-x_0)\sin t-(\beta-y_0)\cos t, \end{aligned}\]
or, if we set
\[\xi(t,a,b)=x_0+a\frac{dx_0}{db}-a\frac{dx_0}{db}\cos t-a\frac{dy_0}{db}\sin t,\]
\[\eta(t,a,b)=y_0+a\frac{dy_0}{db}+a\frac{dx_0}{db}\sin t-a\frac{dy_0}{db}\cos t,\]
by the equations
\[x=\xi(t,a,b),\quad y=\eta(t,a,b).\]
Clearly \(t=0\) at point 0, so we have
\[\overline{K}_{03}=at=\omega(t,a,b),\]
\NFolio{K}{149}\[\Delta=\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}= \begin{vmatrix} a\dfrac{dx_0}{db}\sin t-a\dfrac{dy_0}{db}\cos t & a\dfrac{dx_0}{db}\cos t+a\dfrac{dy_0}{db}\sin t & a\\[6pt] \dfrac{dx_0}{db}(1-\cos t)-\dfrac{dy_0}{db}\sin t & \dfrac{dy_0}{db}(1-\cos t)+\dfrac{dx_0}{db}\sin t & t\\[6pt] \dfrac{dx_0}{db}+a\dfrac{d^2x_0}{db^2}(1-\cos t)-a\dfrac{d^2y_0}{db^2}\sin t & \dfrac{dy_0}{db}+a\dfrac{d^2y_0}{db^2}(1-\cos t)+a\dfrac{d^2x_0}{db^2}\sin t & 0 \end{vmatrix}.\]
Now if the equations
\[\frac{dy_0}{db}=0,\quad \frac{dx_0}{db}=1 \tag{30}\]
hold for the arc 03 under consideration, it follows at once from the identity
\[\frac{dy_0}{db}\frac{d^2y_0}{db^2}+\frac{dx_0}{db}\frac{d^2x_0}{db^2}=0\]
that
\[\frac{d^2x_0}{db^2}=0.\]
We therefore get
\[\Delta=-a(\sin t-t\cos t)+a^2\frac{d^2y_0}{db^2}\begin{vmatrix} \sin t&\cos t&1\\ 1-\cos t&\sin t&t\\ -\sin t&1-\cos t&0 \end{vmatrix},\]
and with the notation
\[\varphi(t)=\sin t-t\cos t\]
this gives
\[\Delta=-a\varphi(t)+4a^2\frac{d^2y_0}{db^2}\sin\frac{t}{2}\,\varphi\left(\frac{t}{2}\right).\]
Further, along the circle \(\mathfrak{C}_0\) we clearly have the equations
\[x_0=r\cos\frac{b}{r},\quad y_0=r\sin\frac{b}{r},\]
and if we take
\[b=\frac{3r\pi}{2}\]
for point 0, equations (30) hold, and so do the following: \NFolio{K}{150}\[\frac{d^2y_0}{db^2}=-\frac{1}{r}\sin\frac{b}{r}=\frac{1}{r},\]
\[\Delta=-\frac{a}{r}\left\{r\varphi(t)-4a\sin\frac{t}{2}\,\varphi\left(\frac{t}{2}\right)\right\}.\]

Thus as long as the circular arcs 03, measured in units of the radius \(a\), do not reach the smallest root of the equation
\[r\varphi(t)-4a\sin\frac{t}{2}\,\varphi\left(\frac{t}{2}\right)=0,\]
the arc 02 really does give an extremum of the area enclosed by it, the circle \(\mathfrak{C}_0\), and a fixed curve joining that circle to 2.

It is easy to see that this result still holds if \(\mathfrak{C}_0\) is any regular curve and \(r\) is its radius of curvature at the point where it is met orthogonally by the circular arc 03.

\textbf{Problem XI (\S~38).} Investigate the stability of a heavy string when one end point is fixed and the other can move along a given curve.

We start with the following general remark. Let a two-parameter family of extremals that pass through a point 0 or meet the curve \(\mathfrak{C}_0\) transversally be given by the equations
\[x=\xi(t,a,b,c),\quad y=\eta(t,a,b,c),\]
\[\overline{K}_{03}=\omega=\omega(t,a,b,c),\quad g(a,b,c)=0,\]
and let \(g_c\) be different from zero. Then the quantity \(\Delta\) has the following form:
\[\Delta=\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}= \begin{vmatrix} \xi_t&\xi_a+\xi_c\dfrac{\partial c}{\partial a}&\xi_b+\xi_c\dfrac{\partial c}{\partial b}\\[6pt] \eta_t&\eta_a+\eta_c\dfrac{\partial c}{\partial a}&\eta_b+\eta_c\dfrac{\partial c}{\partial b}\\[6pt] \omega_t&\omega_a+\omega_c\dfrac{\partial c}{\partial a}&\omega_b+\omega_c\dfrac{\partial c}{\partial b} \end{vmatrix}.\]
Since the equations
\[g_a+g_c\frac{\partial c}{\partial a}=g_b+g_c\frac{\partial c}{\partial b}=0\]
clearly hold, it follows \NFolio{K}{151}that
\[\Delta g_c^2=\begin{vmatrix} \xi_t&\xi_ag_c-\xi_cg_a&\xi_bg_c-\xi_cg_b\\ \eta_t&\eta_ag_c-\eta_cg_a&\eta_bg_c-\eta_cg_b\\ \omega_t&\omega_ag_c-\omega_cg_a&\omega_bg_c-\omega_cg_b \end{vmatrix} =g_c\begin{vmatrix} \xi_t&\xi_a&\xi_b&\xi_c\\ \eta_t&\eta_a&\eta_b&\eta_c\\ \omega_t&\omega_a&\omega_b&\omega_c\\ 0&g_a&g_b&g_c \end{vmatrix},\]
so that \(g_c\Delta\) is equal to the determinant of order four on the right.

Now let the given curve \(\mathfrak{C}_0\) have the equation
\[y_0=f(x_0).\]
Suppose it is not horizontal at the point under consideration, so \(f'(x_0)\) is different from zero. The extremals for which
\[y+\lambda=a\Cof\frac{x-b}{a},\quad p=\Sin\frac{x-b}{a}\]
must meet \(\mathfrak{C}_0\) at right angles at point 0 if 0 is the movable end point of the string. Hence we have the equations
\[\begin{aligned} y_0+\lambda&=a\Cof\frac{x_0-b}{a},\\ 1+f'(x_0)p_0&=1+f'(x_0)\Sin\frac{x_0-b}{a}=0, \end{aligned} \tag{31}\]
and if we put \(-x=t\) and write \(\omega\) for the length measured from point 0 in the direction of decreasing \(x\), the entire family of extremals that meet the curve transversally is defined by the following equations:
\[x=-t,\quad y=f(x_0)+a\left(\Cof\frac{x-b}{a}-\Cof\frac{x_0-b}{a}\right),\]
\[\omega=-a\left(\Sin\frac{x-b}{a}-\Sin\frac{x_0-b}{a}\right),\quad 0=1+f'(x_0)\Sin\frac{x_0-b}{a}.\]
The quantity \(-\Delta\), multiplied by the counterpart of the quantity denoted above by \(g_c\), is therefore the functional determinant of the right-hand sides of the last three equations with respect to \(a,b,x_0\). If we set
\[\frac{x-b}{a}=u, \quad \frac{x_0-b}{a}=u_0,\]
the addition formulas for the functions \(\Sin,\Cof\) give at once
\[\Delta=-\Phi(u)+\frac{1}{a}\Ctg^2u_0\,\Phi'(u)\left[f''(x_0)\Sin u_0-\frac{1}{a}\Ctg u_0\right]^{-1},\]
where we have set \NFolio{K}{152}\[\Phi(u)=2-2\Cof(u-u_0)+(u-u_0)\Sin(u-u_0).\]
For this function we have the equations
\[\Phi(u_0)=\Phi'(u_0)=0,\quad \Phi''(u)=(u-u_0)\Sin(u-u_0),\]
\[\Phi(u)\Phi''(u)-[\Phi'(u)]^2=[\Phi(u)]^2\frac{d}{du}\left[\frac{\Phi'(u)}{\Phi(u)}\right] = -[u-u_0-\Sin(u-u_0)]^2,\]
\[\frac{\Phi'(u)}{\Phi(u)}=\frac{u-u_0-\Tg(u-u_0)}{(u-u_0)\Tg(u-u_0)-2+[2:\Cof(u-u_0)]},\]
from which it follows at once that for \(u>u_0\) the quantities \(\Phi(u)\) and \(\Phi'(u)\) are always positive, while the quotient \(\Phi'(u):\Phi(u)\), as we let \(u\) go from \(u_0\) to positive infinity, decreases steadily through the interval from \(+\infty\) to \(+1\).

If we consider only those equilibrium positions that satisfy Legendre's condition for a maximum of the ordinate of the center of gravity, the extremals in question must be convex downward, so, since \(+y\) is the direction of gravity, \(a<0\). The equation
\[\Delta=0, \quad \frac{\Phi'(u)}{\Phi(u)}=\Tg u_0\left[\frac{a f''(x_0)\Sin^2u_0}{\Cof u_0}-1\right] \tag{32}\]
therefore has no root above the value \(u_0\) if \(\Sin u_0\), and hence \(\Tg u_0\), is positive, as is \(f''(x_0)\). But the same holds, since the equation can be written
\[\Cof u_0\left[\Ctg u_0\frac{\Phi'(u)}{\Phi(u)}+1\right]=a f''(x_0)\Sin^2u_0,\]
if \(\Sin u_0\) is negative and \(f''(x_0)\) is not positive; for then
\[\Ctg u_0<-1,\]
so for \(u>u_0\) the left-hand side of the last equation is certainly negative, while the right-hand side is positive or zero. Now by (31) the quantities \(\Sin u_0\) and \(f'(x_0)\) have opposite signs. In the two cases considered, then, \(f'(x_0)\) and \(f''(x_0)\) have opposite signs, so that the direction of decreasing \(x\), or, since \(a\) is negative, of increasing \(u\), points toward the convex side of the curve \(\mathfrak{C}_0\). Jacobi's condition for the stability of equilibrium is thus always satisfied if at point 0 the string goes toward the convex side of the curve \(\mathfrak{C}_0\), or if this curve has zero curvature at point 0, as a straight line does, for example. If in one of these cases the Weierstrass \NFolio{K}{153}construction is possible, then all the arcs 03 lie inside the field, and stability is assured for an arbitrarily long piece of the string.

If \(f''(x_0)\) and \(f'(x_0)\) have the same sign, so that the string, for which we suppose \(u>u_0\), goes toward the concave side of the curve \(\mathfrak{C}_0\), equation (32) has a single root \(\bar u\) for \(u>u_0\) as soon as the inequality
\[\Tg u_0\left[\frac{a f''(x_0)\Sin^2u_0}{\Cof u_0}-1\right]>1\]
holds. Thus if we take the direction of the curve \(\mathfrak{C}_0\) and the shape of the string, that is, the quantities \(a\) and \(u_0\), to be fixed and let the curvature of the curve \(\mathfrak{C}_0\) vary, a root \(\bar u\) appears as soon as the absolute value of the curvature reaches a certain limit. As it increases without bound, \(\bar u\) decreases steadily toward the limit \(u_0\), that is, the piece of the string for which Jacobi's condition is satisfied becomes infinitely small.

To discuss the Weierstrass construction, we now seek a catenary that is tangent at point 0 to the fixed straight line \(T\), which is neither horizontal nor vertical, and also contains point 1, which is not on the same vertical line as 0. We can write the equation of the line \(T\) as
\[y-y_0=(x-x_0)\Sin u_0;\]
the value \(u_0\) is then uniquely determined, since the function \(\Sin\) takes all values from \(-\infty\) to \(+\infty\) in increasing order as its argument increases. All the catenaries tangent to the line \(T\) at point 0 are represented by the equations
\[y-y_0=a(\Cof u-\Cof u_0),\quad x=x_0+a(u-u_0), \tag{33}\]
in which \(u\) is a parameter. If we take \(a\) to vary and \(x\) to be fixed, we have
\[\frac{\partial y}{\partial a}=\Cof u+a\Sin u\frac{\partial u}{\partial a}-\Cof u_0 =\Cof u-(u-u_0)\Sin u-\Cof u_0.\]
The derivative of the right-hand side with respect to \(u\) is \((u_0-u)\Cof u\) and thus has the sign of the difference \(u_0-u\); the quantity itself vanishes for \(u=u_0\) and is therefore negative as long as \(u\) remains finite and different from \(u_0\). Now for infinitely small values of \(a\) we get, depending on whether \(a\) is positive or negative, \NFolio{K}{154}\[\Cof u=+\infty,\quad y=\pm\infty.\]
Further, since the first equation (33) can be written
\[y-y_0=(x-x_0)\Sin u_0+(x-x_0)[u-u_0]_1,\]
where the coefficients of the last series do not depend on \(a\), it follows that for \(a=\pm\infty\) we have the equation
\[y=y_0+(x-x_0)\Sin u_0.\]
Thus if we let \(a\) increase from \(-\infty\) to \(+\infty\) and hold \(x\) at a fixed value, say \(x_1\), the quantity \(y\) decreases from this value to \(-\infty\), then likewise decreases from \(+\infty\) back to this value. So when \(x_1-x_0\) is different from zero, there is a single definite value of \(a\) for which \(y=y_1\), and we have found the required curve and shown that it is uniquely determined. It is convex downward (\(a<0\)) if the point \((x_1,y_1)\) lies above the line \(T\), that is, if
\[y_1<y_0+(x_1-x_0)\Sin u_0.\]

We now restrict ourselves to the case \(f'(x_0)>0\), in which the catenary, followed in the direction of decreasing \(x\), initially descends from the curve \(\mathfrak{C}_0\). Then as point 3 on the curve \(\mathfrak{L}\) approaches position 1 (Fig. 18), that is, the curve's point of intersection with \(\mathfrak{C}_0\), the distance 13 measured along the curve \(\mathfrak{L}\), or \(K_{13}\), becomes infinitely small. If, then, we join point 3 to a fixed point 4 on the curve \(\mathfrak{C}_0\) below point 1 by an extremal that meets the curve \(\mathfrak{C}_0\) at right angles, the extremal is convex downward, since point 3 lies above the normal at point 4 as soon as arc 13 is sufficiently small. The length of the extremal arc 34, which we call \(\mathfrak{K}_{34}\), stays above a positive bound as \(K_{13}\) decreases to zero. It follows that we can cut off a portion \(\mathfrak{L}_1\) of the curve \(\mathfrak{L}\), starting at 1, such that the inequality
\[K_{13}<\mathfrak{K}_{34} \tag{34}\]
holds whenever 3 is a point of the arc \(\mathfrak{L}_1\). Now if 35 is the normal to the curve \(\mathfrak{C}_0\) through 3, and we let point 6 run from 4 to 5 along the \FigLine{\Fig{18}} \NFolio{K}{155}curve \(\mathfrak{C}_0\), it is never vertically above or below 3, and its normal always passes below point 3. We can therefore always construct an extremal 36 that is convex downward and meets the curve \(\mathfrak{C}_0\) at right angles, and whose length \(\mathfrak{K}_{36}\), if \(\mathfrak{K}_{35}\) is the straight-line distance 35, satisfies the inequality
\[\mathfrak{K}_{36}>\mathfrak{K}_{35}.\]
The difference \(\mathfrak{K}_{36}-\mathfrak{K}_{35}\) can be made arbitrarily small. Now since obviously
\[K_{13}\geq \mathfrak{K}_{35},\]
it follows from inequality (34) that for at least one position of point 6 we have
\[K_{13}=\mathfrak{K}_{36}.\]
This completes the Weierstrass construction, for the arc \(\mathfrak{L}_1\) to begin with. For the rest of the curve \(\mathfrak{L}\), \S~38 shows that the construction is possible when we vary in the way given there; for the quantity \(\Delta\) no longer vanishes here as long as Jacobi's condition for the catenary 02 is satisfied. The case in which the curve \(\mathfrak{L}\) begins with a straight segment normal to \(\mathfrak{C}_0\) can be dealt with just as easily as above in Problem IX.

\Sect{40}

The following development applies whether the extremals of the field have a fixed point 0 in common or meet a fixed curve \(\mathfrak{C}_0\) transversally at the variable point 0.

As we move along the arc \(\mathfrak{C}\) from point 0 on it, suppose that the quantity \(\Delta\) vanishes for the first time at a point 1 and for an argument \(t=t_1\) such that at \((t_1,a_0,b_0)\) the functions \(\xi,\eta,\omega\) are regular and the quantities \(\xi_t,\eta_t\) do not both vanish. Then, in the first of the cases distinguished above, point 1 is called \emph{conjugate} to point 0, and in the second it is called the \emph{extremal focal point} of the curve \(\mathfrak{C}_0\) for the problem at hand, and we have the characteristic property
\[\Delta(t_1,a_0,b_0)=0. \tag{35}\]
The development in \S~36 that follows equations (10), (11) then shows how to construct a curve 01 along \NFolio{K}{156}which the Weierstrass construction is possible but the quantity \(\mathscr{E}\) vanishes everywhere, so that we get the equations
\[\bar J_{01}=J_{01},\quad \bar K_{01}=K_{01}, \tag{36}\]
and the extremum thus ceases. For this purpose, first let \(t\) be defined as a function of \(a\) and \(b\) by the equation
\[\Delta(t,a,b)=0. \tag{37}\]
If we assume that
\[\Delta_t(t_1,a_0,b_0)\gtrless 0,\]
then equation (35) gives an expression for \(t\) of the form
\[t=t_1+[a-a_0,b-b_0]_1.\]
Next we set up the differential equation
\[\left|\begin{array}{cc} \xi_tdt+\xi_a da+\xi_b db&\eta_tdt+\eta_a da+\eta_b db\\ \xi_t&\eta_t \end{array}\right|=0,\]
or
\[(\xi_t\eta_a-\xi_a\eta_t)\,da+(\xi_t\eta_b-\xi_b\eta_t)\,db=0, \tag{38}\]
and substitute the expression we have found for \(t\). The factors of \(da\) and \(db\) are then power series in the arguments \(a-a_0\), \(b-b_0\), which do not both vanish for \(a=a_0\), \(b=b_0\) if we assume that the determinants of order two in the matrix
\[\begin{array}{ccc} \xi_t&\xi_a&\xi_b\\ \eta_t&\eta_a&\eta_b \end{array} \tag{39}\]
do not all vanish for the set of values \(t=t_1\), \(a=a_0\), \(b=b_0\). For if both factors had the value zero, the same would follow for the third determinant of the matrix, since \(\xi_t\) and \(\eta_t\) do not both vanish. If \(a_0\) and \(b_0\) are to be corresponding values, equation (38) therefore gives a relation of one of the forms
\[b-b_0=[a-a_0]_1,\quad a-a_0=[b-b_0]_1.\]
If, for example, the first equation holds and we substitute the resulting values of \(b\) and \(t\) into the equations
\[x=\xi(t,a,b),\quad y=\eta(t,a,b), \tag{40}\]
then \(x\) and \(y\) take the form of expressions \([a-a_0]_0\), and in particular for \(a=a_0\) we have
\[x=x_1,\quad x=y_1\text{\Sic{K-30}}.\]
Equations (40) thus represent a curve \(\mathfrak{E}\) containing point 1, which is regular in the neighborhood of that point except for \NFolio{K}{157}the point itself. If point 1 were a cusp, we would have the equations
\[\xi_tdt+\xi_a da+\xi_b db=0,\quad \eta_tdt+\eta_a da+\eta_b db=0\]
at that point. Since the equation
\[\Delta_tdt+\Delta_a da+\Delta_b db=0\]
holds and one of the quantities \(\dfrac{db}{da}\) and \(\dfrac{da}{db}\) is different from zero, it would follow that
\[\frac{\partial(\xi,\eta,\Delta)}{\partial(t,a,b)}=0. \tag{41}\]
If, then, this equation does not hold for \(t=t_1\), \(a=a_0\), \(b=b_0\), the curve \(\mathfrak{E}\) has no cusp at point 1.

Since \(\xi_t\) and \(\eta_t\) do not vanish simultaneously, it follows from equation (38) that we can set
\[\xi_tdt+\xi_a da+\xi_b db=m\xi_tdt,\quad \eta_tdt+\eta_a da+\eta_b db=m\eta_tdt. \tag{42}\]
Thus at each point of the curve \(\mathfrak{E}\) the extremal (40) belonging to the same pair of values \((a,b)\) is tangent to it; the curve is the envelope of a certain one-parameter family of these extremals.

By equation (37) and the assumption we made about the system (39), it follows from equations (42) that
\[\omega_tdt+\omega_a da+\omega_b db=m\omega_tdt,\]
or, since we can clearly set
\[\omega_t=G(\xi,\eta,\xi_t,\eta_t),\]
that
\[\omega_tdt+\omega_a da+\omega_b db=mG(\xi,\eta,\xi_t,\eta_t)dt.\]
Now if \(mdt\) is positive, we can conclude from this, by the homogeneity of the function \(G\) and equations (42), that
\[\omega_tdt+\omega_a da+\omega_b db =G(\xi,\eta,\xi_tdt+\xi_a da+\xi_b db,\eta_tdt+\eta_a da+\eta_b db).\]
The differentials \(dt,da,db\) all refer to progress along the curve \(\mathfrak{E}\). If we use \(D\) for the corresponding increments of the other quantities, we can write the last equation and equations (42) as
\[Dx=m\xi_tdt, \quad Dy=m\eta_tdt, \quad D\omega=G(\xi,\eta,Dx,Dy).\]
\NFolio{K}{158}Thus if the unbarred integral symbol \(K\) refers to the curve \(\mathfrak{E}\) and 3 is a point on it (Fig. 19), then for \(mdt>0\) the equation
\[DK_{31}=-G(x,y,Dx,Dy)\]
gives the result
\[D\omega+DK_{31}=D(\bar K_{03}+K_{31})=0, \tag{43}\]
where the barred \(K\) refers to the extremal 03 defined by the pair of values \((a,b)\) belonging to point 3. Thus these extremals give the Weierstrass construction for the curve \(\mathfrak{E}\), and the quantity
\[\mathscr{E}(x,y,x',y',Dx,Dy)=\mathscr{E}(x,y,\xi_t,\eta_t,Dx,Dy)\]
vanishes ordinarily in this construction if \(mdt\) is positive.

\FigLine{\Fig{19}}

To infer equations (36) from this, the symbol \(D\) must indicate progress along the curve \(\mathfrak{E}\) toward point 1. This direction may or may not agree with the direction of increasing \(t\) on the extremal tangent at point 3. The latter case always occurs if the curve \(\mathfrak{E}\) has a cusp at point 1 from which both branches of the curve leave in the direction in which the curve \(\mathfrak{C}\) is traversed with increasing \(t\). If the two branches have the opposite direction, or if there is no cusp at all, then in at least one of the two halves into which point 1 divides the curve \(\mathfrak{E}\) in its neighborhood, the direction along \(\mathfrak{E}\) toward point 1 agrees with the direction of increasing values of \(t\) on the extremal 03. Let this half be denoted by \(\mathfrak{E}_1\). The latter direction is defined by the pair of values
\[x'=\xi_t, \quad y'=\eta_t.\]
Thus on the half \(\mathfrak{E}_1\), \(Dx\) and \(Dy\) differ from \(\xi_t\) and \(\eta_t\) by a positive factor, so \(mdt\) is positive, and the quantity \(\mathscr{E}\) just mentioned therefore vanishes. Such an arc \(\mathfrak{E}_1\) thus certainly exists if equation (41) does not hold and a cusp is ruled out.

Now let 3 be any point of the arc \(\mathfrak{E}_1\) arbitrarily close to 1. Then the extremal 03 constructed above, \NFolio{K}{159}together with the arc 31 of the curve \(\mathfrak{E}_1\), forms a connected \Example{44}path with a continuously varying tangent, which differs arbitrarily little from the arc 01 of the curve \(\mathfrak{C}\), and in such a way that the tangents at neighboring points of the two paths also differ only slightly. We then have the equation
\[d(\bar J_{03}+J_{31})=\mathscr{E}(x,y,x',y',Dx,Dy)=0,\]
for the expressions derived above for the partial derivatives of \(\bar J_{03}\) and \(J_{31}\) still hold in the neighborhood of \((t_1,a_0,b_0)\), since those integrals are regular functions of \(t,a,b\) here too. From this equation and equation (43), which characterizes the Weierstrass construction, it follows that
\[\bar J_{03}+J_{31}=\bar J_{01}, \quad \bar K_{03}+K_{31}=\bar K_{01}.\]
Thus the arc 01 of the curve \(\mathfrak{C}\) no longer gives an extremum of the integral \(J\) compared with all curves giving the same value of the integral \(K\); rather, because of the stated properties of the path 031, even the weak extremum ceases at point 1.

\textbf{Example. Problem IX} is specialized as follows. From a given point on one arm of an angle, draw a curve of given length on the convex side to the other arm, so that it encloses as large an area as possible with the arms.

Let the second arm be the line \(y=0\); the area to be made an extremum differs from the integral \(\int yx' dt\) only by the constant area of the triangle that the perpendicular dropped from the given point to the second arm cuts off from the angle. The extremals that meet the line \(y=0\) transversally are perpendicular to it (\S~34) and are circles, so they can be represented by the equations
\[x=a+b\cos t, \quad y=b\sin t. \tag{44}\]
For point 0 we always have \(t=0\), so that
\[\bar K_{03}=\omega(t,a,b)=bt.\]
From this we get
\[\Delta=\begin{vmatrix} -b\sin t&b\cos t&b\\ 1&0&0\\ \cos t&\sin t&t \end{vmatrix}=b(\sin t-t\cos t);\]
\NFolio{K}{160}the extremal focal point of the line \(y=0\) on every circle orthogonal to it is therefore defined by the smallest root of the equation
\[\tg t=t,\]
which we denote by \(t_1\) and which has approximately the value
\[t_1=\frac{257\frac{1}{2}}{360}\cdot 2\pi,\]
that is, it corresponds to the angle \(257\frac{1}{2}^{\circ}\). Equation (38), which gives the relation defining the curve \(\mathfrak{E}\), becomes simply
\[b\,db+b\cos t_1\,da=0, \quad db+\cos t_1\,da=0.\]

A relation of this kind between \(a\) and \(b\) singles out from the two-parameter family of circles (44) a one-parameter family of circles touching two fixed straight lines. If \(\alpha\) is the interior angle between them, then
\[\sin\frac{\alpha}{2}=-\cos t_1=\cos(t_1-\pi), \quad \frac{\alpha}{2}=\frac{3\pi}{2}-t_1=12\frac{1}{2}^{\circ}.\]
For this family we can show plainly by elementary means that the extremum ceases (Fig. 20). For let 1 and 3 be two points on the same side of the angle \(\alpha\), with 3 closer to the vertex than 1, and let \(0_0,0\) be the intersections of the circles of the family through 1 and 3 with the bisector of the angle \(\alpha\). If the arcs \(10_0\) and 30 subtend the central angle \(t_1\), then the arc \(10_0\) and the composite path 130 have equal lengths. If we drop the perpendicular 14 from 1 to the bisector of the angle \(\alpha\), the horizontally hatched figure \(10_0 41\) and the \FigLine{\Fig{20}} \NFolio{K}{161}vertically hatched figure 13041 have equal areas, so that the arc \(10_0\) certainly gives no extremum of the area for a prescribed arc length. The arc \(\mathfrak{E}_1\) is the straight segment 13.

\Sect{41}

Let point 0 be chosen on the extremal \(\mathfrak{C}\) so that \(\xi_t\) does not vanish. Then the differential equation of the extremals can be written in the form
\[f_y+\lambda g_y-\frac{d(f_p+\lambda g_p)}{dx}=0,\]
and gives for \(\dfrac{dp}{dx}\) an expression regular in \(x,y,p\) if the inequality
\[f_{pp}+\lambda g_{pp}\bigg|^0\gtrless 0 \tag{45}\]
holds. Under this assumption, the general theorem of \S~27 then shows that the differential equation has an integral of the form
\[y=\Phi(x,a,b,\lambda) \tag{46}\]
which gives the curve \(\mathfrak{C}\) for \(a=a_0\), \(b=b_0\), \(\lambda=\lambda_0\), and is regular at \((x_{00},a_0,b_0,\lambda_0)\), where \(x_{00}\) denotes the abscissa of point 0. If in particular we take \(a\) and \(b\) to be the values of \(y\) and \(p\) for \(x=x_{00}\), then
\[\Phi(x,a,b,\lambda)=a+b(x-x_{00})+[x-x_{00}]_2,\]
and for \(x=x_{00}\) we have
\[\Phi_b=0, \quad \Phi_{bx}=1. \tag{47}\]
From the three-dimensional manifold of extremals given by equation (46) we now seek to pick out a two-dimensional one whose extremals meet transversally a regular curve \(\mathfrak{C}_0\) issuing from point 0, whose equation is
\[y_0=\gamma(x_0).\]
This is done if the following equations are satisfied:
\[\begin{aligned} M&=\Phi(x_0,a,b,\lambda)-\gamma(x_0)=0,\\ N&=f+\lambda g-p(f_p+\lambda g_p)+(f_p+\lambda g_p)\gamma'(x)\big|^{x=x_0}=0. \end{aligned} \tag{48}\]
\NFolio{K}{162}In the second equation the values \(\Phi\) and \(\Phi_x\) are to be substituted for \(y\) and \(p\). The left-hand sides of these equations are regular at \(x_0=x_{00}\), \(a=a_0\), \(b=b_0\), \(\lambda=\lambda_0\); it is easy to see when we can use them to express two of the quantities \(x,a,b,\lambda\)\Sic{K-90} as functions of the others. For if we form
\[\frac{\partial(M,N)}{\partial(x_0,b)}= \left|\begin{array}{cc} \Phi_x-\gamma'(x)&\Phi_b\\[6pt] \dfrac{\partial N}{\partial x}+\Phi_x\dfrac{\partial N}{\partial y}+\Phi_{xx}\dfrac{\partial N}{\partial p}& \dfrac{\partial N}{\partial y}\Phi_b+\dfrac{\partial N}{\partial p}\Phi_{bx} \end{array}\right|^{x=x_0}\]
and note that clearly
\[\frac{\partial N}{\partial p}=[\gamma'(x)-\Phi_x](f_{pp}+\lambda g_{pp})\big|^{x=x_0},\]
then by equations (47) we get, for \(x=x_{00}\),
\[\frac{\partial(M,N)}{\partial(x_0,b)}=-[\gamma'(x)-\Phi_x]^2(f_{pp}+\lambda g_{pp})\big|^{x=x_{00}},\]
and this expression is different from zero at \((x_{00},a_0,b_0,\lambda_0)\) if
\[\Phi_x(x_{00},a_0,b_0,\lambda_0)-\gamma'(x_{00})\gtrless 0,\]
that is, if the curves \(\mathfrak{C}\) and \(\mathfrak{C}_0\) are not tangent to each other. Equations (48) then give expressions for \(b-b_0\) and \(x_0-x_{00}\) of the form
\[[a-a_0,\lambda-\lambda_0]_1.\]
If we substitute the former into \(\Phi\) for \(b-b_0\), we get an expression
\[y=\varphi(x,a,\lambda) \tag{49}\]
which is regular at \((x_{00},a_0,\lambda_0)\) and defines the two-parameter family of extremals that meet the curve \(\mathfrak{C}_0\) transversally. If the curve \(\mathfrak{C}_0\) shrinks to point 0, we get the same result, that is, an equation of the extremals passing through this point, simply by solving the equation
\[\Phi(x_{00},a,b,\lambda)-y_{00}=0 \tag{50}\]
for \(b\)\Sic{K-91}.

In either case a relation between \(a,b,\lambda\) has been established by an equation
\[\Omega(a,b,\lambda)=0 \tag{51}\]
for which \NFolio{K}{163}\[\Omega_b(a_0,b_0,\lambda_0)\gtrless 0 \tag{52}\]
and whose left-hand side is regular in the neighborhood of \((a_0,b_0,\lambda_0)\). We clearly have
\[\Omega_a+\Omega_b\frac{\partial b}{\partial a}=0, \quad \Omega_\lambda+\Omega_b\frac{\partial b}{\partial \lambda}=0,\]
\[\varphi_a(x,a,\lambda)=\Phi_a+\Phi_b\frac{\partial b}{\partial a}, \quad \varphi_\lambda(x,a,\lambda)=\Phi_\lambda+\Phi_b\frac{\partial b}{\partial\lambda},\]
and analogous equations hold for any quantity that first appears as a function of \(a,b,\lambda\) and then becomes a function of \(a\) and \(\lambda\) alone.

For example, if we set
\[\Theta(x,a,b,\lambda)=\int_{x_0}^{x}g(x,\Phi,\Phi_x)\,dx\]
and this quantity becomes \(\omega(x,a,\lambda)\) under assumption (51), then for the extremals (49) it has the same meaning as the quantity \(\omega(t,a,b)\) did before, since we can set \(t=x\). Thus on replacing \(b\) by \(\lambda\) we get the following expression for \(\Delta\):
\[\begin{aligned} \Delta&=\frac{\partial(\xi,\eta,\omega)}{\partial(x,a,\lambda)} =\frac{\partial(\varphi,\omega)}{\partial(a,\lambda)} \\ &=\begin{vmatrix} \Phi_a+\Phi_b\dfrac{\partial b}{\partial a}&\Phi_\lambda+\Phi_b\dfrac{\partial b}{\partial\lambda}\\[6pt] \Theta_a+\Theta_b\dfrac{\partial b}{\partial a}&\Theta_\lambda+\Theta_b\dfrac{\partial b}{\partial\lambda} \end{vmatrix}\\ &=\frac{1}{\Omega_b}\begin{vmatrix} \Phi_a&\Phi_b&\Phi_\lambda\\ \Omega_a&\Omega_b&\Omega_\lambda\\ \Theta_a&\Theta_b&\Theta_\lambda \end{vmatrix}=\frac{D}{\Omega_b}. \end{aligned}\]
If we can show that this determinant does not vanish identically, then we have shown that the extremals \(x=\varphi(x,a,\lambda)\)\Sic{K-31} form a field in the sense of \S~39, at least in the neighborhood of point 0.

To examine the determinant just found, we start from the fact that \(x_0\) is defined as a regular function of \(a,b,\lambda\); we therefore have the equation
\[\Theta_a=-g\frac{\partial x_0}{\partial a}\bigg|^0+\int_{x_0}^{x}\frac{\partial g}{\partial a}\,dx =-g\frac{\partial x_0}{\partial a}\bigg|^0+g_p\Phi_a\bigg|_{x_0}^{x}+\int_{x_0}^{x}\left(g_y-\frac{dg_p}{dx}\right)\Phi_a\,dx\]
\NFolio{K}{164}together with similar ones in which \(a\) is replaced by \(b\) or \(\lambda\). From this it follows that
\[D=\frac{\partial(\Phi,\Omega,\Theta)}{\partial(a,b,\lambda)}\]
\[=\begin{vmatrix} \Phi_a&\Phi_b&\Phi_\lambda\\[6pt] \Omega_a&\Omega_b&\Omega_\lambda\\[6pt] A+\displaystyle\int_{x_0}^{x}\left(g_y-\frac{dg_p}{dx}\right)\Phi_a\,dx&B+\displaystyle\int_{x_0}^{x}\left(g_y-\frac{dg_p}{dx}\right)\Phi_b\,dx&C+\displaystyle\int_{x_0}^{x}\left(g_y-\frac{dg_p}{dx}\right)\Phi_\lambda\,dx \end{vmatrix},\]
where the quantities \(A,B,C\) are independent of \(x\); for the terms depending on \(x\) that stand before the integral signs in the expressions \(\Theta_a,\Theta_b,\Theta_\lambda\) drop out when we multiply the first row of the determinant by \(g_p\) and subtract it from the last. Now if this expression \(D\) vanished identically, one possibility would be that the determinants of order two of the matrix
\[\left\|\begin{array}{ccc} \Omega_a&\Omega_b&\Omega_\lambda\\ A+\displaystyle\int_{x_0}^{x}\cdots&B+\displaystyle\int_{x_0}^{x}\cdots&C+\displaystyle\int_{x_0}^{x}\cdots \end{array}\right\| \tag{53}\]
also vanished identically. Their derivatives with respect to \(x\) are the determinants of the matrix
\[\left\|\begin{array}{ccc} \Omega_a&\Omega_b&\Omega_\lambda\\[6pt] \left(g_y-\dfrac{dg_p}{dx}\right)\Phi_a& \left(g_y-\dfrac{dg_p}{dx}\right)\Phi_b& \left(g_y-\dfrac{dg_p}{dx}\right)\Phi_\lambda \end{array}\right\|.\]
Now since on the curve \(\mathfrak{C}\), as an extremal in the problem of the relative extremum, the quantity
\[R=g_y-\frac{dg_p}{dx}\]
does not vanish, the determinants of the matrix
\[\left\|\begin{array}{ccc} \Omega_a&\Omega_b&\Omega_\lambda\\ \Phi_a&\Phi_b&\Phi_\lambda \end{array}\right\|\]
would vanish as well, for example
\[\Omega_a\Phi_b-\Omega_b\Phi_a=0, \quad \Omega_\lambda\Phi_b-\Omega_b\Phi_\lambda=0. \tag{54}\]
But the first of these equations is clearly impossible, since for \(x=x_{00}\), \(a=a_0\), \(b=b_0\), \(\lambda=\lambda_0\) we have \NFolio{K}{165}\[\Phi_a=1, \quad \Phi_b=0, \quad \Omega_b\gtrless 0; \tag{55}\]
the second is impossible because \(\Phi_b\) begins with the first power of \(x-x_{00}\) and \(\Phi_\lambda\) with a higher power. The quantity \(\Phi_\lambda\) cannot vanish identically, since otherwise the expression \(\Phi\) would be independent of \(\lambda\) and would thus also satisfy the equation
\[f_y-\frac{df_p}{dx}=0,\]
whose left-hand side, like \(R\), is different from zero for the curve \(\mathfrak{C}\).

It follows in particular from this argument that neither of the determinants
\[\left|\begin{array}{cc} \Omega_a&\Omega_b\\ A+\displaystyle\int_{x_0}^{x}R\Phi_a\,dx&B+\displaystyle\int_{x_0}^{x}R\Phi_b\,dx \end{array}\right|, \quad \left|\begin{array}{cc} \Omega_\lambda&\Omega_b\\ C+\displaystyle\int_{x_0}^{x}R\Phi_\lambda\,dx&B+\displaystyle\int_{x_0}^{x}R\Phi_b\,dx \end{array}\right| \tag{56}\]
vanishes identically, since their derivatives are the left-hand sides of equations (54), multiplied by the nonzero quantity \(R\). But by a general theorem of the theory of determinants, the \Example{2}cofactors of two rows or of two columns in a vanishing determinant are proportional. Applying this theorem to the first and third rows of the determinant \(D\), we find that the last two determinants are proportional to the left-hand sides of equations (54). Since none of these four quantities vanishes identically, and neither does the quantity \(R\), it follows that the logarithmic derivatives of the quantities (56) with respect to \(x\) are equal, so the quantities themselves stand in the relation \NFolio{K}{166}\[\left|\begin{array}{cc} \Omega_a&\Omega_b\\ A+\displaystyle\int_{x_0}^{x}R\Phi_a\,dx&B+\displaystyle\int_{x_0}^{x}R\Phi_b\,dx \end{array}\right| =M \left|\begin{array}{cc} \Omega_\lambda&\Omega_b\\ C+\displaystyle\int_{x_0}^{x}R\Phi_\lambda\,dx&B+\displaystyle\int_{x_0}^{x}R\Phi_b\,dx \end{array}\right|,\]
where \(M\) denotes a finite, nonzero quantity independent of \(x\). Differentiating and taking into account that \(R\) does not vanish, we get
\[\Omega_a\Phi_b-\Omega_b\Phi_a=M(\Omega_\lambda\Phi_b-\Omega_b\Phi_\lambda).\]
If we now set \(x=x_{00}\), the left-hand side reduces to \(-\Omega_b\) and the right-hand side to zero, since relations (55) hold. The assumption that \(D\) vanishes identically thus always leads to a contradiction.

The relation between \(D\) and \(\Delta\) thus establishes the following. If we add inequality (45) to the earlier assumptions about the extremal \(\mathfrak{C}\), the arc starting at point 0 can always be surrounded by a field whose extremals either all pass through point 0 or all meet transversally a given regular curve \(\mathfrak{C}_0\) that the curve \(\mathfrak{C}\) meets transversally, without touching it, at point 0. For a sufficiently small arc of an extremal, then, Jacobi's condition for the extremum is satisfied whether one or both end points of the required curve are held fixed.

\Sect{42}

If point 0 is fixed and the equation \(\Omega=0\) is accordingly replaced by the special relation (50), we have
\[\Omega_a=\Phi_a(x_0,a,b,\lambda),\]
\[\Omega_b=\Phi_b(x_0,a,b,\lambda), \quad \Omega_\lambda=\Phi_\lambda(x_0,a,b,\lambda),\]
and thus get
\[D=\frac{\partial\left\{\Phi(x,a,b,\lambda),\ \Phi(x_0,a,b,\lambda),\ \displaystyle\int_{x_0}^{x}g[x,\Phi(x,a,b,\lambda),\Phi_x(x,a,b,\lambda)]\,dx\right\}}{\partial(a,b,\lambda)}.\]
Now since this expression has the value
\[\Delta\Phi_b(x_0,a,b,\lambda),\]
the quantity
\[\Delta(x_0,x)=D\big|^{a=a_0,\,b=b_0,\,\lambda=\lambda_0}\]
\NFolio{K}{167}vanishes when point 0 and the point \((x,y)\) are conjugate. This gives the criterion for conjugate points introduced by Mayer. We get Weierstrass's analogous formula if we assume that the extremals are represented in the form
\[x=X(t,a,b,\lambda), \quad y=Y(t,a,b,\lambda). \tag{57}\]
We then have the identity
\[Y=\Phi(X,a,b,\lambda)\]
and the relations that follow from it:
\[\begin{gathered} Y_t=\Phi_x(X,a,b,\lambda)X_t, \quad Y_a=\Phi_xX_a+\Phi_a, \quad Y_b=\Phi_xX_b+\Phi_b,\\ Y_\lambda=\Phi_xX_\lambda+\Phi_\lambda, \end{gathered}\]
\[X_t\Phi_a=X_tY_a-X_aY_t=\theta_1(t),\]
\[X_t\Phi_b=X_tY_b-X_bY_t=\theta_2(t), \quad X_t\Phi_\lambda=X_tY_\lambda-X_\lambda Y_t=\theta_3(t).\]
Thus if point 0 corresponds to the argument \(t=t_0\), it follows that
\[D X_t(t,a,b,\lambda)X_t(t_0,a,b,\lambda)= \begin{vmatrix} \theta_1(t)&\theta_2(t)&\theta_3(t)\\[6pt] \theta_1(t_0)&\theta_2(t_0)&\theta_3(t_0)\\[6pt] \dfrac{\partial K}{\partial a}&\dfrac{\partial K}{\partial b}&\dfrac{\partial K}{\partial\lambda} \end{vmatrix},\]
where we have set
\[K=\int_{x_0}^{x}g\,dx=\int_{t_0}^{t}G(X,Y,X_t,Y_t)\,dt.\]
Now since \(x_0\) does not depend on \(a,b,\lambda\), we have the equation
\[\frac{\partial K}{\partial a}=\Phi_a g_p\bigg|_{x_0}^{x}+\int_{x_0}^{x}\Phi_a\left(g_y-\frac{dg_p}{dx}\right)dx,\]
along with similar formulas in which \(a\) is replaced by \(b\) or \(\lambda\). So if we multiply the first rows of the determinant \(D\) by suitable factors and add them to the last, the last row becomes
\[\int_{x_0}^{x}\Phi_a\left(g_y-\frac{dg_p}{dx}\right)dx, \quad \int_{x_0}^{x}\Phi_b\left(g_y-\frac{dg_p}{dx}\right)dx, \quad \int_{x_0}^{x}\Phi_\lambda\left(g_y-\frac{dg_p}{dx}\right)dx.\]
Further, by \S~5, if we introduce
\[G(x,y,x',y')=x'g\left(x,y,\frac{y'}{x'}\right),\]
we have \NFolio{K}{168}\[x'\left(g_y-\frac{dg_p}{dx}\right)=G_y-G'_y\text{\Sic{K-32}}=-\frac{x'}{y'}(G_x-G'_{x'});\]
from this it follows that
\[\Phi_a\left(g_y-\frac{dg_p}{dx}\right)dx=\biggl(Y_a-X_a\frac{Y_t}{X_t}\biggr)(G_y-G'_{y'})dt\]
\[=[X_a(G_x-G'_{x'})+Y_a(G_y-G'_{y'})]dt.\]
Thus if we set
\[\Theta_1(t_0,t)=\int_{t_0}^{t}dt\,[X_a(G_x-G'_{x'})+Y_a(G_y-G'_{y'})]\]
and form \(\Theta_2\) and \(\Theta_3\) from it by replacing \(a\) with \(b\) and with \(\lambda\), we get the Weierstrass determinant
\[D X_t(t,a,b,\lambda)X_t(t_0,a,b,\lambda)= \begin{vmatrix} \theta_1(t)&\theta_2(t)&\theta_3(t)\\ \theta_1(t_0)&\theta_2(t_0)&\theta_3(t_0)\\ \Theta_1(t_0,t)&\Theta_2(t_0,t)&\Theta_3(t_0,t) \end{vmatrix}=D(t_0,t).\]
Note that \(D\) is defined only on the assumption that throughout the interval \(t_0\ldots t\) the curve \(\mathfrak{C}\) defines \(y\) as a regular function of \(x\). The right-hand side, by contrast, makes sense for any arc \(\mathfrak{C}\) along which \(x\) and \(y\) are regular functions of \(t\) and the quantity \(H_1(x,y,x',y')\) does not vanish; for by \S~27 any such arc can always be embedded in a family of curves of the form given by equations (57).

If \(D(t_0,t)\) does not vanish identically, at least one of the quantities \(\theta_1(t_0),\theta_2(t_0),\theta_3(t_0)\) is different from zero. Suppose, for example, that it is the last; then \(t_0\) and \(\lambda\) can be found from the equations
\[x_0=X(t_0,a,b,\lambda), \quad y_0=Y(t_0,a,b,\lambda)\]
as regular functions of \(a\) and \(b\). Substituting them, we get
\[X=\xi(t,a,b), \quad Y=\eta(t,a,b).\]
The following equations then hold:
\[X_t\frac{\partial t_0}{\partial a}+X_\lambda\frac{\partial\lambda}{\partial a}+X_a\bigg|^{t_0}=Y_t\frac{\partial t_0}{\partial a}+Y_\lambda\frac{\partial\lambda}{\partial a}+Y_a\bigg|^{t_0}=0,\]
\[X_t\frac{\partial t_0}{\partial b}+X_\lambda\frac{\partial\lambda}{\partial b}+X_b\bigg|^{t_0}=Y_t\frac{\partial t_0}{\partial b}+Y_\lambda\frac{\partial\lambda}{\partial b}+Y_b\bigg|^{t_0}=0,\]
\NFolio{K}{169}\[\xi_t=X_t, \quad \eta_t=Y_t, \quad X_a+X_\lambda\frac{\partial\lambda}{\partial a}=\xi_a, \quad Y_a+Y_\lambda\frac{\partial\lambda}{\partial a}=\eta_a,\]
\[X_b+X_\lambda\frac{\partial\lambda}{\partial b}=\xi_b, \quad Y_b+Y_\lambda\frac{\partial\lambda}{\partial b}=\eta_b.\]
From the first four equations it follows readily that
\[\theta_1(t_0)+\theta_3(t_0)\frac{\partial\lambda}{\partial a}=\theta_2(t_0)+\theta_3(t_0)\frac{\partial\lambda}{\partial b}=0,\]
from the last four that
\[\theta_1(t)+\theta_3(t)\frac{\partial\lambda}{\partial a}=\xi_t\eta_a-\xi_a\eta_t, \quad \theta_2(t)+\theta_3(t)\frac{\partial\lambda}{\partial a}\text{\Sic{K-34}}=\xi_t\eta_b-\xi_b\eta_t,\]
and the definition of the quantities \(\Theta\) gives
\[\Theta_1(t_0,t)+\frac{\partial\lambda}{\partial a}\Theta_3(t_0,t)= \int_{t_0}^{t}dt\{(G_x-G'_{x'})\xi_a+(G_y-G'_{y'})\eta_a\}=A,\]
\[\Theta_2(t_0,t)+\frac{\partial\lambda}{\partial b}\Theta_3(t_0,t)= \int_{t_0}^{t}dt\{(G_x-G'_{x'})\xi_b+(G_y-G'_{y'})\eta_b\}=B.\]
Thus if, in the determinant \(D(t_0,t)\), we add the third column to the first with factor \(\partial\lambda:\partial a\) and to the second with factor \(\partial\lambda:\partial b\), we get
\[D(t_0,t)=-\theta_3(t_0)\begin{vmatrix} \xi_t\eta_a-\xi_a\eta_t&\xi_t\eta_b-\xi_b\eta_t\\ A&B \end{vmatrix}.\]
Now since by \S~35
\[\omega_a=G_{x'}\xi_a+G_{y'}\eta_a+A, \quad \omega_b=G_{x'}\xi_b+G_{y'}\eta_b+B,\]
\[\omega_t=G=\xi_tG_{x'}+\eta_tG_{y'},\]
it follows at last that
\[D(t_0,t)=-\theta_3(t_0)\frac{\partial(\xi,\eta,\omega)}{\partial(t,a,b)}=-\theta_3(t_0)\Delta.\]
Under our assumption, then, \(\Delta\) and \(D(t_0,t)\) vanish only together, and the equation
\[D(t_0,t)=0,\]
provided that its left-hand side does not vanish identically, is a sufficient and necessary condition for the points corresponding to the arguments \(t_0\) and \(t\) to be conjugate. Thus if the quantity \(D(t_0,t)\) is nonzero everywhere on an arc 02 except at point 0 itself, we get an extremum \NFolio{K}{170}of the required kind for any arc 12 whose initial point lies arbitrarily close to 0.

From this, by the argument at the end of \S~31, it follows that for the arc 12 with fixed end points Jacobi's condition for the extremum can in general also be stated as follows: the equation
\[D(t_1,t)=0\]
has no root on the stretch 12 other than \(t=t_1\). The argument in question applies without any change to the quantity now denoted by \(D(t_0,t)\), provided the inequality
\[\frac{\partial D(t_0,t)}{\partial t}\bigg|^{t=t_0}\gtrless 0\]
holds. Even if the quantities
\[d_{\mathfrak{a}}(t_0)=\frac{\partial^{\mathfrak{a}} D(t_0,t)}{\partial t^{\mathfrak{a}}}\bigg|^{t=t_0}\]
vanish identically for \(\mathfrak{a}=1,2,\ldots n\) but \(d_{n+1}(t_1)\) is different from zero, the argument of \S~31 need be modified only to the extent that the quantity \(d_{n+1}(t_0)\) takes the place of \(f_1(t_0)\). Only if \(d_{n+1}(t_0)\) does not vanish identically but \(d_{n+1}(t_1)\) has the value zero does it become doubtful whether the argument cited can be applied.

\setcounter{footnote}{0}\PaperStart{6}{Discontinuous solutions}
\NFolio{K}{171}\PartTitle{Fifth Section.}{Discontinuous solutions}

\Sect{43}

The developments of the previous Sections do not always give a solution to the original extremum problem, that of drawing a curve between two given points that gives an absolute or relative extremum of the integral \(J\). All that was shown was that if the required curve is to have certain continuity properties, it can be nothing other than a regular piece of an extremal; conditions for the extremum were then derived on the assumption that the two given end points of the required curve were already joined by an arc of an extremal free from singularities. If this assumption is not met, as happens even in simple problems, the required extremum cannot be given by a curve with the assumed continuity properties, and we are led to ask whether a curve with singularities, for example corners, might solve the problem after all. If we can answer this question by allowing certain kinds of singularities, we still have no infallible method for determining the required extremum, but the range of cases in which the problem can be solved grows.

In particular, we ask when the integral
\[J=\int Fdt\]
attains an absolute extremum on a curve made up of a finite number of \NFolio{K}{172}pieces meeting at corners, each of which has the properties previously required of the whole curve. That is, along each piece let \(x\) and \(y\) be continuous functions of a parameter \(t\) with continuous first and second derivatives. For each of these pieces the arguments of the Second Section remain valid, since we can leave the corners unchanged and restrict the variation to the interior of the pieces; each piece must therefore be an arc of an extremal. \FigLine{\Fig{21}} On the arcs meeting at corner 1, let points 0 and 2 be chosen so close to the corner that neither of the arcs 01 and 12 contains a pair of conjugate points (Fig. 21). Then we can join points 0 and 2 to any point 3 sufficiently close to 1 by extremals 03 and 32, and by \S~2 we can treat these as a variation of the arcs 01 and 12. Thus we can replace the broken curve 012, as part of the required curve, by 032, since the variation formulas of \S~2 remain valid for each of the pieces 01 and 02\Sic{K-35}. Now if we set
\[\delta x_1=x_3-x_1,\quad \delta y_1=y_3-y_1\]
and give the symbol for any quantity the sign \(-\) or \(+\) according as the quantity is to be formed for arc 01 in the direction leading past 1, or for arc 12 in the direction toward 2, then we have the formulas
\[\Delta \overline{J}_{01}=F_{x'}^-\delta x+F_{y'}^-\delta y\big|^1+[\delta x_1,\delta y_1]_2,\]
\[\Delta \overline{J}_{12}=-F_{x'}^+\delta x-F_{y'}^+\delta y\big|^1+[\delta x_1,\delta y_1]_2,\]
and
\[F_{x'}^- =F_{x'}(x,y,x'_{-},y'_{-}),\quad F_{x'}^+=F_{x'}(x,y,x'_{+},y'_{+}),\ldots.\]
Adding then gives
\[\Delta\overline{J}_{012}=(F_{x'}^- -F_{x'}^+)\delta x+(F_{y'}^- -F_{y'}^+)\delta y\big|^1+[\delta x_1,\delta y_1]_2.\]

This quantity must have a constant sign if the curve to which the path 012 belongs is to give an extremum of the integral \(J\). If, then, the corner point 3 can be chosen freely in the neighborhood of position 1, so that the quantities \(\delta x_1\), \(\delta y_1\) are independent of each other, the coefficients of the linear terms must vanish (\S~7), and we get Erdmann's theorem: \NFolio{K}{173}\[F_{x'}^- =F_{x'}^+, \quad F_{y'}^- =F_{y'}^+. \tag{1}\]
If, on the other hand, the corner point is constrained from the outset to the curve
\[h(x_1,y_1)=0, \tag{2}\]
so that the equation
\[0=h_x(x_1,y_1)\delta x_1+h_y(x_1,y_1)\delta y_1+[\delta x_1,\delta y_1]_2\]
holds, then by \S~7 \(\Delta\overline{J}_{012}\) can have an unchanging sign only if
\[\begin{vmatrix} F_{x'}^- -F_{x'}^+&F_{y'}^- -F_{y'}^+\\ h_x(x_1,y_1)&h_y(x_1,y_1) \end{vmatrix}=0,\]
that is, if for an infinitely small displacement of point 1 on the curve (2) the equation
\[F_{x'}^-\delta x_1+F_{y'}^-\delta y_1=F_{x'}^+\delta x_1+F_{y'}^+\delta y_1 \tag{3}\]
holds.

Denote the length of the segment 13 by \(\delta s\) and suppose that on each of the extremals 01 and 12, \(t\) denotes arc length, always increasing in the direction from 0 through 1 to 2. We can then introduce three angles \(\sigma\), \(\theta_+\), \(\theta_-\) satisfying the following equations:
\[\delta x_1=\delta s\cos\sigma,\quad \delta y_1=\delta s\sin\sigma,\]
\[x'_{-}=\cos\theta_{-},\quad y'_{-}=\sin\theta_{-},\quad x'_{+}=\cos\theta_{+},\quad y'_{+}=\sin\theta_{+}.\]
Next define the quantities \(u\), \(v\) by the equations
\[\delta x_1=x'_{+}u+x'_{-}v, \quad \delta y_1=y'_{+}u+y'_{-}v. \tag{4}\]
Then it follows easily that
\[u=\frac{\delta s\sin(\sigma-\theta_{-})}{\sin(\theta_{+}-\theta_{-})}, \quad v=\frac{\delta s\sin(\sigma-\theta_{+})}{\sin(\theta_{-}-\theta_{+})},\]
and these quantities are proportional to the perpendiculars that can be dropped from point 3 to the extremals 01 and 12. Equations (4) now give
\[(F_{x'}^- -F_{x'}^+)\delta x_1+(F_{y'}^- -F_{y'}^+)\delta y_1\]
\[=u(x'_{+}F_{x'}^-+y'_{+}F_{y'}^- -F^+)-v(x'_{-}F_{x'}^+ + y'_{-}F_{y'}^+ -F^-)\]
\[=u\mathscr{E}(x_1,y_1,x'_{-},y'_{-},x'_{+},y'_{+}) -v\mathscr{E}(x_1,y_1,x'_{+},y'_{+},x'_{-},y'_{-}),\]
and this expression, by what was shown above, must vanish for every allowed displacement of the corner point.

\NFolio{K}{174}\textbf{First example.} The principle of \Example{53}least action in the Euler–Jacobi form for the central motion of a free point in the plane. Suppose, for example, that the repulsion is proportional to the distance. If we set
\[r=\sqrt{x^2+y^2},\]
the potential is \(cr\)\Sic{K-36}, and the principle just named says that the trajectories minimize the integral
\[\int \sqrt{cr+h}\,\sqrt{dx^2+dy^2},\]
where \(h\) denotes the constant of vis viva. If we take \(h=0\) in particular, the radii issuing from the center of force, along which the moving point can approach the center asymptotically, are among the trajectories defined in this way, and we must set
\[F=\sqrt{x^2+y^2}\,\sqrt{x'^2+y'^2}.\]
If \(r\) is different from zero, equations (1) give the result
\[\frac{x'_{-}}{\sqrt{x_{-}'{}^2+y_{-}'{}^2}} = \frac{x'_{+}}{\sqrt{x_{+}'{}^2+y_{+}'{}^2}}, \quad \frac{y'_{-}}{\sqrt{x_{-}'{}^2+y_{-}'{}^2}} = \frac{y'_{+}}{\sqrt{x_{+}'{}^2+y_{+}'{}^2}},\]
that is, the directions \(+\), \(-\) coincide. Thus a corner can occur only at the center of force (\(r=0\)). For any two radii issuing from it, equations (1) are satisfied. Now since the radii are the only trajectories that pass through the center of force under the assumption \(h=0\), a broken curve can give an extremum only if it consists of two straight pieces meeting at the center.

Similar arguments can be made if the force is proportional to an arbitrary power of the distance; then the integral
\[\int (x^2+y^2)^n\sqrt{dx^2+dy^2}\]
is to be minimized.

\textbf{Second example. Problem VII (\S~11).} The shortest curve on the surface whose element of arc is given by the formula
\[ds^2=Edx^2+2Fdxdy+Gdy^2\]
\NFolio{K}{175}can have no freely movable corner anywhere as long as \(EG-F^2\) is different from zero. For equations (1) would require
\[E\left(\frac{dx}{ds}\right)_{-}+F\left(\frac{dy}{ds}\right)_{-} =E\left(\frac{dx}{ds}\right)_{+}+F\left(\frac{dy}{ds}\right)_{+},\]
\[F\left(\frac{dx}{ds}\right)_{-}+G\left(\frac{dy}{ds}\right)_{-} =F\left(\frac{dx}{ds}\right)_{+}+G\left(\frac{dy}{ds}\right)_{+},\]
from which, under the assumption stated, it would follow that
\[\left(\frac{dx}{ds}\right)_{-}-\left(\frac{dx}{ds}\right)_{+} = \left(\frac{dy}{ds}\right)_{-}-\left(\frac{dy}{ds}\right)_{+}=0.\]
A corner can occur, however, if the task is to join points 0 and 2 by the shortest curve that has in common with a given curve a point 1 that is not prescribed. If \(D\) denotes the increment as we move along this curve and \(Ds\) denotes its element of arc, then by equation (3) the quantity
\[\left\{E\left(\frac{dx}{ds}\right)_{-}+F\left(\frac{dy}{ds}\right)_{-}\right\}Dx + \left\{F\left(\frac{dx}{ds}\right)_{-}+G\left(\frac{dy}{ds}\right)_{-}\right\}Dy\]
must keep its value when the subscript \(-\) is replaced by \(+\). If \(ds_+\), \(ds_-\)\Sic{K-92} are the elements of the geodesics 01, 12, then that quantity is \(Ds\cos(Ds,ds_-)\); thus we get the condition for the extremum
\[\cos(Ds,ds_-)=\cos(Ds,ds_+).\]
The directions of the geodesics denoted by the signs \(+\), \(-\) are therefore symmetric about the direction of the given curve, so the two arcs 01, 12 lie on the same side of this curve and make equal acute angles with it.

\Sect{44}

In the argument of \S~8 it is essential that the quantity \(\varepsilon\) be assigned positive and negative values, so that the required curve is compared with varied curves that depart from it on either side. This is ruled out if, as we now assume, the curves being compared are confined to a definite region \(\mathfrak{G}\) bounded by \Example{60}barriers and the curve under study coincides in part with a barrier. The argument cited then no longer applies, and the \NFolio{K}{176}required curve need not satisfy the differential equation of the extremals everywhere. We must therefore investigate separately when a curve made up partly of arcs of extremals and partly of portions of barriers can make the integral \(J\) an extremum. That the parts which do not coincide with the barrier must be arcs of extremals follows at once from the argument in \S~43 which showed that the required curve consists of arcs of extremals between its corners.

\FigLine{\Fig{22}}

Let an extremal meet the barrier at point 1 (Fig. 22). Take point 0 on the extremal so close to 1 that the arc 01 can be surrounded by a field whose extremals pass through point 0. The parts of the barrier in the neighborhood of point 1, say as far as point 2, also belong to this field, and let the broken curve 012 be part of the composite curve that is to be tested for an extremum. Then everything proved in \S~20 for the curve \(\mathfrak{L}\) can be used for the arc of the barrier that belongs to the field. If \(x\) and \(y\) along the barrier are functions \(\varphi(\tau)\) in the sense of \S~17, if \(\tau\) increases in the direction 12, and if point 3, moving along the barrier, passes through position 1, we have
\[\frac{d(\overline{J}_{03}+J_{32})}{d\tau} =\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\bigg|^3,\]
where the quantities \(x'\), \(y'\) refer to the extremal 01 traversed in the direction from 0 to 1. If, then, this quantity \(\mathscr{E}\) is different from zero, the sum \(\overline{J}_{03}+J_{32}\) can be either greater or smaller than \(\overline{J}_{01}+J_{12}\) when the distance between points 1 and 3 is arbitrarily small, and the latter quantity certainly does not give an extremum of the integral \(J\). If the path 012 is to give such an extremum, the equation
\[\mathscr{E}\left(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\right)\bigg|^1=0\]
must hold, that is, either the extremal and the barrier must be tangent in such a way that the direction of travel along 012 changes continuously at \NFolio{K}{177}point 1, or the quantity \(\mathscr{E}\) must vanish extraordinarily.

We find a further necessary condition for the extremum by varying a piece 34 of the barrier that belongs to the required curve, holding the end points fixed and requiring the variations of the coordinates to have the same properties as in \S~2. If we then set
\[\frac{F_x-F'_{x'}}{y'}=-\frac{F_y-F'_{y'}}{x'}=M,\]
we get
\[\delta J=\int M(y'\delta x-x'\delta y)\,dt,\]
\[\Delta J=\delta J+\int[\delta x,\delta y,\delta x',\delta y']_2\,dt.\]
Here each point \((x+\delta x,y+\delta y)\) must belong to the region \(\mathfrak{G}\) to which the required curve is confined. If we denote by \(n\) the normal to the barrier pointing into \(\mathfrak{G}\), and by \(\varepsilon\) a positive constant, the stated requirements are met by taking
\[\delta x=\varepsilon\cos(nx)(t-t_3)^3(t_4-t)^3,\]
\[\delta y=\varepsilon\cos(ny)(t-t_3)^3(t_4-t)^3,\]
and we get
\[\delta J=\varepsilon\int_3^4 [y'\cos(nx)-x'\cos(ny)]M(t-t_3)^3(t_4-t)^3\,dt,\]
\[\Delta J=\delta J+[\varepsilon]_2.\]
If \(\Delta J\) is to have a fixed sign, then the integral \(\delta J:\varepsilon\) must have the same sign whenever it does not vanish. Now since points 3 and 4 can be brought arbitrarily close together, the quantity
\[[y'\cos(nx)-x'\cos(ny)]M,\]
if it does not vanish, must have the sign required of \(\Delta J\), that is, it must be negative for a maximum and positive for a minimum. Now the determinant
\[\begin{vmatrix} \cos(nx)&\cos(ny)\\ dx&dy \end{vmatrix}\]
is positive or negative according as the direction \(n\) is oriented relative to the element \((dx,dy)\), that is, to the direction of integration, in the same or \NFolio{K}{178}the opposite sense as the \(+x\)-axis is relative to the \(+y\)-axis, or, what amounts to the same thing, according as we go around the region \(\mathfrak{G}\) in the negative or positive sense during integration. In the first case, then, if there is to be a maximum,
\[M\leqq 0,\]
and if a minimum is sought,
\[M\geqq 0;\]
in the second case these inequalities exchange their meanings.

\textbf{First example.} Draw the shortest curve between two points of the plane that does not cross the barriers of a given region \(\mathfrak{G}\).

The problem is of interest only if the straight segment joining the two points crosses the barrier. It is then no longer the required shortest connection, and we must consider combinations of straight segments and parts of the barrier. Now since
\[F=\sqrt{x'^2+y'^2},\quad M=\frac{1}{x'}\frac{d}{dt}\left(\frac{y'}{\sqrt{x'^2+y'^2}}\right),\]
\(\mathscr{E}\) cannot vanish extraordinarily, so the straight segments must be tangent to the barrier where they meet it. If we further denote by \(ds\) an element of the barrier in the direction of integration, we have
\[M=\frac{1}{x'}\frac{d\cos(ds,y)}{dt}.\]
If, then, \(x'>0\), the coordinate axes have the usual orientation, and the first of the cases above occurs, that is, if the region \(\mathfrak{G}\) lies to the right of a person moving in the direction \(ds\), then \(\cos(ds,y)\) must increase if a minimum is to be possible. That is, the angle \((ds,y)\) decreases, \(ds\) turns in the positive sense to the left, and the concave side of the barrier lies on that same side. The barrier must therefore be convex toward the interior of the bounded region wherever it forms part of a shortest connection. The same follows for the other possible orientations of the figure.

Likewise, for a surface whose line element is expressed in isometric coordinates, we readily find from the expression for geodesic curvature used in \S~34 that \NFolio{K}{179}wherever a barrier is part of a shortest connection it must turn its geodesically convex side toward the interior of the bounded region; that is, the projection of the radius of curvature of the barrier onto the tangent plane of the surface points toward the outside of the region.

\textbf{Second example.} In Problem II (\S~9), it is obviously appropriate to look for the required curve only in the region \(y\geqq 0\) and to take the axis of rotation \(y=0\) as a barrier; in general the extremals do not intersect it. But since we set
\[F=y\sqrt{x'^2+y'^2},\]
the equations of the extremals,
\[F_{x'}=\frac{d}{dt}\frac{yx'}{\sqrt{x'^2+y'^2}}\text{\Sic{K-37}}=0, \quad F_y-F'_{y'}=\sqrt{x'^2+y'^2}-\frac{d}{dt}\left(\frac{yy'}{\sqrt{x'^2+y'^2}}\right)=0,\]
are satisfied under the assumption
\[x'=0,\]
so the straight lines \(x=\mathrm{const.}\) also count as extremals. On the \(y\)-axis\Sic{K-38} the quantity \(\mathscr{E}\) vanishes for arbitrary directions of the elements of arc that determine it, and so vanishes extraordinarily, since it has the factor \(y\). Moreover, for \(y=0\), \(x'>0\) we have the equation
\[M=-\frac{1}{x'}(F_y-F'_{y'})=-1. \tag{5}\]
Now if we integrate along the \(x\)-axis in the direction of increasing \(x\), we go around the region \(\mathfrak{G}\) in the positive sense, and the second of the cases distinguished occurs. Thus the condition for a minimum relating to \(M\) is satisfied. We may therefore take as a \Example{10}discontinuous solution of the problem the broken line consisting of a piece of the axis of rotation and two positive ordinates of arbitrary length erected at its end points; that is, this path satisfies the necessary conditions for a minimum that we have considered. \FigLine{\Fig{23}} Two points in the half-plane \(y>0\) can always be joined by a broken line of the kind just described, \NFolio{K}{180}but by no means always by an arc of an extremal. We can see from this that introducing the broken line helps us solve the extremum problem.

If we introduce a straight line \(y=c^2\) as a barrier (Fig. 23, p. 179), and if \(y-c^2\) is positive for the given points, then equation (5) holds for the barrier traversed in the direction of increasing \(x\), while the quantity \(\mathscr{E}\) can vanish only ordinarily. So the required curve must now be made up of pieces of the straight line \(y=c^2\) and arcs of catenaries that are tangent to it and have not degenerated into the straight lines \(x=\mathrm{const.}\)

\Sect{45}

As in the Fourth Section, the integral
\[J=\int Fdt\]
is to be made an extremum for a prescribed value of the integral
\[K=\int Gdt.\]
Suppose that along an extremal \(\mathfrak{C}\) passing through point 1, \(y\) can be represented as a regular function of \(x\) in the neighborhood of that point, and that the quantity
\[F_{y'y'}+\lambda G_{y'y'}=x'^2H_1\]
is different from zero. Then by \S~27 all the extremals in the neighborhood of point 1 and of the curve \(\mathfrak{C}\) can be represented in the form
\[y=\Phi(x,a,b,\lambda),\]
and the function \(\Phi\) is regular in the neighborhood of the set of values \((x_1,a^0,b^0,\lambda^0)\) defined by the curve \(\mathfrak{C}\). In particular we consider all the extremals that pass through 1 and through another point 0 on the curve \(\mathfrak{C}\), so that the equations
\[y_1=\Phi(x_1,a,b,\lambda),\quad y_0=\Phi(x_0,a,b,\lambda) \tag{6}\]
define the quantities \(a\) and \(b\) as functions of \(\lambda\) as soon as the determinant
\[\Psi(x_0,x_1,a^0,b^0,\lambda^0)= \begin{vmatrix} \Phi_a(x_1,a^0,b^0,\lambda^0)&\Phi_b(x_1,a^0,b^0,\lambda^0)\\ \Phi_a(x_0,a^0,b^0,\lambda^0)&\Phi_b(x_0,a^0,b^0,\lambda^0) \end{vmatrix}\]
\NFolio{K}{181}is different from zero. Now since we can clearly set
\[\Phi(x,a,b,\lambda)=y_1+a+b(x-x_1)+[x-x_1]_2,\]
it follows that
\[\Phi_a(x,a,b,\lambda)=1+[x-x_1]_2, \quad \Phi_b(x,a,b,\lambda)=x-x_1+[x-x_1]_2.\]
The determinant thus takes the form
\[\begin{vmatrix} 1&0\\ 1+[x_0-x_1]_2&x_0-x_1+[x_0-x_1]_2 \end{vmatrix}\]
and is different from zero as soon as the quantity \(|x_1-x_0|\) is sufficiently small. Equations (6) then give
\[0=\Phi_a(x_1,a,b,\lambda)\frac{da}{d\lambda} +\Phi_b(x_1,a,b,\lambda)\frac{db}{d\lambda} +\Phi_\lambda(x_1,a,b,\lambda),\]
\[0=\Phi_a(x_0,a,b,\lambda)\frac{da}{d\lambda} +\Phi_b(x_0,a,b,\lambda)\frac{db}{d\lambda} +\Phi_\lambda(x_0,a,b,\lambda).\]
Further, \(\overline{K}_{01}\) must clearly be treated as a function of \(\lambda\) for which the equation
\[\frac{d\overline{K}_{01}}{d\lambda} =\frac{\partial\overline{K}_{01}}{\partial a}\frac{da}{db}\text{\Sic{K-39}} +\frac{\partial\overline{K}_{01}}{\partial b}\frac{db}{d\lambda} +\frac{\partial\overline{K}_{01}}{\partial\lambda}\]
holds, provided the partial derivatives are formed with \(x_0\) and \(x_1\) held fixed but not \(y_0\) and \(y_1\). It follows that
\[0=\begin{vmatrix} \Phi_a(x_0,a,b,\lambda)&\Phi_b(x_0,a,b,\lambda)&\Phi_\lambda(x_0,a,b,\lambda)\\[6pt] \Phi_a(x_1,a,b,\lambda)&\Phi_b(x_1,a,b,\lambda)&\Phi_\lambda(x_1,a,b,\lambda)\\[6pt] \dfrac{\partial\overline{K}_{01}}{\partial a}&\dfrac{\partial\overline{K}_{01}}{\partial b}&\dfrac{\partial\overline{K}_{01}}{\partial\lambda}-\dfrac{d\overline{K}_{01}}{d\lambda} \end{vmatrix},\]
or
\[\Delta(x_0,x_1)=\frac{d\overline{K}_{01}}{d\lambda}\cdot\Psi(x_0,x_1,a,b,\lambda).\]

By \S~42 the left-hand side of this equation is different from zero as soon as the distance between points 0 and 1 is sufficiently small and we set
\[a=a^0, \quad b=b^0, \quad \lambda=\lambda^0. \tag{7}\]
The quantity \(\Psi\) is then finite, and it follows that
\[0\gtrless \frac{d\overline{K}_{01}}{d\lambda}\bigg|^{a=a^0,\,b=b^0,\,\lambda=\lambda^0}. \tag{8}\]
Now we clearly have \NFolio{K}{182}\[\begin{aligned} \frac{d\overline{K}_{01}}{d\lambda} &=\frac{d}{d\lambda}\int_{x_0}^{x_1}g(x,y,p)\,dx \\ &=\int_{x_0}^{x_1}\left\{g_y\left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\right.\\ &\left.+g_p\frac{d}{dx}\left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\right\}\,dx \\ &=g_p\left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\bigg|_{x_0}^{x_1}\\ &+\int_{x_0}^{x_1}\left(g_y-\frac{dg_p}{dx}\right) \left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\,dx \\ &=\int_{x_0}^{x_1}\left(g_y-\frac{dg_p}{dx}\right) \left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\,dx, \end{aligned}\]
and likewise
\[\frac{d\overline{J}_{01}}{d\lambda} =\int_{x_0}^{x_1}\left(f_y-\frac{df_p}{dx}\right) \left(\Phi_a\frac{da}{d\lambda}+\Phi_b\frac{db}{d\lambda}+\Phi_\lambda\right)\,dx.\]
Since, further, every extremal satisfies an equation
\[f_y-\frac{df_p}{dx}+\lambda\left(g_y-\frac{dg_p}{dx}\right)=0,\]
we get
\[-\frac{d\overline{J}_{01}}{d\lambda}=\lambda\frac{d\overline{K}_{01}}{d\lambda}, \tag{9}\]
and since we assume \(\lambda\) to be different from zero, the left-hand side of this equation is nonzero as well under assumption (7). We clearly have the expansions
\[\overline{J}_{01}(\lambda)=\overline{J}_{01}(\lambda^0)+(\lambda-\lambda^0)\left(\frac{d\overline{J}_{01}}{d\lambda}\right)_{\lambda=\lambda^0}+[\lambda-\lambda^0]_2,\]
\[\overline{K}_{01}(\lambda)=\overline{K}_{01}(\lambda^0)+(\lambda-\lambda^0)\left(\frac{d\overline{K}_{01}}{d\lambda}\right)_{\lambda=\lambda^0}+[\lambda-\lambda^0]_2.\]

Let us repeat this entire argument for a second extremal \(\mathfrak{C}_1\) on which points 2 and 3 lie. Denote the value of \(\lambda\) belonging to it by \(\lambda_+^0\); for symmetry let us put \(\lambda_-\) for \(\lambda\) in the preceding formulas, and in general let the appended signs \(-\), \(+\) indicate that a quantity refers to the curve \(\mathfrak{C}\) or \(\mathfrak{C}_1\). We then get the equations \NFolio{K}{183}\[\overline{J}_{23}(\lambda_+)=\overline{J}_{23}(\lambda_+^0)+ (\lambda_+-\lambda_+^0)\left(\frac{d\overline{J}_{23}}{d\lambda_+}\right)_{\lambda_+=\lambda_+^0} +[\lambda_+-\lambda_+^0]_2,\]
\[\overline{K}_{23}(\lambda_+)=\overline{K}_{23}(\lambda_+^0)+ (\lambda_+-\lambda_+^0)\left(\frac{d\overline{K}_{23}}{d\lambda_+}\right)_{\lambda_+=\lambda_+^0} +[\lambda_+-\lambda_+^0]_2.\]

Now suppose that the curves \(\mathfrak{C}\) and \(\mathfrak{C}_1\) are parts of a path put together in some way, which, without having the continuity properties of the curve \(\mathfrak{B}\) considered in \S~2, makes the integral \(J\) an extremum for a prescribed value of \(K\). Vary it by replacing the arcs 23 and 01 of the curves \(\mathfrak{C}_1\) and \(\mathfrak{C}\) with other arcs of extremals having the same end points, for which we keep the notation used so far. Since the integral \(K\) along the varied curve is to have the same value as along the original one, we have
\[\overline{K}_{01}(\lambda_-)+\overline{K}_{23}(\lambda_+) =\overline{K}_{01}(\lambda_-^0)+\overline{K}_{23}(\lambda_+^0).\]
The quantities \(\lambda_-\), \(\lambda_+\) are therefore connected by the following relation:
\[0=(\lambda_- -\lambda_-^0)\left(\frac{d\overline{K}_{01}}{d\lambda_-}\right)_{\lambda_- =\lambda_-^0} +(\lambda_+ -\lambda_+^0)\left(\frac{d\overline{K}_{23}}{d\lambda_+}\right)_{\lambda_+ =\lambda_+^0} +[\lambda_- -\lambda_-^0,\lambda_+ -\lambda_+^0]_2.\]
The extremum requires the quantity
\[\overline{J}_{01}(\lambda_-)+\overline{J}_{23}(\lambda_+)-\overline{J}_{01}(\lambda_-^0)-\overline{J}_{23}(\lambda_+^0)\]
to have a fixed sign. Since it can be written in the form
\[(\lambda_- -\lambda_-^0)\left(\frac{d\overline{J}_{01}}{d\lambda_-}\right)_{\lambda_- =\lambda_-^0} +(\lambda_+ -\lambda_+^0)\left(\frac{d\overline{J}_{23}}{d\lambda_+}\right)_{\lambda_+ =\lambda_+^0}\]
\[+[\lambda_+ -\lambda_+^0,\lambda_- -\lambda_-^0]_2,\]
the general theorem of \S~7 gives
\[0= \begin{vmatrix} \dfrac{d\overline{J}_{01}}{d\lambda_-}&\dfrac{d\overline{J}_{23}}{d\lambda_+}\\[6pt] \dfrac{d\overline{K}_{01}}{d\lambda_-}&\dfrac{d\overline{K}_{23}}{d\lambda_+} \end{vmatrix}\]
for \(\lambda_- =\lambda_-^0\), \(\lambda_+ =\lambda_+^0\). From this it follows by relations (8), (9) and the analogous relations for the curve 23 that
\[0=\frac{d\overline{K}_{01}}{d\lambda_-}\frac{d\overline{K}_{23}}{d\lambda_+} \begin{vmatrix} \lambda_-^0&\lambda_+^0\\ 1&1 \end{vmatrix}, \quad \lambda_-^0=\lambda_+^0.\]
\NFolio{K}{184}This equation expresses the simplest case of Mayer's law of the conservation of the isoperimetric constant, which by our result has the same value for \(\mathfrak{C}\) and \(\mathfrak{C}_1\).

\textbf{Example.} Draw a curve of given length between points 0 and 2 that passes through the given point 1 and encloses as large an area as possible with the straight segment 02.

If the required curve has no discontinuity either between 0 and 1 or between 1 and 2, the arcs 01 and 12 must be extremals, and hence circles, by the arguments that gave the corresponding result in \S~43. By the theorem just proved, the required curve necessarily consists of two circular arcs 01, 12 of equal radius. If we let this radius vary, it is easy to see that the total length of the two arcs can take any value within certain limits.

\Sect{46}

Now let the extremals \(\mathfrak{C}\) and \(\mathfrak{C}_1\) have point 1 in common. Let points 0 and 2 be taken so close to point 1 that the extremals passing through the former form a field about every part of the arc 01 and those passing through the latter form a field about every part of the arc 12. By \S~41 this is possible if \(H_1\) does not vanish along the arcs 01 and 12 (Fig. 21, p. 172). If we represent the two fields by the systems of equations
\[x=\xi_-(t_-,a_-,b_-),\quad y=\eta_-(t_-,a_-,b_-),\]
\[x=\xi_+(t_+,a_+,b_+),\quad y=\eta_+(t_+,a_+,b_+),\]
then any point 3 that differs sufficiently little from 1 can be joined to 0 and 2 by extremals of the fields. If we let point 3 vary in the neighborhood of position 1, we get (\S~35)
\[\frac{\partial\overline K_{03}}{\partial t_-}=G_-\bigg|^3, \quad \frac{\partial\overline K_{03}}{\partial a_-} =\int_0^3\bigl[\xi_a(G_x-G_{x'}')+\eta_a(G_y-G_{y'}')\bigr]_-\,dt_- +\bigl(\xi_aG_{x'}+\eta_aG_{y'}\bigr)_-\bigg|^3, \tag{10}\]
together with an analogous formula in which \(a\) is replaced by \(b\). If, then, the passage from point 1 to 3 and from arc 01 to 03 corresponds to the increments \(\delta t_-\), \(\delta a_-\), \(\delta b_-\), we have \NFolio{K}{185}\[\overline K_{03}-\overline K_{01}=\Delta\overline K_{01} =G_{x'}^-\delta x+G_{y'}^-\delta y\bigg|^1 +A_-\delta a_-+B_-\delta b_-+[\delta t_-,\delta a_-,\delta b_-]_2,\]
where we have set
\[\delta x=(\xi_a\delta a+\xi_b\delta b+\xi_t\delta t)_-, \quad \delta y=(\eta_a\delta a+\eta_b\delta b+\eta_t\delta t)_-, \tag{11}\]
\[A_- =\int_0^1\bigl[\xi_a(G_x-G_{x'}')+\eta_a(G_y-G_{y'}')\bigr]_-\,dt_-,\]
and \(B_-\) is formed from \(A_-\) by replacing \(a\) with \(b\). In the same way we find
\[\Delta\overline K_{12} =-G_{x'}^+\delta x-G_{y'}^+\delta y\bigg|^1 +A_+\delta a_+ +B_+\delta b_+ +[\delta t_+,\delta a_+,\delta b_+]_2,\]
where the quantities \(\delta t_+\), \(\delta a_+\), \(\delta b_+\), \(A_+\), \(\ldots\) have the same meaning for the extremal 12 as the corresponding quantities for 01, so that
\[\delta x=(\xi_a\delta a+\xi_b\delta b+\xi_t\delta t)_+, \quad \delta y=(\eta_a\delta a+\eta_b\delta b+\eta_t\delta t)_+. \tag{12}\]

If \(J\) is now to be made an extremum for a given value of \(K\), then the broken curve made up of the arcs of extremals 03, 32 is an admissible variation of the broken curve 012 as soon as we choose the eight quantities \(\delta x\), \(\delta y\), \(\delta a_\pm\), \(db_\pm\)\Sic{K-40}, \(\delta t_\pm\) so that the equation
\[\Delta\overline K_{01}+\Delta\overline K_{12}=0\]
holds, or
\[\begin{aligned} 0={}&(G_{x'}^- -G_{x'}^+)\delta x+(G_{y'}^- -G_{y'}^+)\delta y\bigg|^1 \\ &+A_-\delta a_-+B_-\delta b_-+A_+\delta a_+ +B_+\delta b_+ \\ &+[\delta a_+,\delta b_+,\delta t_+,\delta a_-,\delta b_-,\delta t_-]_2. \end{aligned} \tag{13}\]
This equation, together with those given under (11) and (12), can be used to express five of the eight quantities \(\delta\) in terms of the other three. If, for example, we take the latter to be \(\delta x\), \(\delta y\), \(\delta a_+\), then the determinant of the coefficients of the terms linear in the quantities \(\delta t_-\), \(\delta a_-\), \(\delta b_-\), \(\delta t_+\), \(\delta b_+\) on the right-hand sides of the five equations in question is \NFolio{K}{186}\[\begin{vmatrix} 0&A_-&B_-&0&B_+\\ \xi_t^-&\xi_a^-&\xi_b^-&0&0\\ \eta_t^-&\eta_a^-&\eta_b^-&0&0\\ 0&0&0&\xi_t^+&\xi_b^+\\ 0&0&0&\eta_t^+&\eta_b^+ \end{vmatrix} = \begin{vmatrix} 0&A_-&B_-\\ \xi_t^-&\xi_a^-&\xi_b^-\\ \eta_t^-&\eta_a^-&\eta_b^- \end{vmatrix} \left[\frac{\partial(\xi,\eta)}{\partial(t,b)}\right]_+ . \tag{14}\]
If we add to the first row of the first determinant on the right the second and third rows multiplied by \(G_{x'}^-\) and \(G_{y'}^-\), and recall that the derivatives of \(\xi\) and \(\eta\) refer to point 1, as in equations (11), equations (10) show that the determinant has the value
\[\frac{\partial(\overline K_{01},\xi_-,\eta_-)}{\partial(t_-,a_-,b_-)},\]
that is, it equals the quantity \(\Delta_-\) for the field of the arc 01 and is therefore nonzero. Now since the arc 12 is also surrounded by a field for which the quantity
\[\frac{\partial(\xi_+,\eta_+,\overline K_{21})}{\partial(t_+,a_+,b_+)}\]
does not vanish, by \S~35 the quantities
\[\left[\frac{\partial(\xi,\eta)}{\partial(t,a)}\right]_+, \quad \left[\frac{\partial(\xi,\eta)}{\partial(t,b)}\right]_+\]
are not both equal to zero; thus either the second factor on the right-hand side of equation (14) is already different from zero or it is made so by interchanging \(a_+\) and \(b_+\). We can therefore always express five of the quantities \(\delta\) as power series in the other three, which include \(\delta x\) and \(\delta y\).

Replace the function symbol \(G\) in the expressions \(A\), \(B\) by \(F\), giving \(\mathfrak A\), \(\mathfrak B\). The equation of the extremals then gives
\[\lambda_-A_-+\mathfrak A_-= \lambda_-B_-+\mathfrak B_-= \lambda_+A_+ +\mathfrak A_+= \lambda_+B_+ +\mathfrak B_+=0, \tag{15}\]
and by the preceding section we have for \(\mathfrak C\) and \(\mathfrak C_1\)
\[\lambda_+=\lambda_-=\lambda.\]
In the same way as for the expression \(\Delta\overline K_{01}+\Delta\overline K_{12}\) expanded in equation (13), we now get \NFolio{K}{187}\[\begin{aligned} \Delta\overline J_{01}+\Delta\overline J_{12} ={}&(F_{x'}^- -F_{x'}^+)\delta x+(F_{y'}^- -F_{y'}^+)\delta y\bigg|^1\\ &+\mathfrak A_-\delta a_-+\mathfrak B_-\delta b_-+\mathfrak A_+\delta a_+ +\mathfrak B_+\delta b_+ \\ &+[\delta a_\pm,\delta b_\pm,\delta t_\pm]_2. \end{aligned}\]
So if we multiply equation (13) by \(\lambda\) and add it to the last equation, then, since \(H=F+\lambda G\), we get by (15)
\[\Delta\overline J_{01}+\Delta\overline J_{12} =(H_{x'}^- -H_{x'}^+)\delta x+(H_{y'}^- -H_{y'}^+)\delta y\bigg|^1 +[\delta a_\pm,\delta b_\pm,\delta t_\pm]_2.\]
If the required extremum occurs, this quantity must have a fixed sign under conditions (11), (12), (13). Since only the quantities \(\delta x\), \(\delta y\) occur in the linear terms, we get by \S~7, for point 1,
\[(H_{x'}^- -H_{x'}^+)\delta x+(H_{y'}^- -H_{y'}^+)\delta y=0. \tag{16}\]
Thus depending on whether point 1 is freely movable or constrained to the curve
\[h(x,y)=0,\]
we get the relations
\[H_{x'}^- -H_{x'}^+=H_{y'}^- -H_{y'}^+=0\]
or
\[\begin{vmatrix} H_{x'}^- -H_{x'}^+&H_{y'}^- -H_{y'}^+\\ h_x&h_y \end{vmatrix}=0.\]
A corner point is therefore subject to exactly the same restrictions as in the case of an absolute extremum by \S~43, if we replace \(F\) by \(F+\lambda G\).

\textbf{Example. Problem IX (\S~34).} We have
\[H=yx' +\lambda\sqrt{x'^2+y'^2},\]
\[H_{x'}=y+\frac{\lambda x'}{\sqrt{x'^2+y'^2}}, \quad H_{y'}=\frac{\lambda y'}{\sqrt{x'^2+y'^2}};\]
equation (16) therefore gives
\[\lambda\left(\frac{x'\delta x+y'\delta y}{\sqrt{x'^2+y'^2}}\right)_- = \lambda\left(\frac{x'\delta x+y'\delta y}{\sqrt{x'^2+y'^2}}\right)_+. \tag{17}\]
Now since \(\lambda\) is different from zero, for a freely movable corner it would follow that
\[\left(\frac{x'}{\sqrt{x'^2+y'^2}}\right)_- = \left(\frac{x'}{\sqrt{x'^2+y'^2}}\right)_+, \quad \left(\frac{y'}{\sqrt{x'^2+y'^2}}\right)_- = \left(\frac{y'}{\sqrt{x'^2+y'^2}}\right)_+,\]
\NFolio{K}{188}that is, the directions of the extremals 01 and 12 would agree at point 1, so there would be no discontinuity. If, on the other hand, point 1 is constrained to a curve \(\mathfrak K\) whose element of arc is \(Ds\), and if at point 1 we denote by \(-\), \(+\) the directions of the extremal 01 from 0 toward 1 and of the extremal 12 from 1 toward 2, equation (17) gives
\[\cos(Ds,-)=\cos(Ds,+).\]
The arcs 01 and 12 therefore lie on the same side of the curve \(\mathfrak K\) and make equal acute angles with its tangent, opening in opposite directions; that is, they lie like the incident and reflected rays of light.

If, for example, we are to draw a closed curve of given length from the given point 5 to a point 1, not prescribed, on the curve \(\mathfrak K\) and back again to point 5, enclosing as large an area as possible, it must consist of two circular arcs of equal radius that make equal angles with the curve \(\mathfrak K\) in the sense just described.

\Sect{47}

It remains to examine when a path 0123 can occur in the solution of the isoperimetric problem if the curves we compare are confined to a region \(\mathfrak G\) bounded by barriers and the segment 12 belongs to a barrier but the arcs 01 and 23 do not, so that by \S~45 the latter are extremals with the same isoperimetric constant. Let points 0 and 3 (Fig. 24) be taken so close to 1 and 2 that we can surround the arcs 01 and 23 with fields whose extremals pass through 0 and 3, respectively. Let points 4 and 5 lie on the barrier near points 1 and 2; there are then extremals 04 and 53 belonging to the two fields, and the path 0453 is an admissible variation of the path 0123 if
\[\overline K_{01}+K_{12}+\overline K_{23}=\overline K_{04}+K_{45}+\overline K_{53},\]
or
\[K_{12}-K_{45}=\Delta\overline K_{01}+\Delta\overline K_{23}, \tag{18}\]
\FigLine{\Fig{24}} \NFolio{K}{189}where the unbarred integrals always refer to the barrier and the symbols \(\Delta\) denote the increments in passing from 01 and 23 to 04 and 53. To examine this requirement, we give the symbols \(\xi\), \(\eta\), \(t_+\)\Sic{K-41}, \(a_\pm\), \(b_\pm\), \(A_\pm\), \(\delta t_\pm\ldots\) the same meaning for the arcs 01 and 23 as they had for 01 and 12 in the preceding section, so that the sign \(-\) belongs to the first of these arcs and the sign \(+\) to the second. Accordingly, let
\[\begin{aligned} \delta x_-+[\delta t_-,\delta a_-,\delta b_-]_2&=x_4-x_1,\\ \delta y_-+[\delta t_-,\delta a_-,\delta b_-]_2&=y_4-y_1,\\ \delta x_++[\delta t_+,\delta a_+,\delta b_+]_2&=x_5-x_2,\\ \delta y_++[dt_+\text{\Sic{K-42}},\delta a_+,\delta b_+]_2&=y_5-y_2, \end{aligned}\]
with the expressions \(\delta x\), \(\delta y\) linear in \(\delta t\), \(\delta a\), \(\delta b\). We then find the right-hand side of equation (18) from the formulas set out in \S~46 for \(K_{01}\). In fact, we have
\[\begin{aligned} \Delta\overline K_{01}&=G_{x'}^-\delta x_-+G_{y'}^-\delta y_-\bigg|^1 +A_-\delta a_-+B_-\delta b_-+[\delta t_-,\delta a_-,\delta b_-]_2,\\ \Delta\overline K_{23}&=-G_{x'}^+\delta x_+ -G_{y'}^+\delta y_+\bigg|^2 +A_+\delta a_+ +B_+\delta b_+ +[\delta t_+,\delta a_+,\delta b_+]_2, \end{aligned} \tag{19}\]
and the quantities \(\delta\) now satisfy the four relations
\[\delta x_\pm=(\xi_t\delta t+\xi_a\delta a+\xi_b\delta b)_\pm, \quad \delta y_\pm=(\eta_t\delta t+\eta_a\delta a+\eta_b\delta b)_\pm, \tag{20}\]
where for \(\pm\) we take either the upper sign on both sides or the lower sign on both sides. Thus if here and in equation (18) we take the quantities \(\delta t_-\), \(\delta a_-\), \(\delta b_-\), \(\delta b_+\), \(\delta t_+\) as determined by the remaining quantities \(\delta\), the terms involving those five quantities give exactly the same determinant in the five equations we have set up as in equations (11), (12), (13) of the preceding section. The proof given there that this determinant, or the one found by interchanging \(a_+\) and \(b_+\), is nonzero still holds when we replace the arc 12 considered there by 23. The five equations (18), (20) can therefore be solved for the quantities \(\delta t_\pm\), \(da_-\)\Sic{K-43}, \(\delta b_\pm\) as soon as \(K_{12}-K_{45}\) is sufficiently small.

\NFolio{K}{190}Now let \(x\) and \(y\) along the barrier in the neighborhood of points 1 and 2 be regular functions of the parameters \(\tau_-\), \(\tau_+\), which increase in the direction 12 and take the increments \(D\tau_-\) and \(D\tau_+\) as we pass to 4 and 5. Then
\[\delta x_- =\frac{dx}{d\tau_-}\bigg|^1D\tau_-+[D\tau_-]_2, \quad \delta y_- =\frac{dy}{d\tau_-}\bigg|^1D\tau_-+[D\tau_-]_2,\]
and similar equations hold at point 2. If we assume in addition that the integrands \(F\) and \(G\) are regular in the neighborhood of each element of the path 0123, then for positive values of \(D\tau_-\) we have
\[K_{14}=G\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_-+[D\tau_-]_2, \tag{21}\]
and for negative values
\[K_{41}=G\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1(-D\tau_-)+[D\tau_-]_2. \tag{22}\]
Now if point 6 on the barrier is fixed arbitrarily between 1 and 2 and outside the segments 14, 25, we have one or the other of the equations
\[K_{46}-K_{16}=-K_{14}, \quad K_{46}-K_{16}=K_{41}\]
according as \(D\tau_-\) is positive or negative. Thus in either case, by (21), (22),
\[\Delta K_{16}=K_{46}-K_{16} =-G\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_-+[D\tau_-]_2. \tag{23}\]
In the same way we get
\[\Delta K_{62}=K_{65}-K_{62} =+G\left(x,y,\frac{dx}{d\tau_+},\frac{dy}{d\tau_+}\right)\bigg|^2D\tau_+ +[D\tau_+]_2. \tag{24}\]
If we substitute the sum of these expressions
\[\Delta K_{16}+\Delta K_{62}=\Delta K_{12}=K_{45}-K_{12}\]
into equation (18), then by (19) it follows that
\[\begin{aligned} &G\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_- -G\left(x,y,\frac{dx}{d\tau_+},\frac{dy}{d\tau_+}\right)\bigg|^2D\tau_+\\ &\quad=G_{x'}^-\frac{dx}{d\tau_-}+G_{y'}^-\frac{dy}{d\tau_-}\bigg|^1D\tau_- -G_{x'}^+\frac{dx}{d\tau_+}-G_{y'}^+\frac{dy}{d\tau_+}\bigg|^2D\tau_+\\ &\qquad +A_-\delta a_-+B_-\delta b_-+A_+\delta a_+ +B_+\delta b_+ +[\delta a_\pm,\delta b_\pm,\delta t_\pm,D\tau_\pm]_2. \end{aligned} \tag{25}\]
\NFolio{K}{191}The right-hand sides of equations (19) become \(\Delta\overline J_{01}\) and \(\Delta\overline J_{23}\) if we replace \(G\) by \(F\) and \(A\) and \(B\) by \(\mathfrak A\) and \(\mathfrak B\). So if we multiply the last equation by the constant \(\lambda\) belonging to both curves 01 and 23, and take equations (15) into account, we get
\[\begin{aligned} &\Delta\overline J_{01}+\Delta\overline J_{23} +\lambda G\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_-\\ &\quad -\lambda G\left(x,y,\frac{dx}{d\tau_+},\frac{dy}{d\tau_+}\right)\bigg|^2D\tau_+\\ &=H_{x'}^-\frac{dx}{d\tau_-}+H_{y'}^-\frac{dy}{\delta\tau_-}\text{\Sic{K-44}}\bigg|^1D\tau_- -H_{x'}^+\frac{dx}{d\tau_+}-H_{y'}^+\frac{dy}{d\tau_+}\bigg|^2D\tau_+\\ &\quad +[\delta a_\pm,\delta b_\pm,\delta t_\pm,D\tau_\pm]_2. \end{aligned}\]
Now the increment of the integral \(J_{0123}\) under the variation in question is
\[\Delta\overline J_{01}+\Delta\overline J_{23}+J_{45}-J_{12} =\Delta\overline J_{01}+\Delta\overline J_{23}+\Delta J_{16}+\Delta J_{62}.\]
Since, further, as in equations (23), (24), we can set
\[\Delta J_{16}=-F\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_-+[D\tau_-]_2,\]
\[\Delta J_{62}=F\left(x,y,\frac{dx}{d\tau_+},\frac{dy}{d\tau_+}\right)\bigg|^2D\tau_+ +[D\tau_+]_2,\]
the expression for that increment is
\[\begin{aligned} &H_{x'}^-\frac{dx}{d\tau_-}+H_{y'}^-\frac{dy}{d\tau_-} -H\left(x,y,\frac{dx}{d\tau_-},\frac{dy}{d\tau_-}\right)\bigg|^1D\tau_-\\ &\quad -H_{x'}^+\frac{dx}{d\tau_+}-H_{y'}^+\frac{dy}{d\tau_+} +H\left(x,y,\frac{dx}{d\tau_+},\frac{dy}{d\tau_+}\right)\bigg|^2D\tau_+\\ &\quad +[\delta t_\pm,\delta a_\pm,\delta b_\pm,D\tau_\pm]_2, \end{aligned}\]
or, in brief,
\[\Delta J_{0123}=\mathscr E^-D\tau_- -\mathscr E^+D\tau_+ +[\delta t_\pm,\delta a_\pm,\delta b_\pm,D\tau_\pm]_2,\]
where the quantity \(\mathscr E^-\) is formed for the element of the extremal 01 issuing from point 1 and continuing beyond it and the element of the barrier corresponding to increasing values of \(\tau_-\), and \(\mathscr E^+\) at point 2 is formed for the element of the extremal pointing toward 3 and the direction of increasing \(\tau_+\).

If the required extremum occurs, then \(\Delta J_{0123}\) must have a fixed sign for all the quantities \(\delta\), \(D\) subject to relations (20), (25). Among these, \(D\tau_+\) and \(D\tau_-\) remain freely assignable. By the theorem of \S~7, then, the linear part \NFolio{K}{192}of \(\Delta J_{0123}\), which contains none of the variations determined by those relations, vanishes for arbitrary values of \(D\tau_-\) and \(D\tau_+\), that is,
\[\mathscr E^- = \mathscr E^+=0.\]
If, then, the quantity \(\mathscr E\) cannot vanish extraordinarily at points 1 and 2, the extremals meeting the barrier must be tangent to it at those points. Thus here too the result proved for absolute extrema still holds.

\textbf{Examples. Problem IX.} By \S~37 the quantity \(\mathscr E\) can vanish only ordinarily. If, for example, a closed curve of given length and the greatest possible area is to be drawn inside a plane polygon, and a circle of the prescribed length does not fit inside the polygon, the required curve can therefore consist only of parts of the sides of the polygon and circular arcs of equal radius tangent to them.

\textbf{Problem X.} In the notation of \S~34, the quantity \(\mathscr E\) differs from the one in Problem IX only by the factor \(\sqrt M\), so it vanishes only ordinarily as long as \(M\) remains different from zero. If this holds for a region bounded by regular pieces of curves, and if a closed curve enclosing a given area and having the least possible length is to be drawn inside it, then the curve can consist only of parts of the bounding pieces of curves and arcs of constant geodesic curvature. The latter all have the same magnitude of geodesic curvature and are tangent to the barrier where they meet it. This theorem was formulated by Steiner.

\setcounter{footnote}{0}\PaperStart{7}{The extremum of integrals that contain higher derivatives of the unknowns}
\NFolio{K}{193}\PartTitle{Sixth Section.}{The extremum of integrals that contain higher derivatives of the unknowns}

\Sect{48}

Let \(\mathfrak B\) be a piece of a plane curve along which \(x\) and \(y\) can be represented as continuous functions of a parameter \(t\), with their derivatives up to and including the \(n^{\mathrm{th}}\) order likewise continuous functions of \(t\). Let the function
\[F(x,x',x'',\ldots x^{(n)},y,y',y'',\ldots y^{(n)})\]
be regular for every set of values of its arguments defined by an element of the arc \(\mathfrak B\), and let at least one of the quantities \(x'\), \(y'\) be nonzero at every point of the arc. We consider only integrals
\[J=\int Fdt\]
whose value is determined by the curve \(\mathfrak B\) alone and does not depend on the particular nature of the relation between \(x\), \(y\), and \(t\). If, then, \(x\) and \(y\) along the arc \(\mathfrak B\) are functions of a parameter \(\theta\) with the same properties as the functions of \(t\) introduced above, and if 0 and 1 are any two points of the arc \(\mathfrak B\), the equation
\[J_{01}=\int_0^1 F(x,x',\ldots,y^{(n)})\,dt =\int_0^1 F\left(x,\frac{dx}{d\theta},\ldots,\frac{d^ny}{d\theta^n}\right)d\theta\]
must hold. The points of the curve put the values of the variables \(t\) and \(\theta\) into correspondence, so that, for example, \(\theta\) can be regarded as a function of \(t\). If we let the upper limit of the integral vary and differentiate with respect to the \NFolio{K}{194}corresponding value of \(t\), we get
\[F(x,x',\ldots y^{(n)}) =F\left(x,\frac{dx}{d\theta},\ldots,\frac{d^ny}{d\theta^n}\right)\frac{d\theta}{dt},\]
or
\[F\left(x,\frac{dx}{dt},\ldots,\frac{d^ny}{dt^n}\right)dt =F\left(x,\frac{dx}{d\theta},\ldots,\frac{d^ny}{d\theta^n}\right)d\theta. \tag{1}\]
In particular, at a point where \(x'\) does not vanish, we can set \(\theta=x\), that is, regard \(y\) as a function of \(x\). Its derivatives up to and including the \(n^{\mathrm{th}}\) order can be written as polynomials in \(x\), \(x'\), \(\ldots x^{(n)}\), \(y\), \(y'\), \(\ldots y^{(n)}\), divided by powers of \(x'\), and so are continuous functions of \(x\). Now since
\[\frac{dx}{d\theta}=1, \quad \frac{d^2x}{d\theta^2}=\cdots=\frac{d^nx}{d\theta^n}=0,\]
equation (1) gives
\[F(x,x',\ldots y^{(n)})dt =F\left(x,1,0,\ldots,0,y,\frac{dy}{dx},\ldots,\frac{d^ny}{dx^n}\right)dx,\]
or, in a new notation,
\[F(x,x',\ldots y^{(n)})dt =f\left(x,y,\frac{dy}{dx},\ldots,\frac{d^ny}{dx^n}\right)dx, \quad J=\int fdx.\]

Let an arbitrary representation of the arc \(\mathfrak B\) with the stated properties be given by the equations
\[x=\varphi(\theta),\quad y=\psi(\theta). \tag{2}\]
We get another representation by setting \(\theta=t+\tau\) and taking \(\tau\) to be an arbitrary function of \(t\) that is homogeneous and linear in certain constants \(\varepsilon\). Then the equations
\[x=\varphi(t+\tau),\quad y=\psi(t+\tau)\]
and the Taylor expansions
\[x=\varphi(t)+\varphi'(t)\tau+\cdots, \quad x-\varphi(t)=\varphi'(t)\tau+\cdots,\]
\[y=\psi(t)+\psi'(t)\tau+\cdots, \quad y-\psi(t)=\psi'(t)\tau+\cdots\]
obviously hold. From these it follows that
\[\frac{d^{\mathfrak{a}} x}{dt^{\mathfrak{a}}}-\varphi^{(\mathfrak{a})}(t) =\frac{d^{\mathfrak{a}}[\varphi'(t)\tau]}{dt^{\mathfrak{a}}}+\cdots, \quad \frac{d^{\mathfrak{a}} y}{dt^{\mathfrak{a}}}-\psi^{(\mathfrak{a})}(t) =\frac{d^{\mathfrak{a}}[\psi'(t)\tau]}{dt^{\mathfrak{a}}}+\cdots,\]
where the omitted terms are of at least the second degree in \(\tau\) and the derivatives of this quantity, \NFolio{K}{195}and hence contain the quantities \(\varepsilon\) in the same way. On the other hand, we obviously have
\[\frac{d^{\mathfrak{a}}x}{d\theta^{\mathfrak{a}}}=\varphi^{(\mathfrak{a})}(\theta)=\varphi^{(\mathfrak{a})}(t+\tau), \quad \frac{d^{\mathfrak{a}}y}{d\theta^{\mathfrak{a}}}=\psi^{(\mathfrak{a})}(\theta)=\psi^{(\mathfrak{a})}(t+\tau);\]
hence equation (1) gives
\[F[\varphi(t+\tau),\varphi'(t+\tau),\ldots]\left(1+\frac{d\tau}{dt}\right)\]
\[=F\left(\varphi(t)+\tau\varphi'(t)+[\varepsilon]_2, \varphi'(t)+\frac{d[\tau\varphi'(t)]}{dt}+[\varepsilon]_2, \varphi''(t)+\frac{d^2[\tau\varphi'(t)]}{dt^2}+[\varepsilon]_2,\ldots\right),\]
or, expanding the left side in powers of \(\tau\), the right side in powers of the parts of the arguments containing the quantities \(\varepsilon\), and using the subscript \(\varphi\psi\) to indicate that we are to set
\[x=\varphi(t),\quad x'=\varphi'(t),\ldots, \quad y=\psi(t),\quad y'=\psi'(t),\ldots,\]
we have
\[\left(F_{\varphi\psi}+\tau\frac{dF_{\varphi\psi}}{dt}+[\varepsilon]_2\right)\left(1+\frac{d\tau}{dt}\right)\]
\[=F_{\varphi\psi}+\sum_{\mathfrak{a}}^{0,n}\left\{\left(\frac{\partial F}{\partial x^{(\mathfrak{a})}}\right)_{\varphi\psi}\frac{d^{\mathfrak{a}}[\tau\varphi'(t)]}{dt^{\mathfrak{a}}} +\left(\frac{\partial F}{\partial y^{(\mathfrak{a})}}\right)_{\varphi\psi}\frac{d^{\mathfrak{a}}[\tau\psi'(t)]}{dt^{\mathfrak{a}}}\right\}+[\varepsilon]_2.\]
If, then, we keep only the terms linear in the constants \(\varepsilon\), we get
\[\tau\frac{dF_{\varphi\psi}}{dt}+F_{\varphi\psi}\frac{d\tau}{dt} =\frac{d(F_{\varphi\psi}\tau)}{dt}\]
\[=\sum_{\mathfrak{a}}^{0,n}\left\{\left(\frac{\partial F}{\partial x^{(\mathfrak{a})}}\right)_{\varphi\psi}\frac{d^{\mathfrak{a}}[\tau\varphi'(t)]}{dt^{\mathfrak{a}}} +\left(\frac{\partial F}{\partial y^{(\mathfrak{a})}}\right)_{\varphi\psi}\frac{d^{\mathfrak{a}}[\tau\psi'(t)]}{dt^{\mathfrak{a}}}\right\},\]
or, if we now represent the arc \(\mathfrak B\) by the equations
\[x=\varphi(t),\quad y=\psi(t),\]
which are equivalent to equations (2), and use primes as usual to denote differentiation with respect to \(t\),
\[(F\tau)'=\sum_{\mathfrak{a}}^{0,n}\left\{\frac{\partial F}{\partial x^{(\mathfrak{a})}}(x'\tau)^{(\mathfrak{a})}+\frac{\partial F}{\partial y^{(\mathfrak{a})}}(y'\tau)^{(\mathfrak{a})}\right\},\]
or finally, with an indefinite integral sign,
\[F\tau=\int dt\sum_{\mathfrak{a}}^{0,n}\left\{\frac{\partial F}{\partial x^{(\mathfrak{a})}}(x'\tau)^{(\mathfrak{a})}+\frac{\partial F}{\partial y^{(\mathfrak{a})}}(y'\tau)^{(\mathfrak{a})}\right\}. \tag{3}\]

\NFolio{K}{196}We transform the right side of this equation by means of the identity
\[\int vu^{(\mathfrak{a})}dt=vu^{(\mathfrak{a}-1)}-v'u^{(\mathfrak{a}-2)}+v''u^{(\mathfrak{a}-3)}-\cdots +(-1)^{\mathfrak{a}-1}v^{(\mathfrak{a}-1)}u+(-1)^{\mathfrak{a}}\int v^{(\mathfrak{a})}u\,dt,\]
which is obviously valid for arbitrary functions \(u\) and \(v\) of \(t\), as we see by differentiating both sides with respect to \(t\). If in particular we set
\[v=\frac{\partial F}{\partial x^{(\mathfrak{a})}},\quad u=x'\tau,\]
we get
\[\int\frac{\partial F}{\partial x^{(\mathfrak{a})}}(x'\tau)^{(\mathfrak{a})}dt =\frac{\partial F}{\partial x^{(\mathfrak{a})}}(x'\tau)^{(\mathfrak{a}-1)} -\frac{d}{dt}\frac{\partial F}{\partial x^{(\mathfrak{a})}}(x'\tau)^{(\mathfrak{a}-2)}+\cdots\]
\[+(-1)^{\mathfrak{a}}\int\frac{d^{\mathfrak{a}}}{dt^{\mathfrak{a}}}\left(\frac{\partial F}{\partial x^{(\mathfrak{a})}}\right)x'\tau\,dt.\]
Each of the derivatives with respect to \(t\) that appears here must of course exist and be integrable. To ensure this to the extent necessary, we make the further assumption that the derivatives of \(x\) and \(y\) up to and including the \(2n^{\mathrm{th}}\) order are finite and continuous.

We can then write the formula just found for \(\mathfrak{a}=1,2,\ldots n\). If we add, the quantity \((x'\tau)^{(\mathfrak{b})}\) appears on the right with the factor
\[\frac{\partial F}{\partial x^{(\mathfrak{b}+1)}} -\frac{d}{dt}\frac{\partial F}{\partial x^{(\mathfrak{b}+2)}} +\frac{d^2}{dt^2}\frac{\partial F}{\partial x^{(\mathfrak{b}+3)}}-\cdots.\]
Thus if we set, in general,
\[P_m=\sum_{\mathfrak{a}}^{0,n-m}(-1)^{\mathfrak{a}}\frac{d^{\mathfrak{a}}}{dt^{\mathfrak{a}}}\frac{\partial F}{\partial x^{(m+\mathfrak{a})}}, \quad Q_m=\sum_{\mathfrak{a}}^{0,n-m}(-1)^{\mathfrak{a}}\frac{d^{\mathfrak{a}}}{dt^{\mathfrak{a}}}\frac{\partial F}{\partial y^{(m+\mathfrak{a})}},\]
\[P_0=P,\quad Q_0=Q, \quad P_n=\frac{\partial F}{\partial x^{(n)}}, \quad Q_n=\frac{\partial F}{\partial y^{(n)}},\]
\[P_m=\frac{\partial F}{\partial x^{(m)}}-\frac{dP_{m+1}}{dt}, \quad Q_m=\frac{\partial F}{\partial y^{(m)}}-\frac{dQ_{m+1}}{dt}, \tag{4}\]
equation (3) takes the following form:
\[0=\int(Px'+Qy')\tau\,dt +\sum_{\mathfrak{a}}^{1,n}\{P_{\mathfrak{a}}(x'\tau)^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}(x'\tau)\text{\Sic{K-45}}^{(\mathfrak{a}-1)}\}-F\tau. \tag{5}\]

\NFolio{K}{197}All the terms outside the integral sign can now be transformed into a linear combination of the quantities \(\tau\), \(\tau'\), \(\ldots\), \(\tau^{(n-1)}\), with coefficients independent of \(\tau\). Let, for example, \(\tau^{(k)}\) be the highest derivative of \(\tau\) whose factor does not vanish identically. The combination then has the form
\[T=M\tau^{(k)}+N\tau^{(k-1)}+\cdots,\]
its derivative with respect to \(t\) is
\[T'=M\tau^{(k+1)}+(M'+N)\tau^{(k)}+\cdots,\]
and the omitted terms contain only derivatives of \(\tau\) of order less than \(k\). Differentiating equation (5) therefore gives
\[0=(Px'+Qy')\tau+M\tau^{(k+1)}+\cdots.\]
Now since the quantities \(\tau\), \(\tau'\), \(\ldots\), \(\tau^{(n)}\) can be given arbitrary values at any point of the arc \(\mathfrak B\), the last equation can hold only if the coefficient of every derivative that occurs in it vanishes separately. In particular, since \(\tau^{(k+1)}\) certainly occurs in only one term, we would have
\[M=0,\]
contrary to the assumption. Thus the combination \(T\) must vanish identically, that is, we have the identities
\[F\tau=\sum_{\mathfrak{a}}^{1,n}\{P_{\mathfrak{a}}(x'\tau)^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}(y'\tau)^{(\mathfrak{a}-1)}\},\]
\[Px'+Qy'=0. \tag{6}\]
If we take \(\tau\) constant in the first, it follows that
\[F=\sum_{\mathfrak{a}}^{1,n}[P_{\mathfrak{a}}x^{(\mathfrak{a})}+Q_{\mathfrak{a}}y^{(\mathfrak{a})}]; \tag{7}\]
if we compare the factors of \(\tau^{(n-1)}\) on the two sides, we find, for \(n>1\), the identity
\[P_nx'+Q_ny'=0, \quad x'\frac{\partial F}{\partial x^{(n)}}+y'\frac{\partial F}{\partial y^{(n)}}=0. \tag{8}\]

\Sect{49}

Let the quantities \(\delta x\), \(\delta y\) and their derivatives up to and including the \(n^{\mathrm{th}}\) order be continuous functions of \(t\). As the point \((x,y)\) traverses the arc \(\mathfrak B\), the point \((x+\delta x,\) \NFolio{K}{198}\(y+\delta y)\) describes an arc \(\mathfrak B^0\). As in the First Section, we denote by \(\Delta u\) the increment of any quantity \(u\) in passing from \(\mathfrak B\) to \(\mathfrak B^0\). Let \(\delta u\) be the simplified expression to which \(\Delta u\) reduces when we take the quantities
\[\delta x,\ (\delta x)',\ldots (\delta x)^{(n)},\ \delta y,\ (\delta y)',\ldots (\delta y)^{(n)}\]
to be small and accordingly neglect all terms of at least the second degree in them. We then obviously have the formulas
\[\delta x^{(\mathfrak{a})}=\frac{d^{\mathfrak{a}}\delta x}{dt^{\mathfrak{a}}},\quad \delta y^{(\mathfrak{a})}=\frac{d^{\mathfrak{a}}\delta y}{dt^{\mathfrak{a}}},\quad (\mathfrak{a}=1,2,\ldots n)\]
\[\delta F=\sum_{\mathfrak{a}}^{0,n}\left(\frac{\partial F}{\partial x^{(\mathfrak{a})}}\delta x^{(\mathfrak{a})}+\frac{\partial F}{\partial y^{(\mathfrak{a})}}\delta y^{(\mathfrak{a})}\right),\]
\[\Delta F=\delta F+[\delta x,\delta x',\ldots \delta y^{(n)}]_2\]
and, as special cases of the last equation when \(x'\) is nonzero,
\[\delta\frac{dy}{dx}=\frac{d\delta y}{dx}-\frac{dy}{dx}\frac{d\delta x}{dx},\]
\[\delta\frac{d^2y}{dx^2}=\frac{d}{dx}\delta\frac{dy}{dx}-\frac{d^2y}{dx^2}\frac{d\delta x}{dx},\ldots.\]
It is likewise immediately clear that
\[\Delta J_{01}=\int_0^1\Delta Fdt, \quad \delta J_{01}=\int_0^1\delta Fdt,\]
\[\Delta J_{01}=\int_0^1\delta Fdt+\int_0^1dt\,[\delta x,\delta x',\ldots,\delta y^{(n)}]_2. \tag{9}\]

To transform the integral \(\delta J\) by integration by parts, we replace \(x'\tau\) and \(y'\tau\) by \(\delta x\) and \(\delta y\) in the calculation in the preceding section that leads from equation (3) to formula (5). This gives
\[\delta J_{01}=\sum_{\mathfrak{a}}^{1,n}(P_{\mathfrak{a}}\delta x^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}\delta y^{(\mathfrak{a}-1)})\bigg|_0^1 +\int_0^1(P\delta x+Q\delta y)dt. \tag{10}\]
If in particular we vary only a piece 23 and set
\[\delta x=\varepsilon(t_3-t)^{2n+1}(t-t_2)^{2n+1},\]
\[\delta y=\eta(t_3-t)^{2n+1}(t-t_2)^{2n+1},\]
but outside it \NFolio{K}{199}\[\delta x=\delta y=0,\]
with \(\varepsilon\), \(\eta\) denoting constants, then \(\delta x\), \(\delta y\) and their first \(2n\) derivatives are continuous functions of \(t\) all along the arc \(\mathfrak B\), and the variations of the quantities
\[x_0,x'_0,\ldots x_0^{(n-1)},\ y_0,y'_0,\ldots y_0^{(n-1)},\ x_1,\ldots x_1^{(n-1)},\ y_1,\ldots y_1^{(n-1)} \tag{11}\]
vanish. Formula (9) therefore gives
\[\Delta J_{01}=\varepsilon\int_2^3P(t_3-t)^{2n+1}(t-t_2)^{2n+1}dt\]
\[+\eta\int_2^3Q(t_3-t)^{2n+1}(t-t_2)^{2n+1}dt+[\varepsilon]_2\text{\Sic{K-93}}.\]
In general this quantity takes both positive and negative values for arbitrarily small values of \(\varepsilon\), \(\eta\). So if the curve \(\mathfrak B\) is to give an extremum of the integral \(J\) among all curves joining 0 and 1 with the same continuity properties and the same values of the quantities (11), the factors of \(\varepsilon\) and \(\eta\) in the expression \(\Delta J_{01}\) must vanish. The reasoning in \S~8 then gives the equations
\[P=0,\quad Q=0,\]
which are essentially equivalent by identity (6). A curve satisfying these two equations is called an \emph{extremal}. If in particular the quantities \(x'_0\), \(x'_1\) are nonzero, so that near the end points we can set \(x=t\), then for prescribed values of
\[x,\ y,\ \frac{dy}{dx},\ \ldots \frac{d^{n-1}y}{dx^{n-1}}\bigg|^{0,1}\]
there is an extremum only if the equation
\[\frac{\partial f}{\partial y}-\frac{d}{dx}\frac{\partial f}{\partial y'}+\frac{d^2}{dx^2}\frac{\partial f}{\partial y''}-\cdots=0\]
holds. Let \(Q(f)\) denote its left side.

If the integral \(J\) is to be made an extremum when the quantities (11) are not given but are subject only to a number of relations
\[g_{\mathfrak{b}}[x_0,x'_0,\ldots y_0^{(n-1)},x_1,\ldots y_1^{(n-1)}]=0, \tag{12}\]
whose left sides are regular for the sets of values of their arguments under consideration, then first of all the required curve \(\mathfrak B\) must be an extremal, since without violating the \NFolio{K}{200}equations of condition we can vary it so that the quantities (11) retain their values. Next we vary the arc \(\mathfrak B\) along a piece 02 and a piece 31 that does not overlap it. On the former we take \(\delta x\) to be a polynomial in \(t\) for which
\[\frac{d^{\mathfrak{a}}\delta x}{dt^{\mathfrak{a}}}\bigg|^0=\delta x_0^{(\mathfrak{a})},\quad \frac{d^{\mathfrak{e}}\delta x}{dt^{\mathfrak{e}}}\bigg|^2=0;\quad \binom{\mathfrak{a}=0,1,\ldots n-1}{\mathfrak{e}=0,1,\ldots 2n};\]
for \(\delta y\) we take a polynomial satisfying the equations obtained from the ones just written by interchanging \(x\) and \(y\), and proceed in the same way for the piece 31. If we then set
\[\delta x=\delta y=0\]
on the arc 23, \(\delta x\), \(\delta y\) have the same continuity properties as \(x\) and \(y\) all along the arc 01 and are linear in the quantities
\[\delta x_0,\ldots \delta y_0^{(n-1)},\ \delta x_1,\ldots \delta y_1^{(n-1)}.\]
Formulas (9), (10), together with the equations of the extremal, therefore give
\[\Delta J_{01}=\sum_{\mathfrak{a}}^{1,n}[P_{\mathfrak{a}}\delta x^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}\delta y^{(\mathfrak{a}-1)}]\bigg|_0^1 +[\delta x_0,\ldots \delta y_1^{(n-1)}]_2.\]
If this quantity is to keep a fixed sign for all systems of variations \(\delta x_0\), \(\ldots\delta y_1^{(n-1)}\) satisfying conditions (12), then by \S~7 the equation
\[\sum_{\mathfrak{a}}^{1,n}[P_{\mathfrak{a}}\delta x^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}\delta y^{(\mathfrak{a}-1)}]\bigg|_0^1=0\]
must hold whenever we impose the linear equations
\[\sum_{\mathfrak{a}}^{0,n-1}\left\{\frac{\partial g_{\mathfrak{b}}}{\partial x_0^{(\mathfrak{a})}}\delta x_0^{(\mathfrak{a})}+\frac{\partial g_{\mathfrak{b}}}{\partial y_0^{(\mathfrak{a})}}\delta y_0^{(\mathfrak{a})}+\frac{\partial g_{\mathfrak{b}}}{\partial x_1^{(\mathfrak{a})}}\delta x_1^{(\mathfrak{a})} +\frac{\partial g_{\mathfrak{b}}}{\partial y_1^{(\mathfrak{a})}}\delta y_1^{(\mathfrak{a})}\right\}=0.\]
This gives a rule for deriving necessary conditions for the extremum specified by relations (12).

The entire argument of the last two sections carries over to the case where the function \(F\) contains further unknowns \(z,w,\ldots\) and their first \(n\) derivatives. In the general formulas we need only add terms \NFolio{K}{201}formed from a term containing the letter \(y\) by replacing it with \(z,w,\ldots\).

\Sect{50}

It is clear from the form of the expressions \(P\) and \(Q\) that the equations
\[P=Q=0\]
can be integrated \((\mathfrak{a}+\mathfrak{b})\) times if the quantities \(x,x',\ldots x^{(\mathfrak{a}-1)}\), \(y,y',\ldots y^{(\mathfrak{b}-1)}\) do not occur in the function \(F\). If \(x\) and \(y\) are absent, for example, the last relations (4) give the integrals
\[P_1=const.,\quad Q_1=const. \tag{13}\]
If in particular we set
\[x=t,\quad Fdt=f[x,y,y',\ldots y^{(n)}]dx \tag{14}\]
and \(x\) does not occur explicitly in the expression \(f\), we have, to begin with, the first of the integrals (13). But under assumption (14), equation (7) of \S~48, since
\[\frac{\partial F}{\partial x''}=\frac{\partial F}{\partial x'''}=\cdots=0\text{\Sic{K-94}},\]
takes the special form
\[f=P_1+\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})};\]
here
\[Q_{\mathfrak{a}}=\frac{\partial f}{\partial y^{(\mathfrak{a})}}-\frac{d}{dx}\frac{\partial f}{\partial y^{(\mathfrak{a}+1)}}+\frac{d^2}{dx^2}\frac{\partial f}{\partial y^{(\mathfrak{a}+2)}}-\cdots.\]
The integral in question can therefore be written
\[f-\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})}=const, \tag{15}\]
and in this form it is already found in Euler.

\textbf{Example.} Let the position of a system of masses acting on one another be determined by a parameter \(y\), let \(x\) be time, let \(Y\) be a function of \(x\), and let \(-Ydy\) be the work done by given external forces during a displacement of the system. Then according to Helmholtz the generalized Hamilton's principle takes the following form: \NFolio{K}{202}\[\delta\int(H+Yy)dx=0.\]
Here \(H\), the kinetic potential, is a given function of \(y\) and its derivatives with respect to time, and is assumed not to contain \(x\) explicitly. In the usual case of the older dynamics, \(H\) is the difference between the potential and kinetic energies of the system. If we regard \(x\) and \(y\) as functions of a parameter \(t\), we have
\[(H+Yy)dx=Fdt,\quad F=(H+Yy)x',\]
\[\frac{\partial F}{\partial x}=\frac{dY}{dx}yx'=\frac{d}{dt}(Yy)-Yy'. \tag{16}\]
Moreover, by the general equations (4), (7), we have
\[P_1x'=F-\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})}+\cdots,\quad P=\frac{\partial F}{\partial x}-\frac{dP_1}{dt},\]
and the omitted terms all have second or higher derivatives of \(x\) as factors. If we therefore set
\[x=t,\quad x'=1,\quad x''=x'''=\cdots=0, \tag{17}\]
it follows that
\[P_1=H+Yy-\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})}, \tag{18}\]
and for the extremals we get
\[Q=Y+\frac{\partial H}{\partial y}-\frac{dQ_1}{dx}=0, \quad P=\frac{\partial F}{\partial x}-\frac{dP_1}{dx}=0.\]
By (16), (18), the latter equation can be written
\[Y\frac{dy}{dx}+\frac{d}{dx}\left(H-\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})}\right)=0; \tag{19}\]
in keeping with assumption (17), for \(\mathfrak{a}>0\) we have
\[y^{(\mathfrak{a})}=\frac{d^{\mathfrak{a}}y}{dx^{\mathfrak{a}}},\quad Q_{\mathfrak{a}}=\frac{\partial H}{\partial\frac{d^{\mathfrak{a}}y}{dx^{\mathfrak{a}}}}-\frac{d}{dx}\frac{\partial H}{\partial\frac{d^{\mathfrak{a}+1}y}{dx^{\mathfrak{a}+1}}}+\cdots.\]
Equation (19) shows that we must take the quantity
\[\mathfrak E=H-\sum_{\mathfrak{a}}^{1,n}Q_{\mathfrak{a}}y^{(\mathfrak{a})}\]
to be the energy of the system, since for every element of time we have
\[d\mathfrak E=-Ydy,\]
\NFolio{K}{203}that is, \(d\mathfrak E\) equals the work done from outside. The energy principle thus follows from Hamilton's principle. If there are no external forces, it follows that
\[\mathfrak E=const.;\]
the energy principle then appears as a special case of Euler's first integral (15).

By the rule given at the end of \S~49, this argument carries over at once to the case where the system of masses depends on several parameters \(y,z,\ldots\). If the kinetic potential contains no time derivatives above the \(n^{\mathrm{th}}\) order for these parameters either, we get the expression
\[\mathfrak E=H-\sum_{\mathfrak{a}}^{1,n}(Q_{\mathfrak{a}}y^{(\mathfrak{a})}+R_{\mathfrak{a}}z^{(\mathfrak{a})}+\cdots)\]
for the energy, where we introduce
\[R_{\mathfrak{a}}=\frac{\partial H}{\partial\frac{d^{\mathfrak{a}}z}{dx^{\mathfrak{a}}}}-\frac{d}{dx}\frac{\partial H}{\partial\frac{d^{\mathfrak{a}+1}z}{dx^{\mathfrak{a}+1}}}+\frac{d^2}{dx^2}\frac{\partial H}{\partial\frac{d^{\mathfrak{a}+2}z}{dx^{\mathfrak{a}+2}}}-\cdots\]
and analogous quantities for the other parameters.

\textbf{Problem XII.} Find a curve 01 that, together with its evolute and the normals drawn at points 0 and 1, encloses as small a region as possible.

If \(r\) is the radius of curvature and \(ds\) the element of arc, the area defined in this way is the sum of all the infinitely narrow triangles of area \(\frac12 rds\). Now since
\[\pm r=\frac{(x'^2+y'^2)^{\frac32}}{x'y''-x''y'},\quad ds=\sqrt{x'^2+y'^2}\,dt,\]
the problem is to make the integral
\[J=\int\frac{(x'^2+y'^2)^2dt}{x'y''-x''y'}\]
an extremum. The integrand is free of \(x\) and \(y\), so we have the first integrals (13), or
\[P_1=a,\quad Q_1=b.\]
Identity (7), or
\[F=P_1x'+Q_1y'+P_2x''+Q_2y'',\]
gives, since \NFolio{K}{204}\[P_2=\frac{\partial F}{\partial x''}=\frac{y'(x'^2+y'^2)^2}{(x'y''-x''y')^2},\quad Q_2=\frac{\partial F}{\partial y''}=\frac{-x'(x'^2+y'^2)^2}{(x'y''-x''y')^2},\]
the result
\[F=ax'+by'-F,\quad 2F=ax'+by'.\]
If we set \(x=t\), \(y'=p\), we can write this equation as
\[2(1+p^2)^2=(a+bp)\frac{dp}{dx},\quad dx=\frac{a+bp}{2(1+p^2)^2}\,dp,\]
and from this it follows that
\[dy=pdx=\frac{(a+bp)pdp}{2(1+p^2)^2}.\]
It is easy to form from \(dx\) and \(dy\) a linear combination with constant coefficients whose integral is rational. For if \(\alpha\), \(\beta\), \(\gamma\) are constants, the identity
\[d\left(\frac{\alpha+\beta p+\gamma p^2}{1+p^2}\right) =\frac{\beta+2(\gamma-\alpha)p-\beta p^2}{(1+p^2)^2}\,dp\]
holds. The expression
\[2(bdx-ady)=\frac{ab+(b^2-a^2)p-abp^2}{(1+p^2)^2}\,dp,\]
which becomes the preceding one if we set
\[\beta=ab,\quad \gamma=\frac{b^2}{2},\quad \alpha=\frac{a^2}{2},\]
therefore has a rational integral, and we get
\[4(bdx-ady)=d\left[\frac{(a+bp)^2}{1+p^2}\right] =d\left[\frac{(adx+bdy)^2}{dx^2+dy^2}\right].\]
Now the equations
\[\sqrt{a^2+b^2}\,\xi=bx-ay, \quad \sqrt{a^2+b^2}\,\eta=ax+by\]
give a transformation of rectangular coordinates, so that
\[dx^2+dy^2=d\xi^2+d\eta^2.\]
The equation above can therefore be written
\[4\sqrt{a^2+b^2}\,d\xi=d\left[\frac{(a^2+b^2)d\eta^2}{d\xi^2+d\eta^2}\right],\]
from which integration gives
\[\xi+c=\frac14\sqrt{a^2+b^2}\,\frac{d\eta^2}{d\xi^2+d\eta^2},\]
\[\frac{d\eta}{d\xi}=\sqrt{\frac{\xi+c}{\frac14\sqrt{a^2+b^2}-(c+\xi)}}.\]
\NFolio{K}{205}It follows by \S~12 that the required curves, that is, the extremals, are cycloids. If the tangents at the end points are not prescribed, then for the admissible variations the expression
\[P_1\delta x+Q_1\delta y+P_2\delta x'+Q_2\delta y'\bigg|_0^1\]
must vanish. Now if points 0 and 1 are given, so that
\[\delta x_0=\delta y_0=\delta x_1=\delta y_1=0,\]
the equation
\[P_2\delta x'+Q_2\delta y'\bigg|_0^1=0\]
must hold for arbitrary variations \(\delta x'\), \(\delta y'\), since these are free to be chosen. It follows that
\[\frac{y'(x'^2+y'^2)^2}{x'y''-x''y'}\text{\Sic{K-46}}\bigg|^{0,1}=0, \quad \frac{-x'(x'^2+y'^2)^2}{x'y''-x''y'}\bigg|^{0,1}=0;\]
points 0 and 1 must therefore be cusps of the cycloid.

\Sect{51}

If we regard \(y\) as a function of \(x\) and set \(x=t\) accordingly, the extremals satisfy the equation
\[Q(f)=\frac{\partial f}{\partial y}-\frac{d}{dx}\frac{\partial f}{\partial y'}+\cdots+(-1)^n\frac{d^n}{dx^n}\frac{\partial f}{\partial y^{(n)}}=0, \tag{20}\]
which for \(n=0\) is a finite equation, but in general is a differential equation of the \(2n^{\mathrm{th}}\) order. The quantity \(y^{(2n)}\) obviously occurs only in the last term, with the factor
\[(-1)^n\frac{\partial^2f}{\partial y^{(n)}\partial y^{(n)}}.\]
Thus the order of the differential equation is lowered if and only if the function \(f\) depends linearly on \(y^{(n)}\), so that we can set
\[f[x,y,y',\ldots y^{(n)}]=g[x,y,\ldots y^{(n-1)}]+y^{(n)}h[x,y,\ldots y^{(n-1)}].\]
In this case, following Euler, we replace the integral \(J\) by another whose integrand is free of \(y^{(n)}\). For if we write the equation \NFolio{K}{206}\[\int fdx=G[x,y,\ldots y^{(n-1)}]+\int H[x,y,\ldots y^{(n-1)}]dx, \tag{21}\]
or, what comes to the same thing,
\[gdx+hdy^{(n-1)}=Hdx +\left\{\frac{\partial G}{\partial x}+\frac{\partial G}{\partial y}y'+\frac{\partial G}{\partial y'}y''+\cdots+\frac{\partial G}{\partial y^{(n-2)}}y^{(n-1)}\right\}dx\]
\[+\frac{\partial G}{\partial y^{(n-1)}}dy^{(n-1)},\]
we need only determine \(G\) as a function of the independent arguments \(x,y,\ldots y^{(n-1)}\) so that
\[\frac{\partial G}{\partial y^{(n-1)}}=h[x,y,\ldots y^{(n-1)}],\]
which can be done by a quadrature, and in addition set
\[H=g[x,y,\ldots y^{(n-1)}]-\frac{\partial G}{\partial x}-\sum_{\mathfrak{a}}^{0,n-2}\frac{\partial G}{\partial y^{(\mathfrak{a})}}y^{(\mathfrak{a}+1)}.\]
Then equation (21) holds and gives the stated transformation of the integral \(J\). Passing to the definite integral gives
\[J_{01}=G[x,y,\ldots y^{(n-1)}]\bigg|_0^1+ \int_0^1H[x,y,\ldots y^{(n-1)}]dx;\]
hence, for prescribed values of the quantities \(y,y',\ldots y^{(n-1)}\) at 0 and 1, the integrals
\[J,\quad \int H[x,y,\ldots y^{(n-1)}]dx\]
are extrema at the same time.

If we further write equation (21) in the form
\[f=H+\frac{dG}{dx}\]
and regard \(Q\) as the operator defined by equation (20), we get
\[Q(f)=Q\left(\frac{dG}{dx}\right)+Q(H).\]
The first term on the right vanishes identically. For if we set
\[\Phi=\frac{dG}{dx}=\frac{\partial G}{\partial x}+\sum_{\mathfrak{a}}^{0,n-1}\frac{\partial G}{\partial y^{(\mathfrak{a})}}y^{(\mathfrak{a}+1)},\]
\NFolio{K}{207}then for \(\mathfrak{b}=1,2,\ldots n-1\) we obviously have
\[\frac{\partial\Phi}{\partial y^{(\mathfrak{b})}}=\frac{\partial G}{\partial y^{(\mathfrak{b}-1)}}+\frac{d}{dx}\frac{\partial G}{\partial y^{(\mathfrak{b})}},\]
hence
\[\frac{d^{\mathfrak{b}}}{dx^{\mathfrak{b}}}\frac{\partial\Phi}{\partial y^{(\mathfrak{b})}}=\frac{d^{\mathfrak{b}}}{dx^{\mathfrak{b}}}\frac{\partial G}{\partial y^{(\mathfrak{b}-1)}}+\frac{d^{\mathfrak{b}+1}}{dx^{\mathfrak{b}+1}}\frac{\partial G}{\partial y^{(\mathfrak{b})}}.\]
If we successively give \(\mathfrak{b}\) the stated values and, after multiplying the resulting equations by the factor \((-1)^{\mathfrak{b}}\), add them to the identities
\[\frac{\partial\Phi}{\partial y}=\frac{d}{dx}\frac{\partial G}{\partial y}, \quad (-1)^n\frac{d^n}{dx^n}\frac{\partial\Phi}{\partial y^{(n)}}=(-1)^n\frac{d^n}{dx^n}\frac{\partial G}{\partial y^{(n-1)}},\]
all terms on the right cancel in pairs, giving
\[Q(\Phi)=Q\left(\frac{dG}{dx}\right)=0, \quad Q(f)=Q(H). \tag{22}\]
Thus, since \(H\) is free of \(y^{(n)}\), the expression \(Q(f)\) does not contain \(y^{(2n-1)}\) either if \(y^{(2n)}\) does not occur in it. In general \(y^{(2n-2)}\) will appear in the expression \(Q(H)\). If it does not, we can apply to \(H\) the same reasoning we have just applied to \(f\), and get
\[\int Hdx=G_1[x,y,\ldots y^{(n-2)}]+\int H_1[x,y,\ldots y^{(n-2)}]dx,\]
\[Q(f)=Q(H)=Q(H_1).\]
The quantity \(Q(f)\) then contains no derivative of \(y\) above the \((2n-4)^{\mathrm{th}}\) order. If it is free of this one too, we can continue in the same way. Thus the highest derivative of \(y\) occurring in \(Q(f)\) is always of even order, say \(y^{(2m)}\). We then have
\[\begin{aligned} J={}&G[x,y,\ldots y^{(n-1)}]+\sum_{\mathfrak{a}}^{1,n-m-1}G_{\mathfrak{a}}[x,y,\ldots y^{(n-\mathfrak{a}-1)}] \\ &+\int H_{n-m-1}[x,y,\ldots y^{(m)}]dx, \end{aligned} \tag{23}\]
\[Q(f)=Q(H)=\cdots=Q(H_{n-m-1}),\]
and the expressions \(G,H,G_1,H_1,\ldots G_{n-m-1},H_{n-m-1}\) can be found by means of \(n-m\) quadratures.

In the special case \(m=0\) we would have
\[Q(f)=Q(H_{n-1})=\frac{\partial H_{n-1}}{\partial y}.\]
Thus if the quantity \(Q(f)\) vanishes identically, \(H_{n-1}\) is free of \(y\), and equation (23) gives \NFolio{K}{208}\[J=G[x,y,\ldots y^{(n-1)}]+\sum_{\mathfrak{a}}^{1,n-1}G_{\mathfrak{a}}[x,y,\ldots y^{(n-\mathfrak{a}-1)}] +\int H_{n-1}(x)dx. \tag{24}\]
Hence \(f[x,y,\ldots y^{(n)}]\) is the total derivative of the right side with respect to \(x\). This proves that the identity
\[Q(f)=0 \tag{25}\]
is the condition of \Example{32}integrability. If we assume it, the function \(f\) is integrable without restriction, and its integral is given explicitly by equation (24). The problem of making the integral \(J\) an extremum for prescribed values of the quantities \(y,y',\ldots y^{(n-1)}\) at the end points obviously loses its meaning, since these values already determine \(J\).

The reasoning that led to equation (22) shows that equation (25) is also a necessary condition for the integrability of the function \(f\).

\Sect{52}

If we introduce arc length as the parameter \(t\), the equation
\[x'^2+y'^2=1\]
holds. Differentiating it \((m-1)\) times with respect to \(t\) gives
\[x'x^{(m)}+y'y^{(m)}+\cdots=0, \tag{26}\]
and the omitted terms contain only derivatives below the \(m^{\mathrm{th}}\) order. If, then, \(x'\) is nonzero, for example, the quantities \(x'',x''',\ldots x^{(m)}\) can be expressed rationally in terms of the quantities \(y',y'',\ldots y^{(m)}\), and the converse holds when \(y'\) does not vanish. Set further
\[\omega=\int_0^t(x'y''-x''y')dt=\int_0\frac{x'y''-x''y'}{x'^2+y'^2}dt\text{\Sic{K-47}}=\operatorname{arctg}\frac{y'}{x'}\bigg|_0^t;\]
then
\[\omega'=x'y''-x''y'\]
is the curvature of the curve, taken as positive or negative according as the radius of curvature lies on the same or the opposite side of the direction of increasing \(t\) as the \(+y\)-axis does of the \(+x\)-axis. Thus \(\omega\) is the angle swept out by the direction of increasing \(t\), \NFolio{K}{209}taken as positive or negative according as this direction turns in the positive or negative sense. If we set \(x'_0=\cos\alpha\), \(y'_0=\sin\alpha\), we have the equations
\[x'=\cos(\omega+\alpha),\quad y'=\sin(\omega+\alpha).\]
Further, differentiating the equation for \(\omega'\) gives
\[\omega^{(m-1)}=-y'x^{(m)}+x'y^{(m)}+\cdots, \tag{27}\]
and the omitted terms are of the same kind as in equation (26). If we determine the quantities \(x^{(m)}\), \(y^{(m)}\) from this equation and equation (27), the determinant of the coefficients is \(+1\). Thus the quantities \(\omega,\omega',\ldots\omega^{(m-1)}\) uniquely determine the quantities \(x',x'',\ldots x^{(m)}\), \(y',y'',\ldots y^{(m)}\). If the former quantities have the same values for two elements of arc starting at the same point, the elements have \(m^{\mathrm{th}}\)-order \Example{5}contact or \((m-1)^{\mathrm{th}}\)-order \Example{50}osculation. We therefore call the quantity \(\omega^{(\mathfrak{a})}\), that is, the \((\mathfrak{a}-1)^{\mathrm{th}}\) derivative of the curvature with respect to arc length, an \emph{osculation invariant} of the \(\mathfrak{a}^{\mathrm{th}}\) order. In the special case where \(x'\) does not vanish along an arc, the quantities
\[\frac{dy}{dx},\quad \frac{d^2y}{dx^2},\ldots,\]
for example, have this same property of ensuring contact up to a certain order when they agree. If they agree up to the \(m^{\mathrm{th}}\) derivative, we have osculation of the \((m-1)^{\mathrm{th}}\) order.

Let equation (26) in the case \(m=2n\) be
\[x'x^{(2n)}+y'y^{(2n)}+\cdots=0. \tag{28}\]
We put it together with the equations of the extremal
\[P=Q=0,\]
which can be written in the form
\[\begin{aligned} \frac{\partial^2F}{\partial x^{(n)}\partial x^{(n)}}x^{(2n)} +\frac{\partial^2F}{\partial x^{(n)}\partial y^{(n)}}y^{(2n)}+\cdots&=0,\\ \frac{\partial^2F}{\partial y^{(n)}\partial x^{(n)}}x^{(2n)} +\frac{\partial^2F}{\partial y^{(n)}\partial y^{(n)}}y^{(2n)}+\cdots&=0, \end{aligned} \tag{29}\]
with only terms not containing \(x^{(2n)}\) and \(y^{(2n)}\) omitted. If we take these last quantities to be determined by one of these equations and equation (28), the determinant of the coefficients is one of the expressions \NFolio{K}{210}\[\begin{vmatrix} x'&y'\\[6pt] \dfrac{\partial^2F}{\partial x^{(n)}\partial x^{(n)}}&\dfrac{\partial^2F}{\partial x^{(n)}\partial y^{(n)}} \end{vmatrix},\quad \begin{vmatrix} x'&y'\\[6pt] \dfrac{\partial^2F}{\partial y^{(n)}\partial x^{(n)}}&\dfrac{\partial^2F}{\partial y^{(n)}\partial y^{(n)}} \end{vmatrix}.\]
Now if we differentiate identity (8) (\S~48) with respect to \(x^{(n)}\) and \(y^{(n)}\), we get
\[x'\frac{\partial^2F}{\partial x^{(n)}\partial x^{(n)}} +y'\frac{\partial^2F}{\partial x^{(n)}\partial y^{(n)}}=0,\]
\[x'\frac{\partial^2F}{\partial y^{(n)}\partial x^{(n)}} +y'\frac{\partial^2F}{\partial y^{(n)}\partial y^{(n)}}=0.\]
Thus, even when \(t\) is not arc length, there is a quantity \(F_1\), always finite along the curve, for which the equations
\[\frac{\partial^2F}{\partial x^{(n)}\partial x^{(n)}}=y'^2F_1, \quad \frac{\partial^2F}{\partial x^{(n)}\partial y^{(n)}}=-x'y'F_1, \quad \frac{\partial^2F}{\partial y^{(n)}\partial y^{(n)}}=x'^2F_1\]
hold. If in particular \(x=t\), then simply
\[F_1=\frac{\partial^2f}{\partial y^{(n)}\partial y^{(n)}}.\]
With these values of the second derivatives of \(F\), the two determinants above become
\[-y'(x'^2+y'^2)F_1, \quad +x'(x'^2+y'^2)F_1,\]
hence, if \(t\) denotes arc length,
\[-y'F_1, \quad +x'F_1.\]
Since at least one of the quantities \(x'\), \(y'\) is nonzero, at least one of those determinants is nonzero too, if we assume that \(F_1\) does not vanish. We then find from two of equations (28), (29) expressions for \(x^{(2n)}\), \(y^{(2n)}\) whose numerators contain the quantities
\[x,x',\ldots x^{(2n-1)},\quad y,y',\ldots y^{(2n-1)} \tag{30}\]
and are regular if \(F\) is regular for the system of arguments \(x,x',\ldots x^{(n)}\), \(y,y',\ldots y^{(n)}\) contained in (30). If \(F_1\) is nonzero for this latter system, the expressions
\[\begin{aligned} x^{(2n)}&=\Phi[x,x',\ldots x^{(2n-1)},y,y',\ldots y^{(2n-1)}],\\ y^{(2n)}&=\Psi[x,x',\ldots x^{(2n-1)},y,y',\ldots y^{(2n-1)}] \end{aligned} \tag{31}\]
found for \(x^{(2n)}\), \(y^{(2n)}\) are also regular at the point (30) under consideration. If we add the equations
\[\frac{dx^{(\mathfrak{a})}}{dt}=x^{(\mathfrak{a}+1)},\quad \frac{dy^{(\mathfrak{a})}}{dt}=y^{(\mathfrak{a}+1)}\quad (\mathfrak{a}=0,1,\ldots 2n-2), \tag{32}\]
\NFolio{K}{211}we have in all \(4n\) first-order differential equations for the quantities (30), to which the general theorems of \S~27 can be applied.

A regular piece of an extremal \(\mathfrak C\) on which \(F_1\) does not vanish determines a solution of a special kind of the system of equations just found if we also impose the equations
\[\begin{aligned} \varphi_1&=x'^2+y'^2-1=0,\\ \varphi_{\mathfrak{a}}&=x'x^{(\mathfrak{a})}+y'y^{(\mathfrak{a})}+\cdots=0,\quad (\mathfrak{a}=2,3,\ldots 2n-1), \end{aligned} \tag{33}\]
which are linked by the formula
\[\frac{d\varphi_{\mathfrak{a}}}{dt}=\varphi_{\mathfrak{a}+1}\text{\Sic{K-95}}.\]
These relations hold throughout for any system of solutions of equations (31), (32) if, for example, we assume them at \(t=0\):
\[\varphi_{\mathfrak{a}}\bigg|^0=0,\quad \mathfrak{a}=1,2,\ldots 2n-1. \tag{34}\]
For since equation (28), or
\[\varphi_{2n}=0,\]
follows from system (31), \(\varphi_{2n-1}\) is constant. The last equation (34) therefore gives, throughout,
\[\varphi_{2n-1}=\frac{d\varphi_{2n-2}}{dt}=0,\]
so \(\varphi_{2n-2}\) is constant too. By the next-to-last of those equations, it follows that the same is true of \(\varphi_{2n-3}\), and so on. We can now, by \S~27, embed the piece of the extremal \(\mathfrak C\) under consideration in a \(4n\)-dimensional manifold of other pieces of extremals, represented by equations of the form
\[x=X[t,x_0,x'_0,\ldots y_0^{(2n-1)}]\]
\[y=Y[t,x_0,x'_0,\ldots y_0^{(2n-1)}];\]
the functions \(X\), \(Y\) are regular when the arguments form a set of values belonging to the arc \(\mathfrak C\). But on these curves \(t\) is not in general arc length. This is achieved only by subjecting the \(4n\) constants of integration
\[x_0,x'_0,\ldots x_0^{(2n-1)},\quad y_0,y'_0,\ldots y_0^{(2n-1)}\]
to the \(2n-1\) equations (34). When these, and with them equations (33), are satisfied, \(2n+1\) constants are still \NFolio{K}{212}arbitrary, for example, if \(x'_0\) does not vanish on the curve \(\mathfrak C\), either of the systems of quantities
\[x_0,y_0,y'_0,\ldots y_0^{(2n-1)};\quad x_0,y_0,\frac{dy}{dx}\bigg|^0, \ldots \frac{d^{2n-1}y}{dx^{2n-1}}\bigg|^0.\]
Thus, by holding the first \(n+1\) of these quantities fixed, we can embed the arc of the curve \(\mathfrak C\) in a family of extremals that pass through point 0 and share its first \(n-1\) osculation invariants there, while the following \(n\) invariants are still at our disposal as arbitrary constants in the neighborhood of the values they have for the curve \(\mathfrak C\). If we denote these \(n\) constants by \(a,b,\ldots k\) and their values for the curve \(\mathfrak C\) by \(\alpha,\beta,\ldots\kappa\), the curve \(\mathfrak C\) appears as a member of the family
\[x=\xi(t,a,b,\ldots k),\quad y=\eta(t,a,b,\ldots k), \tag{35}\]
and the quantities
\[\xi\bigg|^0,\frac{\partial\xi}{\partial t}\bigg|^0,\ldots \frac{\partial^{n-1}\xi}{\partial t^{n-1}}\bigg|^0, \eta\bigg|^0,\frac{\partial\eta}{\partial t}\bigg|^0,\ldots \frac{\partial^{n-1}\eta}{\partial t^{n-1}}\bigg|^0\]
are independent of \(a,b,\ldots k\), since \(t\) is the arc length measured from point 0. Thus the equations
\[\xi_a\bigg|^0=\xi'_a\bigg|^0=\cdots=\xi_a^{(n-1)}\bigg|^0= \eta_a\bigg|^0\cdots\eta_a^{(n-1)}\bigg|=0\text{\Sic{K-96}} \tag{36}\]
hold and still hold if we replace \(a\) by any of the quantities \(b,c,\ldots k\).

\Sect{53}

Let 0, 1, 2 be three successive points of the curve \(\mathfrak{C}\) in the direction of increasing \(t\), and 3 a variable point corresponding to the argument \(t\) on any curve (35), along which we form the integral \(\overline{J}_{03}\). Then obviously
\[\frac{\partial\overline{J}_{03}}{\partial t} =F(\xi,\xi',\ldots\eta^{(n)})\bigg|^3,\]
or, by \S~48 (7),
\[\frac{\partial\overline{J}_{03}}{\partial t} =\sum_{\mathfrak{a}}^{1,n}\bigl[P_{\mathfrak{a}}\xi^{(\mathfrak{a})}+Q_{\mathfrak{a}}\eta^{(\mathfrak{a})}\bigr]\bigg|^3.\]
We also get
\[\frac{\partial\overline{J}_{03}}{\partial a} =\int_0^3 dt\left(\frac{\partial F}{\partial x}\xi_a+ \frac{\partial F}{\partial x'}\xi'_a+\cdots+ \frac{\partial F}{\partial y^{(n)}}\eta_a^{(n)}\right),\]
\NFolio{K}{213}where the values (35) are to be substituted under the function signs \(P\), \(Q\), \(F\). Integrating the last equation by parts by the method of \S~48 gives
\[\frac{\partial\overline{J}_{03}}{\partial a} =\sum_{\mathfrak{a}}^{1,n}\bigl[P_{\mathfrak{a}}\xi_a^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}\eta_a^{(\mathfrak{a}-1)}\bigr]\bigg|_0^3 +\int_0^3(P\xi_a+Q\eta_a)\,dt,\]
so by the equations of the extremals and formulas (36) we have
\[\frac{\partial\overline{J}_{03}}{\partial a} =\sum_{\mathfrak{a}}^{1,n}\bigl[P_{\mathfrak{a}}\xi_a^{(\mathfrak{a}-1)}+Q_{\mathfrak{a}}\eta_a^{(\mathfrak{a}-1)}\bigr]\bigg|^3, \tag{37}\]
where of course \(a\) can be replaced by \(b,c,\ldots k\). In some cases this formula continues to hold even when not all the assumptions we have made are satisfied, for instance when the extremals are singular at point 0. But our further argument uses only this equation itself, so in the cases mentioned we need only verify it to apply the theory that follows.

If the quantities \(t,a,b,\ldots k\) are differentiable functions of a variable \(\tau\), the last equations give
\[\begin{aligned} \frac{d\overline{J}_{03}}{d\tau} &=\sum_{\mathfrak{a}}^{1,n}\Bigl\{ P_{\mathfrak{a}}\left(\xi^{(\mathfrak{a})}\frac{dt}{d\tau}+\xi_a^{(\mathfrak{a}-1)}\frac{da}{d\tau}+\cdots\right) +Q_{\mathfrak{a}}\left(\eta^{(\mathfrak{a})}\frac{dt}{d\tau}+\eta_a^{(\mathfrak{a}-1)}\frac{da}{d\tau}+\cdots\right) \Bigr\}\\ &=\sum_{\mathfrak{a}}^{1,n}\left(P_{\mathfrak{a}}\frac{dx^{(\mathfrak{a}-1)}}{d\tau} +Q_{\mathfrak{a}}\frac{dy^{(\mathfrak{a}-1)}}{d\tau}\right)\bigg|^3 . \end{aligned} \tag{38}\]

Now let points 1 and 2 be joined by a curve \(\mathfrak{L}\) that touches the curve \(\mathfrak{C}\) at those points and is further specified by the following assumptions. The first \(n-1\) osculation invariants \(\omega,\omega',\ldots\omega^{(n-2)}\) agree at points 1 and 2 with those of the curve \(\mathfrak{C}\) and are, along the curve \(\mathfrak{L}\), functions \(\varphi(\tau)\) in the sense of \S~17. For each element of the curve \(\mathfrak{L}\) there is a corresponding element of the curve \(\mathfrak{C}\) lying between 1 and 2, in which the coordinates of the initial point and the first \(n\) osculation invariants differ from those of the former element by amounts whose absolute values are less than a positive constant \(\varepsilon\). If the determinant
\[\Delta=\frac{\partial(\xi,\eta,\omega,\omega',\ldots\omega^{(n-2)})} {\partial(t,a,b,\ldots k)}\]
is then nonzero everywhere along the curve \(\mathfrak{C}\) between points 1 and 2, we say that the extremals (35) form a \NFolio{K}{214}\emph{field} for the arc 12. If we have represented the extremals through point 0 by a parameter \(s\), and if for the piece of the curve \(\mathfrak{C}\) under consideration
\[\left(\frac{dx}{ds}\right)^2+\left(\frac{dy}{ds}\right)^2>0,\]
then \(\partial t/\partial s\) is finite and nonzero. Now since
\[\Delta=\frac{\partial(\xi,\eta,\omega,\ldots)}{\partial(s,a,b,\ldots)} \frac{\partial s}{\partial t},\]
the assumption we have made means the same thing even when \(t\) does not denote arc length.

In the argument that follows, however, we keep the previous meaning of \(t\) as arc length.

If the extremals (35) form a field, we can choose the arguments \(t,a,b,\ldots k\) so that the quantities \(x,y,\omega,\omega',\ldots\omega^{(n-2)}\) take any prescribed set of values \(\mathfrak{S}\) sufficiently close to one attained on the arc 12, for example so close that the differences of corresponding quantities are less than \(\varepsilon_0\) in absolute value. As the system \(\mathfrak{S}\) passes continuously into one belonging to the curve \(\mathfrak{C}\) itself, \(a,b,\ldots k\) take the values \(\alpha,\beta,\ldots\kappa\). If, then, we take the quantity \(\varepsilon\) introduced above to be smaller than \(\varepsilon_0\) and let point 3 run along the curve \(\mathfrak{L}\), we can always construct an extremal 03 belonging to the family
\[x=\xi(t,a,b,\ldots k),\quad y=\eta(t,a,b,\ldots k)\]
that has \((n-1)^{\mathrm{th}}\)-order contact with the curve \(\mathfrak{L}\). Now let \(\tau\) be the arc of the curve \(\mathfrak{L}\) measured from point 1. By \S~52 we have the equations
\[\begin{gathered} x'=\frac{dx}{d\tau},\quad x''=\frac{d^2x}{d\tau^2},\ldots x^{(n-1)}=\frac{d^{n-1}x}{d\tau^{n-1}},\\ y'=\frac{dy}{d\tau},\quad y''=\frac{d^2y}{d\tau^2},\ldots y^{(n-1)}=\frac{d^{n-1}y}{d\tau^{n-1}}, \end{gathered} \tag{39}\]
so that for \(\mathfrak{a}=1,2,3,\ldots n-1\) we get
\[\frac{dx^{(\mathfrak{a}-1)}}{d\tau}=\frac{d^{\mathfrak{a}}x}{d\tau^{\mathfrak{a}}},\quad \frac{dy^{(\mathfrak{a}-1)}}{d\tau}=\frac{d^{\mathfrak{a}}y}{d\tau^{\mathfrak{a}}}.\]
Now since \(\Delta\) does not vanish, the quantities \(t,a,b,\ldots k\) are regular functions of \(x,y,\omega,\ldots\omega^{(n-2)}\) in the neighborhood of the sets of values belonging to the arc 12 of the curve \(\mathfrak{C}\), and hence \NFolio{K}{215}are also functions \(\varphi(\tau)\) in the sense of \S~17. We can therefore apply formula (38), which, using the last equations (39), gives
\[\begin{aligned} \frac{d\overline{J}_{03}}{d\tau} &=\sum_{\mathfrak{a}}^{1,n-1}\bigl[P_{\mathfrak{a}}x^{(\mathfrak{a})}+Q_{\mathfrak{a}}y^{(\mathfrak{a})}\bigr] +P_n\frac{dx^{(n-1)}}{d\tau} +Q_n\frac{dy^{(n-1)}}{d\tau},\\ &=\sum_{\mathfrak{a}}^{1,n-1}\bigl[P_{\mathfrak{a}}x^{(\mathfrak{a})}+Q_{\mathfrak{a}}y^{(\mathfrak{a})}\bigr] +P_n\frac{d^n x}{d\tau^n} +Q_n\frac{d^n y}{d\tau^n}. \end{aligned}\]
If, then, we set
\[F=F(x,x',\ldots y^{(n)}),\quad \overline{F}=F\left(x,\frac{dx}{d\tau},\ldots\frac{d^n y}{d\tau^n}\right),\]
\[p=x^{(n)},\quad q=y^{(n)},\quad \overline{p}=\frac{d^n x}{d\tau^n},\quad \overline{q}=\frac{d^n y}{d\tau^n}\]
and use identity (7) of \S~48, it follows that
\[\frac{d\overline{J}_{03}}{d\tau} =F+\frac{\partial F}{\partial p}(\overline{p}-p) +\frac{\partial F}{\partial q}(\overline{q}-q).\]
On the other hand, for the integral \(J_{32}\) formed along the curve \(\mathfrak{L}\) we get
\[\frac{dJ_{32}}{d\tau}=-\overline{F};\]
it follows that
\[\frac{d(\overline{J}_{03}+J_{32})}{d\tau} =F-\overline{F}+\frac{\partial F}{\partial p}(\overline{p}-p) +\frac{\partial F}{\partial q}(\overline{q}-q)=\mathscr{E}. \tag{40}\]
Now the extremal 03 becomes \(\mathfrak{C}\) when the latter has osculation of the \((n-2)^{\mathrm{th}}\) order with the curve \(\mathfrak{L}\), for example when point 3 takes up positions 1 and 2. Thus the initial and final values of the quantity \(\overline{J}_{03}+J_{32}\) are as follows:
\[\overline{J}_{03}+J_{32}\bigg|^{\tau_1} =\overline{J}_{01}+J_{12}\]
\[\overline{J}_{03}+J_{32}\bigg|^{\tau_2} =\overline{J}_{01}+\overline{J}_{12}=\overline{J}_{02}.\]
It follows that the difference
\[\overline{J}_{03}+J_{32}\bigg|_{\tau_1}^{\tau_2}=\overline{J}_{12}-J_{12}\]
has the same sign as the quantity \(\mathscr{E}\) if the latter has a fixed sign for all the curves \(\mathfrak{L}\) brought into comparison, without ever vanishing along the whole length of any such curve. The curve \(\mathfrak{C}\) then gives a maximum or \NFolio{K}{216}minimum of the integral \(J\) in comparison with all curves \(\mathfrak{L}\), according as \(\mathscr{E}\) is positive or negative. As for the sign of the quantity \(\mathscr{E}\), the assumption that \(F_1\) is nonzero already ensures that it is fixed. For since \(\overline{p}-p\) and \(\overline{q}-q\) are small quantities, we can expand
\[\begin{aligned} \overline{F}=F&+\frac{\partial F}{\partial p}(\overline{p}-p) +\frac{\partial F}{\partial q}(\overline{q}-q) +\frac12\left(\frac{\partial^2F}{\partial p^2}\right)_m(\overline{p}-p)^2\\ &+\left(\frac{\partial^2F}{\partial p\,\partial q}\right)_m (\overline{p}-p)(\overline{q}-q) +\frac12\left(\frac{\partial^2F}{\partial q^2}\right)_m(\overline{q}-q)^2, \end{aligned}\]
where the subscript \(m\) means that for \(p\) and \(q\) we are to take a certain set of values
\[p_m=p+\theta(\overline{p}-p),\quad q_m=q+\theta(\overline{q}-q)\]
in which \(\theta\) lies between \(-1\) and \(+1\). But since
\[\frac{\partial^2F}{\partial p^2}=y'^2F_1,\quad \frac{\partial^2F}{\partial p\,\partial q}=-x'y'F_1,\quad \frac{\partial^2F}{\partial q^2}=x'^2F_1,\]
equation (40) gives
\[\mathscr{E}=-\frac12(F_1)_m\{y'(\overline{p}-p)-x'(\overline{q}-q)\}^2.\]

\Sect{54}

If the second factor of the expression found for \(\mathscr{E}\) vanishes, equation
\[\omega^{(n-1)}=x'y^{(n)}-y'x^{(n)}+\cdots=x'q-y'p+\cdots\]
shows, since the omitted terms contain only derivatives of at most the \((n-1)^{\mathrm{th}}\) order, that the quantity \(\omega^{(n-1)}\) has the same value for the curve \(\mathfrak{L}\) and the extremal 03, so that the curves have \(n^{\mathrm{th}}\)-order contact. But this certainly cannot happen everywhere along the whole curve \(\mathfrak{L}\). For if, for example, \(x'\) is nonzero at the point 3 under consideration, then of the two systems of quantities
\[\frac{dy}{dx},\frac{d^2y}{dx^2},\ldots\frac{d^{\mathfrak{a}}y}{dx^{\mathfrak{a}}}; \quad \omega,\omega',\ldots\omega^{(\mathfrak{a}-1)}, \tag{41}\]
for each value of \(\mathfrak{a}\) the first can be expressed uniquely in terms of the second, and likewise the second in terms of the first, apart from the multivaluedness of the quantity
\[\omega=\operatorname{arctg}\frac{dy}{dx}\bigg|_0^3,\]
\NFolio{K}{217}and the functional determinant
\[\frac{\partial(\omega,\omega',\ldots\omega^{(n-2)})} {\partial\left(\frac{dy}{dx},\frac{d^2y}{dx^2},\ldots\frac{d^{n-1}y}{dx^{n-1}}\right)}\]
is nonzero. If we therefore set \(x=t\) in the neighborhood of the point under consideration, the determinants
\[\Delta= \frac{\partial(x,y,\omega,\omega',\ldots\omega^{(n-2)})} {\partial(x,a,b,c,\ldots k)} = \frac{\partial(y,\omega,\omega',\ldots\omega^{(n-2)})} {\partial(a,b,\ldots k)}\]
and
\[\frac{\partial\left(y,\frac{dy}{dx},\ldots\frac{d^{n-1}y}{dx^{n-1}}\right)} {\partial(a,b,\ldots k)}\]
differ only by a finite nonzero factor, and the latter is nonzero. Thus if we differentiate the expression
\[y=\eta(x,a,b,\ldots k)\]
\(n\) times with respect to \(x\), we can eliminate the constants \(a,b,\ldots k\) and get a differential equation
\[y^{(n)}=\Phi[x,y,y',\ldots y^{(n-1)}], \tag{42}\]
valid for all extremals of the field, whose right side is in any case regular in the neighborhood of the set of values of its arguments attained on the curve \(\mathfrak{C}\) at the abscissa \(x\) under consideration. Let \(\mathfrak{S}\) denote this set of values. The curve \(\mathfrak{L}\) too would have to satisfy equation (42) if it had \(n^{\mathrm{th}}\)-order contact with the extremal 03 everywhere. But for the value of \(x\) under consideration the extremals of the field give the quantities \(y,y',\ldots y^{(n-1)}\) arbitrarily prescribed values near the system \(\mathfrak{S}\), and thus represent the general solution of equation (42). Now since on the curve \(\mathfrak{L}\) too the system of quantities \(y,y',\ldots y^{(n-1)}\) is near the point \(\mathfrak{S}\), this curve must coincide, at the point under consideration, with an arc of an extremal of the field. And since the quantities \(\omega,\omega',\ldots\omega^{(n-2)}\) vary continuously on the curve \(\mathfrak{L}\), it cannot be made up of pieces of different extremals of the field; and since, at point 1 as well, it has \(n^{\mathrm{th}}\)-order contact with the curve \(\mathfrak{C}\), it cannot differ from the latter.

Thus the quantity \(\mathscr{E}\) is nonzero for every curve \(\mathfrak{L}\) distinct from \(\mathfrak{C}\) if the \NFolio{K}{218}quantity \(F_1\) is nonzero along the curve \(\mathfrak{C}\). An arc of an extremal free of singularities thus gives an extremum in comparison with the curves \(\mathfrak{L}\) if, first, a field exists and, second, the quantity \(F_1\) does not vanish. Under these assumptions this corresponds to the weak extremum of \S~17; we would arrive at the analogue of the strong extremum if we required neighboring values on the curves \(\mathfrak{L}\) and \(\mathfrak{C}\) only for the quantities \(\omega,\omega',\ldots\omega^{(n-2)}\).

The following argument shows that a field can always be built around an extremal, at least piece by piece. If, for example, \(x'_0\) is nonzero, then by the relation between the systems of quantities (41) we can take, for \(a,b,\ldots k\), the quantities formed with \(x=t\):
\[y_0^{(n)}=\frac{d^ny}{dx^n}\bigg|^0,\quad y_0^{(n+1)}=\frac{d^{n+1}y}{dx^{n+1}}\bigg|^0,\ldots y_0^{(2n-1)}=\frac{d^{2n-1}y}{dx^{2n-1}}\bigg|^0.\]
The quantity \(\Delta\) is then nonzero near 0 if the same is true of the determinant
\[\frac{\partial(y,y',\ldots y^{(n-1)})} {\partial(y_0^{(n)},y_0^{(n+1)},\ldots y_0^{(2n-1)})}.\]
The Taylor expansions
\[y=\sum_{\mathfrak{a}}^{0,\infty}y_0^{(\mathfrak{a})}\frac{(x-x_0)^{\mathfrak{a}}}{\mathfrak{a}!},\quad y^{(\mathfrak{b})}=\sum_{\mathfrak{a}}^{0,\infty}y_0^{(\mathfrak{b}+\mathfrak{a})}\frac{(x-x_0)^{\mathfrak{a}}}{\mathfrak{a}!}\]
show that this determinant does not vanish identically: they show that the lowest power of the argument \(x-x_0\) in it has the following coefficient:
\[\left| \begin{array}{cccc} \dfrac1{n!}&\dfrac1{(n+1)!}&\cdots&\dfrac1{(2n-1)!}\\[6pt] \dfrac1{(n-1)!}&\dfrac1{n!}&\cdots&\dfrac1{(2n-2)!}\\[6pt] \vdots&\vdots&&\vdots\\[6pt] \dfrac1{1!}&\dfrac1{2!}&\cdots&\dfrac1{n!} \end{array} \right|.\]
It is easy to show that this quantity does not vanish; it follows indirectly from the fact that we can choose a polynomial of the \((2n-1)^{\mathrm{th}}\) degree so that it and its derivatives up to the \((n-1)^{\mathrm{th}}\) order take given values at two points.

This shows that a sufficiently small piece of an extremal on which \(F_1\) is nonzero always gives an extremum of the kind defined.

\NFolio{K}{219}\textbf{Example. Problem XII (\S~50).} If \(t\) is arc length, \(F\) is the radius of curvature, and the expressions previously derived for \(P_2\), \(Q_2\) give
\[p\frac{\partial F}{\partial p}+q\frac{\partial F}{\partial q} =x''\frac{\partial F}{\partial x''}+y''\frac{\partial F}{\partial y''}=-F.\]
If we set further
\[\overline{F}=\frac{(x'^2+y'^2)^2}{x'\overline{q}-y'\overline{p}},\]
it follows that
\[\overline{p}\frac{\partial F}{\partial p} +\overline{q}\frac{\partial F}{\partial q} =-\frac{F^2}{\overline{F}},\]
and hence
\[\mathscr{E}=-\frac{F^2}{\overline{F}}+F-\overline{F}+F =-\frac{(F-\overline{F})^2}{\overline{F}}.\]
Now the integral \(J\) represents the area under investigation, taken as positive, only if the radius of curvature \(F\) remains positive and finite. In that case the same is true of \(\overline{F}\), since \(\overline{F}-F\) is a small quantity; \(\mathscr{E}\) is therefore negative. We also have the equation
\[\frac{\partial^2F}{\partial p^2} =\frac{2y'^2}{(x'y''-x''y')^3} =2y'^2F^3,\quad F_1=2F^3,\]
so \(F_1\) is positive between two successive cusps of the cycloid.

We get a doubly infinite family of extremals through a point as follows. In the coordinate system \(\overline{x},\overline{y}\), the equations
\[\overline{x}=a(t-\sin t),\quad \overline{y}=a(1-\cos t) \tag{43}\]
represent a cycloid generated by rolling a circle on the \(\overline{x}\)-axis, with a cusp at the origin 0. Now set
\[x=\overline{x}\cos b-\overline{y}\sin b,\quad y=\overline{x}\sin b+\overline{y}\cos b. \tag{44}\]
Then the point \((x,y)\) describes a cycloid whose base is an arbitrary straight line through the origin 0, and we get
\[x=a\{\sin(b-t)+t\cos b-\sin b\},\]
\[y=a\{-\cos(b-t)+t\sin b+\cos b\},\]
\[\frac{dx}{dy}= \frac{\cos b\,\dfrac{d\overline{x}}{dt}-\sin b\,\dfrac{d\overline{y}}{dt}} {\sin b\,\dfrac{d\overline{x}}{dt}+\cos b\,\dfrac{dy}{dt}\text{\Sic{K-48}}} =\tg\left(\frac{t}{2}-b\right),\]
\NFolio{K}{220}\[\omega=-\frac{t}{2}\text{\Sic{K-97}}.\]
These expressions for \(x,y,\omega\) lead to the following equation for \(\Delta\):
\[-\Delta= \frac{\partial\left(x,y,\dfrac{t}{2}\right)}{\partial(t,a,b)}\text{\Sic{K-98}}\]
\[\left| \begin{array}{ccc} -a\cos(b-t)+a\cos b & -a\sin(b-t)+a\sin b & \frac12\\ \sin(b-t)+t\cos b-\sin b & -\cos(b-t)+t\sin b+\cos b & 0\\ a\cos(b-t)-at\sin b-a\cos b & a\sin(b-t)+at\cos b-a\sin b & -1 \end{array} \right|\]
\[= \left| \begin{array}{cc} \sin(b-t)+t\cos b-\sin b & -\cos(b-t)+t\sin b+\cos b\\ -\cos(b-t)+\cos b-t\sin b & -\sin(b-t)+\sin b+t\cos b \end{array} \right|\text{\Sic{K-99}}.\]
We need examine this determinant only for one particular extremal. If we set \(b=0\), for example, we get
\[-\Delta=t^2-2(1-\cos t)=4\left\{\left(\frac{t}{2}\right)^2-\sin^2\frac{t}{2}\right\},\]
hence a positive quantity as soon as \(t\) is nonzero. But note that the values \(t=0\), \(t=2\pi\) correspond to singular points of the extremal. To conclude that an extremum occurs we must therefore, first, verify formula (37), as remarked after it, which is very easy with the help of formulas (43), (44), and, second, restrict ourselves to arcs that do not reach the point \(t=2\pi\). For an arc of a cycloid between two successive cusps, the calculations, on the basis of the general theory, then show that it really gives a minimum of the area \(J\) in comparison with all curves that have the same end points and end tangents and differ sufficiently little from the cycloidal arc in their tangents and radii of curvature.

\Sect{55}

We have a generalized isoperimetric problem when the integral \(J\) is to be made an extremum while the value of another integral of the same form,
\[K=\int G[x,x',\ldots x^{(n)},y,y',\ldots y^{(n)}]\,dt,\]
\NFolio{K}{221}is prescribed. Let \(G\) have the same properties as were assumed for \(F\) and gave rise to identity (3). In particular, form the quantities \(G_1\), \(R=R_0\), \(R_1,\ldots R_n\), \(S=S_0\), \(S_1,\ldots S_n\) from the function \(G\) in the same way as \(F_1\), \(P_0,\ldots Q_n\) were formed from \(F\), so that the identities
\[G=\sum_{\mathfrak{a}}^{1,n}\bigl[R_{\mathfrak{a}}x^{(\mathfrak{a})}+S_{\mathfrak{a}}y^{(\mathfrak{a})}\bigr],\]
\[R=R_0=\sum_{\mathfrak{a}}^{0,n}(-1)^{\mathfrak{a}}\frac{d^{\mathfrak{a}}}{dt^{\mathfrak{a}}}\frac{\partial G}{\partial x^{(\mathfrak{a})}}, \quad S=S_0=\sum_{\mathfrak{a}}^{0,n}(-1)^{\mathfrak{a}}\frac{d^{\mathfrak{a}}}{dt^{\mathfrak{a}}}\frac{\partial G}{\partial y^{(\mathfrak{a})}}\]
hold. If we require the curve to have the same continuity properties as in \S~48, the required extremum can be given only by pieces of extremals of the integral \(J+\lambda K\), where \(\lambda\) denotes a constant, that is, by curves satisfying the equations
\[P+\lambda R=0,\quad Q+\lambda S=0,\]
which for arbitrary values of \(\lambda\) depend in general on \(2n+1\) constants. The argument of \S~32 shows this with a very slight modification; \S~58 will give another proof based on more general principles.

To derive sufficient conditions for the extremum, suppose that through point 0 there passes an \((n+1)\)-parameter family of extremals represented by the equations
\[x=\xi(t,a,b,\ldots k,\lambda),\quad y=\eta(t,a,b,\ldots k,\lambda).\]
Let 1 and 2 be, as in \S~53, two points of a particular one of these extremals, which we denote by \(\mathfrak{C}\), and let \(\mathfrak{L}\) be a curve 12 that is close to the arc 12 belonging to the curve \(\mathfrak{C}\) in the same sense as in \S~53 and in addition gives the equation
\[K_{12}=\overline{K}_{12}, \tag{45}\]
with integration on the left over \(\mathfrak{L}\), on the right over \(\mathfrak{C}\). If 03 is an extremal of the family along which the integrals \(\overline{J}_{03}\), \(\overline{K}_{03}\) are formed, if further 3 is a point of the curve \(\mathfrak{L}\), and if \(a,b,\ldots k,\lambda\) are functions of the quantity \(\tau\), which has the same meaning as in \S~53, then in place of equation (38) we have \NFolio{K}{222}\[\begin{aligned} \frac{d\overline{J}_{03}}{d\tau} &=\sum_{\mathfrak{a}}^{1,n}\left[P_{\mathfrak{a}}\frac{dx^{(\mathfrak{a}-1)}}{d\tau} +Q_{\mathfrak{a}}\frac{dy^{(\mathfrak{a}-1)}}{d\tau}\right]\bigg|^3\\ &\quad+\int_0^3dt\left(P\frac{dx}{d\tau}+Q\frac{dy}{d\tau}\right), \end{aligned} \tag{46}\]
and similarly
\[\begin{aligned} \frac{d\overline{K}_{03}}{d\tau} &=\sum_{\mathfrak{a}}^{1,n}\left[R_{\mathfrak{a}}\frac{dx^{(\mathfrak{a}-1)}}{d\tau} +S_{\mathfrak{a}}\frac{dy^{(\mathfrak{a}-1)}}{d\tau}\right]\bigg|^3\\ &\quad+\int_0^3dt\left(R\frac{dx}{d\tau}+S\frac{dy}{d\tau}\right). \end{aligned} \tag{47}\]

We now determine the extremal 03 by requiring not only that it have the same geometric relation to the curve \(\mathfrak{L}\) as in \S~53 but also that it give a constant value to the quantity \(\overline{K}_{03}+K_{32}\), whose last term refers to \(\mathfrak{L}\). This is possible if the functional determinant
\[\Delta^0= \frac{\partial(\xi,\eta,\omega,\omega',\ldots\omega^{(n-2)},\overline{K}_{03})} {\partial(t,a,b,\ldots k,\lambda)}\]
is nonzero along the curve \(\mathfrak{C}\), except at point 0. For then, by changing the arguments \(t,a,\ldots k,\lambda\), we can increase the quantities \(\xi,\eta,\omega,\ldots\omega^{(n-2)},\overline{K}_{04}\) corresponding to any point 4 of the curve \(\mathfrak{C}\) between 1 and 2 by arbitrarily prescribed amounts, as long as these do not exceed certain bounds. For example, if point 3 on the curve \(\mathfrak{L}\) is near point 4, we can let the quantities \(\xi,\ldots\omega^{(n-2)}\) pass into the corresponding quantities for point 3 on the curve \(\mathfrak{L}\), and \(\overline{K}_{04}\) into the neighboring value \(\overline{K}_{03}=\overline{K}_{01}+K_{13}\), in which the first term refers to \(\mathfrak{C}\) and the second to \(\mathfrak{L}\). Then, by equation (45), \(\mathfrak{C}\) is the initial and final position of the extremal 03, and we get
\[\frac{d(\overline{K}_{03}+K_{32})}{d\tau} =\frac{d\overline{K}_{03}}{d\tau} -G\left(x,\frac{dx}{d\tau},\ldots\frac{d^ny}{d\tau^n}\right)\bigg|^3=0. \tag{48}\]

Multiplying this expression by \(\lambda\) and adding it to the analogous expression formed with \(J\), we get, by equations (46), (47) and with the notation of \S~53, \NFolio{K}{223}\[\begin{aligned} \frac{d(\overline{J}_{03}+J_{32})}{d\tau} &=F+\lambda G +\frac{\partial(F+\lambda G)}{\partial p}(\overline{p}-p) +\frac{\partial(F+\lambda G)}{\partial q}(\overline{q}-q)\\ &\quad-\overline{F}-\lambda\overline{G} =\mathscr{E}^0. \end{aligned}\]
The right side of this equation is the expression \(\mathscr{E}\) defined above, formed for the function \(F+\lambda G\) in place of \(F\). If it has a fixed sign, the same is true of the difference \(J_{12}-\overline{J}_{12}\). If further \(F_1+\lambda G_1\) is nonzero along the curve \(\mathfrak{C}\), then by \S~54, \(\mathscr{E}^0\) vanishes along the entire curve \(\mathfrak{L}\) only if the following equations hold in addition to equations (39):
\[\frac{d^nx}{d\tau^n}=x^{(n)},\quad \frac{d^ny}{d\tau^n}=y^{(n)}.\]
We then have, for \(\mathfrak{a}=1,2,\ldots n-1\),
\[\omega_t^{(\mathfrak{a}-1)}\frac{dt}{d\tau} +\omega_a^{(\mathfrak{a}-1)}\frac{da}{d\tau} +\cdots+\omega_\lambda^{(\mathfrak{a}-1)}\frac{d\lambda}{d\tau} =\omega_t^{(\mathfrak{a}-1)},\]
along with two further equations obtained by replacing \(\omega^{(\mathfrak{a}-1)}\) in the last equation by \(\xi\) and \(\eta\). Further, by (48),
\[\frac{d\overline{K}_{03}}{d\tau} =-\frac{dK_{32}}{d\tau} =G(x,x',\ldots x^{(n)},y,\ldots y^{(n)}) =\frac{\partial\overline{K}_{03}}{\partial t}.\]
If we write this equation in the form
\[\frac{\partial\overline{K}_{03}}{\partial t}\frac{dt}{d\tau} +\frac{\partial\overline{K}_{03}}{\partial a}\frac{da}{d\tau} +\cdots =\frac{\partial\overline{K}_{03}}{\partial t},\]
it gives, together with the \(n+1\) preceding equations, \(n+2\) homogeneous linear equations in the quantities
\[\frac{dt}{d\tau}-1,\quad \frac{da}{d\tau},\frac{db}{d\tau},\ldots\frac{d\lambda}{d\tau},\]
whose determinant is \(\Delta^0\) and so is nonzero. These quantities therefore vanish, that is, \(\mathfrak{C}\) and \(\mathfrak{L}\) coincide if \(\mathscr{E}^0\) vanishes everywhere.

Thus sufficient conditions for the arc 12 to give the required extremum are that \(\Delta^0\) be nonzero and \(\mathscr{E}^0\) have a fixed sign. Here too, the first quantity can be formed with an arbitrary parameter \(t\).

\textbf{Problem XIII.} Determine the equilibrium shape of a plane elastic spring with given end points and end tangents, when the potential energy per unit of arc length is measured by the square of the curvature.

\NFolio{K}{224}The given length of the spring is
\[K=\int\sqrt{x'^2+y'^2}\,dt,\]
and the energy, with \(\rho\) denoting the radius of curvature, is
\[J=\int\frac{\sqrt{x'^2+y'^2}}{\rho^2}\,dt;\]
here
\[\rho^2=\frac{(x'^2+y'^2)^3}{(x'y''-x''y')^2}, \quad F+\lambda G=\sqrt{x'^2+y'^2}\left(\frac1{\rho^2}+\lambda\right).\]
Since \(x\) and \(y\) do not occur in the integrands, by \S~50 we have the two first integrals
\[P_1+\lambda R_1=a,\quad Q_1+\lambda S_1=b\]
for the extremals of the integral \(J+\lambda K\). Since further
\[P_2+\lambda R_2 =\frac{\partial(F+\lambda G)}{\partial x''} =-\frac{2y'(x'y''-x''y')}{(x'^2+y'^2)^{5/2}},\]
\[Q_2+\lambda S_2 =\frac{\partial(F+\lambda G)}{\partial y''} =\frac{2x'(x'y''-x''y')}{(x'^2+y'^2)^{5/2}},\]
identity (7), or
\[F+\lambda G=(P_1+\lambda R_1)x'+(Q_1+\lambda S_1)y' +(P_2+\lambda R_2)x''+(Q_2+\lambda S_2)y'',\]
gives, using the expression for \(\rho^2\), the equation
\[\left(\frac1{\rho^2}+\lambda\right)\sqrt{x'^2+y'^2} =ax'+by'+\frac{2\sqrt{x'^2+y'^2}}{\rho^2},\]
\[\lambda-\frac{ax'+by'}{\sqrt{x'^2+y'^2}}=\frac1{\rho^2},\]
or, if \(\alpha\) and \(\omega\) have the same meaning as in \S~52 and \(ds\) is the element of arc,
\[\lambda-a\cos(\omega+\alpha)-b\sin(\omega+\alpha) =\frac1{\rho^2}=\left(\frac{d\omega}{ds}\right)^2, \tag{49}\]
\[ds=\frac{d\omega}{\sqrt{\lambda-a\cos(\omega+\alpha)-b\sin(\omega+\alpha)}}. \tag{50}\]
Now since
\[x=\int\cos(\omega+\alpha)\,ds,\quad y=\int\sin(\omega+\alpha)\,ds,\]
we get
\[x=x_0+\int_\alpha^{\omega+\alpha} \frac{\cos\omega\,d\omega}{\sqrt{\lambda-a\cos\omega-b\sin\omega}},\]
\NFolio{K}{225}\[y=y_0+\int^{\omega+\alpha} \frac{\sin\omega\,d\omega}{\sqrt{\lambda-a\cos\omega-b\sin\omega}}\text{\Sic{K-78}}.\]
These equations represent a family of extremals that leave point 0 in a fixed direction, hence, if we let \(\lambda,a,b\) vary, a family of the kind required by the general theory. The quantity \(\omega\) itself plays the part of the parameter \(t\), so we have
\[\Delta^0= \frac{\partial(x,y,\omega,\overline{K}_{03})}{\partial(\omega,a,b,\lambda)} = \frac{\partial(x,y,\overline{K}_{03})}{\partial(a,b,\lambda)},\]
and formula (50) gives
\[\overline{K}_{03}= \int_\alpha^{\omega+\alpha}\frac{d\omega}{\sqrt{\lambda-a\cos\omega-b\sin\omega}}=s.\]
The calculation of \(\Delta^0\) obviously presents no difficulty. If we set
\[\sqrt{\lambda-a\cos\omega-b\sin\omega}=\psi,\]
\[A=\int_\alpha^{\omega+\alpha}\frac{\cos^2\omega\,d\omega}{\psi^3},\quad B=\int_\alpha^{\omega+\alpha}\frac{\sin\omega\cos\omega\,d\omega}{\psi^3},\quad C=\int_\alpha^{\omega+\alpha}\frac{\sin^2\omega\,d\omega}{\psi^3},\]
\[M=\int_\alpha^{\omega+\alpha}\frac{\cos\omega\,d\omega}{\psi^3},\quad N=\int_\alpha^{\omega+\alpha}\frac{\sin\omega\,d\omega}{\psi^3},\]
then
\[-8\Delta^0= \begin{vmatrix} A&B&M\\ B&C&N\\ M&N&A+C \end{vmatrix} = \begin{vmatrix} A&B&M\\ B&C&N\\ M&N&0 \end{vmatrix} +(A+C)(AC-B^2).\]
The quantity \(\mathscr{E}^0\) is negative since
\[\frac{\partial^2(F+\lambda G)}{\partial q^2} =\frac{\partial^2(F+\lambda G)}{\partial y''\,\partial y''} =\frac{2x'^2}{(x'^2+y'^2)^{5/2}}\]
is positive. Thus there is a minimum of the potential energy and hence stable equilibrium if the equation \(\Delta^0=0\) has only the root \(t=0\) along the spring.

We get the usual equation of the elastic curve by introducing a new system of rectangular coordinates by means of the equations \NFolio{K}{226}\[c=\sqrt{a^2+b^2},\quad a=c\cos\beta,\quad b=c\sin\beta,\]
\[\overline{x}=x\cos\beta+y\sin\beta,\quad \overline{y}=-x\sin\beta+y\cos\beta.\]
It is obvious that
\[\overline{x}-\overline{x}_0= \int_\alpha^{\omega+\alpha} \frac{\cos(\omega-\beta)\,d\omega}{\sqrt{\lambda-c\cos(\omega-\beta)}},\]
\[\overline{y}-\overline{y}_0= \int_\alpha^{\omega+\alpha} \frac{\sin(\omega-\beta)\,d\omega}{\sqrt{\lambda-c\cos(\omega-\beta)}}.\]
The second integral can be worked out, and \(\overline{x}\) appears as an elliptic integral of the second kind with argument \(\overline{y}\). We can also say that the coordinate transformation reduces the general case to the special case in which \(b=0\); in the latter, the integrals \(B\) and \(N\) can be expressed in terms of elementary functions.

In passing, if we differentiate equation (49) with respect to \(s\), we get
\[\bigl[a\sin(\omega+\alpha)-b\cos(\omega+\alpha)\bigr]\frac{d\omega}{ds} =-\frac2{\rho^3}\frac{d\rho}{ds},\]
or, since \(\rho\,d\omega=ds\),
\[a\sin(\omega+\alpha)-b\cos(\omega+\alpha) =a\frac{dy}{ds}-b\frac{dx}{ds} =-\frac2{\rho^2}\frac{d\rho}{ds},\]
and thus, on integrating,
\[\frac2{\rho}=ay-bx+\mathrm{const.},\]
an equation that expresses one of the principal properties of the elastic curve.

\setcounter{footnote}{0}\PaperStart{8}{The most general problems of the calculus of variations with a single independent variable}
\NFolio{K}{227}\PartTitle{Seventh Section.}{The most general problems of the calculus of variations with a single independent variable}

\Sect{56}

The problem of the Second and Third Sections can be formulated as follows. The quantities \(z\) and \(y\) are to be determined as functions of \(x\) so that the equation
\[\frac{dz}{dx}=f\left(x,y,\frac{dy}{dx}\right)\]
holds and, if the values of the unknowns at \(x=x_0\) and \(x=x_1\) are denoted by the subscripts 0 and 1, the quantity \(z_1\) is an extremum for given values \(y_0,z_0,y_1\). Similarly, the isoperimetric problem asks us to make the quantity \(z_1\) an extremum subject to the equations
\[\frac{dz}{dx}=f\left(x,y,\frac{dy}{dx}\right),\qquad \frac{du}{dx}=g\left(x,y,\frac{dy}{dx}\right)\]
and with given values \(y_0,z_0,u_0,u_1,y_1\). The problem of the Sixth Section for \(n=2\) can be stated by prescribing the equations
\[\frac{dz}{dx}=f\left(x,y,u,\frac{du}{dx}\right),\qquad \frac{dy}{dx}=u,\]
giving the values \(y_0,y_1,u_0,u_1,z_0\), and asking again that \(z_1\) be an extremum. We get a problem related to those listed but not accessible to the methods used so far if we seek an extremum of an integral whose integrand depends on \NFolio{K}{228}the length of the required curve, for example the integral
\[\omega=\int_{x_0}^{x_1}f\left(x,y,\frac{dy}{dx},\sigma\right)\text{\Sic{K-75}},\]
where we set
\[\sigma=\int_{x_0}^{x_1}dx\sqrt{1+\left(\frac{dy}{dx}\right)^2}\text{\Sic{K-76}}.\]
Obviously the equations
\[\frac{d\omega}{dx}=f\left(x,y,\frac{dy}{dx},\sigma\right),\qquad \left(\frac{d\sigma}{dx}\right)^2=1+\left(\frac{dy}{dx}\right)^2\]
are given and the values \(y_0,y_1,\omega_0,\sigma_0\) prescribed, while \(\omega_1\) is to be made an extremum and \(\sigma_1\) is not subject to any restriction.

All these problems are special cases of the following very general one. Let \(y_0,y_1,\ldots y_{n-1}\) be unknown functions of \(x\), subject to the \(r+1\) equations
\[\psi_{\mathfrak{a}}\left(x,y_0,y_1,\ldots y_{n-1}, \frac{dy_0}{dx},\frac{dy_1}{dx},\ldots\frac{dy_{n-1}}{dx}\right)=0 \quad(\mathfrak{a}=0,1,\ldots r).\]
Let the values of the quantities \(y_0,y_1,y_2,\ldots y_{n-1}\) be given for \(x=x_0\), and those of some of them for \(x=x_1\) as well. The unknown functions are then to be determined so that the value of \(y_0\) at \(x=x_1\) is an extremum. If we represent \(x,y_0,\ldots y_{n-1}\) along the required manifold as single-valued functions of a parameter \(t\) and write \(y_n\) for \(x\), the equations above are included in the form
\[\varphi_{\mathfrak{a}}(y_0,y_1,\ldots y_n,y'_0,y'_1,\ldots y'_n)=0; \tag{1}\]
let the functions \(\varphi_{\mathfrak{a}}\) be homogeneous of degree \(q\) in the quantities \(y'\). To gain a firm footing, let us also assume that the quantities \(y\) are continuous functions of the argument \(t\), with continuous first and second derivatives. As \(t\) runs through the interval from \(t_0\) to \(t_1\), let these functions always define sets of values
\[y_0,\ldots y_n,\ y'_0,\ldots y'_n \tag{2}\]
for which all the functions \(\varphi_{\mathfrak{a}}\) are regular; let the totality of these sets of values be called \(\mathfrak{M}\). Next, setting \NFolio{K}{229}\[\varphi_{\mathfrak{a}\mathfrak{b}}=\frac{\partial\varphi_{\mathfrak{a}}}{\partial y_{\mathfrak{b}}},\qquad \overline{\varphi}_{\mathfrak{a}\mathfrak{b}}=\frac{\partial\varphi_{\mathfrak{a}}}{\partial y'_{\mathfrak{b}}},\]
\[(\mathfrak{a}=0,1,\ldots r,\quad \mathfrak{b}=0,1,\ldots n),\]
we assume that the determinant
\[\sum\!\pm\overline{\varphi}_{00}\overline{\varphi}_{11} \cdots\overline{\varphi}_{rr} =\frac{\partial(\varphi_0,\varphi_1,\ldots\varphi_r)} {\partial(y'_0,y'_1,\ldots y'_r)} \tag{3}\]
is nonzero for the specified sets of values (2), so that equations (1) can be solved for \(y'_0,y'_1,\ldots y'_r\). Finally, let the quantities \(y_1,\ldots y_r\) include those whose values are not prescribed for \(t=t_1\), say the quantities \(y_{s+1},y_{s+2},\ldots y_r\), so that the relation
\[0\leq s\leq r<n\]
holds in general and, when \(r=s\), all unknowns except \(y_0\) are given at \(t=t_1\) as well. In the isoperimetric problem mentioned above, for example, we would have
\[r=s=1,\quad n=3,\quad z=y_0,\quad u=y_1,\quad y=y_2,\quad x=y_3,\]
but in the problem of the integral \(\omega\),
\[s=0,\quad r=1,\quad n=3,\quad \omega=y_0,\quad \sigma=y_1, \quad y=y_2,\quad x=y_3.\]

From now on, each of the indices \(\mathfrak{a},\mathfrak{b},\mathfrak{c},\ldots\) is to run over a definite range of integers, namely:
\[\begin{aligned} \mathfrak{a},\mathfrak{e}&=0,1,\ldots r,\\ \mathfrak{b}&=0,1,\ldots n,\\ \mathfrak{c}&=s+1,s+2,\ldots r,\\ \mathfrak{d}&=r+1,r+2,\ldots n,\\ \mathfrak{g},\mathfrak{f}&=0,1,\ldots s. \end{aligned}\]

Now to see whether a system of functions with the stated properties gives an extremum of the value of \(y_0\) at \(t=t_1\), we replace it by the system \(y_{\mathfrak{b}}+\Delta y_{\mathfrak{b}}\), for which throughout the interval from \(t_0\) to \(t_1\) the equations
\[\varphi_{\mathfrak{a}}(y_{\mathfrak{b}}+\Delta y_{\mathfrak{b}},\ y'_{\mathfrak{b}}+\Delta y'_{\mathfrak{b}})=0 \tag{4}\]
hold, and at the limits the equations
\[\left.\Delta y_{\mathfrak{b}}\right|^{t_0}=0,\quad \left.\Delta y_{\mathfrak{d}}\right|^{t_1}=0,\quad \left.\Delta y_1\right|^{t_1}=0,\quad \left.\Delta y_2\right|^{t_1}=\cdots= \left.\Delta y_s\right|^{t_1}=0. \tag{5}\]
Equations (4) can be written
\[\sum_{\mathfrak{b}}^{0,n}\left(\varphi_{\mathfrak{a}\mathfrak{b}}\Delta y_{\mathfrak{b}}+ \overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\Delta y'_{\mathfrak{b}}\right) +[\Delta y_{\mathfrak{b}},\Delta y'_{\mathfrak{b}}]_2=0. \tag{6}\]
\NFolio{K}{230}Thus if the quantities \(\Delta y_{\mathfrak{d}}\) are given as functions of \(t\), the quantities \(\Delta y_0,\Delta y_1,\ldots\Delta y_r\) are determined by a system of \(r+1\) first-order differential equations, and are completely determined since their values for \(t=t_0\) are given. The last relations (5) show that as soon as \(s\) is nonzero, the quantities \(\Delta y_{\mathfrak{d}}\) cannot be wholly arbitrary functions of \(t\), since in general those equations cannot be expected to hold. If the functions \(y_{\mathfrak{b}}\) under consideration are to give the required extremum, then obviously \(\left.\Delta y_0\right|^{t_1}\) must have a fixed sign.

The rest of the argument rests only on equations (5), (6) and depends on their left sides being regular functions of the \(4(n+1)\) quantities \(y,y',\Delta y,\Delta y'\); it does not use the fact that \(\varphi_{\mathfrak{a}\mathfrak{b}}\) and \(\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\) are partial derivatives of a function \(\varphi_{\mathfrak{a}}\). Dropping the latter assumption greatly generalizes the problem just stated: differential equations of condition are given not only for the unknown functions but in part also for the increments those functions receive on passing to neighboring manifolds of a specified kind. This defines the manifolds in comparison with which the original \(\mathfrak{M}\) is to give an extremum of \(y_0\). Such problems with nonintegrable equations of condition occur in mechanics.

Now, since determinant (3) does not vanish for the sets of values under consideration, equations (6) give expressions for \(\Delta y'_0,\Delta y'_1,\ldots\Delta y'_r\) of the form
\[\Delta y'_{\mathfrak{a}}=[\Delta y_{\mathfrak{b}},\Delta y'_{\mathfrak{d}},y_{\mathfrak{b}}-\eta_{\mathfrak{b}},y'_{\mathfrak{b}}-\eta'_{\mathfrak{b}}]_1=R_{\mathfrak{a}}, \tag{7}\]
where \(t=\tau,\ y_{\mathfrak{b}}=\eta_{\mathfrak{b}},\ y'_{\mathfrak{b}}=\eta'_{\mathfrak{b}}\) is any point of the manifold \(\mathfrak{M}\). Suppose the series \(R_{\mathfrak{a}}\) converge for all values of \(\tau\) between \(t_0\) and \(t_1\) whenever the arguments, real or complex, do not exceed the positive constant \(\alpha\) in absolute value. Since the arguments \(y_{\mathfrak{b}}-\eta_{\mathfrak{b}},\ y'_{\mathfrak{b}}-\eta'_{\mathfrak{b}}\) are continuous functions of \(t\), we can ensure this in part by first assuming
\[|t-\tau|\leq\beta \tag{8}\]
and taking \(\beta\) to be a suitably chosen positive constant independent of \(\tau\). If we add to this inequality the requirement \NFolio{K}{231}\[|\Delta y_{\mathfrak{d}}|\leq\alpha,\qquad |\Delta y'_{\mathfrak{d}}|\leq\alpha, \tag{9}\]
the values of the series \(R_{\mathfrak{a}}\) do not exceed a certain positive constant \(\gamma\) in absolute value under the further condition
\[|\Delta y_{\mathfrak{a}}|<\alpha.\]

In particular, now set
\[\Delta y_{\mathfrak{a}}=z_{\mathfrak{a}},\qquad \Delta y_{\mathfrak{d}}=\sum_{\mathfrak{m}}^{0,m}\varepsilon_{\mathfrak{m}} u_{\mathfrak{d}\mathfrak{m}}, \tag{10}\]
where \(\varepsilon_{\mathfrak{m}}\) are real or complex constants and \(u_{\mathfrak{d}\mathfrak{m}}\) are real functions of \(t\), continuous between \(t_0\) and \(t_1\) with continuous first derivatives, vanishing at \(t=t_0\) and \(t=t_1\), and remaining, together with their first derivatives, below the fixed positive bound \(g\) in absolute value. If then \(\zeta\) is a positive constant and
\[|\varepsilon_{\mathfrak{m}}|<\zeta<\frac{\alpha}{(m+1)g},\]
inequalities (9) hold. The series \(f_{\mathfrak{a}}(z_0,z_1,\ldots z_r)\) into which the expressions \(R_{\mathfrak{a}}\) pass under substitution (10) are power series in the arguments \(z_{\mathfrak{a}},\varepsilon_{\mathfrak{m}}\) with continuous functions of \(t\) as coefficients, and converge when \(t\) belongs to the interval (8), on the assumption
\[|z_{\mathfrak{a}}|<\alpha.\]
The inequalities
\[|f_{\mathfrak{a}}(z_0,z_1,\ldots z_r)|<\gamma \tag{11}\]
then hold. We can conclude the following. Split the quantity \(\alpha\) into two positive summands so that
\[\alpha=\alpha_1+\alpha_2,\qquad 0<2\alpha_1<\alpha_2.\]
If we now assume
\[|z_{\mathfrak{a}}|<\alpha_1,\qquad |\overline{z}_{\mathfrak{a}}|<\alpha_1,\qquad |\overline{z}_{\mathfrak{a}}-z_{\mathfrak{a}}|<2\alpha_1, \tag{12}\]
where \(z_{\mathfrak{a}}\) and \(\overline{z}_{\mathfrak{a}}\) can be real or complex quantities, we can expand
\[f_{\mathfrak{a}}(\overline{z}_0,\overline{z}_1,\ldots\overline{z}_r) =f_{\mathfrak{a}}(z_0,z_1,\ldots z_r) +\sum_{\mathfrak{e}}^{0,r}(\overline{z}_{\mathfrak{a}}-z_{\mathfrak{a}})M_{\mathfrak{a}\mathfrak{e}}\text{\Sic{K-49}},\]
\[M_{\mathfrak{a}\mathfrak{e}}=[\overline{z}_0-z_0,\overline{z}_1-z_1,\ldots \overline{z}_r-z_r]_0,\]
and by a fundamental theorem of the theory of functions the inequalities \NFolio{K}{232}\[\frac{1}{\mathfrak{r}_0!\,\mathfrak{r}_1!\ldots} \left|\frac{\partial^{\mathfrak{r}_0+\mathfrak{r}_1+\cdots}f_{\mathfrak{a}}} {\partial z_0^{\mathfrak{r}_0}\partial z_1^{\mathfrak{r}_1}\ldots}\right| <\gamma\alpha_2^{-\mathfrak{r}_0-\mathfrak{r}_1-\cdots}\]
hold.

Thus the terms of the series \(M_{\mathfrak{a}\mathfrak{e}}\) are smaller in absolute value than the corresponding terms of certain convergent series in positive powers of \(\dfrac{2\alpha_1}{\alpha_2}\) with positive terms, which depend only on \(\gamma,\alpha_1,\alpha_2\), not on \(\tau\). There is therefore a quantity \(\gamma_0\) independent of \(\tau\) such that under assumption (12) we always have
\[|f_{\mathfrak{a}}(\overline{z}_0,\overline{z}_1,\ldots\overline{z}_r) -f_{\mathfrak{a}}(z_0,z_1,\ldots z_r)| <\gamma_0\sum_{\mathfrak{e}}^{0,r}|\overline{z}_{\mathfrak{e}}-z_{\mathfrak{e}}|. \tag{13}\]

Let us now fix \(\tau\) arbitrarily, split the quantity \(\alpha_1\) into two positive summands so that
\[\alpha_1=\alpha_3+\alpha_4,\qquad \alpha_3>0,\quad\alpha_4>0,\]
and find a system of solutions of equations (7), or
\[z'_{\mathfrak{a}}=f_{\mathfrak{a}}(z_0,z_1,\ldots z_r), \tag{14}\]
for which
\[\left.z_{\mathfrak{a}}\right|^{\tau}=z_{\mathfrak{a}0}=[\varepsilon]_1,\qquad |z_{\mathfrak{a}0}|<\alpha_3. \tag{15}\]
Following an idea of Picard's, we define, in general,
\[z_{\mathfrak{a},\mathfrak{n}+1}=z_{\mathfrak{a}0}+\int_{\tau}^t f_{\mathfrak{a}}(z_{0\mathfrak{n}},z_{1\mathfrak{n}},\ldots z_{r\mathfrak{n}})\,dt\]
and assume
\[|t-\tau|<\beta_0<\beta.\]
If
\[|z_{\mathfrak{a}\mathfrak{n}}|<\alpha_1, \tag{16}\]
relation (11) first gives
\[|z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}0}|<\beta_0\gamma;\]
so if we choose \(\beta_0\) small enough that
\[\beta_0\gamma<\alpha_4, \tag{17}\]
then, by the last relation (15), we get
\[|z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}0}|<\alpha_4,\qquad |z_{\mathfrak{a},\mathfrak{n}+1}|<\alpha_1,\]
and thus relation (16) holds in general. Next, equation \NFolio{K}{233}\[\begin{aligned} z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}\mathfrak{n}} &=\int_{\tau}^t dt\bigl\{f_{\mathfrak{a}}(z_{0\mathfrak{n}},z_{1\mathfrak{n}},\ldots z_{r\mathfrak{n}})\\ &-f_{\mathfrak{a}}(z_{0,\mathfrak{n}-1},z_{1,\mathfrak{n}-1},\ldots z_{r,\mathfrak{n}-1})\bigr\} \end{aligned}\]
gives, by relations (13), (16),
\[|z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}\mathfrak{n}}|<\beta_0\gamma_0 \sum_{\mathfrak{e}}^{0,r}|z_{\mathfrak{e}\mathfrak{n}}-z_{\mathfrak{e},\mathfrak{n}-1}|,\]
\[\sum_{\mathfrak{e}}^{0,r}|z_{\mathfrak{e},\mathfrak{n}+1}-z_{\mathfrak{e}\mathfrak{n}}|<(r+1)\beta_0\gamma_0 \sum_{\mathfrak{e}}^{0,r}|z_{\mathfrak{e}\mathfrak{n}}-z_{\mathfrak{e},\mathfrak{n}-1}|.\]
If we therefore further assume
\[(r+1)\beta_0\gamma_0<1,\]
which can obviously be arranged, like inequality (17), by taking \(\beta_0\) to be a positive value depending only on \(\alpha_4,\gamma,\gamma_0\) and not on \(\tau\), the terms of the series
\[z_{\mathfrak{a}0}+\sum_{\mathfrak{n}}^{0,\infty}(z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}\mathfrak{n}}) \tag{18}\]
are smaller in absolute value than the corresponding terms of a convergent geometric progression whose ratio is \((r+1)\beta_0\gamma_0\). Thus the series converges uniformly in the whole region
\[|t-\tau|<\beta_0,\qquad |\varepsilon_{\mathfrak{m}}|<\zeta,\]
in which \(\varepsilon_{\mathfrak{m}}\) can also be complex quantities.

Now since the series \(R_{\mathfrak{a}}\) contain no term free of \(\Delta y_{\mathfrak{b}}\) and \(\Delta y'_{\mathfrak{b}}\), so that we can set
\[f_{\mathfrak{a}}(z_0,z_1,\ldots z_r) =[z_0,z_1,\ldots z_r,\varepsilon_0,\varepsilon_1,\ldots\varepsilon_{\mathfrak{m}}]_1\text{\Sic{K-50}},\]
we also have
\[f_{\mathfrak{a}}(z_{00},z_{10},\ldots z_{r0})=[\varepsilon]_1,\]
and all the quantities \(z_{\mathfrak{a}\mathfrak{n}}\) have the same form, with continuous functions of \(t\) as coefficients. Hence by Weierstrass's theorem on double series, series (18) too can be put into the form of a single series \([\varepsilon]_1\). From uniform convergence with respect to the argument \(t\) it follows that by a suitable choice of the quantity \(\zeta_0\), under the assumption
\[|\varepsilon_{\mathfrak{m}}|<\zeta_0,\qquad |t-\tau|<\beta_0, \tag{19}\]
we can keep the absolute value of expression (18) below a prescribed bound, for example below \(\alpha_3\).

\NFolio{K}{234}Finally, it is clear that expressions (18) constitute a system of solutions of equations (14). For if we denote them by \(z_{\mathfrak{a}}\), we obviously have
\[\begin{aligned} z_{\mathfrak{a}}=\lim_{\mathfrak{n}=\infty}z_{\mathfrak{a}\mathfrak{n}} &=z_{\mathfrak{a}0}+\lim_{\mathfrak{n}=\infty}\int_{\tau}^t f_{\mathfrak{a}}(z_{0,\mathfrak{n}-1},z_{1,\mathfrak{n}-1},\ldots z_{r,\mathfrak{n}-1})\,dt\\ &=z_{\mathfrak{a}0}+\int_{\tau}^t f_{\mathfrak{a}}(z_0,z_1,\ldots z_r)\,dt, \end{aligned}\]
which proves the assertion. Equations (14) now show that the quantities \(z'_{\mathfrak{a}}\) can also be represented in the form \([\varepsilon]_1\) and are continuous functions of \(t,\varepsilon_0,\ldots\varepsilon_{\mathfrak{m}}\)\Sic{K-51}. The same holds for \(\partial z_{\mathfrak{a}}:\partial\varepsilon_{\mathfrak{m}}\). For if, for example, in region (19) the inequality
\[\left|\sum_{\mathfrak{n}}^{h,h+k}(z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}\mathfrak{n}})\right|<\sigma\]
holds, then in this sum the absolute value of the coefficient of \(\varepsilon_0^{\mathfrak{r}_0}\varepsilon_1^{\mathfrak{r}_1}\ldots\) is less than \(\sigma\zeta_0^{-\mathfrak{r}_0-\mathfrak{r}_1-\cdots}\); hence the sum of the corresponding coefficients in all the expressions \(z_{\mathfrak{a},\mathfrak{n}+1}-z_{\mathfrak{a}\mathfrak{n}}\) also converges uniformly as \(t\) runs from \(\tau-\beta_0\) to \(\tau+\beta_0\). Thus the derivatives
\[\frac{\partial z_{\mathfrak{a}}}{\partial t},\qquad \frac{\partial z_{\mathfrak{a}}}{\partial\varepsilon_{\mathfrak{m}}},\qquad \frac{\partial}{\partial\varepsilon_{\mathfrak{m}}} \left(\frac{\partial z_{\mathfrak{a}}}{\partial t}\right)\]
exist and are continuous, for example in the real neighborhood of the point \(t=\tau,\ \varepsilon_{\mathfrak{m}}=0\). By a theorem of Schwarz it follows that the derivative
\[\frac{\partial}{\partial t} \left(\frac{\partial z_{\mathfrak{a}}}{\partial\varepsilon_{\mathfrak{m}}}\right)\]
also exists and equals the third of those quantities. If, then, we set
\[z_{\mathfrak{a}}=\sum_{\mathfrak{m}}^{0,m}v_{\mathfrak{a}\mathfrak{m}}\varepsilon_{\mathfrak{m}}+[\varepsilon]_2,\]
the \(v_{\mathfrak{a}\mathfrak{m}}\) are continuous functions of \(t\) with continuous first derivatives.

Assumption (15) is satisfied to begin with if we set \(\tau=t_0,\ z_{\mathfrak{a}0}=0\). So a system of solutions with the stated properties certainly exists in the region
\[t_0\leq t\leq t_0+\beta_0,\qquad |\varepsilon_{\mathfrak{m}}|<\zeta_0\]
\NFolio{K}{235}and gives, at \(t=t_0+\beta_0\), values \(z_{\mathfrak{a}}\) for which
\[|z_{\mathfrak{a}}|<\alpha_3,\qquad z_{\mathfrak{a}}=[\varepsilon]_1.\]
If we therefore set \(\tau=t_0+\beta_0\), relations (15) hold, and we can continue the system of solutions, without losing its properties, up to the value \(t_0+2\beta_0\), though we may have to decrease \(\zeta_0\). Repeating this argument, since \(\beta_0\) is independent of \(\tau\), we get after a finite number of steps a value \(\zeta_0\) and a system of solutions \(z_{\mathfrak{a}}\) with the properties just stated throughout the interval from \(t_0\) to \(t_1\) on the assumption \(|\varepsilon_{\mathfrak{m}}|<\zeta_0\). We can set \(z_{\mathfrak{a}}=\Delta y_{\mathfrak{a}}\), since \(\Delta y_{\mathfrak{a}}\) vanishes at \(t=t_0\) just as \(z_{\mathfrak{a}}\) does, and the systems (7), (14) agree under assumption (10).

Now that all the quantities \(\Delta y_{\mathfrak{b}}\) have the form \([\varepsilon]_1\), if any quantity \(w\) receives an increment \(\Delta w\) when we replace \(y_{\mathfrak{b}}\) by \(y_{\mathfrak{b}}+\Delta y_{\mathfrak{b}}\), we denote by \(\delta w\) the expression left after omitting all terms of at least the second degree in the quantities \(\varepsilon\). In particular, then, for the system \(\Delta y\) considered above we have
\[\delta y_{\mathfrak{d}}=\Delta y_{\mathfrak{d}},\qquad \delta y_{\mathfrak{a}}=\sum_{\mathfrak{m}} v_{\mathfrak{a}\mathfrak{m}}\varepsilon_{\mathfrak{m}};\]
if \(\Delta w\) is a series \([\varepsilon]_1\) with continuous and differentiable functions of \(t\) as coefficients, the equation
\[\frac{d\delta w}{dt}=\delta w'\]
holds. The argument we have carried out gives us a firm basis for using the sign \(\delta\) on the quantities \(y,y'\) linked by equations (1) just as we use the sign for differentiation with respect to a parameter independent of \(t\).

\Sect{57}

With the meaning assigned to the sign \(\delta\), equations (6) give
\[\sum_{\mathfrak{b}}^{0,n}\bigl(\varphi_{\mathfrak{a}\mathfrak{b}}\delta y_{\mathfrak{b}}+\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\delta y'_{\mathfrak{b}}\bigr)=0;\]
multiplying by any factors \(\mu_{\mathfrak{a}}\) and adding gives \NFolio{K}{236}\[\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}}\sum_{\mathfrak{b}}^{0,n} \bigl(\varphi_{\mathfrak{a}\mathfrak{b}}\delta y_{\mathfrak{b}}+\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\delta y'_{\mathfrak{b}}\bigr)=0,\]
or, by the rule for operating with the sign \(\delta\),
\[0= \sum_{\mathfrak{b}}^{0,n}\delta y_{\mathfrak{b}}\sum_{\mathfrak{a}}^{0,r} \left[ \mu_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{b}}-\frac{d\bigl(\mu_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\bigr)}{dt} \right] +\frac{d}{dt}\sum_{\mathfrak{b}}^{0,n}\delta y_{\mathfrak{b}}\sum_{\mathfrak{a}}^{0,r} \mu_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}. \tag{20}\]
If we now choose the \Example{47}multipliers so that
\[\sum_{\mathfrak{a}}^{0,r} \left[ \mu_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{e}}-\frac{d\bigl(\mu_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{e}}\bigr)}{dt} \right]=0, \qquad(\mathfrak{e}=0,1,\ldots, r), \tag{21}\]
we have set up \(r+1\) homogeneous linear differential equations in which the determinant of the coefficients of the quantities \(\mu'_{\mathfrak{a}}\) has the value
\[\sum\mathord{\pm}\overline{\varphi}_{00}\overline{\varphi}_{11}\cdots \overline{\varphi}_{rr}\]
and so does not vanish. We can therefore choose \(r+1\) systems of solutions
\[\mu_{\mathfrak{a}0},\ \mu_{\mathfrak{a}1},\ldots\mu_{\mathfrak{a}r}, \tag{22}\]
in which the second index distinguishes the systems and the first distinguishes the members of a system, and assume that the determinant
\[D(\mu)= \left.\sum\mathord{\pm}\mu_{00}\mu_{11}\cdots\mu_{rr}\right|^{t_1}\]
is nonzero. The quantities \(\mu\) are continuous functions of \(t\) throughout the interval from \(t_0\) to \(t_1\), since equations (21) give the quantities \(\mu'_{\mathfrak{a}}\) as linear forms in the arguments \(\mu_{\mathfrak{a}}\), with coefficients finite and continuous on the specified interval. Equation (20) now gives
\[0= \sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r} \left[ \mu_{\mathfrak{a}\mathfrak{e}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right] +\frac{d}{dt}\sum_{\mathfrak{b}}^{0,n}\delta y_{\mathfrak{b}}\sum_{\mathfrak{a}}^{0,r} \mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}},\]
\[(\mathfrak{e}=0,1,\ldots r),\]
and thus, on integrating from \(t_0\) to \(t_1\),
\[\left. \sum_{\mathfrak{b}}^{0,n}\delta y_{\mathfrak{b}}\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}} \right|_{t_1}^{t_0} = \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r} \left[ \mu_{\mathfrak{a}\mathfrak{e}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right],\]
or, since the quantities \(\delta y_{\mathfrak{b}}\) vanish at \(t=t_0\), \NFolio{K}{237}\[\begin{aligned} -\left. \sum_{\mathfrak{b}}^{0,n}\delta y_{\mathfrak{b}}\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}} \right|^{t_1}&\\ = \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r}& \left[ \mu_{\mathfrak{a}\mathfrak{e}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]. \end{aligned} \tag{23}\]
To eliminate the unrestricted variations \(\delta y_{s+1},\delta y_{s+2},\ldots\delta y_r\) from the first \(s+1\) equations here, let us set
\[\left.\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{c}}\right|^{t_1}=0, \qquad \left( \begin{gathered} \mathfrak{c}=s+1,\ldots r\\ \mathfrak{g}=0,1,\ldots s \end{gathered} \right). \tag{24}\]
This requirement can always be met by a suitable choice of the quantities (22) without the determinant \(D(\mu)\) vanishing, and since the quantities \(\delta y_{\mathfrak{d}}\) vanish at \(t=t_1\), the first \(s+1\) equations (23) give
\[\left. \sum_{\mathfrak{f}}^{0,s}\delta y_{\mathfrak{f}}\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{f}} \right|^{t_1} = \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r} \left[ \frac{d\bigl(\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} -\mu_{\mathfrak{a}\mathfrak{g}}\varphi_{\mathfrak{a}\mathfrak{d}} \right]. \tag{25}\]
\[(\mathfrak{g}=0,1,\ldots s).\]

The determinant of the \((s+1)^2\) quantities
\[\left.\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{f}}\right|^{t_1} \tag{26}\]
is nonzero. For first of all this is true of the determinant of the \((r+1)^2\) quantities
\[\left.\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{e}}\overline{\varphi}_{\mathfrak{a}\mathfrak{i}}\right|^{t_1}, \qquad(\mathfrak{e},\mathfrak{i}=0,1,\ldots r), \tag{27}\]
whose value is obviously
\[\left. \sum\mathord{\pm}\mu_{00}\mu_{11}\cdots\mu_{rr} \sum\mathord{\pm}\overline{\varphi}_{00}\overline{\varphi}_{11}\cdots \overline{\varphi}_{rr} \right|^{t_1}.\]
Now by (24) those entries of the array (27) vanish in which \(\mathfrak{e}\) is one of the numbers \(0,1,\ldots s\) and \(\mathfrak{i}\) one of the numbers \(s+1,s+2,\ldots r\). Thus if the index \(\mathfrak{e}\) is constant in each row, all entries belonging to the first \(s+1\) rows and the last \(r-s\) columns vanish. The determinant is therefore the product of the two determinants formed from the entries in the first \(s+1\) rows and columns and from those in the last \(r-s\) rows and \NFolio{K}{238}columns. The former, however, is the determinant of quantities (26), so it cannot have the value zero. From equations (25) we can therefore calculate the \(s+1\) quantities \(\delta y_{\mathfrak{f}}\) in the following form:
\[\left.\delta y_{\mathfrak{f}}\right|^{t_1} = \sum_{\mathfrak{g}}^{0,s}c_{\mathfrak{f}\mathfrak{g}}\int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r} \left[ \mu_{\mathfrak{a}\mathfrak{g}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right].\]
If we set, in general,
\[\nu_{\mathfrak{a}\mathfrak{f}}=\sum_{\mathfrak{g}}^{0,s}c_{\mathfrak{f}\mathfrak{g}}\mu_{\mathfrak{a}\mathfrak{g}}, \quad(\mathfrak{a}=0,\ldots r),\]
we get
\[\left.\delta y_{\mathfrak{f}}\right|^{t_1} = \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}\delta y_{\mathfrak{d}}\sum_{\mathfrak{a}}^{0,r} \left[ \nu_{\mathfrak{a}\mathfrak{f}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]. \tag{28}\]
Here the quantities
\[\nu_{0\mathfrak{f}},\ \nu_{1\mathfrak{f}},\ldots,\nu_{r\mathfrak{f}}\]
form a system of solutions of equations (21), since this is true of each of the systems
\[\mu_{0\mathfrak{g}},\ \mu_{1\mathfrak{g}},\ldots,\mu_{r\mathfrak{g}}.\]
If further we multiply equations (24) by \(c_{\mathfrak{f}\mathfrak{g}}\) and sum over \(\mathfrak{g}\), we get
\[\left. \sum_{\mathfrak{g}}^{0,s}c_{\mathfrak{f}\mathfrak{g}}\sum_{\mathfrak{a}}^{0,r}\mu_{\mathfrak{a}\mathfrak{g}}\overline{\varphi}_{\mathfrak{a}\mathfrak{c}} \right|^{t_1}=0,\]
or
\[\left. \sum_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{c}}\sum_{\mathfrak{g}} c_{\mathfrak{f}\mathfrak{g}}\mu_{\mathfrak{a}\mathfrak{g}} \right|^{t_1} = \left.\sum_{\mathfrak{a}}\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{c}}\right|^{t_1}=0.\]
Now since \(\mathfrak{f}\) and \(\mathfrak{g}\) denote the same set of indices, equations (24) continue to hold if we replace \(\mu\) by \(\nu\). For completeness we also set
\[\nu_{\mathfrak{a}\mathfrak{c}}=\mu_{\mathfrak{a}\mathfrak{c}},\quad \nu_{\mathfrak{a}\mathfrak{d}}=\mu_{\mathfrak{a}\mathfrak{d}}\text{\Sic{K-100}}; \qquad \left( \begin{gathered} \mathfrak{c}=s+1,\ldots r\\ \mathfrak{d}=r+1,\ldots n \end{gathered} \right).\]
The \((r+1)^2\) quantities \(\nu_{\mathfrak{a}\mathfrak{e}}\) are then expressed linearly in terms of the \(\mu_{\mathfrak{a}\mathfrak{e}}\) by means of the array of coefficients
\[\begin{array}{cccccc} c_{00}&c_{01}&\cdots&c_{0s}&0&0\ \cdots\\ c_{10}&c_{11}&\cdots&c_{1s}&0&0\ \cdots\\ \vdots&\vdots&&\vdots&\vdots&\vdots\\ c_{s0}&c_{s1}&\cdots&c_{ss}&0&0\ \cdots\\ 0&0&\cdots&0&1&0\ \cdots\\ 0&0&\cdots&0&0&1\ \cdots\\ \multicolumn{6}{c}{\cdots\quad\cdots\quad\cdots\quad\cdots\quad\cdots}, \end{array}\]
\NFolio{K}{239}whose determinant has the value
\[\sum\mathord{\pm}c_{00}c_{11}\cdots c_{ss}\]
and so is nonzero because of how the quantities \(c\) were found. The determinant
\[\left.\sum\mathord{\pm}\nu_{00}\nu_{11}\cdots\nu_{rr}\right|^{t_1}\]
is therefore also nonzero, and the quantities \(\nu\) have all the properties assumed for the quantities \(\mu\).

The extremum problem before us requires that \(\left.\Delta y_0\right|^{t_1}\) have a fixed sign if all the quantities \(\Delta y\) vanish at \(t=t_0\), and all except \(\Delta y_0,\Delta y_{s+1},\Delta y_{s+2},\ldots\Delta y_r\) vanish at \(t=t_1\). With the change \(\Delta\) defined in the preceding section, the quantities \(\Delta y_{\mathfrak{d}}\) vanish of themselves at \(t=t_1\); so only the equations
\[\left.\Delta y_1\right|^{t_1} =\left.\Delta y_2\right|^{t_1} =\cdots =\left.\Delta y_s\right|^{t_1}=0 \tag{29}\]
remain, under which \(\left.\Delta y_0\right|^{t_1}\) is to have a fixed sign. Now by definition
\[\Delta y_0=\delta y_0+[\varepsilon]_2, \qquad \Delta y_{\mathfrak{b}}=\delta y_{\mathfrak{b}}+[\varepsilon]_2.\]
If we therefore regard the quantities \(u\) as fixed and the constants \(\varepsilon\) as open to choice, the theorem of \S~7 tells us that from equations
\[\left.\delta y_1\right|^{t_1} =\left.\delta y_2\right|^{t_1} =\cdots =\left.\delta y_s\right|^{t_1}=0, \tag{30}\]
taken as linear relations between the quantities \(\varepsilon\), equation
\[\left.\delta y_0\right|^{t_1}=0 \tag{31}\]
must follow. To be able to satisfy equations (29), we choose the number of quantities \(\varepsilon\), left unspecified up to now, to exceed the number of those equations, and set
\[m=s,\]
so that
\[\delta y_{\mathfrak{d}}=\sum_{\mathfrak{g}}^{0,s}\varepsilon_{\mathfrak{g}} u_{\mathfrak{d}\mathfrak{g}}.\]
If we further define \NFolio{K}{240}\[W_{\mathfrak{f}}(u_{\mathfrak{g}})= \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}u_{\mathfrak{d}\mathfrak{g}}\sum_{\mathfrak{a}}^{0,r} \left[ \nu_{\mathfrak{a}\mathfrak{f}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right],\]
formulas (28) give
\[\begin{aligned} \left.\delta y_{\mathfrak{f}}\right|^{t_1} &= \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n} \left(\sum_{\mathfrak{g}}^{0,s}\varepsilon_{\mathfrak{g}} u_{\mathfrak{d}\mathfrak{g}}\right) \sum_{\mathfrak{a}}^{0,r} \left[ \nu_{\mathfrak{a}\mathfrak{f}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]\\ &= \sum_{\mathfrak{g}}^{0,s}\varepsilon_{\mathfrak{g}} \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}u_{\mathfrak{d}\mathfrak{g}}\sum_{\mathfrak{a}}^{0,r} \left[ \nu_{\mathfrak{a}\mathfrak{f}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]\\ &= \sum_{\mathfrak{g}}^{0,s}\varepsilon_{\mathfrak{g}} W_{\mathfrak{f}}(u_{\mathfrak{g}}); \qquad(\mathfrak{f}=0,1,\ldots s), \end{aligned}\]
so that from the stated relation between equations (30), (31) it follows that
\[\left| \begin{matrix} W_0(u_0)&W_0(u_1)&\cdots&W_0(u_s)\\ W_1(u_0)&W_1(u_1)&\cdots&W_1(u_s)\\ \vdots&&&\\ W_s(u_0)&W_s(u_1)&\cdots&W_s(u_s) \end{matrix} \right|=0.\]

Now the functions \(u\) are subject to no restrictions other than being continuous, having continuous first derivatives, and vanishing at \(t=t_0\) and \(t=t_1\). Thus, with \(C\) denoting quantities independent of the functions \(u_{\mathfrak{d}0}\), we have
\[\sum_{\mathfrak{f}}^{0,s}C_{\mathfrak{f}}W_{\mathfrak{f}}(u_0)=0,\]
or by the definition of the expressions \(W\),
\[\sum_{\mathfrak{f}}^{0,s}C_{\mathfrak{f}} \int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}u_{\mathfrak{d}0}\sum_{\mathfrak{a}}^{0,r} \left[ \nu_{\mathfrak{a}\mathfrak{f}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\nu_{\mathfrak{a}\mathfrak{f}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]=0,\]
or finally, if we set
\[\sum_{\mathfrak{f}}^{0,s}C_{\mathfrak{f}}\nu_{\mathfrak{a}\mathfrak{f}}=\lambda_{\mathfrak{a}},\]
\[\int_{t_0}^{t_1}dt\sum_{\mathfrak{d}}^{r+1,n}u_{\mathfrak{d}0}\sum_{\mathfrak{a}}^{0,r} \left[ \lambda_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]=0.\]
\NFolio{K}{241}If we let all the quantities \(u_{\mathfrak{d}0}\) but one vanish identically, then by the reasoning of \S~8 we get the equations
\[\sum_{\mathfrak{a}}^{0,r} \left[ \lambda_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{d}}-\frac{d\bigl(\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{d}}\bigr)}{dt} \right]=0, \tag{32}\]
since we assume that the quantities \(y,y',y''\) are continuous functions of \(t\) along the manifold \(\mathfrak{M}\) under consideration. Next, the quantities \(\lambda_{\mathfrak{a}}\) are formed from the quantities \(\nu_{\mathfrak{a}\mathfrak{f}}\) in the same way as the latter are formed from the quantities \(\mu_{\mathfrak{a}\mathfrak{f}}\). The argument above therefore shows that the quantities \(\lambda_{\mathfrak{a}}\) are solutions of system (21) that satisfy the equations
\[\left.\sum_{\mathfrak{a}}^{0,r}\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{c}}\right|^{t_1}=0 \quad(\mathfrak{c}=s+1,s+2,\ldots r). \tag{33}\]
Adding that system to equations (32), we see that the \(r+1\) quantities \(\lambda_{\mathfrak{a}}\) satisfy the \(n+1\) equations
\[\sum_{\mathfrak{a}}^{0,r} \left[ \lambda_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{b}}-\frac{d\bigl(\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\bigr)}{dt} \right]=0 \quad(\mathfrak{b}=0,1,\ldots n). \tag{34}\]
Thus for a manifold \(\mathfrak{M}\) with the stated continuity properties, a necessary condition for the required extremum is that the last two systems of equations hold together. This condition, as is easy to see, is also satisfied automatically if the quantities \(C_{\mathfrak{f}}\) vanish identically.

If we now assume again that \(\varphi_{\mathfrak{a}\mathfrak{b}}\) and \(\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\) are partial derivatives of the function \(\varphi_{\mathfrak{a}}\) and set
\[\Omega=\sum_{\mathfrak{a}}^{0,r}\lambda_{\mathfrak{a}}\varphi_{\mathfrak{a}}, \qquad \Omega_{\mathfrak{b}}=\frac{\partial\Omega}{\partial y'_{\mathfrak{b}}},\]
then obviously
\[\Omega=0, \tag{35}\]
and the equations we found become
\[\left.\Omega_{\mathfrak{c}}\right|^{t_1}=0, \qquad \frac{\partial\Omega}{\partial y_{\mathfrak{b}}}-\frac{d\Omega_{\mathfrak{b}}}{dt}=0. \tag{36}\]

The latter equations are dependent on one another. For since the functions \(\varphi_{\mathfrak{a}}\), and with them \(\Omega\), are homogeneous of degree \(q\) in the arguments \(y'_{\mathfrak{b}}\), we have
\[\sum_{\mathfrak{b}} y'_{\mathfrak{b}}\Omega_{\mathfrak{b}}=q\Omega=0 \tag{37}\]
\NFolio{K}{242}whenever the equations \(\varphi_{\mathfrak{a}}=0\) hold, even if \(\lambda\) are quite arbitrary quantities. Differentiating the last equation with respect to \(t\) gives
\[\sum_{\mathfrak{b}}\left(y''_{\mathfrak{b}}\Omega_{\mathfrak{b}}+y'_{\mathfrak{b}}\frac{d\Omega_{\mathfrak{b}}}{dt}\right)=0.\]
On the other hand, equation (35) gives
\[\sum_{\mathfrak{b}}\left(y''_{\mathfrak{b}}\Omega_{\mathfrak{b}}+y'_{\mathfrak{b}}\frac{\partial\Omega}{\partial y_{\mathfrak{b}}}\right)=0,\]
since the quantities \(\lambda'_{\mathfrak{a}}\) are multiplied by the vanishing factors \(\varphi_{\mathfrak{a}}\). Subtracting the last equation from the one before it therefore gives
\[\sum_{\mathfrak{b}} y'_{\mathfrak{b}} \left( \frac{\partial\Omega}{\partial y_{\mathfrak{b}}}-\frac{d\Omega_{\mathfrak{b}}}{dt} \right)=0, \tag{38}\]
which makes clear the dependence of the latter equations (36) on one another.

If the quantities \(y_{\mathfrak{b}},\lambda_{\mathfrak{a}}\) are determined as functions of \(t\) so that the equations of condition \(\varphi_{\mathfrak{a}}=0\) and equations (36) are satisfied, we call the one-dimensional manifold of sets of values \(y_{\mathfrak{b}},\lambda_{\mathfrak{a}}\) corresponding to the different values of \(t\) an \emph{extremal}.

Obviously we can also state the result as follows. Multiply the equations
\[\sum_{\mathfrak{b}}^{0,n}\bigl(\varphi_{\mathfrak{a}\mathfrak{b}}\delta y_{\mathfrak{b}}+\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\delta y'_{\mathfrak{b}}\bigr)=0,\]
which are either given directly or found by varying the equations \(\varphi_{\mathfrak{a}}=0\), by factors \(\lambda_{\mathfrak{a}}\) and add. In the resulting equation, integrate with respect to \(t\) from \(t_0\) to \(t_1\) and eliminate the quantities \(\delta y'\) by integration by parts using the formula
\[\frac{d\,\delta y}{dt}=\delta y'.\]
Then set the factors multiplying the quantities \(\delta y\) under the integral sign equal to zero, and likewise the factors outside the integral sign of those quantities \(\left.\delta y_{\mathfrak{c}}\right|^{t_1}\) that are not assumed from the outset to vanish. This gives exactly equations (33) and (34); the former of course occur only if \(r\) and \(s\) differ.

\NFolio{K}{243}\Sect{58}

An important special case, the only one treated in the earlier Sections, is that in which one of the equations \(\varphi_{\mathfrak{a}}=0\) has the form
\[\varphi_0=y'_0-\psi(y_1,y_2,\ldots y'_1,\ldots y'_n)=0\]
and \(y_0\) does not occur in the others. The first of equations (34) is then simply
\[\frac{d\lambda_0}{dt}=0.\]
Thus by setting
\[\frac{\lambda_1}{\lambda_0}=l_1,\qquad \frac{\lambda_2}{\lambda_0}=l_2,\qquad\ldots\ \frac{\lambda_r}{\lambda_0}=l_r\text{\Sic{K-101}}\]
we can get the differential equations of the problem from the formula
\[\delta\int(\psi+l_1\varphi_1+l_2\varphi_2+\cdots+l_r\varphi_r)\,dt=0.\]
If \(\lambda_0=0\), we would have a manifold in the region of the quantities \(y_1,y_2,\ldots y_n\) for which the conditions for an extremum of one of the quantities
\[\left.y_1\right|^{t_1},\quad \left.y_2\right|^{t_1},\quad\ldots\ \left.y_n\right|^{t_1}\]
with given values of the others are satisfied. This case is to be treated as an exception.

\textbf{First example.} The general isoperimetric problem when higher derivatives occur in the integrand.

Let \(x=t\), for example, and suppose the integral
\[u_0=\int f_0(x,y,y',y'',y''')\,dx\]
is to be made an extremum for given values of the integrals
\[u_1=\int f_1(x,\ldots y''')\,dx,\qquad u_2=\int f_2(x,\ldots y''')\,dx.\]
Then we have the equations
\[u'_0=f_0(x,y,z,w,w'),\qquad u'_1=f_1(x,y,\ldots w'),\qquad u'_2=f_2(x,y\ldots w'),\]
\[y'-z=0,\qquad z'-w=0,\]
and at the limits the values of \(y,z,w,u_1,u_2\) are given. By the general rule we form
\[\begin{aligned} &\int dx\,[\lambda_0(\delta u'_0-\delta f_0) +\lambda_1(\delta u'_1-\delta f_1) +\lambda_2(\delta u'_2-\delta f_2)\\ &+\mu(\delta y'-\delta z)+\nu(\delta z'-\delta w)]\\ &\qquad=\lambda_0\delta u_0+\lambda_1\delta u_1+\lambda_2\delta u_2+\mu\delta y+\nu\delta z \end{aligned}\]
\NFolio{K}{244}\[-\int dx\,(\lambda'_0\delta u_0+\lambda'_1\delta u_1+\lambda'_2\delta u_2 +\lambda_0\delta f_0+\lambda_1\delta f_1+\lambda_2\delta f_2 +\mu\delta z+\nu\delta w+\mu'\delta y+\nu'\delta z);\]
now since \(u_0,u_1,u_2\) do not occur in the functions \(f\), we have first of all
\[\lambda'_0=\lambda'_1=\lambda'_2=0.\]
If we therefore set
\[g=\lambda_0f_0+\lambda_1f_1+\lambda_2f_2,\]
the integrand of the last integral is
\[\begin{aligned} \delta g+\mu\delta z+\nu\delta w+\mu'\delta y+\nu'\delta z &=\frac{\partial g}{\partial w'}\delta w' +\left(\frac{\partial g}{\partial y}+\mu'\right)\delta y +\left(\frac{\partial g}{\partial z}+\mu+\nu'\right)\delta z\\ &\quad+\left(\frac{\partial g}{\partial w}+\nu\right)\delta w. \end{aligned}\]
Integrating the first term by parts leaves under the integral sign
\[\left(\frac{\partial g}{\partial y}+\mu'\right)\delta y +\left(\frac{\partial g}{\partial z}+\mu+\nu'\right)\delta z +\left(\frac{\partial g}{\partial w}-\frac{d}{dx}\frac{\partial g}{\partial w'}+\nu\right)\delta w.\]
Now set all the expressions in parentheses equal to zero. It follows that
\[\nu=-\frac{\partial g}{\partial y''}+\frac{d}{dx}\frac{\partial g}{\partial y'''},\qquad \mu=-\frac{\partial g}{\partial y'}+\frac{d}{dx}\frac{\partial g}{\partial y''} -\frac{d^2}{dx^2}\frac{\partial g}{\partial y'''},\]
\[\mu'+\frac{\partial g}{\partial y} =\frac{\partial g}{\partial y}-\frac{d}{dx}\frac{\partial g}{\partial y'} +\frac{d^2}{dx^2}\frac{\partial g}{\partial y''} -\frac{d^3}{dx^3}\frac{\partial g}{\partial y'''}=0.\]
Thus we get the differential equation of the required curve by setting, with constant factors \(\lambda\),
\[\delta\int(\lambda_0f_0+\lambda_1f_1+\lambda_2f_2)\,dx=0;\]
the required curves are identical with the extremals of this integral in the case of the absolute extremum.

\textbf{Second example.} The principle of least action in the more general form given it by Lagrange says the following. Let the coordinates of the masses of a system be given as functions of the parameters \(y,z,\ldots\), without explicit dependence on time; let \(x\) be time, \(T\) the vis viva, and \(Y\delta y+Z\delta z+\cdots\) the work done by the forces in passing from the position \((y,z,\ldots)\) to the neighboring position \((y+\delta y,z+\delta z,\ldots)\). If we now compare the natural motion of the system in the region of the variables \(y,z,\ldots\) with a neighboring motion constructed purely mathematically, which has the same initial and final positions as the natural motion \NFolio{K}{245}and is such that in passing from one motion to the other the equation
\[\delta T=Y\delta y+Z\delta z+\cdots \tag{39}\]
holds, then the time integral of the vis viva is a minimum for the natural motion:
\[\delta\int T\,dx=0.\]
The quantity \(x\) cannot be taken as the independent variable here, since its value at the final position of the system is not prescribed; we must therefore take all the quantities \(x,y,z,\ldots\) as functions of a parameter \(t\) that has the same initial and final values \(t_0,t_1\) in all the motions compared. The number of unknowns is then two greater than the number of parameters \(y,z,\ldots\); there are two given equations, since besides relation (39) we must take into account the defining equation for the action \(u\),
\[\frac{du}{dt}=T\frac{dx}{dt};\]
hence
\[r=1,\qquad s=0.\]
According to the general rule, we multiply equation (39) by \(\lambda\), integrate it with respect to \(t\), and add the result to the equation
\[\delta\int T\,dx=\int_{t_0}^{t_1}\delta\left(T\frac{dx}{dt}\right)dt=0:\]
\[\int_{t_0}^{t_1}\{\delta T(x'+\lambda)+T\delta x' -\lambda(Y\delta y+Z\delta z+\cdots)\}\,dt=0.\]
The usual integration by parts, taking into account the equations
\[\left.\delta x\right|^{t_0}=\left.\delta y\right|^{t_0} =\left.\delta z\right|^{t_0}=\cdots =\left.\delta y\right|^{t_1}=\left.\delta z\right|^{t_1}=\cdots=0,\]
gives a result of the form
\[\left.\delta x\left\{T+(\lambda+x')\frac{\partial T}{\partial x'}\right\}\right|^{t_1} +\int_{t_0}^{t_1}dt\,\{\xi\delta x+\eta\delta y+\zeta\delta z+\cdots\}=0,\]
and we must then set down the equations
\[\xi=\eta=\zeta=\cdots=0.\]
\NFolio{K}{246}Now under our assumptions \(T\) is a quadratic form in the quantities \(\frac{dy}{dx},\frac{dz}{dx},\ldots\), with coefficients depending only on \(y,z,\ldots\), say
\[T=\Phi\left(\frac{dy}{dx},\frac{dz}{dx},\ldots\right);\]
we therefore plainly have
\[T=\frac{\Phi(y',z',\ldots)}{x'^2}, \tag{40}\]
and so
\[\frac{\partial T}{\partial x'}=-\frac{2T}{x'}.\]
Thus for the equation (33) corresponding to the quantity \(x\) we get
\[\left.T-(\lambda+x')\cdot\frac{2T}{x'}\right|^{t_1}=0,\qquad \left.2\lambda+x'\right|^{t_1}=0. \tag{41}\]
We also have the differential equation
\[\xi=-\frac{dT}{dt}-\frac{d}{dt}\left\{(\lambda+x')\frac{\partial T}{\partial x'}\right\}=0,\]
or
\[T-2(\lambda+x')\frac{T}{x'}=\mathrm{const.};\]
equation (41) therefore gives in general
\[2\lambda+x'=0. \tag{42}\]
Next, the indicated integration by parts gives
\[\eta=-\lambda Y+(\lambda+x')\frac{\partial T}{\partial y} -\frac{d}{dt}\left\{(\lambda+x')\frac{\partial T}{\partial y'}\right\};\]
now, by equation (40), if we set
\[\frac{dy}{dx}=p,\]
the equation
\[x'\frac{\partial T}{\partial y'}=\frac{\partial T}{\partial p}\]
holds, so on taking equation (42) into account we find
\[\begin{aligned} \eta&=-\lambda Y-\lambda\frac{\partial T}{\partial y} -\frac{d}{dt}\left(\frac12\frac{\partial T}{\partial p}\right)\\ &=-\lambda\left\{Y+\frac{\partial T}{\partial y} +\frac{1}{2\lambda}\frac{d}{dt}\left(\frac{\partial T}{\partial p}\right)\right\}\\ &=-\lambda\left\{Y+\frac{\partial T}{\partial y} -\frac{d}{dx}\frac{\partial T}{\partial p}\right\}. \end{aligned}\]
\NFolio{K}{247}The expressions \(\zeta,\ldots\) have analogous forms, and we arrive at Lagrange's equations
\[Y+\frac{\partial T}{\partial y}=\frac{d}{dx}\frac{\partial T}{\partial p},\ldots. \tag{43}\]

If the parameters \(y,z,\ldots\) are not entirely free but subject to equations of condition
\[Y_1\delta y+Z_1\delta z+\cdots=0,\qquad Y_2\delta y+Z_2\delta z+\cdots=0,\ldots,\]
whose left-hand sides need not be variations of finite expressions, we need only differentiate these equations to arrive at a problem of the kind considered so far. We get
\[\begin{aligned} Y_1\delta y'+Z_1\delta z'+\cdots+Y'_1\delta y+\cdots&=0,\\ Y_2\delta y'+Z_2\delta z'+\cdots+Y'_2\delta y+Z'_2\delta z+\cdots&=0,\ldots, \end{aligned}\]
and this system is equivalent to the preceding one, since the variations \(\delta y,\delta z,\ldots\) vanish for \(t=t_0\). We then need only add to the values of \(\eta,\zeta,\ldots\) found above the terms
\[\begin{aligned} \lambda_1Y'_1-\frac{d(\lambda_1Y_1)}{dt} +\lambda_2Y'_2-\frac{d(\lambda_2Y_2)}{dt}+\cdots &=-\lambda'_1Y_1-\lambda'_2Y_2-\cdots,\\ \lambda_1Z'_1-\frac{d(\lambda_1Z_1)}{dt} +\lambda_2Z'_2-\frac{d(\lambda_2Z_2)}{dt}+\cdots &=-\lambda'_1Z_1-\lambda'_2Z_2-\cdots; \end{aligned}\]
equations (43) therefore become
\[Y+\frac{\partial T}{\partial y} -\frac{\lambda'_1}{\lambda}Y_1 -\frac{\lambda'_2}{\lambda}Y_2-\cdots =\frac{d}{dx}\left(\frac{\partial T}{\partial p}\right)\text{\Sic{K-77}},\]
and so on.

As an application, consider a sphere of radius \(a\) that rolls without slipping on the \(yz\)-plane of the coordinate system and touches it at the point \((y,z)\); let \(\theta,\varphi,\psi\) be the Euler angles that determine the position, relative to the coordinate system, of three mutually perpendicular directions fixed in the sphere. If \(M\) is the mass of the sphere and \(m\) its \Example{64}moment of inertia about a diameter, then
\[\begin{aligned} 2T={}&M\left\{\left(\frac{dy}{dx}\right)^2+\left(\frac{dz}{dx}\right)^2\right\}\\ &+m\left\{\left(\frac{d\theta}{dx}\right)^2 +\sin^2\theta\left(\frac{d\varphi}{dx}\right)^2 +\left(\frac{d\psi}{dx}-\cos\theta\frac{d\varphi}{dx}\right)^2\right\}, \end{aligned}\]
\NFolio{K}{248}and in a rolling motion the following equations of condition, which are easy to see from the geometry, hold:
\[\begin{aligned} \delta y&=-a\sin\varphi\sin\theta\,\delta\psi+a\cos\varphi\,\delta\theta,\\ \delta z&= a\cos\varphi\sin\theta\,\delta\psi+a\sin\varphi\,\delta\theta. \end{aligned} \tag{44}\]
Let their multipliers be \(\lambda_1,\lambda_2\). Let the work done by the forces be
\[Y\delta y+Z\delta z+\Phi\delta\varphi+\Psi\delta\psi+\Theta\delta\theta;\]
then, if we set
\[\lambda\mu=\lambda'_1,\qquad \lambda\nu=\lambda'_2,\]
the rule above gives the equations of motion
\[M\frac{d^2y}{dx^2}=Y+\mu,\qquad M\frac{d^2z}{dx^2}=Z+\nu,\]
\[m\left(\frac{d^2\theta}{dx^2}-\sin\theta\frac{d\varphi}{dx}\frac{d\psi}{dx}\right) =-\mu a\cos\varphi-\nu a\sin\varphi+\Theta,\]
\[m\frac{d}{dx}\left(\frac{d\psi}{dx}-\cos\theta\frac{d\varphi}{dx}\right) =\mu a\sin\varphi\sin\theta-\nu a\cos\varphi\sin\theta+\Psi,\]
\[m\frac{d}{dx}\left(\frac{d\varphi}{dx}-\cos\theta\frac{d\psi}{dx}\right)=\Phi;\]
to these we must add equations (44), in which we can replace the sign \(\delta\) by \(d:dx\).

\textbf{Third example.} To find the brachistochrone (\S~12) in a resisting medium when the resistance is a given function of the speed.

Let \(y,z\) be the coordinates, \(v\) the speed, 1 the mass of the particle, and \(f(v)\) the magnitude of the resistance, so that \(-f(v)\sqrt{dy^2+dz^2}\) is its work; let \(g\) be the constant of gravity, with the \(+z\)-axis pointing vertically downward. The energy equation then gives
\[d\frac{v^2}{2}=g\,dz-f(v)\sqrt{dy^2+dz^2},\]
or, if all the quantities are functions of the parameter \(t\),
\[vv'-gz'+f(v)\sqrt{y'^2+z'^2}=0. \tag{45}\]
We now have to make the integral
\[u=\int\frac{\sqrt{dy^2+dz^2}}{v}\]
\NFolio{K}{249}a minimum. The initial values of \(u,v,y,z\) and the final values of \(y,z\) are given; if we therefore write the definition of \(u\) in the form
\[u'-\frac{\sqrt{y'^2+z'^2}}{v}=0,\]
then in the notation of \S~56 we have \(r=1,s=0\), and since \(u\) itself does not occur, we can set \(\lambda_0=1\), so that
\[\Omega=u'-\frac{\sqrt{y'^2+z'^2}}{v} +\lambda\left(vv'-gz'+f(v)\sqrt{y'^2+z'^2}\right).\]
The equations for the extremals corresponding to the unknowns \(y,z\) are
\[\frac{d}{dt}\frac{\partial\Omega}{\partial y'} =\frac{d}{dt}\frac{\partial\Omega}{\partial z'}=0,\]
and integration at once gives
\[\begin{aligned} \frac{y'}{\sqrt{y'^2+z'^2}}\left(-\frac1v+\lambda f(v)\right)&=a,\\ -\lambda g+\frac{z'}{\sqrt{y'^2+z'^2}}\left(-\frac1v+\lambda f(v)\right)&=b. \end{aligned} \tag{46}\]
It follows that
\[b=-\lambda g+\frac{az'}{y'},\qquad \lambda=\frac1g\left(\frac ap-b\right),\]
if we set
\[\frac{dy}{dz}=p.\]
We must form equation (33) for the variable \(v\), since its final value is not given; if 1 is the end point of the required curve and \(v\) does not vanish there, we get
\[\left.\frac{\partial\Omega}{\partial v'}\right|^1=0,\qquad \left.\lambda\right|^1=0,\qquad \lambda=\frac ag\left(\frac1p-\frac1{p_1}\right).\]
If we solve the first of equations (46) for \(p\) and \(\sqrt{1+p^2}\) as functions of \(v\) and substitute the resulting value of \(\sqrt{1+p^2}\) in the equation
\[v\frac{dv}{dz}=g-f(v)\sqrt{1+p^2},\]
which is equivalent to (45), we get simple expressions of the form \(\Phi(v)dv\) for \(dz\) and \(p\,dz\), or \(dy\). This reduces the problem of finding the required curve to quadratures.

\NFolio{K}{250}\textbf{Fourth example.} Let
\[w=f(u,v),\qquad u=\int F(x,y,x',y')\,dt,\qquad v=\int G(x,y,x',y')\,dt,\]
and let the problem be to find the extremum of the quantity \(w\) for given initial and final values of \(x\) and \(y\). If we write the defining equations in the form
\[\begin{gathered} w'=f_u u'+f_v v',\qquad u'-F(x,y,x',y')=0,\\ v'-G(x,y,x',y')=0, \end{gathered}\]
we get a problem of the kind under consideration; here \(r=2\), \(n=4\), \(s=0\).

\Sect{59}

To give sufficient conditions for an extremum, we restrict ourselves to the case \(r=s\), that is, we assume that the initial and final values of all the quantities \(y_{\mathfrak{b}}\) are given except for the final value of \(y_0\), which is to be made an extremum. We now adopt the following convention for the indices:
\[\begin{aligned} \mathfrak{a}&=0,1,\ldots r,\\ \mathfrak{p},\mathfrak{b}&=0,1,\ldots n,\\ \mathfrak{d}&=r+1,r+2,\ldots n,\\ \mathfrak{c}&=1,2,\ldots n, \end{aligned}\]
so that \(\mathfrak{a},\mathfrak{b},\mathfrak{d}\) retain their meaning; \(\mathfrak{e},\mathfrak{f},\ldots\) remain available.

Suppose now that in the region of the quantities \(y_{\mathfrak{b}}\) an \((n-1)\)-parameter family of extremals is defined by the equations
\[y_{\mathfrak{b}}=\theta_{\mathfrak{b}}(t,a,b,\ldots h), \qquad \lambda_{\mathfrak{a}}=\zeta_{\mathfrak{a}}(t,a,\ldots h), \tag{47}\]
whose right-hand sides contain \(n-1\) arbitrary constants \(a,b,\ldots h\). When \(t\) belongs to the interval from \(t_{00}\) to \(t_2\), let the functions \(\theta_{\mathfrak{b}}\) and \(\zeta_{\mathfrak{a}}\) be regular at \((t,a_0,b_0,\ldots h_0)\), and the functions \(\varphi_{\mathfrak{a}}\) at
\[y_{\mathfrak{b}}=\theta_{\mathfrak{b}}(t,a_0,\ldots h_0), \qquad y'_{\mathfrak{b}}=\theta'_{\mathfrak{b}}(t,a_0,\ldots h_0).\]
Differentiating the equations \(\varphi_{\mathfrak{a}}=0\) with respect to \(a\) then gives
\[\sum_{\mathfrak{a}}\lambda_{\mathfrak{a}}\sum_{\mathfrak{b}} \left( \varphi_{\mathfrak{a}\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a} +\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\frac{\partial y'_{\mathfrak{b}}}{\partial a} \right)=0,\]
\[\frac{d}{dt}\sum_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a} \sum_{\mathfrak{a}}\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}} +\sum_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a} \sum_{\mathfrak{a}}\left[ \lambda_{\mathfrak{a}}\varphi_{\mathfrak{a}\mathfrak{b}}- \frac{d\bigl(\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}\bigr)}{dt} \right]=0,\]
\NFolio{K}{251}or, by the equations for the extremals in the form (36),
\[\frac{d}{dt}\sum_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a} \sum_{\mathfrak{a}}\lambda_{\mathfrak{a}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}} =\frac{d}{dt}\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a}=0, \tag{48}\]
and the equation remains valid if \(a\) is replaced by \(b,c,\ldots h\). If the manifolds (47) have in common the set of values
\[y_{\mathfrak{b}}^0=\theta_{\mathfrak{b}}(t_{00},a_0,\ldots h_0),\]
which may correspond to different values of \(t_0\) for different values of the constants, then we have
\[y_{\mathfrak{b}}^0=\theta_{\mathfrak{b}}(t_0,a,b,\ldots h), \tag{49}\]
and thus
\[0=\theta'_{\mathfrak{b}}\frac{\partial t_0}{\partial a} +\left.\frac{\partial\theta_{\mathfrak{b}}}{\partial a}\right|^{t=t_0},\]
along with analogous equations for \(b,c,\ldots h\). Identity (37) therefore gives
\[\left.\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a}\right|^{t=t_0}=0,\]
so that by equation (48), on integrating with respect to \(t\), we have
\[\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial a} =\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}}\frac{\partial y_{\mathfrak{b}}}{\partial b}=\cdots=0. \tag{50}\]
Here we have used, though only implicitly, that at least one of equations (49) lets us express the quantity \(t_0\) as a function of \(a,b,\ldots h\) regular at \((a_0,b_0,\ldots h_0)\), and thus that not all the quantities \(\theta'_{\mathfrak{b}}(t_{00},a_0,b_0,\ldots h_0)\) vanish; we retain this assumption.

Let \(t_1\) now lie between \(t_{00}\) and \(t_2\); in the region of the quantities \(y_{\mathfrak{d}}\), let the sets of values
\[\theta_{\mathfrak{d}}(t_{00},a_0,\ldots), \qquad \theta_{\mathfrak{d}}(t_1,a_0,\ldots), \qquad \theta_{\mathfrak{d}}(t_2,a_0,\ldots)\]
be designated as points 0, 1, 2. They belong to the particular manifold
\[y_{\mathfrak{d}}=\theta_{\mathfrak{d}}(t,a_0,b_0,\ldots h_0),\]
which we denote by \(\mathfrak{C}\). Let another manifold \(\mathfrak{L}\) joining points 1 and 2 be defined by the equations
\[Y_{\mathfrak{d}}=f_{\mathfrak{d}}(\tau),\]
whose right-hand sides have the properties of the functions denoted by \(\varphi(\tau)\) in \S~17; let \(\tau\) take the values \(\tau_1\) and \(\tau_2\) at points 1 and 2, and let the quantities \(f'_{\mathfrak{d}}(\tau)\) \NFolio{K}{252}nowhere vanish all at once. Let the quantities \(Y_{\mathfrak{a}}\) along the manifold \(\mathfrak{L}\) be defined as functions \(\varphi(\tau)\) by the equations
\[\varphi_{\mathfrak{a}}(Y_{\mathfrak{b}},P_{\mathfrak{b}})=0, \qquad \left.Y_{\mathfrak{b}}\right|^{\tau_1}=\theta_{\mathfrak{b}}(t_1,a_0,b_0,\ldots h_0), \tag{51}\]
in which we set, for all indices,
\[P_{\mathfrak{b}}=\frac{dY_{\mathfrak{b}}}{d\tau};\]
for \(\mathfrak{b}=r+1,r+2,\ldots n\) the last equations of (51) are already contained in the assumptions made above. If, in addition, the \(n\) equations
\[\left.Y_{\mathfrak{c}}\right|^2=\theta_{\mathfrak{c}}(t_2,a_0,b_0,\ldots h_0)\]
hold, then \(\mathfrak{L}\) is one of the manifolds with which the piece 12 satisfying the equations
\[y_{\mathfrak{b}}=\theta_{\mathfrak{b}}(t,a_0,b_0,\ldots h_0)\]
is compared in the extremum problem; if the difference
\[\left.Y_0\right|^2-\theta_0(t_2,a_0,b_0,\ldots h_0)\]
has a fixed sign for all manifolds \(\mathfrak{L}\) that differ only slightly from \(\mathfrak{C}\), then the piece 12 gives an extremum. We call the extremum strong if we include in the comparison all manifolds \(\mathfrak{L}\) for which to each value of \(\tau\) between \(\tau_1\) and \(\tau_2\) we can assign a value of \(t\) in the interval from \(t_1\) to \(t_2\) so that the quantities
\[\left|Y_{\mathfrak{b}}-\theta_{\mathfrak{b}}(t,a_0,\ldots h_0)\right|\]
do not exceed a certain positive constant \(\varepsilon\). We call the extremum weak, on the other hand, if we impose on \(\mathfrak{L}\) the further restriction that for the corresponding values \(t,\tau\) the inequalities
\[\left| \frac{P_{\mathfrak{b}}}{P_{\mathfrak{p}}} -\frac{\theta'_{\mathfrak{b}}(t,a_0,\ldots h_0)}{\theta'_{\mathfrak{p}}(t,a_0,\ldots h_0)} \right|<\varepsilon \tag{52}\]
also hold, and the two quantities \(P_{\mathfrak{b}},\theta'_{\mathfrak{b}}(t,a_0,\ldots h_0)\) have the same sign whenever both are nonzero.

Let us now add the assumption that the functional determinant
\[\Delta= \frac{\partial(\theta_1,\theta_2,\ldots\theta_n)} {\partial(t,a,\ldots h)} =\Delta(t,a,\ldots h)\]
\NFolio{K}{253}is nonzero for \(a=a_0,b=b_0,\ldots h=h_0\) throughout the interval from \(t_1\) to \(t_2\); then, as we shall say, the extremals (47) form a \emph{field}. If \(t^0\) is any point between \(t_1\) and \(t_2\) and we set
\[\eta_{\mathfrak{b}}=\theta_{\mathfrak{b}}(t^0,a_0,b_0,\ldots h_0), \qquad \eta'_{\mathfrak{b}}=\theta'_{\mathfrak{b}}(t^0,a_0,b_0,\ldots h_0),\]
we have the equations
\[y_{\mathfrak{c}}-\eta_{\mathfrak{c}}=[t-t^0,a-a_0,\ldots h-h_0]_1,\]
and the determinant of the linear terms on the right is \(\Delta(t^0,a_0,b_0,\ldots h_0)\); we can therefore solve these equations in the form
\[\begin{gathered} t-t^0=[y_{\mathfrak{c}}-\eta_{\mathfrak{c}}]_1, \qquad a-a_0=[y_{\mathfrak{c}}-\eta_{\mathfrak{c}}]_1,\\ \ldots h-h_0=[y_{\mathfrak{c}}-\eta_{\mathfrak{c}}]_1. \end{gathered} \tag{53}\]
There is then a positive constant \(\varepsilon_0\) such that the series (53) converge for any values of \(t^0\) in the specified interval, provided that in every case
\[|y_{\mathfrak{c}}-\eta_{\mathfrak{c}}|<\varepsilon_0.\]
If, then, we give the quantity \(\varepsilon\) introduced above the value \(\varepsilon_0\), we can replace \(y_{\mathfrak{c}}\) by \(Y_{\mathfrak{c}}\) throughout equations (53) and so define \(t,a,b,\ldots h\) as functions of \(\tau\) with the same continuity properties as the functions \(f_{\mathfrak{d}}(\tau)\). For \(\tau=\tau_1\) and \(\tau=\tau_2\) the values \(a,b,\ldots\) so defined plainly become \(a_0,b_0,\ldots\). This completes the analogue of the Weierstrass construction, since each set of values \(t,a,b,\ldots\) so defined satisfies the equations
\[Y_{\mathfrak{c}}=\theta_{\mathfrak{c}}(t,a,b,\ldots h). \tag{54}\]
Thus in the region of the quantities \(y_{\mathfrak{d}}\) the quantities \(a,b,\ldots h\) define an extremal of the family (47) which contains a point 3 moving along the manifold \(\mathfrak{L}\) and gives for that point the equations
\[y_{\mathfrak{c}}=Y_{\mathfrak{c}};\]
of course \(y_0\) and \(Y_0\) will in general be different.

If we restrict ourselves to the manifolds \(\mathfrak{L}\) considered in a weak extremum, so that inequalities (52) hold for a suitable correspondence between \(\tau\) and \(t\), it follows at once from the continuity of the functions \(\theta_{\mathfrak{b}}\) that the quantities
\[\left| \frac{P_{\mathfrak{b}}}{P_{\mathfrak{p}}} -\frac{\theta'_{\mathfrak{b}}(t,a,\ldots h)}{\theta'_{\mathfrak{p}}(t,a,\ldots h)} \right|, \tag{55}\]
\NFolio{K}{254}in which \(t,a,\ldots h\) have the values defined by the Weierstrass construction, also remain below a bound that decreases to zero with \(\varepsilon\).

\Sect{60}

If, on the basis of the Weierstrass construction, we take \(t,a,b,\ldots\) as functions of \(\tau\), we plainly have
\[\frac{dy_{\mathfrak{b}}}{d\tau} =\frac{\partial\theta_{\mathfrak{b}}}{\partial a}\frac{da}{d\tau} +\cdots+ \frac{\partial\theta_{\mathfrak{b}}}{\partial h}\frac{dh}{d\tau} +\frac{\partial\theta_{\mathfrak{b}}}{\partial t}\frac{dt}{d\tau},\quad \frac{dy_{\mathfrak{c}}}{d\tau}=\frac{dY_{\mathfrak{c}}}{d\tau}=P_{\mathfrak{c}}, \tag{56}\]
and equations (50) give
\[\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}}\frac{dy_{\mathfrak{b}}}{d\tau} =\frac{dt}{d\tau}\sum_{\mathfrak{b}}\Omega_{\mathfrak{b}} y'_{\mathfrak{b}}=0. \tag{57}\]
On the other hand, if we indicate the substitution of \(Y_{\mathfrak{b}}\) for \(y_{\mathfrak{b}}\) and \(P_{\mathfrak{b}}\) for \(y'_{\mathfrak{b}}\) by an overbar, identity (37) gives
\[\sum_{\mathfrak{b}} P_{\mathfrak{b}}\overline{\Omega}_{\mathfrak{b}}=0,\]
the arguments \(\lambda_{\mathfrak{a}}\) retaining the values \(\zeta_{\mathfrak{a}}\) defined above. In view of the last equation in (56), equation (57) can therefore be written
\[\Omega_0\frac{dy_0}{d\tau}-\overline{\Omega}_0P_0 +\sum_{\mathfrak{c}} P_{\mathfrak{c}}(\Omega_{\mathfrak{c}}-\overline{\Omega}_{\mathfrak{c}})=0,\]
or
\[\Omega_0\frac{d(y_0-Y_0)}{d\tau} =\sum_{\mathfrak{b}} P_{\mathfrak{b}}(\overline{\Omega}_{\mathfrak{b}}-\Omega_{\mathfrak{b}}) =-\sum_{\mathfrak{b}} P_{\mathfrak{b}}\Omega_{\mathfrak{b}};\]
if we also set
\[\Omega^0=\Omega(y_0,Y_1,\ldots Y_n,P_0,P_1,\ldots P_n) =\Omega(y_0,y_1,\ldots y_n,P_0,\ldots),\]
\[\mathscr{E}=\Omega^0-\sum_{\mathfrak{b}} P_{\mathfrak{b}}\Omega_{\mathfrak{b}},\]
and again leave the factors \(\lambda\) at their values (47), it follows that
\[\Omega_0\frac{d(y_0-Y_0)}{d\tau}=-\Omega^0+\mathscr{E}. \tag{58}\]

The expressions \(\Omega^0\) and \(\overline{\Omega}\), the latter incidentally having the value zero by (51), differ only in their first argument, so the quantity
\[\frac{-\Omega^0}{y_0-Y_0} =-\frac{\Omega^0-\overline{\Omega}}{y_0-Y_0}=\Phi\]
\NFolio{K}{255}remains finite when \(y_0=Y_0\) and is therefore in any event an integrable function of \(\tau\) over the interval from \(\tau_1\) to \(\tau_2\). If, then, we write equation (58) in the form
\[\Omega_0\frac{d(y_0-Y_0)}{d\tau}-\Phi(y_0-Y_0)=\mathscr{E} \tag{59}\]
and assume that \(\Omega_0\) is nonzero for the sets of values \(y_{\mathfrak{b}}\) under consideration, we can set
\[\Phi=\Omega_0\Psi,\qquad y_0-Y_0=z e^{\int_{\tau_1}^{\tau}\Psi\,d\tau};\]
the integral has the properties of the function \(\varphi(\tau)\) of \S~17, and equation (59) reduces to
\[\frac{dz}{d\tau}=\frac{\mathscr{E}}{\Omega_0} e^{-\int_{\tau_1}^{\tau}\Psi\,d\tau}.\]
Now \(y_0-Y_0\), and with it \(z\), vanishes for \(\tau=\tau_1\) by (51), so it follows that
\[y_0-Y_0=e^{\int_{\tau_1}^{\tau}\Psi\,d\tau} \int_{\tau_1}^{\tau}\frac{\mathscr{E}}{\Omega_0} e^{-\int_{\tau_1}^{\tau}\Psi\,d\tau}\,d\tau.\]

This difference would be zero if \(\mathscr{E}\) vanished everywhere along the manifold \(\mathfrak{L}\). The most obvious case in which \(\mathscr{E}\) vanishes is when the equations
\[P_{\mathfrak{b}}=my'_{\mathfrak{b}}=m\theta'_{\mathfrak{b}}(t,a,\ldots h)\]
hold; we then say that \(\mathscr{E}\) vanishes ordinarily. If this happened everywhere along the manifold \(\mathfrak{L}\), equations (54) would give
\[\frac{\partial\theta_{\mathfrak{c}}}{\partial a}\frac{da}{d\tau} +\cdots+ \frac{\partial\theta_{\mathfrak{c}}}{\partial h}\frac{dh}{d\tau} +\frac{\partial\theta_{\mathfrak{c}}}{\partial t} \left(\frac{dt}{d\tau}-m\right)=0.\]
But since \(\Delta\) is nonzero, it would follow that
\[\frac{da}{d\tau}=\frac{db}{d\tau}=\cdots=\frac{dh}{d\tau}=0,\]
and so \(\mathfrak{L}\) and \(\mathfrak{C}\) would have to coincide. If they do not coincide, if \(\mathscr{E}\) cannot vanish extraordinarily, and if its sign is constant, then, since \(\Omega_0\) is nonzero, the same is true of the signs of \(\mathscr{E}\Omega_0\) and \(y_0-Y_0\), and these quantities have the same fixed sign. \NFolio{K}{256}This proves that the quantity \(y_0\) has an extremum; here too the sufficient conditions are Jacobi's condition—the existence of a field—and Weierstrass's sign condition, expressed by the quantity \(\mathscr{E}\).

To derive the analogue of Legendre's condition as well, we set
\[\begin{gathered} \sqrt{P_0^2+P_1^2+\cdots+P_n^2}=S,\qquad \sqrt{y_0'^2+y_1'^2+\cdots+y_n'^2}=s,\\ S>0,\quad s>0, \end{gathered}\]
\[P_{\mathfrak{b}}=SR_{\mathfrak{b}},\qquad y'_{\mathfrak{b}}=sz_{\mathfrak{b}},\qquad \sum_{\mathfrak{b}}R_{\mathfrak{b}}^2=\sum_{\mathfrak{b}}z_{\mathfrak{b}}^2=1; \tag{60}\]
we can then introduce the quantity
\[\overline{\tau}=\int_{\tau_1}^{\tau}S\,d\tau\]
as the independent variable along the manifold \(\mathfrak{L}\), with \(R_{\mathfrak{b}}\) taking the place of \(P_{\mathfrak{b}}\). If we carry out the preceding development with the variable \(\overline{\tau}\) and call it \(\tau\), then \(S=1\); if we further assume \(q=1\), so that the quantities \(\Omega_{\mathfrak{b}}(y,y')\) are homogeneous of degree zero in the arguments \(y'\), we get
\[\mathscr{E}=\Omega(y,R)-\sum_{\mathfrak{b}}^{0,n}R_{\mathfrak{b}}\Omega_{\mathfrak{b}}(y,z), \tag{61}\]
or, using identity (37),
\[\mathscr{E}=\Omega(y,R)-\sum_{\mathfrak{b}}^{0,n}(R_{\mathfrak{b}}-z_{\mathfrak{b}})\Omega_{\mathfrak{b}}(y,z).\]
If we are dealing specifically with a weak extremum, then, by the remarks about the quantities (55), the differences \(R_{\mathfrak{p}}-z_{\mathfrak{p}}\) are arbitrarily small once \(\varepsilon\) is taken small enough; we can therefore expand the quantity \(\Omega(y,R)\) in powers of the differences \(R-z\) and get
\[\mathscr{E}=\frac12\sum_{\mathfrak{b},\mathfrak{p}}^{0,n}(R_{\mathfrak{b}}-z_{\mathfrak{b}})(R_{\mathfrak{p}}-z_{\mathfrak{p}}) \frac{\partial^2\Omega(y,z)}{\partial z_{\mathfrak{b}}\partial z_{\mathfrak{p}}}+[R-z]_3.\]
The differences \(R-z\) are subject first to the equation
\[\sum_{\mathfrak{b}} z_{\mathfrak{b}}(R_{\mathfrak{b}}-z_{\mathfrak{b}})+[R-z]_2=0, \tag{62}\]
which follows from identities (60), \NFolio{K}{257}and then to the equations that follow from the Taylor expansion of the expression
\[\varphi_{\mathfrak{a}}(Y_0,y_1,\ldots y_n,R_0,\ldots R_n) -\varphi_{\mathfrak{a}}(y_0,y_1,\ldots y_n,z_0,\ldots z_n)=0,\]
that is, to the equations
\[\begin{aligned} 0={}&\varphi_{\mathfrak{a}0}(Y_0-y_0)+\sum_{\mathfrak{b}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}(R_{\mathfrak{b}}-z_{\mathfrak{b}})\\ &+[Y_0-y_0,R_{\mathfrak{p}}-z_{\mathfrak{p}}]_2. \end{aligned} \tag{63}\]
If we use these and equation (62) to express, say, \(y_0-Y_0\) and \(r+1\) of the quantities \(R-z\) as power series in the others, we get a power series for \(\mathscr{E}\) in those same arguments, whose quadratic terms are formed just as if there were no quadratic terms in equations (62), (63) and no cubic terms in \(\mathscr{E}\). The quantity \(\mathscr{E}\) therefore has a fixed sign if the quadratic form
\[Q=\sum_{\mathfrak{p},\mathfrak{q}}^{0,n} \frac{\partial^2\Omega}{\partial y'_{\mathfrak{p}}\partial y'_{\mathfrak{q}}}u_{\mathfrak{p}}u_{\mathfrak{q}},\]
under the \(r+2\) equations of condition
\[\sum_{\mathfrak{b}} y'_{\mathfrak{b}} u_{\mathfrak{b}}=0,\qquad \varphi_{\mathfrak{a}0}v+\sum_{\mathfrak{b}}\overline{\varphi}_{\mathfrak{a}\mathfrak{b}}u_{\mathfrak{b}}=0, \tag{64}\]
can be reduced to a definite form in \(n-r-1\) or \(n-r\) of the arguments \(u\), according as the quantities \(\varphi_{\mathfrak{a}0}\) all vanish identically or not.

Throughout this development the quantities \(y,y'\) refer to the extremal 03 given by the Weierstrass construction and to the point 3 moving along the manifold \(\mathfrak{L}\); so for \(y_{\mathfrak{b}}\) we must take the expression \(\theta_{\mathfrak{b}}(t,a,\ldots h)\). But since the quantities \(\theta\) vary continuously with their arguments, the quadratic form \(Q\) has the required properties in some neighborhood of the manifold \(\mathfrak{C}\) if it has them for the elements of \(\mathfrak{C}\) itself. That is, in the sufficient condition above for the expression \(\mathscr{E}\) to have a fixed sign, we can replace the constants \(a,b,\ldots h\) by \(a_0,b_0,\ldots h_0\) and take the quantities \(y,y'\) on the extremal \(\mathfrak{C}\) itself, the one under examination.

To simplify this condition further, we set
\[y'_{\mathfrak{e}}=p_{\mathfrak{e}} y'_n,\qquad u_{\mathfrak{e}}-p_{\mathfrak{e}}u_n=v_{\mathfrak{e}} \quad(\mathfrak{e}=0,1,\ldots n-1),\]
and note that for \(q=1\) the homogeneity of the quantities \(\Omega_{\mathfrak{b}}(y,y')\) gives the identities \NFolio{K}{258}\[\sum_{\mathfrak{b}}^{0,n}y'_{\mathfrak{b}} \frac{\partial^2\Omega}{\partial y'_{\mathfrak{b}}\partial y'_{\mathfrak{p}}}=0,\qquad \frac{\partial^2\Omega}{\partial y'_n\partial y'_{\mathfrak{p}}} +\sum_{\mathfrak{e}}^{0,n-1}p_{\mathfrak{e}} \frac{\partial^2\Omega}{\partial y'_{\mathfrak{e}}\partial y'_{\mathfrak{p}}}=0;\]
it is then easy to see that
\[Q=\sum_{\mathfrak{e},\mathfrak{f}}^{0,n-1} \frac{\partial^2\Omega}{\partial y'_{\mathfrak{e}}\partial y'_{\mathfrak{f}}}v_{\mathfrak{e}}v_{\mathfrak{f}}. \tag{65}\]
If further, to make \(q=1\), we set
\[\varphi_{\mathfrak{a}}=y'_n f_{\mathfrak{a}}(y_n,y_0,\ldots y_{n-1},p_0,\ldots p_{n-1}),\quad \frac{\partial f_{\mathfrak{a}}}{\partial p_{\mathfrak{e}}}=f_{\mathfrak{a}\mathfrak{e}},\quad vy'_n=w,\]
the last equations (64) become
\[\frac{\partial f_{\mathfrak{a}}}{\partial y_0}w +\sum_{\mathfrak{e}}^{0,n-1}f_{\mathfrak{a}\mathfrak{e}}v_{\mathfrak{e}}=0, \tag{66}\]
since plainly
\[\overline{\varphi}_{\mathfrak{a}n}=f_{\mathfrak{a}}-\sum_{\mathfrak{e}}^{0,n-1}p_{\mathfrak{e}} f_{\mathfrak{a}\mathfrak{e}},\]
and we can disregard the first equation (58)\Sic{K-52}. Now in the ordinary case of the calculus of variations \(y_0\) is defined by a quadrature; we can then assume that \(y_0\) occurs in none of the functions \(\varphi_{\mathfrak{a}}\), and that \(y'_0\) occurs only in \(\varphi_0\), in such a way that
\[f_0=-\frac{y'_0}{y'_n} +f(y_n,y_1,\ldots y_{n-1},p_1,\ldots p_{n-1});\]
writing \(x\) for \(y_n\), we have to make the integral
\[y_0=\int F(x\text{\Sic{K-54}},y_1,\ldots y_{n-1},p_1,\ldots p_{n-1})\,dx\]
an extremum under the conditions
\[f_{\mathfrak{i}}(x,y_1,\ldots y_{n-1},p_1,\ldots p_{n-1})=0 \quad(\mathfrak{i}=1,2,\ldots r).\]
The first equation (66) can be omitted, since by (65) the form \(Q\) is independent of \(v_0\); the others become
\[\sum_{\mathfrak{g}}^{1,n-1}\frac{\partial f_{\mathfrak{i}}}{\partial p_{\mathfrak{g}}}v_{\mathfrak{g}}=0, \tag{67}\]
and since \(\lambda_0\) is constant by \S~58, if we set
\[\lambda_{\mathfrak{i}}=l_{\mathfrak{i}}\lambda_0,\qquad F=f+l_1f_1+\cdots+l_rf_r,\qquad \Omega=\lambda_0(x'F-y'_0),\]
the equations for the extremals are
\[\frac{\partial F}{\partial y_{\mathfrak{g}}} -\frac{d}{dx}\frac{\partial F}{\partial p_{\mathfrak{g}}}=0.\]
Formula (59)\Sic{K-55} now gives \NFolio{K}{259}\[x'Q=\lambda_0\sum_{\mathfrak{g},\mathfrak{h}}^{1,n-1} \frac{\partial^2F}{\partial p_{\mathfrak{g}}\partial p_{\mathfrak{h}}}v_{\mathfrak{g}}v_{\mathfrak{h}};\]
so if on a certain stretch of the extremal \(\mathfrak{C}\) the quantity \(x'\) is positive and the form
\[Q^0=\sum_{\mathfrak{g},\mathfrak{h}}^{1,n-1} \frac{\partial^2F}{\partial p_{\mathfrak{g}}\partial p_{\mathfrak{h}}}v_{\mathfrak{g}}v_{\mathfrak{h}}\]
can be reduced to a definite form in \(n-1-r\) arguments under conditions (67), then \(\mathscr{E}\) has a fixed sign. Since \(\Omega_0=-\lambda_0\), the sign of \(\mathscr{E}\Omega_0\) is opposite to that of the form \(Q^0\); so the condition for a minimum or maximum is met according as this form is positive or negative. We have thus derived the criterion for a weak extremum analogous to Legendre's in the form due to Clebsch.

\Sect{61}

Relation (38), proved in \S~57, shows that one of the differential equations of the extremal always follows from the others. If, then, we make the particular choice
\[y_n=x=t,\qquad y'_n=1,\qquad y'_{\mathfrak{e}}=\frac{dy_{\mathfrak{e}}}{dx},\]
the quantities \(y_0,y_1,\ldots y_{n-1},\lambda_{\mathfrak{a}}\) are determined as functions of \(x\) by the \(n+r+1\) equations
\[\varphi_{\mathfrak{a}}=0,\qquad \frac{\partial\Omega}{\partial y_{\mathfrak{e}}}-\frac{d\Omega_{\mathfrak{e}}}{dx}=0, \qquad(\mathfrak{e}=0,1,\ldots n-1), \tag{68}\]
and the last equation of the extremals follows from these. The system
\[\frac{d\varphi_{\mathfrak{a}}}{dx}=0,\qquad \frac{\partial\Omega}{\partial y_{\mathfrak{e}}}-\frac{d\Omega_{\mathfrak{e}}}{dx}=0\]
contains \(n+r+1\) equations, which in general can be solved for the \(n+r+1\) quantities \(y''_{\mathfrak{e}},\lambda'_{\mathfrak{a}}\); they therefore give \(y_{\mathfrak{e}},\lambda_{\mathfrak{a}}\) as functions of \(x\) and \(2n+r+1\) arbitrary constants, say the initial values of \(y_{\mathfrak{e}},y'_{\mathfrak{e}},\lambda_{\mathfrak{a}}\). Of these, \(r+1\) are determined by the rest through the equations \(\varphi_{\mathfrak{a}}=0\), leaving \(2n\) constants; since these equations do not contain \(\lambda_{\mathfrak{a}}\), we can assume that the initial values of the quantities \(\lambda_{\mathfrak{a}}\) are among the remaining \NFolio{K}{260}\(2n\) constants. Now equations (34) remain satisfied if, in a system of solutions, we leave the functions \(y_{\mathfrak{e}}\) quite unchanged but multiply the quantities \(\lambda_{\mathfrak{a}}\) by a constant factor; we can therefore fix one of the \(2n\) constants without loss of generality and accordingly set
\[y_{\mathfrak{e}}=\psi_{\mathfrak{e}}(x,c_1,c_2,\ldots c_{2n-1}). \tag{69}\]

In the ordinary problem of the calculus of variations we have
\[\varphi_0=-y'_0+f\left(y_{\mathfrak{c}},\frac{y'_{\mathfrak{c}}}{y'_n}\right)\cdot y'_n,\]
that is, we are to make the definite integral
\[y_0=\int_{x_0}^{x} f\left(x,y_1,\ldots y_{n-1},\frac{dy_1}{dx},\ldots\frac{dy_{n-1}}{dx}\right)\,dx\]
an extremum. Then the value of \(y_0\) for \(x=x_0\) is zero from the outset, so the number of arbitrary constants is reduced to \(2(n-1)\).

If in the general case we consider all the extremals (69) that have the set of values
\[x=x_0,\qquad y_0=y_0^0,\ldots y_{n-1}=y_{n-1}^0\]
in common, the constants \(c\) are subject to the equations
\[y_{\mathfrak{e}}^0=\psi_{\mathfrak{e}}(x_0,c_1,c_2,\ldots c_{2n-1}). \tag{70}\]
These are identities if we identify \(n\) of the constants \(c\) with the quantities \(y_{\mathfrak{e}}^0\); if we denote the remaining \(n-1\) by \(a,b,\ldots h\), it is easy to see that
\[\begin{aligned} \frac{\partial(y_1,y_2,\ldots y_{n-1})}{\partial(a,b,\ldots h)} &=\frac{\partial(x,y_1,\ldots y_{n-1})}{\partial(x,a,\ldots h)}\\ &=\frac{\partial(y_0^0,y_1^0,\ldots y_{n-1}^0,y_1,y_2,\ldots y_{n-1})} {\partial(c_1,c_2,\ldots c_{2n-1})}=\Delta. \end{aligned}\]
Wherever the latter determinant is nonzero, the extremals defined by equations (70) form a field. But we have by no means shown that this determinant cannot also vanish identically. We give sufficient conditions for this not to happen in the following example.

\NFolio{K}{261}\textbf{Example.} Let the problem be to find the extremum of the integral
\[w=\int f(x,y,y',v,v')\,dx\]
under the equation of condition
\[v'=g(x,y,y',v), \tag{71}\]
with given initial and final values of the quantities \(x,y,v\); let \(\lambda\) be one multiplier, while the other can be set \(=1\), so that
\[\Omega=w'-f+\lambda(v'-g).\]
Then, with the subscript 0 always referring to the initial point \(x=x_0\), we can take the quantities \(y_0,v_0,y'_0,\lambda_0\) as constants of the extremals, and so we have
\[\Delta= \frac{\partial(y_0,v_0,y,v)}{\partial(y_0,v_0,y'_0,\lambda_0)} =\frac{\partial(y,v)}{\partial(y'_0,\lambda_0)}.\]
If now we determine the quantity \(\mu\) by the equation
\[\mu'+\mu\frac{\partial g}{\partial v}=0\]
and set
\[G=\mu\frac{\partial g}{\partial y} -\frac{d}{dx}\left(\mu\frac{\partial g}{\partial y'}\right),\]
then on differentiating equation (71) with respect to \(\lambda_0\) and multiplying by \(\mu\), we plainly have
\[\begin{aligned} \frac{d}{dx}\left(\mu\frac{\partial v}{\partial\lambda_0}\right) &=\frac{d}{dx}\left(\mu\frac{\partial g}{\partial y'} \frac{\partial y}{\partial\lambda_0}\right) +\left\{\mu\frac{\partial g}{\partial y} -\frac{d}{dx}\left(\mu\frac{\partial g}{\partial y'}\right)\right\} \frac{\partial y}{\partial\lambda_0}\\ &=\frac{d}{dx}\left(\mu\frac{\partial g}{\partial y'} \frac{\partial y}{\partial\lambda_0}\right) +G\frac{\partial y}{\partial\lambda_0}, \end{aligned} \tag{72}\]
and this equation remains valid if \(\lambda_0\) is replaced by \(y'_0\). Moreover, since
\[y=y_0+y'_0(x-x_0)+[x-x_0]_2, \tag{73}\]
for \(x=x_0\) we find
\[\frac{\partial y}{\partial\lambda_0} =\frac{\partial y}{\partial y'_0}=0;\]
hence, integrating equation (72) with respect to \(x\), we get
\[\mu\frac{\partial v}{\partial\lambda_0} =\mu\frac{\partial g}{\partial y'}\frac{\partial y}{\partial\lambda_0} +\int_{x_0}^{x}G\frac{\partial y}{\partial\lambda_0}\,dx,\]
\[\mu\frac{\partial v}{\partial y'_0} =\mu\frac{\partial g}{\partial y'}\frac{\partial y}{\partial y'_0} +\int_{x_0}^{x}G\frac{\partial y}{\partial y'_0}\,dx,\]
\NFolio{K}{262}and from these
\[\mu\Delta= \frac{\partial y}{\partial y'_0} \int_{x_0}^{x}G\frac{\partial y}{\partial\lambda_0}\,dx -\frac{\partial y}{\partial\lambda_0} \int_{x_0}^{x}G\frac{\partial y}{\partial y'_0}\,dx.\]
If in this equation we substitute, in accordance with the expansion (73),
\[\frac{\partial y}{\partial\lambda_0} =L(x-x_0)^l+[x-x_0]_{l+1},\qquad \frac{\partial y}{\partial y'_0}=x-x_0+[x-x_0]_2,\]
and set
\[G=M(x-x_0)^m+[x-x_0]_{m+1},\]
where \(L\) and \(M\) do not vanish, we have \(l\geq 2\) and find
\[\begin{aligned} \mu\Delta &=(x-x_0+\cdots) \int_{x_0}^{x}\left\{LM(x-x_0)^{l+m}+\cdots\right\}\,dx\\ &\quad-[L(x-x_0)^l+\cdots] \int_{x_0}^{x}\left\{M(x-x_0)^{m+1}+\cdots\right\}\,dx\\ &=LM(x-x_0)^{l+m+2} \left(\frac{1}{l+m+1}-\frac{1}{m+2}\right) +[x-x_0]_{l+m+3}. \end{aligned}\]
Now the difference
\[\frac{1}{l+m+1}-\frac{1}{m+2} =\frac{1-l}{(m+2)(l+m+1)}\]
is nonzero, so \(\Delta\) can vanish identically only if one of the equations
\[\frac{\partial y}{\partial\lambda_0}=0,\qquad G=0\]
holds along the extremal under consideration for all values of \(x\).

\setcounter{footnote}{0}\PaperStart{9}{The extremum of double integrals}
\NFolio{K}{263}\PartTitle{Eighth Section.}{The extremum of double integrals}

\Sect{62}

Let a surface \(\mathfrak{S}\) be defined by setting the rectangular coordinates \(x,y,z\) equal to functions of two parameters \(u,v\); let derivatives with respect to the latter be denoted by subscripts in the usual way, so that
\[\frac{\partial x}{\partial u}=x_u, \qquad \frac{\partial x}{\partial v}=x_v,\ldots.\]
We then consider \Example{11}double integrals
\[J=\iint_{\mathfrak{S}} \Phi(x,y,z,x_u,y_u,z_u,x_v,y_v,z_v)\,du\,dv\]
taken over the surface \(\mathfrak{S}\) which are determined by the surface \(\mathfrak{S}\) alone and do not depend on the particular way in which \(x,y,z\) on the one hand and \(u,v\) on the other are related. If we also get the surface \(\mathfrak{S}\) by expressing \(x,y,z\) as functions of the parameters \(p,q\), then let
\[J=\iint_{\mathfrak{S}} \Phi(x,y,z,x_p,y_p,z_p,x_q,y_q,z_q)\,dp\,dq,\]
the integration, as the notation indicates, being over the region in the variables \(p,q\) corresponding to the surface \(\mathfrak{S}\). Taking these parameters as functions of \(u\) and \(v\) with positive functional determinant, we find from the last equation
\[J=\iint_{\mathfrak{S}} \Phi(x,y,z,x_p,y_p,z_p,x_q,y_q,z_q) \frac{\partial(p,q)}{\partial(u,v)}\,du\,dv.\]
If we now replace the surface \(\mathfrak{S}\) by an arbitrarily small part of it, the identity \NFolio{K}{264}\[\begin{aligned} &\Phi(x,y,z,x_u,y_u,z_u,x_v,y_v,z_v)\\ &\qquad= \Phi(x,y,z,x_p,y_p,z_p,x_q,y_q,z_q) \frac{\partial(p,q)}{\partial(u,v)} \end{aligned} \tag{1}\]
follows. If the function \(\Phi\) is such that this relation holds for any surface \(\mathfrak{S}\), a number of useful identities can be derived from it.

Take, in particular, a piece of surface \(\mathfrak{S}_0\) defined by the equations
\[x=f(p,q),\qquad y=g(p,q),\qquad z=h(p,q),\]
whose right-hand sides are regular functions of their arguments in a certain region; let its elements give only sets of values
\[x,y,z,x_p,y_p,z_p,x_q,y_q,z_q\]
at which the function \(\Phi\) is regular. The same piece of surface is then also represented by the equations
\[x=f(u+\rho,v+\sigma),\quad y=g(u+\rho,v+\sigma),\quad z=h(u+\rho,v+\sigma),\]
in which \(\rho,\sigma\) denote regular functions of \(u,v\) that we shall take to be small; say they contain a constant factor \(\varepsilon\) that can be made arbitrarily small. The sets of values \(p,q\) and \(u,v\) belonging to the same point of \(\mathfrak{S}_0\) are then connected by the equations
\[p=u+\rho,\qquad q=v+\sigma,\]
and the functional determinant
\[\frac{\partial(p,q)}{\partial(u,v)} = \begin{vmatrix} 1+\rho_u & \sigma_u\\ \rho_v & 1+\sigma_v \end{vmatrix} =1+\rho_u+\sigma_v+[\varepsilon]_2\]
is positive. If we further set
\[\begin{aligned} \xi&=\rho f_p(u,v)+\sigma f_q(u,v),\\ \eta&=\rho g_p(u,v)+\sigma g_q(u,v), &\zeta&=\rho h_p(u,v)+\sigma h_q(u,v), \end{aligned}\]
we have the Taylor expansions
\[\begin{aligned} x&=f(u,v)+\xi+[\varepsilon]_2,\\ y&=g(u,v)+\eta+[\varepsilon]_2, &z&=h(u,v)+\zeta+[\varepsilon]_2; \end{aligned}\]
differentiating them with respect to \(u\) and \(v\) immediately gives
\[\begin{aligned} x_u-f_p(u,v)&=\xi_u+[\varepsilon]_2,\\ y_u-g_p(u,v)&=\eta_u+[\varepsilon]_2, &z_u-h_p(u,v)&=\zeta_u+[\varepsilon]_2,\\ x_v-f_q(u,v)&=\xi_v+[\varepsilon]_2,\\ y_v-g_q(u,v)&=\eta_v+[\varepsilon]_2, &z_v-h_q(u,v)&=\zeta_v+[\varepsilon]_2, \end{aligned}\]
\NFolio{K}{265}and the assumed identity (1) gives
\[\begin{aligned} &\Phi\bigl(f(p,q),\ldots f_p(p,q)\ldots\bigr) \bigl(1+\rho_u+\sigma_v+[\varepsilon]_2\bigr)\\ &\qquad=\Phi(x,\ldots x_u,\ldots)\\ &\qquad=\Phi\left( f(u+\rho,v+\sigma),\ldots \frac{\partial f(u+\rho,v+\sigma)}{\partial u},\ldots \right)\\ &\qquad=\Phi\bigl( f(u,v)+\xi+[\varepsilon]_2,\ldots f_p(u,v)+\xi_u+[\varepsilon]_2,\ldots \bigr). \end{aligned} \tag{2}\]
The last of these expressions can be written
\[\begin{aligned} &\Phi+\Phi_x\xi+\Phi_y\eta+\Phi_z\zeta +\Phi_{x_u}\xi_u+\Phi_{y_u}\eta_u+\Phi_{z_u}\zeta_u +\Phi_{x_v}\xi_v\\ &\qquad+\Phi_{y_v}\eta_v+\Phi_{z_v}\zeta_v+[\varepsilon]_2, \end{aligned}\]
where the arguments of the function denoted by \(\Phi\) are
\[\begin{aligned} x&=f(u,v),&y&=g(u,v),&z&=h(u,v),\\ x_u&=f_p(u,v),&\ldots\quad x_v&=f_q(u,v),&\ldots. \end{aligned} \tag{3}\]
On the other hand, we can expand
\[\Phi\bigl(f(p,q),\ldots f_p(p,q),\ldots\bigr) =\Phi+\rho\frac{\partial\Phi}{\partial u} +\sigma\frac{\partial\Phi}{\partial v}+[\varepsilon]_2,\]
using the arguments (3) in \(\Phi\) on the right as well. If, then, we omit the terms \([\varepsilon]_2\) in equation (2), we find
\[\begin{aligned} &\Phi_x\xi+\Phi_y\eta+\Phi_z\zeta +\Phi_{x_u}\xi_u+\Phi_{y_u}\eta_u+\Phi_{z_u}\zeta_u\\ &\quad+\Phi_{x_v}\xi_v+\Phi_{y_v}\eta_v+\Phi_{z_v}\zeta_v\\ &\qquad=\Phi(\rho_u+\sigma_v) +\rho\frac{\partial\Phi}{\partial u} +\sigma\frac{\partial\Phi}{\partial v}\\ &\qquad=\frac{\partial(\rho\Phi)}{\partial u} +\frac{\partial(\sigma\Phi)}{\partial v}. \end{aligned}\]
We transform the left-hand side of this equation using the identity
\[\Phi_{x_u}\xi_u =\frac{\partial(\xi\Phi_{x_u})}{\partial u} -\xi\frac{\partial\Phi_{x_u}}{\partial u}\]
and the analogous identities, and set
\[\begin{aligned} P&=\Phi_x-\frac{\partial\Phi_{x_u}}{\partial u} -\frac{\partial\Phi_{x_v}}{\partial v},\\ Q&=\Phi_y-\frac{\partial\Phi_{y_u}}{\partial u} -\frac{\partial\Phi_{y_v}}{\partial v},\\ R&=\Phi_z-\frac{\partial\Phi_{z_u}}{\partial u} -\frac{\partial\Phi_{z_v}}{\partial v}. \end{aligned}\]
We then have \NFolio{K}{266}\[\begin{aligned} P\xi+Q\eta+R\zeta &=\frac{\partial}{\partial u} \bigl(\rho\Phi-\xi\Phi_{x_u}-\eta\Phi_{y_u}-\zeta\Phi_{z_u}\bigr)\\ &\quad+\frac{\partial}{\partial v} \bigl(\sigma\Phi-\xi\Phi_{x_v}-\eta\Phi_{y_v}-\zeta\Phi_{z_v}\bigr). \end{aligned}\]
If we substitute the values of \(\xi,\eta,\zeta\), remembering that the set of arguments (3) is to be used and that \(\rho,\sigma\) are arbitrary functions apart from the factor \(\varepsilon\) they contain, we can equate the coefficients of the quantities \(\rho,\sigma,\rho_u,\sigma_u,\rho_v,\sigma_v\) on the two sides of the resulting equation. This gives the identities
\[Px_u+Qy_u+Rz_u=0, \qquad Px_v+Qy_v+Rz_v=0, \tag{4}\]
\[\begin{aligned} \Phi &=x_u\Phi_{x_u}+y_u\Phi_{y_u}+z_u\Phi_{z_u} =x_v\Phi_{x_v}+y_v\Phi_{y_v}+z_v\Phi_{z_v},\\ 0 &=x_u\Phi_{x_v}+y_u\Phi_{y_v}+z_u\Phi_{z_v} =x_v\Phi_{x_u}+y_v\Phi_{y_u}+z_v\Phi_{z_u}, \end{aligned} \tag{5}\]
in which \(x,y,z\) are to be taken as arbitrary functions of \(u\) and \(v\).

\Sect{63}

Let us now form the integral \(J\) by integrating over a specified piece of surface \(\mathfrak{S}\) on which \(x\) and \(y\)\Sic{K-57} are single-valued, continuous functions of \(u\) and \(v\) with first and second derivatives of the same kind, and the functional determinants
\[\frac{\partial(y,z)}{\partial(u,v)},\qquad \frac{\partial(z,x)}{\partial(u,v)},\qquad \frac{\partial(x,y)}{\partial(u,v)} \tag{6}\]
nowhere vanish all at once. If we take \(u\) and \(v\) as rectangular coordinates in the plane, let the points of the piece of surface \(\mathfrak{S}\) correspond to a region \(\mathfrak{U}\) bounded by a curve \(\mathfrak{K}\) that closes on itself without intersecting itself. Let it meet none of the lines \(u=\operatorname{const.}\), \(v=\operatorname{const.}\) infinitely often, and let it consist of finitely many pieces along each of which \(u\) and \(v\) are continuous functions of a parameter \(t\) with continuous first derivatives. The curve \(\mathfrak{K}\) corresponds to the boundary line of the surface \(\mathfrak{S}\), which we denote by \(\mathfrak{C}\).

Let \(\delta x,\delta y,\delta z\), further, be functions of \(u\) and \(v\) with the same continuity properties as \(x,y,z\); the region \(\mathfrak{U}\) then corresponds to a piece of surface \(\mathfrak{S}^0\) in one-to-one correspondence with \(\mathfrak{S}\), traced out by the point \((x+\delta x,\) \NFolio{K}{267}\(y+\delta y,z+\delta z)\). Let any quantity \(\omega\) whose value is determined by the piece of surface \(\mathfrak{S}\) become \(\omega+\Delta\omega\) when the latter is replaced by \(\mathfrak{S}^0\); when we take the quantities \(\delta x,\delta y,\delta z\) and their first derivatives to be small, that is, when we neglect all terms of degree two and higher in every Taylor expansion in these quantities, let \(\Delta\omega\) reduce to the variation \(\delta\omega\). Now plainly \(x\) becomes \(x+\delta x\), and \(x_u\) becomes \(\frac{\partial(x+\delta x)}{\partial u}\), so we have
\[\delta x=\Delta x,\quad \delta x_u=\Delta x_u=\frac{\partial\delta x}{\partial u},\quad \delta x_v=\Delta x_v=\frac{\partial\delta x}{\partial v},\]
and similar equations hold for \(y\) and \(z\). The piece of surface \(\mathfrak{S}^0\) has all the properties assumed for \(\mathfrak{S}\); the assumption about the quantities (6) is also met if the absolute values of the quantities \(\delta x,\delta x_u,\ldots\delta z_v\) are small enough.

Let us make these omissions in particular in the Taylor expansion
\[\Delta\Phi=\Phi_x\delta x+\Phi_{x_u}\delta x_u+\Phi_{x_v}\delta x_v +\cdots+[\delta x,\delta x_u,\delta x_v,\ldots]_2,\]
where, as we shall often do from now on, we have left out terms of the same form as those containing \(x\), but with \(x\) replaced by \(y\) and \(z\). The definition of the sign \(\delta\) then gives
\[\delta\Phi=\Phi_x\delta x+\Phi_{x_u}\delta x_u+\Phi_{x_v}\delta x_v+\cdots.\]
In passing from \(\mathfrak{S}\) to \(\mathfrak{S}^0\), the integral \(J\) acquires the increment
\[\iint_{\mathfrak{S}}\Delta\Phi\,du\,dv =\iint_{\mathfrak{S}}du\,dv \bigl(\delta\Phi+[\delta x,\delta x_u,\ldots\delta z_v]_2\bigr);\]
hence
\[\delta J=\iint_{\mathfrak{S}}du\,dv\,\delta\Phi.\]
We transform this expression by means of the identity
\[\Phi_{x_u}\delta x_u +\delta x\frac{\partial\Phi_{x_u}}{\partial u} =\frac{\partial(\Phi_{x_u}\delta x)}{\partial u}\]
and its analogues; this gives
\[\delta J=\iint_{\mathfrak{S}}du\,dv \bigl(P\delta x+Q\delta y+R\delta z\bigr) +\iint_{\mathfrak{S}}du\,dv \left(\frac{\partial U}{\partial u}+\frac{\partial V}{\partial v}\right),\]
where we have set
\[U=\Phi_{x_u}\delta x+\Phi_{y_u}\delta y+\Phi_{z_u}\delta z, \qquad V=\Phi_{x_v}\delta x+\Phi_{y_v}\delta y+\Phi_{z_v}\delta z.\]

\NFolio{K}{268}The last term in the expression for \(\delta J\) can be turned into a single integral. Choose the direction of increasing parameter \(t\) on the curve \(\mathfrak{K}\), that is, on the boundary of the region \(\mathfrak{U}\), so that it is related to the normal pointing into the region \(\mathfrak{U}\) as the \(+u\)-axis is to the \(+v\)-axis. Then the direction of increasing \(t\) makes the same smaller angle with the \(+u\)-axis as that normal makes with the \(+v\) direction. Now \(du:dt\) is positive or negative according as the direction of increasing \(t\) makes an acute or an obtuse angle with the \(+u\)-axis; thus, if we move in the direction of increasing \(v\) along a line \(u=\operatorname{const.}\) that enters the region \(\mathfrak{U}\) and leaves it again, \(du:dt\) is positive at the entry points and negative at the exit points. Now form the integral
\[\iint\frac{\partial V}{\partial v}\,du\,dv,\]
integrating first along a strip of width \(|du|\) bounded by two lines \(u=\operatorname{const.}\); if 0 is an entry point in the direction \(+v\) and 1 is the next exit point, the part of the strip between them contributes
\[|du|\int\frac{\partial V}{\partial v}\,dv =|du|\left.V\right|_0^1\]
to the integral, and by what we have just seen, with \(dt\) positive, we have
\[|du|=\left.\frac{du}{dt}\,dt\right|^0 =-\left.\frac{du}{dt}\,dt\right|^1;\]
the partial integral can therefore be written
\[-\left.dt\,\frac{du}{dt}V\right|^1 -\left.dt\,\frac{du}{dt}V\right|^0.\]
The sum of all these partial integrals is
\[\iint_{\mathfrak{S}}\frac{\partial V}{\partial v}\,du\,dv =-\int_0^{t_0}V\frac{du}{dt}\,dt,\]
if the whole curve \(\mathfrak{K}\) corresponds to the interval from 0 to \(t_0\). The assumed properties of the curve \(\mathfrak{K}\) justify this argument, and the integral on the right has a definite meaning and value.

\NFolio{K}{269}If we interchange the axes \(v\) and \(u\), we must reverse the direction of increasing \(t\) to preserve its previous relation to the axes; if we set
\[t'=-t+t_0,\]
we first get
\[\iint_{\mathfrak{S}}\frac{\partial U}{\partial u}\,du\,dv =-\int_0^{t_0}U\frac{dv}{dt'}\,dt',\]
and when we bring back \(t\),
\[\iint_{\mathfrak{S}}\frac{\partial U}{\partial u}\,du\,dv =-\int_{t_0}^{0}U\frac{dv}{dt}\,dt =+\int_0^{t_0}U\frac{dv}{dt}\,dt.\]
Thus if in single integrals \(du,dv\) mean the differentials
\[du=\frac{du}{dt}\,dt,\qquad dv=\frac{dv}{dt}\,dt\]
formed with positive \(dt\), we can write the expression we found for \(\delta J\) in the following form:
\[\delta J=\iint_{\mathfrak{S}}du\,dv \bigl(P\delta x+Q\delta y+R\delta z\bigr) +\int_{\mathfrak{C}}(U\,dv-V\,du).\]

The direction in which the single integral is to be taken is determined on the surface \(\mathfrak{S}\) as follows. Let 0 be a point of its interior, and let \(u_0,v_0\) be the corresponding point of the \(uv\)-plane; the elements
\[dv=0,\quad du>0;\qquad du=0,\quad dv>0\]
issuing from 0, which we may call \((u)\) and \((v)\), correspond to the directions \(+u,+v\) drawn from the point \((u_0,v_0)\). If a line element passes from the former to the latter through the smaller angle formed by \((u)\) and \((v)\), thus defining a particular positive sense of rotation, then on its way the element does not fall along either of the lines \(u=\operatorname{const.}\), \(v=\operatorname{const.}\); the corresponding direction in the \(uv\)-plane therefore passes from the position \(+u\) through the right angle it forms with the direction \(+v\) into that direction. Thus it turns in the sense in which a direction that at first agrees with that of increasing \(t\) along the curve \(\mathfrak{K}\) must turn to point into the interior of the region \(\mathfrak{U}\). The latter direction corresponds on the surface \(\mathfrak{S}\) to a direction going into its interior from a \NFolio{K}{270}point of the \Example{54}boundary line \(\mathfrak{C}\); such a direction is therefore related to the direction of integration as \((v)\) is to \((u)\). Moreover, the relative orientation of the directions \((u),(v)\) is the same at all points of the surface \(\mathfrak{S}\), since, by the assumption about the quantities (6), the lines \(u=\operatorname{const.}\), \(v=\operatorname{const.}\) nowhere have the same direction. Seen from a certain side of the surface \(\mathfrak{S}\), \((v)\) is to \((u)\) as south is to west; seen from that side, the direction of integration agrees with the circuit from west through south to east.

We shall always denote by \(n\) the normal that is related to \((u)\) and \((v)\) as the \(+z\)-axis is to \(+x\) and \(+y\), and by \(X,Y,Z\) its direction cosines; it keeps its direction if we replace \(u\) and \(v\) by new parameters whose functional determinant with respect to \(u\) and \(v\) is positive.

\Sect{64}

If the surface \(\mathfrak{S}\) is to give an extremum of the integral \(J\) in comparison with all neighboring surfaces with the same boundary line \(\mathfrak{C}\), then \(\Delta J\) must have a fixed sign whenever the absolute values of the quantities \(\delta x,\delta y,\delta z\) and their first derivatives are below a certain bound. To draw conclusions from this, suppose the rectangle defined by
\[u_0\leq u\leq u_1,\qquad v_0\leq v\leq v_1 \tag{7}\]
lies wholly in the interior of \(\mathfrak{U}\); let
\[\delta x=\varepsilon T,\quad T=(u-u_0)^3(u_1-u)^3(v_1-v)^3(v-v_0)^3, \quad \delta y=\delta z=0\]
in this rectangle, and outside it let
\[\delta x=\delta y=\delta z=0.\]
Then the quantities \(\delta x,\delta y,\delta z\), together with their first and second derivatives, are continuous over the whole surface \(\mathfrak{S}\) and vanish along the curve \(\mathfrak{C}\); the surface \(\mathfrak{S}^0\) therefore has all the properties assumed for \(\mathfrak{S}\), and for sufficiently small values of the constant \(\varepsilon\) it must make the sign of the quantity \(\Delta J\) constant. Since
\[\Delta J=\delta J+[\varepsilon]_2\]
and \(\delta J\) is the only term linear in \(\varepsilon\), this requires, by \S~7,
\[\delta J=\varepsilon\iint PT\,du\,dv=0,\]
\NFolio{K}{271}where the integral is taken over the region (7). Since this region can be chosen arbitrarily small and at any point, and \(T\) is positive in its interior, it follows for the whole surface \(\mathfrak{S}\) that
\[P=0,\qquad \Phi_x-\frac{\partial\Phi_{x_u}}{\partial u} -\frac{\partial\Phi_{x_v}}{\partial v}=0.\]
Likewise we find
\[Q=0,\qquad \Phi_y-\frac{\partial\Phi_{y_u}}{\partial u} -\frac{\partial\Phi_{y_v}}{\partial v}=0,\]
\[R=0,\qquad \Phi_z-\frac{\partial\Phi_{z_u}}{\partial u} -\frac{\partial\Phi_{z_v}}{\partial v}=0,\]
and identities (4) show that one of these equations always follows from the other two. A surface satisfying these three equations is called an \emph{extremal} of the integral \(J\).

In a similar way we can derive necessary conditions for a certain relative extremum of the integral \(J\). Let the assumptions made for it and its integrand hold also for the integral
\[K=\iint_{\mathfrak{S}} \Psi(x,y,z,x_u,y_u,z_u,x_v,y_v,z_v)\,du\,dv;\]
let the quantities \(P,Q,R\) become \(\bar P,\bar Q,\bar R\) when \(\Phi\) is replaced by \(\Psi\). In addition to region (7), we now vary the region defined by the inequalities
\[u_2\leq u\leq u_3,\qquad v_2\leq v\leq v_3, \tag{8}\]
which is to lie apart from the former but still in the interior of \(\mathfrak{U}\), and set
\[T_0=(u-u_2)^3(u_3-u)^3(v-v_2)^3(v_3-v)^3;\]
taking \(\alpha,\alpha_0,\ldots\) to be constants, let
\[\delta x=\alpha T,\qquad \delta y=\beta T,\qquad \delta z=\gamma T\]
in region (7), and
\[\delta x=\alpha_0T_0,\qquad \delta y=\beta_0T_0, \qquad \delta z=\gamma_0T_0\]
in region (8); outside the two regions let
\[\delta x=\delta y=\delta z=0\]
everywhere. The variations then have the same continuity properties over the whole surface \(\mathfrak{S}\) as before, and vanish on the boundary line \(\mathfrak{C}\); if we set \NFolio{K}{272}\[\begin{aligned} p&=\int_{u_0}^{u_1}\!\int_{v_0}^{v_1}TP\,du\,dv, &\bar p&=\int_{u_0}^{u_1}\!\int_{v_0}^{v_1}T\bar P\,du\,dv,\\ p_0&=\int_{u_2}^{u_3}\!\int_{v_2}^{v_3}T_0P\,du\,dv, &\bar p_0&=\int_{u_2}^{u_3}\!\int_{v_2}^{v_3}T_0\bar P\,du\,dv \end{aligned}\]
and define in a similar way the quantities \(q,\bar q,\ldots r,\bar r,\ldots\), replacing \(P\) by \(Q\) and \(R\), then we have
\[\begin{aligned} \delta J &=\iint_{\mathfrak{S}}(P\delta x+Q\delta y+R\delta z)\,du\,dv\\ &=\alpha p+\beta q+\gamma r+\alpha_0p_0+\beta_0q_0+\gamma_0r_0,\\ \delta K &=\alpha\bar p+\beta\bar q+\gamma\bar r +\alpha_0\bar p_0+\beta_0\bar q_0+\gamma_0\bar r_0; \end{aligned}\]
moreover,
\[\Delta J=\delta J+[\alpha,\beta,\ldots\gamma_0]_2, \qquad \Delta K=\delta K+[\alpha,\beta,\ldots\gamma_0]_2.\]
So if under the assumption
\[\Delta K=0\]
the quantity \(\Delta J\) is to have a fixed sign, the theorem of \S~7 shows at once that every determinant formed from two columns of the array
\[\begin{array}{cccccc} p,&q,&r,&p_0,&q_0,&r_0,\\ \bar p,&\bar q,&\bar r,&\bar p_0,&\bar q_0,&\bar r_0 \end{array} \tag{9}\]
vanishes. Now regions (7) and (8) can be made arbitrarily small while keeping the points \(0\ (u_0,v_0)\) and \(2\ (u_2,v_2)\) fixed, so the argument with certain mean values used in \S~32 shows that the determinants of the array
\[\begin{array}{cccccc} P\!\mid^0,&Q\!\mid^0,&R\!\mid^0,&P\!\mid^2,&Q\!\mid^2,&R\!\mid^2\\ \bar P\!\mid^0,&\bar Q\!\mid^0,&\bar R\!\mid^0, &\bar P\!\mid^2,&\bar Q\!\mid^2,&\bar R\!\mid^2 \end{array}\]
satisfy the same equations as those of array (9). Hence if we take 0 as variable and 2 as fixed, then for a suitable choice of the constants \(\mu,\bar\mu\) the differential equations
\[\mu P+\bar\mu\bar P =\mu Q+\bar\mu\bar Q =\mu R+\bar\mu\bar R=0\]
hold everywhere on the surface \(\mathfrak{S}\). A surface that satisfies these equations for some choice of nonzero values of \(\mu,\bar\mu\) is called an \emph{extremal} for the given problem of the relative extremum. If we set aside the cases in which \(\mathfrak{S}\) is an extremal in the sense of an absolute extremum for one \NFolio{K}{273}of the integrals \(J,K\), the necessary conditions for the relative extremum are the differential equations
\[P+\lambda\bar P=Q+\lambda\bar Q=R+\lambda\bar R=0,\]
in which \(\lambda\) denotes a finite, nonzero constant.

\textbf{Problem XIV.} Find the surface of least area with a given boundary. Following Gauss, set
\[\begin{aligned} E&=x_u^2+y_u^2+z_u^2, &F&=x_ux_v+y_uy_v+z_uz_v,\\ G&=x_v^2+y_v^2+z_v^2; \end{aligned}\]
then the area integral is
\[J=\iint\sqrt{EG-F^2}\,du\,dv,\]
so we are to set
\[\begin{aligned} \Phi&=\sqrt{EG-F^2}\\ &=\sqrt{(y_uz_v-z_uy_v)^2+(z_ux_v-x_uz_v)^2+(x_uy_v-y_ux_v)^2}; \end{aligned}\]
since \(J\) is independent of the choice of the variables \(u,v\), the identities derived in \S~62 apply. The quantities
\[X=\frac{y_uz_v-y_vz_u}{\sqrt{EG-F^2}},\qquad Y=\frac{z_ux_v-z_vx_u}{\sqrt{EG-F^2}},\qquad Z=\frac{x_uy_v-x_vy_u}{\sqrt{EG-F^2}},\]
formed with the positive square root, are the direction cosines of the normal \(n\) defined in \S~63. We also find
\[\begin{aligned} \Phi_{x_u}&=y_vZ-z_vY,& \Phi_{y_u}&=z_vX-x_vZ,& \Phi_{z_u}&=x_vY-y_vX,\\ \Phi_{x_v}&=-y_uZ+z_uY,& \Phi_{y_v}&=-z_uX+x_uZ,& \Phi_{z_v}&=-x_uY+y_uX, \end{aligned} \tag{10}\]
so the equations for the extremals are
\[-P=\frac{\partial(y_vZ-z_vY)}{\partial u} -\frac{\partial(y_uZ-z_uY)}{\partial v}=0,\ldots,\]
or, on carrying out the differentiations,
\[\begin{aligned} y_vZ_u-z_vY_u-(y_uZ_v-z_uY_v)&=0,\\ z_vX_u-x_vZ_u-(z_uX_v-x_uZ_v)&=0,\\ x_vY_u-y_vX_u-(x_uY_v-y_uX_v)&=0. \end{aligned}\]
Multiplying by \(X,Y,Z\) and adding gives \NFolio{K}{274}\[\begin{vmatrix} X&Y&Z\\ x_v&y_v&z_v\\ X_u&Y_u&Z_u \end{vmatrix} - \begin{vmatrix} X&Y&Z\\ x_u&y_u&z_u\\ X_v&Y_v&Z_v \end{vmatrix} =-PX-QY-RZ=0. \tag{11}\]
In the first determinant, substitute the values given above for \(X,Y,Z\) and drop the factor \((EG-F^2)^{-\frac12}\); we then get
\[\begin{vmatrix}y_u&z_u\\y_v&z_v\end{vmatrix} \begin{vmatrix}y_v&z_v\\Y_u&Z_u\end{vmatrix} + \begin{vmatrix}z_u&x_u\\z_v&x_v\end{vmatrix} \begin{vmatrix}z_v&x_v\\Z_u&X_u\end{vmatrix} + \begin{vmatrix}x_u&y_u\\x_v&y_v\end{vmatrix} \begin{vmatrix}x_v&y_v\\X_u&Y_u\end{vmatrix} = \begin{vmatrix} F&x_uX_u+y_uY_u+z_uZ_u\\ G&x_vX_u+y_vY_u+z_vZ_u \end{vmatrix}.\]
Now set also
\[\begin{aligned} D&=Xx_{uu}+Yy_{uu}+Zz_{uu} =-x_uX_u-y_uY_u-z_uZ_u,\\ D'&=-X_vx_u-Y_vy_u-Z_vz_u =-x_vX_u-y_vY_u-z_vZ_u,\\ D''&=Xx_{vv}+Yy_{vv}+Zz_{vv} =-x_vX_v-y_vY_v-z_vZ_v, \end{aligned}\]
where the equality of the second and third expressions in each row follows from the identities
\[x_uX+y_uY+z_uZ=x_vX+y_vY+z_vZ=0\]
by differentiation with respect to \(u\) and \(v\); treating the second determinant in equation (11) just as we treated the first, we find
\[\begin{vmatrix}F&-D\\G&-D'\end{vmatrix} +\begin{vmatrix}F&-D''\\E&-D'\end{vmatrix}=0, \qquad DG+D''E-2D'F=0.\]
Now if \(\varrho,\varrho'\) are the principal radii of curvature, taken positive or negative according as the direction \(n\) points toward the concave or convex side of the corresponding principal section, then
\[\frac{1}{\varrho}+\frac{1}{\varrho'} =\frac{2FD'-ED''-GD}{EG-F^2}\text{\Sic{K-58}}; \tag{12}\]
thus the extremals of our problem, the \Example{45}minimal surfaces, have zero \Example{46}mean curvature.

\textbf{Problem XV.} Find the equilibrium shape of a heavy liquid under the action of capillary forces. Let the liquid be bounded partly by a fixed wall and partly by a free surface \(\mathfrak{S}\), which meets the wall along the curve \(\mathfrak{C}\). Let \(d\tau\) be an element of volume of the liquid, \(n\) the inward normal to its free surface, and \(ds\) an element of that surface; let all quantities referring to the wall be distinguished from \NFolio{K}{275}the corresponding quantities for the free surface only by the index 0. Let the density of the liquid be 1 and let gravity act in the direction \(+z\); then according to Gauss the potential energy of all the forces at work is
\[J=a\int ds+b\int ds^0+c\int z\,d\tau,\]
where \(a,b,c\) denote constants, and each integral is taken over the whole region whose element appears in the integrand. Thus \(J\) is to be made an extremum for a given value of the volume
\[K=\int d\tau.\]
Now, by the integration by parts used in \S~63, we find
\[\begin{aligned} \int z\,d\tau &=-\int\frac{z^2}{2}\cos(nz)\,ds -\int\frac{z^0z^0}{2}\cos(n^0z)\,ds^0,\\ \int d\tau &=-\int x\cos(nx)\,ds -\int x^0\cos(n^0x)\,ds^0, \end{aligned}\]
and for \(K\), if we form the analogous expressions with \(y\) and \(z\), we get
\[\begin{aligned} 3K=3\int d\tau &=-\int[x\cos(nx)+y\cos(ny)+z\cos(nz)]\,ds\\ &\quad-\int[x^0\cos(n^0x)+y^0\cos(n^0y)+z^0\cos(nz)\text{\Sic{K-59}}]\,ds^0. \end{aligned}\]
If further on the wall and the free surface we introduce coordinates \(u^0,v^0\) and \(u,v\) such that the normal \(n\) defined in \S~63 always points into the liquid, then with positive square roots
\[\begin{aligned} \cos(nx)&=X=(EG-F^2)^{-\frac12}(y_uz_v-y_vz_u),\\ \cos(n^0x)&=X^0=(E^0G^0-F^0F^0)^{-\frac12} (y_u^0z_v^0-y_v^0z_u^0) \end{aligned}\]
and analogous equations hold; we thus find
\[\begin{aligned} J={}&a\iint_{\mathfrak{S}}du\,dv\sqrt{EG-F^2} -c\iint_{\mathfrak{S}^0}\frac{z^2}{2}\text{\Sic{K-60}}(x_uy_v-x_vy_u)\,du\,dv\\ &+b\iint_{\mathfrak{S}^0}du^0\,dv^0\sqrt{E^0G^0-F^0F^0} -c\iint_{\mathfrak{S}^0}\frac{z^0z^0}{2} (x_u^0y_v^0-x_v^0y_u^0)\,du^0\,dv^0, \end{aligned}\]
\[K=-\iint_{\mathfrak{S}}\frac{du\,dv}{3} \begin{vmatrix} x&y&z\\x_u&y_u&z_u\\x_v&y_v&z_v \end{vmatrix} -\iint_{\mathfrak{S}}\frac{du^0\,dv^0}{3}\text{\Sic{K-61}} \begin{vmatrix} x^0&y^0&z^0\\x_u^0&y_u^0&z_u^0\\x_v^0&y_v^0&z_v^0 \end{vmatrix}.\]

\NFolio{K}{276}If we vary the free surface so that the line of separation \(\mathfrak{C}\) stays fixed, the third and fourth terms in the expression for \(J\), and the second term in the expression for \(K\), are constant and can therefore be disregarded. Now form the expression \(PX+QY+RZ\) for the integral \(J\). By the calculations carried out for Problem XIV, the terms multiplied by \(a\) contribute
\[-a\frac{ED''-2FD'+GD}{\sqrt{EG-F^2}};\]
the terms multiplied by \(c\) are easy to calculate, and formula (12) gives
\[PX+QY+RZ=-\sqrt{EG-F^2} \left[a\left(\frac{1}{\varrho}+\frac{1}{\varrho'}\right)+cz\right].\]
Similarly, for the integral \(K\) we find
\[\bar PX+\bar QY+\bar RZ=-\sqrt{EG-F^2},\]
and the equation of the extremals is
\[\begin{aligned} (P+\lambda\bar P)X+(Q+\bar Q\lambda)Y+(R+\lambda\bar R)Z&=0,\\ a\left(\frac{1}{\varrho}+\frac{1}{\varrho'}\right)+cz&=-\lambda. \end{aligned}\]

If we set the constant of gravity equal to zero, \(c\) vanishes, and we get the equation
\[a\left(\frac{1}{\varrho}+\frac{1}{\varrho'}\right)=-\lambda\]
as the solution of the problem of finding the least surface area for a given volume; the required surfaces then have constant mean curvature.

\Sect{65}

If the boundary line \(\mathfrak{C}\) is not given but merely subject to certain conditions, and those conditions are met by a surface \(\mathfrak{S}\) giving the required extremum, they are still met if we vary \(\mathfrak{S}\) so that the boundary line remains unchanged, for example as in \S~64. Here too, then, the first conclusion is that the required surface \(\mathfrak{S}\) must be an extremal. On this assumption, we now have by \S~63, in the case of an absolute extremum, the formula \NFolio{K}{277}\[\Delta J=\int_{\mathfrak{C}}(U\,dv-V\,du) +\iint_{\mathfrak{S}}du\,dv\, [\delta x,\delta x_u,\ldots,\delta z_v]_2;\]
if a relative extremum is sought and \(\bar U,\bar V\) have the same meaning for the integral \(K\) as \(U,V\) for \(J\), then
\[\begin{aligned} \Delta(J+\lambda K) &=\int_{\mathfrak{C}} \{(U+\lambda\bar U)\,dv-(V+\lambda\bar V)\,du\}\\ &\quad+\iint_{\mathfrak{S}}du\,dv\, [\delta x,\delta x_u,\ldots,\delta z_v]_2, \end{aligned} \tag{13}\]
and this expression reduces to \(\Delta J\) when \(\Delta K\) vanishes. If there is to be an extremum, the quantity \(\Delta J\) must have a fixed sign for all variations compatible with the prescribed conditions. By \S~7 this requirement gives new necessary conditions for the extremum, provided only that the restrictions on the boundary line \(\mathfrak{C}\), under the assumption
\[\delta x=\sum_{\mathfrak{a}}\varepsilon_{\mathfrak{a}}\xi_{\mathfrak{a}},\qquad \delta y=\sum_{\mathfrak{a}}\varepsilon_{\mathfrak{a}}\eta_{\mathfrak{a}},\qquad \delta z=\sum_{\mathfrak{a}}\varepsilon_{\mathfrak{a}}\zeta_{\mathfrak{a}},\]
entail for the constants \(\varepsilon\) relations of the form
\[[\varepsilon]_1=0.\]

The most important cases are those in which the curve \(\mathfrak{C}\) is constrained to lie on a fixed surface, or in which an integral taken along this curve has a prescribed value. In the former case we would have an equation of the form
\[p\delta x+q\delta y+r\delta z+[\delta x,\delta y,\delta z]_2=0; \tag{14}\]
we could multiply it by an undetermined factor \(l\) (\S~13) and integrate; this would give
\[\begin{aligned} \Delta J &=\int_{\mathfrak{C}} [U\,dv-V\,du+l(p\delta x+q\delta y+r\delta z)\,dt]\\ &\quad+\int_{\mathfrak{C}}[\delta x,\delta y,\delta z]_2\,dt +\iint_{\mathfrak{S}}du\,dv\,[\delta x,\delta y,\ldots]_2. \end{aligned}\]
Now, since \(U,V\) are linear in the variations \(\delta x,\delta y,\delta z\), we can choose the arbitrary factor \(l\) so that the variation which can be expressed in terms of the other two by equation (14), say \(\delta z\), drops out under the first integral sign; then the coefficients of the variations \(\delta x\) and \(\delta y\) must also vanish if these are subject to no further restrictions. For if we set \NFolio{K}{278}\[\delta x=\varepsilon\xi,\qquad \delta y=\varepsilon\eta\]
and let \(\xi,\eta\) denote arbitrary functions of \(t\), the second and third integrals in the expression for \(\Delta J\) yield only expressions \([\varepsilon]_2\), and for \(\Delta J\) to have a fixed sign, the term linear in \(\varepsilon\) must vanish. So we can simply set down the equation
\[0=\int_{\mathfrak{C}} [U\,dv-V\,du+l(p\delta x+q\delta y+r\delta z)\,dt] \tag{15}\]
and treat it like the equation \(\delta J=0\) in the case of an absolute extremum of the single integral.

If, further, an integral
\[L=\int_{\mathfrak{C}} W\left(x,y,z,\frac{dx}{dt},\frac{dy}{dt},\frac{dz}{dt}\right)dt\]
along the curve \(\mathfrak{C}\) is to take a prescribed value, the argument of \S~32 applies without any change and shows that there is a constant \(\mu\) for which the equation
\[\int_{\mathfrak{C}}(U\,dv-V\,du+\mu\delta W\,dt)=0\]
holds for arbitrary variations \(\delta x,\ldots\).

\textbf{Example.} Fourier's equations of heat conduction as solutions of an isoperimetric problem. Let \(ds\) be the element of a given plane piece of surface \(\mathfrak{M}\), \(dt\) an element of arc of its boundary \(\mathfrak{L}\), and \(n\) the inward normal to that boundary. The integral
\[J=\int_{\mathfrak{M}}ds \left[\left(\frac{\partial f}{\partial x}\right)^2 +\left(\frac{\partial f}{\partial y}\right)^2\right]\]
is to be made a minimum for prescribed values of
\[K=\int_{\mathfrak{M}}f^2\,ds,\qquad L=\int_{\mathfrak{L}}f^2\,dt.\]
If we wish to keep the point of view we have taken so far, we must regard \(f\) as the third rectangular coordinate in space; \(\mathfrak{C}\) is a space curve whose projection onto the \(xy\)-plane is \(\mathfrak{L}\). Obviously
\[\delta J+\lambda\delta K =\delta\int_{\mathfrak{M}}ds \left[\left(\frac{\partial f}{\partial x}\right)^2 +\left(\frac{\partial f}{\partial y}\right)^2+\lambda f^2\right]\]
\NFolio{K}{279}\[\begin{aligned} &=2\int_{\mathfrak{M}}ds \left(-\frac{\partial^2f}{\partial x^2} -\frac{\partial^2f}{\partial y^2}+\lambda f\right)\delta f\\ &\quad-2\int_{\mathfrak{C}}dt \left(\frac{\partial f}{\partial x}\cos(nx) +\frac{\partial f}{\partial y}\cos(ny)\right)\delta f; \end{aligned}\]
if, then, \(\mathfrak{C}\) is at first kept fixed, we find
\[\frac{\partial^2f}{\partial x^2}+\frac{\partial^2f}{\partial y^2} =\lambda f.\]
Once this equation is satisfied, if we vary \(\mathfrak{C}\), we have
\[\Delta(J+\lambda K) =-2\int_{\mathfrak{L}}dt\,\frac{\partial f}{\partial n}\delta f +\int_{\mathfrak{M}}[\delta f,\delta f_x,\delta f_y]_2\,ds.\]
Now
\[\delta L=2\int_{\mathfrak{L}}f\delta f\,dt,\]
so the last necessary condition for the extremum is
\[\int_{\mathfrak{L}}dt\,\delta f \left(\frac{\partial f}{\partial n}+\mu f\right)=0,\qquad \frac{\partial f}{\partial n}+\mu f=0.\]

\textbf{Problem XIV.} The formulas given in \S~64 directly give
\[\begin{aligned} U\,dv-V\,du &=\delta x\{(y_vZ-z_vY)\,dv+(y_uZ-z_uY)\,du\}+\cdots\\ &=\begin{vmatrix} \delta x&\delta y&\delta z\\ dx&dy&dz\\ X&Y&Z \end{vmatrix}. \end{aligned}\]
If, then, \(\mathfrak{C}\) is to lie on a given surface, which gives the relation
\[p\delta x+q\delta y+r\delta z+[\delta x,\delta y,\delta z]_2=0,\]
we must set the coefficients of the variations in equation (15) equal to zero:
\[Z\,dy-Y\,dz+lp=0,\qquad X\,dz-Z\,dx+lq=0,\qquad Y\,dx-X\,dy+lr=0.\]
Since \(l\) obviously cannot vanish, it follows that
\[pX+qY+rZ=0,\]
that is, the given surface is perpendicular to the required minimal surface.

\textbf{Problem XV (\S~64).} If we vary \(\mathfrak{C}\), the last terms of the expressions \(J\) and \(K\) vary as well.

\NFolio{K}{280}We first find
\[3(\bar U\,dv-\bar V\,du) =\delta x(z\,dy-y\,dz)\text{\Sic{K-102}} +\delta x^0(z^0\,dy^0-y^0\,dz^0)+\cdots;\]
now along the curve \(\mathfrak{C}\) we have
\[x=x^0,\quad \delta x=\delta x^0,\quad y=y^0,\ldots, \tag{16}\]
but the direction in which the single integral appearing in the difference \(\Delta K\) is to be taken is opposite for the wall and the free surface, since in each case it must go around the direction \(n\) in the positive sense. We must therefore set
\[dx=-dx^0,\qquad dy=-dy^0,\qquad dz=-dz^0, \tag{17}\]
so that the expression above vanishes. Something similar holds for the parts of the expression \(U\,dv-V\,du\) arising from the second and fourth terms of the quantity \(J\); these are
\[\frac{cz^2}{2}(-\delta x\,dy+\delta y\,dx) +\frac{cz^0z^0}{2}(-\delta x^0\,dy^0+\delta y^0\,dx^0),\]
and so by (16), (17) they sum to zero. Thus what remains under the single integral sign in expression (13) is only what comes from the terms multiplied by \(a\) and \(b\):
\[\begin{aligned} &\delta x\{a(y_vZ-z_vY)\,dv-a(z_uY-y_uZ)\,du\\ &\qquad\quad+b(y_v^0Z^0-z_v^0Y^0)\,dv^0 -b(z_u^0Y^0-y_u^0Z^0)\,du^0\}+\cdots\\ &=a\begin{vmatrix} \delta x&\delta y&\delta z\\ dx&dy&dz\\ X&Y&Z \end{vmatrix} +b\begin{vmatrix} \delta x&\delta y&\delta z\\ -dx&-dy&-dz\\ X^0&Y^0&Z^0 \end{vmatrix}. \end{aligned}\]
Now let \(dt\) be an element of arc of the curve \(\mathfrak{C}\), and let \(\nu\) and \(\nu^0\) be those of its normals that are tangent to the wall and the free surface\Sic{K-62}; then we have
\[\cos(\nu x)=Z\frac{dy}{dt}-Y\frac{dz}{dt},\qquad \cos(\nu^0x)=Z^0\frac{dy}{dt}-Y^0\frac{dz}{dt},\ldots,\]
and we can say that the integral
\[\begin{aligned} \int_{\mathfrak{C}}dt\{&a[\delta x\cos(\nu x)+\delta y\cos(\nu y) +\delta z\cos(\nu z)]\\ &-b[\delta x\cos(\nu^0x)+\delta y\cos(\nu^0y) +\delta z\cos(\nu^0z)]\} \end{aligned}\]
must vanish whenever
\[X^0\delta x+Y^0\delta y+Z^0\delta z=0.\]
It follows, for a suitable choice of \(l\), that \NFolio{K}{281}\[\begin{aligned} a\cos(\nu x)-b\cos(\nu^0x)&=lX^0,\\ a\cos(\nu y)-b\cos(\nu^0y)&=lY^0,\\ a\cos(\nu z)-b\cos(\nu^0z)&=lZ^0. \end{aligned}\]
Now the direction \(\nu^0\) is tangent to the fixed wall, so
\[X^0\cos(\nu^0x)+Y^0\cos(\nu^0y)+Z^0\cos(\nu^0z)=0;\]
the previous equations therefore give
\[a\cos(\nu\nu^0)-b=0,\]
that is, the angle of inclination of the free surface to the wall is constant.

\Sect{66}

Let
\[e_{\mathfrak{a}\mathfrak{b}}=e_{\mathfrak{b}\mathfrak{a}}\quad(\mathfrak{a},\mathfrak{b}=1,2,3)\]
be any symmetric system of quantities; if the equations
\[\begin{aligned} e_{\mathfrak{a}1}a+e_{\mathfrak{a}2}b+e_{\mathfrak{a}3}c&=0,\\ e_{\mathfrak{a}1}\alpha+e_{\mathfrak{a}2}\beta+e_{\mathfrak{a}3}\gamma&=0,\quad(\mathfrak{a}=1,2,3) \end{aligned} \tag{18}\]
hold and we set
\[b\gamma-c\beta=\xi,\qquad c\alpha-a\gamma=\eta, \qquad a\beta-b\alpha=\zeta,\]
then, provided at least one of these quantities is nonzero, it follows that
\[e_{\mathfrak{a}1}:e_{\mathfrak{a}2}:e_{\mathfrak{a}3}=\xi:\eta:\zeta,\]
or again
\[\begin{aligned} e_{11}:e_{12}:e_{13}&=\xi^2:\xi\eta:\xi\zeta, &e_{21}:e_{22}:e_{23}&=\eta\xi:\eta^2:\eta\zeta,\\ e_{31}:e_{32}:e_{33}&=\zeta\xi:\zeta\eta:\zeta^2; \end{aligned}\]
there is therefore a finite quantity \(m\) such that the following equations hold:
\[\begin{aligned} e_{11}&=m\xi^2,&e_{12}&=m\xi\eta,&e_{13}&=m\xi\zeta,&e_{22}&=m\eta^2,\\ e_{23}&=m\eta\zeta,&e_{33}&=m\zeta^2. \end{aligned}\]

We apply this general observation to the equations that follow from equations (5) of \S~62 by differentiation with respect to \(x_u,y_u,\ldots z_v\). For brevity we set
\[x_u=a,\quad y_u=b,\quad z_u=c,\quad x_v=\alpha,\quad y_v=\beta,\quad z_v=\gamma;\]
by the assumption in \S~63 about the quantities (6), \(\xi,\eta,\zeta\) do not then all have the value zero. Differentiating equations (5) with respect to \(a\) and \(\alpha\), we get the eight equations \NFolio{K}{282}\[\begin{aligned} 0&=a\Phi_{aa}+b\Phi_{ba}+c\Phi_{ca},\\ \Phi_\alpha&=a\Phi_{a\alpha}+b\Phi_{b\alpha}+c\Phi_{c\alpha},\\ 0&=\alpha\Phi_{aa}+\beta\Phi_{ba}+\gamma\Phi_{ca},\\ 0&=\alpha\Phi_{a\alpha}+\beta\Phi_{b\alpha}+\gamma\Phi_{c\alpha}+\Phi_a,\\ \Phi_a&=\alpha\Phi_{\alpha a}+\beta\Phi_{\beta a}+\gamma\Phi_{\gamma a},\\ 0&=\alpha\Phi_{\alpha\alpha}+\beta\Phi_{\beta\alpha}+\gamma\Phi_{\gamma\alpha},\\ 0&=a\Phi_{\alpha a}+b\Phi_{\beta a}+c\Phi_{\gamma a}+\Phi_\alpha,\\ 0&=a\Phi_{\alpha\alpha}+b\Phi_{\beta\alpha}+c\Phi_{\gamma\alpha}. \end{aligned} \tag{19}\]
To these we add sixteen others, which arise when we simultaneously replace the second subscripts \(a\) and \(\alpha\) by \(b\) and \(\beta\) or by \(c\) and \(\gamma\), and make the same substitutions in the first derivatives that occur. The latter are easy to eliminate; we plainly find the equations
\[\begin{aligned} a(\Phi_{a\alpha}+\Phi_{\alpha a}) +b(\Phi_{b\alpha}+\Phi_{\beta a}) +c(\Phi_{c\alpha}+\Phi_{\gamma a})&=0,\\ \alpha(\Phi_{a\alpha}+\Phi_{\alpha a}) +\beta(\Phi_{b\alpha}+\Phi_{\beta a}) +\gamma(\Phi_{c\alpha}+\Phi_{\gamma a})&=0, \end{aligned}\]
from which four more of the same kind follow by the substitutions indicated above. The six equations so obtained form a system of the form (18) if we give the quantities \(e_{\mathfrak{a}\mathfrak{b}}\) the following values:
\[\begin{array}{ccc} 2\Phi_{a\alpha},&\Phi_{b\alpha}+\Phi_{\beta a},&\Phi_{c\alpha}+\Phi_{\gamma a},\\ \Phi_{a\beta}+\Phi_{\alpha b},&2\Phi_{b\beta},&\Phi_{c\beta}+\Phi_{\gamma b},\\ \Phi_{a\gamma}+\Phi_{\alpha c},&\Phi_{b\gamma}+\Phi_{\beta c},&2\Phi_{c\gamma}. \end{array}\]
Thus by our general observation above, if we introduce the values
\[\xi=X\sqrt{EG-F^2},\ldots,\]
it follows that a certain quantity \(\Phi_{12}\) satisfies the following equations:
\[\begin{aligned} \Phi_{a\alpha}&=\Phi_{12}X^2, &\Phi_{b\alpha}+\Phi_{\beta a}&=2\Phi_{12}XY, &\Phi_{c\alpha}+\Phi_{\gamma a}&=2\Phi_{12}XZ,\\ \Phi_{a\beta}+\Phi_{\alpha b}&=2\Phi_{12}YX, &\Phi_{b\beta}&=\Phi_{12}Y^2, &\Phi_{c\beta}+\Phi_{\gamma b}&=2\Phi_{12}YZ,\\ \Phi_{a\gamma}+\Phi_{\alpha c}&=2\Phi_{12}ZX, &\Phi_{b\gamma}+\Phi_{c\beta}\text{\Sic{K-63}}&=2\Phi_{12}ZY, &\Phi_{c\gamma}&=\Phi_{12}Z^2. \end{aligned}\]

The equations (19) and those derived from them that are free of first derivatives of the function \(\Phi\), twelve in all, likewise fall into two systems of the form (18), in which the quantities \(e_{\mathfrak{a}\mathfrak{b}}\) are replaced by one or the other of the following two systems of quantities:
\[\begin{array}{ccc@{\qquad}ccc} \Phi_{aa},&\Phi_{ab},&\Phi_{ac},& \Phi_{\alpha\alpha},&\Phi_{\alpha\beta},&\Phi_{\alpha\gamma},\\ \Phi_{ba},&\Phi_{bb},&\Phi_{bc},& \Phi_{\beta\alpha},&\Phi_{\beta\beta},&\Phi_{\beta\gamma},\\ \Phi_{ca},&\Phi_{cb},&\Phi_{cc};& \Phi_{\gamma\alpha},&\Phi_{\gamma\beta},&\Phi_{\gamma\gamma}. \end{array}\]
\NFolio{K}{283}There are therefore quantities \(\Phi_{11},\Phi_{22}\) such that the following equations hold:
\[\begin{aligned} \Phi_{aa}&=\Phi_{11}X^2,&\Phi_{ab}&=\Phi_{11}XY,& \Phi_{ac}&=\Phi_{11}XZ,&\Phi_{bb}&=\Phi_{11}Y^2,\\ \Phi_{bc}&=\Phi_{11}YZ,&\Phi_{cc}&=\Phi_{11}Z^2, \end{aligned}\]
\[\begin{aligned} \Phi_{\alpha\alpha}&=\Phi_{22}X^2,&\Phi_{\beta\beta}&=\Phi_{22}Y^2,& \Phi_{\gamma\gamma}&=\Phi_{22}Z^2,&\Phi_{\beta\gamma}&=\Phi_{22}YZ,\\ \Phi_{\gamma\alpha}&=\Phi_{22}ZX,&\Phi_{\alpha\beta}&=\Phi_{22}XY. \end{aligned}\]
Using the identity
\[X^2+Y^2+Z^2=1,\]
we can plainly conclude from some of these equations and the analogous equations above that
\[\begin{aligned} \Phi_{11}&=\Phi_{aa}+\Phi_{bb}+\Phi_{cc}, &\Phi_{22}&=\Phi_{\alpha\alpha}+\Phi_{\beta\beta}+\Phi_{\gamma\gamma},\\ \Phi_{12}&=\Phi_{a\alpha}+\Phi_{b\beta}+\Phi_{c\gamma}. \end{aligned} \tag{20}\]

\textbf{Example.} If, as in Problem XIV, we set
\[\Phi=\sqrt{EG-F^2},\]
equations (10) directly give
\[\begin{aligned} \frac{\partial^2\Phi}{\partial x_u^2}=\Phi_{aa} &=\frac{y_v^2+z_v^2}{\Phi} -\frac{(y_vZ-z_vY)^2}{\Phi},\\ \frac{\partial^2\Phi}{\partial x_u\partial x_v}=\Phi_{a\alpha} &=\frac{-y_uy_v-z_uz_v}{\Phi} +\frac{(y_vZ-z_vY)(y_uZ-z_uY)}{\Phi},\\ \frac{\partial^2\Phi}{\partial x_v^2}=\Phi_{\alpha\alpha} &=\frac{y_u^2+z_u^2}{\Phi} -\frac{(y_uZ-z_uY)^2}{\Phi}. \end{aligned}\]
In each of these expressions, cycle the letters \(x,y,z\) and \(X,Y,Z\) together; this gives \(\Phi_{bb},\Phi_{cc}\), \(\Phi_{b\beta},\Phi_{c\gamma}\), \(\Phi_{\beta\beta},\Phi_{\gamma\gamma}\), and equations (20) give
\[\Phi_{11}=\frac{G}{\sqrt{EG-F^2}},\qquad \Phi_{12}=\frac{-F}{\sqrt{EG-F^2}},\qquad \Phi_{22}=\frac{E}{\sqrt{EG-F^2}}.\]

The quantities \(\Phi_{11},\Phi_{12},\Phi_{22}\) plainly depend on the choice of the system of variables \(u,v\), but they have certain properties independent of it. In particular, if the form
\[\psi=\Phi_{11}h^2+2\Phi_{12}hk+\Phi_{22}k^2\]
is definite, then, as we shall show, the same is true of the corresponding form \(\psi^0\) found by starting from a different system of independent variables \(r,s\). For if, for example, \(X\) does not vanish, the form \(\psi\) is definite if and only if the same is true of the form
\[\theta=\Phi_{aa}h^2+2\Phi_{a\alpha}hk+\Phi_{\alpha\alpha}k^2=X^2\psi;\]
if we now set \NFolio{K}{284}\[\frac{\partial x}{\partial r}=l,\quad \frac{\partial y}{\partial r}=m,\quad \frac{\partial z}{\partial r}=n,\quad \frac{\partial x}{\partial s}=\lambda,\quad \frac{\partial y}{\partial s}=\mu,\quad \frac{\partial z}{\partial s}=\nu,\]
we have
\[l=au_r+\alpha v_r,\qquad \lambda=au_s+\alpha v_s\]
and two\Sic{K-103} similar equations which, however, do not contain \(a\) and \(\alpha\), and by assumption (1) for the function \(\Phi\) the identity
\[\Phi(x,y,z,a,b,c,\alpha,\beta,\gamma) =\Phi(x,y,z,l,m,n,\lambda,\mu,\nu) \frac{\partial(r,s)}{\partial(u,v)}\]
holds, or more briefly,
\[\Phi=\Phi^0\cdot\rho.\]
Since the quantities \(a\) and \(\alpha\) enter \(\Phi^0\) only in the arguments \(l,\lambda\), it follows that
\[\begin{aligned} \Phi_a &=\left(\Phi_l^0\frac{\partial l}{\partial a} +\Phi_\lambda^0\frac{\partial\lambda}{\partial a}\right)\rho =\rho(\Phi_l^0u_r+\Phi_\lambda^0u_s),\\ \Phi_{aa} &=\rho\left(\Phi_{ll}^0u_r^2+2\Phi_{l\lambda}^0u_ru_s +\Phi_{\lambda\lambda}^0u_s^2\right),\\ \Phi_{a\alpha} &=\rho\left(\Phi_{ll}^0u_rv_r +\Phi_{l\lambda}^0(u_rv_s+u_sv_r) +\Phi_{\lambda\lambda}^0u_sv_s\right),\\ \Phi_{\alpha\alpha} &=\rho\left(\Phi_{ll}^0v_r^2+2\Phi_{l\lambda}^0v_rv_s +\Phi_{\lambda\lambda}^0v_s^2\right). \end{aligned}\]
The form \(\theta\) is thus identical to the form
\[\rho\left(\Phi_{ll}^0h_0^2+2\Phi_{l\lambda}\text{\Sic{K-64}}h_0k_0 +\Phi_{\lambda\lambda}^0k_0^2\right)=\rho\theta^0\]
if we set
\[h_0=u_rh+v_rk,\qquad k_0=u_sh+v_sk,\]
and the forms \(\theta\) and \(\theta^0\) are always definite together. But the latter differs from the form \(\psi^0\) only by a positive factor, which proves our assertion. The signs of \(\psi\) and \(\psi^0\) are the same or different according as the functional determinant \(\rho\) is positive or negative.

\Sect{67}

As we already used in \S~28, in the Taylor expansion of a function \(f(x+h,y+k,\ldots)\) twice the sum of the terms quadratic in \(h,k,\ldots\) comes from the linear terms by applying the operation
\[h\frac{\partial}{\partial x}+k\frac{\partial}{\partial y}+\cdots\]
\NFolio{K}{285}and treating \(h,k,\ldots\) as constant under it. The corresponding operation for the Taylor expansion of the quantity
\[\Phi(x+\delta x,y+\delta y,z+\delta z,x_u+\delta x_u,\ldots) \tag{21}\]
is plainly
\[\delta x\frac{\partial}{\partial x}+\cdots +\delta x_u\frac{\partial}{\partial x_u}+\cdots,\]
and is thus identical with the operation \(\delta\) itself, so that twice the sum of the terms quadratic in the variations in expression (21) can be written
\[\delta(\delta\Phi) =\delta(\Phi_x\delta x+\cdots+\Phi_{x_u}\delta x_u+\cdots),\]
with
\[\delta(\delta x)=\delta(\delta x_u)=\cdots=0.\]
We denote this expression by \(\delta^2\Phi\) and call it the second variation of \(\Phi\), and its double integral over the surface \(\mathfrak{S}\) the second variation of the integral \(J\), setting
\[\delta^2J=\iint_{\mathfrak{S}}\delta^2\Phi\,du\,dv =\iint_{\mathfrak{S}}\delta(\delta\Phi)\,du\,dv; \tag{22}\]
we then plainly have
\[\Delta J=\delta J+\frac12\delta^2J +\iint_{\mathfrak{S}}du\,dv\,[\delta x,\ldots,\delta z_v]_3.\]
Now the sign \(\delta\) commutes with integration and differentiation with respect to \(u\) and \(v\); applying this observation to the outer sign \(\delta\) on the right in formula (22), we find
\[\delta^2J=\delta\iint\delta\Phi\,du\,dv =\delta(\delta J),\]
and since by \S~63 we can write
\[\delta J=\int_{\mathfrak{C}}(U\,dv-V\,du) +\iint_{\mathfrak{S}}du\,dv\,(P\delta x+Q\delta y+R\delta z), \tag{23}\]
the formula
\[\delta^2J=\int_{\mathfrak{C}}(\delta U\,dv-\delta V\,du) +\iint_{\mathfrak{S}}du\,dv\, (\delta P\delta x+\delta Q\delta y+\delta R\delta z)\]
follows, as is easily verified by calculation. If the quantities \(\delta x,\delta y,\delta z\) vanish along the boundary line \(\mathfrak{C}\), the same is true of \(\delta U\) and \(\delta V\), since every term of these expressions contains one of those three variations as a factor, and what remains is
\[\delta^2J=\iint_{\mathfrak{S}}du\,dv\, (\delta P\delta x+\delta Q\delta y+\delta R\delta z).\]

\NFolio{K}{286}We recast this expression under the assumption
\[\delta x=X\omega,\qquad \delta y=Y\omega,\qquad \delta z=Z\omega; \tag{24}\]
by analogy with the notion introduced in \S~24, such a variation is called a \emph{normal variation}. In such a variation the line joining the points \((x,y,z)\) and \((x+\delta x,y+\delta y,z+\delta z)\) meets the surface \(\mathfrak{S}\) at right angles, and the distance between the two points is \(\pm\omega\) according as the direction from the first point to the second agrees with the normal \(n\) or is opposite to it. If then \(\delta x,\delta y,\delta z\) vanish on the boundary line, so does \(\omega\). With the notation
\[\Omega=X\delta P+Y\delta Q+Z\delta R,\]
we therefore have
\[\delta^2J=\iint_{\mathfrak{S}}\Omega\omega\,du\,dv. \tag{25}\]
As is easy to see, the expression \(\Omega\) is linear and homogeneous in the quantity \(\omega\) and its first and second derivatives. If we impose on \(\omega\) the partial differential equation
\[\Omega=0, \tag{26}\]
then, when the surface under consideration is an extremal, formulas (23) and (25) give
\[\Delta J=\iint_{\mathfrak{S}}du\,dv\,[\omega,\omega_u,\omega_v]_3.\]
So if the boundary curve \(\mathfrak{C}\) is defined by the vanishing of an integral of equation (25)\Sic{K-65}, then, since \(-\omega\) is also a solution of this equation, we must in general expect \(\Delta J\) to take both positive and negative values. Thus a piece of extremal surface in general no longer gives an extremum of the integral \(J\) if it contains a closed curve along which a particular integral of equation (26) vanishes.

To put the latter in a clearer form, we differentiate equations (24), and so get
\[\begin{aligned} \delta a&=\omega_uX+\omega X_u,& \delta b&=\omega_uY+\omega Y_u,& \delta c&=\omega_uZ+\omega Z_u,\\ \delta\alpha&=\omega_vX+\omega X_v,& \delta\beta&=\omega_vY+\omega Y_v,& \delta\gamma&=\omega_vZ+\omega Z_v. \end{aligned}\]

Next we introduce a shorter notation for linear expressions of three terms whose arguments are \(\delta x,\delta y,\delta z\) or \(X,Y,Z\) or the derivatives of one of these sets of quantities with respect to \(u\) or \(v\); the coefficients are chiefly second derivatives of \(\Phi\). We denote such a trinomial by \NFolio{K}{287}its first term in brackets, and stipulate that in all the coefficients of a trinomial the first subscript of \(\Phi\) is always the same, while the second runs through the values \(x,y,z\) or \(a,b,c\) or \(\alpha,\beta,\gamma\). For example,
\[\begin{aligned} [\Phi_{a\alpha}\delta x]&=\Phi_{a\alpha}\delta x+\Phi_{a\beta}\delta y +\Phi_{a\gamma}\delta z,\\ [\Phi_{\beta a}X_u]&=\Phi_{\beta a}X_u+\Phi_{\beta b}Y_u +\Phi_{\beta c}Z_u. \end{aligned}\]
In the same way we can represent trinomials whose coefficients come from those considered so far by differentiation with respect to \(u\) or \(v\), for example
\[\left[\frac{\partial\Phi_{a\alpha}}{\partial u}X\right] =\frac{\partial\Phi_{a\alpha}}{\partial u}X +\frac{\partial\Phi_{a\beta}}{\partial u}Y +\frac{\partial\Phi_{a\gamma}}{\partial u}Z.\]
Plainly, the second subscript of \(\Phi\) inside the brackets can only be \(a\) or \(x\) or \(\alpha\), whereas the first can denote any of the nine arguments appearing in \(\Phi\).

In this notation, since
\[P=\Phi_x-\frac{\partial\Phi_a}{\partial u} -\frac{\partial\Phi_\alpha}{\partial v},\]
the equation
\[\begin{aligned} \delta P={}&[\Phi_{xx}\delta x]+[\Phi_{xa}\delta a] +[\Phi_{x\alpha}\delta\alpha]\\ &-\frac{\partial}{\partial u} \{[\Phi_{ax}\delta x]+[\Phi_{aa}\delta a] +[\Phi_{a\alpha}\delta\alpha]\}\\ &-\frac{\partial}{\partial v} \{[\Phi_{\alpha x}\delta x]+[\Phi_{\alpha a}\delta a] +[\Phi_{\alpha\alpha}\delta\alpha]\} \end{aligned}\]
holds; we get the quantities \(\delta Q\) and \(\delta R\) from it by simultaneously replacing the letters \(x,a,\alpha\) in the first subscripts by \(y,b,\beta\) or by \(z,c,\gamma\), leaving everything else unchanged. We look first at the terms that give the trinomials
\[[\Phi_{xa}\delta a]-\frac{\partial}{\partial u}[\Phi_{ax}\delta x]. \tag{27}\]
Plainly
\[\frac{\partial}{\partial u}[\Phi_{ax}\delta x] =\left[\frac{\partial\Phi_{ax}}{\partial u}\delta x\right] +[\Phi_{ax}\delta a];\]
if, then, we leave out terms that contain the factor \(\omega\) after substitution (24), the expressions (27) and their analogues in \(\delta Q\) and \(\delta R\) contribute to the sum \(\Omega\) the expression
\[\begin{aligned} X\{[\Phi_{xa}\delta a]-[\Phi_{ax}\delta a]\} &+Y\{[\Phi_{ya}\delta a]-[\Phi_{bx}\delta a]\}\\ &+Z\{[\Phi_{za}\delta a]-[\Phi_{cx}\delta a]\}, \end{aligned}\]
or, setting aside again the terms with the factor \(\omega\), \NFolio{K}{288}\[\omega_u\{X([\Phi_{xa}X]-[\Phi_{ax}X]) +Y([\Phi_{ya}X]-[\Phi_{bx}X]) +Z([\Phi_{za}X]-[\Phi_{cx}X])\}.\]
This expression vanishes, since, for example, \(X^2\) and \(XY\) carry the factors
\[\Phi_{xa}-\Phi_{ax},\qquad \Phi_{xb}-\Phi_{ay}+\Phi_{ya}-\Phi_{bx},\]
whose value is zero. Thus the terms (27), and likewise the terms
\[[\Phi_{x\alpha}\delta\alpha] -\frac{\partial}{\partial v}[\Phi_{\alpha x}\delta x],\]
together with their analogues in \(\delta Q\) and \(\delta R\), contribute to \(\Omega\) a term containing \(\omega\) multiplied by a quantity independent of \(\omega\). The same is true of the terms \([\Phi_{xx}\delta x],[\Phi_{yx}\delta x],[\Phi_{zx}\delta x]\); we can therefore set
\[\begin{aligned} \Omega-\omega(\cdots)={}&-X\Biggl\{ \frac{\partial}{\partial u}([\Phi_{aa}\delta a]+[\Phi_{a\alpha}\delta\alpha]) +\frac{\partial}{\partial v}([\Phi_{\alpha a}\delta a]+[\Phi_{\alpha\alpha}\delta\alpha])\Biggr\}\\ &-Y\Biggl\{ \frac{\partial}{\partial u}([\Phi_{ba}\delta a]+[\Phi_{b\alpha}\delta\alpha]) +\frac{\partial}{\partial v}([\Phi_{\beta a}\delta a]+[\Phi_{\beta\alpha}\delta\alpha])\Biggr\}\\ &-Z\Biggl\{ \frac{\partial}{\partial u}([\Phi_{ca}\delta a]+[\Phi_{c\alpha}\delta\alpha]) +\frac{\partial}{\partial v}([\Phi_{\gamma a}\delta a]+[\Phi_{\gamma\alpha}\delta\alpha])\Biggr\}. \end{aligned}\]
Using equations (24), we find that the factor of \(-X\) becomes
\[\begin{aligned} &\frac{\partial}{\partial u}\{\omega[\Phi_{aa}X_u] +\omega_u[\Phi_{aa}X]+\omega[\Phi_{a\alpha}X_v] +\omega_v[\Phi_{a\alpha}X]\}\\ &\quad+\frac{\partial}{\partial v}\{\omega[\Phi_{\alpha a}X_u] +\omega_u[\Phi_{\alpha a}X]+\omega[\Phi_{\alpha\alpha}X_v] +\omega_v[\Phi_{\alpha\alpha}X]\}. \end{aligned}\]
But the definition of the quantity \(\Phi_{11}\) (\S~66) gives
\[\begin{aligned} [\Phi_{aa}X_u]&=\Phi_{11}(X^2X_u+XYY_u+XZZ_u)=0;\\ [\Phi_{aa}X]&=\Phi_{11}(X^3+XY^2+XZ^2)=\Phi_{11}X; \end{aligned}\]
in the same way we get
\[[\Phi_{\alpha\alpha}X_v]=0,\qquad [\Phi_{\alpha\alpha}X]=\Phi_{22}X.\]
The factor of \(-X\) is thus \NFolio{K}{289}\[\begin{aligned} &\frac{\partial}{\partial u}\{\Phi_{11}\omega_uX +\omega[\Phi_{a\alpha}X_v]+\omega_v[\Phi_{a\alpha}X]\}\\ &\quad+\frac{\partial}{\partial v}\{\Phi_{22}\omega_vX +\omega[\Phi_{\alpha a}X_u]+\omega_u[\Phi_{\alpha a}X]\}. \end{aligned} \tag{28}\]
Further, by \S~66 we have the identity
\[[\Phi_{a\alpha}X]+[\Phi_{\alpha a}X]=2\Phi_{12}X;\]
expression (28) can thus be written as follows:
\[\begin{aligned} &X(\Phi_{11}\omega_{uu}+2\Phi_{12}\omega_{uv} +\Phi_{22}\omega_{vv})\\ &\quad+\omega_u\left\{[\Phi_{a\alpha}X_v] +\frac{\partial}{\partial v}[\Phi_{\alpha a}X] +\frac{\partial(\Phi_{11}X)}{\partial u}\right\}\\ &\quad+\omega_v\left\{[\Phi_{\alpha a}X_u] +\frac{\partial}{\partial u}[\Phi_{a\alpha}X] +\frac{\partial(\Phi_{22}X)}{\partial v}\right\} +\omega(\cdots). \end{aligned}\]
A further simplification comes from the identity
\[\begin{aligned} [\Phi_{a\alpha}X_v]+[\Phi_{\alpha a}X_v] &=2\Phi_{a\alpha}X_v+(\Phi_{a\beta}+\Phi_{\alpha b})Y_v +(\Phi_{\alpha\gamma}\text{\Sic{K-66}}+\Phi_{\alpha c})Z_v\\ &=2\Phi_{12}(X^2X_v+XYY_v+XZZ_v)=0 \end{aligned}\]
and the analogous identity
\[[\Phi_{a\alpha}X_u]+[\Phi_{\alpha a}X_u]=0;\]
the factor of \(-X\omega_u\) thus becomes simply
\[\left[\frac{\partial\Phi_{\alpha a}}{\partial v}X\right] +\frac{\partial(\Phi_{11}X)}{\partial u},\]
and in the entire expression \(\Omega\) the factor of \(\omega_u\) is
\[\begin{aligned} &-X\frac{\partial(\Phi_{11}X)}{\partial u} -Y\frac{\partial(\Phi_{11}Y)}{\partial u} -Z\frac{\partial(\Phi_{11}Z)}{\partial u}\\ &\quad-X\left[\frac{\partial\Phi_{\alpha a}}{\partial v}X\right] -Y\left[\frac{\partial\Phi_{\beta a}}{\partial v}X\right] -Z\left[\frac{\partial\Phi_{\gamma a}}{\partial v}X\right]\\ &=-\frac{\partial\Phi_{11}}{\partial u} -\Biggl\{\frac{\partial\Phi_{\alpha a}}{\partial v}X^2 +\frac{\partial\Phi_{\beta b}}{\partial v}Y^2 +\frac{\partial\Phi_{\gamma c}}{\partial v}Z^2\\ &\qquad+\frac{\partial(\Phi_{\alpha b}+\Phi_{\beta a})}{\partial v}XY +\frac{\partial(\Phi_{\alpha c}+\Phi_{\gamma a})}{\partial v}XZ +\frac{\partial(\Phi_{\beta c}+\Phi_{\gamma b})}{\partial v}YZ\Biggr\}. \end{aligned}\]
Using the definition of the quantities \(\Phi_{11},\Phi_{12}\), we can write this quantity as
\[\begin{aligned} &-\frac{\partial\Phi_{11}}{\partial u} -\left(\frac{\partial(\Phi_{12}X^2)}{\partial v}X^2 +2\frac{\partial(\Phi_{12}XY)}{\partial v}XY+\cdots\right)\\ &=-\frac{\partial\Phi_{11}}{\partial u} -\frac{\partial\Phi_{12}}{\partial v}(X^2+Y^2+Z^2)^2\\ &\qquad-2\Phi_{12}(X^2+Y^2+Z^2)(XX_v+YY_v+ZZ_v)\\ &=-\frac{\partial\Phi_{11}}{\partial u} -\frac{\partial\Phi_{12}}{\partial v}. \end{aligned}\]
\NFolio{K}{290}Similarly, the factor of \(\omega_v\) is
\[-\frac{\partial\Phi_{21}}{\partial u} -\frac{\partial\Phi_{22}}{\partial v},\]
and we get finally
\[\begin{aligned} \Omega={}&\omega(\cdots) -\omega_u\left(\frac{\partial\Phi_{11}}{\partial u} +\frac{\partial\Phi_{12}}{\partial v}\right) -\omega_v\left(\frac{\partial\Phi_{12}}{\partial u} +\frac{\partial\Phi_{22}}{\partial v}\right)\\ &-\Phi_{11}\omega_{uu}-2\Phi_{12}\omega_{uv}-\Phi_{22}\omega_{vv}\\ ={}&\Phi_0\omega -\frac{\partial}{\partial u}(\Phi_{11}\omega_u+\Phi_{12}\omega_v) -\frac{\partial}{\partial v}(\Phi_{12}\omega_u+\Phi_{22}\omega_v). \end{aligned} \tag{29}\]
The explicit expression for \(\Phi_0\) can readily be read off from the calculation. We get it from the original expression
\[\begin{aligned} \Omega={}&X\left(\delta\Phi_x -\frac{\partial\delta\Phi_a}{\partial u} -\frac{\partial\delta\Phi_\alpha}{\partial v}\right) +Y\left(\delta\Phi_y -\frac{\partial\delta\Phi_b}{\partial u} -\frac{\partial\delta\Phi_\beta}{\partial v}\right)\\ &+Z\left(\delta\Phi_z -\frac{\partial\delta\Phi_c}{\partial u} -\frac{\partial\delta\Phi_\gamma}{\partial v}\right) \end{aligned}\]
by replacing \(\delta x,\delta y,\delta z,\delta a, \delta b,\delta c,\delta\alpha,\delta\beta,\delta\gamma\) by \(X,Y,Z,X_u,Y_u,Z_u,X_v,Y_v,Z_v\) before carrying out the differentiation with respect to \(u\) and \(v\).

\textbf{Example.} To compute \(\Phi_0\) in Problem XIV, we first note that the identity
\[x_uX+y_uY+z_uZ=0\]
gives, in the present normal variation,
\[x_u\delta X+y_u\delta Y+z_u\delta Z +X(X\omega_u+\omega X_u)+\cdots=0,\]
or
\[x_u\delta X+y_u\delta Y+z_u\delta Z=-\omega_u;\]
similarly we get the equation
\[x_v\delta X+y_v\delta Y+z_v\delta Z=-\omega_v.\]
From these and the identity
\[X\delta X+Y\delta Y+Z\delta Z=0\]
it follows that none of the terms in the quantities \(\delta X,\delta Y,\delta Z\) or their derivatives with respect to \(u,v\) contains the factor \(\omega\); rather, they are homogeneous and linear in the derivatives of this quantity. The coefficient of \(\omega\) in the expression \(\Omega\) is therefore the same as in the enlarged expression
\[\Omega+P\delta X+Q\delta Y+R\delta Z=\delta(PX+QY+RZ). \tag{30}\]
Now under the assumption made about the form of \(\Phi\), we have the identity (\S~64) \NFolio{K}{291}\[PX+QY+RZ= \begin{vmatrix}X&Y&Z\\x_u&y_u&z_u\\X_v&Y_v&Z_v\end{vmatrix} -\begin{vmatrix}X&Y&Z\\x_v&y_v&z_v\\X_u&Y_u&Z_u\end{vmatrix};\]
the right-hand side of equation (30) therefore consists of six determinants which come from the displayed determinants by prefixing the sign \(\delta\) each time to the entries in one row. But because of the form of the variations \(\delta X,\delta X_u,\delta X_v,\ldots\), only the following two terms from these determinants contain the factor \(\omega\):
\[\begin{aligned} &\begin{vmatrix}X&Y&Z\\ \delta x_u&\delta y_u&\delta z_u\\X_v&Y_v&Z_v\end{vmatrix} -\begin{vmatrix}X&Y&Z\\ \delta x_v&\delta y_v&\delta z_v\\X_u&Y_u&Z_u\end{vmatrix}\\ &=\begin{vmatrix}X&\cdots\\ \omega X_u+X\omega_u&\cdots\\X_v&\cdots\end{vmatrix} -\begin{vmatrix}X&\cdots\\ \omega X_v+X\omega_v&\cdots\\X_u&\cdots\end{vmatrix}\\ &=2\omega\begin{vmatrix}X&Y&Z\\X_u&Y_u&Z_u\\X_v&Y_v&Z_v\end{vmatrix}, \end{aligned}\]
and finally we get
\[\begin{aligned} \Phi_0&=2\sum\!\pm XY_uZ_v,\\ \Omega&=2\omega\sum\!\pm XY_uZ_v -\frac{\partial}{\partial u}\left( \frac{G\omega_u-F\omega_v}{\sqrt{EG-F^2}}\right)\\ &\qquad-\frac{\partial}{\partial v}\left( \frac{-F\omega_u+E\omega_v}{\sqrt{EG-F^2}}\right). \end{aligned}\]

Let the surface for which the quantity \(\Omega\) is formed now be specifically an extremal, that is, a minimal surface, which we have not assumed so far. On such a surface we can choose the variables \(u,v\) so that
\[F=0,\qquad E=G,\qquad \frac{X\pm Yi}{1-Z}=u\pm vi,\]
\[X=\frac{2u}{1+u^2+v^2},\qquad Y=\frac{2v}{1+u^2+v^2},\qquad Z=\frac{u^2+v^2-1}{1+u^2+v^2};\]
following Bonnet and Weierstrass, we see that this follows easily from the vanishing of the mean curvature. In these variables expression (29) takes the following special form:
\[\Omega=-\frac{8\omega}{(1+u^2+v^2)^2} -\frac{\partial^2\omega}{\partial u^2} -\frac{\partial^2\omega}{\partial v^2}.\]
\NFolio{K}{292}If, then, a closed line \(\omega=0\) lies inside a piece of minimal surface, and \(\omega\) satisfies the equation
\[\frac{\partial^2\omega}{\partial u^2} +\frac{\partial^2\omega}{\partial v^2} +\frac{8\omega}{(1+u^2+v^2)^2}=0,\]
then in general the piece of minimal surface will no longer give a minimum of area.

\Sect{68}

Since the function \(\Phi\) is regular for every set of values \(x,y,\ldots,z_v\) attained on the surface \(\mathfrak{S}\), we can expand the quantity
\[\Phi(x+\delta x,y+\delta y,\ldots,z_v+\delta z_v)\]
in a Taylor series, writing out the terms of first and second degree in the variations and collecting the terms of higher degree, by Lagrange's remainder formula, in an expression
\[\rho(\delta x,\ldots,\delta x_u,\ldots,\delta z_v)\]
which is a cubic form in the nine variations. Its coefficients are certain derivatives of \(\Phi\), formed for a set of values
\[x+\theta\delta x,\ldots,x_u+\theta\delta x_u,\ldots, z_v+\theta\delta z_v\]
in which \(\theta\) lies between the limits 0 and 1; since the derivatives of the function \(\Phi\) on the surface \(\mathfrak{S}\) are finite and continuous, the absolute values of the coefficients of the form \(\rho\) are below a positive bound independent of the choice of the surface element under consideration. The same holds for the coefficients of the cubic form in the arguments \(\omega,\omega_u,\omega_v\) into which \(\rho\) passes under the normal variation
\[\delta x=\omega X,\qquad \delta y=\omega Y,\qquad \delta z=\omega Z. \tag{31}\]
Now if \(\omega,\omega_u,\omega_v\) do not all vanish at once, the quantities
\[\frac{\omega\omega_u}{\omega^2+\omega_u^2+\omega_v^2},\qquad \frac{\omega\omega_v}{\omega^2+\omega_u^2+\omega_v^2},\qquad \frac{\omega_u\omega_v}{\omega^2+\omega_u^2+\omega_v^2}\]
belong to the interval from \(-1\) to \(+1\), so we can take the quantity
\[\frac{\rho}{\omega^2+\omega_u^2+\omega_v^2}\]
to be a linear form in the arguments \(\omega,\omega_u,\omega_v\), whose coefficients lie between finite bounds independent of \(\omega\). \NFolio{K}{293}The absolute value of this expression therefore becomes infinitely small with \(\varepsilon\) under the assumption
\[|\omega|<\varepsilon,\qquad |\omega_u|<\varepsilon,\qquad |\omega_v|<\varepsilon. \tag{32}\]

Now let \(\varphi(\omega,\omega_u,\omega_v)\) be a definite quadratic form with finite and continuous coefficients over the whole surface \(\mathfrak{S}\). Then for any values of \(\omega,\omega_u,\omega_v\) not all zero the inequality
\[\left|\frac{\varphi(\omega,\omega_u,\omega_v)} {\omega^2+\omega_u^2+\omega_v^2}\right|>\gamma\]
holds, where the right-hand side is a positive quantity independent of \(u,v,\omega\). It follows that the quantity
\[\frac{\varphi(\omega,\omega_u,\omega_v)+\rho} {\omega^2+\omega_u^2+\omega_v^2}\]
has the sign of the form \(\varphi\) under assumption (32), provided \(\varepsilon\) is taken small enough. The numerator of this expression therefore never has a sign different from that of the form \(\varphi\), even if the quantities \(\omega,\omega_u,\omega_v\) are allowed to vanish together.

We use this general argument to determine the sign of the quantity \(\Delta J\) in the normal variation (31). For by \S~67 we have
\[\begin{aligned} \Delta J &=\iint_{\mathfrak{S}}du\,dv \left\{\tfrac12\delta^2\Phi+[\delta x,\ldots,\delta z_v]_3\right\}\\ &=\iint_{\mathfrak{S}}du\,dv\left\{\tfrac12\omega\Omega+\rho\right\}; \end{aligned}\]
if \(\omega\) now vanishes on the boundary of the surface \(\mathfrak{S}\), integration by parts using expression (29) gives
\[\delta^2J=\iint_{\mathfrak{S}}\Omega\omega\,du\,dv =\iint_{\mathfrak{S}}du\,dv \left\{\Phi_0\omega^2+\psi(\omega_u,\omega_v)\right\}, \tag{33}\]
where we have set
\[\psi(h,k)=\Phi_{11}h^2+2\Phi_{12}hk+\Phi_{22}k^2;\]
it follows that
\[2\Delta J=\iint_{\mathfrak{S}}du\,dv \left\{\Phi_0\omega^2+\psi(\omega_u,\omega_v)+2\rho\right\}.\]
Moreover, for \(\omega\) as assumed, the equation \NFolio{K}{294}\[\iint_{\mathfrak{S}}du\,dv \left(\frac{\partial(\alpha\omega^2)}{\partial u} +\frac{\partial(\beta\omega^2)}{\partial v}\right)=0\]
holds for any functions \(\alpha\) and \(\beta\) of \(u\) and \(v\) that are continuous on the surface \(\mathfrak{S}\) and have continuous first derivatives there; adding the last two equations, we therefore get
\[2\Delta J=\iint_{\mathfrak{S}}du\,dv [\theta(\omega,\omega_u,\omega_v)+2\rho] =\delta^2J+2\iint_{\mathfrak{S}}\rho\,du\,dv, \tag{34}\]
with the notation
\[\theta(h,k,l)=(\Phi_0+\alpha_u+\beta_v)h^2 +2\alpha hk+2\beta hl+\psi(k,l).\]
Thus if we can choose the functions \(\alpha\) and \(\beta\) so that the form \(\theta\) is definite over the whole surface \(\mathfrak{S}\), then \(\Delta J\) has a fixed sign. We have thus derived a criterion for the attainment of an extremum, which we shall name after Brunacci. The same criterion applies also to isoperimetric problems; for if we have a normal variation in which, in the notation of \S~64, the quantity \(\Delta K\) vanishes, then
\[\Delta J=\Delta(J+\lambda K),\qquad \delta(J+\lambda K)=0,\]
and formula (34) remains valid if on the right we replace \(\Phi\) by \(\Phi+\lambda\Psi\).

The extremum secured by a fixed sign of the quantity \(\Delta J\) under the assumptions we have made is of a special kind and is akin to the weak extremum of \S~17. We compare the surface \(\mathfrak{S}\) with all those that arise from it by a sufficiently small normal variation, that is, by displacing each point in the normal direction; not only the size of the displacement but also the absolute values of its derivatives with respect to \(u\) and \(v\) stay below a certain bound. These latter quantities, incidentally, need only have such properties that the integrals over the surface \(\mathfrak{S}\) of integral rational functions of \(\omega,\omega_u,\omega_v\) still make sense and can be transformed by the usual rules of integral calculus, in particular by integration by parts. An extremum as defined here is enough for many applications, especially in mechanics; besides, it should not be hard to show that a normal variation of the kind considered gives every surface that \NFolio{K}{295}differs sufficiently little from \(\mathfrak{S}\) in its points and tangent planes.

To put Brunacci's condition in a form fit for use, we start from the fact that the form \(\psi(k,l)\) must plainly be definite if the condition is to be satisfied. Then
\[\Phi_{11}\Phi_{22}-\Phi_{12}^{2}>0,\]
and the form \(\theta(h,k,l)\) is likewise definite if its determinant has the sign of the form \(\psi\). To achieve this, we can set down the equation
\[\begin{aligned} &(\Phi_{11}\Phi_{22}-\Phi_{12}^{2}) (\Phi_0+\alpha_u+\beta_v)-\Phi_{11}\beta^2 +2\Phi_{12}\alpha\beta-\Phi_{22}\alpha^2\\ &=\gamma (\Phi_{11}\Phi_{22}-\Phi_{12}^{2}), \end{aligned}\]
in which \(\gamma\) denotes a constant whose sign agrees with that of the form \(\psi\); for the left-hand side is the determinant of the form \(\theta\). If we set
\[\alpha=\frac{\sigma}{w},\qquad \beta=\frac{\tau}{w}\]
here, we get
\[\begin{aligned} &(\Phi_{11}\Phi_{22}-\Phi_{12}^{2}) [\Phi_0w^2+w(\sigma_u+\tau_v)]\\ &\quad+\sigma[-(\Phi_{11}\Phi_{22}-\Phi_{12}^{2})w_u +\Phi_{12}\tau-\Phi_{22}\sigma]\\ &\quad+\tau[-(\Phi_{11}\Phi_{22}-\Phi_{12}^{2})w_v -\Phi_{11}\tau+\Phi_{12}\sigma]\\ &=\gamma w^2 (\Phi_{11}\Phi_{22}-\Phi_{12}^{2}). \end{aligned}\]
This equation is satisfied if
\[\sigma=-\Phi_{11}w_u-\Phi_{12}w_v,\qquad \tau=-\Phi_{21}w_u-\Phi_{22}w_v,\]
\[\Phi_0w+\sigma_u+\tau_v=\gamma w,\]
or, equivalently, if \(w\) is an integral of the equation
\[(\Phi_0-\gamma)w -\frac{\partial}{\partial u}(\Phi_{11}w_u+\Phi_{12}w_v) -\frac{\partial}{\partial v}(\Phi_{21}w_u+\Phi_{22}w_v)=0 \tag{35}\]
and \(\sigma,\tau\) are defined by the preceding equations. So if we can find an integral of equation (35) which vanishes nowhere on the surface \(\mathfrak{S}\) and is continuous together with its first derivatives, then with the choice of the functions \(\alpha,\beta\) made above the form \(\theta(h,k,l)\) is positive definite\Sic{K-104}, and Brunacci's condition for the extremum defined above is satisfied.

\NFolio{K}{296}There is no need for further discussion if \(\Phi_0\) has the sign of the form \(\psi\) over the whole surface \(\mathfrak{S}\); the form \(\Phi_0h^2+\psi(k,l)\) is then already definite, so we can simply set \(\alpha=\beta=0\). If the quantity \(\Phi_0\) also takes values of the other sign, we must note the relation of equation (35) to the equation \(\Omega=0\), to which it reduces on setting \(\gamma=0,w=\omega\). If the equation \(\Omega=0\) has an integral \(w\) that vanishes nowhere on the surface \(\mathfrak{S}\), we easily find that
\[w^2\theta(h,k,l)=\psi(wk-w_uh,wl-w_vk)\text{\Sic{K-69}};\]
so, by equation (34), the quantity \(\delta^2J\) has the sign of the form \(\psi\) and vanishes only if, over the whole surface \(\mathfrak{S}\),
\[w\omega_u-w_u\omega=w\omega_v-w_v\omega=0,\]
that is, if \(w\) and \(\omega\) differ only by a constant factor. Since \(\omega\) vanishes on the boundary, this is possible only if \(\omega=0\) everywhere.

An integral of the equation \(\Omega=0\) of the kind just described can be formed under a condition that is easy to state. Let the piece of surface \(\mathfrak{S}\) be a member of a family of pieces of extremal surfaces represented by the equations
\[x=\xi(u,v,a),\qquad y=\eta(u,v,a),\qquad z=\zeta(u,v,a); \tag{36}\]
let the functions \(\xi,\eta,\zeta\) be regular when the set of values \((u,v,a)\) belongs to a certain region \((\mathfrak{A})\), which also contains the sets of values belonging to the surface \(\mathfrak{S}\). Suppose further that throughout the region \((\mathfrak{A})\) the functional determinant
\[\Delta=\frac{\partial(\xi,\eta,\zeta)}{\partial(u,v,a)}\]
is nonzero; we then say that these pieces of extremal surfaces form a \emph{field}. Let two of them, belonging to the parameters \(a\) and \(a+\delta a\), the first of which we identify with \(\mathfrak{S}\), be represented by the systems of equations (36) and
\[\bar x=\xi(\bar u,\bar v,a+\delta a),\qquad \bar y=\eta(\bar u,\bar v,a+\delta a),\]
\[\bar z=\zeta(\bar u,\bar v,a+\delta a),\]
and let the arguments \(u,v\) and \(\bar u,\bar v\) be related so that the point \((\bar x,\bar y,\bar z)\) lies on the normal erected at the point \((x,y,z)\) on the surface \(\mathfrak{S}\) \NFolio{K}{297}. For this it is necessary and sufficient that the three equations
\[\begin{aligned} (\bar x-x)Y-(\bar y-y)X&=0,\\ (\bar y-y)Z-(\bar z-z)Y&=0,\\ (\bar z-z)X-(\bar x-x)Z&=0 \end{aligned} \tag{37}\]
hold. With the properties assumed for \(\xi,\eta,\zeta\), we can further expand
\[-(\bar x-x)+\xi_a\delta a+\xi_u(\bar u-u)+\xi_v(\bar v-v) +[\delta a,\bar u-u,\bar v-v]_2=0, \tag{38}\]
with analogous equations for \(y\) and \(z\). If, for example, \(Z\) is nonzero, take these equations together with the second and third equations (37); the functional determinant of the left-hand sides with respect to the arguments \(\bar u,\bar v,\bar x,\bar y,\bar z\) then has, as is easy to see, the nonzero value \(Z\sqrt{EG-F^2}\), and for \(\bar u-u,\bar v-v,\bar x-x,\bar y-y,\bar z-z\) we get expansions of the form \([\delta a]_1\). Next let
\[\bar x-x=\nu X,\qquad \bar y-y=\nu Y,\qquad \bar z-z=\nu Z,\]
so that \(\nu\) is the distance between the points \((x,y,z)\) and \((\bar x,\bar y,\bar z)\), taken positive or negative according as the direction \(n\) leads from the first of these points to the second, or the other way around. Then, multiplying equation (38) and its analogues by \(X,Y,Z\) and adding, we find
\[\begin{aligned} \nu &=\frac{\delta a}{\sqrt{EG-F^2}} \frac{\partial(\xi,\eta,\zeta)}{\partial(u,v,a)}+[\delta a]_2\\ &=\frac{\Delta\delta a}{\sqrt{EG-F^2}}+[\delta a]_2, \end{aligned}\]
and from this it follows that
\[\left.\frac{\partial\bar x}{\partial\delta a}\right|^{\delta a=0} \delta a=\omega X,\quad \left.\frac{\partial\bar y}{\partial\delta a}\right|^{\delta a=0} \delta a=\omega Y,\quad \left.\frac{\partial\bar z}{\partial\delta a}\right|^{\delta a=0} \delta a=\omega Z, \tag{39}\]
where we have set
\[\omega=\frac{\Delta\delta a}{\sqrt{EG-F^2}}. \tag{40}\]
Now, since the point \((\bar x,\bar y,\bar z)\) describes an extremal, the equations
\[P=Q=R=0\]
hold when \(x,y,z\) are replaced by \(\bar x,\bar y,\bar z\); we can therefore differentiate them with respect to \(\delta a\), and get, for example, the equation
\[\frac{\partial P}{\partial x}\frac{\partial\bar x}{\partial\delta a} +\frac{\partial P}{\partial x_u}\frac{\partial\bar x_u}{\partial\delta a} +\frac{\partial P}{\partial x_v}\frac{\partial\bar x_v}{\partial\delta a} +\cdots=0, \tag{41}\]
\NFolio{K}{298}where in the derivatives with respect to \(\delta a\) this quantity has the value zero. Now the sign \(\partial:\partial\delta a\) obeys the same rules of operation as the variation sign \(\delta\); in particular it can, like that sign, be interchanged with differentiation with respect to \(u\) and \(v\). So by equations (39) the result (41) can be stated as follows: the equation
\[\delta P=0\]
holds when we make the assumption
\[\delta x=\omega X,\qquad \delta y=\omega Y,\qquad \delta z=\omega Z \tag{42}\]
with the notation (40). We can then use the same argument for the expressions \(Q\) and \(R\), and the equation
\[X\delta P+Y\delta Q+Z\delta R=0\]
follows. With assumption (42) its left-hand side becomes \(\Omega\). This proves that the quantity (40) is an integral of the differential equation \(\Omega=0\), and plainly one that is nonzero everywhere on the surface \(\mathfrak{S}\).

Thus if from the existence of an integral of the equation \(\Omega=0\) of the stated kind we can infer the existence of an integral of equation (35), or
\[\Omega-\gamma\omega=0, \tag{43}\]
that is nonzero on the surface \(\mathfrak{S}\) and has continuous first derivatives, whenever \(|\gamma|\) is sufficiently small, then the extremum defined above is assured under the following conditions. 1. The piece of extremal surface \(\mathfrak{S}\) can be surrounded by a field; 2. the form \(\psi(k,l)\) is definite everywhere on the surface \(\mathfrak{S}\).

The inference just indicated for equation (43) can be made with full rigor if, with a suitable choice of the parameters \(u,v\), we have
\[\Omega=\Phi_0\omega-\frac{\partial^2\omega}{\partial u^2} -\frac{\partial^2\omega}{\partial v^2},\qquad \psi(k,l)=k^2+l^2,\]
and \(\Phi_0\) is regular and negative on the surface \(\mathfrak{S}\); by \S~67 this is the case for minimal surfaces. We can then assume that the quantity \(\Phi_0-\gamma\) is negative on the surface \(\mathfrak{S}\) as well, and apply the following theorem of Schwarz. In the region \(\mathfrak{U}\) corresponding to the surface \(\mathfrak{S}\) (\S~65\Sic{K-105}), let the quantity \NFolio{K}{299}\(p\) be regular and positive, and let \(\varphi\) be a function of \(u\) and \(v\) continuous in the region \(\mathfrak{U}\) together with its first derivatives, vanishing on the boundary but not everywhere in the interior. If we set
\[J_0=\iint_{\mathfrak{U}}p\varphi^2\,du\,dv,\qquad J_1=\iint_{\mathfrak{U}}du\,dv(\varphi_u^2+\varphi_v^2),\]
then the quotient \(J_0:J_1\) has a definite finite maximum \(c\). If \(c\) is a proper fraction, there is a continuous integral of the equation
\[\frac{\partial^2\omega}{\partial u^2} +\frac{\partial^2\omega}{\partial v^2}+p\omega=0\]
with continuous first derivatives which is nowhere zero in the region \(\mathfrak{U}\).

By setting \(p=+1\) we first see from this theorem that the ratio
\[\iint_{\mathfrak{U}}\varphi^2\,du\,dv: \iint_{\mathfrak{U}}(\varphi_u^2+\varphi_v^2)\,du\,dv\]
has a definite finite maximum \(m\), so for any choice of the function \(\varphi\) it can be written as \(\mu m\), where \(\mu\) satisfies the inequality
\[0<\mu\leq 1.\]
If next we set \(p=-\Phi_0\) and \(p=-\Phi_0+\gamma\), and denote the corresponding values of \(J_0\) and \(c\) by the subscripts 0 and \(\gamma\), then plainly, since \(J_1\) is independent of \(p\), we have
\[\frac{J_{0\gamma}}{J_1}=\frac{J_{00}}{J_1}+\gamma\mu m, \tag{44}\]
and hence, if \(\gamma>0\),
\[\frac{J_{0\gamma}}{J_1}\geq\frac{J_{00}}{J_1},\qquad c_\gamma\geq c_0.\]
It follows that
\[\lim_{\gamma=0}c_\gamma=c_0; \tag{45}\]
for otherwise there would be a positive constant \(\gamma^0\) such that, no matter how small we chose \(\gamma^1\), there would always be values \(\gamma\) satisfying the inequalities
\[c_\gamma-c_0>\gamma^0,\qquad \gamma<\gamma^1. \tag{46}\]
But for the function \(\varphi\) which gives the ratio \(J_{0\gamma}:J_1\) its greatest value \(c_\gamma\), relation (44) would give
\[\frac{J_{00}}{J_1}=c_\gamma-\gamma\mu m,\qquad c_\gamma-\gamma\mu m\leq c_0,\qquad c_\gamma-c_0\leq\gamma\mu m,\]
\NFolio{K}{300}and since \(\gamma^1\) can be chosen arbitrarily small, this contradicts the first inequality (46); for \(\gamma<0\) an analogous contradiction would follow by interchanging \(c_0\) and \(c_\gamma\). Relation (45) is thus proved; if \(c_0\) is a proper fraction, the same is true of \(c_\gamma\) for sufficiently small values of \(\gamma\), and equation (43) has an integral that does not vanish in the region \(\mathfrak{U}\), or on the surface \(\mathfrak{S}\).

For minimal surfaces, now, if we set \(\omega=\varepsilon\varphi\), we have
\[\delta^2J=(J_1-J_{00})\varepsilon^2;\]
if \(c_0\geq 1\), this quantity could become negative or vanish without \(\omega\) vanishing identically. As we saw above, this is impossible, and \(\delta^2J\) is instead positive, if the equation \(\Omega=0\) has an integral that is nowhere zero on the surface \(\mathfrak{S}\), in particular, then, if the surface \(\mathfrak{S}\) can be surrounded by a field. Under the latter assumption, therefore, \(c_0\), and with it \(c_\gamma\), is a proper fraction, and the minimum of area in the sense defined is assured.

\Sect{69}

If the piece of extremal surface \(\mathfrak{S}\) is surrounded by a field and corresponds to the value \(a=a_0\), we can, as is easy to see, enclose it in a region \(\mathfrak{G}\) such that a particular extremal of the field passes through each point of that region, so the quantity \(a\) can be taken as a single-valued function of position.

We now compare \(\mathfrak{S}\) with a piece of surface \(\mathfrak{T}\) lying entirely within the region \(\mathfrak{G}\) and having the boundary line \(\mathfrak{C}\) in common with \(\mathfrak{S}\) but no other point, so that \(a-a_0\) has a fixed sign, say positive, on the whole surface \(\mathfrak{T}\) and has the maximum value \(a_1-a_0\). Let each extremal of the field for which \(a\) lies between \(a_0\) and \(a_1\) intersect the surface \(\mathfrak{T}\) in a closed line \(\mathfrak{C}_a\), which bounds the piece of extremal surface \(\mathfrak{S}_a\) while dividing the surface \(\mathfrak{T}\) into the two parts \(\mathfrak{T}_a^0\) and \(\mathfrak{T}_a\), the latter adjoining the boundary line \(\mathfrak{C}\); obviously \(\mathfrak{T}_{a_0}\) reduces to the line \(\mathfrak{C}\), and \(\mathfrak{T}_{a_1}\) coincides with the whole surface \(\mathfrak{T}\). Thus if, making the region of integration explicit in the notation \(J\), we form the variable quantity \NFolio{K}{301}\[W(a)=J(\mathfrak{S}_a)+J(\mathfrak{T}_a),\]
then we have
\[\begin{gathered} W(a_0)=J(\mathfrak{S}_{a_0})=J(\mathfrak{S}),\qquad W(a_1)=J(\mathfrak{T}_{a_1})=J(\mathfrak{T}),\\ W(a_1)-W(a_0)=J(\mathfrak{T})-J(\mathfrak{S}). \end{gathered}\]
If the latter difference has a fixed sign, the surface \(\mathfrak{S}\) gives an extremum of the integral \(J\) in comparison with all the surfaces \(\mathfrak{T}\). This will plainly happen if the differential \(dW(a)\) has a meaning and a fixed sign, and the function \(W(a)\) has the continuity properties needed to infer in the usual way from the sign of the differential whether the function increases or decreases. We shall not specify exactly what properties of the surface \(\mathfrak{T}\) give the quantity \(W(a)\) the stated character; it is easy to see that this is in any case so if \(\mathfrak{T}\) is made up of finitely many regular pieces of surface.

Now plainly
\[dW(a)=J(\mathfrak{S}_{a+da})-J(\mathfrak{S}_a) +J(\mathfrak{T}_{a+da})-J(\mathfrak{T}_a); \tag{47}\]
if we can take \(\mathfrak{S}_{a+da}\) as a variation of \(\mathfrak{S}_a\) in the sense of \S~63, which again we shall not prove in general, then
\[\begin{aligned} dJ(\mathfrak{S}_a)=\delta J &=\int_{\mathfrak{C}_a}(U\,dv-V\,du)\\ &=\int_{\mathfrak{C}_a}dt\left\{ (\Phi_{x_u}\delta x+\Phi_{y_u}\delta y+\Phi_{z_u}\delta z)\frac{dv}{dt} -(\Phi_{x_v}\delta x+\Phi_{y_v}\delta y+\Phi_{z_v}\delta z)\frac{du}{dt} \right\}, \end{aligned}\]
where the integration is in the same sense as in \S~63. Further, the difference \(J(\mathfrak{T}_{a+da})-J(\mathfrak{T}_a)\) can be viewed as the integral \(J\) taken over the strip of the surface \(\mathfrak{T}\) between the extremals of the field belonging to \(a\) and \(a+da\). So if we take \(t\) to be the arc length of the common boundary of the surfaces \(\mathfrak{S}_a\) and \(\mathfrak{T}_a\), and denote the width of the strip by \(\sigma\), then, since \(\sqrt{EG-F^2}\,du\,dv\) is the element of area, we can set
\[dJ(\mathfrak{T}_a)=\int_{\mathfrak{C}_a}dt\cdot\sigma \frac{\Phi^0}{\sqrt{E^0G^0-F^0F^0}},\]
where the index 0 indicates that the quantity in question refers to the element of the surface \(\mathfrak{T}\). To determine \(\sigma\), \NFolio{K}{302}let us denote, as before, by \(X,Y,Z,X^0,Y^0,Z^0\) the direction cosines of the normals to the surfaces \(\mathfrak{S}_a\) and \(\mathfrak{T}\), and by \(\sigma'\) the direction of the tangent to the latter surface that is perpendicular to the curve \(\mathfrak{C}_a\) and points into the interior of the surface \(\mathfrak{T}_a^0\). We choose the normal \(n^0\) to the surface \(\mathfrak{T}\) that is related to the directions of increasing \(t\) and of \(\sigma'\) as the \(+z\)-axis is to the \(+x\)- and \(+y\)-axes; then
\[\begin{aligned} \sigma&=\delta x\cos(\sigma'x)+\delta y\cos(\sigma'y) +\delta z\cos(\sigma'z),\\ 0&=X^0\cos(\sigma'x)+Y^0\cos(\sigma'y)+Z^0\cos(\sigma'z), \end{aligned}\]
and if the sign \(d\) denotes advance along \(\mathfrak{C}_a\) in the direction of integration,
\[0=\cos(\sigma'x)\,dx+\cos(\sigma'y)\,dy+\cos(\sigma'z)\,dz.\]
Solving the last two equations for the quantities \(\cos(\sigma'x),\ldots\), we get, with the stipulated orientation of the directions \(n^0\) and \(\sigma'\),
\[\cos(\sigma'x)=Y^0\frac{dz}{dt}-Z^0\frac{dy}{dt},\ldots,\]
\[\sigma\,dt= \begin{vmatrix} \delta x&\delta y&\delta z\\ X^0&Y^0&Z^0\\ dx&dy&dz \end{vmatrix}. \tag{48}\]
With these values the differential formulas above give
\[\begin{aligned} -dW(a)=\int_{\mathfrak{C}_a}\Bigg\{& (\Phi_{x_v}\delta x+\Phi_{y_v}\delta y+\Phi_{z_v}\delta z)\,du\\ &-(\Phi_{x_u}\delta x+\Phi_{y_u}\delta y+\Phi_{z_u}\delta z)\,dv -\frac{\Phi^0}{\sqrt{E^0G^0-F^0F^0}} \begin{vmatrix} \delta x&\delta y&\delta z\\ X^0&Y^0&Z^0\\ dx&dy&dz \end{vmatrix}\Bigg\}, \end{aligned}\]
\[-dW(a)=\int_{\mathfrak{C}_a}\mathscr{E}\,dt,\]
where we have set
\[\begin{aligned} \mathscr{E}={}& (\Phi_{x_v}\delta x+\Phi_{y_v}\delta y+\Phi_{z_v}\delta z)\frac{du}{dt}\\ &-(\Phi_{x_u}\delta x+\Phi_{y_u}\delta y+\Phi_{z_u}\delta z)\frac{dv}{dt} -\frac{\Phi^0}{\sqrt{E^0G^0-F^0F^0}} \begin{vmatrix} \delta x&\delta y&\delta z\\[6pt] X^0&Y^0&Z^0\\[6pt] \dfrac{dx}{dt}&\dfrac{dy}{dt}&\dfrac{dz}{dt} \end{vmatrix}. \end{aligned} \tag{49}\]

The sign of this quantity can be determined in some cases, for example in Problem XIV. Here by (10) we have \NFolio{K}{303}\[\begin{aligned} \mathscr{E}={}& \begin{vmatrix} \delta x&\delta y&\delta z\\ X&Y&Z\\ x_u&y_u&z_u \end{vmatrix}\frac{du}{dt} -\begin{vmatrix} \delta x&\delta y&\delta z\\ X&Y&Z\\ -x_v&-y_v&-z_v \end{vmatrix}\frac{dv}{dt}\\ &-\begin{vmatrix} \delta x&\delta y&\delta z\\[6pt] X^0&Y^0&Z^0\\[6pt] \dfrac{dx}{dt}&\dfrac{dy}{dt}&\dfrac{dz}{dt} \end{vmatrix}, \end{aligned}\]
\[\mathscr{E}\,dt= \begin{vmatrix} \delta x&\delta y&\delta z\\ X&Y&Z\\ dx&dy&dz \end{vmatrix} -\begin{vmatrix} \delta x&\delta y&\delta z\\ X^0&Y^0&Z^0\\ dx&dy&dz \end{vmatrix}.\]
The second determinant is positive by (48); now, since plainly
\[X^0\delta x+Y^0\delta y+Z^0\delta z =X^0dx+Y^0dy+Z^0dz=0,\]
with the stipulated orientation of the directions corresponding to the signs \(d,\delta,n^0\) we find
\[X^0=\frac{dy\,\delta z-dz\,\delta y}{\rho},\qquad Y^0=\frac{dz\,\delta x-dx\,\delta z}{\rho},\]
\[Z^0=\frac{dx\,\delta y-dy\,\delta x}{\rho},\]
where \(\rho\) denotes the positive square root of the sum of the squares of the numerators. It follows at once that
\[\mathscr{E}\,dt=\rho(XX^0+YY^0+ZZ^0-1)=\rho(\cos\omega-1),\]
where \(\omega\) denotes the angle between the normals to the surfaces \(\mathfrak{T}\) and \(\mathfrak{S}_a\) determined by \(X,\ldots,X^0,\ldots\). The quantity \(\mathscr{E}\,dt\) is thus always negative here when the two surfaces are not tangent, and never positive. Consequently the difference \(J(\mathfrak{S})-J(\mathfrak{T})\) will also be negative unless the surfaces \(\mathfrak{S}_a\) and \(\mathfrak{T}_a^0\) should be tangent everywhere. Leaving this case aside, we have proved that the surface \(\mathfrak{S}\) gives a minimum under the assumptions made for the quantity \(W(a)\).

As formulas (49), (48) show, and as is easily verified by calculation, the quantity \(\mathscr{E}\) keeps its value if we introduce a new system of rectangular coordinates without changing the orientation of the axes. The same is true if we introduce new parameters \(r,s\) in place of \(u\) and \(v\) for which the normal \(n\) keeps its direction, that is, for which the inequality
\[\frac{\partial(r,s)}{\partial(u,v)}>0 \tag{50}\]
holds; this last stipulation keeps the direction of integration along the curves \(\mathfrak{C}_a\) unchanged. Pick out any element of one of these curves together with the two \NFolio{K}{304}elements of the surfaces \(\mathfrak{S}_a\) and \(\mathfrak{T}\) that pass through it and determine the quantity \(\mathscr{E}\). Then the coordinate system can be placed so that the \(+z\)-axis makes acute angles with the directions \(n\) and \(n^0\), and the inequalities
\[Z^0>0,\qquad Z>0\]
thus hold. Now \(Z\) differs from the determinant \(\dfrac{\partial(x,y)}{\partial(u,v)}\) only by a positive factor, so in a neighborhood of the elements under consideration we can certainly introduce the coordinates \(x\) and \(y\) in place of \(r\) and \(s\) as independent variables satisfying condition (50). Moreover, the inequality
\[dx\,\delta y-dy\,\delta x>0 \tag{51}\]
holds, since by its definition the normal \(n^0\) is related to the direction of integration and the direction into the interior of the surface \(\mathfrak{T}_a^0\) as the \(+z\)-axis is to the \(+x\)- and \(+y\)-axes.

If now in the integral
\[J=\iint\Phi(x,y,z,x_r,y_r,z_r,x_s,y_s,z_s)\,dr\,ds\]
we make the particular choice \(r=x\), \(s=y\) and set
\[z_x=p,\quad z_y=q,\quad \Phi(x,y,z,1,0,p,0,1,q)=f(x,y,z,p,q),\]
then
\[J=\iint f\,dx\,dy.\]
Further, equations (5) of \S~62 give
\[\begin{aligned} \Phi^0_{x_r}&=f-pf_p,&\qquad \Phi^0_{x_s}&=-pf_q,\\ \Phi^0_{y_r}&=-qf_p,&\qquad \Phi^0_{y_s}&=f-qf_q\text{\Sic{K-106}}; \end{aligned}\]
with the notation
\[p^0=-\frac{X^0}{Z^0},\qquad q^0=-\frac{Y^0}{Z^0},\]
for the surface \(\mathfrak{T}\) we get
\[dz=p^0dx+q^0dy,\]
\[\begin{aligned} dx^2+dy^2+dz^2 &=(1+p^0p^0)\,dx^2+2p^0q^0\,dx\,dy+(1+q^0q^0)\,dy^2,\\ \delta z&=p^0\delta x+q^0\delta y, \end{aligned}\]
and thus
\[E^0G^0-F^0F^0=1+p^0p^0+q^0q^0;\]
since \(Z^0\) is positive, we have, with a positive square root, \NFolio{K}{305}\[X^0=\frac{-p^0}{\sqrt{1+p^0p^0+q^0q^0}},\qquad Y^0=\frac{-q^0}{\sqrt{1+p^0p^0+q^0q^0}},\qquad Z^0=\frac{1}{\sqrt{1+p^0p^0+q^0q^0}}.\]
With the help of these equations we get the following expression for \(\mathscr{E}\):
\[\begin{aligned} \mathscr{E}\,dt={}& \{-pf_q\delta x+(f-qf_q)\delta y+f_q(p^0\delta x+q^0\delta y)\}\,dx\\ &-\{(f-pf_p)\delta x-qf_p\delta y+f_p(p^0\delta x+q^0\delta y)\}\,dy\\ &-\frac{f(x,y,z,p^0,q^0)}{1+p^0p^0+q^0q^0} \begin{vmatrix} \delta x&\delta y&\delta z\\ -p^0&-q_0\text{\Sic{K-71}}&1\\ dx&dy&dz \end{vmatrix}. \end{aligned}\]
The last determinant simplifies if we multiply the first two columns by \(-p^0,-q^0\) and add them to the third, since the equations
\[\delta z=p^0\delta x+q^0\delta y,\qquad dz=p^0\,dx+q^0\,dy \tag{52}\]
hold; the value of the determinant is simply
\[(dx\,\delta y-dy\,\delta x)(1+p^0p^0+q^0q^0),\]
and the whole last term is therefore
\[-f(x,y,z,p^0,q^0)(dx\,\delta y-dy\,\delta x).\]
Taking into account also the relation
\[(p-p^0)\,dx+(q-q^0)\,dy=0,\]
which follows from the second equation (52), we find
\[\mathscr{E}\,dt=\{-f(x,y,z,p^0,q^0)+f(x,y,z,p,q) +(p^0-p)f_p+(q^0-q)f_q\}(dx\,\delta y-dy\,\delta x).\]
If, then, we can make a Taylor expansion of the form
\[\begin{aligned} f(x,y,z,p^0,q^0)={}&f(x,y,z,p,q)+(p^0-p)f_p+(q^0-q)f_q\\ &+\frac12[\bar f_{pp}(p^0-p)^2 +2\bar f_{pq}(p^0-p)(q^0-q)+\bar f_{qq}(q^0-q)^2], \end{aligned}\]
in which the overbar indicates that \(p,q\) are to be replaced by certain values \(p_m,q_m\), the former lying between \(p\) and \(p^0\), the latter between \(q\) and \(q^0\), then by inequality (51) the sign of \(-\mathscr{E}\) agrees with that of the form
\[\bar f_{pp}h^2+2\bar f_{pq}hk+\bar f_{qq}k^2.\]
But by \S~66, in view of relation (50), in which \(x\) and \(y\) can be taken for \(r\) and \(s\), the forms \NFolio{K}{306}\[\psi=\Phi_{11}h^2+2\Phi_{12}hk+\Phi_{22}k^2,\qquad f_{pp}h^2+2f_{pq}hk+f_{qq}k^2\]
are always definite together and have the same sign. If, in particular, the form \(\psi\) is definite and of fixed sign for all surface elements, as it is in Problem XIV by \S~66, then \(\mathscr{E}\) also has an absolutely fixed sign, namely the sign of the form \(-\psi\). If, further, the form \(\psi\) is assumed definite only on the elements of the piece of extremal surface \(\mathfrak{S}\) under consideration, and the direction \(n^0\) differs sufficiently little from \(n\), then the differences \(p^0-p\) and \(q^0-q\) are arbitrarily small, as are the quantities \(p_m-p\), \(q_m-q\), so that for the direction defined by the direction cosines
\[-\frac{p_m}{\sqrt{1+p_m^2+q_m^2}},\qquad -\frac{q_m}{\sqrt{1+p_m^2+q_m^2}},\qquad \frac{1}{\sqrt{1+p_m^2+q_m^2}}\]
and the surface element perpendicular to it, the form \(\psi\) also has the same sign as for an element of the surface \(\mathfrak{S}\) itself. In this case \(\mathscr{E}\) has a fixed sign if every tangent plane to the surface \(\mathfrak{T}\) differs sufficiently little from a tangent plane to the surface \(\mathfrak{S}\). Here we have the analogue of the relations between Weierstrass's and Legendre's sign conditions that correspond to cases a) and b) of \S~16.

\setcounter{footnote}{0}\PaperStart{10}{Literature, corrections}
\NFolio{K}{307}\HEAD{Literature.}\HEAD{For the First and Second Sections.}

As classical literature we cite:

\Lit{Euler,} Methodus inveniendi lineas curvas maximi minimive proprietate gaudentes (1744). Translation of a part in No. 46 of Ostwald's Klassiker der exacten Wissenschaften.

\Lit{Lagrange,} Essai d'une nouvelle méthode pour déterminer les maxima et les minima des fonctions intégrales indéfinies, Oeuvres, vol. 1. Ostwald's Klassiker, No. 47.

\Lit{Euler,} Elementa calculi variationum. Analytica explicatio methodi maximorum et minimorum. Novi Commentarii academiae Petropolitanae, vol. 10.

\Lit{Lagrange,} Sur la méthode des variations, Oeuvres, vol. 2. Ostwald's Klassiker, No. 47.

\Lit{Euler,} Institutiones calculi integralis, vol. 3. Appendix de calculo variationum (1793).

\Lit{Lagrange,} Leçons sur le calcul des fonctions, lesson 22. Oeuvres, vol. 10.

\Lit{Lagrange,} Théorie des fonctions analytiques, part 2, chap. 12. Oeuvres, vol. 9.

\HEAD{For the Third Section.}

\SmallHead{§ 17.}

\Lit{Scheeffer,} Ueber die Bedeutung der Begriffe Maximum und Minimum in der Variationsrechnung. Math. Annalen, vol. 26.

\Lit{Dini,} Fondamenti per la teorica delle funzioni di variabili reali (1878), §§ 31, 79.

\Lit{Legendre,} Mémoire sur la distinction des maxima et minima dans le calcul des variations, Mémoires de l'académie des sciences (Paris), year 1786. Ostwald's Klassiker, No. 47.

\SmallHead{§ 19.}

\Lit{Jacobi,} Vorlesungen über Dynamik, lecture 19.

\Lit{Clebsch,} Ueber diejenigen Probleme der Variationsrechnung, welche nur eine unabhängige Variable enthalten. Crelle's Journal, vol. 55.

\NFolio{K}{308}\Lit{Darboux,} Leçons sur la théorie générale des surfaces, vol. 2, book 5, chap. 5, 6.

\SmallHead{§§ 20, 21.}

\Lit{Zermelo,} Untersuchungen zur Variationsrechnung. Berlin 1894.

\SmallHead{§ 25.}

\Lit{Jacobi,} Zur Theorie der Variationsrechnung und der Differentialgleichungen, Werke, vol. 4.

\SmallHead{§ 28.}

\Lit{Erdmann,} Untersuchung der zweiten Variation einfacher Integrale, Schlömilch's Zeitschr., vol. 23. The corresponding investigation by Weierstrass, applied to double integrals, is found in Kobb, Acta math., vol. 16, p. 111.

\Lit{Scheeffer,} Die Maxima und Minima der einfachen Integrale zwischen festen Grenzen. Math. Annalen, vol. 25.

For the theory of the second variation compare:

\Lit{Hesse,} Ueber die Kriterien des Maximums und Minimums der einfachen Integrale. Crelle's Journal, vol. 54, Werke.

\Lit{Clebsch,} Ueber die Reduction der zweiten Variation auf ihre einfachste Form. Crelle's Journal, vol. 55.

\Lit{Mayer,} Beiträge zur Theorie der Maxima und Minima der einfachen Integrale. Leipzig 1866.

\Lit{Mayer,} Ueber die Kriterien des Maximums und Minimums der einfachen Integrale. Crelle's Journal, vol. 69.

\Lit{Kneser,} Ableitung hinreichender Bedingungen des Maximums oder Minimums einfacher Integrale aus der Theorie der zweiten Variation. Math. Annalen, vol. 51.

\SmallHead{§ 31.}

The Weierstrass determinant may be obtained from its generalization in Zermelo, Untersuchungen, p. 84.

\HEAD{For the Fourth Section.}

\SmallHead{§ 34.}

The formula for geodesic curvature is found in

\Lit{Darboux,} Leçons, vol. 3, No. 648. Bianchi, Vorlesungen über Differentialgeometrie, § 76.

\SmallHead{§ 36.}

\Lit{Mayer,} Die Kriterien des Maximums und Minimums der einfachen Integrale in den isoperimetrischen Problemen. Math. Annalen, vol. 13.

For Weierstrass's investigations see

\Lit{Howe,} Die Rotationsflächen, welche bei vorgeschriebener Flächengrösse ein möglichst grosses oder kleines Volumen enthalten. Berlin 1887.

\Lit{Hormann,} Untersuchung über die Grenzen, zwischen welchen Unduloide und Nodoide, die von zwei festen Parallelkreisflächen begrenzt sind, \NFolio{K}{309}bei gegebenem Volumen ein Minimum der Oberfläche besitzen. Göttingen 1887.

\Lit{Venske,} Behandlung einiger Aufgaben der Variationsrechnung, welche sich auf Raumcurven constanter erster Krümmung beziehen. Göttingen 1891.

\Lit{Schwarz,} Beweis des Satzes, dass die Kugel kleinere Oberfläche besitzt, als jeder andere Körper gleichen Volumens. Ges. Abhandlungen, vol. 2.

\SmallHead{§ 39.}

\Lit{Lundström,} Distinction des maxima et des minima dans un problème isopérimétrique. Nova acta soc. scient. Upsaliensis, Ser. 3, vol. 7 (1869).

\Lit{Erdmann,} Untersuchung der höheren Variationen einfacher Integrale. Schlömilch's Zeitschrift, vol. 22.

\Lit{Mayer,} Zur Aufstellung der Kriterien des Maximums und Minimums der einfachen Integrale bei variablen Grenzwerthen. Ber. d. Sächs. Ges. d. Wiss. (phys.-math.), vol. 36 (1884).

\Lit{Mayer,} Die Kriterien des Minimums einfacher Integrale bei variablen Grenzwerthen. Ber. d. Sächs. Ges. d. Wiss. (phys.-math.), vol. 48 (1896).

\SmallHead{§ 42.}

On the relation between the Mayer and Weierstrass determinants see

\Lit{Howe,} Die Rotationsflächen, V, p. 17.

\HEAD{For the Fifth Section.}

\SmallHead{§ 43.}

\Lit{Erdmann,} Ueber unstetige Lösungen in der Variationsrechnung. Crelle's Journal, vol. 82.

\Lit{Weierstrass's} investigations belonging to this and the following paragraphs, applied to double integrals, in Kobb, Acta math., vol. 17.

\Lit{Todhunter,} Researches in the calculus of variations (1871).

\SmallHead{§ 45.}

\Lit{Mayer,} Math. Annalen, vol. 13.

\SmallHead{§ 47.}

\Lit{Steiner,} Ueber einige allgemeine Eigenschaften der Curven von doppelter Krümmung. Werke, vol. 2.

\Lit{Minding,} Ueber die Curven kürzesten Umrings auf Umdrehungsflächen. Bulletin de l'académie (St. Pétersbourg), vol. 21. Einige isoperimetrische Aufgaben, ibid., vol. 24. Zur Theorie der Curven kürzesten Umrings auf krummen Flächen, ibid., vol. 25.

\HEAD{For the Sixth Section.}

\SmallHead{§ 48.}

\Lit{Zermelo,} Untersuchungen.

\SmallHead{§ 50.}

\Lit{Euler,} Methodus inveniendi, § 66.

\NFolio{K}{310}\Lit{Helmholtz,} Ueber die physikalische Bedeutung des Princips der kleinsten Wirkung. Wiss. Abhandlungen, vol. 3.

\Lit{Königsberger,} Ueber die Principien der Mechanik. Crelle's Journal, vol. 118, 119.

\SmallHead{§ 51.}

\Lit{Euler,} Methodus inveniendi, § 50.

\HEAD{For the Seventh Section.}

\SmallHead{§ 56.}

\Lit{Picard,} Traité d'analyse, vol. 2, chap. 11, II; vol. 3, chap. 5, I, chap. 8, 1\Sic{K-73}.

\Lit{Schwarz,} Ueber ein vollständiges System von einander unabhängiger Voraussetzungen zum Beweise des Satzes
\[\frac{\partial}{\partial y}\left(\frac{\partial f(x,y)}{\partial x}\right) =\frac{\partial}{\partial x}\left(\frac{\partial f(x,y)}{\partial y)}\text{\Sic{K-74}}\right).\]
Ges. Abhandlungen, vol. 2.

\SmallHead{§ 57.}

\Lit{Mayer,} Begründung der Lagrange'schen Multiplicatorenmethode in der Variationsrechnung. Math. Annalen, vol. 26.

\Lit{Mayer,} Die Lagrange'sche Multiplicatorenmethode und das allgemeinste Problem der Variationsrechnung bei einer unabhängigen Variablen. Ber. d. Sächs. Ges. d. Wiss. (phys.-math.), vol. 47 (1895).

\Lit{Turksma,} Begründung der Lagrange'schen Multiplicatorenmethode in der Variationsrechnung durch Vergleich derselben mit einer neuen Methode, welche zu den nämlichen Lösungen führt. Math. Annalen, vol. 47.

\SmallHead{§ 58.}

\Lit{Helmholtz,} Zur Geschichte des Princips der kleinsten Wirkung. Wiss. Abhandlungen, vol. 3.

\Lit{Routh,} Elementary rigid dynamics, § 431. This passage appears to have escaped Hertz in his discussion of the rolling sphere in relation to Hamilton's principle.

\Lit{Hölder,} Ueber die Principien von Hamilton und Maupertuis. Göttinger Nachrichten (phys.-math.) 1896.

\Lit{Mayer,} Die beiden allgemeinen Sätze der Variationsrechnung, welche den beiden Formen des Princips der kleinsten Action in der Dynamik entsprechen. Ber. d. Sächs. Ges. d. Wiss., vol. 38 (1886).

On the brachistochrone in a resisting medium see

\Lit{Lagrange,} Calcul des fonctions, lesson 22.

\Lit{Haton de la Goupillière,} Recherche de la brachistochrone d'un corps pesant, eu égard des résistances passives. Mémoires prés. p. div. savants (Paris), vol. 27 (1883).

\SmallHead{§ 61.}

\Lit{Mayer,} Ueber das allgemeinste Problem der Variationsrechnung bei einer einzigen unabhängigen Variabeln. Ber. d. Sächs. Ges. d. Wiss. vol. 30 (1878).

\NFolio{K}{311}\HEAD{For the Eighth Section.}

\SmallHead{§§ 62, 66, 69.}

\Lit{Kobb,} Sur les maxima et les minima des intégrales doubles. Acta math., vol. 16, 17.

\SmallHead{§§ 63, 64, 65.}

\Lit{Poisson,} Mémoire sur le calcul des variations. Mémoires de l'académie des sciences (Paris), vol. 12.

\Lit{Gauss,} Principia generalia theoriae figurae fluidorum in statu aequilibrii. Werke, vol. 5.

\SmallHead{§ 67.}

For special variables on minimal surfaces see

\Lit{Schwarz,} Miscellen aus dem Gebiete der Minimalflächen. Ges. Abhandlungen, vol. 1.

\SmallHead{§ 68.}

\Lit{Schwarz,} Ueber ein die Flächen kleinsten Flächeninhalts betreffendes Problem der Variationsrechnung. Ges. Abhandlungen, vol. 1.

\Lit{Picard,} Traité d'analyse, vol. 2, chap. 1, III.

\Lit{Brunacci,} Memoria sopra i criterj dei massimi dai minimi delle formole integrali doppie. Memorie dell' istituto nazionale italiano, classe fisica e matematica, vol. 2, part 2 (1810).

\Lit{Delaunay,} Mémoire sur le calcul des variations. Journal de l'école polytechnique, vol. 17, Cah. 29.

\NFolio{K}{312}\HEAD{Corrections.}

\begin{tabular}{@{}r@{ }l@{ }r@{ }l@{ }l@{}} Page & 5, & line & 9 from top & read § 1 for § 2.\\ „ & 13, & „ & 14 from top & read \(y'-y'_0\) for \(y-y'_0\).\\ „ & 13, & „ & 6 from bottom & read \(\Delta p\) for \(\delta p\).\\ „ & 18, & „ & 9 and 14 from top& read \(dt\) for \(dx\).\\ „ & 65, & „ & 1 from top & read \(\dfrac{x}{\pi}\) for 0.\\ „ & 65, & „ & 5 from top & read “values which are greater than \(\dfrac{x}{\pi}\)” for\\ & & & & “values”.\\ „ & 102, & „ & 14 from bottom & read \(\delta_1\), for \(\delta_1\).\\ „ & 105, & „ & 12 and 14 from top& read \(w^2\) for \(\omega^2\).\\ „ & 169, & „ & 6 from top & read \(\dfrac{\partial\lambda}{\partial b}\) for the second fraction \(\dfrac{\partial\lambda}{\partial a}\).\\ \end{tabular}

\NFolio{K}{313}\HEAD{Addendum to the List of Corrections on Page 312.}

\begin{tabular}{@{}r@{ }l@{ }r@{ }l@{ }l@{}} Page & 258, & line & 1 from bottom & read (65) for (59).\\ „ & „ & „ & 11 „ & read \(f\) for \(F\).\\ „ & „ & „ & 15 „ & read “komme” for “kommen”.\\ „ & „ & „ & 18 „ & read (64) for (58).\\ \end{tabular}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German–English glossary}
\noindent Each entry links to an example in both texts, on the page of the print that is given below the term. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term or explains the concept. Where that work has another word, the word stands in parentheses. A dash marks a term for which none of these works has a counterpart; the English word then follows the German.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{German term}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4.4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{ngerman}{\Go{de-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-example-#1}{\PageFor{de-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent Print p.~#4\enspace\textcolor{Hairline}{/}\enspace #5\strut\par\endgroup
\vskip 4.4pt\Rule\end{minipage}\par\penalty0}

\TermRow{1}{absolutes Extremum}{absolute extremum}{120}{---}
\TermRow{2}{Adjuncte}{cofactor}{165}{---}
\TermRow{3}{Anziehung}{attraction}{28}{\Go{ref-4}{[4] Hancock}, p.~19}
\TermRow{4}{Bedingungsgleichung}{equation of condition}{36}{\Go{ref-4}{[4] Hancock}, p.~206}
\TermRow{5}{Berührung}{contact}{209}{\Go{ref-3}{[3] Goursat}, p.~443}
\TermRow{6}{Bogenelement}{element of arc}{25}{\Go{ref-4}{[4] Hancock}, p.~103}
\TermRow{7}{Brachistochrone}{brachistochrone}{37}{\Go{ref-1}{[1] Bolza}, p.~126}
\TermRow{8}{conjugirter Punkt}{conjugate point}{89}{\Go{ref-1}{[1] Bolza}, p.~60}
\TermRow{9}{Cykloide}{cycloid}{38}{\Go{ref-1}{[1] Bolza}, p.~128}
\TermRow{10}{discontinuirliche Lösung}{discontinuous solution}{179}{\Go{ref-1}{[1] Bolza}, p.~36}
\TermRow{11}{Doppelintegral}{double integral}{263}{\Go{ref-3}{[3] Goursat}, p.~250}
\TermRow{12}{Ecke}{corner}{57}{\Go{ref-1}{[1] Bolza}, p.~8}
\TermRow{13}{einfache Mannigfaltigkeit}{one-dimensional manifold}{17}{\Go{ref-6}{[6] Whittaker}, p.~265 (manifold)}
\TermRow{14}{Enveloppe}{envelope}{94}{\Go{ref-1}{[1] Bolza}, p.~166}
\TermRow{15}{erste Variation}{first variation}{142}{\Go{ref-1}{[1] Bolza}, p.~13}
\TermRow{16}{erstes Integral}{first integral}{24}{\Go{ref-1}{[1] Bolza}, p.~27}
\TermRow{17}{Evolute}{evolute}{98}{\Go{ref-2}{[2] Eisenhart}, p.~43}
\TermRow{18}{Evolvente}{involute}{98}{\Go{ref-2}{[2] Eisenhart}, p.~43}
\TermRow{19}{Extremale}{extremal}{24}{\Go{ref-1}{[1] Bolza}, p.~27}
\TermRow{20}{extremaler Brennpunkt}{extremal focal point}{89}{\Go{ref-1}{[1] Bolza}, p.~109 (focal point)}
\TermRow{21}{Extremum}{extremum}{9}{\Go{ref-1}{[1] Bolza}, p.~10}
\TermRow{22}{Feld}{field}{44}{\Go{ref-1}{[1] Bolza}, p.~79}
\TermRow{23}{Flächenelement}{element of area}{33}{\Go{ref-2}{[2] Eisenhart}, p.~75}
\TermRow{24}{Functionaldeterminante}{functional determinant}{49}{\Go{ref-3}{[3] Goursat}, p.~48}
\TermRow{25}{geodätische Krümmung}{geodesic curvature}{127}{\Go{ref-2}{[2] Eisenhart}, p.~132}
\TermRow{26}{geodätische Linie}{geodesic}{35}{\Go{ref-2}{[2] Eisenhart}, p.~133}
\TermRow{27}{Gleichgewicht}{equilibrium}{142}{\Go{ref-5}{[5] Routh}, p.~45}
\TermRow{28}{Grenzbedingung}{boundary condition}{31}{\Go{ref-1}{[1] Bolza}, p.~41}
\TermRow{29}{Hamilton'sches Princip}{Hamilton's principle}{72}{\Go{ref-6}{[6] Whittaker}, p.~241}
\TermRow{30}{hinreichende Bedingung}{sufficient condition}{141}{\Go{ref-1}{[1] Bolza}, p.~65}
\TermRow{31}{homogen}{homogeneous}{7}{\Go{ref-1}{[1] Bolza}, p.~119}
\TermRow{32}{Integrabilitätsbedingung}{condition of integrability}{208}{\Go{ref-1}{[1] Bolza}, p.~29 (integrability condition)}
\TermRow{33}{Integrand}{integrand}{25}{\Go{ref-1}{[1] Bolza}, p.~14}
\TermRow{34}{Integrationsconstante}{constant of integration}{25}{\Go{ref-1}{[1] Bolza}, p.~28}
\TermRow{35}{isometrische Coordinaten}{isometric coordinates}{125}{\Go{ref-2}{[2] Eisenhart}, p.~93 (isometric parameters)}
\TermRow{36}{isoperimetrische Aufgabe}{isoperimetric problem}{117}{\Go{ref-1}{[1] Bolza}, p.~206}
\TermRow{37}{isoperimetrische Constante}{isoperimetric constant}{123}{\Go{ref-1}{[1] Bolza}, p.~209}
\TermRow{38}{Jacobi'sche Bedingung}{Jacobi's condition}{114}{\Go{ref-1}{[1] Bolza}, p.~65}
\TermRow{39}{Kettenlinie}{catenary}{26}{\Go{ref-1}{[1] Bolza}, p.~28}
\TermRow{40}{Krümmungsradius}{radius of curvature}{62}{\Go{ref-3}{[3] Goursat}, p.~434}
\TermRow{41}{lebendige Kraft}{vis viva}{37}{\Go{ref-5}{[5] Routh}, p.~109}
\TermRow{42}{Legendre'sche Bedingung}{Legendre's condition}{60}{\Go{ref-1}{[1] Bolza}, p.~44}
\TermRow{43}{Linienelement}{line element}{7}{\Go{ref-1}{[1] Bolza}, p.~165}
\TermRow{44}{Linienzug}{path}{159}{---}
\TermRow{45}{Minimalfläche}{minimal surface}{274}{\Go{ref-2}{[2] Eisenhart}, p.~129}
\TermRow{46}{mittlere Krümmung}{mean curvature}{274}{\Go{ref-2}{[2] Eisenhart}, p.~123}
\TermRow{47}{Multiplicator}{multiplier}{236}{\Go{ref-6}{[6] Whittaker}, p.~210}
\TermRow{48}{Normalvariation}{normal variation}{91}{---}
\TermRow{49}{nothwendige Bedingung}{necessary condition}{32}{\Go{ref-1}{[1] Bolza}, p.~15}
\TermRow{50}{Osculation}{osculation}{209}{\Go{ref-3}{[3] Goursat}, p.~443}
\TermRow{51}{partielle Integration}{integration by parts}{14}{\Go{ref-1}{[1] Bolza}, p.~20}
\TermRow{52}{Potenzreihe}{power series}{2}{\Go{ref-3}{[3] Goursat}, p.~375}
\TermRow{53}{Princip der kleinsten Action}{principle of least action}{174}{\Go{ref-6}{[6] Whittaker}, p.~243}
\TermRow{54}{Randlinie}{boundary line}{270}{---}
\TermRow{55}{regulär}{regular}{2}{\Go{ref-1}{[1] Bolza}, p.~21}
\TermRow{56}{relatives Extremum}{relative extremum}{118}{\Go{ref-4}{[4] Hancock}, p.~210 (relative maxima and minima)}
\TermRow{57}{Rotationsfläche}{surface of revolution}{25}{\Go{ref-2}{[2] Eisenhart}, p.~107}
\TermRow{58}{Rückkehrpunkt}{cusp}{34}{\Go{ref-1}{[1] Bolza}, p.~59}
\TermRow{59}{Schar}{family}{43}{\Go{ref-3}{[3] Goursat}, p.~426}
\TermRow{60}{Schranke}{barrier}{175}{\Go{ref-4}{[4] Hancock}, p.~244}
\TermRow{61}{schwaches Extremum}{weak extremum}{54}{\Go{ref-1}{[1] Bolza}, p.~69 (weak minimum)}
\TermRow{62}{Schwerpunkt}{center of gravity}{142}{\Go{ref-5}{[5] Routh}, p.~1 (centre of gravity)}
\TermRow{63}{starkes Extremum}{strong extremum}{54}{\Go{ref-1}{[1] Bolza}, p.~70 (strong minimum)}
\TermRow{64}{Trägheitsmoment}{moment of inertia}{247}{\Go{ref-5}{[5] Routh}, p.~2}
\TermRow{65}{transversal}{transversal}{32}{\Go{ref-1}{[1] Bolza}, p.~106}
\TermRow{66}{Umgebung}{neighborhood}{30}{\Go{ref-1}{[1] Bolza}, p.~10}
\TermRow{67}{Variation}{variation}{1}{\Go{ref-1}{[1] Bolza}, p.~14}
\TermRow{68}{verschwindet ausserordentlich}{vanishes extraordinarily}{78}{\Go{ref-1}{[1] Bolza}, p.~142 (extraordinary vanishing)}
\TermRow{69}{verschwindet ordentlich}{vanishes ordinarily}{79}{\Go{ref-1}{[1] Bolza}, p.~142 (ordinary vanishing)}
\TermRow{70}{Weierstrass'sche Construction}{Weierstrass construction}{133}{\Go{ref-1}{[1] Bolza}, p.~236 (Weierstrass's construction)}
\TermRow{71}{Widerstand}{resistance}{33}{\Go{ref-1}{[1] Bolza}, p.~73}
\TermRow{72}{zweite Variation}{second variation}{103}{\Go{ref-1}{[1] Bolza}, p.~44}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent The book keeps its notation in both languages. The entries below explain the signs that recur, that have several meanings, or that are now written in another way. The links on the right open the printed page on which the sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent Words that the print stresses by spaced letters stand in italics, and headings that run into a paragraph, such as \emph{Aufgabe~I.}, in bold type. Names of persons stand in ordinary type. The old spelling (\emph{Theil}, \emph{giebt}, \emph{Werth}, \emph{Coëfficient}) is kept. The numbers of the formulas stand on the right, in the print on the left. The signs \(\leq\) and \(\geq\) and the Greek letter \(\rho\) have the form of the print. A small circle marks a \Go{misprints}{misprint of the original}. In the translations it appears only where the misprint can be seen there.\par\smallskip
\noindent The Fraktur capitals are \(\mathfrak A\)~(A), \(\mathfrak B\)~(B), \(\mathfrak C\)~(C), \(\mathfrak E\)~(E), \(\mathfrak F\)~(F), \(\mathfrak G\)~(G), \(\mathfrak H\)~(H), \(\mathfrak J\)~(J), \(\mathfrak K\)~(K), \(\mathfrak L\)~(L), \(\mathfrak M\)~(M), \(\mathfrak P\)~(P), \(\mathfrak R\)~(R), \(\mathfrak S\)~(S), \(\mathfrak T\)~(T), \(\mathfrak U\)~(U). The small letters are \(\mathfrak a\)~(a), \(\mathfrak b\)~(b), \(\mathfrak c\)~(c), \(\mathfrak d\)~(d), \(\mathfrak e\)~(e), \(\mathfrak f\)~(f), \(\mathfrak g\)~(g), \(\mathfrak h\)~(h), \(\mathfrak i\)~(i), \(\mathfrak m\)~(m), \(\mathfrak n\)~(n), \(\mathfrak p\)~(p), \(\mathfrak q\)~(q), \(\mathfrak r\)~(r), \(\mathfrak x\)~(x), \(\mathfrak y\)~(y).\par
\Subhead{Points, series and variations}
\KSym{2}{\(0,\ 1,\ 2,\ldots\quad x_0,\ t_1,\ J_{01}\)}{Digits name points and systems of values. A letter with a digit as its index is the value at that point. An integral with two digits is taken from the first point to the second.}
\KSym{2}{\(\left.x\right|^{0},\quad \left.x\right|_{0}^{1}\)}{The substitution sign. The first form is \(x_0\), the second is \(x_1-x_0\). The sign applies to all terms before it, back to the nearest substitution or equality sign.}
\KSym{2}{\([u,v,\ldots]_k\)}{A power series in the bracketed quantities that has only terms of degree \(k\) or higher (in German \emph{Dimension}). It converges as long as the quantities do not exceed a certain positive amount in absolute value.}
\KSym{3}{\(\mathfrak B,\ \mathfrak B^0\)}{The arc that is examined, and the arc into which it is varied. The values of the parameter \(t\) assign the points of the two arcs to one another.}
\KSym{4}{\(\Delta u,\ \delta u\)}{\(\Delta u\) is the whole increment of the quantity \(u\) when \(\mathfrak B\) is replaced by \(\mathfrak B^0\). It passes into the \emph{variation} \(\delta u\) when \(\delta x\), \(\delta y\) and their first derivatives are regarded as small and the corresponding terms are neglected.}
\KSym{4}{\(\displaystyle x',\ y',\quad p=\frac{y'}{x'},\quad q=\frac{x'}{y'}\)}{Accents denote derivatives with respect to the parameter \(t\).}
\KSym{7}{\(F(x,y,x',y')=x'f(x,y,p)\)}{\(F\) is the integrand for an arbitrary parameter and is homogeneous of degree one in \(x'\) and \(y'\). \(f\) is the integrand for \(x\) as the independent variable.}
\KSym{16}{\(\delta_0y=\delta y-p\,\delta x\)}{The distance of the original and the varied curve in the direction of the \(y\)-axis. The sign \(\delta_0\) can be interchanged with the differentiation with respect to \(x\).}
\Subhead{Extremals and fields}
\KSym{43}{\(\mathfrak C,\ \mathfrak C_0\)}{\(\mathfrak C\) is the extremal under examination. \(\mathfrak C_0\) is a curve that the extremals of the field cut transversally. It can shrink to the point 0.}
\KSym{43}{\(\displaystyle \Delta=\frac{\partial(\xi,\eta)}{\partial(t,a)}\)}{In Sections III and IV \(\Delta\) without a following letter is the functional determinant of the family of extremals. Its zeros belong to the conjugate points and the focal points.}
\KSym{45}{\(\overline J_{01},\ J_{12}\)}{The bar says that the integral is taken along an extremal of the field. The integral without a bar is taken along the curve \(\mathfrak L\).}
\KSym{51}{\(\mathfrak L\)}{A curve with which the arc of the extremal is compared.}
\KSym{51}{\(D\)}{A second sign of differentiation. \(Dx\), \(Dy\), \(Du\) are the increments along another curve than the one to which \(d\) or the derivatives refer.}
\KSym{52}{\(F_1\)}{The quantity defined by \(F_{x'x'}=F_1y'^2,\ F_{x'y'}=-F_1x'y',\ F_{y'y'}=F_1x'^2\). Its sign decides Legendre's condition.}
\KSym{55}{\(\varphi(\tau)\)}{A continuous function that has a right-hand derivative (in German \emph{vordere Ableitung}) at every place. Wherever a curve is differentiated with respect to \(\tau\), this derivative is meant.}
\KSym{75}{\(\displaystyle \mathscr E\Bigl(x,y,x',y',\frac{dx}{d\tau},\frac{dy}{d\tau}\Bigr)\)}{Weierstrass's function, in this book
\[\mathscr E=F_{x'}(x,y,x',y')\frac{dx}{d\tau}+F_{y'}(x,y,x',y')\frac{dy}{d\tau}-F\Bigl(x,y,\frac{dx}{d\tau},\frac{dy}{d\tau}\Bigr).\]
Weierstrass's own sign is the opposite one, as \Go{ref-1}{Bolza, p.~138}, points out.}
\KSym{93}{\(\mathfrak E\)}{The envelope of the extremals of the field, not to be confused with the script letter \(\mathscr E\). On pp.~202 and 203 the same Fraktur letter denotes the energy.}
\Subhead{Relative extremum}
\KSym{117}{\(\displaystyle K=\int G\,dt,\quad \lambda,\quad H=F+\lambda G\)}{\(K\) is the integral whose value is prescribed and \(\lambda\) the isoperimetric constant.}
\KSym{140}{\(1^0,\ 2^0,\quad \mathfrak C^0,\ \mathfrak L^0\)}{Points and curves of space that correspond to the points \(1,2\) and the curves \(\mathfrak C,\mathfrak L\) of the plane. The third coordinate \(z\) is the integral \(K\) taken from the point 0.}
\KSym{168}{\(D(t_0,t)\)}{Weierstrass's determinant. It vanishes when \(t_0\) and \(t\) belong to conjugate points.}
\Subhead{Functions and signs}
\KSym{25}{\(\lg,\quad \tg\)}{The natural logarithm and the tangent.}
\KSym{83}{\(\Cof,\ \Sin,\ \Tg,\ \Ctg\)}{The hyperbolic functions, now written \(\cosh,\ \sinh,\ \tanh,\ \coth\).}
\KSym{92}{\(\gtrless 0\)}{Different from zero.}
\KSym{114}{\(\displaystyle \sum_{\mathfrak a}^{1,\infty}\)}{The small Fraktur letter is the index of summation. The numbers above the sign are its first and its last value.}
\Subhead{Several functions}
\KSym{227}{\(\mathfrak a,\ \mathfrak b,\ \mathfrak c,\ \mathfrak d,\ldots\)}{In Section VII a small Fraktur index runs through the same values wherever the text does not say otherwise. In §§~56--58 these are \(\mathfrak a,\mathfrak e=0,\ldots r\); \(\mathfrak b=0,\ldots n\); \(\mathfrak c=s+1,\ldots r\); \(\mathfrak d=r+1,\ldots n\); \(\mathfrak f,\mathfrak g=0,\ldots s\). From §~59 on they are \(\mathfrak a=0,\ldots r\); \(\mathfrak b,\mathfrak p,\mathfrak q=0,\ldots n\); \(\mathfrak c=1,\ldots n\); \(\mathfrak d=r+1,\ldots n\); \(\mathfrak g,\mathfrak h=1,\ldots n-1\); \(\mathfrak i=1,\ldots r\); and in §§~60 and 61 \(\mathfrak e,\mathfrak f=0,\ldots n-1\). The italic letters \(a,b,\ldots h\) are constants of integration.}
\Subhead{Surfaces}
\KSym{263}{\(\mathfrak S,\quad u,\ v,\quad x_u,\ x_v\)}{A surface, its two parameters, and the derivatives of the coordinates with respect to them. \(\mathfrak T\) is a surface with which \(\mathfrak S\) is compared.}
\KSym{270}{\(n,\quad X,\ Y,\ Z\)}{The normal of the surface and its direction cosines. The normal lies to the directions of increasing \(u\) and \(v\) as the axis \(+z\) lies to \(+x\) and \(+y\).}
\KSym{283}{\(\Phi_{11},\ \Phi_{12},\ \Phi_{22}\)}{Three quantities by which the second derivatives of the integrand \(\Phi\) with respect to \(x_u,\ldots z_v\) are expressed. They are the coefficients of the form \(\psi=\Phi_{11}h^2+2\Phi_{12}hk+\Phi_{22}k^2\).}

\clearpage\Drop{sources}{0}{References for the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{References for the glossary}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}
\GRef{1}{Oskar Bolza, \emph{Lectures on the Calculus of Variations}. Chicago: The University of Chicago Press, 1904.\enspace\href{https://archive.org/details/lecturesoncalcul00bolzrich}{\sffamily\footnotesize [Online]}}{\Go{g-7}{7}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-12}{12}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-28}{28}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-49}{49}, \Go{g-51}{51}, \Go{g-55}{55}, \Go{g-58}{58}, \Go{g-61}{61}, \Go{g-63}{63}, \Go{g-65}{65}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-72}{72}}
\GRef{2}{Luther Pfahler Eisenhart, \emph{A Treatise on the Differential Geometry of Curves and Surfaces}. Boston: Ginn and Company, 1909.}{\Go{g-17}{17}, \Go{g-18}{18}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-35}{35}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-57}{57}}
\GRef{3}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, translated by Earle Raymond Hedrick, volume I. Boston: Ginn and Company, 1904.\enspace\href{https://archive.org/details/coursemathanalys01gourrich}{\sffamily\footnotesize [Online]}}{\Go{g-5}{5}, \Go{g-11}{11}, \Go{g-24}{24}, \Go{g-40}{40}, \Go{g-50}{50}, \Go{g-52}{52}, \Go{g-59}{59}}
\GRef{4}{Harris Hancock, \emph{Lectures on the Calculus of Variations (The Weierstrassian Theory)}. University of Cincinnati Bulletin of Mathematics, No. 1, 1904.\enspace\href{https://archive.org/details/lecturesoncalcul00hancrich}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-4}{4}, \Go{g-6}{6}, \Go{g-56}{56}, \Go{g-60}{60}}
\GRef{5}{Edward John Routh, \emph{The Elementary Part of a Treatise on the Dynamics of a System of Rigid Bodies}, seventh edition. London: Macmillan, 1905.\enspace\href{https://archive.org/details/elementarypartof00routrich}{\sffamily\footnotesize [Online]}}{\Go{g-27}{27}, \Go{g-41}{41}, \Go{g-62}{62}, \Go{g-64}{64}}
\GRef{6}{Edmund Taylor Whittaker, \emph{A Treatise on the Analytical Dynamics of Particles and Rigid Bodies}. Cambridge: University Press, 1904.}{\Go{g-13}{13}, \Go{g-29}{29}, \Go{g-47}{47}, \Go{g-53}{53}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The text follows the print, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the page of the print, its reading and the reading that is meant. The author corrected fourteen of these places himself, on pp.~312 and 313 of the print.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.075\linewidth][l]{Page}\makebox[.24\linewidth][l]{Print}\makebox[.28\linewidth][l]{Read}\hfill\makebox[.39\linewidth][l]{Note}}\par\smallskip\Rule
\Mis{K-1}{XIII}{Ertremale}{Extremale}{}
\Mis{K-2}{2}{\(f(b)\,db-f(a)\,da\)}{\(\varphi(b)\,db-\varphi(a)\,da\)}{the integrand of \(J\) is \(\varphi(x)\)}
\Mis{K-3}{5}{§ 2}{§ 1}{corrected by the author}
\Mis{K-4}{7}{\(x'\,y'\)}{\(x',y'\)}{the comma is missing}
\Mis{K-79}{7}{\(x'F\bigl(x,y,\pm1,\pm\frac{y'}{x'}\bigr)\)}{\(\pm x'F\bigl(x,y,\pm1,\pm\frac{y'}{x'}\bigr)\)}{the factor is \(1:\alpha=|x'|\)}
\Mis{K-5}{13}{\(y-y'_0\)}{\(y'-y'_0\)}{corrected by the author}
\Mis{K-6}{13}{\(\delta p\)}{\(\Delta p\)}{corrected by the author}
\Mis{K-7}{18}{\(dx\)}{\(dt\)}{corrected by the author}
\Mis{K-8}{18}{\(dx\)}{\(dt\)}{corrected by the author}
\Mis{K-80}{28}{\(\frac{u}{a}+b\)}{\(-\frac{u}{a}+b\)}{the sign; the curve is a circle either way}
\Mis{K-9}{29}{\(x=0\)}{\(x=1\)}{\(x=\cos\theta\), and \(\theta=0\) at this point}
\Mis{K-10}{34}{(17)}{}{the number (17) stands at two formulas}
\Mis{K-11}{34}{\(\frac{\partial}{\partial p}\bigl(\frac{yp^3}{1+p^2}\bigr)\)}{\(\frac{yp^3}{1+p^2}-p\frac{\partial}{\partial p}\bigl(\frac{yp^3}{1+p^2}\bigr)\)}{}
\Mis{K-81}{42}{\(+\delta x\bigl(\frac{dx}{ds}\bigr)'+\cdots\)}{\(-\delta x\bigl(\frac{dx}{ds}\bigr)'-\cdots\)}{here and in the next formula for \(\varDelta J\); compare p. 19. Only the sign of \(l\) changes with it}
\Mis{K-12}{43}{\(x'\,y'\)}{\(x',y'\)}{the comma is missing}
\Mis{K-13}{43}{\(\xi_t\eta\)}{\(\xi_t\eta_a\)}{the index has fallen out in the print}
\Mis{K-82}{46}{(30)}{}{the number (30) stands at two formulas}
\Mis{K-14}{57}{}{\(\,d\tau\)}{missing after \(F(\ldots)\)}
\Mis{K-15}{58}{Intergrand}{Integrand}{}
\Mis{K-83}{62}{\(\sqrt{1+(u+\alpha)^2s^2}-1\)}{\(\frac{du}{d\tau}\bigl(\sqrt{1+(u+\alpha)^2s^2}-1\bigr)\)}{the positive factor is left out}
\Mis{K-84}{63}{\((u-r)^2dv^2\)}{\(\bigl(1-\frac{u}{r}\bigr)^2dv^2\)}{\(v\) is the length of arc, p. 62; the printed form belongs to the angle of the normal}
\Mis{K-16}{65}{\(a=0\)}{\(a=\frac{x}{\pi}\)}{corrected by the author}
\Mis{K-17}{65}{alle positiven Werthe}{alle positiven Werthe, die grösser als \(\frac{x}{\pi}\) sind}{corrected by the author}
\Mis{K-85}{66}{\(1\pm\cos\frac{x}{a}\)}{\(1\mp\cos\frac{x}{a}\)}{\(F_{y'}=-a\cos\frac{x}{a}\)}
\Mis{K-18}{69}{§ 17}{§ 16}{the special form of the integrand is introduced in § 16}
\Mis{K-19}{71}{\(x\) und \(c\)}{\(x\), \(y\) und \(c\)}{}
\Mis{K-20}{77}{Punkte 2}{Punkte 3}{compare pp. 74--76}
\Mis{K-21}{86}{Linie \(y\)}{Linie \(y=0\)}{}
\Mis{K-86}{86}{eine einzige endliche Wurzel, wenn \ldots, anderenfalls keine}{stets genau zwei endliche Wurzeln, eine negative und eine positive}{the left-hand side of (65) falls from \(+\infty\) to \(-\infty\) for \(u<0\), and once more for \(u>0\)}
\Mis{K-22}{91}{\(\frac{\partial\bar{\ }}{\partial\delta a}\)}{\(\frac{\partial\bar y}{\partial\delta a}\)}{the letter has fallen out in the print}
\Mis{K-23}{95}{\(\eta\,F\)}{\(\eta,F\)}{the comma is missing}
\Mis{K-24}{102}{\(\delta_1\)}{\(\delta_1,\)}{the comma is missing; corrected by the author}
\Mis{K-25}{105}{\(\omega^2\)}{\(w^2\)}{in two formulas; corrected by the author}
\Mis{K-87}{108}{\(F_1x'(x'^2+y'^2)=\cdots\)}{\(-F_1x'(x'^2+y'^2)=\cdots\)}{the sign of the second determinant}
\Mis{K-26}{109}{\((\alpha,b,\alpha\,\beta)\)}{\((a,b,\alpha,\beta)\)}{}
\Mis{K-88}{111}{Curven 02}{Curve 02}{}
\Mis{K-89}{111}{\(\frac{\partial(X,Y,\alpha^2+\beta^2)}{\partial(t,\alpha,\beta)}\)}{\(\frac12\,\frac{\partial(X,Y,\alpha^2+\beta^2)}{\partial(t,\alpha,\beta)}\)}{compare \(2D\) on p. 110}
\Mis{K-27}{113}{\((t,a\,c)\)}{\((t,a,c)\)}{the comma is missing}
\Mis{K-28}{123}{\(\mathfrak{C}\)}{\(\mathfrak{B}\)}{the arc is called \(\mathfrak{B}\) on pp. 121 and 124}
\Mis{K-29}{137}{\(K_{03}\)}{\(K_{04}\)}{}
\Mis{K-30}{156}{\(x=y_1\)}{\(y=y_1\)}{}
\Mis{K-90}{162}{\(x,a,b,\lambda\)}{\(x_0,a,b,\lambda\)}{}
\Mis{K-91}{162}{nach \(b\)}{nach \(a\)}{with \(a\) and \(b\) chosen as on p. 161 the equation says \(a=y_{00}\)}
\Mis{K-31}{163}{\(x=\varphi\)}{\(y=\varphi\)}{}
\Mis{K-32}{168}{\(G'_y\)}{\(G'_{y'}\)}{}
\Mis{K-33}{168}{verchwindet}{verschwindet}{}
\Mis{K-34}{169}{\(\frac{\partial\lambda}{\partial a}\)}{\(\frac{\partial\lambda}{\partial b}\)}{corrected by the author}
\Mis{K-35}{172}{02}{12}{}
\Mis{K-36}{174}{\(cr\)}{\(cr^2\)}{here and in the integral that follows}
\Mis{K-92}{175}{\(ds_+\), \(ds_-\)}{\(ds_-\), \(ds_+\)}{\(-\) belongs to 01 and \(+\) to 12, p. 172}
\Mis{K-37}{179}{\(F_{x'}=\frac{d}{dt}\cdots\)}{\(F'_{x'}=\frac{d}{dt}\cdots\)}{}
\Mis{K-38}{179}{\(y\)-Axe}{\(x\)-Axe}{\(\mathscr{E}\) vanishes for \(y=0\)}
\Mis{K-39}{181}{\(\frac{da}{db}\)}{\(\frac{da}{d\lambda}\)}{}
\Mis{K-40}{185}{\(db_\pm\)}{\(\delta b_\pm\)}{}
\Mis{K-41}{189}{\(t_+\)}{\(t_\pm\)}{}
\Mis{K-42}{189}{\(dt_+\)}{\(\delta t_+\)}{}
\Mis{K-43}{189}{\(da_-\)}{\(\delta a_-\)}{}
\Mis{K-44}{191}{\(\delta\tau_-\)}{\(d\tau_-\)}{}
\Mis{K-45}{196}{\(Q_{\mathfrak{a}}(x'\tau)\)}{\(Q_{\mathfrak{a}}(y'\tau)\)}{}
\Mis{K-93}{199}{\([\varepsilon]_2\)}{\([\varepsilon,\eta]_2\)}{}
\Mis{K-94}{201}{\(\frac{\partial F}{\partial x''}=\frac{\partial F}{\partial x'''}=\cdots=0\)}{\(x''=x'''=\cdots=0\)}{the derivatives of \(F\) need not vanish}
\Mis{K-46}{205}{\(x'y''-x''y'\)}{\((x'y''-x''y')^2\)}{in both quotients, compare p. 204}
\Mis{K-47}{208}{\(\int_0\)}{\(\int_0^t\)}{}
\Mis{K-95}{211}{\(\varphi_{\mathfrak{a}+1}\)}{\(\varphi_{\mathfrak{a}+1}\), but for \(\mathfrak{a}=1\) it is \(2\varphi_2\)}{}
\Mis{K-96}{212}{\(\eta_a\big|^0\cdots\eta_a^{(n-1)}\big|=0\)}{\(\eta_a\big|^0=\cdots=\eta_a^{(n-1)}\big|^0=0\)}{}
\Mis{K-48}{219}{\(\frac{dy}{dt}\)}{\(\frac{d\overline{y}}{dt}\)}{the bar is missing}
\Mis{K-97}{220}{\(-\frac{t}{2}\)}{\(b-\frac{t}{2}\)}{but for a constant; so in the next formula \(\frac{t}{2}-b\) stands for \(\frac{t}{2}\), as the last column of the determinant shows}
\Mis{K-98}{220}{}{\(=\)}{the sign is missing before the determinant}
\Mis{K-99}{220}{the last determinant}{\(\frac{a}{2}\) times this determinant}{also in the next formula for \(-\varDelta\)}
\Mis{K-78}{225}{\(y=y_0+\int^{\omega+\alpha}\)}{\(y=y_0+\int_{\alpha}^{\omega+\alpha}\)}{the lower limit is missing, compare the formula for \(x\) on p. 224}
\Mis{K-75}{228}{\(\int f\bigl(x,y,\frac{dy}{dx},\sigma\bigr)\)}{\(\int f\bigl(x,y,\frac{dy}{dx},\sigma\bigr)\,dx\)}{}
\Mis{K-76}{228}{\(\sigma=\int_{x_0}^{x_1}\)}{\(\sigma=\int_{x_0}^{x}\)}{\(\sigma\) is a function of \(x\), as the next formula shows}
\Mis{K-49}{231}{\(\overline{z}_{\mathfrak{a}}-z_{\mathfrak{a}}\)}{\(\overline{z}_{\mathfrak{e}}-z_{\mathfrak{e}}\)}{}
\Mis{K-50}{233}{\(\varepsilon_{\mathfrak{m}}\)}{\(\varepsilon_m\)}{the last value of the index}
\Mis{K-51}{234}{\(\varepsilon_{\mathfrak{m}}\)}{\(\varepsilon_m\)}{the last value of the index}
\Mis{K-100}{238}{\(\nu_{\mathfrak{a}\mathfrak{d}}=\mu_{\mathfrak{a}\mathfrak{d}}\)}{}{superfluous: the second index goes only up to \(r\), p. 236}
\Mis{K-101}{243}{\(\frac{\lambda_1}{\lambda_0}=l_1,\ldots\)}{\(-\frac{\lambda_1}{\lambda_0}=l_1,\ldots\)}{\(\psi\) stands in \(\varphi_0\) with the sign \(-\)}
\Mis{K-77}{247}{\(-\frac{\lambda'_1}{\lambda}Y_1-\frac{\lambda'_2}{\lambda}Y_2-\cdots\)}{\(+\frac{\lambda'_1}{\lambda}Y_1+\frac{\lambda'_2}{\lambda}Y_2+\cdots\)}{the terms are added to \(\eta=-\lambda\{Y+\ldots\}\); compare p. 248}
\Mis{K-52}{258}{(58)}{(64)}{corrected by the author}
\Mis{K-53}{258}{kommen}{komme}{corrected by the author}
\Mis{K-54}{258}{\(F\)}{\(f\)}{corrected by the author}
\Mis{K-55}{258}{(59)}{(65)}{corrected by the author}
\Mis{K-56}{265}{Identiät}{Identität}{}
\Mis{K-57}{266}{\(x\) und \(y\)}{\(x\), \(y\) und \(z\)}{}
\Mis{K-58}{274}{\(\frac{2FD'-ED''-GD}{EG-F^2}\)}{\(\frac{ED''-2FD'+GD}{EG-F^2}\)}{the sign, compare p. 276}
\Mis{K-59}{275}{\(\cos(nz)\)}{\(\cos(n^0z)\)}{}
\Mis{K-60}{275}{\(\mathfrak{S}^0\)}{\(\mathfrak{S}\)}{the integral over the free surface}
\Mis{K-61}{275}{\(\mathfrak{S}\)}{\(\mathfrak{S}^0\)}{the integral over the wall}
\Mis{K-62}{280}{die Wand und die freie Oberfläche}{die freie Oberfläche und die Wand}{\(\nu\) touches the free surface, \(\nu^0\) the wall}
\Mis{K-102}{280}{\(\delta x(z\,dy-y\,dz)\)}{\(\delta x(y\,dz-z\,dy)\)}{likewise in the terms that follow; their sum is zero either way}
\Mis{K-63}{282}{\(\Phi_{c\beta}\)}{\(\Phi_{\beta c}\)}{}
\Mis{K-64}{284}{\(\Phi_{l\lambda}\)}{\(\Phi_{l\lambda}^0\)}{}
\Mis{K-103}{284}{zwei}{vier}{for \(m\), \(n\), \(\mu\) and \(\nu\)}
\Mis{K-65}{286}{(25)}{(26)}{}
\Mis{K-66}{289}{\(\Phi_{\alpha\gamma}\)}{\(\Phi_{a\gamma}\)}{}
\Mis{K-67}{292}{Lagrange'sche}{Lagrange'schen}{}
\Mis{K-68}{295}{definit}{definirt}{}
\Mis{K-104}{295}{definit positiv}{definit}{\(\theta\) has the sign of \(\psi\), which can be negative too}
\Mis{K-69}{296}{\(w_vk\)}{\(w_vh\)}{}
\Mis{K-105}{298}{§ 65}{§ 63}{}
\Mis{K-70}{303}{der Winkel}{den Winkel}{}
\Mis{K-106}{304}{\(\Phi^0_{x_r},\ldots\)}{\(\Phi_{x_r},\ldots\)}{the upper index 0 belongs to the surface \(\mathfrak{T}\), p. 301; here the values for \(\mathfrak{S}_a\) are meant}
\Mis{K-71}{305}{\(q_0\)}{\(q^0\)}{}
\Mis{K-72}{307}{indefinies}{indéfinies}{}
\Mis{K-73}{310}{Cap. 8, 1}{Cap. 8, I}{}
\Mis{K-74}{310}{\(\partial y)\)}{\(\partial y\)}{}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains the whole of Adolf Kneser's \emph{Lehrbuch der Variationsrechnung}, published in Braunschweig by Friedrich Vieweg und Sohn in 1900, with its preface, table of contents, list of problems, bibliography and the author's own corrections. Kneser (1862--1930) revised the book for a second edition in 1925, which is not used here.

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each part in the two languages. The letters at the head of a page open the same part in the other language. The author's table of contents, in \Go{de-toc}{German} and \Go{en-toc}{English}, leads to the 69 sections and to the pages of the print. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the German, and from the German in the English. References in the text keep the page numbers of the print.\par

\Subhead{The printed text}
\noindent The German text is an AI transcription. It was read whole against a scan of the print, page by page. In pp.~227--262 the small Fraktur indices had been lost. These pages were transcribed anew and then compared with the print by a second reader. The words and the formulas of the whole text were also compared by program with a separate machine reading (OCR) of the scan. Misprints are kept and \Go{misprints}{listed}, those of the author's own lists on pp.~312 and 313 included. The 24~figures are redrawn from the print and were laid over it for comparison. The page and line breaks follow the layout of this reader. Some paragraphs that the print divides by a displayed formula are set as one paragraph.\par

\Subhead{The English text}
\noindent The English text is an AI translation of the whole book, and its running text is new. The first translation, made between August and October 2026, was accurate, but often stiff. On 24~December 2026 the running text was translated again from the German. The first translation is kept in the \href{https://github.com/KokunoYumeto/kneser-lehrbuch-der-variationsrechnung/tree/main/translation/english_2026-12-24}{repository}, with a selection of passages that shows the German, the first English and the new one side by side. The formulas are those of the German text.\par\smallskip
\noindent The translator worked in whole paragraphs and had the glossary. The main points of its instructions, which stand in full in the same place of the repository, were these. Every sentence is translated in full; nothing is left out and nothing is added. The formulas are copied, and a mistake of the original is translated as it stands and reported. People read such a book for the person who wrote it, so the English lets that person speak as they would today: with the same temper and the same pace, in words that people use now, neither old-fashioned nor slangy. The author's images stay. The English is exactly as formal as the author meant to sound. What the author stresses stays stressed, and a short sentence stays short. The terms follow the glossary, and negations, conditions and words such as “at most” or “only” keep their exact force.\par\smallskip
\noindent Six readers then compared all of the new English with the German, sentence by sentence. Forty-two mistakes had been put into their copies on purpose, and they found them all. What they reported was checked and corrected. In the same reading 28~more misprints of the print were found; they are marked in both languages and listed.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI GPT-5.6 Sol, working in Codex at reasoning effort ultra, transcribed the German text and made the first translation into English between August and October 2026. Anthropic Claude Opus 5.5 at effort max compared single sections with the scan and corrected them in October and December 2026, and Claude Fable 5.2 at effort max prepared a form for pdfLaTeX in December 2026.\par\smallskip
\noindent On 22~December 2026 three readers, Claude Opus 5.6 at effort high, compared the German with the print, and one of them transcribed pp.~227--262 anew. Two further readers, Claude Opus 5.6 at effort high, compared the first English and a Chinese translation with the German. Claude Opus 5.6 at effort max judged their findings and corrected the texts, drew the figures, compiled the glossary, the notation guide and the list of misprints, and set the reader.\par\smallskip
\noindent On 24~December 2026 OpenAI GPT-6.2 Sol at reasoning effort max translated the running text into English anew. Six readers, Claude Opus 5.6 at effort high, compared it with the German. Claude Opus 5.6 at effort max entered their corrections, fitted the headings, the glossary and the notation guide to the new text, and looked up the further misprints in the scan.\par\smallskip
\noindent The scan is that of the copy digitized by Google, in the \href{https://archive.org/details/lehrbuchdervari00knesgoog}{Internet Archive}. Editable sources and earlier versions are in the \href{https://github.com/KokunoYumeto/kneser-lehrbuch-der-variationsrechnung}{repository of the edition}, where the Chinese translation is as well. Adolf Kneser died in 1930, and the book appeared in 1900. It is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}